\documentclass[11pt,a4paper,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{needspace}
\DeclareFontFamily{U}{msb}{}
\DeclareFontShape{U}{msb}{m}{n}{<-> msbm10}{}
\DeclareFontFamily{U}{msa}{}
\DeclareFontShape{U}{msa}{m}{n}{<-> msam10}{}
\DeclareFontFamily{U}{euf}{}
\DeclareFontShape{U}{euf}{m}{n}{<-> eufm10}{}
\DeclareFontShape{U}{euf}{b}{n}{<-> eufb10}{}
\DeclareMathSizes{10.95}{10.95}{8}{6}
\DeclareMathSizes{10}{10}{8}{6}
\DeclareMathSizes{9}{9}{8}{6}
\DeclareMathSizes{8}{8}{6}{6}
\calclayout
\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Ramification and Galois groups of nonlinear Witt towers}}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{theorem}[lemma]{Theorem}
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[lemma]{Definition}
\newtheorem{example}[lemma]{Example}
\newtheorem{problem}[lemma]{Problem}
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\Fq}{\mathbb F_q}
\newcommand{\Fpbar}{\overline{\mathbb F}_p}
\newcommand{\OO}{\mathcal O}
\newcommand{\Phibar}{\bar\Phi}
\newcommand{\Teich}[1]{[#1]}           
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Nott}{Nott}      
\DeclareMathOperator{\gr}{gr}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Frat}{Frat}
\DeclareMathOperator{\Sol}{Sol}
\DeclareMathOperator{\dep}{dep}
\newcommand{\Schw}{\mathcal S}         
\newcommand{\wpAS}{\wp}                
\newcommand{\cA}{\mathcal A}
\newcommand{\cL}{\mathcal L}
\providecommand{\geo}{\mathrm{geo}}

\providecommand{\Int}{\mathrm{Int}}
\providecommand{\Sym}{\mathrm{Sym}}
\providecommand{\cV}{\mathcal V}            
\providecommand{\Phit}{\tilde\Phi}          
\providecommand{\wtdeg}{\operatorname{wtdeg}}
\providecommand{\pole}{\operatorname{pole}}
\providecommand{\fil}{\operatorname{fil}}
\providecommand{\Hahn}{\operatorname{Hahn}}
\providecommand{\pole}{\operatorname{pole}}

\providecommand{\Sh}{\operatorname{Sh}}
\providecommand{\shuffle}{\mathbin{\sqcup\!\sqcup}}

\providecommand{\Int}{\mathrm{Int}}
\providecommand{\geo}{\mathrm{geo}}
\providecommand{\arith}{\mathrm{arith}}
\providecommand{\Aut}{\operatorname{Aut}}

\providecommand{\cG}{\mathcal G}
\providecommand{\cC}{\mathcal C}

\providecommand{\sn}{\mathsf n}

\providecommand{\NhatW}{\widehat{\mathrm N}}
\providecommand{\AdW}{\operatorname{Ad}}
\providecommand{\adW}{\operatorname{ad}}
\providecommand{\valW}{\operatorname{val}}
\providecommand{\WFp}{W(\overline{\mathbb F}_p)}
\providecommand{\tPhi}{\tilde\Phi}
\providecommand{\Cr}{\mathrm{Cr}}
\providecommand{\Cart}{\mathcal{C}}
\providecommand{\etabar}{\bar\eta}

\title[Nonlinear Witt towers]{Ramification and Galois groups of nonlinear Witt towers}
\author{Sean Litsey}
\email{sean.litsey.math@gmail.com}
\date{December 28, 2026}

\begin{document}

\begin{abstract}
Let $p$ be an odd prime and $\Phi(T)=\sum_{j\in S}[a_j]T^j$ a polynomial with Teichm\"uller coefficients over $W(\mathbb F_q)$. Over $\mathbb F_q(y)$ the Witt vector equation $g=[X]+\Phi(\sigma g)$, with $X=y-\bar\Phi(y^p)$ and $w_0(g)=y$, defines a tower of function fields $k_N$, generated by the classes of the solutions modulo $p^N$. It is separable of degree $p^{N-1}$ and it is not Galois. We determine its ramification at every place. At infinity the breaks are those of a cyclic Artin--Schreier--Witt extension, and at $y=0$ every branch follows a cyclic filtration after a tame step. Under explicit conditions on $\Phi$, a branch of departure $\ell$ is Galois over the $y$-line exactly through length $3\ell+\kappa$, where $p^\kappa$ is the exact power of $p$ dividing an explicit Schwarzian. We give the normal closure at the first nonnormal length. At the critical places the local towers are governed by a unit-root character and by a universal formula for generators of the upper ramification groups. The Galois group acts on the solutions through power series over $\mathbb Z_p$. The local group at $y=0$ is the subgroup of the Nottingham group cut out by the congruence $\mathcal S(h)\equiv0\bmod p^\kappa$ exactly when an explicit finite set of Artin--Schreier classes is linearly independent, and the global geometric group is described by an analogous criterion. Both criteria can fail, and there are pairs of polynomials with the same invariants and different groups. As consequences we obtain the orders of the Galois groups of all branches through weighted $p$-orderings, the order $p^{(p-1)N^2/(2p)+O(N\log N)}$ of the geometric group at length $N$ when the global criterion holds or the local group is the full group of its coefficient ring, the upper ramification filtration at $y=0$ through weight $p$ with an eventual depth-scaling law at every weight, and the genus and $p$-rank of the curves of the tower for every $\Phi$, with bounds for their $a$-numbers.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The towers and the results}

Let $p$ be an odd prime and $q=p^f$. For a finite set $S\subset\Z_{\ge0}$ and $a_j\in\Fq^\times$ put
\[
\Phi(T)=\sum_{j\in S}[a_j]\,T^j\in W(\Fq)[T],\qquad \Phibar(T)=\sum_{j\in S}a_jT^j,\qquad X=y-\Phibar(y^p),
\]
with $n=\max S$ and $t=\min S$. Here $W$ denotes the Witt vectors, $[\cdot]$ the Teichm\"uller lift and $\sigma$ the Frobenius. Over an algebraic closure $\Omega$ of $\Fq(y)$ consider the Witt vectors $g$ with zeroth coordinate $y$ and
\begin{equation}\label{intro:eq:tower}
g=[X]+\Phi(\sigma g).
\end{equation}
Write $w_0=y,w_1,w_2,\dots$ for the coordinates of $g$ and put $k_N=\Fq(y,w_1,\dots,w_{N-1})$. When $\Phibar'\neq0$, each coordinate $w_i$ is a root of a separable polynomial of degree $p$ over $k_i$ (Lemma~\ref{gen:lem:1.1}). Under the hypotheses below each step has degree $p$, so $k_N$ has degree $p^{N-1}$ over $\Fq(y)$. Its $\Fq(y)$-embeddings are the classes modulo $p^N$ of the solutions of \eqref{intro:eq:tower}. For $n\ge2$ the equation is nonlinear in $\sigma g$, and the tower is not Galois over $\Fq(y)$. These towers were first considered as characteristic-$p$ models of a composition equation.

This paper determines the ramification of the tower at every place, the lengths at which it stops being Galois, and its Galois groups. Two hypotheses are used throughout. At infinity we assume $p\nmid n$. At $y=0$ we assume $0,1\notin S$, $p\nmid t$ and $t\not\equiv1\pmod p$. Theorem~\ref{gen:thm:D} proves that each of these hypotheses is necessary. If $p$ divides every exponent the tower collapses. If $p\mid n$ but some exponent is prime to $p$, the first $p-1$ breaks at infinity are $B_i(E)-d(n-m)$, which are not the breaks of any cyclic model. If $t\equiv1\pmod p$ the step at coordinate $2\ell$ has break below $D$, and if $1\in S$ the place $y=0$ is unramified. If $0\in S$, or if $p$ divides $t$, the linear coefficient of the departure equation acquires a digit with a pole (Lemma~\ref{gen:lem:5.1}). Then, on every branch of departure $\ell$ larger than the order of that digit, a ramified step appears strictly between the tame step and coordinate $2\ell$. The next break, and for $0\in S$ the breaks at departure one, differ from the values $B_j(D)$ (Corollary~\ref{gen:cor:5.2}). For an integer $m\ge1$ prime to $p$ put
\begin{gather*}
c(m)=\gcd(p-1,m-1),\qquad d(m)=\frac{p-1}{c(m)},\\
D(m)=\frac{pm-1}{c(m)},\qquad B_j(D)=D\,\frac{p^{2j+1}+1}{p+1}.
\end{gather*}
Let $F=\Fpbar((y))$ and $K=F(u)$ with $u^d=y$, $d=d(t)$. For a tower of cyclic steps of degree $p$ the \emph{upper orbit breaks} are obtained from the lower breaks by composing the Herbrand functions of the steps. They are the upper ramification breaks when the tower is Galois.

\emph{The places of the tower.} The tower is unramified at every finite place $y_0\neq0$ with $\Phibar'(y_0^p)\neq0$ (Lemma~\ref{gen:lem:1.3}). The remaining places are $\infty$, $0$ and the \emph{critical places}, the $y_0\neq0$ at which $\tilde\Phi'(y_0)=0$, where $\tilde\Phi=\Phi^{\sigma^{-1}}$. A monomial $\Phi=[a]T^t$ has no critical place.

At infinity the tower looks like a cyclic tower (Theorem~\ref{gen:thm:A}). Put $c_\infty=c(n)$, $d_\infty=d(n)$ and $D_\infty=D(n)$. Then $y=\infty$ is totally ramified in every $k_N$. After a tame base change of degree $d_\infty$, the step $k_{i+1}/k_i$ at infinity is cyclic of degree $p$ with the single break $B_i(D_\infty)$. Its different exponent is $c_\infty(B_i(D_\infty)+d_\infty)$. The upper orbit breaks at infinity are
\[
u_i=D_\infty\,(p^{i+1}-p+1)\qquad(i\ge1).
\]
These are the upper breaks of the cyclic Artin--Schreier--Witt extension of $\Fpbar((s))$ defined by the Witt vector $(s^{-u_1},s^{-u_2},\dots)$. Only the top exponent $n$ enters.

At $y=0$ put $c=c(t)$, $d=d(t)$ and $D=D(t)$. There is exactly one formal branch, unramified at every length. Every other branch first differs from it at a coordinate $\ell\ge1$, its \emph{departure}. Theorem~\ref{gen:thm:B} describes every branch. Coordinate $\ell$ generates the tame extension $K/F$, and the coordinates $\ell+1,\dots,2\ell-1$ lie in $K$. For $j\ge0$, adjoining coordinate $2\ell+j$ is a totally ramified cyclic step of degree $p$ with break $B_j(D)$. At length $N$ there are $c\,p^{\min(\ell,N-\ell)-1}$ geometric places of departure $\ell$, each of ramification index $d\,p^{\max(0,N-2\ell)}$.

\emph{Nonnormality.} Write $M_r$ for the completion of the branch of departure $\ell$ at length $2\ell+r$. Along the formal branch $g_*$ consider the Witt vector
\[
f_2=g_*^2\,\Schw(\tilde\Phi)(g_*),\qquad \Schw(h)=\frac16\Big(\frac{h'''}{h'}-\frac32\Big(\frac{h''}{h'}\Big)^2\Big),
\]
where $\Schw$ is the normalized Schwarzian derivative. The series $T^2\Schw(\tilde\Phi)(T)$ has coefficients in $W(\Fq)$, also for $p=3$. Let $\kappa$ be the largest integer with $f_2\in p^\kappa W(\Fpbar[[y]])$. Theorem~\ref{gen:thm:C} gives the following under two further conditions on $\Phi$, which hold for instance when $(t^2-1)/12$ is a $p$-adic unit. If $d>1$, the branch of departure $\ell$ is Galois over the $y$-line exactly through length $3\ell+\kappa$. It is cyclic over the tame line exactly through length $4\ell+\kappa$. At the first nonnormal length over the $y$-line the normal closure has degree $p\,[M_{\ell+\kappa+1}:F]$ and group $(C_{p^{\ell+\kappa+1}}\times C_p)\rtimes\mu_d$. Over $K$ the normal closure of $M_{2\ell+\kappa+1}$ has the group $\langle S\rangle\rtimes\langle U\rangle$ with $S^{p^{2\ell+\kappa+1}}=U^p=1$ and $USU^{-1}=S^{1+p^{2\ell+\kappa}}$. Its upper filtration has one jump more than the branch, and the two groups on either side of the extra jump have the same orbits on the embeddings of the branch. If $(t^2-1)/12\in\Zp^\times$, these thresholds depend only on $(p,t,\ell)$ for every $\Phi$ with first term $[a]T^t$. Conversely, if $(t^2-1)/12\notin\Zp^\times$, adding one term $[a']T^{t+3}$ to $[a]T^t$ changes the thresholds (Corollaries~\ref{gen:cor:C1}--\ref{gen:cor:C4}).

\emph{Critical places.} Let $y_0$ be a critical place of multiplicity $\mu$, so that $\tilde\Phi'$ vanishes to order $\mu$ at $y_0$. Put $c=\gcd(p-1,\mu)$, $d=(p-1)/c$, $\rho=1+p\mu/(p-1)$ and $D=d\rho$. Section~\ref{sec:critical} describes the local tower. Again there is one unramified formal branch, and coordinate $\ell$ of a branch of departure $\ell$ generates a tame extension $K/F$ of degree $d$. Two new features appear. First, the coordinates $\ell+1,\dots,2\ell-1$ need not lie in $K$. They generate the layers of a \emph{unit-root character} $\omega\cdot\exp(p\psi)$, where $\omega$ is the tame character and $\psi$ is the Artin--Schreier--Witt character of an explicit Witt vector $\theta$ built from the Weierstrass polynomial of $\tilde\Phi'$ along the formal branch. The image of $\psi$ is $p^{j-1}\Zp$ for an invariant $j=j(y_0)\in\{1,2,\dots,\infty\}$, and its upper breaks are read off from the reduced Witt vector of $\theta$. When $X(y_0)\neq0$ and $\mu\le p-2$ one has $j=1$, and the upper break of $\psi\bmod p^{m+1}$ is $p^{m+1}-1$. Then, unless $\ell=1$ and $\mu=p-2$, the $m$-th step after the tame one is cyclic of degree $p$ with break $d(p^{2m+2}-1)/(p+1)$. Second, the image of the inertia group can be smaller than the unit-root character allows. The inertia group is the full group of power series $h$ with $h(0)=0$ and $h'(0)$ in the image of the unit-root character exactly when two explicit elements of $K$ are linearly independent over $\Fp$ modulo $\wpAS(K)$ and the first layer of the unit-root character. One of them is a Hasse-derivative form $\bar S$ of the Schwarzian of $\tilde\Phi$, multiplied by $\lambda^2$ with $\lambda^{p-1}=\Phibar'(y^p)^{-1}$. In that case the inertia group contains $\Nott(\Zp)$. The condition holds when $X(y_0)\neq0$ and $\mu\le p-3$, and it fails for an explicit family with $\mu=p-2$ and $p\ge5$. Theorems~\ref{crit:thm:2.1}--\ref{crit:thm:2.5} count the places over $y_0$ with their ramification indices, residue degrees and differents. Theorem~\ref{crit:thm:6} shows by examples that the closed forms need their hypotheses.

The closed forms above are proved directly. Outside their range the invariants of a critical place are determined by one formula. Theorem~\ref{crit:lem:1.3} states that, in a chart of the solutions, every upper ramification group $I^v$, $v>0$, of the inertia group at a critical place is the closed subgroup generated by explicit power series $S_{r,\xi}\in\Zp[[z]]$. Their coefficients are universal $\Zp$-linear combinations, indexed by trees, of products of the coefficients of a single series attached to the place. No extension of the tower and no normal form of a cocycle enters the formula. Its proof is in Appendix~\ref{sec:coefficients}.

\emph{Galois groups.} Write $\Sol$ for the set of solutions of \eqref{intro:eq:tower} and $\dep(g,g')$ for the largest $N$ with $g\equiv g'\bmod p^N$. Let $\cA$ be the group under composition of the power series $h(z)=\sum_{k\ge0}a_kz^k$ with $a_0\in p\Zp$, $a_1\in\Zp^\times$ and $a_k\in\Zp$, acting on $p\Zp$. For $\kappa\ge0$ let $\cA^\kappa\subseteq\cA$ be the subgroup of $h$ with $\Schw(h)\equiv0\bmod p^\kappa$, and put
\[
P_\kappa=\{h\in\Nott(\Zp):\ \Schw(h)\equiv0\bmod p^\kappa\},
\]
where $\Nott(\Zp)=z+z^2\Zp[[z]]$ is the Nottingham group over $\Zp$. The cocycle rule $\Schw(f\circ g)=(\Schw f\circ g)\,g'^2+\Schw g$ makes these sets groups. The Main Theorem~\ref{grp:thm:main} says the following. For every $g_0\in\Sol$ there is a bijection $z:\Sol\to p\Zp$ with $z(g_0)=0$ and
\[
v_p\big(z(g)-z(g')\big)=\dep(g,g').
\]
The charts can be normalized so that every element of $\Gal(\Omega/\Fq(y))$ acts on $p\Zp$ through $\cA^\kappa$. Let $\Gamma$ be the Galois group over $K$ of the compositum of all branches at $y=0$, acting in a normalized chart at the formal branch. Then $\Gamma\subseteq P_\kappa$. Every continuous homomorphism $P_\kappa\to\Fp$ is explicit (Proposition~\ref{grp:prop:3.7A}), and its restriction to $\Gamma$ is the Artin--Schreier character of an explicit element of $K$ (Theorem~\ref{grp:thm:3.7B}). These elements, the \emph{classes}, are built from $\tilde\Phi''/\tilde\Phi'$ and from the reduction of $T^2\Schw(\tilde\Phi)(T)/p^\kappa$. Hence
\[
\Gamma=P_\kappa\quad\Longleftrightarrow\quad\text{the classes are linearly independent over }\Fp\text{ in }K/\wpAS(K).
\]
In that case the graded pieces of $\Gamma$ are $p^{e_k}\Zp$, with explicit integers $e_k$ depending on $p$ and $\kappa$. Over $F$ the group is $\Gamma\rtimes\mu_d$. Simple sufficient conditions for the independence hold for every monomial and for every $\Phi$ with $(t^2-1)/12\in\Zp^\times$ (Proposition~\ref{grp:prop:3.7C}). The independence can fail. For $p=5$ and $\Phi=T^{24}+T^{84}$ the group $\Gamma$ has index $p$ in $P_1$. For $p=5$ and $\Phi=[4]T^{49}+T^{110}+T^{174}$ it has index $25$. Adding the term $T^{115}$ gives $\Gamma=P_1$, with the same $\kappa$, the same Newton data of the Schwarzian and the same derivative $\Phibar'$ (Proposition~\ref{grp:prop:3.7D}). So no finite list of these invariants determines the group.

The global geometric group $G^\geo$ of the Galois closure of the whole tower over $\Fpbar(y)$ lies in $\cA_{T_g}\cap\cA^\kappa$. Here $T_g\subseteq\Fp^\times$ is the Galois group of the Kummer extension generated by $\Phibar'(y^p)^{1/(p-1)}$, and $\cA_{T_g}$ is the set of $h$ with $h'(0)\bmod p$ in $T_g$. There is an analogous criterion (Theorem~\ref{grp:thm:4.1}). The group $G^\geo$ equals $\cA_{T_g}\cap\cA^\kappa$ exactly when the classes and one further class from the second level are linearly independent modulo $\wpAS$ in the function field of the curve $\lambda^{p-1}\Phibar'(y^p)=1$. Local independence implies global independence. The global criterion also fails for an explicit polynomial of degree $1176$ over $\mathbb F_5$, and holds after adding one term. The proof computes the classes of that example in closed form from a first-order expansion around the M\"obius map (Lemma~\ref{grp:lem:3.6B} and Proposition~\ref{grp:prop:3.7D}(5)). Under the global criterion the arithmetic and the geometric Galois closures of $k_N$ differ exactly by the constant extension of $\mathbb F_q(y)\big(\Phibar'(y^p)^{1/(p-1)}\big)$, at every length $N\ge2$.

\emph{Orders.} The Galois group of the normal closure of every branch at every length is the image of $\Gamma$ acting on a ball. Under the local criterion, Theorem~\ref{grp:thm:5.4} computes its order through a weighted $p$-ordering of $\Z_{\ge0}$ for the weight $E_k=k\ell+e_{k+1}$. When $\kappa\le\ell$ the ordering is the natural one, and for the branch of departure $\ell$
\[
\log_p\big|\Gal(\widetilde M_r/K)\big|=\sum_{a\ge0}\max\big(0,\ r-2\ell a-v_p(a!)-e_{a+1}\big),
\]
where $\widetilde M_r$ is the normal closure of $M_r$ over $K$. This recovers the thresholds above. Under the global criterion, the geometric group at length $N$ satisfies
\begin{multline*}
\log_p|G^\geo_N|-\log_p|T_g|=(N-1)+(N-2)+\sum_{j\ge2}\max\big(0,\ N-j-v_p(j!)-e_{j-1}\big)\\
=\frac{p-1}{2p}\,N^2+O(N\log N).
\end{multline*}
The iterated wreath product, the Sylow $p$-subgroup of $\Sym(p^{N-1})$, has order $p^{(p^{N-1}-1)/(p-1)}$. So the wild part of $G^\geo_N$ is a Sylow subgroup of the symmetric group only for $N\le2$, and for $N=3$ when $p=3$.

\emph{The upper filtration at zero.} Theorem~\ref{fil:thm:A} describes the upper ramification groups of the action of $\Gal(\bar K/K)$ in the Nottingham group, modulo $z^{s+2}$ for $s\le p$. Their logarithms are sums of columns of finitely many Witt vector residues of an explicit logarithmic differential \eqref{fil:eq:0.11}. This is the specialization to the present Lang torsor of Abrashkin's nilpotent Artin--Schreier theory \cite{Abrashkin1998}, which applies to quotients of nilpotent class less than $p$. Through weight $p$ the relevant lattice of vector fields has class $p-1$. At weight $p$ the time-one flow has the denominator $p!$, and the new input there is that the exponential and the Campbell--Hausdorff law remain integral (Lemma~\ref{fil:lem:wp}). Beyond weight $p$ the theory does not apply, and the filtration is computed by a direct comparison argument (Lemma~\ref{fil:lem:2.5A}) and, on the first layer, by the differential argument of Theorem~\ref{fil:thm:B}. In closed form, if $\kappa=\varepsilon\ge1$, where $\varepsilon=v_p((t^2-1)/12)$, the generator $p^{e_W}\ell_W$ of weight $W\le p-1$ has exactly the upper jumps $WDp^a$, $a\ge0$, with $\ell_W=z^{W+1}\partial_z$. Let $\Phi$ be a monomial with $\kappa=0$, and let $M_0$ be the least weight with $\binom{1-1/t}{M_0+1}\equiv0\bmod p$. If $M_0\le p-1$, the depth-zero jump of weight $M_0$ is $(M_0-1+\frac1p)D$, which is not an integer, and the later jumps are its multiples by $p^a$, $a\ge1$ (Theorem~\ref{fil:thm:C.1}). On the first layer the result reaches weights $p$ and $p+1$ (Theorem~\ref{fil:thm:B}). If $\binom{1-1/t}{j+1}\not\equiv0\bmod p$ for all $j\le k$, with $k\le p+1$, the field cut out by the depth-zero digits through weight $k$ has Galois group $\Nott(\Fp)/\Nott_{(k+1)}(\Fp)$ over $K$. Its upper ramification groups are the images of $\Nott_{(\lceil v/D\rceil)}(\Fp)$. Closed forms are proved for $\kappa\ge1$ and $p\ge5$ at every weight below $p$ and every depth, with one sub-case of the weight $p-1$ (Theorem~\ref{fil:thm:A.4}), for monomials (Theorem~\ref{fil:thm:C.1}), and at the first exceptional weight (Theorem~\ref{fil:thm:C.2}). Problem~\ref{open:prob:filtration} lists the cases without a closed form. At every weight $w$ the upper groups on $w$-jets are determined by a finite table, which covers those cases, and they satisfy the depth-scaling law
\[
G_w(pv)-z=p\,\big(G_w(v)-z\big)\qquad(v\ge V/p)
\]
with an explicit cutoff $V=wDp^b$ (Lemma~\ref{fil:lem:2.5D}). So the filtration at large depth is $p$ times the filtration one depth lower.

\emph{Genus, $p$-rank and $a$-number.} Let $C_N$ be the smooth projective curve with function field $k_N$. It is geometrically integral because infinity has a unique place of degree one above it. Theorem~\ref{crit:thm:4} gives the genus of $C_N$ for every $\Phi$ by the Riemann--Hurwitz formula, with the contributions of $\infty$, $0$ and every critical place. When $X(y_i)\neq0$ and $\mu_i\le p-2$ at every critical place $y_i$, it is a closed formula. With $s$ critical places, $s'$ of them of multiplicity $p-2$, and $c_0,D_0$ the constants of $t$,
\begin{gather*}
g_N=C_g\,p^{2N}+O(p^{N}),\\
C_g=\frac{D_\infty}{2d_\infty(p+1)}+\frac{c_0D_0}{2p(p+1)(p^3-1)}+\frac{s}{2p(p+1)^2}+\frac{s'(p-2)}{2p^4(p+1)}.
\end{gather*}
Theorem~\ref{crit:thm:5} gives the $p$-rank for every $\Phi$ by the Deuring--Shafarevich formula applied through the Galois closure,
\[
f_N=s+2-n_S(N)+\frac{p^{N-1}-1}{\tau}\,\big(f_K+s_K-1\big),
\]
where $n_S(N)$ is the number of geometric places over $0$, $\infty$ and the critical places, $\tau$ is the degree of the Kummer curve $Y_K$ defined by $\tilde\Phi'(y)^{1/(p-1)}$, $f_K$ is its $p$-rank and $s_K$ counts its points over the branch points. For a monomial $[a]T^t$ this is
\[
 f_N=\frac{c\,(p^{M}-1)(p^{N-1-M}-1)}{p-1},\qquad M=\lfloor(N-1)/2\rfloor.
\]
Section~\ref{sec:curves} proves, for every $\Phi$, the bounds $\max(a_{N-1},L_N)\le a_N\le g_N-f_N$ for the $a$-number, with an explicit $L_N$, and for monomials with $d=1$ the bounds of Booher and Cais \cite{BooherCais2020} for each step. For monomials, asymptotically $\liminf a_N/g_N\ge2(p-1)^2/p^3$. For $d=1$,
\[
\frac{(p-1)^2(p+1)}{2p^3}\le\liminf_{N\to\infty}\frac{a_N}{g_N}\le\limsup_{N\to\infty}\frac{a_N}{g_N}\le\frac{2p-1}{3p}.
\]

\subsection{Earlier work}

\emph{Cyclic towers.} For a cyclic extension of a local field of characteristic $p$ given by a Witt vector, the upper ramification breaks are computed from the pole orders of the coordinates of a reduced representative. This goes back to Brylinski and Kato \cite{Brylinski1983,Kato1989}, with earlier work of Madden and of Kanesaka and Sekiguchi \cite{Madden1978,KanesakaSekiguchi1979}. Thomas described the upper ramification groups of abelian pro-$p$ extensions through Artin--Schreier--Witt theory \cite{Thomas2005}. Elder and Keating gave the breaks in terms of the reduced coordinates \cite[Theorem~2.3]{ElderKeating2025}, and Kosters and Wan computed the conductors of $\Zp$-extensions \cite[Theorem~4.12]{KostersWanZp}. Booher and Cais studied basic $\Zp$-towers $F(y)-y=\sum[c_ix^i]$ over the projective line. Such a tower is totally ramified over $\infty$, with $n$-th lower break $d(p^{2n-1}+1)/(p+1)$ \cite[Definition~2.12, Lemma~2.13]{BooherCais2023}. These are the numbers $B_i(D_\infty)$ of Theorem~\ref{gen:thm:A}. The content of that theorem is that the nonlinear tower, which is not Galois over $\Fq(y)$, has the breaks of the cyclic model. Theorem~\ref{gen:thm:A} uses the cyclic break formula only after this identification. At $y=0$ the extension is not cyclic over the $y$-line, and the abelian conductor formula gives only the characters of the two-jet quotient. The closest work on several ramified points is that of Kramer-Miller and Upton on Galois $\Zp$-towers twisted by a tame character \cite{KramerMillerUpton}. It does not treat non-Galois towers.

\emph{Invariants of curves in towers.} Kosters and Wan studied the growth of the genus in $\Zp$-towers of function fields \cite{KostersWan2018}. The genus $g_N$ of the present towers contains a term $p^{2N-1-3M}$, so it is not of the stable form $\alpha p^{2N}+\beta p^N+\gamma$. The Newton slopes of Artin--Schreier--Witt towers were studied by Davis, Wan and Xiao \cite{DavisWanXiao2016}. The $p$-rank of a $p$-group cover is given by the Deuring--Shafarevich formula \cite[Remark~1.8.1]{Crew1984}. Booher and Cais bounded the $a$-number of a $\Z/p$-cover by local terms at the branch points \cite[Theorems~1.1 and~6.26]{BooherCais2020}, and conjectured the asymptotics of $a$-numbers in $\Zp$-towers \cite{BooherCais2023}. Booher, Cais, Kramer-Miller and Upton proved these asymptotics for one-point Galois towers \cite[Theorem~1.3]{BCKU2024}. Theorems~\ref{crit:thm:4} and~\ref{crit:thm:5} and the bounds of Section~\ref{sec:curves} apply this machinery. The new input is the ramification data of a non-Galois tower, including the critical places and the number of their places.

\emph{The Nottingham group and automorphisms of local fields.} The group of substitutions of formal power series was introduced by Jennings \cite{Jennings1954}. Camina studied its subgroups \cite{Camina1997} and surveyed the group \cite{Camina2000}, and Klopsch studied its automorphisms \cite{Klopsch2000}. Fesenko realized $\Nott(\Fp)$ as the Galois group of arithmetically profinite extensions of local fields \cite{Fesenko1999}. This realization is abstract. It gives no explicit tower and no coefficients in $\Zp$. The ramification of automorphisms of $k((t))$ was studied by Sen \cite{Sen1969}, Keating \cite{Keating1992} and Laubie and Sa\"ine \cite{LaubieSaine1997,LaubieSaine1998}. Sen compared the upper filtration of a $p$-adic Lie extension with its Lie filtration \cite{Sen1972}. Wintenberger proved that every wild automorphism of $k((t))$ comes from a totally ramified $\Zp$-extension \cite{Wintenberger2004}. The field of norms sees the automorphism group of $k((t))$ over its residue field, so it produces subgroups of $\Nott(\Fq)$ \cite[Theorem~2.1]{Keating2018}. The groups of this paper lie in $\Nott(\Zp)$ acting on $p\Zp$.

\emph{Galois actions through power series.} Lubin studied the power series over $p$-adic integers that commute under composition \cite{Lubin1994}. The picture of a Galois group acting on a $p$-adic ball through integral power series that commute with such a dynamical system was developed by Laubie, Movahhedi and Salinier \cite{LMS2002}, by Berger \cite{Berger2016,Berger2017}, by Sarkis and Specter \cite{SarkisSpecter}, by Poyeton \cite{Poyeton2022} and by Debaisieux \cite{Debaisieux2026}. In that setting the groups are abelian and the fields have characteristic zero. The group $\Gamma\subseteq P_\kappa$ cut out by the Schwarzian congruence and the global closure $\cA_{T_g}\cap\cA^\kappa$ have no precedent there.

\emph{Iterated Galois groups.} The Galois groups of iterates of polynomials act on rooted trees, and the full iterated wreath product is the generic image. This was studied by Odoni \cite{Odoni1985}, Pink \cite{Pink2013a,Pink2013b}, Juul \cite{Juul2014}, Bridy and Tucker \cite{BridyTucker2017}, Bridy, Doyle, Ghioca, Hsia and Tucker \cite{BDGHT2021}, Palimar over $\Fq(t)$ \cite{Palimar2023}, and Al Batrouni and Chen \cite{AlBatrouniChen2026}. The geometric group of the present tower is a $\Zp$-analytic group of order $p^{O(N^2)}$ inside the wreath product of order $p^{(p^{N-1}-1)/(p-1)}$.

\emph{Counting orbits.} Bhargava's $p$-orderings compute the indices of rings of integer-valued polynomials \cite{Bhargava1997,Bhargava2009}. Grinberg and Petrov proved that the values of a greedy weighted $p$-ordering do not depend on the choices \cite[Corollary~5.1]{GrinbergPetrov2021}. Theorem~\ref{grp:thm:5.4} identifies the orders of the branch groups with such weighted values.

\emph{The ramification filtration.} Abrashkin described the ramification filtration of the absolute Galois group of a local field of characteristic $p$ modulo commutators of weight at least $p$, by a nilpotent Artin--Schreier theory \cite{Abrashkin1998}. Explicit forms of his theorem are in \cite{Abrashkin2014,Abrashkin2015,Abrashkin2024}, and Gundlach and Seguin determined the last jump in a class-two setting \cite[Theorem~3.21]{GundlachSeguin2025}. Through weight $p$, formula \eqref{fil:eq:0.11} is the specialization of this framework to the Lang torsor of the tower, at weight $p$ after the integrality of Lemma~\ref{fil:lem:wp}, and the work lies in identifying the datum and in computing the closed forms. Beyond class $p-1$ the literature treats special groups only, such as the groups of maximal nilpotency class studied by Imai \cite[Theorem~3.3]{Imai2025}. Recursive towers of Artin--Schreier type need not be Galois \cite{Lagemann2013}. Filtrations of cyclic-by-tame extensions \cite{ObusPries2010}, of $C_p\rtimes C_{p-1}$-extensions \cite{Seguin2026} and of nonabelian extensions of degree $p^3$ \cite{Elder2023} have been studied. None of these works treats a nonlinear Witt tower, its nonnormality thresholds or its normal closures.

\subsection{What is needed beyond the existing methods}

The tower is not Galois over $\Fq(y)$. Artin--Schreier--Witt theory and local class field theory describe abelian extensions, and they apply to the tower only after the nonlinear terms have been controlled. Three things are needed. The first is a reason why, at infinity and on each branch at zero, the nonlinear terms do not change the breaks of the cyclic model. The second is a description of the Galois closure that is fine enough to see the first nonnormal length, and the exact obstruction at every length. The third is a description of the Galois group as a whole, compatible with the ramification at every place, the critical places included.

For the first, a direct computation of the Artin--Schreier sources gives poles that depend on all coefficients of $\Phi$, and the cancellations are not visible coordinate by coordinate. For the second, the nonnormality comes from a term of the equation that the branch filtration does not see. For the third, the iterated wreath product is far too large, and the formal-group methods of the Lubin picture are abelian. At the critical places there is no linear model at all. The local tower carries a unit-root character, and its inertia group need not be the full Nottingham group.

\subsection{The new ideas}

\begin{enumerate}
\item \emph{The ghost differential.} In the K\"ahler differentials of the tower, $\sum_{a\le i}w_a^{p^{i-a}-1}\,dw_a=X^{p^i-1}\,dX$ (Lemma~\ref{gen:lem:1.2}). The whole contribution of $\Phi$ to this differential vanishes. So the differential of every Artin--Schreier source sees only $X$ and the digit poles, and the breaks at infinity depend only on $n$.
\item \emph{Linearizing the departure.} Along a branch of departure $\ell$ the departure equation is linearized by one change of coordinate. Every nonlinear term then carries a factor $p^\ell$ and a weight below the linear budget. A triangular conjugation reduces the Artin--Schreier sources to those of the additive Witt equation, which is why every branch follows a cyclic filtration.
\item \emph{The reciprocal coordinate and the Schwarzian.} In the reciprocal of the coordinate that labels the branches, which linearizes M\"obius maps, the first term of the equation that depends on the branch is the Schwarzian $f_2$ of $\tilde\Phi$ along the formal branch. A nonzero Artin--Schreier class attached to $f_2/p^\kappa$ produces a degree-$p$ field that no level of the branch contains. This gives the exact thresholds, the normal closures and the extra jump.
\item \emph{Charts and the Schwarzian congruence.} The solutions form a space isometric to $p\Zp$, and the Galois group acts by power series over $\Zp$. A Lang trivialization of the equation shows that every element acts through $\cA^\kappa$. The continuous homomorphisms $P_\kappa\to\Fp$ are computed explicitly and identified with the Artin--Schreier characters of the classes. The Frattini argument then turns the question $\Gamma=P_\kappa$ into a linear independence test in $K/\wpAS(K)$.
\item \emph{Orbits on balls and weighted $p$-orderings.} The group of a branch is the image of $\Gamma$ on a ball. Its order is the index of a lattice of integer-valued functions, and this index is computed by a greedy weighted $p$-ordering. The same count on all of $p\Zp/p^N$ gives the order of the global group.
\item \emph{The unit-root character and the universal formula.} At a critical place the linear coefficient of the equation along the formal branch has a unit root, and its Galois character is computed by the reduced Witt vectors of Schmid's formula. Generators of every upper ramification group are written as universal sums over trees of products of the coefficients of one series at the place. The proof uses evaluations of a shuffle algebra and Witt vectors over Hahn fields, and it identifies the perturbed and the unperturbed fields with one normal field.
\item \emph{Transported logarithmic differentials and depth scaling.} The upper filtration at zero is computed from the logarithmic differential of the cocycle of the Lang torsor, transported through the levels of the tower. Its residues give the columns of \eqref{fil:eq:0.11}. Above weight $p$, the substitution $u\mapsto u(1+Tu^r)$ inside Teichm\"uller brackets and a twisted factorization of the jets identify every jump with a residue of a constant factor. The binomial congruence $(1+Y)^p-1\equiv pY$ at large depth then gives the scaling law.
\item \emph{Deuring--Shafarevich through the closure.} The steps of $C_N$ are not Galois, but after adjoining $\Phibar'(y^p)^{-1/(p-1)}$ the Galois closure has a normal Sylow $p$-subgroup with cyclic quotient. The composition factors of the permutation module are Kummer sheaves, and a tame element of the closure has exactly one fixed point on the solutions at every length. This gives the $p$-rank for every $\Phi$.
\end{enumerate}

\subsection{Organization and notation}

Section~\ref{sec:setting} fixes the setting, the Witt vector conventions and the invariants, and proves the lemmas used throughout. Section~\ref{sec:infinity-zero} proves the theorems on infinity and on zero. Section~\ref{sec:thresholds} proves the nonnormality thresholds, the normal closures and the sharpness of the hypotheses. Section~\ref{sec:critical} treats the critical places and states the universal formula. Section~\ref{sec:charts} introduces the charts and proves the criterion for the local group, with the counterexamples. Section~\ref{sec:global} treats the global closure, the constants, the orders of the branch groups and the size of the global group. Section~\ref{sec:filtration} computes the upper ramification filtration at zero. Section~\ref{sec:curves} proves the formulas for the genus and the $p$-rank and the bounds for the $a$-number. Section~\ref{sec:open} lists open questions. Appendix~\ref{sec:coefficients} proves the universal formula.

Throughout, $p$ is an odd prime, $q=p^f$, and $W(A)$ is the ring of Witt vectors of an $\Fp$-algebra $A$, with Frobenius $\sigma$, Verschiebung $V$ and Teichm\"uller lift $[\cdot]$. For a Witt vector we use both its ordinary coordinates $w_i$ and its digits $x_i$, with $w_i=x_i^{p^i}$ over a perfect ring. We write $\wpAS(x)=x^p-x$. Valuations of local fields are normalized on the field named, and breaks are given in the normalization of the base field unless stated otherwise. Upper and lower numbering, the Herbrand functions $\varphi$ and $\psi$ and different exponents follow the standard conventions. A \emph{break} of a cyclic extension of degree $p$ is its unique ramification jump. For $k\ge1$, $\Nott_{(k)}(A)=z+z^{k+1}A[[z]]$. Logarithms $\log_p$ are to base $p$. The notation of Section~\ref{sec:setting} is used throughout the paper, and a section that uses a letter in another sense says so at its start.
\section{The towers and their invariants}\label{sec:setting}

This section fixes the setting used in the whole paper. It defines the tower
of fields $k_N$, the solution sets on which the Galois groups act, and the
numerical invariants $c,d,D$ that govern the ramification. It then recalls the
Herbrand functions of nonnormal extensions, in the form needed for towers that
are not Galois. It proves four preliminary lemmas valid for every $\Phi$: the
coordinate equation, the ghost differential, unramifiedness away from the
critical places, and a detection criterion for Artin--Schreier steps. The last
subsection defines the Schwarzian invariants $\kappa,\varepsilon,k_i$, the
Artin--Schreier classes and the independence criteria (I) and (I$_g$) that
govern the Galois groups in Sections~\ref{sec:critical}--\ref{sec:curves}.

\subsection{Witt vectors and the tower}\label{gen:sec:0}

Let $p$ be an odd prime and $q=p^f$. For a perfect $\Fq$-algebra $A$ let
$W(A)$ be the ring of $p$-typical Witt vectors, $\sigma$ its Frobenius, $\cV$
its Verschiebung, and $[x]$ the Teichm\"uller lift of $x\in A$. We write
$w_0,w_1,\dots$ for the ordinary Witt coordinates, so that
$x=(w_0(x),w_1(x),\dots)$, and $x_0,x_1,\dots$ for the Teichm\"uller digits, so
that $x=\sum_k p^k[x_k]$. In characteristic $p$ one has $w_k(x)=x_k^{p^k}$,
$p=\cV\sigma=\sigma\cV$, and $\cV^m(x)$ has coordinates
$(0,\dots,0,w_0(x),w_1(x),\dots)$ with $m$ leading zeros. For a ring $A$ of
characteristic $p$ that is not perfect, $W(A)$ is a subring of $W$ of its
perfection. Fix a finite set $S\subset\Z_{\ge0}$ and coefficients
$a_j\in\Fq^\times$, and put
\begin{gather*}
 \Phi(T)=\sum_{j\in S}[a_j]\,T^j\in W(\Fq)[T],\qquad
 \Phibar(T)=\sum_{j\in S}a_jT^j\in\Fq[T],\\
 n=\max S,\qquad t=\min S .
\end{gather*}
Let $y$ be an indeterminate and put
\[
 X=y-\Phibar(y^p)\in\Fq[y].
\]
Let $\Omega$ be an algebraic closure of $\Fq(y)$.

\begin{definition}\label{gen:def:tower}
Let $\Sol$ be the set of Witt vectors $g\in W(\Omega)$ with $w_0(g)=y$ and
\begin{equation}\label{gen:eq:0.1}
 g=[X]+\Phi(\sigma g).
\end{equation}
For $N\ge1$ let $\Sol_N$ be the set of classes of elements of $\Sol$ modulo
$p^N$. For $g\in\Sol$ put $k_N=\Fq(y,w_1(g),\dots,w_{N-1}(g))$. For
$g,g'\in\Sol$ let $\dep(g,g')$ be the largest $N$ with $g\equiv g'\bmod p^N$
(and $\dep(g,g)=\infty$).
\end{definition}

Lemma~\ref{gen:lem:1.1} below shows that solutions of \eqref{gen:eq:0.1}
exist and are built coordinate by coordinate. Each new coordinate is a root of
a separable polynomial of degree $p$ over the field generated by the earlier
ones, so $[k_{N+1}:k_N]\le p$ and $|\Sol_N|=p^{N-1}$. When each of these
polynomials is irreducible (always under the hypotheses of
Theorem~\ref{gen:thm:A}), the tower $(k_N)_N$ does not depend on the chosen
solution up to isomorphism of towers. The elements of $\Sol_N$ then correspond
to the $\Fq(y)$-embeddings of $k_N$ into $\Omega$.

When $0,1\notin S$ there is a distinguished solution. Let
$G\in X\,W(\Fq)[[X]]$ be the power series with
\[
 G(X)=X+\Phi\big(G^{\sigma}(X^p)\big),
\]
where $G^\sigma$ is obtained by applying $\sigma$ to the coefficients. The
right side involves $G$ only through terms of $X$-degree at least $2p$, so the
coefficients of $G$ are determined recursively. Put $g_*=G([X])$. Since
$\sigma(G([X]))=G^\sigma([X^p])$, the vector $g_*$ satisfies
\eqref{gen:eq:0.1}. Its zeroth coordinate $\bar G(X)$ satisfies
$\bar G(X)=X+\Phibar(\bar G(X)^p)$ and $\bar G(X)\equiv X\bmod X^2$. The
element $y$ satisfies the same equation and $\Fq[[X]]=\Fq[[y]]$, because
$X/y=1-\Phibar(y^p)/y$ is a unit of $\Fq[[y]]$. By uniqueness of the solution
in $X\Fq[[X]]$, $w_0(g_*)=y$, so $g_*\in\Sol$. Its coordinates lie in
$\Fq[[y]]$.

\subsection{Numerical invariants}\label{gen:sec:0.2}

For an integer $m\ge1$ prime to $p$ put
\[
 c(m)=\gcd(p-1,m-1),\qquad d(m)=\frac{p-1}{c(m)},\qquad D(m)=\frac{pm-1}{c(m)},\qquad h(m)=\frac{m-1}{c(m)} .
\]
For $m=1$ these are $c=p-1$, $d=D=1$ and $h=0$. In general
$d(m)(m-1)=(p-1)h(m)$ and $D(m)=d(m)m+h(m)$. Then $p\nmid d(m)D(m)$ and $\gcd(d(m),D(m))=1$. Indeed
$D(m)=d(m)+p\,(m-1)/c(m)$, so $D(m)\equiv d(m)\bmod p$, and $d(m)$ divides
$p-1$. A common divisor of $d(m)$ and $D(m)$ divides $p(m-1)/c(m)$, hence
divides $(m-1)/c(m)$, which is prime to $(p-1)/c(m)$. Throughout,
\begin{equation}\label{gen:eq:Bj}
 B_j(D)=D\,\frac{p^{2j+1}+1}{p+1}\qquad(j\ge0).
\end{equation}
These numbers satisfy $B_0(D)=D$, $B_{j+1}(D)-B_j(D)=D(p-1)p^{2j+1}$, and
$B_j(D)>Dp^{2j-1}$, since $p^{2j+1}+1>p^{2j}+p^{2j-1}$ follows from
$p^2>p+1$.

At $y=\infty$ the invariants of $n$ are used, and at $y=0$ those of $t$. We
write $c_\infty=c(n)$, $d_\infty=d(n)$, $D_\infty=D(n)$ and $c=c(t)$,
$d=d(t)$, $D=D(t)$. Let $F=\Fpbar((y))$ and $K=\Fpbar((u))$ with $u^d=y$, a
tame extension of $F$ of degree $d$.

\subsection{Herbrand functions and upper orbit breaks}\label{gen:sec:orbit}

The fields $k_N$ are not Galois over $\Fq(y)$, and their completions are in
general not Galois over the completions of $\Fq(y)$. Their ramification is
described by the Herbrand function of a nonnormal extension, defined through a
Galois closure. We use the lower and upper numberings, the functions
$\varphi_{L/K}$ and $\psi_{L/K}$, and their basic properties as in Serre's
book \cite[Ch.~IV]{Serre1979}.

In this subsection all fields are complete discretely valued fields with
algebraically closed residue field of characteristic $p$. Every finite
separable extension of such fields is totally ramified, and its Galois
groups equal their inertia groups.

\begin{definition}\label{gen:def:orbit}
Let $M/K$ be a finite separable extension, $\tilde M$ a Galois closure,
$G=\Gal(\tilde M/K)$ and $H=\Gal(\tilde M/M)$. The \emph{Herbrand function} of
$M/K$ is $\varphi_{M/K}=\varphi_{\tilde M/K}\circ\psi_{\tilde M/M}$ on
$[-1,\infty)$. The \emph{upper orbit breaks} of $M/K$ are the numbers
$\varphi_{M/K}(x)$, $x\ge0$, at which the slope of $\varphi_{M/K}$ changes.
\end{definition}

A break at $\varphi_{M/K}(0)=0$ occurs exactly when $M/K$ has a nontrivial
tame part. We call it the tame break at $0$.

\begin{lemma}\label{gen:lem:orbit}
Let $M/K$, $\tilde M$, $G$, $H$ be as in Definition~\ref{gen:def:orbit}.
\begin{enumerate}
\item For $x>0$ outside the finite set of breaks, put $u=\varphi_{M/K}(x)$.
Every orbit of $G^u$ on $G/H$, the set of $K$-embeddings of $M$ into
$\tilde M$, has $[M:K]\,\varphi_{M/K}'(x)$ elements. So the upper orbit
breaks are the numbers $u>0$ at which the orbit size of $G^u$ changes,
together with $0$ when $M/K$ is not wildly ramified of $p$-power degree.
\item If $K=M_0\subset M_1\subset\cdots\subset M_r=M$ and each $M_i/M_{i-1}$
is Galois, then
$\varphi_{M/K}=\varphi_{M_1/M_0}\circ\varphi_{M_2/M_1}\circ\cdots\circ\varphi_{M_r/M_{r-1}}$.
\item If moreover each $M_i/M_{i-1}$ is cyclic of degree $p$ with break $b_i$,
and $b_1<b_2<\cdots<b_r$, then $\varphi_{M/K}$ has slope $p^{-i}$ on
$(b_i,b_{i+1})$ (with $b_0=-1$, $b_{r+1}=\infty$), and the upper orbit breaks of
$M/K$ are
\[
 u_1=b_1,\qquad u_i=u_{i-1}+\frac{b_i-b_{i-1}}{p^{i-1}}\quad(2\le i\le r).
\]
For $u_{i-1}<u\le u_i$ (with $u_0=0$) the orbits of $G^u$ on $G/H$ have
$p^{r-i+1}$ elements, and for $u>u_r$ they are points.
\item If $M/K$ is Galois, $\varphi_{M/K}$ is the Herbrand function of $M/K$
and the upper orbit breaks are the upper ramification breaks of $\Gal(M/K)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Since the residue fields are algebraically closed, $G_0=G$ and $H_0=H$.
Put $v=\psi_{\tilde M/M}(x)$. The lower numbering passes to subgroups,
$H_v=H\cap G_v$ \cite[Ch.~IV, Prop.~2]{Serre1979}. By the
chain rule and the formulas $\varphi_{\tilde M/K}'(v)=|G_v|/|G_0|$ and
$\psi_{\tilde M/M}'(x)=[H_0:H_v]$,
\[
 \varphi_{M/K}'(x)=\frac{|G_v|}{|G|}\cdot\frac{|H|}{|H\cap G_v|}
 =\frac{|G_vH/H|}{[G:H]} .
\]
By definition of the upper numbering, $G_v=G^{\varphi_{\tilde M/K}(v)}=G^u$.
The group $G^u$ is normal in $G$, so its orbit through $gH$ is $gG^uH$, with
$|G^uH/H|$ elements. Since $[G:H]=[M:K]$, this gives the orbit size. The
orbit size on $(0,\epsilon)$ is $[M:K]$ times the slope just after $0$, which
is $1$ exactly when $M/K$ has no tame part. This proves (1).

(2) Since $M_1/K$ is Galois, $\Gal(\tilde M/M_1)$ is normal in $G$, and
$\varphi_{\tilde M/K}=\varphi_{M_1/K}\circ\varphi_{\tilde M/M_1}$
\cite[Ch.~IV, Prop.~15]{Serre1979}. Applying the same rule to
$\tilde M/M_{i-1}$ and the normal subgroup $\Gal(\tilde M/M_i)$ for
$i=2,\dots,r$ gives
$\varphi_{\tilde M/K}=\varphi_{M_1/M_0}\circ\cdots\circ\varphi_{M_r/M_{r-1}}\circ\varphi_{\tilde M/M}$.
Composing on the right with $\psi_{\tilde M/M}=\varphi_{\tilde M/M}^{-1}$
gives (2).

(3) A cyclic extension of degree $p$ with break $b$ has
$\varphi(x)=x$ for $x\le b$ and $\varphi(x)=b+(x-b)/p$ for $x\ge b$. Let
$b_i<x<b_{i+1}$. For $k>i$ we have $x<b_k$, so the inner functions
$\varphi_{M_k/M_{k-1}}$, $k>i$, fix $x$. The function $\varphi_{M_i/M_{i-1}}$
sends $x$ to a number in $(b_i,\infty)$ with slope $1/p$. Each outer function
$\varphi_{M_k/M_{k-1}}$, $k<i$, receives a number larger than $b_i>b_k$ and
multiplies the slope by $1/p$. So the slope is $p^{-i}$, the breaks of
$\varphi_{M/K}$ are $b_1<\cdots<b_r$, and
$\varphi_{M/K}(b_i)=b_1+\sum_{k=2}^{i}(b_k-b_{k-1})/p^{k-1}=u_i$. The orbit
sizes follow from (1), since $[M:K]=p^r$.

(4) If $M/K$ is Galois then $\tilde M=M$ and $H=1$, so
$\varphi_{M/K}=\varphi_{\tilde M/K}$. The upper ramification breaks are the
images under $\varphi_{M/K}$ of the lower breaks, which are the points where
the slope changes.
\end{proof}

For a cyclic extension of degree $p$ the lower and upper breaks coincide. By
Lemma~\ref{gen:lem:orbit}(2) applied to a tame step followed by a tower, if
$K/F$ is tame of degree $d$ then $\varphi_{M/F}(x)=\varphi_{M/K}(x)/d$ for
$x\ge0$: the upper orbit breaks over $F$ are those over $K$ divided by $d$,
together with the tame break at $0$. If $P/F$ is Galois and contains $K$, the
same rule applies to the upper ramification breaks of $\Gal(P/F)$ and
$\Gal(P/K)$: for $x>0$ one has $\Gal(P/F)^x=\Gal(P/K)^{dx}$.

\subsection{Preliminaries valid for every $\Phi$}\label{gen:sec:1}

The four lemmas of this subsection hold without any hypothesis on $\Phi$.
The first shows that each step of the tower is an Artin--Schreier type
equation. The second computes the differential of the new coordinate and
explains why the ramification sees only $X$ and the poles of the digits.

\emph{Digit bounds.} Let $E$ be a perfect field with a valuation $v$. Say that
$x\in W(E)$ has digit bound $\beta$ if $v(x_k)\ge-\beta$ for all $k$. Sums
have digit bound the maximum of the bounds, and products the sum of the
bounds. Indeed, choose $\pi$ in an algebraic closure with $v(\pi)=\beta$.
Then $[\pi]x$ has integral digits, integral Witt vectors form a ring, and
dividing by $[\pi]$ multiplies each digit by $\pi^{-1}$.

\begin{lemma}[Coordinate equation]\label{gen:lem:1.1}
For $g\in\Sol$ and $i\ge1$,
\[
 w_i=\Phibar'(y^p)^{p^i}\,w_i^p+P_i,\qquad P_i\in\Fq[y,w_1,\dots,w_{i-1}],
\]
where $w_k=w_k(g)$ and $P_i$ is coordinate $i$ of $[X]+\Phi(\sigma g')$,
$g'=(w_0,\dots,w_{i-1},0,0,\dots)$.
\end{lemma}

\begin{proof}
Work in $W$ of a perfect closure. Write $g=\sum_kp^k[b_k]$. Then
$\sigma g=\sigma g'+p^i[b_i^p]+O(p^{i+1})$, where now
$g'=\sum_{k<i}p^k[b_k]$. For $i\ge1$,
$\Phi(Y+p^iZ)\equiv\Phi(Y)+p^i\Phi'(Y)Z\bmod p^{i+1}$, and
$\Phi'(\sigma g')\equiv[\Phibar'(b_0^p)]\bmod p$. Adding $p^i[z]$ to a Witt
vector adds $z$ to its digit $i$ modulo $p^{i+1}$, because
$[x]+[z]\equiv[x+z]\bmod p$. Hence $b_i=R_i+\Phibar'(y^p)\,b_i^p$, where $R_i$
is the digit $i$ of $[X]+\Phi(\sigma g')$. Raise this to the power $p^i$.
The element $R_i^{p^i}$ is the ordinary coordinate $i$ of
$[X]+\Phi(\sigma g')$, an integral polynomial in the ordinary coordinates
$X,w_0^p,\dots,w_{i-1}^p$ and the $a_j$.
\end{proof}

The polynomial $w-\Phibar'(y^p)^{p^i}w^p-P_i$ has derivative $1$ in $w$, so it
is separable. Each step of the tower has degree at most $p$, and solutions of
\eqref{gen:eq:0.1} exist coordinate by coordinate.

\begin{lemma}[Ghost differential]\label{gen:lem:1.2}
For $g\in\Sol$ and $i\ge0$, in the K\"ahler differentials of any separable
extension of $\Fq(y)$ containing $w_0,\dots,w_i$,
\[
 \sum_{a=0}^{i}w_a^{p^{i-a}-1}\,dw_a=X^{p^i-1}\,dX .
\]
\end{lemma}

\begin{proof}
Over $R=\Z[x,(a_j)_{j\in S},v_0,v_1,\dots]$ let $v=(v_0,v_1,\dots)$ and
$H=[x]+\sum_j[a_j]v^j$, with the Witt operations. Let $\mathcal W_i$ denote
the ghost polynomials. Then
$\mathcal W_i(H)=x^{p^i}+\sum_ja_j^{p^i}\mathcal W_i(v)^j$. Differentiate. The
left side gives $p^i\sum_kH_k^{p^{i-k}-1}dH_k$. Every term on the right is
$p^i$ times a differential: $d(x^{p^i})=p^ix^{p^i-1}dx$, and the $\Phi$-part
gives
\[
 p^i\Big(a_j^{p^i-1}\mathcal W_i(v)^jda_j
 +ja_j^{p^i}\mathcal W_i(v)^{j-1}\sum_kv_k^{p^{i-k}-1}dv_k\Big).
\]
The module $\Omega_{R/\Z}$ is free, so we may divide by $p^i$. Now specialize
$x\mapsto X$, $a_j\mapsto a_j$ and $v_k\mapsto w_k^p$. Then $da_j\mapsto0$ and
$dv_k\mapsto pw_k^{p-1}dw_k=0$. The vector $v$ maps to $\sigma g$, so $H$ maps
to $[X]+\Phi(\sigma g)=g$ by \eqref{gen:eq:0.1}, and $H_k\mapsto w_k$.
\end{proof}

The entire contribution of $\Phi$ to the differential vanishes. This is the
reason why the breaks see only $X$ and the poles of the digits.

\begin{lemma}[Unramified places]\label{gen:lem:1.3}
At a finite place $y_0$ with $\Phibar'(y_0^p)\ne0$, every $k_N/k_1$ is
unramified.
\end{lemma}

\begin{proof}
By induction all $w_k$, $k<i$, are integral at the places over $y_0$, so $P_i$
is integral. The coefficient $\Phibar'(y^p)^{p^i}$ is a unit at $y_0$. The
equation $w-\Phibar'(y^p)^{p^i}w^p=P_i$ therefore has integral roots, and its
derivative in $w$ is $1$, so it is \'etale.
\end{proof}

\begin{lemma}[Artin--Schreier detection]\label{gen:lem:1.4}
Let $M=k((\pi))$ with $k$ perfect, and let $A\in M$ with $v(A)\ge-P$. Suppose
that $dA=\pi^{-b-1}\cdot(\text{unit})\,d\pi$ with $b>P/p$. Then $b$ is prime
to $p$, and $M(z)$, $z-z^p=A$, is a totally ramified cyclic extension of
degree $p$ with break $b$ and different exponent $(p-1)(b+1)$.
\end{lemma}

\begin{proof}
Since $d(\pi^e)=e\pi^{e-1}d\pi$, the most negative exponent of $A$ prime to
$p$ is $-b$, so $p\nmid b$. Let $c\pi^{-pk}$ be the most negative term of $A$
with exponent divisible by $p$ and $pk>b$. Put $\delta=-c^{1/p}\pi^{-k}$ and
$z'=z-\delta$. Then $z'-z'^p=A-(\delta-\delta^p)$, and $\delta-\delta^p$
removes the term $c\pi^{-pk}$ and creates only the exponent
$-k\ge-P/p>-b$. Repeating this finitely many times gives $z''$ with
$z''-z''^p=A''$, where $A''=c''\pi^{-b}+(\text{higher terms})$ and $c''\ne0$.
Let $M'=M(z'')=M(z)$. If $M'\ne M$, then $pv_{M'}(z'')=v_{M'}(A'')$. With
$v_M(\pi)=1$ this gives $v(z'')=-b/p$, which is not in $\Z$. So $M'/M$ is
totally ramified of degree $p$, and $v_{M'}(z'')=-b$, $v_{M'}(\pi)=p$. The
roots are $z''+\zeta$, $\zeta\in\Fp$, so $M'/M$ is cyclic with generator
$\tau:z''\mapsto z''+1$. Choose integers $n',l$ with $pn'-lb=1$. Then $p\nmid l$
and $\Pi=\pi^{n'}z''^{l}$ is a uniformizer of $M'$. We have
$\tau\Pi-\Pi=\Pi\big((1+1/z'')^l-1\big)$, of valuation $1+b$. So the break is
$b$, and the different exponent is $\sum_{\tau'\ne1}v_{M'}(\tau'\Pi-\Pi)=(p-1)(b+1)$
\cite[Ch.~IV, Prop.~4]{Serre1979}.
\end{proof}

\begin{definition}\label{gen:def:redpole}
The \emph{reduced pole} of $\theta\in M=k((\pi))$ is the leading pole order
left after removing all pole terms with exponent divisible by $p$ by
coboundaries $\delta^p-\delta$ as in the proof of Lemma~\ref{gen:lem:1.4}. It
is $0$ if no pole is left.
\end{definition}

The reduced pole is prime to $p$ when positive. It never exceeds the raw pole
order of $\theta$, and it equals the raw pole order when the leading exponent
of $\theta$ is prime to $p$. When positive, it is the break of the
Artin--Schreier extension $M(z)/M$, $z^p-z=\theta$. When it is $0$ this
extension is unramified, hence trivial when $k$ is algebraically closed.

\subsection{The Schwarzian invariants and the Artin--Schreier classes}\label{grp:sec:0}

The Galois groups of the tower are cut out by a congruence on the Schwarzian
derivative. This subsection defines the invariants that measure it and the
Artin--Schreier classes that decide when the congruence is the only
constraint. In this subsection we assume the hypotheses of
Theorem~\ref{gen:thm:B}: $0,1\notin S$, $p\nmid t$ and $t\not\equiv1\bmod p$.

Write $\Phit=\Phi^{\sigma^{-1}}=\sum_{j\in S}[a_j^{1/p}]T^j$, obtained by
applying $\sigma^{-1}$ to the coefficients. For a power series $h$ with $h'$
invertible, the \emph{normalized Schwarzian derivative} is
\[
 \Schw(h)=\frac16\Big(\frac{h'''}{h'}-\frac32\Big(\frac{h''}{h'}\Big)^2\Big).
\]
It satisfies the cocycle rule $\Schw(f\circ g)=(\Schw f\circ g)\,g'^2+\Schw g$
and vanishes on M\"obius transformations. Let $\vartheta=T\,d/dT$.

\begin{definition}\label{grp:def:kappa}
Put
\[
 \varrho(T)=1+\frac{T\Phit''(T)}{\Phit'(T)},\qquad
 F_2(T)=T^2\,\Schw(\Phit)(T)=\sum_{k\ge0}F_{2,k}T^k .
\]
Define
\[
 \kappa=\min_kv_p(F_{2,k}),\qquad \varepsilon=v_p\Big(\frac{t^2-1}{12}\Big),\qquad
 \bar Q=\frac{F_2}{p^\kappa}\bmod p=\sum_kq_kT^k\in\Fq[[T]],
\]
$k_0=\ord_{T=0}\bar Q$, $\varpi=q_{k_0}\ne0$, and, for $i\ge\kappa$,
$k_i=\min\{k:\ v_p(F_{2,k})\le i\}$. Put $\kappa'=\kappa+v_p(6)$.
\end{definition}

So $\kappa'=\kappa$ for $p\ge5$ and $\kappa'=\kappa+1$ for $p=3$. The
notation $k_i$ is consistent: $k_\kappa$ is the order $k_0$ of $\bar Q$
(Lemma~\ref{grp:lem:F2}(3)).

\begin{lemma}\label{grp:lem:F2}
\leavevmode
\begin{enumerate}
\item $F_2\in W(\Fq)[[T]]$, $12F_2=1+2\vartheta\varrho-\varrho^2$, and
$F_{2,0}=(1-t^2)/12$. So $\varepsilon=v_p(F_{2,0})$ and $\kappa\le\varepsilon$.
\item Let $u_\Phi(T)=T^{1-t}\Phit'(T)\in W(\Fq)[T]$. Then
$F_2=M_\Phi/u_\Phi^2$ with $M_\Phi\in p^\kappa W(\Fq)[T]$, and $u_\Phi(0)$ is a
unit. So $\bar Q$ is the expansion of a rational function of $T$ whose poles
lie at zeros of $T\,\overline{\Phit'}(T)=\sum_ja_j^{1/p}jT^j$. If $p\nmid n$,
this rational function is regular at $T=\infty$.
\item $k_0=0$ if and only if $\kappa=\varepsilon$, and
$k_\kappa=k_0\ge k_{\kappa+1}\ge\cdots\ge k_\varepsilon=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Write $\Phit'=T^{t-1}u_\Phi$. Since $p\nmid t$, the constant term
$u_\Phi(0)=t[a_t^{1/p}]$ is a unit, so $u_\Phi$ is a unit of $W(\Fq)[[T]]$.
Put
\[
 \alpha_\Phi=\sum_jj(j-1)(j-2)[a_j^{1/p}]T^{j-t},\qquad
 \beta_\Phi=\sum_jj(j-1)[a_j^{1/p}]T^{j-t},
\]
so that $T^2\Phit'''=T^{t-1}\alpha_\Phi$ and $T\Phit''=T^{t-1}\beta_\Phi$.
Then $\alpha_\Phi\in6W(\Fq)[T]$ and $\beta_\Phi\in2W(\Fq)[T]$, and
\[
 F_2=\frac16\Big(\frac{\alpha_\Phi}{u_\Phi}-\frac32\frac{\beta_\Phi^2}{u_\Phi^2}\Big)
 =\frac{M_\Phi}{u_\Phi^2},\qquad M_\Phi=\frac{2\alpha_\Phi u_\Phi-3\beta_\Phi^2}{12}\in W(\Fq)[T].
\]
So $F_2\in W(\Fq)[[T]]$. With $r=\Phit''/\Phit'$ one has
$\Phit'''/\Phit'=r'+r^2$, so $6F_2=T^2r'-\frac12(Tr)^2$. Since
$\varrho=1+Tr$ and $\vartheta\varrho=Tr+T^2r'$, this is
$6F_2=\vartheta\varrho-\varrho+1-\frac12(\varrho-1)^2=\vartheta\varrho+\frac12-\frac12\varrho^2$.
At $T=0$, $\varrho(0)=t$ and $(\vartheta\varrho)(0)=0$, so
$12F_{2,0}=1-t^2$. Since $t\ge2$, $F_{2,0}\ne0$, and $\kappa\le v_p(F_{2,0})=\varepsilon$.

(2) Since $F_2\in p^\kappa W(\Fq)[[T]]$ and $u_\Phi^2$ is a unit of
$W(\Fq)[[T]]$, the polynomial $M_\Phi=F_2u_\Phi^2$ lies in $p^\kappa W(\Fq)[T]$.
Reducing $M_\Phi/p^\kappa$ and $u_\Phi$ modulo $p$ gives
$\bar Q=\overline{M_\Phi/p^\kappa}/\bar u_\Phi^2$ with $\bar u_\Phi(0)\ne0$. The
zeros of $\bar u_\Phi$ are nonzero zeros of $\overline{\Phit'}$. If $p\nmid n$,
the polynomials $u_\Phi$, $\alpha_\Phi$, $\beta_\Phi$ have degree $n-t$ and
$\bar u_\Phi$ has the same degree $n-t$, with leading coefficient
$na_n^{1/p}\ne0$. Then $\deg M_\Phi\le2(n-t)=\deg\bar u_\Phi^2$, and $\bar Q$
is regular at $\infty$.

(3) Since $\kappa$ is the minimum, $v_p(F_{2,k})\le\kappa$ holds exactly when
$q_k\ne0$, so $k_\kappa=k_0$. The sets $\{k:v_p(F_{2,k})\le i\}$ increase
with $i$, so the $k_i$ decrease. Since $v_p(F_{2,0})=\varepsilon$, $k_\varepsilon=0$,
and $k_0=0$ holds exactly when $v_p(F_{2,0})=\kappa$.
\end{proof}

Lemma~\ref{grp:lem:kappa} shows that $\kappa$ is the largest integer $k$ with
$f_2\in p^kW(\Fpbar[[y]])$ for the series $f_2$ of Section~\ref{sec:thresholds},
that is, the largest $\kappa$ allowed in condition (C1) of
Theorem~\ref{gen:thm:C}, and that $\bar Q(y)$ is the zeroth coordinate of
$f_2/p^\kappa$.

Let $E$ be a field over $\Fq(y)$ containing an element $\lambda$ with
\begin{equation}\label{grp:eq:lambda}
 \lambda^{p-1}=\frac1{\Phibar'(y^p)} ,
\end{equation}
and put $L_0=\lambda/y$. We use two such fields: the local field $E=K$, and
the function field $E_g=\Fpbar(y,\lambda)\subset\Omega$, generated over
$\Fpbar(y)$ by one root $\lambda$ of \eqref{grp:eq:lambda}. For $E=K$ the
element $\lambda$ is chosen so that $L_0$ is the zeroth coordinate of the
Witt vector $L$ of Section~\ref{gen:sec:3.1}. Then
$L_0=\alpha u^{-D}(1+O(y))$, with $\alpha$ as in Section~\ref{gen:sec:3.1}
(see the remark after \eqref{gen:eq:3.2}).

\begin{definition}\label{grp:def:classes}
Let $\bar\varrho$ be the reduction of $\varrho$ modulo $p$ and
$\bar f_1=\frac12(\bar\varrho(y)-1)$. Define the following elements of $E$:
\begin{gather*}
 a=\bar f_1L_0,\qquad
 w(x)=L_0^2\,\bar Q\big(y(1+L_0x)\big)(1+L_0x)^{-2}=\sum_{j\ge0}w_jx^j,\\
 w_j=L_0^{j+2}\,\omega_j,\qquad \omega_j=\sum_kq_k\binom{k-2}{j}y^k ,
\end{gather*}
with $w_j=0$ for $j<0$. Put
\[
 m_{\max}=\begin{cases}p^{\kappa'-1}&\kappa\ge1,\\ 1&\kappa=0,\ p=3,\\ 0&\kappa=0,\ p\ge5,\end{cases}
\]
and, for $1\le m\le m_{\max}$,
\[
 c_m=\sum_{i=1}^m\binom mi(-a^p)^{m-i}\sum_{l=0}^i(-1)^{i-l}\binom il\,w_{(p-1)l+i-3}.
\]
The \emph{classes} are $a$, $w_0$ and $c_1,\dots,c_{m_{\max}}$ when $p\ge5$,
and $a,c_1,\dots,c_{m_{\max}}$ when $p=3$. Let $P_1\in\Fq[y]$ be the
polynomial of Lemma~\ref{gen:lem:1.1} for $i=1$, the coordinate $1$ of
$[X]+\Phi([y^p])$, and put $\pi=P_1/\lambda^p\in E_g$, the \emph{level-two
class}. Write $\wpAS(x)=x^p-x$.
\end{definition}

The elements $\omega_j$ lie in $\Fq(y)$. Indeed $\omega_j=y^{j+2}R^{[j]}(y)$,
where $R=\bar Q/T^2$ is rational by Lemma~\ref{grp:lem:F2}(2) and $R^{[j]}$ is
its $j$-th Hasse derivative. The binomial expansion
$(1+L_0x)^{k-2}=\sum_j\binom{k-2}jL_0^jx^j$ gives the stated coefficients
$w_j$. One has $c_1=w_{p-3}$ for $p\ge5$ and $c_1=w_0$ for $p=3$. The number
of classes is $2+p^{\kappa'-1}$ for $\kappa\ge1$ and $p\ge5$,
$1+3^{\kappa'-1}$ for $\kappa\ge1$ and $p=3$, and $2$ for $\kappa=0$.

\begin{definition}\label{grp:def:criteria}
The criteria (I) and (I$_g$) are the following conditions.
\begin{itemize}
\item[(I)] The classes, computed with $E=K$, are $\Fp$-linearly independent
in $K/\wpAS K$.
\item[(I$_g$)] The classes and the level-two class $\pi$, computed with
$E=E_g$, are $\Fp$-linearly independent in $E_g/\wpAS E_g$.
\end{itemize}
\end{definition}

Condition (I) implies (I$_g$) (Theorem~\ref{grp:thm:4.1}).
\section{Ramification at infinity and at zero}\label{sec:infinity-zero}

This section determines the ramification of the tower at $y=\infty$ and at
$y=0$. At infinity the tower is totally ramified, and its breaks are those of
a cyclic Artin--Schreier--Witt extension, the linear model. The reason is the
ghost differential (Lemma~\ref{gen:lem:1.2}). It kills the whole contribution
of $\Phi$, so the differential of each Artin--Schreier source is a fixed
multiple of the differential of a digit of $[X]$. Its pole depends only on
$\deg X=pn$, hence only on $n$. The raw poles are controlled by a digit bound
that again uses only the top term.

Above $y=0$ the tower has many branches. One is unramified, and every other
branch departs from it at some coordinate $\ell$. The departure equation is
linearized by a suitable coordinate. Every nonlinear term then carries an
explicit factor $p^\ell$ and a weight below the linear budget, so each branch
has the same breaks as the additive Witt equation with source $f_1L$. This is
why every branch follows the filtration of a cyclic Artin--Schreier--Witt
tower.

\subsection{Statements}\label{gen:sec:AB}

\begin{theorem}[Ramification at infinity]\label{gen:thm:A}
Assume $p\nmid n$. Then for every $i\ge1$:
\begin{enumerate}
\item $[k_{i+1}:k_i]=p$, and $y=\infty$ is totally ramified in $k_{i+1}/k_1$,
with a unique place, of degree one.
\item Adjoin $\alpha\in\Fpbar$ with $\alpha^{p-1}=1/(na_n)$ and $s$ with
$s^{d_\infty}=1/y$. Put $K_\infty=\Fpbar((1/y))(s)$ and
$L_i=K_\infty(w_1,\dots,w_{i-1})$ at the place over $s=0$. Then
$L_{i+1}/L_i$ is cyclic of degree $p$ with the single break $B_i(D_\infty)$.
\item The different exponent of $k_{i+1}/k_i$ at infinity is
$c_\infty\big(B_i(D_\infty)+d_\infty\big)$.
\item The upper orbit breaks of $L_N/L_1$ are
$u_i=D_\infty(p^{i+1}-p+1)$, $1\le i<N$. These are exactly the upper breaks
of the cyclic Artin--Schreier--Witt extension of $\Fpbar((s))$ defined by the
Witt vector $(s^{-u_1},s^{-u_2},\dots)$.
\end{enumerate}
\end{theorem}

\begin{example}\label{gen:ex:A1}
The case $n=1$ is included. Then $c_\infty=p-1$, $d_\infty=D_\infty=1$, and the
breaks are $B_i(1)$: for instance $B_1(1)=7$ and $B_2(1)=61$ for $p=3$, and
$B_1(1)=21$ and $B_2(1)=521$ for $p=5$. The proof below uses $n$ only through
$pn>1$.
\end{example}

Only the top exponent $n$ enters. The coefficients of $\Phi$ enter only
through the constant $\alpha$. The numbers $B_i(D)$ are the lower breaks of
the basic $\Zp$-towers of Booher and Cais
\cite[Def.~2.12, Lemma~2.13]{BooherCais2023}, and the upper breaks of the
linear model follow from the conductor formula for Artin--Schreier--Witt
extensions \cite[Theorem~2.3]{ElderKeating2025}, \cite{Thomas2005}. The
content of Theorem~\ref{gen:thm:A} is that the nonlinear tower, which is not
Galois over $\Fq(y)$, has the breaks of this cyclic model.

At $y=0$ we use $F=\Fpbar((y))$, $K=F(u)$, $u^d=y$ and the invariants
$c,d,D$ of $t$. A \emph{branch} at $y=0$ is an element $g$ of $\Sol$, viewed
over an algebraic closure of $F$. Its prefix of length $N$ defines a place of
$\Fpbar k_N$ over $y=0$, and two prefixes define the same place exactly when
they are conjugate over $F$. We call these places \emph{geometric places}. The
completion at such a place is $F(w_0(g),\dots,w_{N-1}(g))$.

\begin{theorem}[Ramification at zero]\label{gen:thm:B}
Assume $0,1\notin S$, $p\nmid t$ and $t\not\equiv1\bmod p$. At $y=0$ the
solution $g_*$ is a branch that is unramified at every length. Every other
branch $g$ has a departure $\ell=\dep(g,g_*)\ge1$, and then:
\begin{enumerate}
\item coordinate $\ell$ of $g$ generates $K/F$, tame of index $d$, and
coordinates $\ell+1,\dots,2\ell-1$ lie in $K$;
\item for $j\ge0$, adjoining coordinate $2\ell+j$ is a totally ramified
cyclic step of degree $p$ with break $B_j(D)$;
\item for $N>\ell$ there are $c\,p^{\min(\ell,N-\ell)-1}$ geometric places of
$k_N$ with departure $\ell$, each of ramification index
$d\,p^{\max(0,N-2\ell)}$ over the $y$-line. Let $r=\max(0,N-2\ell)$ and let
$M_r$ be the completion at such a place. The positive upper orbit breaks of
$M_r/F$ are $Dp^a/d$, $0\le a<r$, and $M_r/F$ has the tame break at $0$.
\end{enumerate}
At every finite place $y_0\ne0$ with $\Phibar'(y_0^p)\ne0$ the tower is
unramified (Lemma~\ref{gen:lem:1.3}).
\end{theorem}

The completion $M_r$ contains $K$ by part (1). It is the field
$K(w_0(g),\dots,w_{2\ell+r-1}(g))$, which Section~\ref{gen:sec:3.3}
describes as $K(Y_0,\dots,Y_{r-1})$.

\subsection{Proof of Theorem~\ref{gen:thm:A}}\label{gen:sec:2}

Complete at $y=\infty$: $F_\infty=\Fpbar((1/y))$ and $K_\infty=F_\infty(s)$,
$s^d=1/y$, where in this subsection $d=d_\infty$. Valuations are normalized by
$v(s)=1$ and extended to an algebraic closure, except where the
$y$-normalization $v(1/y)=1$ is stated. Put $h=(n-1)/c_\infty$, so that
$D_\infty=dn+h=d+ph$.

\emph{Digit bound.} In the $y$-normalization every Teichm\"uller digit $b_i$
of $g$ satisfies $v(b_i)\ge-1$. Indeed $b_0=y$. Suppose the bound holds below
$i$. In $b_i=\Phibar'(y^p)b_i^p+R_i$ (proof of Lemma~\ref{gen:lem:1.1}), $R_i$
is a digit of $[X]+\sum_j[a_j](\sigma g')^j$. The vector $[X]$ has digit bound
$pn$, and $(\sigma g')^j$ has digit bound $pj\le pn$, so $R_i$ has pole at
most $pn$. Since $p\nmid n$, $\Phibar'(y^p)=na_ny^{p(n-1)}(1+O(y^{-1}))$ has
pole exactly $p(n-1)$. If $v(b_i)=-\beta<-1$, the term $\Phibar'(y^p)b_i^p$
has pole $p(n-1)+p\beta$. This exceeds $pn$ and $\beta$, so this term strictly
dominates both other terms, which is impossible. Hence $w_i=b_i^{p^i}$ has
pole at most $p^i$, and $P_i$ has pole at most $pnp^i$, in the
$y$-normalization.

\emph{Normalization.} Write $\Phibar'(y^p)=na_n\,s^{-dp(n-1)}U$ with
$U\in1+s\,\Fq[[s]]$. Note that \mbox{$dp(n-1)/(p-1)=ph$}. In $K_\infty$ choose
$\lambda=\alpha s^{ph}U^{-1/(p-1)}$. Then $\lambda^{p-1}\Phibar'(y^p)=1$ and
$v(\lambda)=ph$. The element $z_i=w_i/\lambda^{p^i}$ satisfies
\[
 z_i-z_i^p=A_i,\qquad A_i=\frac{P_i}{\lambda^{p^i}},\qquad
 \text{raw pole}(A_i)\le dpnp^i+php^i=pD_\infty p^i ,
\]
because $\Phibar'(y^p)^{p^i}\lambda^{p^{i+1}}=\lambda^{p^i}$.

\emph{Differential.} By Lemma~\ref{gen:lem:1.2}, $H_i=dw_i/dX$ satisfies
$H_i=X^{p^i-1}-\sum_{a<i}w_a^{p^{i-a}-1}H_a$. By induction its pole is exactly
$pn(p^i-1)$ in the $y$-normalization. Indeed $H_0=1$, and the subtracted terms
have pole at most $(p^i-p^a)+pn(p^a-1)$, which is smaller than $pn(p^i-1)$
because the difference is $(pn-1)(p^i-p^a)>0$. For $i\ge1$ the terms $w_i^p$
and $\lambda^{p^i}$ are $p$-th powers, so $dA_i=\lambda^{-p^i}H_i\,dX$, and
$dX=dy$. In the $s$-normalization the coefficient of $dy$ has pole exactly
$U_i'=pD_\infty p^i-dpn$.

\emph{Induction.} Suppose $L_i$ is totally ramified of degree $p^{i-1}$ over
$K_\infty$, which holds for $i=1$. Let $e_i=p^{i-1}$ and
$a_i=\ord_{L_i}(dy)$, so $a_1=-d-1$. In $L_i$ the element $A_i$ has raw pole
at most $e_ipD_\infty p^i=D_\infty p^{2i}$, and $dA_i$ has pole $b_i+1$ with
$b_i=e_iU_i'-a_i-1$. If $b_i>D_\infty p^{2i-1}$, Lemma~\ref{gen:lem:1.4} gives
a totally ramified cyclic step with break $b_i$, and
$a_{i+1}=pa_i+(p-1)(b_i+1)$. Now
$b_1=D_\infty p^2-dpn+d=D_\infty(p^2-p+1)$, because
$d(pn-1)=(p-1)D_\infty$. Since $a_{i+1}-a_i=(p-1)e_iU_i'$,
\[
 b_{i+1}-b_i=e_{i+1}U_{i+1}'-pe_iU_i'=D_\infty(p-1)p^{2i+1}.
\]
So $b_i=B_i(D_\infty)$ by \eqref{gen:eq:Bj}, and $B_i(D_\infty)>D_\infty p^{2i-1}$.
The induction closes. This proves (2).

\emph{Descent.} Embed $k_i$ in an algebraic closure of $F_\infty$, so that
$L_i$ is the compositum of $K_\infty$ with the completion of $k_i$ at the
corresponding place. The ramification index of $L_i$ over $F_\infty$ is
$dp^{i-1}$, and $L_i$ has degree at most $d$ over that completion. So the
completion has index at least $p^{i-1}$ over $F_\infty$. Since
$[k_i:k_1]\le p^{i-1}$, the place over $\infty$ is unique, of degree one and
index $p^{i-1}$, and $[k_i:k_1]=p^{i-1}$. Hence $[k_{i+1}:k_i]=p$ and the
defining polynomial of each step is irreducible. This proves (1). The field
$L_{i+1}$ is tame of index $d$ over the completion of $k_{i+1}$.
Transitivity of the different in the square formed by
$L_{i+1}\supset L_i,k_{i+1}\supset k_i$ gives
$d\delta_i+(d-1)=(p-1)(B_i+1)+p(d-1)$ for the different exponent $\delta_i$
of $k_{i+1}/k_i$. So $\delta_i=c_\infty(B_i(D_\infty)+d)$, which is (3).

\emph{Upper breaks.} The steps $L_{i+1}/L_i$ are cyclic of degree $p$ with
increasing breaks $B_1<B_2<\cdots$, where $B_i=B_i(D_\infty)$. By
Lemma~\ref{gen:lem:orbit}(3) the upper orbit breaks of $L_N/L_1$ are
$u_1=B_1$ and $u_i=u_{i-1}+(B_i-B_{i-1})/p^{i-1}$. Since
$(B_i-B_{i-1})/p^{i-1}=D_\infty(p-1)p^i$, this gives
$u_i=D_\infty(p^2-p+1)+D_\infty(p^{i+1}-p^2)=D_\infty(p^{i+1}-p+1)$. When
$L_N/L_1$ is Galois these are its upper ramification breaks
(Lemma~\ref{gen:lem:orbit}(4)). For the Witt vector $(s^{-u_1},s^{-u_2},\dots)$
the $u_i$ are prime to $p$ and $u_{i+1}>pu_i$. The conductor formula for
Artin--Schreier--Witt extensions \cite[Theorem~2.3]{ElderKeating2025} gives
the upper breaks $\max_{k\le i}p^{i-k}u_k=u_i$, the same numbers. This proves
(4) and Theorem~\ref{gen:thm:A}. \qed

\subsection{The formal branch and the departure equation}\label{gen:sec:3.1}

We now prove Theorem~\ref{gen:thm:B}, which occupies
Sections~\ref{gen:sec:3.1}--\ref{gen:sec:3.5}. Assume its hypotheses. Let
$O=\Fpbar[[y]]\subset\Fpbar[[u]]$, and put $h_0=(t-1)/c$, so that
$D=d+ph_0$. In this section and the next, $\Omega$ denotes a completed
algebraic closure of $F$. It is perfect, $W(\Omega)$ is a complete discrete
valuation ring with uniformizer $p$, and $\sigma$ is an automorphism of it.

Since $0,1\notin S$, $g_*=G([X])=[X]H([X])$ with $H(0)=1$, and
$X/y\in O^\times$. Hence $g_*=[y]\mu$ with $\mu\in W(O)^\times$,
$\mu\equiv1$ at $y=0$, and $\mu_0=1$, because the zeroth coordinate of $g_*$
is $y$. The coordinates of $g_*$ lie in $O$, so this branch is unramified. It
is the only solution with all coordinates in $O$. Indeed each coordinate
equation $w-cw^p=P$ of Lemma~\ref{gen:lem:1.1} has $c=\Phibar'(y^p)^{p^i}\in yO$,
because $t\ge2$, and it is a contraction on $O$.

Let $g\in\Sol$ be another solution and $\ell=\dep(g,g_*)\ge1$. Then
$\delta=g-g_*\in p^\ell W(\Omega)\setminus p^{\ell+1}W(\Omega)$ and
\[
 \delta=\Phi(\sigma g_*+\sigma\delta)-\Phi(\sigma g_*)=\sum_{k\ge1}c_k(\sigma\delta)^k,\qquad
 c_k=\sum_j\binom jk[a_j](\sigma g_*)^{j-k}=\sigma(\tilde c_k),
\]
with $\tilde c_k=\sum_j\binom jk[a_j^{1/p}]g_*^{j-k}$. Since
$\sigma g_*=[y^p]\sigma\mu$ and $p\nmid t$,
\begin{gather*}
 c_1=t[a_t][y^{p(t-1)}]E,\\
 E=\sum_j\frac jt\Big[\frac{a_j}{a_t}\Big][y^{p(j-t)}](\sigma\mu)^{j-1}\in W(O),\\
 E\equiv1\text{ at }y=0 .
\end{gather*}
Choose $\alpha\in\Fpbar$ with $\alpha^{p-1}=1/(ta_t)$ and put
$\lambda=\alpha u^{-ph_0}\in K$. Since $d(t-1)=(p-1)h_0$,
$[\lambda]^{p-1}=[1/(ta_t)][y]^{-p(t-1)}$. Choose $A\in W(O)^\times$ with
$A=(t/[t])\,E\,\sigma A$. Its coordinate $0$ is $A_0=E_0^{-1/(p-1)}$, a root
that is a $1$-unit. Its coordinate $k$ satisfies an equation
$A_k-E_0^{p^k}A_k^p=(\text{earlier coordinates})\in O$ with unit coefficient,
which is solvable in $O$ by Hensel's lemma since $\Fpbar$ is algebraically
closed. Then
\[
 c_1\,\sigma([\lambda]A)=t[a_t][y^{p(t-1)}]E\,[\lambda][\lambda]^{p-1}\sigma A
 =\frac t{[t]}[\lambda]E\,\sigma A=[\lambda]A .
\]

Put $\delta=p^\ell[\lambda]AV$ and
\[
 L=\frac{[\lambda]A}{g_*}=[C]\,\frac A\mu,\qquad C=\frac\lambda y=\alpha u^{-D}.
\]
Divide the departure equation by $p^\ell[\lambda]A=p^\ell c_1\sigma([\lambda]A)$.
Since $(c_k/c_1)\sigma([\lambda]A)^{k-1}=\sigma\big((\tilde c_k/\tilde c_1)([\lambda]A)^{k-1}\big)$
and $[\lambda]A=Lg_*$, this gives
\begin{equation}\label{gen:eq:3.1}
\begin{gathered}
 V=\sigma\big(\Psi(V)\big),\\
 \Psi(T)=\frac{\Phit(g_*+xT)-\Phit(g_*)}{x\,\Phit'(g_*)}
 =\sum_{k\ge1}p^{(k-1)\ell}\gamma_kL^{k-1}T^k,\qquad x=p^\ell[\lambda]A,
\end{gathered}
\end{equation}
with
\begin{equation}\label{gen:eq:3.2}
\begin{gathered}
 \gamma_k=\frac{\tilde c_kg_*^{k-1}}{\tilde c_1}=\frac{\sum_j\binom jk\rho_j}{\sum_jj\rho_j}\in W(O),\\
 \rho_j=\Big[\Big(\frac{a_j}{a_t}\Big)^{1/p}\Big][y]^{j-t}\mu^{j-t},\\
 \gamma_1=1,\quad\gamma_k(0)=\frac1t\binom tk .
\end{gathered}
\end{equation}
The denominator is $t+O([y])$, a unit. Write $U=A/\mu\in W(O)^\times$, so that
$L=[C]U$ and $L_0=CU_0=CA_0$.

The element $\lambda A_0$ satisfies $(\lambda A_0)^{p-1}=1/(ta_t\,y^{p(t-1)}E_0)=1/\Phibar'(y^p)$,
since $E_0=\Phibar'(y^p)/(ta_ty^{p(t-1)})$. So $\lambda A_0$ is an admissible
choice in \eqref{grp:eq:lambda} for $E=K$, and with this choice the element
$L_0=\lambda A_0/y$ of Section~\ref{grp:sec:0} is the zeroth coordinate of $L$.
It equals $\alpha u^{-D}A_0=\alpha u^{-D}(1+O(y))$.

Since $\Psi(T)\equiv T\bmod p^\ell$ and $V\in W(\Omega)$, we have
$V\equiv\sigma V\bmod p^\ell$. So $V\equiv\eta\bmod p^\ell$ with
$\eta\in\Zp$, and $\eta$ is a unit because $\delta\notin p^{\ell+1}W(\Omega)$.
Thus $g\equiv g_*+p^\ell[\lambda]A\eta\bmod p^{2\ell}$. The coordinates of
index less than $2\ell$ lie in $K$. Coordinate $\ell$ equals
$w_\ell(g_*)+(\lambda A_0\bar\eta)^{p^\ell}$. It generates
$F(\lambda^{p^\ell})=K$, because $w_\ell(g_*)\in O$, $A_0\in O^\times$ and
$\gcd(p^{\ell+1}h_0,d)=1$. This is Theorem~\ref{gen:thm:B}(1).

\subsection{The equation of the continuation}\label{gen:sec:3.2}

Put $W=\Psi(V)$. Then $V=\sigma W$ and $W\equiv\eta\bmod p^\ell$, and we write
$W=\eta+p^\ell Z$. The compositional inverse of $\Psi$ is
$\Psi^{-1}(W)=W\,\varphi(p^\ell LW)$. Here
$\varphi(X)=\chi(X)/X=1+\sum_{k\ge1}\varphi_kX^k$, where $\chi$ is the inverse
series of $X\sum_k\gamma_kX^{k-1}$, so that $\varphi_k\in\Z[\gamma_2,\dots,\gamma_{k+1}]$
and $\varphi_1=-\gamma_2$. From $\sigma W=\Psi^{-1}(W)$, dividing by $p^\ell$,
\begin{equation}\label{gen:eq:3.3}
 Z-\sigma Z=bL+\sum_{s\ge1}p^sH_s(L,Z),\qquad b=\gamma_2\eta^2\in W(O).
\end{equation}
The term $L^kZ^r$ coming from $\varphi_k$ has explicit order
$s=(k-1+r)\ell$ and degree $k+r\le s+1$, and the coefficients lie in $W(O)$.
The zeroth coordinate $b_0\in O$ has $b_0(0)=\bar\eta^2(t-1)/2\ne0$. This is
where the hypothesis $t\not\equiv1\bmod p$ is used. The coefficients are now
functions of $y$ rather than constants. Everything below uses only that they
are integral.

\subsection{Triangular conjugation}\label{gen:sec:3.3}

The next step removes the inverse Frobenius twists that appear when one solves
\eqref{gen:eq:3.3} order by order. In the resulting equation the nonlinear
terms lie in the image of $\cV^j$ with weight below $p^j$, which makes the
poles computable.

\begin{lemma}\label{gen:lem:3.3}
There is $Y\in W(\Omega)$ with $Z=Y+\sum_{j\ge1}p^jK_j$, each $Z_m-Y_m$ a
polynomial over $K$ in $Y_0,\dots,Y_{m-1}$, such that
\begin{equation}\label{gen:eq:3.4}
 Y-\sigma Y=bL+\sum_{j\ge1}\cV^jP_j,\qquad
 P_j\in W(O)[\sigma^aL,\sigma^aY:a\ge0],\quad \wtdeg P_j\le2p^{j-1},
\end{equation}
where $\sigma^aL$ and $\sigma^aY$ have weight $p^a$ and coefficients have
weight $0$.
\end{lemma}

\begin{proof}
The monomials in $K_j$ are products of factors $\sigma^{-a}L$, $\sigma^{-a}Y$
and coefficients $\sigma^{-a}(\gamma)$, $\gamma\in W(O)$. For a monomial let
$\beta$ be the largest inverse twist among all its factors, coefficients
included, and $w$ the sum of $p^{-a}$ over its factors $\sigma^{-a}L$,
$\sigma^{-a}Y$. We maintain $\beta\le j$ and $w\le p^{j-\beta}$.

At order $j$, an order-$j$ monomial $T$ of
$\sum_sp^sH_s(L,Y+\sum_{0<v<j}p^vK_v)$ comes from a monomial of $H_s$, with
untwisted coefficient and at most $s+1$ letters, in which letter $i$ is
replaced by a term of order $v_i$ with $\beta_i\le v_i$ and
$w_i\le p^{v_i-\beta_i}$. Here $j=s+\sum_iv_i$, and a letter kept as $L$ or
$Y$ has $v_i=\beta_i=0$ and $w_i=1$. Let $\beta=\beta_{i^*}$ be the largest
twist. For $i=i^*$, $v_i-\beta_i\le\sum_hv_h-\beta$. For $i\ne i^*$,
$v_i-\beta_i\le\sum_hv_h-v_{i^*}\le\sum_hv_h-\beta$. Hence
$w(T)\le(s+1)p^{j-s-\beta}\le\frac2p\,p^{j-\beta}$, since $s\ge1$ and $p\ge3$.
Put
\[
 K_j=-\sum_T\sum_{a=1}^{j-\beta(T)}\sigma^{-a}T .
\]
The summand $\sigma^{-a}T$ has largest twist $\beta+a\le j$ and weight
$p^{-a}w(T)\le p^{j-\beta-a}$, so it satisfies the invariants. Since
$K_j-\sigma K_j=-\sum_T(\sigma^{-(j-\beta(T))}T-T)$, the order-$j$ part of the
equation for $Y$ becomes
\[
 p^j\sum_T\sigma^{-(j-\beta(T))}T=\cV^j\Big(\sum_T\sigma^{\beta(T)}T\Big),
\]
which has nonnegative twists everywhere. Put $P_j=\sum_T\sigma^{\beta(T)}T$.
Its weight is at most $p^{\beta(T)}w(T)\le2p^{j-1}$. Also
$p^jK_j=\cV^j(\sigma^jK_j)$, and $\sigma^jK_j$ has nonnegative twists. So
coordinate $m$ of $p^jK_j$ is a polynomial in the coordinates of index at most
$m-j$ of $Y$, of $L$ and of the coefficients. The coordinates of $L$ lie in
$K$ and those of the coefficients in $O$. By the Witt addition polynomials,
$Z_m-Y_m$ is a polynomial over $K$ in $Y_0,\dots,Y_{m-1}$. This triangularity
also shows that $Y$ is determined by $Z$ coordinate by coordinate.
\end{proof}

Put $M_m=K(Y_0,\dots,Y_{m-1})$ and $Y_{<m}=(Y_0,\dots,Y_{m-1},0,0,\dots)$. In
characteristic $p$, $Y=Y_{<m}+\cV^m(Y_m,Y_{m+1},\dots)$, and
$\sigma\cV=\cV\sigma$. So coordinate $m$ of
$Y-\sigma Y-(Y_{<m}-\sigma Y_{<m})$ is $Y_m-Y_m^p$. Hence coordinate $m$ of
\eqref{gen:eq:3.4} minus $Y_{<m}-\sigma Y_{<m}$ reads
\[
 Y_m-Y_m^p=B_m,
\]
where $B_m$ is coordinate $m$ of $bL+\sum_j\cV^jP_j-(Y_{<m}-\sigma Y_{<m})$. It
is a polynomial in $Y_0,\dots,Y_{m-1}$ and the coordinates of $L$ and of the
coefficients, so $B_m\in M_m$.

The field $M_m$ is the field of the prefix of length $2\ell+m$ of $g$. Indeed
$g=g_*+p^\ell[\lambda]A\eta+p^{2\ell}[\lambda]A\,\sigma Z$. Coordinate
$2\ell+m$ of $p^{2\ell}[\lambda]A\sigma Z$ is the $p^{2\ell}$-th power of
coordinate $m$ of $[\lambda]A\sigma Z$, because $p^{2\ell}=\cV^{2\ell}\sigma^{2\ell}$.
Coordinate $m$ of a product $xy$ is $x_0^{p^m}y_m+y_0^{p^m}x_m$ plus a
polynomial in the coordinates of index less than $m$. So coordinate $2\ell+m$
of $g$ equals $(\lambda A_0)^{p^{2\ell+m}}Z_m^{p^{2\ell+1}}$ plus an element of
$M_m$. Here we use $A\in W(O)$, that the coordinates of
$g_*+p^\ell[\lambda]A\eta$ lie in $K$, and that $Z_i\in M_m$ for $i<m$. Since
$Z_m-Y_m\in M_m$ and $Y_m^{p^k}-Y_m\in M_m$ for all $k$, the claim follows by
induction on $m$.

\subsection{Poles and differentials}\label{gen:sec:3.4}

Normalize $v(u)=1$. A Witt vector has \emph{pole bound $a$ through index $m$}
if its coordinate $i$ has pole at most $ap^i$ for $i\le m$. The Witt sum and
product polynomials are homogeneous of degree $p^i$ when coordinate $k$ has
weight $p^k$. So sums take the maximum of the bounds and products add them.
The map $\sigma$ multiplies a bound by $p$, $\cV$ divides it by $p$, and
elements of $W(O)$ have bound $0$. The vector $L=[C]U$ has bound $D$.

If $Y$ has bound $D/p$ through index $m-1$, then each $\cV^jP_j$ has bound
$2D/p$ through index $m$. Indeed a factor $\sigma^aL$ has bound $Dp^a$ and a
factor $\sigma^aY$ has bound $Dp^{a-1}$, so a monomial of weight at most
$2p^{j-1}$ has bound at most $2Dp^{j-1}$, and coordinate $m$ of $\cV^jP_j$
involves $Y$ only through index $m-j$. Also $Y_{<m}-\sigma Y_{<m}$ has bound
$D$. So $\pole(B_m)\le Dp^m$, and $Y_m-Y_m^p=B_m$ gives
$\pole(Y_m)\le Dp^{m-1}$. By induction $Y$ has bound $D/p$ through every
index.

For a Witt vector $T$ with coordinates in a separable extension of $K$, put
\[
 \partial_mT=\sum_{i\le m}T_i^{p^{m-i}-1}\,dT_i .
\]

\begin{lemma}\label{gen:lem:3.4}
The map $\partial_m$ is additive and kills $\sigma(\cdot)$ and $\Zp$. It
satisfies $\partial_m(RT)=R_0^{p^m}\partial_mT+T_0^{p^m}\partial_mR$ and
$\partial_m\cV^j=\partial_{m-j}$. For $\gamma\in W(O)$, $\partial_m\gamma$ is
regular.
\end{lemma}

\begin{proof}
As in Lemma~\ref{gen:lem:1.2}, work with universal Witt vectors over a
polynomial ring over $\Z$. The ghost component
$\mathcal W_m(T)=\sum_ip^iT_i^{p^{m-i}}$ has $d\mathcal W_m(T)=p^m\partial_mT$.
The identities $\mathcal W_m(R+T)=\mathcal W_m(R)+\mathcal W_m(T)$,
$\mathcal W_m(RT)=\mathcal W_m(R)\mathcal W_m(T)$ and
$\mathcal W_m(\cV T)=p\,\mathcal W_{m-1}(T)$ give, after differentiation and
division by $p^m$, additivity, the product rule (using
$\mathcal W_m(R)\equiv R_0^{p^m}\bmod p$) and the rule for $\cV$. Then
specialize. The coordinates of $\sigma T$ are $p$-th powers, and those of an
element of $\Zp$ are constants, so their differentials vanish. The coordinates
of $\gamma\in W(O)$ lie in $O$, whose differentials are regular.
\end{proof}

By Lemma~\ref{gen:lem:3.4},
$\partial_mL=U_0^{p^m}C^{p^m-1}dC+C^{p^m}\partial_mU$. The first term has pole
exactly $Dp^m+1$, because $p\nmid D$ and $U_0$ is a unit. The second has pole
at most $Dp^m$. So $\partial_mL$ has pole exactly $Dp^m+1$. Next,
$\partial_m(bL)=b_0^{p^m}\partial_mL+L_0^{p^m}\partial_mb$ has pole exactly
$Dp^m+1$, because $b_0$ is a unit.

Apply $\partial_m$ to \eqref{gen:eq:3.4}. Since $\partial_m\sigma Y=0$,
\[
 \partial_mY=\partial_m(bL)+\sum_{j\ge1}\partial_{m-j}P_j .
\]
Assume by induction that $\partial_{m'}Y$ has pole exactly $Dp^{m'}+1$ for
$m'<m$. In a monomial of $P_j$ the twisted factors are killed, and
coefficient factors contribute regular differentials. An untwisted factor $L$
or $Y$ contributes a differential of pole at most $Dp^{m-j}+1$, multiplied by
the $p^{m-j}$-th powers of the zeroth coordinates of the other factors, whose
poles add up to at most $D(\wtdeg-1)$. So $\partial_{m-j}P_j$ has pole at most
$2Dp^{m-1}+1<Dp^m+1$. Hence $\partial_mY$ has pole exactly $Dp^m+1$. Now
$\partial_mY=dY_m+\sum_{i<m}Y_i^{p^{m-i}-1}dY_i$. The term of index $i$ has
pole at most $Dp^{i-1}(p^{m-i}-1)+Dp^i+1<Dp^m+1$, since $dY_i$ has pole
$Dp^i+1$. So
\[
 \pole_{du}(dB_m)=\pole_{du}(dY_m)=Dp^m+1 .
\]

\subsection{Breaks, counts and upper orbit breaks}\label{gen:sec:3.5}

Apply Lemma~\ref{gen:lem:1.4} in $M_m$, inductively totally ramified of degree
$p^m$ over $K$, to $Y_m-Y_m^p=B_m$. The raw pole is at most $Dp^{2m}$, and
the differential pole is $(Dp^m+1)p^m-a_m$ with $a_m=\ord_{M_m}du$ and
$a_0=0$. Exactly as in Section~\ref{gen:sec:2}, this gives the break
$b_m=(Dp^m+1)p^m-a_m-1$ and $a_{m+1}=pa_m+(p-1)(b_m+1)$. So $b_0=D$ and
$b_{m+1}-b_m=D(p-1)p^{2m+1}$, that is, $b_m=B_m(D)$. The condition
$B_m(D)>Dp^{2m-1}$ of Lemma~\ref{gen:lem:1.4} holds. This is
Theorem~\ref{gen:thm:B}(2).

\emph{Counts.} For $\ell<N\le2\ell$ the prefixes of departure $\ell$ are
$g_*+p^\ell[\lambda]A\eta\bmod p^N$, $\eta\in(\Z/p^{N-\ell})^\times$. They are
all $K$-rational, and each extends to a solution because the coordinate
equations are solvable. The group $\Gal(K/F)=\mu_d$ acts by rotations
$u\mapsto\xi u$. These fix $y$, $O$ and $A$, and send $\lambda$ to
$\xi^{-ph_0}\lambda$, so they act by $\eta\mapsto[\xi^{-ph_0}]\eta$. This
action is free, because $\gcd(ph_0,d)=1$. Hence there are
$(p-1)p^{N-\ell-1}/d=cp^{N-\ell-1}$ geometric places, each of index $d$. For
$N>2\ell$ each of the $cp^{\ell-1}$ places at length $2\ell$ continues totally
ramified by part (2), with index $dp^{N-2\ell}$.

\emph{Upper orbit breaks.} The steps of $M_r/K$ are cyclic of degree $p$ with
breaks $B_0(D)<\cdots<B_{r-1}(D)$. By Lemma~\ref{gen:lem:orbit}(2),(3),
applied to the tame step $K/F$ followed by these steps,
\[
 \varphi_{M_r/F}(B_a)=\frac1d\Big(B_0+\sum_{i=1}^{a}\frac{B_i-B_{i-1}}{p^i}\Big)=\frac{Dp^a}d ,
\]
since $(B_i-B_{i-1})/p^i=D(p-1)p^{i-1}$. The tame step gives the break at
$0$. This proves Theorem~\ref{gen:thm:B}. \qed
\section{Nonnormality thresholds and normal closures}\label{sec:thresholds}

By Theorem~\ref{gen:thm:B} each branch at $y=0$ has the breaks of a cyclic
Artin--Schreier--Witt tower. This section shows that the branch fields are
nevertheless not normal from an explicit length on. It determines that length
over the tame line $K$ and over the $y$-line $F$, the first normal closures,
their Galois groups and their upper filtrations.

Nonnormality is forced by the first $T$-dependent term of the equation of the
branch in the reciprocal coordinate $R=1/W$, the coordinate that linearizes
M\"obius maps. Its coefficient is $f_2$, the Schwarzian of $\Phit$ along the
formal branch. A nonzero Artin--Schreier class of $f_2L^2$, at the first
$p$-adic order where it appears, produces a degree-$p$ field $K(v)$ of break
$b$. No level of the branch contains it, because its raw pole $2D$ lies below
every later break. For a generic first term this class is
$\frac{1-t^2}{12}C^2$, of break $2D$, independent of all other terms of $\Phi$.
When $t\equiv-1\bmod p$ the constant part vanishes to order $\varepsilon$, and
the higher terms of $\Phi$ can bring an earlier and smaller class.

Throughout this section we assume the hypotheses of Theorem~\ref{gen:thm:B}
and keep the notation of Sections~\ref{gen:sec:3.1}--\ref{gen:sec:3.5}. We fix
a branch of departure $\ell$ and its completions $M_r$, $r\ge0$. For
$f\in W(\Fpbar[[y]])$ let $v(f)$ be the largest $k$ with
$f\in p^kW(\Fpbar[[y]])$.

\subsection{The reciprocal variable}\label{gen:sec:4.1}

Let $R=1/W=a+p^\ell T$ with $a=1/\eta$. Then $T=-a^2Z/(1+p^\ell aZ)$ and
$Z=-T/(a^2+p^\ell aT)$ are inverse integral formulas. So $T$ generates the same
prefix fields $M_r$ as $Z$, hence as $Y$ (Lemma~\ref{gen:lem:3.3}): $M_r$ is
generated over $K$ by the coordinates of $T$ modulo $p^r$. From
$\sigma W=W\varphi(p^\ell LW)$ we get
\begin{equation}\label{gen:eq:4.1}
\begin{gathered}
 \sigma R=R\,f(p^\ell L/R),\qquad f=\frac1\varphi=1+\sum_{j\ge1}f_jX^j,\\
 (\sigma-1)T=\sum_{j\ge1}f_j\,p^{(j-1)\ell}L^j(a+p^\ell T)^{1-j}.
\end{gathered}
\end{equation}
The coefficients $f_j$ are polynomials in the $\gamma_k$, so
$f_j\in W(\Fpbar[[y]])$. Expanding $\chi$ to order four gives
\[
 f_1=\gamma_2,\qquad f_2=\gamma_3-\gamma_2^2,\qquad f_3=2\gamma_2^3-3\gamma_2\gamma_3+\gamma_4 .
\]
At $y=0$, with $\gamma_k(0)=\binom tk/t$,
\[
 f_1(0)=\frac{t-1}2,\qquad f_2(0)=\frac{1-t^2}{12},\qquad
 f_3(0)=\frac{t(t^2-1)}{24}=-\frac t2f_2(0).
\]

\begin{lemma}\label{grp:lem:kappa}
Let $\phi(z)=\Phit(g_*z)$. Then $\gamma_k=\phi^{(k)}(1)/(k!\,\phi'(1))$,
$f_1=(\varrho(g_*)-1)/2$, and
\[
 f_2=g_*^2\,\Schw(\Phit)(g_*)=F_2(g_*).
\]
For $G\in W(\Fq)[[T]]$ and $k\ge0$, $G(g_*)\in p^kW(\Fpbar[[y]])$ if and only
if $G\in p^kW(\Fq)[[T]]$. Hence $\kappa$ (Definition~\ref{grp:def:kappa}) is
the largest integer with $f_2\in p^\kappa W(\Fpbar[[y]])$, and the zeroth
coordinate of $f_2/p^\kappa$ is $\bar Q(y)$. The zeroth coordinate of $f_1$ is
$\bar f_1$.
\end{lemma}

\begin{proof}
Since $\phi^{(k)}(1)/k!=g_*^k\Phit^{(k)}(g_*)/k!=g_*^k\tilde c_k$, the formula
for $\gamma_k$ is \eqref{gen:eq:3.2}. Then $f_1=\gamma_2=\phi''(1)/(2\phi'(1))$
and
\[
\begin{aligned}
 f_2=\gamma_3-\gamma_2^2&=\frac16\Big(\frac{\phi'''}{\phi'}-\frac32\Big(\frac{\phi''}{\phi'}\Big)^2\Big)(1)\\
 &=\Schw(\phi)(1)=g_*^2\,\Schw(\Phit)(g_*),
\end{aligned}
\]
an identity in $W(\Fpbar[[y]])[1/p]$. This ring has no $p$-torsion, because
$\Fpbar[[y]]$ is reduced. Also $\phi''(1)/\phi'(1)=g_*\Phit''(g_*)/\Phit'(g_*)=\varrho(g_*)-1$.
The series $F_2(g_*)$ converges because $g_*\in[y]W(\Fpbar[[y]])$.

For the second claim, the zeroth coordinate is a ring homomorphism
$W(\Fpbar[[y]])\to\Fpbar[[y]]$, continuous, sending $G_k$ to its residue and
$g_*$ to $y$. If $G\notin pW(\Fq)[[T]]$, the zeroth coordinate
$\sum_k\bar G_ky^k$ of $G(g_*)$ is nonzero, so $G(g_*)\notin pW(\Fpbar[[y]])$.
In general write $G=p^jG'$ with $G'\notin pW(\Fq)[[T]]$. Since $W(\Fpbar[[y]])$
has no $p$-torsion, $p^jG'(g_*)\in p^kW$ with $j<k$ would give
$G'(g_*)\in pW$, which is excluded. This proves the equivalence. Applied to
$G=F_2/p^i$ it gives $v(f_2)=\min_kv_p(F_{2,k})=\kappa$. The zeroth coordinates
of $F_2(g_*)/p^\kappa$ and $f_1$ are $\bar Q(y)$ and $\bar f_1$.
\end{proof}

M\"obius maps have zero Schwarzian, and $T^t$ is M\"obius exactly when
$t=-1$. This is why $t\equiv-1$ is the exceptional case below.

\subsection{Statements}\label{gen:sec:C}

\begin{theorem}[Thresholds and first normal closures]\label{gen:thm:C}
Assume the hypotheses of Theorem~\ref{gen:thm:B} and fix a branch of
departure $\ell$ with completions $M_r$. Suppose that $\kappa\ge0$ satisfies
\begin{itemize}
\item[(C1)] $f_2=p^\kappa Q$ with $Q\in W(\Fpbar[[y]])$;
\item[(C2)] the reduced pole $b$ of $Q_0L_0^2\in K$ satisfies $b>0$ and
$b\ne D$, where $Q_0$ is the zeroth coordinate of $Q$;
\item[(C3)] $(j-2)\ell+v(f_j)>\kappa$ for every $j\ge3$.
\end{itemize}
Put $m=\ell+\kappa$ and $h=2\ell+\kappa$. Then:
\begin{enumerate}
\item $M_r/K$ is cyclic of degree $p^r$ for $r\le h$, and not normal for
every $r>h$. The normal closure of $M_{h+1}/K$ is $M_{h+1}(v)$, where
$v^p-v=\theta\in K$ has break $b$. It has degree $p^{h+2}$ and group
$\langle S\rangle\rtimes\langle U\rangle$ with $S^{p^{h+1}}=U^p=1$ and
$USU^{-1}=S^{1+p^h}$.
\item If $d>1$, then $M_r/F$ is Galois with group $C_{p^r}\rtimes\mu_d$ for
$r\le m$, and not normal for every $r>m$. The normal closure of $M_{m+1}/F$
has degree $p\,[M_{m+1}:F]$ and group $(C_{p^{m+1}}\times C_p)\rtimes\mu_d$.
If $d=1$ then $F=K$ and part (1) is the statement over $F$.
\item The upper ramification filtration of each of these normal closures over
$K$ has the jumps $D,Dp,\dots,Dp^{b_*}$ of the branch, where $b_*=h$
resp.\ $b_*=m$, and one extra jump at $b$. Over $F$ all positive jumps are
divided by $d$, and there is the tame jump at $0$. The two groups on either
side of the extra jump have the same orbit sizes on the embeddings of the
branch: the extra jump is invisible on orbits.
\end{enumerate}
In lengths: the branch is Galois over the $y$-line exactly through length
$3\ell+\kappa$ and first nonnormal at length $3\ell+\kappa+1$ (when $d>1$). It
is cyclic over the tame line exactly through length $4\ell+\kappa$ and first
nonnormal at length $4\ell+\kappa+1$.
\end{theorem}

Conditions (C1) and (C2) force $Q_0\ne0$, so the $\kappa$ of
Theorem~\ref{gen:thm:C} is the invariant $\kappa$ of
Definition~\ref{grp:def:kappa} (Lemma~\ref{grp:lem:kappa}), and $Q_0=\bar Q(y)$.

\begin{corollary}[Generic first term]\label{gen:cor:C1}
If $\frac{t^2-1}{12}\in\Zp^\times$, the hypotheses of
Theorem~\ref{gen:thm:C} hold for every $\Phi$ with first term $[a_t]T^t$, with
$\kappa=0$ and $b=2D$. For $p\ge5$ the condition means
$t\not\equiv\pm1\bmod p$, and for $p=3$ it means $t\equiv2,5\bmod9$. The
thresholds are $3\ell+1$ and $4\ell+1$, and the extra jump is $2D/d$ over $F$,
resp.\ $2D$ over $K$.
\end{corollary}

\begin{corollary}[Monomials and their perturbations]\label{gen:cor:C2}
If $f_j-f_j(0)\in p^{\varepsilon+1}W(\Fpbar[[y]])$ for all $j\ge2$, the
hypotheses of Theorem~\ref{gen:thm:C} hold with $\kappa=\varepsilon$ and
$b=2D$. This applies to every monomial $\Phi=[a]T^t$ with $p\nmid t$ and
$t\not\equiv1\bmod p$, of any size. The thresholds are $3\ell+\varepsilon+1$
and $4\ell+\varepsilon+1$.
\end{corollary}

\begin{corollary}[Schwarzian drop]\label{gen:cor:C3}
Let $\varepsilon\ge1$ and let $\bar f_2(y)=Q_0$ be the zeroth coordinate of
$f_2$, the rational function given in Section~\ref{gen:sec:4.4}. If $\bar f_2$
has order $e_1$ at $y=0$ with $de_1<2D$, $p\nmid2D-de_1$ and $de_1\ne D$, the
hypotheses of Theorem~\ref{gen:thm:C} hold with $\kappa=0$ and $b=2D-de_1$.
\end{corollary}

\begin{corollary}[The first term does not suffice when $\varepsilon\ge1$]\label{gen:cor:C4}
For every $t$ with $\varepsilon\ge1$ and every $a,a'\in\Fq^\times$, the
polynomial $\Phi=[a]T^t+[a']T^{t+3}$ satisfies Corollary~\ref{gen:cor:C3} with
$e_1=3$. Its thresholds are $3\ell+1$ and $4\ell+1$ and its extra jump is
$2D-3d$, whereas $[a]T^t$ has $3\ell+\varepsilon+1$, $4\ell+\varepsilon+1$ and
$2D$. Hence the thresholds and the extra jump depend only on $(p,t,\ell)$ for
all $\Phi$ with first term $[a]T^t$ if and only if
$\frac{t^2-1}{12}\in\Zp^\times$.
\end{corollary}

\subsection{The two cuts}\label{gen:sec:4.2}

Assume (C1) and (C3). Let $J$ be the right side of \eqref{gen:eq:4.1} at
$T=0$. Then
\begin{equation}\label{gen:eq:4.2}
 J\equiv f_1L+p^mQL^2/a\pmod{p^{m+1}},\qquad
 (\sigma-1)T\equiv J-p^hQL^2T/a^2\pmod{p^{h+1}}.
\end{equation}
Indeed the term $j=2$ contributes
$p^\ell f_2L^2\big(1/a-p^\ell T/a^2+O(p^{2\ell})\big)$ with $f_2=p^\kappa Q$,
and its terms in $T^2$ have order at least $3\ell+\kappa>h$. For $j\ge3$ the
constant part has order $(j-1)\ell+v(f_j)>m$ and the part involving $T$ has
order at least $j\ell+v(f_j)>h$, both by (C3). Also $J\equiv f_1L\bmod p^m$ and
$(\sigma-1)T\equiv J\bmod p^h$.

\subsection{Proof of Theorem~\ref{gen:thm:C}}\label{gen:sec:4.3}

\emph{Cyclic range.} For $r\le h$ we have $(\sigma-1)T=J$ in $W_r$, with
$J\in W_r(K)$. Two solutions differ by an element of $W_r(\Fp)=\Z/p^r$, and the
degree of $M_r/K$ is $p^r$ by Theorem~\ref{gen:thm:B}. So $M_r/K$ is cyclic.

\emph{The missing field.} Let $\theta=-Q_0L_0^2/\bar a^2$. By (C2) the
extension $K(v)$, $v^p-v=\theta$, is cyclic of degree $p$ with break $b$. It
is not contained in any $M_j$. It is not in $M_1$, since $b\ne D$. Suppose
it first appeared in $M_{j+1}$ with $j\ge1$. Then $M_{j+1}=M_j(v)$. The break
of $M_j(v)/M_j$ is at most the raw pole of $\theta$ in $M_j$, which is at most
$2Dp^j$ because $Q_0\in\Fpbar[[y]]$. But this break equals $B_j(D)>2Dp^j$, as
$p^{2j+1}+1>2(p+1)p^j$ for $j\ge1$ and $p\ge3$.

\emph{First failure over $K$.} Let $r=h+1$. For $n\in\Z/p^r$ the elements
$T+n+p^hn[v]$ solve \eqref{gen:eq:4.2}. Indeed the right side changes by
$-p^hnQL^2/a^2$, and the left side by
$p^hn([v^p]-[v])\equiv p^hn[\theta]\bmod p^{h+1}$, and the zeroth coordinate
of $-QL^2/a^2$ is $\theta$. These $p^r$ elements are distinct. The triangular
coordinate equations allow at most $p^r$ solutions modulo $p^r$, and the $p^r$
conjugates of $T$ over $K$ are solutions. So these elements are exactly the
conjugates. Taking $n=1$, two conjugates recover $v$. Hence the normal closure
is $P=M_{h+1}(v)$, of degree $p^{h+2}$ because $K(v)\not\subset M_{h+1}$. For
$r'>h$ the field $M_{r'}$ is not normal over $K$, since normality would force
$v\in M_{r'}$. Every $\gamma\in\Gal(P/K)$ sends $T$ to $T+n+p^hn[v]$ and $v$ to
$v+c$ for some $n\in\Z/p^{h+1}$ and $c\in\Fp$, and $\gamma$ is determined by
$(n,c)$. Since $|\Gal(P/K)|=p^{h+2}$, every pair occurs. Let $S$ be given by
$T\mapsto T+1+p^h[v]$, $v\mapsto v$, and $U$ by $v\mapsto v+1$, $T\mapsto T$.
Then $S^{p^{h+1}}=U^p=1$ and
$USU^{-1}(T)=T+1+p^h[v+1]\equiv T+1+p^h+p^h[v]\equiv S^{1+p^h}(T)$, using
$h\ge1$.

\emph{Over $F$, when $d>1$.} The rotations act on $L$ by $L\mapsto[s]L$ with
$s=\xi^{-D}\in\mu_d\subset\Fp^\times$, and fix every $f_j$ and $Q$, which are
functions of $y$. For $r\le m$ the equation is $(\sigma-1)T=f_1L$, and
$T\mapsto[s]T$ lifts each rotation, since $[s]\in\Zp$ is fixed by $\sigma$.
Together with the translations this gives the group $C_{p^r}\rtimes\mu_d$, of
order $[M_r:F]$. At $r=m+1\le h$ put $v'^p-v'=Q_0L_0^2/\bar a$, which defines
the same field as $v$, and $Y'=T-p^m[v']$. Then $(\sigma-1)Y'=f_1L$ modulo
$p^{m+1}$. The field $P_0=K(Y',v')=M_{m+1}(v')$ has degree $p^{m+2}$ over $K$
and group $C_{p^{m+1}}\times C_p$, acting by translations of $Y'$ and of $v'$.
The rotations lift by $Y'\mapsto[s]Y'$ and $v'\mapsto s^2v'$, so $P_0/F$ is
Galois. The lift sends $T$ to $[s]T+p^m([s^2]-[s])[v']$. For $s\ne1$ the
coefficient $[s^2]-[s]$ is a unit, so $T$ and this conjugate recover $v'$.
Thus $P_0$ is the normal closure of $M_{m+1}/F$, and $M_r/F$ is not normal for
every $r>m$.

\emph{Upper filtrations.} Let $G$ be either closure group over $K$, and let
$b_*=h$, resp.\ $b_*=m$. For $x>b$ the group $G^x$ acts trivially on $K(v)$,
since $K(v)/K$ has upper break $b$. So $G^x$ lies in $\langle S\rangle$, resp.\
in the translations of $Y'$. This subgroup acts freely on the embeddings of the
branch, so $G^x$ is determined by its orbit sizes there. By
Theorem~\ref{gen:thm:B}(3) and Lemma~\ref{gen:lem:orbit}(3), these are
$p^{b_*+1},p^{b_*},\dots$ with jumps at $D,Dp,\dots,Dp^{b_*}$. Since
$b\le2D<Dp$ there are two cases. If $b>D$:
\[
 G^x=\begin{cases}G&x\le D,\\ \langle S^p,U\rangle&D<x\le b,\\ \langle S^p\rangle&b<x\le Dp,\\
 \langle S^{p^a}\rangle&Dp^{a-1}<x\le Dp^a,\end{cases}
\]
and $G^x$ is trivial above $Dp^{b_*}$. For $D<x\le b$ the group $G^x$
contains $\langle S^p\rangle$ and maps onto $\Gal(K(v)/K)$, and its orbits have
$p^{b_*}$ elements. So $G^x\langle U\rangle=\langle S^p,U\rangle$, and an
element $S^kU^c$ of $G^x$ with $c\ne0$ has $p\mid k$, which gives
$G^x=\langle S^p,U\rangle$. The case $x\le D$ is similar, with full orbits. If
$b<D$: $G^x=G$ for $x\le b$ and $G^x=\langle S\rangle$ for $b<x\le D$, then as
before. In both cases the orbit sizes on the branch embeddings agree on the two
sides of $b$: they are $p^{b_*}$, resp.\ $p^{b_*+1}$. For $P_0$ the same
argument applies with the translations of $Y'$ in place of $\langle S\rangle$.
Over $F$, insert the tame jump at $0$ and divide the positive jumps by $d$
(Section~\ref{gen:sec:orbit}).

The statement in lengths follows because $M_r$ is the completion at length
$2\ell+r$. \qed

\subsection{Proofs of the corollaries}\label{gen:sec:4.4}

\begin{proof}[Proof of Corollary~\ref{gen:cor:C1}]
Take $\kappa=0$. Then (C1) holds with $Q=f_2$, and (C3) reads
\mbox{$(j-2)\ell+v(f_j)>0$}, which holds for $j\ge3$. The zeroth coordinate $Q_0=\bar f_2$ satisfies
$\bar f_2(0)\equiv(1-t^2)/12\not\equiv0\bmod p$. Since $L_0=\alpha u^{-D}A_0$
with $A_0$ a unit, $Q_0L_0^2$ has leading exponent $-2D$, which is prime to
$p$. So $b=2D\ne D$. For $p=3$, $v_3((t^2-1)/12)=0$ means $t^2\not\equiv1\bmod9$,
and with $t\equiv2\bmod3$ this is $t\equiv2,5\bmod9$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{gen:cor:C2}]
Here $f_2=f_2(0)+p^{\varepsilon+1}(\cdot)=p^\varepsilon Q$ with
$Q_0=\overline{f_2(0)/p^\varepsilon}\ne0$ constant, so $b=2D$. For (C3),
$v(f_j)\ge\min(v_p(f_j(0)),\varepsilon+1)$. The values $f_j(0)$ depend only on
the $\gamma_k(0)=\binom tk/t$, which are those of the monomial $T^t$. For a
monomial, $X\sum_k\gamma_kX^{k-1}=((1+X)^t-1)/t$, so $\chi(X)=(1+tX)^{1/t}-1$
and $f(X)=X/((1+tX)^{1/t}-1)$. Put $Y=(1+tX)^{1/t}-1\in X+X^2\Zp[[X]]$ and
$\tau=t+1$. Then $X=((1+Y)^t-1)/t$ and
\[
 f(X)-(1-X)=\frac{(1+Y)^{\tau}-1-\tau Y}{tY}=\frac1t\sum_{k\ge2}\binom\tau kY^{k-1},\qquad
 v_p\binom\tau k\ge v_p(\tau)-v_p(k),
\]
since $\binom\tau k=\frac\tau k\binom{\tau-1}{k-1}$. The coefficient of $X^j$
receives only the terms with $k\le j+1$. So
$v_p(f_j(0))\ge v_p(\tau)-\lfloor\log_p(j+1)\rfloor$ for $j\ge2$. Since
$t\not\equiv1$, $\varepsilon=v_p(\tau)-v_p(12)$, that is, $v_p(\tau)$ for $p\ge5$
and $v_p(\tau)-1$ for $p=3$. For $j=3$,
$v_p(f_3(0))=v_p\big(t(t^2-1)/24\big)=\varepsilon$, so
$\ell+v(f_3)\ge\ell+\varepsilon>\varepsilon$. For $j\ge4$,
$(j-2)\ell\ge j-2>\lfloor\log_p(j+1)\rfloor$, so
\mbox{$(j-2)\ell+v(f_j)>\varepsilon$}. So (C3) holds for every $\ell\ge1$ and every
$\varepsilon$. For a monomial, $f_j=f_j(0)$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{gen:cor:C3}]
Take $\kappa=0$, so (C1) and (C3) hold as in Corollary~\ref{gen:cor:C1}. By
\eqref{gen:eq:3.2} and $\mu_0=1$ the zeroth coordinates of the $\gamma_k$ are
\[
 \bar\gamma_k(y)=\frac{\sum_j\binom jkr_jy^{j-t}}{\sum_jjr_jy^{j-t}},\qquad r_j=(a_j/a_t)^{1/p},
\]
so $\bar f_2=\bar\gamma_3-\bar\gamma_2^2$ is an explicit rational function.
Since $L_0=\alpha u^{-D}A_0$ with $A_0$ a unit, $Q_0L_0^2$ has leading exponent
$-(2D-de_1)$, which is negative and prime to $p$. So $b=2D-de_1$, and $b\ne D$
by hypothesis.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{gen:cor:C4}]
Let $\varepsilon\ge1$, so $t\equiv-1\bmod p$, and $t\equiv-1\bmod9$ if $p=3$.
Put $\beta=r_{t+3}y^3$. Modulo $p$ one has $\binom t2\equiv1$,
$\binom t3\equiv-1$, $\binom{t+3}2\equiv1$, $\binom{t+3}3\equiv0$, $t\equiv-1$
and $t+3\equiv2$. For $p=3$ these follow from Lucas' theorem and $t\equiv8\bmod9$.
Hence
\[
 \bar\gamma_2=\frac{1+\beta}{-1+2\beta},\qquad \bar\gamma_3=\frac{-1}{-1+2\beta},\qquad
 \bar f_2=-\frac{\beta(4+\beta)}{(1-2\beta)^2},
\]
of order $e_1=3$, since $4\not\equiv0$. For $p=3$ this is $-\beta/(1+\beta)$.
Then $2D-3d\equiv-d\not\equiv0\bmod p$, because $D\equiv d$. Also $3d<2D$,
because $2D-3d=2ph_0-d>0$. Finally $2D-3d\ne D$, since otherwise
$ph_0=2d$, which is impossible as $p\nmid2d$. The top exponent $t+3\equiv2$ is
prime to $p$, so Theorem~\ref{gen:thm:A} also applies. The comparison with
$[a]T^t$ is Corollary~\ref{gen:cor:C2}, and the final equivalence follows
from Corollaries~\ref{gen:cor:C1} and~\ref{gen:cor:C2}.
\end{proof}

\subsection{The hypotheses are necessary}\label{gen:sec:5}

The last result of this section shows that each hypothesis of
Theorems~\ref{gen:thm:A} and~\ref{gen:thm:B} is needed. Each item drops one
hypothesis and keeps the others, and in each case a conclusion of the two
theorems fails. For $m\ge1$ prime to $p$ we use the numbers $c(m)$, $d(m)$,
$D(m)$ and $h(m)$ of Section~\ref{gen:sec:0.2}.

\begin{theorem}\label{gen:thm:D}
\leavevmode
\begin{enumerate}
\item If $p$ divides every element of $S$, then $k_N=k_1$ for all $N$: the
tower collapses.
\item \emph{($p\mid n$.)} Suppose that some exponent is prime to $p$, and let
$m=\max\{j\in S:\ p\nmid j\}$, $d=d(m)$, $h=h(m)$ and $E=dn+h$. Then for
$1\le i\le p-1$, $[k_{i+1}:k_i]=p$ and $y=\infty$ is totally ramified in
$k_{i+1}/k_1$. After adjoining $\alpha$ with $\alpha^{p-1}=1/(ma_m)$ and $s$
with $s^d=1/y$, the step $L_{i+1}/L_i$ at the place over $s=0$ is cyclic of
degree $p$ with break
\[
 b_i=B_i(E)-d(n-m)\qquad(1\le i\le p-1).
\]
In particular $(b_1,b_2)\ne(B_1(E'),B_2(E'))$ for every $E'$, so
Theorem~\ref{gen:thm:A}(2) fails for every such $\Phi$.
\item \emph{($t\equiv1\bmod p$.)} Assume $0,1\notin S$, $p\nmid t$ and
$t\equiv1\bmod p$. On every branch of departure $\ell$ the step at coordinate
$2\ell$ is unramified or has break $<D$. For $\Phi=T^4$, $p=3$ and $\ell=1$, it
is unramified.
\item \emph{($1\in S$.)} Then $y=0$ is unramified in every $k_N$.
\item \emph{($0\in S$.)} Suppose $1\notin S$ and $t:=\min(S\setminus\{0\})$
satisfies $p\nmid t$ and $t\not\equiv1\bmod p$. Let $c,d,D,K$ be as in
Theorem~\ref{gen:thm:B} for this $t$, and put $\beta=(p-1)^2/c$. There is
exactly one solution $g_*$ with all coordinates in $\Fpbar[[y]]$. Let $g$ be a
solution of departure $\ell$ from~$g_*$.
\begin{enumerate}
\item If $\ell\ge2$, coordinate $\ell$ generates $K$ over $F$, and coordinate
$\ell+1\le2\ell-1$ generates a totally ramified cyclic extension of $K$ of
degree $p$ with break $\beta$. This contradicts
Theorem~\ref{gen:thm:B}(1).
\item If $\ell=1$, put $b_1=\max(D,\beta)$. Coordinate $1$ generates $K$ over
$F$. Adjoining coordinate $2$ is a totally ramified cyclic step of degree $p$
over $K$ with break $b_1$. Adjoining coordinate $3$ is a totally ramified
cyclic step of degree $p$ over $M_1=K(\text{coordinate }2)$ with break
\[
 b_2=\psi_{M_1/K}(\beta+pb_1)=b_1+p\bigl(\beta+(p-1)b_1\bigr).
\]
Theorem~\ref{gen:thm:B}(2) predicts $B_0(D)=D$ and $B_1(D)=D(p^2-p+1)$. If
$b_1=D$, then $b_2=B_1(D)+p\beta$. If $b_1=\beta>D$, which happens exactly when
$t\le p-2$, then $b_2=\beta(p^2+1)>B_1(D)$.
\end{enumerate}
\item \emph{($p\mid t$.)} Suppose $0,1\notin S$, $p\mid t$, and some exponent is
prime to $p$. Let $t'=\min\{j\in S:\ p\nmid j\}$, assume
$t'\not\equiv1\bmod p$, and let $c,d,D,K$ be as in Theorem~\ref{gen:thm:B} for
$t'$. Let $\nu=\min\{v_p(j):\ j\in S,\ j<t'\}\ge1$,
$j_0=\min\{j\in S:\ j<t',\ v_p(j)=\nu\}$ and $\beta=d(t'-j_0)$. On every branch
of departure $\ell>\nu$, coordinate $\ell$ generates $K$ over $F$, coordinates
$\ell+1,\dots,\ell+\nu-1$ lie in $K$, and coordinate $\ell+\nu\le2\ell-1$
generates a totally ramified cyclic extension $M_1$ of $K$ of degree $p$ with
break $\beta$. This contradicts Theorem~\ref{gen:thm:B}(1) with $t$ replaced by
$t'$. The next coordinate $\ell+\nu+1\le2\ell$ is a totally ramified cyclic
step of degree $p$ over $M_1$ with break $\psi_{M_1/K}(\max(\pi_*,p\beta))$,
where $\pi_*$ is the reduced pole of the element~\eqref{gen:eq:5.5} of $K$.
\end{enumerate}
\end{theorem}

The proofs of items (5) and (6) rest on one lemma: in both cases the linear
coefficient $c_1$ of the departure equation acquires a digit with a pole, and
that digit, not the tame unit-root equation of Section~\ref{gen:sec:3.1},
determines the first ramified step after the tame one.

\begin{proof}[Proof of items \textup{(1)}, \textup{(3)}, \textup{(4)}]
(1) If $p\mid j$ for all $j\in S$, then $\Phibar'=0$, and
Lemma~\ref{gen:lem:1.1} gives $w_i=P_i\in k_i$. So $k_N=k_1$.

(3) Sections~\ref{gen:sec:3.1} and~\ref{gen:sec:3.2} hold verbatim, since they
used only $p\nmid t$. Coordinate $0$ of \eqref{gen:eq:3.3} is
$Z_0-Z_0^p=b_0L_0$ with $b_0=\bar\gamma_2\bar\eta^2$ and $\bar\gamma_2(0)=0$.
So $b_0\in y\Fpbar[[y]]$, and the raw pole of $b_0L_0$ is at most $D-d<D$. By
the computation of Section~\ref{gen:sec:3.3} at $m=0$, coordinate $2\ell$
generates $K(Z_0)$ over $K$. So the step at coordinate $2\ell$ is unramified or
has break $<D=B_0(D)$. For a monomial, $\bar\gamma_2=(t-1)/2\equiv0$
identically, so $Z_0\in\Fp$ and the step is trivial. This applies to $T^4$ at
$p=3$.

(4) If $1\in S$, then $\Phibar'(0)=a_1\ne0$, and Lemma~\ref{gen:lem:1.3}
applies at $y_0=0$.
\end{proof}

\begin{proof}[Proof of item \textup{(2)}]
We run Section~\ref{gen:sec:2} with the normalization taken from $m$ instead
of $n$. Only the digit bound changes. Normalize $v(y)=-1$ for digits and
$v(s)=1$ in $K_\infty=F_\infty(s)$, $s^d=1/y$.

\emph{Normalization and differential.} The exponents divisible by $p$ do not
occur in $\Phibar'$, so $\Phibar'(y^p)=ma_my^{p(m-1)}(1+O(y^{-1}))$ has pole
exactly $p(m-1)$. As $dp(m-1)/(p-1)=ph$, the element
$\lambda=\alpha s^{ph}U^{-1/(p-1)}$ lies in $K_\infty$ and
$\lambda^{p-1}\Phibar'(y^p)=1$, with $U$ as in Section~\ref{gen:sec:2} for $m$.
So $z_i=w_i/\lambda^{p^i}$ satisfies $z_i-z_i^p=A_i=P_i/\lambda^{p^i}$.
Lemma~\ref{gen:lem:1.2} and $dX=dy$ do not involve $m$:
$dA_i=\lambda^{-p^i}H_i\,dy$ with
$H_i=X^{p^i-1}-\sum_{a<i}w_a^{p^{i-a}-1}H_a$, and $X$ has pole exactly $pn$.

\emph{Digit bound for one coordinate.} If $b-\Phibar'(y^p)b^p=R$ and $R$ has
pole at most $\rho$, then $b$ has pole at most $\max(0,\rho/p-(m-1))$. Indeed,
if $b$ has pole $\beta'>0$, then $\Phibar'(y^p)b^p$ has pole
$p(m-1)+p\beta'>\beta'$. It is not cancelled by $b$, so
$p(m-1)+p\beta'\le\rho$.

\emph{Digit bound for $i\le p-1$.} We show by induction on $1\le i\le p-1$
that $R_i$ has pole at most $p\gamma_i$, where $\gamma_i:=i(n-m)+m$, so that
the digit $b_i$ of every solution has pole at most $i(n-m)+1$. Assume the digit
bounds below $i$, with $b_0=y$ of pole $1$. Then
$\sigma g'=\sum_{0\le s<i}p^s[b_s^p]$ for $g'=(w_0,\dots,w_{i-1},0,\dots)$, and
the multinomial expansion in the commutative ring $W$ gives
\[
 [X]+\Phi(\sigma g')=[X]+\sum_{j\in S}\ \sum_{k_0+\dots+k_{i-1}=j}\binom{j}{k_0,\dots,k_{i-1}}\,p^{S(k)}\Bigl[a_j\prod_sb_s^{pk_s}\Bigr],
\]
where $S(k)=\sum_ssk_s$.
An integer multiple $N[x]$ has all digits of pole at most the pole of $x$, and
no nonzero digit below $v_p(N)$. A digit of a sum of Witt vectors is
homogeneous of weight one in the digits of the summands, so its pole is at most
the largest pole among the digits involved. A term $(j,k)$ reaches digit $i$
only if $S(k)+v_p(\text{multinomial})\le i$, and its digits have pole at most
$p\bigl(k_0+\sum_{s\ge1}k_s(s(n-m)+1)\bigr)=p\bigl(j+S(k)(n-m)\bigr)$. If
$j\le m$, this is at most $p\gamma_i$. If $j>m$, then $p\mid j$. With
$K'=\sum_{s\ge1}k_s$, either $K'=0$, giving the term $[a_jY^j]$ of pole
$pj\le pn\le p\gamma_i$, or $1\le K'\le S(k)\le i\le p-1$. In the second case
the multinomial is $\binom j{K'}\binom{K'}{k_1,\dots}$ with
$v_p\binom j{K'}\ge v_p(j)-v_p(K')\ge1$, so $S(k)\le i-1$ and the pole is at
most $p(n+(i-1)(n-m))=p\gamma_i$. Finally $[X]$ has pole $pn\le p\gamma_i$.
This proves the claim. So $P_i=R_i^{p^i}$ has pole at most $p^{i+1}\gamma_i$,
$A_i$ has raw pole at most $p^{i+1}(d\gamma_i+h)$ in $K_\infty$, and
$w_a=b_a^{p^a}$ has pole at most $p^a(a(n-m)+1)$.

\emph{Exact differential poles.} For $i\le p-1$, $H_i$ has pole exactly
$pn(p^i-1)$. By induction the subtracted terms $w_a^{p^{i-a}-1}H_a$, $a<i$,
have pole at most $(p^i-p^a)(a(n-m)+1)+pn(p^a-1)<pn(p^i-1)$, because
$a(n-m)+1\le(p-2)n+1<pn$. In the $s$-normalization the coefficient of $dy$ in
$dA_i$ has pole exactly $U_i'=p^{i+1}h+dpn(p^i-1)$.

\emph{Breaks.} The induction of Section~\ref{gen:sec:2} applies for
$i\le p-1$: $b_1=U_1'+d$ and $b_{i+1}-b_i=p^i(U_{i+1}'-U_i')=(p-1)p^{2i+1}E$.
Using $d(m-1)=(p-1)h$,
\begin{gather*}
 b_1=p^2h+dp(p-1)n+d=(p^2-p+1)(dn+h)-d(n-m)=B_1(E)-d(n-m),\\
 b_i=B_i(E)-d(n-m).
\end{gather*}
The hypothesis of Lemma~\ref{gen:lem:1.4} at level $i$ reads
$b_i>p^{2i-1}(d\gamma_i+h)$, since the raw pole in $L_i$ is at most
$p^{2i}(d\gamma_i+h)$. At $i=1$, $b_1-pE=(p-1)^2E-d(n-m)>0$ since $E\ge dn$.
For $2\le i\le p-1$, using
$\frac{p^{2i+1}+1}{p+1}\ge p^{2i-1}\bigl(p-1+\frac1{p+1}\bigr)$ and
$\gamma_i\le(p-1)(n-m)+m$,
\begin{align*}
 b_i-p^{2i-1}(d\gamma_i+h)&\ge p^{2i-1}\Bigl((p-2)(dm+h)+\frac{E}{p+1}\Bigr)-d(n-m)\\
 &\ge\frac{p^3}{p+1}E-d(n-m)>0 .
\end{align*}
So each step $L_{i+1}/L_i$, $1\le i\le p-1$, is totally ramified cyclic of
degree $p$ with break $b_i$. The descent paragraph of
Section~\ref{gen:sec:2} gives $[k_{i+1}:k_i]=p$ and the total ramification of
$\infty$. Finally, if $(b_1,b_2)=(B_1(E'),B_2(E'))$, subtracting gives
$(p-1)p^3E'=(p-1)p^3E$, so $E'=E$ and $b_1=B_1(E)$, contradicting
$d(n-m)>0$.
\end{proof}

\begin{remark}\label{gen:rem:5.0}
The method stops at $i=p$. For $j\in S$ with $v_p(j)=1$,
$\binom jp\equiv j/p\not\equiv0\bmod p$ by Lucas' theorem, so the term with
$k_1=p$ reaches digit $p$ with pole up to $p(j+p(n-m))$, which exceeds
$p\gamma_p$ by $p(j-m)$. With this bound the margin of
Lemma~\ref{gen:lem:1.4} at level $p$ is no longer guaranteed, and the breaks
$b_i$, $i\ge p$, are not determined here. Item (2) needs only $b_1$ and
$b_2$, and $p-1\ge2$.
\end{remark}

\emph{The polar digit lemma.} Let $1\notin S$, let
$t_1=\min\{j\in S:\ p\nmid j\}\ge2$, and let $c,d,h_0,D$ and $K=F(u)$, $u^d=y$,
be as in Section~\ref{gen:sec:3.1} for $t_1$. Let $O=\Fpbar[[y]]$, and let
$g_*$ be a solution of~\eqref{gen:eq:0.1} whose coordinates lie in $O$. Its
digits lie in the perfection $O^{\rm perf}$. Put
\[
 c_k=\sum_j\binom jk[a_j](\sigma g_*)^{j-k}=\sum_{i\ge0}p^i[c_{ki}]\in W(O^{\rm perf}),\qquad \varepsilon=c_1/[c_{10}] .
\]
Here $c_{10}=\Phibar'(y^p)=t_1a_{t_1}y^{p(t_1-1)}$ times a unit power series in
$y^p$, and $\varepsilon=\sum_ip^i[c_{1i}/c_{10}]$ has digit $0$ equal to $1$.
The departure equation $\delta=\sum_{k\ge1}c_k(\sigma\delta)^k$ of
Section~\ref{gen:sec:3.1} holds for $\delta=g-g_*$, since a constant term of
$\Phi$ cancels.

\begin{lemma}[Polar digit]\label{gen:lem:5.1}
Suppose $\varepsilon=\varepsilon_1\varepsilon_2$ with
$\varepsilon_1\in W(O^{\rm perf})^\times$ and
$\varepsilon_2\equiv1+p^\nu[e]\bmod p^{\nu+1}$ for some $\nu\ge1$ and some
$e\in K$ of reduced pole $\beta>0$. Let $g$ be a solution of departure
$\ell>\nu$ from $g_*$. Then coordinate $\ell$ of $g$ generates $K$ over $F$,
coordinates $\ell+1,\dots,\ell+\nu-1$ lie in $K$, and coordinate $\ell+\nu$
generates over $K$ the field $K(\vartheta)$, $\vartheta-\vartheta^p=\bar\eta e$
with $\bar\eta\in\Fp^\times$. This is a totally ramified cyclic extension of
degree $p$ with break $\beta$.
\end{lemma}

\begin{proof}
We have $\delta\in p^\ell W(\Omega)\setminus p^{\ell+1}W(\Omega)$. For $k\ge2$,
$(\sigma\delta)^k\in p^{2\ell}W$, so $\delta\equiv c_1\sigma\delta\bmod p^{2\ell}$.
Write $\delta=p^\ell[\delta_\ell]\Theta$ with $\delta_\ell\ne0$ the digit $\ell$
of $\delta$ and $\Theta\in W(\Omega)^\times$, $\Theta_0=1$. Modulo $p^{\ell+1}$
this gives $\delta_\ell=c_{10}\delta_\ell^p$, that is,
$\delta_\ell^{p-1}=1/c_{10}$. So $\delta_\ell\in K$ with
$v_u(\delta_\ell)=-ph_0$. Then
$c_1\sigma\delta=p^\ell[c_{10}\delta_\ell^p]\varepsilon\,\sigma\Theta=p^\ell[\delta_\ell]\varepsilon\,\sigma\Theta$,
and since $W(\Omega)$ is $p$-torsion free,
\begin{equation}\label{gen:eq:5.1}
 \Theta\equiv\varepsilon\,\sigma\Theta\pmod{p^\ell}.
\end{equation}
Comparing digits $0$, $\varepsilon_1$ has digit $0$ equal to $1$. As for $A$
in Section~\ref{gen:sec:3.1}, there is $\Theta_1\in W(O^{\rm perf})^\times$
with $\Theta_1=\varepsilon_1\sigma\Theta_1$ and $\Theta_{1,0}=1$. Indeed digit
$k$ solves $x-x^p=r$ with $r$ a polynomial in earlier digits, so
$r\in\Fpbar[[y^{1/p^N}]]$ for some $N$, and a solution in that ring is a root
of $x-x^p=r(0)$ in $\Fpbar$ plus $\sum_{i\ge0}(r-r(0))^{p^i}$. Then
$\Theta_2=\Theta/\Theta_1$ satisfies
$\Theta_2\equiv\varepsilon_2\sigma\Theta_2\bmod p^\ell$. Since $\nu<\ell$ and
$\varepsilon_2\equiv1\bmod p^\nu$, $\Theta_2\bmod p^\nu$ is fixed by $\sigma$,
so it lies in $W_\nu(\Fp)^\times$. Choose $\eta\in\Zp^\times$ lifting it and
write $\Theta_2\equiv\eta+p^\nu[\vartheta]\bmod p^{\nu+1}$. As $\nu+1\le\ell$,
modulo $p^{\nu+1}$
\[
 \eta+p^\nu[\vartheta]\equiv(1+p^\nu[e])(\eta+p^\nu[\vartheta^p])\equiv\eta+p^\nu[\bar\eta e]+p^\nu[\vartheta^p],
\]
so $\vartheta-\vartheta^p=\bar\eta e$. By Definition~\ref{gen:def:redpole} and
Lemma~\ref{gen:lem:1.4}, $K(\vartheta)/K$ is totally ramified cyclic of degree
$p$ with break $\beta$.

Now $\Theta=\Theta_1\Theta_2\equiv\eta\Theta_1+p^\nu[\vartheta]\bmod p^{\nu+1}$,
because $\Theta_{1,0}=1$, and $\eta\Theta_1\in W(O^{\rm perf})$. Multiplication
by $[\delta_\ell]$ acts digitwise and multiplication by $p^\ell$ shifts
digits. So the digits $\delta_{\ell+k}=\delta_\ell\Theta_k$ of $\delta$ lie in
$K^{\rm perf}$ for $k<\nu$, and $\delta_{\ell+\nu}=\delta_\ell(\kappa+\vartheta)$
with $\kappa\in O^{\rm perf}$. Digit $i$ of $g=g_*+\delta$ is the sum of the
digits $i$ of $g_*$ and $\delta$ plus a polynomial in their lower digits.
Hence the digits of $g$ below $\ell+\nu$ lie in $K^{\rm perf}$, and digit
$\ell+\nu$ is $\kappa'+\delta_\ell\vartheta$ with $\kappa'\in K^{\rm perf}$. The
coordinates $w_i$ are separable over $F$ by Lemma~\ref{gen:lem:1.1}. So
$w_i\in K$ for $i<\ell+\nu$, while
$w_{\ell+\nu}\in K^{\rm perf}(\vartheta)=K(\vartheta)^{\rm perf}$ is separable over
$K$, hence lies in $K(\vartheta)$, and not in $K$, since otherwise
$\vartheta\in K^{\rm perf}$. So $K(w_{\ell+\nu})=K(\vartheta)$. Finally
$w_\ell=w_\ell(g_*)+\delta_\ell^{p^\ell}$, and
$v_u(\delta_\ell^{p^\ell})=-p^{\ell+1}h_0$ is prime to $d$. So $F(w_\ell)\subseteq K$
has ramification index $d=[K:F]$, and $F(w_\ell)=K$.
\end{proof}

Under the hypotheses of Theorem~\ref{gen:thm:B}, $\varepsilon$ is a unit of
$W(O^{\rm perf})$ and~\eqref{gen:eq:5.1} is solved in $W(O^{\rm perf})$ up to
$\Zp^\times$. This is Theorem~\ref{gen:thm:B}(1). The two excluded cases are
the two ways in which $\varepsilon$ acquires a polar digit. A constant term
makes $g_*$ leave $[y]W(O)$, through $w_1(g_*)\sim a_0^{p-1}y$, and an exponent
below $t'$ divisible by $p$ puts a polar Teichm\"uller element
$[Y^{j-t'}]$ into $c_1$ with the factor $p^{v_p(j)}$.

\begin{proof}[Proof of item \textup{(5)}, coordinates up to $2$ for $\ell=1$]
Here $t_1=t$. The coordinate equations $w-cw^p=P$ have
$c=\Phibar'(y^p)^{p^i}\in yO$, as $1\notin S$, so they are contractions on $O$.
There is exactly one solution $g_*$ with coordinates in $O$.

\emph{The coordinates of $g_*$.} For $\kappa(\epsilon)=[\epsilon-a_0]+[a_0]$
the ghost components are $(\epsilon-a_0)^{p^k}+a_0^{p^k}$, whose linear term is
$p^ka_0^{p^k-1}\epsilon$. As $\kappa(0)=0$, only the coordinate $k$ of
$\kappa(\epsilon)$ contributes a linear term to ghost $k$, so this coordinate is
$a_0^{p^k-1}\epsilon+O(\epsilon^2)$. The vectors $[a_j](\sigma g')^j$,
$j\ge t\ge2$, have all coordinates of order at least $2p$ in $y$, and so do
the mixed terms of their sum with $\kappa$. With $\epsilon=X+a_0=y+O(y^{2p})$
this gives $P_k\equiv a_0^{p^k-1}y\bmod y^2$. Since
$w_k(g_*)=P_k+\Phibar'(y^p)^{p^k}w_k(g_*)^p$ and $\Phibar'(y^p)^{p^k}\in y^pO$,
\[
 w_k(g_*)=a_0^{p^k-1}y+O(y^2)\qquad(k\ge1).
\]

\emph{The digit $c_{11}$.} The digit $1$ of $\sigma g_*$ is $w_1(g_*)$, so
$(\sigma g_*)^{j-1}\equiv[Y^{j-1}]+p[(j-1)Y^{j-2}w_1(g_*)]\bmod p^2$ with
$Y=y^p$. Writing each integer $j=\sum_ip^i[j_i]$ in Teichm\"uller digits and
adding,
\[
 c_{11}=\sum_{j\in S,\ j\ge t}\bigl(j_1a_jY^{j-1}+j(j-1)a_jY^{j-2}w_1(g_*)\bigr)+\kappa_1,
\]
where $\kappa_1$, the carry of $\sum_j[j_0a_jY^{j-1}]$, is homogeneous of weight
one, hence of order at least $p(t-1)$. Divide by
$c_{10}=ta_tY^{t-1}(1+O(Y))$. Every term has order at least $0$ except the
term $j=t$ of the middle sum, and for $j\ge t+1$ that term has order at least
$p(j-2)+1-p(t-1)\ge1$. Hence
\[
 e:=\frac{c_{11}}{c_{10}}=(t-1)\frac{w_1(g_*)}{Y}(1+O(Y))+O(1)=(t-1)a_0^{p-1}y^{1-p}+\cdots\in F,
\]
with leading exponent $-d(p-1)$ in $u$. As $t\not\equiv1$, the coefficient is
nonzero, and $d(p-1)$ is prime to $p$. So $e$ has reduced pole
$\beta=d(p-1)=(p-1)^2/c$.

\emph{$\ell\ge2$.} Lemma~\ref{gen:lem:5.1} with $\nu=1$, $\varepsilon_1=1$ and
$\varepsilon_2=\varepsilon\equiv1+p[e]\bmod p^2$ gives (5)(a).

\emph{$\ell=1$, coordinates $1$ and $2$.} As in the proof of
Lemma~\ref{gen:lem:5.1}, $\delta_1^{p-1}=1/c_{10}$, and $w_1=w_1(g_*)+\delta_1^p$
with $v_u(\delta_1^p)=-p^2h_0$ prime to $d$. So $K=F(w_1)$. Now the quadratic
term enters at digit $2$. Modulo $p^3$,
$\sigma\delta=p[\delta_1^p]+p^2[\delta_2^p]$,
$c_1\sigma\delta\equiv p[c_{10}\delta_1^p]+p^2\bigl([c_{10}\delta_2^p]+[c_{11}\delta_1^p]\bigr)$,
$c_2(\sigma\delta)^2\equiv p^2[c_{20}\delta_1^{2p}]$, and the higher terms
vanish. Adding Teichm\"uller multiples of $p^2$ only carries into digit $3$, so
comparing digits $2$ gives
$\delta_2-c_{10}\delta_2^p=c_{11}\delta_1^p+c_{20}\delta_1^{2p}$. With
$\delta_2=\delta_1z$,
\[
 z-z^p=e+\frac{c_{20}\,\delta_1}{c_{10}^2}.
\]
Here $c_{20}=\sum_j\binom j2a_jY^{j-2}$ and $c_{10}$ are power series in
$Y=y^p$, and $\delta_1$ is the $p$-th power of an element of $K$, as $c_{10}$ is
a $p$-th power in $F$. So the second term is $w^p$ with $w\in K$,
$w=\bigl(\frac{t-1}{2ta_t}\bigr)^{1/p}y^{-t}\delta_1^{1/p}(1+O(y))$, of pole
exactly $dt+h_0=D$ in $u$, nonzero as $t\not\equiv0,1$. Thus $z'=z+w$ satisfies
$z'-z'^p=B:=e+w$, whose leading exponent is $-\max(D,\beta)$. The two poles are
distinct, since $D=\beta$ would mean $pt-1=(p-1)^2$, which is impossible, and
both are prime to $p$. As in Lemma~\ref{gen:lem:5.1}, coordinate $2$ generates
$K(z')$. So the step at coordinate $2$ has break $b_1=\max(D,\beta)$, which
exceeds $D$ exactly when $(p-1)^2>pt-1$, that is, $t\le p-2$.
\end{proof}

\begin{proof}[Proof of item \textup{(6)}, coordinates up to $\ell+\nu$]
Here $t_1=t'$, and every $j\in S$ with $j<t'$ is divisible by $p$. Since
$0,1\notin S$, Section~\ref{gen:sec:3.1} gives $g_*=[y]\mu$ with
$\mu\in W(O)^\times$ and $\mu_0=1$. Split $c_1=c_1^{\ge}+c_1^{<}$ according to
$j\ge t'$ and $j<t'$:
\begin{gather*}
 c_1^{\ge}=[Y^{t'-1}]\Lambda,\quad \Lambda=\sum_{j\ge t'}j[a_j][Y^{j-t'}](\sigma\mu)^{j-1}\in W(O)^\times,\\
 c_1^{<}=\sum_{j<t'}j[a_j][Y^{j-1}](\sigma\mu)^{j-1}\in pW .
\end{gather*}
The element $\Lambda$ is a unit because its digit $0$ is
$\Lambda_0=\sum_{j\ge t'}ja_jY^{j-t'}=t'a_{t'}+O(Y)$. So $c_{10}=Y^{t'-1}\Lambda_0$
and $\varepsilon=\varepsilon_1\varepsilon_2$ with
\begin{gather*}
 \varepsilon_1=\Lambda/[\Lambda_0]\in W(O^{\rm perf})^\times,\qquad \varepsilon_2=1+\Xi,\\
 \Xi=\frac{c_1^{<}}{[Y^{t'-1}]\Lambda}=\sum_{j<t'}j[a_j][Y^{j-t'}]\frac{(\sigma\mu)^{j-1}}{\Lambda}.
\end{gather*}
Write $j=p^\nu u_j$ for $j<t'$ in $S$. Then $p\mid u_j$ unless $v_p(j)=\nu$.
Since $(\sigma\mu)^{j-1}/\Lambda$ has digit $0$ equal to $1/\Lambda_0$,
$\Xi\equiv p^\nu[e]\bmod p^{\nu+1}$ with
\begin{gather*}
 e=\frac1{\Lambda_0}\sum_{j<t',\ v_p(j)=\nu}\bar u_ja_jy^{-p(t'-j)}=\theta^p,\\
 \theta=\Bigl(\frac{\bar u_{j_0}a_{j_0}}{t'a_{t'}}\Bigr)^{1/p}y^{-(t'-j_0)}(1+O(y))\in F,
\end{gather*}
since $\Lambda_0$ is a power series in $y^p$ and $\Fq$ is perfect. As
$\theta^p-\theta$ is a coboundary, $e$ and $\theta$ have the same reduced pole,
the pole $d(t'-j_0)=\beta$ of $\theta$ in $u$, which is prime to $p$ because
$p\nmid t'$, $p\mid j_0$ and $p\nmid d$. Lemma~\ref{gen:lem:5.1} gives the
assertions for every $\ell>\nu$, and $\ell+\nu\le2\ell-1$. For $\Phi=[2]T^5$
alone $c_1^{<}=0$, and the same computation with $\varepsilon_2=1$ puts
coordinates $\ell+1,\dots,2\ell-1$ in $K$, as Theorem~\ref{gen:thm:B}(1) says.
\end{proof}

The remaining assertions of items (5) and (6) concern the coordinate after the
first wild step. In both cases they follow from the same equation for the
second digit of $\Theta$. We use two facts on reduced poles in a field $M_1$
that is a cyclic extension of $K$ of degree $p$ with break $b$.
\begin{enumerate}
\item[(i)] For $x,x'\in M_1$, the reduced pole of $x+x'$ is at most the larger
of the two reduced poles, with equality when they differ. The reduced pole of
$x$ is at most its raw pole, and equal to it when the leading exponent is prime
to $p$. The elements $x$ and $x^p$ have the same class.
\item[(ii)] Let $x\in K$ have $K$-reduced pole $\pi$. Its $M_1$-reduced pole is
at most $\psi(\pi)$, where $\psi=\psi_{M_1/K}$, so $\psi(\pi)=\pi$ for $\pi\le b$
and $\psi(\pi)=b+p(\pi-b)$ for $\pi>b$, with equality when $\pi>b$. Indeed
$M_1(\wpAS^{-1}x)/K$ then has upper breaks $b<\pi$, its subgroup
$\Gal(M_1(\wpAS^{-1}x)/M_1)$ is $G^v$ for $b<v\le\pi$, and Herbrand's function
turns this into the lower break $\psi(\pi)$ \cite[Ch.~IV, \S3]{Serre1979}.
\end{enumerate}
Let $\sigma_1(a,b')=\bigl((a^p+b'^p-(a+b')^p)/p\bigr)^{1/p}$ be digit $1$ of
$[a]+[b']$, and recall $-[x]=[-x]$ since $p$ is odd. Its class is that of
$-\sum_{k=1}^{p-1}\frac1p\binom pka^kb'^{p-k}$.

\begin{corollary}[Second level]\label{gen:cor:5.2}
In item \textup{(5)} with $\ell=1$, let $M_1=K(\text{coordinate }2)$, of break
$b_1$, and $u_2=\beta+pb_1$. In item \textup{(6)} with $\ell>\nu$, let $M_1$ be
the field of Lemma~\textup{\ref{gen:lem:5.1}}, of break $\beta$, and
$u_2=\max(\pi_*,p\beta)$, where $\pi_*$ is the $K$-reduced pole of
\begin{equation}\label{gen:eq:5.5}
 e_1'+[\ell=\nu+1]\,w^p,
\end{equation}
with $e_1'$ the digit $\nu+1$ of $\Xi$ and $w\in K$ as in the proof below. In
both cases the next coordinate generates over $M_1$ a totally ramified cyclic
extension of degree $p$ with break $\psi_{M_1/K}(u_2)$. In item \textup{(5)}
this is $b_1+p(\beta+(p-1)b_1)$.
\end{corollary}

\begin{proof}
Write $\delta=p^\ell[\delta_\ell]\Theta$ with $\Theta_0=1$. Since
$(\sigma\delta)^k=p^{k\ell}[\delta_\ell^{pk}](\sigma\Theta)^k$, dividing the
departure equation by $p^\ell[\delta_\ell]$ gives the exact identity
\begin{equation}\label{gen:eq:5.2}
 \Theta=\sum_{k\ge1}p^{(k-1)\ell}\kappa_k(\sigma\Theta)^k,\qquad \kappa_k=c_k[\delta_\ell^{kp-1}],\qquad \kappa_1=\varepsilon .
\end{equation}
The digits of $\kappa_k$ are $c_{ki}\delta_\ell^{kp-1}=c_{ki}\delta_\ell^{k-1}/c_{10}^k$.
In both items $\kappa_2\equiv[w^p]\bmod p$ with $w^p=c_{20}\delta_\ell/c_{10}^2$,
$w\in K$ of pole exactly $D$, because $c_{20}=\sum_j\binom j2a_jY^{j-2}$ has no
terms with $p\mid j$. In each case we write $\Theta$ as a unit times
$1+p^\nu\Upsilon$, shift $\Upsilon$ by a Teichm\"uller element so that the
digit $0$ of the right side becomes the source of $M_1$, and compare digits $1$.
The new coordinate generates $M_1(\zeta)$ for the digit $\zeta=\Upsilon'_1$, as
in Lemma~\ref{gen:lem:5.1}, since the relevant digit of $g$ is $\delta_\ell$
times $\zeta$ plus elements of $M_1^{\rm perf}$. So the break is the
$M_1$-reduced pole of the right side of the equation for $\zeta$, after each
element of $M_1^{\rm perf}$ is replaced by a $p$-th power in $M_1$, which does
not change classes.

\emph{Item (5), $\ell=\nu=1$.} Write $\varepsilon=1+p[e]+p^2[e']+\cdots$ with
$e'=c_{12}/c_{10}$, $\kappa_2=[w^p]+p[\kappa_{21}]+\cdots$ with
$\kappa_{21}=c_{21}\delta_1/c_{10}^2$, and $\kappa_3\equiv[\kappa_{30}]$ with
$\kappa_{30}=c_{30}\delta_1^2/c_{10}^3$. Put $\Theta=1+p\Upsilon$, so
$\Upsilon_0=z$. Expanding~\eqref{gen:eq:5.2} modulo $p^3$ and dividing by $p$,
\[
 \Upsilon-\sigma\Upsilon\equiv[e]+[w^p]+p\bigl([e']+[\kappa_{21}]+[\kappa_{30}]+[(e+2w^p)z^p]\bigr)\pmod{p^2}.
\]
With $\Upsilon'=\Upsilon+[w]$, the term $[w^p]=\sigma[w]$ cancels, and
$z^p=z'^p-w^p$. So
$\Upsilon'-\sigma\Upsilon'\equiv[e]+[w]+p[X']$ with
$X'=e'+\kappa_{21}+\kappa_{30}+(e+2w^p)(z'^p-w^p)$. Comparing digits $0$ and
$1$, $\Upsilon'_0=z'$ and $\zeta=\Upsilon'_1$ satisfies
\begin{equation}\label{gen:eq:5.3}
 \zeta-\zeta^p=X'+\sigma_1(e,w)-\sigma_1(z',-z'^p).
\end{equation}
The digit $3$ of $g$ is $\delta_1$ times the digit $2$ of $\Theta$ plus elements
of $M_1^{\rm perf}$, and the digit $2$ of $\Theta$ is $\zeta+\sigma_1(z',-w)$.

\emph{Main term 1.} $\kappa_{21}-ew^p\in K$ has reduced pole $\beta+pD$. Indeed
$c_{21}=\sum_ja_j\bigl(\binom j2_1Y^{j-2}+\binom j2(j-2)Y^{j-3}w_1(g_*)\bigr)$ plus
the carry of $\sum_j[\binom j2_0a_jY^{j-2}]$, exactly as for $c_{11}$, where
$\binom j2_0,\binom j2_1$ are the first two Teichm\"uller digits of $\binom j2$.
Also $c_{20}=\binom t2a_tY^{t-2}U_2$ and $c_{10}=ta_tY^{t-1}U_1$ with
$U_1,U_2\in1+Y\Fpbar[[Y]]$. Relative to $w^p$, the part $j=t$ of $\kappa_{21}$ is
$(t-2)w_1(g_*)/(YU_2)$, and $e=(t-1)w_1(g_*)/(YU_1)+O(1)$. Hence
\[
 \kappa_{21}-ew^p=-a_0^{p-1}y^{1-p}w^p(1+O(y))+w^p\bigl(O(y^{2-p})+O(1)\bigr).
\]
The first term has leading exponent $-(\beta+pD)$, prime to $p$, with nonzero
coefficient. The second has raw pole at most $pD+d(p-2)<\beta+pD$.

\emph{Main term 2.} $e'$ has the class of an element of $F$ of reduced pole
$d(p^2-1)=(p+1)\beta$. Write $j-1=\sum_ip^i[m_i]$ and
$\sigma g_*=[Y]+p[w_1(g_*)]+p^2[v_2]+\cdots$ with $v_2=w_2(g_*)^{1/p}$. The
digit $2$ of $(\sigma g_*)^{j-1}$ is
$m_0Y^{j-2}v_2+m_1Y^{j-2}w_1(g_*)+\binom{j-1}2Y^{j-3}w_1(g_*)^2$, and $c_{12}$ is
the sum over $j$ of $a_j$ times the digit $2$ of $j(\sigma g_*)^{j-1}$, plus
carries. Dividing by $c_{10}$, the term $j=t$, $m_0Y^{t-2}v_2$, gives
$(t-1)v_2/(YU_1)$, whose class is that of $(t-1)^pw_2(g_*)/(Y^pU_1^p)$. Since
$w_2(g_*)=a_0^{p^2-1}y+O(y^2)$, this has leading exponent $-d(p^2-1)$ in $u$,
prime to $p$. All other contributions have smaller reduced pole. The
$v_2$-terms with $j>t$ are regular. The $w_1(g_*)$-linear terms lie in $F$ with
pole at most $p-1$ in $y$, and the $w_1(g_*)^2$-terms with pole at most
$2(p-1)$. The carries are $p$-th roots of integral polynomials in $p$-th powers
of the digits $j_0a_jY^{j-1}$ and of digits $1$. A monomial with $\alpha'$
factors of digit $0$ and $\beta'$ factors of digit $1$, $\alpha'+p\beta'=p^2$,
has pole at most $\beta'(p-1)\le p(p-1)$ in $y$. In $u$ these bounds are at
most $dp(p-1)<d(p^2-1)$.

\emph{The other terms of~\eqref{gen:eq:5.3}.} The two main terms have
$M_1$-reduced poles $\psi(\beta+pD)$ and $\psi((p+1)\beta)$ by (ii), and
$\max(\beta+pD,(p+1)\beta)=\beta+pb_1=u_2$, the two numbers being different
since $\beta\ne D$. Every other term has reduced pole less than
$\psi(u_2)=b_1+p(\beta+(p-1)b_1)$:
\begin{itemize}
\item $\kappa_{30}$ is the $p$-th power of an element of $K$ of pole at most
$2D<u_2$, since $c_{30}/c_{10}^3$ is a series in $Y$ and $\delta_1^2$ is a
$p$-th power.
\item $-2w^{2p}$ has the class of $-2^{1/p}w^2$, of pole $2D<u_2$.
\item $ez'^p=ez'-eB$, where $ez'$ has raw $M_1$-pole $p\beta+b_1<\psi(u_2)$ and
$eB\in K$ has pole at most $\beta+b_1<u_2$.
\item $2w^pz'^p$ has the class of $2^{1/p}wz'$, of raw $M_1$-pole
$pD+b_1<\psi(u_2)$.
\item $\sigma_1(e,w)$ has the class of an element of $K$ of pole at most
$\max_k(k\beta+(p-k)D)$, which is at most $\beta+(p-1)D<\beta+pD$ if
$D\ge\beta$, and at most $(p-1)\beta+D<(p+1)\beta$ if $\beta>D$.
\item $\sigma_1(z',-z'^p)$ has raw $M_1$-pole at most
$b_1(p^2-p+1)=\psi(pb_1)<\psi(u_2)$.
\end{itemize}
By (i) the right side of~\eqref{gen:eq:5.3} has $M_1$-reduced pole
$\psi(u_2)$, and Lemma~\ref{gen:lem:1.4} applies.

\emph{Item (6), $\ell>\nu$.} Here $2\ell\ge\nu+2$, so
\[
 \Theta\equiv\varepsilon\,\sigma\Theta+[\ell=\nu+1]\,p^\ell[w^p]\pmod{p^{\nu+2}} .
\]
Divide by $\Theta_1$, where $\Theta_1=\varepsilon_1\sigma\Theta_1$ and
$\Theta_{1,0}=1$: $\Theta_2\equiv\varepsilon_2\sigma\Theta_2+[\ell=\nu+1]p^\ell[w^p]\bmod p^{\nu+2}$.
The digit $0$ of $\Theta_2$ is $1$, so $\eta\equiv1\bmod p$. Write
$\Theta_2=\eta(1+p^\nu\Upsilon)$, so that $\Upsilon_0=\vartheta$. Dividing by
$\eta p^\nu$,
\[
 \Upsilon-\sigma\Upsilon\equiv\frac{\Xi}{p^\nu}(1+p^\nu\sigma\Upsilon)+[\ell=\nu+1]\,p[w^p]\pmod{p^2}.
\]
Write $\Xi/p^\nu\equiv[e]+p[e_1']\bmod p^2$, with $e_1'$ the digit $\nu+1$ of
$\Xi$. Then $(\Xi/p^\nu)p^\nu\sigma\Upsilon\equiv[\nu=1]\,p[e\vartheta^p]\bmod p^2$.
Put $\Upsilon'=\Upsilon+[\theta]$. Since $[e]=[\theta^p]=\sigma[\theta]$
cancels,
$\Upsilon'-\sigma\Upsilon'\equiv[\theta]+p\bigl[e_1'+[\nu=1]e\vartheta^p+[\ell=\nu+1]w^p\bigr]\bmod p^2$.
With $\vartheta'=\Upsilon'_0=\vartheta+\theta$, so that
$\vartheta'-\vartheta'^p=\theta$ and $v_{M_1}(\vartheta')=-\beta$, and with
$\zeta=\Upsilon'_1$,
\begin{equation}\label{gen:eq:5.4}
 \zeta-\zeta^p=e_1'+[\ell=\nu+1]\,w^p+[\nu=1]\,e\vartheta^p-\sigma_1(\vartheta',-\vartheta'^p).
\end{equation}
The digit $\nu+1$ of $\Theta=\Theta_1\eta(1+p^\nu\Upsilon)$ is $\zeta$ plus
elements of $M_1^{\rm perf}$. The terms of~\eqref{gen:eq:5.4} are as follows.
The element~\eqref{gen:eq:5.5} has the class of an element of $K$, after the
parts in $F^{\rm perf}$ are replaced by $p$-th powers. Its $M_1$-reduced pole is
at most $\psi(\pi_*)$, with equality if $\pi_*>\beta$. The term
$\sigma_1(\vartheta',-\vartheta'^p)$ has the class of
$-\sum_{k=1}^{p-1}\frac1p\binom pk\vartheta'^k(-\vartheta'^p)^{p-k}$, whose leading
term $-\vartheta'^{p^2-p+1}$, from $k=1$, has exponent $-\beta(p^2-p+1)$, prime
to $p$. The terms $k\ge2$ have smaller poles. So its reduced pole is
$\beta(p^2-p+1)=\psi(p\beta)$. For $\nu=1$, $e\vartheta^p=(\theta\vartheta)^p$ has
the class of $\theta\vartheta=\theta\vartheta'-\theta^2$, of reduced pole at most
$\max(p\beta+\beta,\psi(2\beta))=(p+1)\beta<\psi(p\beta)$. Since $\pi_*\ne p\beta$,
one being prime to $p$ or $0$ and the other divisible by $p$, and $\psi$ is
increasing, (i) gives the break $\psi(\max(\pi_*,p\beta))$.
\end{proof}

\begin{example}[$p\mid n$]\label{gen:ex:D2}
Let $p=3$ and $\Phi=[2]T^2+T^3$. Then $n=3$, $m=2$, $d=2$, $h=1$ and $E=7$.
Theorem~\ref{gen:thm:D}(2) gives the breaks
$b_1=B_1(7)-2=47$ and $b_2=B_2(7)-2=425$ at infinity, whereas every tower of
Theorem~\ref{gen:thm:A} at $p=3$ has $B_1=7D_\infty$ and $B_2=61D_\infty$.
\end{example}

\begin{example}[$0\in S$]\label{gen:ex:D5}
For $p=3$ and $\Phi=1+[2]T^2$, $c=1$, $d=2$, $D=5$ and $\beta=4$. So
$b_1=5$, $u_2=19$ comes from $\kappa_{21}-ew^p$, and $b_2=5+3\cdot14=47$,
not $B_1(5)=35$. For $\ell=2$ the step at coordinate $3$ has break $4$. For
$p=5$ and $\Phi=1+[3]T^2$, $c=1$, $d=4$, $D=9$ and $\beta=16$. So
$b_1=16$, $u_2=96$ comes from $e'$, and $b_2=16+5\cdot80=416$, not
$B_0(9),B_1(9)=9,189$.
\end{example}

\begin{example}[$p\mid t$]\label{gen:ex:D6}
Let $p=3$ and $\Phi=T^3+[2]T^5$, so $t'=5$, $c=2$, $d=1$, $h_0=2$, $D=7$,
$\nu=1$, $j_0=3$ and $\beta=2$. Here $\Lambda=5[2](\sigma\mu)^4$ and
$c_1^{<}=3[Y^2](\sigma\mu)^2$, so $\Xi/p=-\frac15[Y^{-2}](\sigma\mu)^{-2}$,
since $[2]=-1$ in $\Z_3$. The Teichm\"uller digits of $-\frac15\in\Z_3$ begin
$1,2$, because $-\frac15\equiv7\bmod9$, and
$(\sigma\mu)^{-2}\equiv1+3[\mu_1^3]\bmod9$ with $\mu_1^3=w_1(g_*)/Y$. From
$P_1=\frac13(X^3+y^{27}+8y^{45}-y^3)$ with $X=y-y^9-2y^{15}$ one gets
$w_1(g_*)=-y^{11}+O(y^{17})$, so $\mu_1^3=-y^8+O(y^{14})$. Hence $e=y^{-6}$,
$\theta=y^{-2}$, and $e_1'=y^{-6}(2+\mu_1^3)=2y^{-6}-y^2+\cdots$, whose class is
that of $2y^{-2}$. Next $c_{10}=Y^4$, $c_{20}=\binom52\cdot2\,Y^3=2Y^3$ and
$\delta_2^2=Y^{-4}$, so $\delta_2=\pm y^{-6}$, $w^3=2Y^3\delta_2/Y^8=\pm2y^{-21}$
and $w=\pm2y^{-7}$. Thus $\pi_*=7>p\beta=6$. On a branch with $\ell=2$,
coordinate $3$ is ramified with break $2$, while for $[2]T^5$ alone it lies in
$K$, and coordinate $4$ has break $\psi_{M_1/K}(7)=2+3\cdot5=17$, where
Theorem~\ref{gen:thm:B}(2) with $t=5$ would give $D=7$.
\end{example}
\section{Critical places}\label{sec:critical}\label{crit:sec:0}

By Lemma~\ref{gen:lem:1.3} the tower is unramified at every finite place
$y_0\ne0$ at which $\bar\Phi'(y_0^p)\ne0$. The remaining finite places are the
zeros of $\bar\Phi'(y^p)$ other than $0$. This section determines the local
tower at each of them.

The structure is the same as at $y=0$. There is one integral formal branch,
and every other branch departs from it at some coordinate $\ell$. The new
feature is that the linear coefficient of the departure equation can have
poles. Its Galois character over the tame line is a product of a tame
character and an Artin--Schreier--Witt character. We show that this
character is the character of an explicit Weierstrass polynomial, the
critical polynomial, and we read off its conductors. They govern the
coordinates $\ell+1,\dots,2\ell-1$ of every branch. In the stratum where the
critical value of $X$ is nonzero and the multiplicity is at most $p-2$, a
conjugation to small poles gives every step of every branch in closed form.
We then count places, compute differents, and determine when the inertia
group is as large as possible. Outside the stratum the steps are governed by
a universal formula for filtered generators of the inertia group. It is
stated in \S\ref{crit:sec:universal} and proved in
Appendix~\ref{sec:coefficients}.

In this section $c$, $d$, $D$ and $\rho$ denote the constants of a critical
place defined in \S\ref{crit:sec:setting}. They are the constants of
\S\ref{sec:setting} with $t-1$ replaced by the multiplicity $\mu$. The
letters $F$ and $K$ denote local fields at the critical place, and from
\S\ref{crit:sec:Q} on the letter $t$ denotes a Teichm\"uller element.

\subsection{Setting and invariants}\label{crit:sec:setting}

The standing hypotheses of this section are those of
Theorems~\ref{gen:thm:A} and~\ref{gen:thm:B}, and nothing else. Thus
$0,1\notin S$, the least exponent of $S$ is prime to $p$ and not congruent to
$1$ modulo $p$, and $n=\max S$ is prime to $p$. Put
\[
 \tilde\Phi=\Phi^{\sigma^{-1}}=\sum_{j\in S}\Teich{a_j^{1/p}}T^j,\qquad
 \tilde\Phi'(y)=\sum_{j\in S}j\,a_j^{1/p}y^{j-1}\in\Fpbar[y].
\]
Then $\bar\Phi'(y^p)=\tilde\Phi'(y)^p$. Recall that $dX/dy=1$.

\begin{definition}\label{crit:def:critical}
A \emph{critical place} is an element $y_0\in\Fpbar^\times$ with
$\tilde\Phi'(y_0)=0$. Its \emph{multiplicity} $\mu=\mu(y_0)\ge1$ is the order
of vanishing of $\tilde\Phi'$ at $y_0$.
\end{definition}

The coefficient of $(y-y_0)^\mu$ in $\tilde\Phi'$ is $\mu+1$ times the
coefficient of $(y-y_0)^{\mu+1}$ in $\tilde\Phi$. It is nonzero, so
$p\nmid\mu+1$. Thus $\mu\not\equiv-1\pmod p$.

Fix a critical place $y_0$ of multiplicity $\mu$. Its constants are
\[
 c=\gcd(p-1,\mu),\qquad d=\frac{p-1}{c},\qquad h_0=\frac{\mu}{c},\qquad
 \rho=1+\frac{p\mu}{p-1},\qquad D=d\rho=d+ph_0 .
\]
Put $k=\Fpbar$, $\pi=y-y_0$, $O=k[[\pi]]$ and $F=k((\pi))$. Let
$K=F(\lambda)$ with $\lambda^{p-1}=\bar\Phi'(y^p)^{-1}$. Since
$\bar\Phi'(y^p)$ is $\pi^{p\mu}$ times a unit, $\lambda$ has valuation
$-p\mu/(p-1)$, and $K/F$ is tame and totally ramified of degree $d$.
Valuations and breaks are \emph{in $F$-units} when they are normalized by
$v(\pi)=1$, and \emph{in $K$-units} when they are multiplied by $d$.

The invariants of the place are defined in \S\S\ref{crit:sec:departure}
and~\ref{crit:sec:Q}. They are $X_0=X(y_0)$, the critical polynomial
$\mathcal Q$, the reduced coefficients $r_a$ of an explicit Witt vector
$\theta$, the integer $j=j(y_0)\in\{1,2,\dots\}\cup\{\infty\}$, and the
conductors $u^\chi_m$. They exist for every $\Phi$.

\subsection{The $\partial$-calculus}\label{crit:sec:partial}

Breaks are read from differentials. For an $\Fp$-algebra $B$ and a Witt
vector $T=(T_0,T_1,\dots)\in W(B)$ in ordinary coordinates put
\[
 \partial_mT=\sum_{i=0}^{m}T_i^{\,p^{m-i}-1}\,dT_i\ \in\Omega_B .
\]

\begin{lemma}\label{crit:lem:1.1}
The map $\partial_m$ is additive and satisfies
$\partial_m(RT)=R_0^{p^m}\partial_mT+T_0^{p^m}\partial_mR$. Moreover
$\partial_m(VT)=\partial_{m-1}T$ with $\partial_{-1}=0$,
$\partial_m(\sigma T)=0$ and $\partial_m(pT)=0$. It vanishes on
$W(\Fp)=\Zp$, $\partial_m(cT)=\bar c\,\partial_mT$ for $c\in\Zp$, and
$\partial_m\Teich f=f^{p^m-1}df$.
\end{lemma}

\begin{proof}
Over the universal ring $\Z[R_i,T_i]$ the ghost components satisfy
\begin{gather*}
 dW_m(T)=p^m\sum_iT_i^{p^{m-i}-1}dT_i,\qquad W_m(R+T)=W_m(R)+W_m(T),\\
 W_m(RT)=W_m(R)W_m(T),\qquad W_m(VT)=pW_{m-1}(T),\qquad
 W_m(R)\equiv R_0^{p^m}\pmod p .
\end{gather*} Differentiate these identities and divide
by $p^m$. This is allowed because the module of differentials is free. Then
specialize to $B$. The vector $\sigma T=(T_i^p)$ has zero differentials, and
$pT=V\sigma T$.
\end{proof}

\begin{lemma}\label{crit:lem:1.2}
Let $g$ be a solution of~\eqref{gen:eq:0.1} with coordinates in a separable
extension of $k(y)$. Let $\Theta=\sum_jn_j\Teich{\theta_j}T^j$ with $n_j\in\Z$
and $\theta_j\in k$, and put $\bar\Theta=\sum_jn_j\theta_jT^j$. Then
\[
 \partial_m\big(\Theta(g)\big)=\bar\Theta'(y)^{p^m}\,X^{p^m-1}\,dX .
\]
\end{lemma}

\begin{proof}
By additivity it suffices to treat $\Teich\theta g^j$. By
Lemma~\ref{crit:lem:1.1},
$\partial_m(\Teich\theta g^j)=\theta^{p^m}\partial_m(g^j)
=\theta^{p^m}j\,y^{p^m(j-1)}\partial_mg$. By Lemma~\ref{gen:lem:1.2},
$\partial_mg=X^{p^m-1}dX$. Finally
$\sum_jn_jj\theta_j^{p^m}y^{p^m(j-1)}=\bar\Theta'(y)^{p^m}$.
\end{proof}

\emph{Pole filtration.} Extend valuations to an algebraic closure,
normalized by $v(\pi)=1$. For $c\in\Q_{\ge0}$ let $\fil_c$ be the set of
Witt vectors whose coordinate $i$ has pole at most $cp^i$ for every $i$.
Coordinate $i$ of $\Teich aT$ is $a^{p^i}T_i$. So $\fil_c$ is the set of $T$
for which $\Teich{\varpi^c}T$ is integral, where $v(\varpi)=1$. Integral Witt
vectors form a ring. Hence
$\fil_a+\fil_b\subset\fil_{\max(a,b)}$ and $\fil_a\fil_b\subset\fil_{a+b}$.
Since $\sigma$ raises coordinates to the $p$-th power and $V$ shifts them,
$\sigma\fil_c\subset\fil_{pc}$ and $V\fil_c\subset\fil_{c/p}$. Over a
perfect field $\sigma^{-1}\fil_c\subset\fil_{c/p}$.

\subsection{The formal branch and the departure}\label{crit:sec:branch}

\begin{theorem}\label{crit:thm:1.1}
Over $y_0$ there is exactly one solution $g_*$ of~\eqref{gen:eq:0.1} with all
coordinates in $O$. It is unramified at every length. Every other solution
$g$ first differs from $g_*$ at a coordinate $\ell\ge1$, its
\emph{departure}, and coordinate $\ell$ of $g$ generates $K/F$.
\end{theorem}

\begin{proof}
By Lemma~\ref{gen:lem:1.1} the coordinate equation is
$w_i=\bar\Phi'(y^p)^{p^i}w_i^p+P_i$ with $\bar\Phi'(y^p)\in\pi O$. Suppose
the earlier coordinates lie in $O$. Then $P_i\in O$, and the map
$w\mapsto\bar\Phi'(y^p)^{p^i}w^p+P_i$ is a contraction of $O$. Its fixed
point $w_{*,i}$ is the only integral root. The roots differ by the solutions
of $\zeta=\bar\Phi'(y^p)^{p^i}\zeta^p$, so the other $p-1$ roots are
$w_{*,i}+\zeta$ with $\zeta^{p-1}=\bar\Phi'(y^p)^{-p^i}$, and they have a
pole. Hence there is exactly one solution $g_*\in W(O)$, and it is
unramified. Any other solution $g$ has a first coordinate $\ell\ge1$ at which
it differs from $g_*$. There $w_\ell=w_{*,\ell}+(\lambda\bar\eta)^{p^\ell}$
with $\bar\eta\in\Fp^\times$. Coordinate $\ell$ generates
$F(\lambda^{p^\ell})=F(\lambda)=K$.
\end{proof}

The element $\bar\eta\in\Fp^\times$ is the \emph{parameter} of $g$. For a
branch $g$ of departure $\ell$ and $m\ge0$ let $M_m$ be the completed field
generated over $F$ by the prefix of length $\ell+1+m$ of $g$, that is, by its
coordinates $0,\dots,\ell+m$. Thus $M_0=K$.

\subsection{The linear coefficient and the departure equation}
\label{crit:sec:departure}

Write $\tilde\Phi'(y)=\pi^\mu e$ with $e\in O^\times$, and put
\[
 \tau=\tilde\Phi'(g_*)\in W(O),\qquad \tau_0=\tilde\Phi'(y)=\pi^\mu e,\qquad
 \tau-\Teich{\tau_0}=V(\tau'),\quad\tau'\in W(O),
\]
\[
 x=\tau'\,\Teich{\tau_0}^{-p}\in W(F),\qquad
 c_1=\Phi'(\sigma g_*)=\sigma\tau=\Teich{\tau_0^p}(1+px).
\]
The last identity uses $\sigma V=p$. At $y=0$ one has
$g_*=\Teich y\cdot$unit, so $\tau=\Teich{\tau_0}\cdot$unit and
$x\in W(O)$. At a critical place this divisibility can fail, and $x$ can
have poles. Its differentials are explicit.

\begin{lemma}\label{crit:lem:2.1}
One has $x\in\fil_{p\mu}$, and for all $m\ge0$
\[
 \partial_mx=\Big(\frac{X\,\tilde\Phi''(y)}{\tilde\Phi'(y)}\Big)^{p^{m+1}}
 \frac{dX}{X}-\frac{d\tilde\Phi'(y)}{\tilde\Phi'(y)} .
\]
If $X_0\ne0$ and $p\nmid\mu$, the coefficient of $d\pi$ in $\partial_mx$ has
pole exactly $p^{m+1}$ in $F$-units. If $X_0=0$ it has at most a simple
pole.
\end{lemma}

\begin{proof}
We have $\tau'\in W(O)=\fil_0$ and $\Teich{\tau_0^{-p}}\in\fil_{p\mu}$, so
$x\in\fil_{p\mu}$. The Teichm\"uller factor is a $p$-th power, so by
Lemma~\ref{crit:lem:1.1}
$\partial_m(\tau'\Teich{\tau_0^{-p}})=\tau_0^{-p^{m+1}}\partial_m\tau'$.
Also $\partial_m\tau'=\partial_{m+1}(V\tau')
=\partial_{m+1}\tau-\tau_0^{p^{m+1}-1}d\tau_0$. By
Lemma~\ref{crit:lem:1.2} with $\Theta=\tilde\Phi'$, whose coefficients are
$j\Teich{a_j^{1/p}}$, we get
$\partial_{m+1}\tau=\tilde\Phi''(y)^{p^{m+1}}X^{p^{m+1}-1}dX$. This gives
the formula. Now $dX=dy=d\pi$. If $p\nmid\mu$, then
$\tilde\Phi''/\tilde\Phi'=\mu/\pi+e'/e$ has a simple pole. If
$X(y_0)\ne0$, the first term has pole exactly $p^{m+1}$ and the second has
pole $1<p^{m+1}$. If $X(y_0)=0$, the function $X\tilde\Phi''/\tilde\Phi'$ is
regular, and both terms have at most simple poles.
\end{proof}

Let $g$ have departure $\ell$ and put $\delta=g-g_*$. Subtracting the
equations~\eqref{gen:eq:0.1} for $g$ and $g_*$ gives
\[
 \delta=\Phi(\sigma g_*+\sigma\delta)-\Phi(\sigma g_*)
 =\sum_{k\ge1}c_k(\sigma\delta)^k,\qquad c_k=\sigma\tilde c_k,\quad
 \tilde c_k=D^{(k)}\tilde\Phi(g_*)\in W(O),
\]
with the Hasse derivatives
$D^{(k)}\tilde\Phi=\sum_j\binom jk\Teich{a_j^{1/p}}T^{j-k}$. Thus
$\tilde c_1=\tau$. By Theorem~\ref{crit:thm:1.1},
$\delta=p^\ell\Teich{\lambda\bar\eta}E$ with $E\equiv1\pmod V$. Put
$\eta=\Teich{\bar\eta}\in\Zp^\times$ and
\[
 \tilde\kappa_k=\tilde c_k\,\Teich{\lambda^{k-1}/\tau_0}\in W(K),\qquad
 \kappa_k=\sigma\tilde\kappa_k=c_k\,\Teich{\lambda^{p(k-1)}/\tau_0^{p}}
 \qquad(k\ge2).
\]
Divide by $p^\ell\Teich{\lambda\bar\eta}$ and use
$\Teich{\lambda^{p-1}\tau_0^p}=1$. This gives
\[
 E=(1+px)\,\sigma E+\sum_{k\ge2}p^{(k-1)\ell}\eta^{k-1}\kappa_k\,
 (\sigma E)^k .
\]
Write $E=1+V(Y)$, so that $\sigma E=1+pY$, and apply $V^{-1}$, using
$V^{-1}(pT)=\sigma T$. Then $Y=\sigma Q$ with
$Q=Y+x(1+pY)+\sum_{k\ge2}p^{(k-1)\ell-1}\eta^{k-1}\kappa_k(1+pY)^k$.
Therefore
\begin{equation}\label{crit:eq:2.1}
 Q-\sigma Q=x\,(1+p\,\sigma Q)+\sum_{k\ge2}p^{(k-1)\ell-1}\,\eta^{k-1}\,
 \kappa_k\,(1+p\,\sigma Q)^k .
\end{equation}
The sum is finite, since $k\le n$. Coordinate $m$ of the right side involves
only $Q_0,\dots,Q_{m-1}$, through $p\sigma Q=V\sigma^2Q$, and coordinates of
$x$ and the $\kappa_k$. So $Q_m-Q_m^p\in K(Q_0,\dots,Q_{m-1})$.

\begin{lemma}\label{crit:lem:2.2}
For every $m\ge0$, $M_m=K(Q_0,\dots,Q_{m-1})$.
\end{lemma}

\begin{proof}
We have $\delta=V^\ell\sigma^\ell(\Teich{\lambda\bar\eta}E)$. So the
coordinates $\ell,\dots,\ell+m$ of $\delta$ and the coordinates
$0,\dots,m$ of $E$ generate the same field, up to the purely inseparable
operations $x\mapsto x^{p^\ell}$ and multiplication by powers of $\lambda$.
From $E=1+V\sigma Q$ we get $E_0=1$, and $E_{i+1}-Q_i^p$ is a polynomial in
$Q_0^p,\dots,Q_{i-1}^p$. The fields $K(Q_0,\dots,Q_{m-1})$ are separable over
$K$, being built by Artin--Schreier steps. Hence they equal
$K(Q_0^{p^{\ell+1}},\dots,Q_{m-1}^{p^{\ell+1}})$. Finally $g_*$ has
coordinates in $O$.
\end{proof}

All Witt vectors below lie in $W(N)$ with $N=K(Q_0,Q_1,\dots)$, a separable
algebraic extension of $K$. So $\Omega_{N/k}=N\,d\pi$, and $\partial_m$ takes
values there. Since $\partial_m$ kills $pW(N)$ and $\sigma W(N)$, and since
$\kappa_2=\sigma\tilde\kappa_2$, \eqref{crit:eq:2.1} gives the exact identity
\begin{equation}\label{crit:eq:2.2}
 \partial_mQ=\partial_mx\qquad\text{for every branch and every }m .
\end{equation}
The raw poles of the Artin--Schreier sources of the $Q_m$ can be too large
for Lemma~\ref{gen:lem:1.4}. In the stratum of Theorem~\ref{crit:thm:1.5},
\S\ref{crit:sec:stratum} replaces $Q$ by a variable with small poles.

\emph{Zeroth coordinates.} We have
$\tilde\kappa_{k,0}=D^{(k)}\tilde\Phi(y)\,\lambda^{k-1}/\tilde\Phi'(y)$.
Assume $\mu\le p-2$. Since $\mu+1<p$, the difference
$\tilde\Phi(y)-\tilde\Phi(y_0)=\frac{e_0}{\mu+1}\pi^{\mu+1}(1+O(\pi))$ has no
term of degree at most $\mu$, where $e_0=e(y_0)$. So $D^{(k)}\tilde\Phi$ has
order exactly $\mu+1-k$ for $1\le k\le\mu+1$, with leading coefficient
$\binom{\mu+1}k\frac{e_0}{\mu+1}\ne0$. Since $\pole(\lambda)=p\mu/(p-1)$,
\begin{equation}\label{crit:eq:2.3}
\begin{gathered}
 \pole(\tilde\kappa_{k,0})\le(k-1)\rho\quad(k\ge2),\text{ with equality for }k\le\mu+1,\\
 \tilde\kappa_k\in\fil_{\alpha_k},\qquad
 \alpha_k=\mu+\frac{(k-1)p\mu}{p-1}.
\end{gathered}
\end{equation}
For $k>\mu+1$ one has $\alpha_k\le(k-1)\rho$. For every $\mu$ with $p\nmid\mu$
the statements for $k=2$ still hold:
$\tilde\kappa_{2,0}=\frac{\tilde\Phi''(y)}{2\tilde\Phi'(y)}\lambda$ has pole
exactly $\rho$, that is, $D$ in $K$-units, and $D$ is prime to $p$.

\begin{lemma}\label{crit:lem:2.3}
Put $\nu_k=\lambda^{k-1}/\tau_0$. Then
\[
 \partial_m\tilde\kappa_k=\nu_k^{p^m}\,\big((k+1)D^{(k+1)}\tilde\Phi(y)\,
 X\big)^{p^m}\frac{dX}{X}+\tilde c_{k,0}^{\,p^m}\nu_k^{p^m-1}d\nu_k ,
\]
and $\partial_m\kappa_k=0$. The pole of $\partial_m\tilde\kappa_k$ is at
most $p^m\alpha_k+1$, and at most $p^m\big((k-1)\rho+1\big)$ if
$\mu\le p-2$.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{crit:lem:1.1} to $\tilde c_k\Teich{\nu_k}$, and
Lemma~\ref{crit:lem:1.2} with $\Theta=D^{(k)}\tilde\Phi$, for which
$\bar\Theta'=(k+1)D^{(k+1)}\tilde\Phi$. The Hasse derivatives are integral
and the logarithmic differentials have at most simple poles. This gives the
general bound. For $\mu\le p-2$, in the first term
$\pole(\nu_k)=\alpha_k$ and $D^{(k+1)}\tilde\Phi$ has order at least
$\max(\mu-k,0)$. So the pole is at most
$p^m(\alpha_k-\max(\mu-k,0))\le p^m((k-1)\rho+1)$. The second term has pole
at most $p^m(k-1)\rho+1$, since $d\nu/\nu$ has at most a simple pole. Finally
$\partial_m\kappa_k=\partial_m\sigma\tilde\kappa_k=0$.
\end{proof}

\subsection{The critical polynomial and the unit-root character}\label{crit:sec:Q}

The linear coefficient $c_1=\Phi'(\sigma g_*)$ governs the coordinates
$\ell+1,\dots,2\ell-1$ of every branch. Its unit root $[\lambda]A$ has a Galois
character, and this subsection computes it. The key observation is that
$\tau=\Phit'(g_*)$ is, up to a unit of a ring of power series, a Weierstrass
polynomial in $[X]-[X_0]$. Its character is then the Artin--Schreier--Witt
character of an explicit logarithm.

Put $X_0=X(y_0)\in k$, $\xi_0=[X_0]\in W(k)$ and $\varpi=X-X_0$, a uniformizer
of $O$ since $dX/dy=1$. From now on in this section $t$ denotes the
Teichm\"uller element $[\varpi]$, and $T=[X]-\xi_0\in W(O)$.

\begin{lemma}\label{crit:lem:2.4}
\leavevmode
\begin{enumerate}
\item There is a unique continuous injective homomorphism
$\iota:W(k)[[T]]\to W(O)$ of $W(k)$-algebras sending the variable to $[X]-\xi_0$. Reducing the
source modulo $p$ and the target modulo $V$, it is the isomorphism
$k[[T]]\cong O$, $T\mapsto\varpi$. It satisfies $\sigma\circ\iota=\iota\circ\phi$,
where $\phi$ is $\sigma$ on $W(k)$ and $\phi(T)=(T+\xi_0)^p-\xi_0^p\in(p,T)\,T$.
\item $g_*=\iota(\Gamma_*)$ for the unique $\Gamma_*\in W(k)[[T]]$ with
$\Gamma_*=\xi_0+T+\Phi(\phi\Gamma_*)$ and $\Gamma_*\equiv[y_0]\bmod(p,T)$.
\item $\tau=\Phit'(g_*)=\iota\big(\mathcal Q(T)\,U(T)\big)$ with
$U\in W(k)[[T]]^\times$ and a unique distinguished polynomial
$\mathcal Q=T^\mu+q_1T^{\mu-1}+\dots+q_\mu$, $q_i\in pW(k)$, the \emph{critical
polynomial} of $y_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For $x,y\in W(\varpi O)$ the coordinates of $xy$ lie in $\varpi^2O$, since
each coordinate of a product is a sum of monomials containing a coordinate of
each factor. So $T^n\to0$ in every $W_M(O)$, which is complete for the
coordinatewise $\varpi$-adic topology, and power series in $T$ converge. Modulo
$V$ the map is $k[[T]]\to O$, $T\mapsto\varpi$, an isomorphism. As
$W(k)[[T]]$ is $p$-adically separated and both rings are $p$-torsion free,
$\iota$ is injective. Also $\sigma[X]=[X]^p$ gives
$\sigma T=(T+\xi_0)^p-\xi_0^p$.

(2) Put $J=(p,T)$, $\Gamma_0=[y_0]$ and $\Gamma_{n+1}=\xi_0+T+\Phi(\phi\Gamma_n)$.
Then $\Gamma_1-\Gamma_0\in J$, because $X_0+\Phibar(y_0^p)=y_0$. If
$\delta=\Gamma_n-\Gamma_{n-1}\in J^r$, then $\phi\delta\in J^r$ and
$\Gamma_{n+1}-\Gamma_n\in\Phi'(\phi\Gamma_{n-1})\phi\delta+(\phi\delta)^2W(k)[[T]]\subseteq J^{r+1}$,
because $\Phi'(\phi\Gamma_{n-1})=\phi(\Phit'(\Gamma_{n-1}))\equiv\Phit'(y_0)^p=0\bmod J$.
So $\Gamma_n\to\Gamma_*$, the unique solution congruent to $[y_0]$ modulo $J$.
The vector $\iota(\Gamma_*)$ solves \eqref{gen:eq:0.1} with coordinates in $O$.
Its zeroth coordinate $g_0$ satisfies $g_0=X+\Phibar(g_0^p)$ and
$g_0\equiv y_0\bmod\varpi$, hence $g_0=y$, since
$g_0-y=\Phibar(g_0^p)-\Phibar(y^p)\in(g_0-y)^pO$. By
Theorem~\ref{crit:thm:1.1}, $\iota(\Gamma_*)=g_*$.

(3) The series $\Phit'(\Gamma_*(T))$ reduces modulo $p$ to $\Phit'(y)$, of order
exactly $\mu$ in $\varpi$. Apply the Weierstrass preparation theorem.
\end{proof}

From now on $\iota$ is suppressed. Let $A\in W(\bar F)^\times$ with
$A\equiv1\bmod p$ and $[\lambda]A=c_1\,\sigma([\lambda]A)$, and put
$\mathfrak a=[\lambda]A$, so that $\mathfrak a=\sigma(\tau\mathfrak a)$.

\begin{lemma}\label{crit:lem:2.5}
There are $v\in W(k)[[T]]^\times$ and $\mathfrak a_{\mathcal Q}\in W(\bar F)^\times$
with $\mathfrak a=\mathfrak a_{\mathcal Q}v$ and
$\mathfrak a_{\mathcal Q}=\sigma\big(\mathcal Q(T)\mathfrak a_{\mathcal Q}\big)$. So
$\Gal(\bar F/F)$ acts on $\mathfrak a$ and on $\mathfrak a_{\mathcal Q}$ through the
same character, and $F(\mathfrak a\bmod V^m)=F(\mathfrak a_{\mathcal Q}\bmod V^m)$
for all $m$.
\end{lemma}

\begin{proof}
Write $U=U(0)(1+U_1)$ with $U_1\in TW(k)[[T]]$. Choose $c\in W(k)^\times$ with
$c=\sigma(U(0))\sigma(c)$, by Lang's theorem, since $k$ is algebraically
closed, and put $v=c\prod_{i\ge1}\phi^i(1+U_1)$. The product converges because
$\phi(T)\in JT$ gives $\phi^i(T)\in J^i$. Then $v=\phi(Uv)$, and
$\mathfrak a_{\mathcal Q}:=\mathfrak a/v$ satisfies
$\sigma(\mathcal Q\mathfrak a_{\mathcal Q})=\sigma(\tau\mathfrak a)/\sigma(Uv)=\mathfrak a/v$.
The coordinates of $v$ lie in $O$.
\end{proof}

\emph{Expansions in $t$.} Let $F^{\rm perf}=\bigcup_nk((\varpi^{1/p^n}))$,
$O^{\rm perf}=\bigcup_nk[[\varpi^{1/p^n}]]$ with maximal ideal $\mathfrak m^{\rm
perf}$, and $t^\gamma=[\varpi^\gamma]$ for $\gamma\in\Z[1/p]$. The group
$\Gal(\bar F/F)$ is also the Galois group of $F^{\rm perf}$, with the same upper
numbering. If $X_0=0$ then $T=t$. If $X_0\ne0$, put $\epsilon=\varpi/X_0$ and
$s=[\epsilon]=t/\xi_0$. Then
\begin{equation}\label{crit:eq:2.4}
\begin{gathered}
 T=\xi_0\big([1+\epsilon]-1\big)=tE,\qquad
 E=1+\sum_{\gamma\in\Z[1/p],\ 0<\gamma<1}C_\gamma s^{\gamma-1},\\
 C_{k/p^i}=\lim_{n\to\infty}\binom{p^n}{kp^{n-i}}\in\Zp,\qquad v_p(C_{k/p^i})=i\ \ (p\nmid k),
\end{gathered}
\end{equation}
because $[1+\epsilon]=\lim_n(1+s^{1/p^n})^{p^n}$ in $W(F^{\rm perf})$, and
$v_p\binom{p^n}{kp^{n-i}}=i$. Modulo $p^M$ only the $\gamma$ with denominator
less than $p^M$ occur. So $E\equiv1\bmod p$, and
\begin{equation}\label{crit:eq:2.5}
 \frac{\mathcal Q(T)}{t^\mu}=E^\mu\Big(1+\sum_{i=1}^\mu q_iT^{-i}\Big)\in1+pW(F^{\rm perf}),\qquad
 \theta:=\frac1p\log\frac{\mathcal Q(T)}{t^\mu}\in W(F^{\rm perf}).
\end{equation}
For $X_0=0$, $E=1$ and $\theta=p^{-1}\log(1+\sum q_it^{-i})$. Choose $\lambda_1$
with $\lambda_1^{p-1}=\varpi^{-p\mu}$. Then $F(\lambda_1)=K$, since
$\Phibar'(y^p)$ is $\varpi^{p\mu}$ times a unit and units of $O$ are
$(p-1)$-th powers. Also $[\lambda_1]=\sigma(t^\mu)[\lambda_1]^p$, and
$A_1:=\mathfrak a_{\mathcal Q}/[\lambda_1]$ satisfies
$A_1=\sigma(\mathcal Q(T)/t^\mu)\sigma A_1=\exp(p\sigma\theta)\sigma A_1$. Hence
\begin{equation}\label{crit:eq:2.6}
 A_1=c\exp(pB),\qquad B-\sigma B=\sigma\theta,\qquad c\in\Zp^\times ,
\end{equation}
and $\gamma\mapsto\gamma B-B=:\psi(\gamma)\in\Zp$ is the Artin--Schreier--Witt
character of $\sigma\theta$, equivalently of $\theta$. With
Lemma~\ref{crit:lem:2.5}, the character of $[\lambda]A$ is $\omega\cdot\exp(p\psi)$,
where $\omega$ is the character of $\Gal(K/F)$ on $\lambda_1$.

\begin{lemma}\label{crit:lem:2.6}
Let $M\ge1$.
\begin{enumerate}
\item $W_M(F^{\rm perf})=P_M\oplus W_M(k)\oplus W_M(\mathfrak m^{\rm perf})$ with
$P_M=\bigoplus_{\gamma\in\Z[1/p],\ \gamma>0}W_M(k)t^{-\gamma}$. The three
summands are stable under $\sigma$.
\item $\sigma-1$ is surjective on $W_M(k)$ and bijective on
$W_M(\mathfrak m^{\rm perf})$, and
$P_M/(\sigma-1)P_M\cong\bigoplus_{a\ge1,\ p\nmid a}W_M(k)t^{-a}$ by
$\sum_\gamma c_\gamma t^{-\gamma}\mapsto\sum_ar_at^{-a}$, $r_a=\sum_{i\in\Z}\sigma^{-i}(c_{ap^i})$.
So every $\vartheta\in W(F^{\rm perf})$ has well-defined \emph{reduced
coefficients} $r_a(\vartheta)\in W(k)$, $a\ge1$, $p\nmid a$, and the
Artin--Schreier--Witt character $\psi_\vartheta$ is trivial modulo $p^M$ if and
only if all $r_a\equiv0\bmod p^M$.
\item For $m\ge0$, $\psi_\vartheta\bmod p^{m+1}$ is trivial if and only if
$v_p(r_a)>m$ for all $a$. Otherwise its upper break is
$u_m(\vartheta)=\max\{ap^{m-v_p(r_a)}:\ v_p(r_a)\le m\}$.
\item Let $\vartheta$ be given, modulo $(\sigma-1)$, $W(k)$ and $W(\mathfrak
m^{\rm perf})$, as a convergent sum of monomials $\mathsf M=ct^{-\beta}$ with
$c\in W(k)$ and $\beta>0$. For a monomial put
$b_m(\mathsf M)=a(\beta)p^{m-v_p(c)}$ if $v_p(c)\le m$ and $b_m(\mathsf M)=0$
otherwise, where $a(\beta)$ is the prime-to-$p$ part of $\beta$. Then
$u_m(\vartheta)\le\max_{\mathsf M}b_m(\mathsf M)$, with equality if the maximum
is positive and attained by exactly one monomial. If $p^J\beta\in\Z$ with
$J\ge0$, then $a(\beta)\le p^J\beta$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) \emph{Sum.} Induction on $M$. For $x\in W_M(F^{\rm perf})$ write
$x_0=\sum_\gamma\bar c_\gamma\varpi^{-\gamma}+g$ with a finite polar part and
$g\in O^{\rm perf}$. Then
$x-\sum_\gamma[\bar c_\gamma]t^{-\gamma}-[g]\in VW_{M-1}(F^{\rm perf})$, and
$V(ct^{-\gamma})=V(c)t^{-\gamma/p}$, $VW(O^{\rm perf})\subseteq W(O^{\rm perf})$.
Also $W_M(O^{\rm perf})=W_M(k)\oplus W_M(\mathfrak m^{\rm perf})$ by reduction to
the residue field. \emph{Directness.} If
$x=\sum c_\gamma t^{-\gamma}\in W_M(O^{\rm perf})$, then modulo $V$ a polar
polynomial lies in $O^{\rm perf}$, so all $c_\gamma\in pW$ and $x=px'$ with
$x'=\sum(c_\gamma/p)t^{-\gamma}\in P_{M-1}$. Then
$px'=V\sigma x'\in W_M(O^{\rm perf})$ forces $x'\in W_{M-1}(O^{\rm perf})$, and
induction gives $x'=0$.

(2) Lang's theorem on $W_M(k)$. On $W_M(\mathfrak m^{\rm perf})$ the inverse of
$1-\sigma$ is $\sum_{i\ge0}\sigma^i$. The module $P_M$ is the direct sum over
$a$ of the modules $\bigoplus_{i\in\Z}W_M(k)t^{-ap^i}$, each free of rank one
over the twisted Laurent ring $W_M(k)[\sigma^{\pm1}]$, with coinvariants
$W_M(k)$ by the formula. The character of $\vartheta$ depends only on its class
modulo $(\sigma-1)W(F^{\rm perf})$, and it is trivial modulo $p^M$ if and only if
the class vanishes in $W_M$.

(3) $\psi_\vartheta=\sum_a\psi_{r_at^{-a}}$, a finite sum modulo $p^{m+1}$. Fix
$a$ and write $r_a=p^er'$ with $r'=\sum_{i\ge0}p^i[c_i]$ a unit, $c_0\ne0$.
Since $p^i[c]t^{-a}=V^i\sigma^i[c\varpi^{-a}]\equiv V^i[c\varpi^{-a}]$ modulo
$\sigma-1$, we get
$r't^{-a}\equiv\sum_iV^i[c_i\varpi^{-a}]=(c_0\varpi^{-a},c_1\varpi^{-a},\dots)\in W(F)$,
a Witt vector whose coordinates are monomials of degree $a$, prime to $p$, in
$\varpi^{-1}$, with $c_0\ne0$. By the conductor formula for reduced Witt
vectors \cite[Theorem~2.3]{ElderKeating2025}, \cite{Thomas2005,Brylinski1983},
the character of $r't^{-a}$ modulo $p^n$ has break $ap^{n-1}$. The character of
$r_at^{-a}=p^er't^{-a}$ modulo $p^{m+1}$ is the former modulo $p^{m+1-e}$, so
its break is $ap^{m-e}$ if $e\le m$, and it is trivial otherwise. For different
$a$ the numbers $ap^{m-v(r_a)}$ are different, since $a$ is their prime-to-$p$
part, and a sum of characters with pairwise different breaks has the largest
of them as its break.

(4) $r_a$ is the sum of the $\sigma^{-i}(c)$ over the monomials with
$\beta=ap^i$, so $v_p(r_a)\ge\min v_p(c)$ over these, and
$ap^{m-v(r_a)}\le\max b_m$. If the maximum $b^*$ is attained only by
$\mathsf M^*=c^*t^{-\beta^*}$, with $a^*=a(\beta^*)$, then every other monomial
with $a(\beta)=a^*$ has $v_p(c)>v_p(c^*)$. So $v_p(r_{a^*})=v_p(c^*)$ and
$a^*p^{m-v(r_{a^*})}=b^*$.
\end{proof}

\begin{definition}\label{crit:def:j}
For the critical place $y_0$ put $r_a=r_a(\theta)$,
$j=j(y_0)=1+\min_av_p(r_a)\in\{1,2,\dots\}\cup\{\infty\}$ and
$u^\chi_m=u_m(\theta)$ for $m\ge j-1$. For $m\ge-1$ put
$K_m=K(A\bmod V^{m+2})$, so $K_{-1}=K$, and $K_\infty=\bigcup_mK_m$.
\end{definition}

\begin{theorem}[The unit-root character]\label{crit:thm:1.2}
The Galois character of $[\lambda]A$ is $\omega\cdot\exp(p\psi)$, where $\omega$
is the tame character of $K/F$, of order $d$, and $\psi:\Gal(\bar F/F)\to\Zp$ is
the Artin--Schreier--Witt character of $\theta$. The image of $\psi$ is
$p^{j-1}\Zp$, and $0$ if $j=\infty$. For $m<j-1$, $K_m=K$. For $m\ge j-1$,
$K_m/K_{m-1}$ is totally ramified of degree $p$, and the upper break of
$\psi\bmod p^{m+1}$ is $u^\chi_m$ in $F$-units. Always
\[
 u^\chi_m\le\max\big(p^{m+1}-1,\ (\mu+1)p^m-1\big)\quad(X_0\ne0),\qquad
 u^\chi_m\le\mu p^m\quad(X_0=0).
\]
\end{theorem}

\begin{theorem}[Closed forms]\label{crit:thm:1.3}
\leavevmode
\begin{enumerate}
\item[(a)] If $X_0\ne0$ and $\mu\le p-2$, then $j=1$ and $u^\chi_m=p^{m+1}-1$ for
all $m\ge0$, whatever $\mathcal Q$ is.
\item[(b)] If $X_0\ne0$, $p\nmid\mu$, $\mu\ge p+1$ and $v_p(q_\mu)=1$, then $j=1$
and $u^\chi_m=(\mu+1)p^m-1$.
\item[(c)] If $X_0=0$ and $\mathcal Q=T^\mu$, then $j=\infty$ and $K_\infty=K$,
as at $y=0$.
\item[(d)] If $X_0=0$, $\mu=1$, $q_1\ne0$ and $s=v_p(q_1)$, then $j=s$ and
$u^\chi_m=p^{m+1-s}$ for $m\ge s-1$.
\end{enumerate}
\end{theorem}

In all other cases $j$ and the $u^\chi_m$ are given by
Theorem~\ref{crit:thm:1.2}, a finite computation from $\mathcal Q$ modulo
$p^{m+2}$ for given $m$. They depend on the valuations of the $q_i$ and, when
several terms tie, on their residues (Remark~\ref{crit:rem:2.7}).

\begin{proof}[Proof of Theorems~\ref{crit:thm:1.2} and~\ref{crit:thm:1.3}]
The character is \eqref{crit:eq:2.6} with Lemma~\ref{crit:lem:2.5}. By
Lemma~\ref{crit:lem:2.6} the image of $\psi$ is $p^{j-1}\Zp$. Over $K$ the
field cut out by $\psi\bmod p^{m+1}$ is $K_m=K(A\bmod V^{m+2})=K(B\bmod V^{m+1})$.
Indeed $\sigma\theta\in W(F)$, because $\mathcal Q(T)/t^\mu-1\in VW(F)$ and
$\sigma V=p$, so the digits of $B$ are separable, and the same holds for $A$ by
its defining equation. The two truncations have the same stabilizer by
\eqref{crit:eq:2.6}, since $A/A_1\in W(O_K)^\times$ and
$v_p(\exp(pz)-1)=1+v_p(z)$ for $z\in\Zp$. Thus $K_m=K$ for $m<j-1$, and
$[K_m:K]=p^{m-j+2}$ for $m\ge j-1$. The tower $K_\infty/K$ is trivial or a
totally ramified $\Zp$-extension, with positive upper breaks $u^\chi_m$ over
$F$ by Lemma~\ref{crit:lem:2.6}(3).

\emph{Case $X_0=0$.} The element
$p\theta=\sum_{n\ge1}\frac{(-1)^{n-1}}n\big(\sum_iq_it^{-i}\big)^n$ is a sum of
monomials $ct^{-I}$ with $I=i_1+\dots+i_n\le n\mu$ and
$v_p(c)\ge P-v_p(n)$, $P=\sum_lv_p(q_{i_l})\ge n$. In $\theta$ such a monomial
has valuation $e\ge n-1-v_p(n)$, so
$b_m\le n\mu p^{m+1+v_p(n)-n}\le\mu p^m$, because $np^{v_p(n)}\le p^{n-1}$ for
$n\ge1$ and $p\ge3$. This is the bound, by Lemma~\ref{crit:lem:2.6}(4). In case
(c), $\theta=0$. In case (d),
$\theta=\sum_n\frac{(-1)^{n-1}}{pn}q_1^nt^{-n}$. The $n$-th monomial has
$v_p(c)=ns-1-v_p(n)$ and $a(n)=np^{-v_p(n)}$, so $b_m=np^{m+1-ns}$ if
$ns-1-v_p(n)\le m$. For $n=1$ this is $p^{m+1-s}$ if $m\ge s-1$. For $n\ge2$,
$np^{m+1-ns}<p^{m+1-s}$, since $n<p^{(n-1)s}$, and $ns-1-v_p(n)\le m<s-1$ is
impossible. By Lemma~\ref{crit:lem:2.6}(4), $\psi\bmod p^{m+1}$ is trivial for
$m<s-1$ and $u^\chi_m=p^{m+1-s}$ for $m\ge s-1$.

\emph{Case $X_0\ne0$.} By \eqref{crit:eq:2.4}, $E-1$ is a sum of monomials of
\emph{type $i$}, $i\ge1$: $Cs^{-\beta}$ with $v_p(C)=i$,
$\beta=(p^i-k)/p^i$, $0<k<p^i$, $p\nmid k$. Here $s^{-\beta}=[X_0^\beta]t^{-\beta}$
is a unit multiple of $t^{-\beta}$. By \eqref{crit:eq:2.5},
\begin{multline*}
 p\theta=\mu\sum_{r\ge1}\frac{(-1)^{r-1}}r(E-1)^r\\
 +\sum_{n\ge1}\frac{(-1)^{n-1}}n
 \sum_{i_1,\dots,i_n}q_{i_1}\cdots q_{i_n}t^{-I}\sum_{r\ge0}\binom{-I}r(E-1)^r,\qquad I=\sum i_l .
\end{multline*}
A monomial of $\theta$ is labelled by $n\ge0$ factors $q$, $r\ge0$ factors from
$E-1$ of types $i'_1,\dots,i'_r$, with $J=\max i'_l$ ($J=0$ if $r=0$), and
$n+r\ge1$. Its exponent is $\beta=I+\sum\beta_l\le I+r(1-p^{-J})$ with
$p^J\beta\in\Z$, so $a(\beta)\le(I+r)p^J-r$. Its valuation is
$e\ge P+\sum i'_l-1-\delta\ge P+J+\max(r-1,0)-1-\delta$, where
$P=\sum v_p(q_{i_l})\ge n$, and $\delta=v_p(n)$ if $n\ge1$,
$\delta=v_p(r)-v_p(\mu)$ if $n=0$. It contributes only if $e\le m$, and then
$b_m=a(\beta)p^{m-e}$.

(E1) $n=0$, $r=1$: $b_m=(p^i-k)p^{m+1-i-v_p(\mu)}\le p^{m+1}-1$, with equality if
and only if $p\nmid\mu$ and $(i,k)=(m+1,1)$. The coefficient is $\mu
C_{1/p^{m+1}}/p$ times a unit, of valuation exactly $m$.

(E2) $n=0$, $r\ge2$: $b_m\le r(p^J-1)p^{m-e}$ with $e\ge J+r-2-v_p(r)$ and
$J\le e\le m$. For $r=2$, $b_m\le2p^m-2$. For $r=3$,
$b_m\le3p^{m-1+v_p(3)}(1-p^{-J})\le p^{m+1}-3$. For $r\ge4$,
$b_m\le rp^{m+2+v_p(r)-r}\le p^m$, since $rp^{v_p(r)}\le p^{r-2}$. In all cases
$b_m<p^{m+1}-1$.

(Q0) $n\ge1$, $r=0$:
$b_m\le Ip^{m+1+v_p(n)-P}\le n\mu p^{m+1+v_p(n)-n}\le\mu p^m$. For $n=1$ and
$i=i_1$, $b_m=a(i)p^{m+1-v_p(q_i)}$.

(Q1) $n\ge1$, $r\ge1$:
$b_m\le\big((I+r)p^J-r\big)p^{m-e}\le(I+r)p^{m+2+v_p(n)-P-r}-r$. For $n=1$ and
$r=1$ the monomial is $-iq_it^{-i}\cdot Cs^{-\beta}/p$, and
$b_m=\big((i+1)p^J-k\big)p^{m+1-v_p(q_i)-J-v_p(i)}\le(\mu+1)p^m-1$, with
equality if and only if $i=\mu$, $p\nmid\mu$, $v_p(q_\mu)=1$, $J=m\ge1$ and
$k=1$. For $n=1$ and $r\ge2$, $b_m\le(\mu+2)p^{m-1}$. For $n\ge2$,
$b_m\le(n\mu+1)p^{m+1+v_p(n)-n}\le\mu p^m+p^{m-1}$, and such a monomial has
$e\ge n+J+r-2-v_p(n)\ge1$.

So every monomial has $b_m\le\max(p^{m+1}-1,(\mu+1)p^m-1)$, which is the bound.
For (a), $\mu\le p-2$, so $p\nmid\mu$. All monomials of (Q0) and (Q1) have
$b_m\le(\mu+1)p^m-1<p^{m+1}-1$, those of (E2) and the other ones of (E1) have
$b_m<p^{m+1}-1$, and the maximum $p^{m+1}-1$ is attained by exactly one
monomial, with coefficient of valuation $m$. Lemma~\ref{crit:lem:2.6}(4) gives
$u^\chi_m=p^{m+1}-1$ for all $m\ge0$, and $j=1$. For (b), let $m\ge1$. The value
$(\mu+1)p^m-1$ is attained exactly once, in (Q1) with $n=r=1$, $i=\mu$, $J=m$
and $k=1$, with coefficient $-\mu q_\mu C_{1/p^m}/p$ times a unit, of valuation
$m$. All other monomials are smaller: (E) since
$p^{m+1}-1<(\mu+1)p^m-1$, (Q0) since $\mu p^m<(\mu+1)p^m-1$, and the rest of (Q1)
by the bounds above. For $m=0$ only monomials with $e=0$ count: (E1) with
$i=1$, with $b_0\le p-1$, and (Q0) with $n=1$ and $v_p(q_i)=1$, with
$b_0=a(i)\le i$. The maximum $\mu$ is attained once, at $i=\mu$. So
$u^\chi_m=(\mu+1)p^m-1$ for all $m\ge0$.
\end{proof}

\begin{remark}\label{crit:rem:2.7}
Before cancellation, the contributions to the maximum include, for $X_0\ne0$,
the value $p^{m+1}-1$ from $\mu\log E$ (present if and only if $p\nmid\mu$),
the values $a(i)p^{m+1-v(q_i)}$, and the values $(i+1)p^{m+1-v(q_i)-v(i)}-1$.
When two of them coincide, the reduced coefficient is the sum of the
corresponding terms and can vanish modulo $p$. The break then depends on
residues of the $q_i$, not only on their valuations. For $X_0=0$,
$\theta\equiv p^{-1}\sum_iq_it^{-i}$ modulo $p$, so
$r_a\equiv\sum_{e\ge0}\sigma^{-e}(q_{ap^e}/p)$ modulo $p$. For instance, for
$\mu=p$ the polynomials $T^p+pT^{p-1}\pm p$ have the same valuations and
$r_1\equiv1\pm1$. So there is no formula for $u^\chi_m$ in terms of $p$, the
exponent set $S$, the multiplicity $\mu$ and the vanishing of $X_0$: for
$p=3$, $S=\{2,5,7,8\}$ and $y_0=1$, the polynomials
$[2]T^2+T^5+[2]T^7+[2]T^8$ and $[2]T^2+[2]T^5+[2]T^7+T^8$ both have $\mu=1$,
$X_0=0$ and $d=2$ at $y_0$. Substituting into the fixed point equation of
Lemma~\ref{crit:lem:2.4} gives $(\Gamma_*(0),\Phit'(\Gamma_*(0)))\equiv(79,12)$,
resp.\ $(7,0)$, modulo $243$, so $v_p(q_1)=1$, resp.\ $v_p(q_1)\ge5$, and
Theorem~\ref{crit:thm:1.3}(d) gives $u^\chi_m=3^m$, resp.\ trivial layers for
$m\le3$.
\end{remark}

\subsection{The coordinates $\ell+1,\dots,2\ell-1$}\label{crit:sec:layers}

\begin{theorem}\label{crit:thm:1.4}
Let $g$ have departure $\ell$. For $0\le m\le\ell-1$, $M_m=K_{m-1}$. That is,
adjoining coordinate $\ell+1+m$, $0\le m\le\ell-2$, is the layer
$K_m/K_{m-1}$. It is trivial if $m<j-1$, and totally ramified of degree $p$
with upper orbit break $u^\chi_m$ in $F$-units if $m\ge j-1$. In $K$-units the
lower breaks of the nontrivial steps are $b_{j-1}=du^\chi_{j-1}$ and
$b_m=b_{m-1}+dp^{m-j+1}(u^\chi_m-u^\chi_{m-1})$.
\end{theorem}

\begin{proof}
The equation of Section~\ref{crit:sec:departure},
$E=(1+px)\sigma E+\sum_{k\ge2}p^{(k-1)\ell}\eta^{k-1}\kappa_k(\sigma E)^k$, holds
without any hypothesis, and the sum lies in $p^\ell W\subseteq V^\ell W$. The
unit $A$ satisfies $A=(1+px)\sigma A$, because $c_1=[\tau_0^p](1+px)$ and
$[\lambda]^{p-1}[\tau_0]^p=1$. So $\varrho=E/A$ satisfies
$\varrho\equiv\sigma\varrho\bmod V^\ell$, that is,
$\varrho\bmod V^\ell\in W_\ell(\Fp)$, and $\varrho\equiv1\bmod V$. By
Lemma~\ref{crit:lem:2.2} and its proof, $M_m$ is generated over $K$ by
$E\bmod V^{m+1}$, hence by $A\bmod V^{m+1}$. So $M_m=K_{m-1}$. The step
$M_{m+1}/M_m$ for $m\le\ell-2$ is the layer of $\psi\bmod p^{m+1}$ over
$\psi\bmod p^m$, and the lower breaks follow from the upper breaks of the
$\Zp$-tower by Lemma~\ref{gen:lem:orbit}(3).
\end{proof}

\subsection{The weight-one vector}\label{crit:sec:weightone}

Lemma~\ref{crit:lem:2.6} holds, with the same proof, over $K=k((\varpi_K))$,
$\varpi_K=\varpi^{1/d}$, with $t_K=[\varpi_K]$, so that $t=t_K^d$. Exponents
and breaks are then in $K$-units, and $[\lambda_1]=t_K^{-ph_0}$. With the data
of Section~\ref{grp:sec:1} at $g_0=g_*$,
$f_1L=\gamma_2L=D^{(2)}\Phit(g_*)[\lambda]A/\tau$. By Lemma~\ref{crit:lem:2.5}
and \eqref{crit:eq:2.6}, $[\lambda]A=[\lambda_1]c\,e^{pB}v$. Hence
\begin{equation}\label{crit:eq:2.7}
 f_1L=\mathfrak s\,e^{pB},\qquad
 \mathfrak s:=c\,v\,\frac{D^{(2)}\Phit(\Gamma_*(T))}{\mathcal Q(T)U(T)}[\lambda_1]\in W(K^{\rm perf}),
\end{equation}
with $1/\mathcal Q(T)=T^{-\mu}(1+\sum_iq_iT^{-i})^{-1}$, a convergent series in
$T^{-1}=t^{-1}E^{-1}$. Let $u^w_a=u_a(\mathfrak s)/d$, the breaks of the
Artin--Schreier--Witt character of $\mathfrak s$ over $K$ in $F$-units, and
$-\infty$ if the character is trivial modulo $p^{a+1}$.

\begin{proposition}\label{crit:prop:2.9}
Let $p\nmid\mu$. If $X_0=0$, then $u_a(\mathfrak s)=Dp^a$ for all $a\ge0$. If
$X_0\ne0$, then $u_0(\mathfrak s)=D$ and $u_a(\mathfrak s)=p^a(D+d)-d$ for
$a\ge1$. In $F$-units these are $\rho p^a$, resp.\ $\rho$ and
$p^a(\rho+1)-1$.
\end{proposition}

\begin{proof}
Modulo $p$, $D^{(2)}\Phit(\Gamma_*(T))$ is
$D^{(2)}\Phit(y)=\frac12\Phit''(y)=\frac{\mu e_0}2\pi^{\mu-1}(1+O(\pi))$, of
order exactly $\mu-1$ in $\varpi$. By Weierstrass,
$D^{(2)}\Phit(\Gamma_*(T))=P_2(T)U_2(T)$ with $P_2$ distinguished of degree
$\mu-1$ and $U_2$ a unit. So
\begin{gather*}
 \mathfrak s=[\lambda_1]T^{-1}\mathsf w(T)\mathsf R(T^{-1}),\qquad
 \mathsf w=cvU_2/U=\sum_{n\ge0}\mathsf w_nT^n\in W(k)[[T]]^\times,\\
 \mathsf R=\frac{P_2(T)}{T^{\mu-1}}\cdot\frac{T^\mu}{\mathcal Q(T)}=1+\sum_{i\ge1}\varrho_iT^{-i},
\end{gather*}
with $v_p(\varrho_i)\ge\lceil i/\mu\rceil$. Indeed a term $T^{-i}$ of the
product comes from $n$ factors of the form $q_jT^{-j}$, with $i\le n\mu$ and
valuation at least $n$, possibly times a non-leading term of $P_2$, and then
$i\le(n+1)\mu-1$ and the valuation is at least $n+1$. So
$\mathfrak s=\sum_{n,i\ge0}\mathsf w_n\varrho_i[\lambda_1]T^{n-1-i}$ with
$\varrho_0=1$, and we apply Lemma~\ref{crit:lem:2.6}(4) over $K$.

\emph{$X_0=0$}, so $T=t=t_K^d$. The monomial $(n,i)$ is
$\mathsf w_n\varrho_it_K^{-\beta}$ with $\beta=D+d(i-n)\in\Z$, of valuation
$e\ge\lceil i/\mu\rceil$, so $b_a\le\beta p^{a-e}$. For $i=0$,
$b_a\le(D-dn)p^a$, with equality only for $n=0$, where the coefficient
$\mathsf w_0$ is a unit and $D$ is prime to $p$. For $i\ge1$, with
$e_i=\lceil i/\mu\rceil\ge1$, $b_a\le(D+de_i\mu)p^{a-e_i}<Dp^a$, because $d\mu<D$
and $e_i\le p^{e_i}-1$. The maximum $Dp^a$ is attained once.

\emph{$X_0\ne0$.} Here $T^{s'}=t^{s'}E^{s'}$ with
$E^{s'}=\sum_{r\ge0}\binom{s'}r(E-1)^r$, and by \eqref{crit:eq:2.4} $E-1$ is a
sum of monomials of type $i'\ge1$. A monomial of $\mathfrak s$ is labelled by
$(n,i)$, $r\ge0$ and types $i'_1,\dots,i'_r$, with $J=\max i'_l$ ($J=0$ if
$r=0$). Its $K$-exponent satisfies $\beta\le D+d(i-n)+dr(1-p^{-J})$ with
$p^J\beta\in\Z$, so $a(\beta)\le p^J(D+d(i-n+r))-dr$, and its valuation is
$e\ge e_i+J+\max(r-1,0)$ with $e_0=0$. (a) $r=0$: as before $b_a\le Dp^a$, with
equality only for $(n,i)=(0,0)$. (b) $i=0$, $r=1$:
$b_a\le\big(p^J(D+d-dn)-dk\big)p^{a-J}\le p^a(D+d)-d$, with equality if and only
if $n=0$, $J=a$ and $k=1$. This monomial is
$-\mathsf w_0C_{1/p^a}[X_0^{1-p^{-a}}][\lambda_1]t^{-2+p^{-a}}$, of valuation
exactly $a$ and $K$-exponent $D+d-dp^{-a}$, and for $a\ge1$,
$a(\beta)=p^a(D+d)-d$ is prime to $p$. (c) $i=0$, $r\ge2$:
$b_a\le(D+dr)p^{a-r+1}\le(D+2d)p^{a-1}<Dp^a$. (d) $i\ge1$, $r\ge1$:
$b_a\le(D+de_i\mu+dr)p^{a-e_i-r+1}\le(D+d\mu+d)p^{a-1}<Dp^a$, because
$e_i\le p^{e_i-1}$, $r\le p^{r-1}$ and $d\mu+d<D(p-1)$. For $a\ge1$ the maximum
$p^a(D+d)-d>Dp^a$ is attained exactly once. For $a=0$ only the monomials with
$e=0$ count, that is, $r=0$ and $i=0$, and the maximum is $D$.
\end{proof}

\subsection{The first wild step of a branch of departure one}\label{crit:sec:first}

\begin{theorem}\label{crit:thm:1.6}
Let $g$ have departure $1$ and parameter $\bar\eta$. Then $M_1=K(Q_0)$ with
$Q_0-Q_0^p=x_0+\bar\eta\,\tilde\kappa_{2,0}^{\,p}$. The step is trivial or totally
ramified of degree $p$, and its break is the reduced pole $b(\bar\eta)$ in $K$
of $x_0+\bar\eta\tilde\kappa_{2,0}$. Let $w$ be the reduced pole of
$\tilde\kappa_{2,0}$ in $K$, so $w=D$ if $p\nmid\mu$, and let $u=du^\chi_0$ if
$j=1$ and $u=0$ if $j\ge2$. If $d\ge2$ or $u\ne w$, then $b(\bar\eta)=\max(u,w)$
for every $\bar\eta$. If $d=1$ and $u=w>0$, then $b(\bar\eta)=w$ for all
$\bar\eta$ except at most one, for which it is smaller.
\end{theorem}

\begin{proof}
The equation is coordinate $0$ of \eqref{crit:eq:2.1} for $\ell=1$: the terms
$k\ge3$ carry $p^{k-2}$, and $\kappa_{2,0}=\tilde\kappa_{2,0}^p$. By
Lemma~\ref{crit:lem:2.2}, $M_1=K(Q_0)$. Modulo $\wpAS(K)$,
$\tilde\kappa_{2,0}^p\equiv\tilde\kappa_{2,0}$. Since $k$ is algebraically
closed, $O_K\subset\wpAS(K)$. So the class of an element of $K$ is its reduced
polar part $\sum_{a>0,\,p\nmid a}r_a\varpi_K^{-a}$. The extension is trivial if
this vanishes, and otherwise totally ramified with break the largest $a$ with
$r_a\ne0$ (Lemma~\ref{gen:lem:1.4}).

\emph{The class of $x_0$.} Writing $A=1+V\sigma Q^A$ in $A=(1+px)\sigma A$ gives
$Q^A_0-(Q^A_0)^p=x_0$, so $K(\wpAS^{-1}x_0)=K(A\bmod V^2)=K_0$. By
Theorem~\ref{crit:thm:1.2} its reduced pole is $u$. As $x_0\in F$, its reduced
polar part has $K$-exponents divisible by $d$. \emph{The class of
$\tilde\kappa_{2,0}=\lambda D^{(2)}\Phit(y)/\Phit'(y)$.} Its $K$-exponents are
$\equiv ph_0\bmod d$, and so are those of its reduced polar part, up to the
unit factors $p^{-e}$ modulo $d$. Also $\gcd(ph_0,d)=1$. So for $d\ge2$ the two
reduced polar parts have disjoint supports, and the reduced pole of the sum is
$\max(u,w)$ for every $\bar\eta\ne0$. For $d=1$: if $u\ne w$ the same holds,
and if $u=w>0$ the leading coefficients $r,r'\in k^\times$ cancel for at most
one $\bar\eta\in\Fp^\times$, namely when $r+\bar\eta r'=0$. If $p\nmid\mu$, then
$\tilde\kappa_{2,0}$ has pole exactly $D$, prime to $p$, by
\eqref{crit:eq:2.3}, so $w=D$.
\end{proof}

\subsection{Orbits and the step identity}\label{crit:sec:orbits}

Let $I\subset\cA$ be the image of $\Gal(\bar F/F)$ acting on $\Sol$ in the chart
$z=z_{g_*}$ of Section~\ref{grp:sec:2} at the formal branch. It is the inertia
group at a place over $y_0$ of the Galois closure of the whole tower. Every
$h\in I$ fixes $0$, and the solutions of departure $\ell$ are the $z$ with
$v_p(z)=\ell$. Since $k$ is algebraically closed, the places of $k_N$ over
$y_0$ are the orbits of $I$ on $p\Zp/p^N$, and the ramification index of a
place is the size of its orbit. Let $I_N=I\cap\Nott(\Zp)$, the image of
$\Gal(\bar F/K_\infty)$.

\begin{lemma}[Orbits are balls]\label{crit:lem:6.1}
Let $\cA_0^+=\{h\in\cA:h(0)=0,\ h'(0)\equiv1\bmod p\}$ and $z\in p\Zp$,
$z\ne0$.
\begin{enumerate}
\item For $h\in\cA_0^+$ with $h(z)\ne z$, the closure of $\{h^{\circ n}(z):n\ge0\}$
is the ball $z+p^e\Zp$, where $e=v_p(h(z)-z)$.
\item For a closed subgroup $H\subseteq\cA_0^+$ the orbit $Hz$ is the ball
$z+p^{e_H(z)}\Zp$ with $e_H(z)=\min_{h\in H}v_p(h(z)-z)$, and $\{z\}$ if $H$
fixes $z$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $\ell=v_p(z)$. Then $h(z)\equiv h'(0)z\bmod p^{2\ell}$, so
$e\ge\ell+1\ge2$. Put $f(s)=(h(z+p^es)-z)/p^e$ for $s\in\Zp$. Then $f$ maps
$\Zp$ to itself, $f^{\circ n}(0)=(h^{\circ n}(z)-z)/p^e$, and
\begin{gather*}
 f(s)=u+h'(z)s+\sum_{k\ge2}\frac{h^{(k)}(z)}{k!}p^{e(k-1)}s^k=s+u+p\,g(s),\\
 u=\frac{h(z)-z}{p^e}\in\Zp^\times ,
\end{gather*}
where $g\in\Zp\langle s\rangle$ is a convergent power series with $g\equiv g_1s$
modulo $p\Zp\langle s\rangle$. Indeed $h'(z)\equiv h'(0)\equiv1\bmod p$, and the
coefficients of $s^k$, $k\ge2$, in $pg$ are divisible by $p^e$ with $e\ge2$.
Modulo $p^2$, $f\equiv(1+pg_1)s+u$ is affine, so
$f^{\circ p}\equiv(1+pg_1)^ps+u\sum_{i<p}(1+pg_1)^i\equiv s+pu$. Suppose
$F_r=f^{\circ p^r}$, $r\ge1$, has the form $F_r=s+p^r\mathsf U$ with
$\mathsf U\in\Zp\langle s\rangle$ and $\mathsf U\equiv u_r\bmod p$ for a unit
constant $u_r$. The Hasse derivatives $D^{(k)}\mathsf U$, $k\ge1$, are
$\equiv0\bmod p$, so $\mathsf U\circ(s+p^r\mathsf V)\equiv\mathsf U\bmod p^{r+1}$ for
every $\mathsf V\in\Zp\langle s\rangle$. Hence
$\mathsf U\circ F_r^{\circ i}\equiv\mathsf U\bmod p^{r+1}$, and
$F_r^{\circ p}=s+p^r\sum_{i<p}\mathsf U\circ F_r^{\circ i}\equiv s+p^{r+1}\mathsf U\bmod p^{2r+1}$.
So $f^{\circ p^{r+1}}=s+p^{r+1}\mathsf U'$ with $\mathsf U'\equiv u_r\bmod p$.
Thus for every $r\ge0$, $f^{\circ p^r}$ acts on $\Z/p^{r+1}$ as the translation
by $p^ru_r$ with $u_r$ a unit, and by induction on $r$ the orbit of $0$ under
$f$ meets every class modulo $p^{r+1}$.

(2) $Hz$ is compact, contained in $z+p^{e_H(z)}\Zp$ by definition, and contains
the closure of the $\langle h\rangle$-orbit for an $h$ attaining the minimum,
which is that ball by (1).
\end{proof}

When the steps of a branch are not Galois over $F$, the upper orbit break of a
step and its lower break are related as follows.

\begin{lemma}\label{crit:lem:5.0}
Let $g$ be a branch, and consider a step at which adjoining a coordinate gives
a cyclic extension of degree $p$ with break $b$. Let $E$ and $\delta$ be the
ramification index over $F$ and the different exponent of the shorter prefix,
in its own normalization. Then the new different exponent is
$\delta'=p\delta+(p-1)(b+1)$, and the upper orbit break $U$ of the step, in
$F$-units, satisfies
\begin{equation}\label{crit:eq:5.0}
 U=\frac{b+1+\delta}E-1 .
\end{equation}
The positive upper orbit breaks of successive nontrivial steps increase
strictly, and after a nontrivial step every later step is nontrivial.
\end{lemma}

\begin{proof}
The first identity is the transitivity of the different. Work in a finite
local Galois closure of the longer prefix, with group $G$ and prefix
stabilizers $H'\subset H$, $[H:H']=p$, $H'\triangleleft H$. The upper groups act
on labels modulo the two powers of $p$ through the chart. Let $U$ be the last
positive upper number moving the longer prefix, which exists since $p\mid E'$.
At $U$ the shorter prefix is fixed. Indeed, if it moved, a lift of a moving
element in the wild inertia would, by the power calculation in the proof of
Lemma~\ref{crit:lem:6.1}, have a $p$-th power that still moves the longer
prefix. This is impossible, since a positive ramification quotient at a jump
has exponent $p$: in lower numbering at an integer $i>0$ the leading
coefficient of $h(s)-s$ at degree $i+1$ in a uniformizer $s$ embeds that
quotient in the additive residue group. So if $x$ is the lower number
corresponding to $U$, then $G_x\subset H$ and $G_x\not\subset H'$, while
$G_{x+}\subset H'$. Lower numbering restricts to $H$, so the break of $H/H'$ is
$b=\varphi_H(x)$ by the upper numbering on quotients. For $g\notin H$,
$i(g)-1<x$. Subtracting the Herbrand sums gives
\[
 EU-b=\frac1{|H|}\sum_{g\notin H}(i(g)-1)=\delta-(E-1),
\]
the last equality by subtracting the different sums for $G$ and $H$ and using
transitivity. This is \eqref{crit:eq:5.0}. The same argument shows that the
positive upper numbers of successive nontrivial steps increase strictly. After
a nontrivial step every later step is nontrivial, by the same power
calculation on the wild inertia.
\end{proof}

\subsection{The stratum $X_0\ne0$, $\mu\le p-2$}\label{crit:sec:stratum}

In this subsection $y_0$ is a critical place with $X_0\ne0$ and $\mu\le p-2$.
So $d\ge2$, $p\nmid\mu$ and $p\nmid D$. We show that every step of every branch
is then given in closed form. The method is that of
Section~\ref{gen:sec:3.3}: a triangular conjugation removes the inverse
Frobenius twists from \eqref{crit:eq:2.1}, the poles of the new variable are
small, and its differentials are dominated by one term. In this subsection the
letters $T$, $T_j$, $K_j$, $c$ and the weights are those of the conjugation
scheme.

\emph{Monomials.} The base letters are $x$, $\tilde\kappa_k$ ($2\le k\le n$) and
a symbol $\mathbf Y$. A monomial is a product of twisted letters
$\sigma^b(L')$, $b\in\Z$, with a coefficient in $\Zp$. In \eqref{crit:eq:2.1},
$x$ occurs with twist $0$ and $\kappa_k=\sigma\tilde\kappa_k$ with twist $1$. For
a monomial $M$ let $b_{\min}(M)$ be its least twist, and call $M$
\emph{positive} if $b_{\min}(M)\ge1$. Group the right side of
\eqref{crit:eq:2.1} by the explicit power $p^s$: for $s=0$, the terms $x$ and,
if $\ell=1$, $\eta\kappa_2$; type A ($s=1$), the term $x\sigma Q$; type B
($s=(k-1)\ell-1+i\ge1$), the terms $\binom ki\eta^{k-1}\kappa_k(\sigma Q)^i$,
$k\ge2$, $0\le i\le k$.

\emph{The scheme.} Define polynomials $T_j$ and $K_j$ in the twisted letters,
$j\ge0$, as follows. Substitute $\sigma Q=\sigma\mathbf Y+\sum_{v\ge0}p^v\sigma K_v$
into the right side of \eqref{crit:eq:2.1}, and let $p^jT_j$ collect the
products in which $s$ plus the orders $v$ of the chosen summands is $j$, an
occurrence of $\sigma\mathbf Y$ having order $0$. Then $T_j$ involves only
$K_v$ with $v<j$, since every occurrence of $\sigma Q$ lies in a term with
$s\ge1$. For each monomial $T$ of $T_j$ put
\[
 K_j:=-\sum_T\sum_{a=1}^{j+b_{\min}(T)}\sigma^{-a}T .
\]
So $T_0=x$ ($+\eta\kappa_2$ if $\ell=1$), and $K_0=0$ (resp.\ $-\eta\tilde\kappa_2$).
Every monomial $M$ of $\sigma K_v$, and $M=\sigma\mathbf Y$ with $v=0$, satisfies
$1-v\le b_{\min}(M)\le1$. Indeed, by induction, a monomial $T$ of $T_j$, $j\ge1$,
contains $x$ (twist $0$) or some $\kappa_k$ (twist $1$), and inputs $M_h$ of
orders $v_h\le j-s\le j-1$ with $b_{\min}(M_h)\ge1-v_h\ge2-j$. So
$1-j\le b_{\min}(T)\le1$, the sum over $a$ runs over $1\le a\le j+b_{\min}(T)$
with $j+b_{\min}(T)\ge1$, and $\sigma^{1-a}T$ has least twist in $[1-j,1]$. Since
$(1-\sigma)\sum_{a=1}^A\sigma^{-a}T=\sigma^{-A}T-T$, we get the identity of
polynomials
\[
 \Big(\mathbf Y+\sum_jp^jK_j\Big)-\sigma\Big(\mathbf Y+\sum_jp^jK_j\Big)-\sum_jp^jT_j
 =\mathbf Y-\sigma\mathbf Y-\sum_j\sum_{T\in T_j}p^j\sigma^{-(j+b_{\min}(T))}T,
\]
and $p^j\sigma^{-(j+b)}T=V^j\sigma^{-b}T$, where $\sigma^{-b_{\min}(T)}T$ has all
twists $\ge0$ and at least one untwisted letter. Also
$p^jK_j=\sum V^j\sigma^{j-a}T$ with $j-a\ge-b_{\min}(T)$, so only nonnegative
twists occur.

\begin{lemma}\label{crit:lem:3.1}
There is a unique $Y'\in W(N)$ with $Q=Y'+\sum_{j\ge0}p^jK_j(Y')$. The difference
$Q_i-Y'_i$ is a polynomial over $K$ in $Y'_0,\dots,Y'_{i-1}$, so
$M_m=K(Y'_0,\dots,Y'_{m-1})$, and
\begin{equation}\label{crit:eq:3.1}
 Y'-\sigma Y'=x+[\ell=1]\,\eta\tilde\kappa_2+\sum_{j\ge1}V^j\mathcal P_j(Y'),\qquad
 \mathcal P_j=\sum_{T\in T_j}\sigma^{-b_{\min}(T)}T .
\end{equation}
\end{lemma}

\begin{proof}
For $j\ge1$, coordinate $i$ of $p^jK_j(\mathbf Y)=V^j(\cdots)$ depends only on the
coordinates of $\mathbf Y$ of index less than $i$, since the twists are
nonnegative, and $K_0\in W(K)$. Solve coordinate by coordinate. Then
\eqref{crit:eq:2.1} and the telescoping identity give \eqref{crit:eq:3.1}. For
$j=0$, $T=x$ stays, and $T=\eta\kappa_2$, with $b_{\min}=1$, becomes
$\sigma^{-1}T=\eta\tilde\kappa_2$.
\end{proof}

\emph{Weights.} Let $c$ be a function on base letters with values in
$\Q_{\ge0}$. For a monomial $M=\prod_h\sigma^{b_h}L'_h$ of order $j$ put
$w_c(M)=\sum_hc(L'_h)p^{b_h}$ and $\varpi_{c,j}(M)=w_c(M)p^{-b_{\min}(M)-j}$.
Then $\varpi_{c,j}(\sigma^aM)=\varpi_{c,j}(M)$, the inputs $\sigma\mathbf Y$ and,
for $\ell=1$, $\kappa_2$ have $\varpi_{c,0}=c(\mathbf Y)$ and $c(\tilde\kappa_2)$,
and if the letters lie in $\fil_{c(L')}$ then
$V^j\sigma^{-b_{\min}(T)}T\in\fil_{\varpi_{c,j}(T)}$.

\begin{lemma}\label{crit:lem:3.2}
Let $T$ be a monomial of $T_j$, $j\ge1$, with inputs $M_h$, monomials of
$\sigma K_{v_h}$ or $\sigma\mathbf Y$ with $v_h=0$.
\begin{enumerate}
\item Type A, $T=xM$ with $j=v+1$: if $M$ is positive,
$\varpi_{c,j}(T)=c(x)p^{-j}+\varpi_{c,v}(M)$, and otherwise
$\varpi_{c,j}(T)\le c(x)p^{-2}+\varpi_{c,v}(M)p^{-1}$.
\item Type B, $T=\kappa_k\prod_{h=1}^iM_h$:
$\varpi_{c,j}(T)\le p^{-s}\big(c(\tilde\kappa_k)+\sum_h\varpi_{c,v_h}(M_h)\big)$
with $s=(k-1)\ell-1+i$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $b_0=b_{\min}(T)$ and note $w_c(M_h)=\varpi_{c,v_h}(M_h)p^{b_{\min}(M_h)+v_h}$.
Type A with $M$ positive: $b_{\min}(M)=1$, $b_0=0$ and
$w_c(M)=\varpi_{c,v}(M)p^j$. With $M$ not positive: $b_0=b_{\min}(M)\ge2-j$, so
$c(x)p^{-b_0-j}\le c(x)p^{-2}$ and $w_c(M)p^{-b_0-j}=\varpi_{c,v}(M)/p$. Type B:
$j=s+\sum v_h$ and $b_0\ge1-\max v_h\ge1-(j-s)$, so the letter $\kappa_k$
contributes $c(\tilde\kappa_k)p^{1-b_0-j}\le c(\tilde\kappa_k)p^{-s}$. An input
$M_h$ contributes $\varpi_{c,v_h}(M_h)p^{(b_{\min}(M_h)+v_h)-(b_0+j)}$, and
$b_{\min}(M_h)+v_h\le b_0+j-s$. If $b_0=1$ this is $v_h\le\sum v$. If
$b_0=b_{\min}(M_{h^*})$, it is an equality for $h=h^*$ up to
$\sum_{h\ne h^*}v_h\ge0$, and for $h\ne h^*$ it follows from
$b_{\min}(M_h)\le1\le b_{\min}(M_{h^*})+v_{h^*}$.
\end{proof}

\begin{lemma}\label{crit:lem:3.3}
Put $a=\max(p\mu,\ \mu+\alpha_2)$ with $\alpha_2=\mu\frac{2p-1}{p-1}$. Then
$a<p(p-1)$. If $Y'\in\fil_{a/p}$, every term of the right side of
\eqref{crit:eq:3.1} lies in $\fil_a$, and in fact $Y'\in\fil_{a/p}$.
\end{lemma}

\begin{proof}
We have $p\mu\le p(p-2)$, and
$\mu+\alpha_2=\mu\frac{3p-2}{p-1}\le\frac{(p-2)(3p-2)}{p-1}<p(p-1)$ because
$p^3-5p^2+9p-4>0$ for $p\ge3$. Take $c(x)=p\mu$, $c(\tilde\kappa_k)=\alpha_k$ and
$c(\mathbf Y)=a/p$, by Lemma~\ref{crit:lem:2.1} and \eqref{crit:eq:2.3}. Note
$a/p\le\alpha_2$ and $\alpha_k\le(k-1)\alpha_2$. Positive monomials: the inputs
$\sigma\mathbf Y$ and $\kappa_2$ have $\varpi\le\alpha_2$, and a positive $T$ of
order at least $1$ is of type B with positive inputs, so by induction
$\varpi(T)\le p^{-s}(k-1+i)\alpha_2\le\alpha_2$, since $s\ge n':=k-2+i\ge1$ and
$(n'+1)/p^{n'}\le\frac23$. All monomials of order $j\ge1$ have
$\varpi\le C:=\mu+\alpha_2$: type A with positive $M$ gives at most
$\mu p^{1-j}+\alpha_2\le C$, with non-positive $M$ at most $(\mu+C)/p\le C$, and
type B at most $p^{-s}(\alpha_k+iC)\le(n'+1)C/p^{n'}\le C$. Since $C\le a$,
$x\in\fil_{p\mu}$ and $\tilde\kappa_2\in\fil_{\alpha_2}$, all terms lie in
$\fil_a$.

For the last claim use induction on the coordinate $m$. Let
$Y'_{<m}=(Y'_0,\dots,Y'_{m-1},0,\dots)$. Coordinate $m$ of
$(Y'-\sigma Y')-(Y'_{<m}-\sigma Y'_{<m})$ is $Y'_m-Y_m'^{\,p}$, so
\begin{equation}\label{crit:eq:3.2}
\begin{gathered}
 Y'_m-Y_m'^{\,p}=\mathfrak B_m,\\
 \mathfrak B_m:=\text{coordinate $m$ of }
 \big(\text{right side of \eqref{crit:eq:3.1}}\big)-\big(Y'_{<m}-\sigma Y'_{<m}\big)\in M_m,
\end{gathered}
\end{equation}
where only $Y'_0,\dots,Y'_{m-1}$ occur on the right. If these have poles at most
$(a/p)p^i$, the right side lies in $\fil_a$ through coordinate $m$, so
$\pole(\mathfrak B_m)\le ap^m$ and $\pole(Y'_m)\le ap^{m-1}$.
\end{proof}

Also $Y'_0-Y_0'^{\,p}=x_0+[\ell=1]\eta\tilde\kappa_{2,0}$ has pole at most
$\max(p\mu,\rho)=p\mu$, so
\begin{equation}\label{crit:eq:3.3}
 \pole(Y'_0)\le\mu .
\end{equation}

\emph{Differential weights.} Put $c^0(x)=p\mu$, $c^0(\tilde\kappa_k)=(k-1)\rho$ and
$c^0(\mathbf Y)=\mu$, bounds for the poles of the zeroth coordinates by
Lemma~\ref{crit:lem:2.1}, \eqref{crit:eq:2.3} and \eqref{crit:eq:3.3}. Put
$\mathsf d(x)=p$, $\mathsf d(\tilde\kappa_k)=(k-1)\rho+1$, and let
$\mathsf d(\mathbf Y)=\mathsf d_Y$ be a number with
\begin{equation}\label{crit:eq:4.1}
 \pole(\partial_{n'}Y')\le p^{n'}\mathsf d_Y\quad\text{for all }n'<m ,
\end{equation}
an induction hypothesis at the level $m$ under study. By
Lemmas~\ref{crit:lem:2.1} and~\ref{crit:lem:2.3} the letters satisfy
$\pole(\partial_{n'}L')\le p^{n'}\mathsf d(L')$. For a monomial
$M=\prod\sigma^{b_h}L'_h$ of order $j$ with $b_0=b_{\min}(M)$ put
\begin{gather*}
 \mathsf D_j(M)=p^{-j}\max_{h:\,b_h=b_0}\Big(\sum_{h'\ne h}c^0(L'_{h'})p^{\,b_{h'}-b_0}+\mathsf d(L'_h)\Big),\\
 \varpi^0_j(M)=\varpi_{c^0,j}(M).
\end{gather*}
By Lemma~\ref{crit:lem:1.1}, twisted factors are killed and a factor
$\sigma^bL'$ has zeroth coordinate $L_0'^{p^b}$, so for $1\le j\le m$
\begin{equation}\label{crit:eq:4.2}
 \pole\,\partial_{m-j}\big(\sigma^{-b_{\min}(T)}T\big)\le p^m\mathsf D_j(T).
\end{equation}
The functions $\mathsf D_j$ and $\varpi^0_j$ are invariant under
$M\mapsto\sigma^aM$. For the inputs, $\varpi^0_0(\sigma\mathbf Y)=\mu$,
$\mathsf D_0(\sigma\mathbf Y)=\mathsf d_Y$, and for $\ell=1$,
$\varpi^0_0(\kappa_2)=\rho$, $\mathsf D_0(\kappa_2)=\rho+1$.

\begin{lemma}\label{crit:lem:4.1}
Let $T$ be a monomial of $T_j$, $j\ge1$.
\begin{enumerate}
\item Type A, $T=xM$: if $M$ is positive, $\mathsf D_j(T)=\varpi^0_v(M)+p^{1-j}$. If
$M$ is not positive, then $j\ge2$ and
$\mathsf D_j(T)\le\max\big((\mu+\mathsf D_v(M))/p,\ \varpi^0_v(M)/p+p^{1-j}\big)$.
\item Type B with $i=0$: $T=\kappa_k$ and $\mathsf D_j(T)=((k-1)\rho+1)p^{-j}$.
Type B with $i\ge1$:
$\mathsf D_j(T)\le p^{-s}\big((k-1)\rho+1+(i-1)\mathsf U+\max(\mathsf U,\mathsf D_I)\big)$,
where $\mathsf U$ and $\mathsf D_I$ bound $\varpi^0$ and $\mathsf D$ of the inputs.
\end{enumerate}
\end{lemma}

\begin{proof}
Type A with $M$ positive: only $x$ is untwisted in $T$, so the bracket is
$w_{c^0}(M)+p=\varpi^0_v(M)p^j+p$. With $M$ not positive: $b_0=b_{\min}(M)\ge2-j$.
If the differentiated letter is in $M$, the bracket is
$c^0(x)p^{-b_0}+p^v\mathsf D_v(M)$, giving
$\mu p^{1-b_0-j}+\mathsf D_v(M)/p\le(\mu+\mathsf D_v(M))/p$. If it is $x$, then
$b_0=0$ and the bracket is $w_{c^0}(M)+p=\varpi^0_v(M)p^v+p$. Type B: if the
differentiated letter is $\tilde\kappa_k$, then $b_0=1$ and the bracket is
$\sum_hw_{c^0}(M_h)p^{-1}+\mathsf d(\tilde\kappa_k)$, so
$\mathsf D_j=\sum_h\varpi^0(M_h)p^{v_h-j}+((k-1)\rho+1)p^{-j}\le p^{-s}(i\mathsf U+(k-1)\rho+1)$.
If it lies in $M_{h^*}$, the bracket is
$c^0(\tilde\kappa_k)p^{1-b_0}+\sum_{h\ne h^*}w_{c^0}(M_h)p^{-b_0}+p^{v_{h^*}}\mathsf D_{v_{h^*}}(M_{h^*})$,
and the exponents are bounded as in Lemma~\ref{crit:lem:3.2}, with
$v_{h^*}-j\le-s$.
\end{proof}

\begin{lemma}\label{crit:lem:4.2}
Assume \eqref{crit:eq:4.1} with $\mathsf d_Y\le p+1$, and $\mathsf d_Y\le p$ if
$\ell\ge2$. Put $\mathsf D_*=\max(p-1,3-\frac1p)<p$. Then every monomial $T$ of
order $j\ge1$ has $\mathsf D_j(T)\le\mathsf D_*$, except
$T_{\rm ii}=-\eta x\kappa_2$ for $\ell=1$ and $j=1$, for which
$\mathsf D_1=\rho+1$.
\end{lemma}

\begin{proof}
Recall $\rho<p$, $\rho\le\frac52\mu$ and $\mu\le p-2$. Bounds for $\varpi^0$ come
from Lemma~\ref{crit:lem:3.2} with $c=c^0$.

\emph{Case $\ell\ge2$}, so $s\ge k-1+i$ in type B. Positive monomials have
$\varpi^0\le\mu$: this holds for $\sigma\mathbf Y$, and for type B with positive
inputs $\varpi^0\le((k-1)\rho+i\mu)p^{-(k-1+i)}\le\mu\frac{3(k-1)+i}{3^{k-1+i}}\le\mu$.
All inputs have $\varpi^0\le\mathsf U=2\mu$: type A gives at most $\mu+\mu$,
resp.\ $(\mu+2\mu)/p$, and type B at most $\mu(3(k-1)+2i)3^{-(k-1+i)}\le2\mu$. Now
$\mathsf D$: type A with $M$ positive gives at most $\mu+1\le p-1$, and with $M$ not
positive at most $\max((\mu+p)/p,(2\mu+1)/p)<2$, using $\mathsf D_v(M)\le p$ by
induction. Type B with $i=0$ gives at most $(\rho+1)/p<2$. Type B with $i\ge1$,
with $\mathsf D_I\le p$ from $\mathsf d_Y\le p$ and induction, gives at most
$((k-1)p+1+2ip)p^{-(k-1+i)}<2$.

\emph{Case $\ell=1$}, so $s=k-2+i\ge1$. Positive inputs:
$\varpi^0(\sigma\mathbf Y)=\mu\le\rho$, $\varpi^0(\kappa_2)=\rho$, and a positive
$T$ of order at least $1$ has $\varpi^0\le(k-1+i)\rho p^{-(k-2+i)}\le2\rho/p$. All
inputs have $\varpi^0\le\mathsf U=\mu+\rho<2p-2$: type A gives at most
$\mu p^{1-j}+\rho$, resp.\ $(\mu+\mathsf U)/p$, and type B at most
$(n'+1)\mathsf Up^{-n'}$ with $n'=k-2+i$. The inputs have
$\mathsf D\le\mathsf D_I=p+1\le2p-2$: $\sigma\mathbf Y$ has $\mathsf d_Y$, $\kappa_2$
and $T_{\rm ii}$ have $\rho+1$, and the others are bounded by induction. Now:
type A with $M=\sigma\mathbf Y$ gives $\mathsf D_1=\mu+1\le p-1$, with $M=\kappa_2$
gives $T_{\rm ii}$, with positive $M$ of order $v\ge1$ gives at most
$2\rho/p+1/p<2+\frac1p$, and with non-positive $M$ at most
$\max((\mu+p+1)/p,\ \mathsf U/p+1/p)<2+\frac1p$. Type B with $i=0$ ($k\ge3$) gives
at most $(2\rho+1)/p<2+\frac1p$. Type B with $i\ge1$: for $(k,i)=(2,1)$ it gives at
most $(\rho+1+2p-2)/p<3-\frac1p$, and otherwise $n'\ge2$ and it gives at most
$((k-1)p+1+i(2p-2))p^{-n'}\le(k-1+2i)/p^{n'-1}\le\frac53$.
\end{proof}

By \eqref{crit:eq:3.1} and Lemma~\ref{crit:lem:1.1},
\begin{equation}\label{crit:eq:4.3}
 \partial_mY'=\partial_mx+[\ell=1]\bar\eta\,\partial_m\tilde\kappa_2+\sum_{j=1}^m\sum_{T\in T_j}\partial_{m-j}\big(\sigma^{-b_{\min}(T)}T\big).
\end{equation}
Put $\beta_m=p^{m+1}$ if $\ell\ge2$ or $\mu\le p-3$, and $\beta_m=p^m(\rho+1)$ if
$\ell=1$ and $\mu=p-2$. Note that $\rho+1<p$ if and only if
$p\mu<(p-1)(p-2)$, that is, $\mu\le p-3$, and for $\mu=p-2$,
$\rho+1=p+\frac{p-2}{p-1}>p$.

\begin{proposition}\label{crit:prop:4.3}
For every $m\ge0$, the coefficient of $d\pi$ in $\partial_mY'$ has pole exactly
$\beta_m$ in $F$-units, and so does the coefficient of $d\pi$ in
$dY'_m=d\mathfrak B_m$.
\end{proposition}

\begin{proof}
Induction on $m$, with \eqref{crit:eq:4.1} for $\mathsf d_Y=p$, resp.\
$\rho+1\le p+1$. By \eqref{crit:eq:4.2} and Lemma~\ref{crit:lem:4.2}, every term
of the double sum in \eqref{crit:eq:4.3} except the one from $T_{\rm ii}$ has
pole at most $p^m\mathsf D_*<p^{m+1}\le\beta_m$.

If $\ell\ge2$, $\partial_mx$ has pole exactly $p^{m+1}$ (Lemma~\ref{crit:lem:2.1}).
If $\ell=1$ and $\mu\le p-3$, in addition $\partial_m\tilde\kappa_2$ and the
$T_{\rm ii}$-term have pole at most $p^m(\rho+1)<p^{m+1}$
(Lemma~\ref{crit:lem:2.3}, \eqref{crit:eq:4.2}). If $\ell=1$, $\mu=p-2$ and
$m=0$: $\partial_0Y'=dx_0+\bar\eta\,d\tilde\kappa_{2,0}$, and $\tilde\kappa_{2,0}$
has pole exactly $\rho$, of $K$-order $D$ prime to $p$, so
$d\tilde\kappa_{2,0}$ has pole exactly $\rho+1>p$. If $\ell=1$, $\mu=p-2$ and
$m\ge1$: the $T_{\rm ii}$-term is
$-\bar\eta\,\partial_{m-1}(x\kappa_2)=-\bar\eta\,\kappa_{2,0}^{p^{m-1}}\partial_{m-1}x$,
with $\kappa_{2,0}^{p^{m-1}}=\big(\frac{\Phit''}{2\Phit'}\lambda\big)^{p^m}$. By
Lemmas~\ref{crit:lem:2.1} and~\ref{crit:lem:2.3}, modulo terms of pole at most
$\max(p^{m+1},p^m\rho+1)<p^m(\rho+1)$,
\[
 \partial_mY'\equiv\bar\eta\Big(\frac{\lambda X}{2\Phit'}\Big)^{p^m}\Big(\Phit'''-\frac{\Phit''^2}{\Phit'}\Big)^{p^m}\frac{dX}X ,
\]
since the first term of $\partial_m\tilde\kappa_2$ is
$(\lambda/\Phit')^{p^m}(\frac12\Phit'''X)^{p^m}dX/X$. With $\Phit'=\pi^\mu e$,
$\Phit'''-\Phit''^2/\Phit'=-\mu e\pi^{\mu-2}+\pi^\mu(e''-e'^2/e)$, of order exactly
$\mu-2$. So the pole is exactly $p^m\big(\frac{p\mu}{p-1}+\mu-(\mu-2)\big)=p^m(\rho+1)$.

Finally $dY'_m=\partial_mY'-\sum_{i<m}Y_i'^{\,p^{m-i}-1}dY'_i$, and by
Lemma~\ref{crit:lem:3.3} and induction the $i$-th term has pole at most
$(a/p)(p^m-p^i)+\beta_i$. If $a=p\mu$, this is at most
$\mu p^m+p^{m-1}(\beta_0-\mu)<\beta_m$, because $\mu+(\beta_0-\mu)/p<\beta_0$. If
$a=\mu+\alpha_2>p\mu$, then $p=3$, $\mu=1$ and $a/p=\frac76$, and
$\frac76(3^m-3^i)+\beta_03^i\le3^m(\frac76+\frac{\beta_0-7/6}3)<3^m\beta_0$ for
$\beta_0\in\{3,\frac72\}$. Finally $d\mathfrak B_m=dY'_m$ by \eqref{crit:eq:3.2}.
\end{proof}

\begin{theorem}[Every step in the stratum]\label{crit:thm:1.5}
Let $y_0$ be a critical place with $X_0\ne0$ and $\mu\le p-2$, and let $g$ have
departure $\ell$. For every $m\ge0$, adjoining coordinate $\ell+1+m$ is a
totally ramified cyclic step of degree $p$ with the single break, in the
normalization of $M_m$,
\begin{gather*}
 b_m=d\,\frac{p^{2m+2}-1}{p+1}\quad\text{if }\ell\ge2\text{ or }\mu\le p-3,\\
 b_m=D+d(\rho+1)\frac{p(p^{2m}-1)}{p+1}\quad\text{if }\ell=1\text{ and }\mu=p-2 .
\end{gather*}
The upper orbit breaks of $M_r/F$ are $0$ (tame) and $u_m=p^{m+1}-1$,
$0\le m<r$, resp.\ $u_m=p^m(\rho+1)-1$ when $\ell=1$ and $\mu=p-2$. In the first
case they do not depend on $\mu$, $\ell$ or $\Phi$.
\end{theorem}

For $p=3$ and $\ell=1$ the second case occurs, with $b_m=5,47,425,\dots$.

\begin{proof}
By induction on $m$, $M_m/F$ is totally ramified of degree $dp^m$. Let
$a_m=\ord_{M_m}(d\pi)$, so $a_0=d-1$. In the normalization of $M_m$,
$\mathfrak B_m$ has raw pole at most $dp^m\cdot ap^m$ by Lemma~\ref{crit:lem:3.3},
and $d\mathfrak B_m$ has pole $b_m+1$ with $b_m:=dp^m\beta_m-a_m-1$ by
Proposition~\ref{crit:prop:4.3}. If
\begin{equation}\label{crit:eq:5.1}
 b_m>d\,a\,p^{2m-1},
\end{equation}
Lemma~\ref{gen:lem:1.4} applies to $Y'_m-Y_m'^{\,p}=\mathfrak B_m$: the step
$M_{m+1}/M_m$ is totally ramified cyclic of degree $p$ with break $b_m$, and
$a_{m+1}=pa_m+(p-1)(b_m+1)$. Eliminating $a_m$ gives $b_0=d(\beta_0-1)$ and
$b_{m+1}-b_m=dp^{m+1}(\beta_{m+1}-\beta_m)$.

In the first case, $\beta_m=p^{m+1}$, so
$b_m=d(p-1)(1+p^2+\dots+p^{2m})=d(p^{2m+2}-1)/(p+1)$. Condition
\eqref{crit:eq:5.1} reads $ap^{2m-1}(p+1)<p^{2m+2}-1$, and it holds because
$a<p(p-1)$ gives $a(p+1)p^{2m-1}<p^{2m+2}-p^{2m}\le p^{2m+2}-1$.

In the second case, $\ell=1$, $\mu=p-2$, $d=p-1$ and $\beta_m=p^m(\rho+1)$. Then
$b_0=d\rho=D$ and $b_m=D+d(\rho+1)\frac{p(p^{2m}-1)}{p+1}$. For $m=0$,
\eqref{crit:eq:5.1} reads $\rho>a/p$, which holds since
$a/p\le\max(\mu,\frac76)<\rho$. For $m\ge1$,
$b_m/d=(\rho+1)\frac{p^{2m+1}}{p+1}+\frac{\rho-p}{p+1}>\frac{p^{2m+2}}{p+1}-\frac1{p^2-1}\ge ap^{2m-1}$,
because $\rho+1>p$, $\rho-p=-\frac1{p-1}$, and $a\le p^2-p-1$ gives
$a(p+1)p^{2m-1}\le p^{2m+2}-2p^{2m}-p^{2m-1}$.

By Lemma~\ref{crit:lem:3.1}, $M_m=K(Y'_0,\dots,Y'_{m-1})$, which gives the step
breaks. The tower $K=M_0\subset M_1\subset\cdots$ has increasing step breaks,
so by Lemma~\ref{gen:lem:orbit}(3) the upper orbit breaks over $K$ are $b_0$
and $b_0+\sum_{i=1}^m(b_i-b_{i-1})/p^i=d(\beta_m-1)$. Over $F$ divide by $d$ and
insert the tame break $0$.
\end{proof}

In the stratum $d\log\Phit'$ has a simple pole, and the leading differential
comes from $x$, except at $\ell=1$, $\mu=p-2$, where $\tilde\kappa_2$ and the
cross term $V(x\kappa_2)$ give the coefficient $\Phit'(\log\Phit')''$. The
linear equation alone gives the same calculation with all $\kappa_k$ omitted
and $\beta_m=p^{m+1}$, in agreement with Theorem~\ref{crit:thm:1.3}(a).

\subsection{Places and differents}\label{crit:sec:places}

Let $\F_{q'}=\Fq(y_0)$, let $e_0\in\F_{q'}^\times$ be the leading coefficient of
$\Phit'$ at $y_0$, and let $f_0$ be the order of $e_0$ in
$\F_{q'}^\times/(\F_{q'}^\times)^c$. Consider the condition
\begin{itemize}
\item[($\gamma$)] $\tilde\kappa_{2,0}\notin\wpAS(K_\infty)$, where
$\tilde\kappa_{2,0}=\lambda D^{(2)}\Phit(y)/\Phit'(y)\in K$.
\end{itemize}
Let $\varrho_0\in F$ be the reduction of $p^{1-j}$ times the reduced vector of
$\theta$, that is, $\varrho_0=\sum_a\bar\rho_a\varpi^{-a}$, reduced, of pole
$u^\chi_{j-1}$, and $\varrho_0=0$ if $j=\infty$. The field $K_\infty/K$ is
trivial or a $\Zp$-extension with first layer $K(\wpAS^{-1}\varrho_0)$, so
$K\cap\wpAS(K_\infty)=\wpAS(K)+\Fp\varrho_0$, and ($\gamma$) says
$\tilde\kappa_{2,0}\notin\wpAS(K)+\Fp\varrho_0$. By
Section~\ref{grp:sec:3.1}, the coefficient of $z^2$ on $I_N$ is minus the
Artin--Schreier--Witt character of $f_1L$ over $K_\infty$, and
$(f_1L)_0=\tilde\kappa_{2,0}$ (proof of Theorem~\ref{crit:thm:3.3}). So
($\gamma$) holds if and only if $I_N$ contains an element
$z+bz^2+\cdots$ with $b\in\Zp^\times$.

\begin{lemma}\label{crit:lem:gamma}
($\gamma$) holds whenever $p\nmid\mu$ and $d\ge2$, and whenever $p\nmid\mu$,
$d=1$, and $u^\chi_{j-1}\ne\rho$ or $j=\infty$. In particular it holds in the
cases (a), (b), (c) of Theorem~\ref{crit:thm:1.3} with $p\nmid\mu$, and in case
(d). It can fail only if $p\mid\mu$, or $d=1$ and $u^\chi_{j-1}=\rho$.
\end{lemma}

\begin{proof}
Let $p\nmid\mu$. Then $D^{(2)}\Phit/\Phit'=\frac{\mu}{2\pi}+\cdots$ has a simple
pole, and $\tilde\kappa_{2,0}$ has pole exactly $D$ in $K$-units, prime to $p$,
so $\tilde\kappa_{2,0}\notin\wpAS(K)$. If $d\ge2$, the group
$\Gal(K/F)=\mu_d\subset\Fp^\times$ acts $\Fp$-linearly on $K/\wpAS(K)$, with
$\varrho_0$ of weight $0$ and $\tilde\kappa_{2,0}$ of weight $1$, since
$\lambda\mapsto\zeta\lambda$. The projector onto the weight-one part preserves
$\wpAS(K)$, so $\tilde\kappa_{2,0}+c\varrho_0\in\wpAS(K)$ would give
$\tilde\kappa_{2,0}\in\wpAS(K)$. If $d=1$, the reduced polar part of
$\tilde\kappa_{2,0}$ has top pole $\rho$, an integer prime to $p$, and that of
$\varrho_0$ has top pole $u^\chi_{j-1}$. If they differ, no combination with a
nonzero coefficient of $\tilde\kappa_{2,0}$ has zero reduced polar part. In the
cases of Theorem~\ref{crit:thm:1.3}: (a) has $d\ge2$, (b) has
$u^\chi_0=\mu<\rho$, (c) has $\varrho_0=0$, and (d) has $d=p-1$.
\end{proof}

To take the tame quotient by scalar multiplication even when ($\gamma$) fails,
choose a tame complement generated by $\tau_I$ of order $d$, by
Schur--Zassenhaus, with $\alpha_I=\tau_I'(0)$. Replacing $z$ by
$d^{-1}\sum_{i=0}^{d-1}\alpha_I^{-i}\tau_I^{\circ i}(z)$ gives an integral change
of chart with linear coefficient $1$ that intertwines $\tau_I$ with
multiplication by $\alpha_I$ and preserves all congruence distances.

\begin{theorem}[Unit-root image]\label{crit:thm:3.1}
The map $h\mapsto h'(0)$ sends $I$ onto $[\mu_d]\cdot(1+p^j\Zp)$, and onto
$[\mu_d]$ if $j=\infty$, with kernel $I_N$. For $v>0$ the image of $I^v$ is
$1+p^{m(v)+1}\Zp$ with $m(v)=j-1+\#\{m\ge j-1:u^\chi_m<v\}$ in $F$-units, and for
$-1<v\le0$ it is everything. In the stratum $X_0\ne0$, $\mu\le p-2$, the image
of $I^v$ is $1+p^{m+1}\Zp$ for $p^m-1<v\le p^{m+1}-1$.
\end{theorem}

\begin{proof}
An element $\gamma\in\Gal(\bar F/F)$ with $\gamma\lambda=\zeta\lambda$,
$\zeta\in\mu_d$, and $\gamma A=\chi_w(\gamma)A$, $\chi_w(\gamma)\in1+p\Zp$, sends
$L=[\lambda]A/g_*$ to $[\zeta]\chi_w(\gamma)L$ and acts on the chart by
$z\mapsto[\zeta]\chi_w(\gamma)z+O(z^2)$ (Section~\ref{grp:sec:3.1}). The pair
$(\zeta,\chi_w)$ is the Galois action on $K_\infty=F(\lambda,A)$, and
$\chi_w=\exp(p\psi)$. Theorem~\ref{crit:thm:1.2} gives the image
$[\mu_d](1+p^j\Zp)$ and, for $v>0$, $\psi(\Gal(\bar F/F)^v)=p^{j-1+n(v)}\Zp$ with
$n(v)=\#\{m\ge j-1:u^\chi_m<v\}$. The upper numbering passes to the quotient
$I\to\Gal(K_\infty/F)$. The kernel of $h\mapsto h'(0)$ on $I$ is the image of
$\Gal(\bar F/K_\infty)$. In the stratum, $u^\chi_m=p^{m+1}-1$ by
Theorem~\ref{crit:thm:1.3}(a).
\end{proof}

\begin{theorem}\label{crit:thm:2.1}
Assume ($\gamma$). Geometrically, the places of $k_N$ over $y_0$ are one place
of index $1$, the formal branch, and for every $1\le\ell\le N-1$ exactly
$c\,p^{\min(j,\ell,N-\ell)-1}$ places with departure $\ell$, each of
ramification index $d\,p^{N-\ell-\min(j,\ell,N-\ell)}$. The orbit of $z$ with
$v_p(z)=\ell$ under $I$ is $z[\mu_d](1+p^{\min(j,\ell)}\Zp)$. For $j=1$, for
instance when $X_0\ne0$ and $\mu\le p-2$, there are $c$ places of index
$dp^{N-1-\ell}$ for each $\ell$. For $j=\infty$ there are
$c\,p^{\min(\ell,N-\ell)-1}$ places, as at $y=0$.
\end{theorem}

\begin{proof}
Let $h_1\in I_N$ with $b(h_1)\in\Zp^\times$, and let $v_p(z)=\ell$. For $h\in I$,
$h(z)\equiv h'(0)z\bmod p^{2\ell}$, so the orbit of $z$ is, modulo $p^{2\ell}$,
the set $z[\mu_d](1+p^j\Zp)$ by Theorem~\ref{crit:thm:3.1}. For $z'$ with
$v_p(z')=\ell$, $v_p(h_1(z')-z')=2\ell$, so by Lemma~\ref{crit:lem:6.1} the orbit
contains with each point $z'$ the ball $z'+p^{2\ell}\Zp$. Hence the orbit is
$z[\mu_d](1+p^j\Zp)+p^{2\ell}\Zp=z[\mu_d](1+p^{\min(j,\ell)}\Zp)$. Modulo $p^N$
it has $dp^{\max(0,N-\ell-\min(j,\ell))}$ elements, and there are
$(p-1)p^{N-1-\ell}$ classes of departure $\ell$. This gives
$cp^{\min(j,\ell,N-\ell)-1}$ places, each of index
$dp^{N-\ell-\min(j,\ell,N-\ell)}$. With the formal branch the degrees add up
to $p^{N-1}$.
\end{proof}

\begin{theorem}\label{crit:thm:2.2}
Assume ($\gamma$) and $j=1$. Over $\Fq$, the formal place has residue field
$\F_{q'}$. For each $\ell$ the $c$ geometric places of departure $\ell$ form
$c/f_0$ places of $k_N$, each of ramification index $dp^{N-1-\ell}$ and
residue degree $f_0$ over $\F_{q'}$.
\end{theorem}

\begin{proof}
Over $F_0=\F_{q'}((\pi))$ the coordinate $\ell$ is $w_{*,\ell}+\zeta$ with
$\zeta^{p-1}=\Phibar'(y^p)^{-p^\ell}=(e\pi^\mu)^{-p^{\ell+1}}$. Then
$\vartheta=\zeta^d\pi^{\mu p^{\ell+1}/c}$ satisfies $\vartheta^c=e^{-p^{\ell+1}}$, so
$F_0(\zeta)$ has ramification index $d$ and residue field
$\F_{q'}(e_0^{1/c})$, of degree $f_0$ over $\F_{q'}$, since $\mu_c\subset\Fp$. By
Theorem~\ref{crit:thm:2.1} with $j=1$ each geometric place has index
$dp^{N-1-\ell}$, so the later steps are totally ramified of degree $p$
geometrically, hence over $F_0(\zeta)$, and add no residue extension.
\end{proof}

\begin{theorem}\label{crit:thm:2.3}
In the stratum $X_0\ne0$, $\mu\le p-2$, the different exponent of
$k_N/\Fq(y)$ at a place with departure $\ell$ is, with $r=N-1-\ell$,
\[
\begin{aligned}
 \delta^{\rm crit}_\ell(N)&=dp^r-1+d\,\frac{(p^r-1)(p^{r+1}-1)}{p+1}\\
 &\quad+[\ell=1,\ \mu=p-2]\,(p-2)\,\frac{p^{2r}-1}{p+1}.
\end{aligned}
\]
\end{theorem}

\begin{proof}
For $M_r/F$ the tame part is $(d-1)p^r$ and the wild part is
$(p-1)\sum_{m<r}p^{r-1-m}(b_m+1)$ with the $b_m$ of
Theorem~\ref{crit:thm:1.5}. In the first case
$\sum_{m<r}p^{r-1-m}(p^{2m+2}-1)=\frac{(p^r-1)(p^{r+1}-1)}{p-1}$, so the wild part
is $d\frac{(p^r-1)(p^{r+1}-1)}{p+1}+p^r-1$, and the total is as stated. In the
second case $c=1$ and $d=p-1$, and $b_m$ exceeds the first-case value by
$(p-2)\frac{p^{2m+1}+1}{p+1}$: for $m=0$ the excess is $D-d(p-1)=p-2$, and the
increments differ by $dp^{2m+1}(p-1)(\rho+1-p)=(p-1)(p-2)p^{2m+1}$. Then
$(p-1)\sum_{m<r}p^{r-1-m}(p-2)\frac{p^{2m+1}+1}{p+1}=(p-2)\frac{p^{2r}-1}{p+1}$.
Unramified extension of constants preserves differents.
\end{proof}

\begin{theorem}\label{crit:thm:2.4}
For every $\Phi$, without ($\gamma$): the geometric places of $k_N$ over $y_0$
with departure $\ell$ correspond to the classes modulo $[\mu_d]$ of the balls
$z+p^{\min(e(z),N)}\Zp$, $v_p(z)=\ell$, in a chart linearizing a tame complement,
where $e(z)=\min_hv_p(h(z)-z)$ over the wild inertia. The place of $z$ has
index $dp^{\max(0,N-e(z))}$. Always $e(z)\ge\ell+\min(j,\ell)$, with equality if
$\ell>j$. Hence the count and the indices of Theorem~\ref{crit:thm:2.1} hold for
every $\Phi$ for all $(\ell,N)$ with $\ell>j$ or $N\le2\ell$.
\end{theorem}

\begin{proof}
The group $I^{0+}=\{h\in I:h'(0)\equiv1\bmod p\}$ is the wild inertia, with
$I/I^{0+}\cong\mu_d$ by Theorem~\ref{crit:thm:3.1}, a closed subgroup of
$\cA_0^+$. By Lemma~\ref{crit:lem:6.1}(2) its orbit through $z$ is
$z+p^{e(z)}\Zp$, with $p^{\max(0,N-e(z))}$ elements modulo $p^N$. The quotient
$I/I^{0+}$ permutes the wild orbits of the $z$ of valuation $\ell$ freely,
since it multiplies $z\bmod p^{\ell+1}$ by $[\mu_d]$. For $h\in I^{0+}$,
$h(z)-z\equiv(h'(0)-1)z\bmod p^{2\ell}$ with $h'(0)-1\in p^j\Zp$, so
$e(z)\ge\ell+\min(j,\ell)$, and if $j<\ell$ an $h$ with $v_p(h'(0)-1)=j$ gives
equality. If $\ell>j$, or $N\le2\ell$, the orbits modulo $p^N$ are those used in
Theorem~\ref{crit:thm:2.1}.
\end{proof}

\begin{theorem}\label{crit:thm:2.5}
For every $\Phi$, over $y_0$ the field $k_3$ has the formal place, $c$ places of
departure $2$, each of index $d$, and for each of the $c$ classes of
$\bar\eta\in\Fp^\times$ modulo $\mu_d$: one place of index $dp$ with wild break
$b(\bar\eta)$ if $b(\bar\eta)>0$, and $p$ places of index $d$ if $b(\bar\eta)=0$,
with $b(\bar\eta)$ as in Theorem~\ref{crit:thm:1.6}. If $p\nmid\mu$ and ($d\ge2$
or $u\ne w$), then $b(\bar\eta)>0$ for all $\bar\eta$.
\end{theorem}

\begin{proof}
Departure $2$ at length $3$: coordinate $2$ is $w_{*,2}+(\lambda\bar\eta)^{p^2}$,
so there are $p-1$ prefixes, all $K$-rational and permuted freely by
$\mu_d=\Gal(K/F)$. This gives $c$ places of index $d$. Departure $1$: the
prefixes are the pairs $(\bar\eta,Q_0)$ with $Q_0$ a root of the equation of
Theorem~\ref{crit:thm:1.6}. If $b(\bar\eta)>0$, the $p$ roots are conjugate over
$K$, and $M_1/K$ is totally ramified with break $b(\bar\eta)$. If
$b(\bar\eta)=0$, the $p$ prefixes are $K$-rational. The group $\mu_d$ acts freely
on the $\bar\eta$, and $b(\zeta\bar\eta)=b(\bar\eta)$, since the fields are
conjugate. The last sentence is Theorem~\ref{crit:thm:1.6}.
\end{proof}

\subsection{The inertia group}\label{crit:sec:inertia}

Let $\bar S=D^{(3)}\Phit/\Phit'-(D^{(2)}\Phit/\Phit')^2$, with Hasse derivatives,
so that $6\bar S$ is the classical Schwarzian for $p\ge5$.

\begin{theorem}[The inertia group]\label{crit:thm:3.3}
For every $\Phi$,
\begin{gather*}
 I=\{h\in\cA:\ h(0)=0,\ h'(0)\in[\mu_d](1+p^j\Zp)\}\\
 \Longleftrightarrow\quad
 \tilde\kappa_{2,0},\ \bar S\lambda^2\ \text{are $\Fp$-independent modulo }\wpAS(K)+\Fp\varrho_0 ,
\end{gather*}
and then $I_N=\Nott(\Zp)$. For $d\ge3$ the condition is $\tilde\kappa_{2,0}\notin\wpAS(K)$
and $\bar S\lambda^2\notin\wpAS(K)$. It holds
\begin{enumerate}
\item if $X_0\ne0$ and $\mu\le p-3$, or $p=3$ and $\mu=1$: the pole of $\bar S$ at
$y_0$ is $2$, with leading coefficient $-\mu(\mu+2)/12$, resp.\ $-\frac14$;
\item at every critical place with $p\ge5$, $p\nmid\mu(\mu+2)$ and $d\ge3$.
\end{enumerate}
For $\mu=p-2$ and $p\ge5$, write $\Phit'=\pi^{p-2}e$ and $\varepsilon=e'/e=\sum_{k\ge1}\varepsilon_k\pi^k$.
Then $\bar S=\frac\varepsilon{3\pi}+\frac{\varepsilon'}6-\frac{\varepsilon^2}{12}$, and with
$\sum_js_j\pi^j=\bar S\,e^{-2p/(p-1)}$, $\bar S\lambda^2\in\wpAS(K)$ if and only if
$s_j=0$ for $1\le j\le2p-5$, $j\ne p$, $s_{2p-4}=-s_0^{1/p}$ and
$s_{2p-3}=-s_p^{1/p}$. The polynomials with
\begin{gather*}
 \Phit'(y)=(y-y_0)^{p-2}\Big(1+(y-y_0)^{2p}\big(a+b(y-y_0)^2\big)\Big),\\
 1+y_0^{2p}(a+by_0^2)=0,\quad b\ne0,\quad p\ge5,
\end{gather*}
are derivatives of polynomials $\Phit$ satisfying the standing hypotheses, with
$t=2$ and $n=3p+1$, and for them $\bar S\lambda^2$ is integral: the condition
fails at $y_0$. Whenever it fails, $I$ is a proper subgroup of the group above.
If moreover ($\gamma$) holds, then $\gr_1(I_N)=\Zp$ and the image of $I_N$ in
$(\Nott/\Nott_{(3)})\otimes\Fp$ is a line.
\end{theorem}

\begin{proof}
\emph{The criterion.} The group $I_N$ is the image of $\Gal(\bar F/K_\infty)$.
It fixes $\lambda$, $A$, $L$ and the $f_j\in W(F)$ of Section~\ref{grp:sec:1}, so
by Section~\ref{grp:sec:3.1} it acts through $\Nott(\Zp)$, and
$\gamma\mapsto(\gamma h_0-h_0,\gamma h_1-h_1)\in\Zp^2$ is the homomorphism given
by the Artin--Schreier--Witt equations $h_0-\sigma^{-1}h_0=-f_1L$ and
$h_1-\sigma^{-1}h_1=-f_2L^2$ over $K_\infty$ (Lemma~\ref{grp:lem:1.1}; $\Sigma_1$
does not involve $h_0$). Composed with an automorphism of $\Zp^2$ it is the map
$I_N\to\Nott/\Nott_{(3)}\cong\Zp^2$. It is onto if and only if it is onto modulo
$p$, if and only if the zeroth coordinates
\[
 (f_1L)_0=\frac{D^{(2)}\Phit(y)}{\Phit'(y)}\lambda=\tilde\kappa_{2,0},\qquad
 (f_2L^2)_0=\bar S\lambda^2
\]
are $\Fp$-independent modulo $\wpAS(K_\infty)$. Here
$\bar\gamma_k=y^{k-1}D^{(k)}\Phit/\Phit'$, $L_0=\lambda/y$ and $A_0=1$. As above,
$K\cap\wpAS(K_\infty)=\wpAS(K)+\Fp\varrho_0$. If they are independent, then
$\gr_1(I_N)=\gr_2(I_N)=\Zp$, and the commutator rule
$a_{i+j}\le a_i+a_j+v_p(i-j)$ of Section~\ref{grp:sec:3.2} gives
$\gr_k(I_N)=\Zp$ for all $k$: use the weights $1,2$ for $3$, then $1,3$ for $4$,
and for $k\ge5$ one of $k-2$ and $k-4$ is prime to $p$. So $I_N=\Nott(\Zp)$, and
with Theorem~\ref{crit:thm:3.1}, $I$ is the full preimage of
$[\mu_d](1+p^j\Zp)$ under $h\mapsto h'(0)$ in $\{h\in\cA:h(0)=0\}$. If they are
dependent, the image of $I_N$ in $\Nott/\Nott_{(3)}$ is not everything modulo
$p$, so $I_N\ne\Nott(\Zp)$ and $I$ is a proper subgroup of that preimage. Under
($\gamma$) the image of $I_N$ in $(\Nott/\Nott_{(3)})\otimes\Fp$ is then a line,
and $\gr_1(I_N)=\Zp$. The group $\Gal(K/F)=\mu_d\subset\Fp^\times$ acts on
$K/\wpAS(K)$, and $\varrho_0$, $\tilde\kappa_{2,0}$ and $\bar S\lambda^2$ are
eigenvectors of weights $0,1,2$. For $d\ge3$ the three characters are distinct,
the projectors onto the eigenspaces preserve $\wpAS(K)$, and the condition
becomes $\tilde\kappa_{2,0}\notin\wpAS(K)$ and $\bar S\lambda^2\notin\wpAS(K)$.

\emph{The pole of $\bar S$.} Write $\Phit'=\pi^\mu e$ and $\varepsilon=e'/e$. For
$p\ge5$ and any $\mu$,
$\bar S=\frac{\Phit'''}{6\Phit'}-\frac{\Phit''^2}{4\Phit'^2}$,
$\Phit''/\Phit'=\mu/\pi+\varepsilon$ and $\Phit'''/\Phit'=(\Phit''/\Phit')'+(\Phit''/\Phit')^2$,
so
\[
 \bar S=-\frac{\mu(\mu+2)}{12\pi^2}-\frac{\mu\varepsilon}{6\pi}+\frac{\varepsilon'}6-\frac{\varepsilon^2}{12}.
\]
For $p=3$ and $\mu=1$, $D^{(2)}\Phit/\Phit'=\frac\mu{2\pi}+\cdots$ and $D^{(3)}\Phit$ is
regular, so $\bar S=-\frac1{4\pi^2}+\cdots$. For (2): $\tilde\kappa_{2,0}$ has pole
$D$ and $\bar S\lambda^2$ has pole $2ph_0+2d=2D$ in $K$-units, both prime to $p$,
so neither lies in $\wpAS(K)$. For (1): in $K$-units, modulo $\wpAS(K)$,
$\varrho_0=x_0$ is congruent to an element of pole exactly $d(p-1)$, since
$u^\chi_0=p-1$, while $\tilde\kappa_{2,0}$ has pole exactly $D$ and
$\bar S\lambda^2$ pole exactly $2D$. The three numbers are positive, prime to
$p$ and pairwise distinct: $D=d(p-1)$ would mean $p\mu=(p-1)(p-2)$, and
$2D=d(p-1)$ would mean $2p\mu=(p-1)(p-3)$, both impossible. So no nontrivial
combination lies in $\wpAS(K)$.

\emph{The case $\mu=p-2$, $p\ge5$.} Here $c=1$, $d=p-1\ge4$ and $h_0=\mu$. The
coefficient of $\pi^{p-1}$ in $\Phit'=\pi^{p-2}(e_0+e_1\pi+\cdots)$ is $e_1$, and a
derivative has no term of degree $\equiv-1\bmod p$, so $e_1=0$ and
$\varepsilon_0=0$. As $\mu+2=p$,
$\bar S=\frac\varepsilon{3\pi}+\frac{\varepsilon'}6-\frac{\varepsilon^2}{12}$ is
regular at $y_0$. Let $\varpi_K=\pi^{1/(p-1)}$, a uniformizer of $K$. Then
$\bar S\lambda^2=\sum_{j\ge0}s_j\varpi_K^{-P_j}$ with $P_j=2p\mu-(p-1)j$, where
$\sum_js_j\pi^j=\bar S e^{-2p/(p-1)}$. Over the algebraically closed field $k$,
$O_K\subset\wpAS(K)$ and $s\varpi_K^{-pP}\equiv s^{1/p}\varpi_K^{-P}$ modulo
$\wpAS(K)$. So the class is zero if and only if its reduced polar part
$\sum_{P>0,\ p\nmid P}r_P\varpi_K^{-P}$ vanishes, where
$r_P=\sum_{a\ge0}s_{j(a)}^{1/p^a}$ over the $j(a)$ with $P_{j(a)}=p^aP$. Now
$P_j>0$ if and only if $j\le2p-3$, and $P_j\equiv j\bmod p$, so $p\mid P_j$ for
$j=0$, with $P_0=p\cdot P_{2p-4}$, and for $j=p$, with $P_p=p\cdot P_{2p-3}$,
where $P_{2p-4}=2(p-2)$ and $P_{2p-3}=p-3$ are prime to $p$. This gives the
stated conditions. They are polynomial conditions on
$\varepsilon_1,\dots,\varepsilon_{2p-2}$, since $e^{-2p/(p-1)}=(e^p)^{-2/(p-1)}$ is
constant modulo $\pi^{2p}$ because $e_1=0$.

\emph{The family.} Let $p\ge5$, $y_0\in k^\times$, $b\ne0$ and $a$ with
$1+y_0^{2p}(a+by_0^2)=0$. Then
\begin{align*}
 \Phit'(y)&=(y-y_0)^{p-2}\big(1+a(y^p-y_0^p)^2\big)+b(y^p-y_0^p)^3\\
 &=(y-y_0)^{p-2}\Big(1+(y-y_0)^{2p}\big(a+b(y-y_0)^2\big)\Big).
\end{align*}
No exponent of $y$ in the first form is $\equiv-1\bmod p$, since the exponents
of $(y-y_0)^{p-2}$ are at most $p-2$. So $\Phit'$ is the derivative of a
polynomial $\Phit=\sum_{j\in S}\tilde a_jy^j$ with $p\nmid j$ for $j\in S$. Also
$\Phit'(0)=-y_0^{p-2}(1+ay_0^{2p}+by_0^{2p+2})=0$, and the coefficient of $y$ in
$\Phit'$ is $-2y_0^{p-3}(1+ay_0^{2p})=2by_0^{3p-1}\ne0$, so $t=2$. The degree is
$3p$, so $n=3p+1$. So $0,1\notin S$, $p\nmid t$, $t\not\equiv1$ and $p\nmid n$,
and the standing hypotheses hold, taking $y_0,a,b\in\Fq$ and
$\Phi=\sum[\tilde a_j^{\,p}]T^j$. At $y_0$, $\mu=p-2$, $e=1+\pi^{2p}(a+b\pi^2)$ and
$\varepsilon=2b\pi^{2p+1}/e$, so $\bar S\in\pi^{2p}O$, while $\lambda^2$ has pole
$2p(p-2)/(p-1)<2p$. So $\bar S\lambda^2\in O_K\subset\wpAS(K)$, and the condition
fails, for any value of $X(y_0)$. Since $p\nmid\mu$,
$\tilde\kappa_{2,0}\notin\wpAS(K)$, so the image of $I_N$ in
$(\Nott/\Nott_{(3)})\otimes\Fp$ is a line. For example $p=5$, $y_0=1$, $b=1$ and
$a=3$ give $\Phit'=(y-1)^3\big(1+(y-1)^{10}(3+(y-1)^2)\big)$ with
$S\subseteq\{2,\dots,16\}$.
\end{proof}

\subsection{The universal formula}\label{crit:sec:universal}

Outside the stratum the steps of a branch are not given by a closed formula in
the data of the place. They are governed instead by explicit generators of the
upper ramification groups of $I$. We now define these generators and state the
theorem. Its proof is in Appendix~\ref{sec:coefficients}.

Put $u^d=\pi$ and $U=[u]$. All indices $r$ in this subsection are in
$K$-units. The single input series at the place is
\begin{equation}\label{crit:eq:1.3}
\begin{gathered}
 P_*(Z)=\Phit(g_*+Z)-\Phit(g_*),\\
 \mathsf D(z)=[\lambda]^{-1}(\sigma P_*)([\lambda]^pz)-z=\sum_{i\ge1,\ e\in\Z[1/p]}\mathsf D_{i,e}U^ez^i,
\end{gathered}
\end{equation}
with $\sigma$ acting on coefficients. Thus $\mathsf D_1=px$ and $\mathsf D_i=\kappa_i$ for
$i>1$ by Section~\ref{crit:sec:departure}. The arities stop at $n$, and every
unary vertex costs at least one digit. Each $\mathsf D_i$ lies in $W(K)$, and the
$\mathsf D_{i,e}\in W(k)$ are its coefficients in the Hahn--Witt expansion of
Lemma~\ref{crit:lem:H}. Modulo $p^M$ the exponents $e$ lie in $p^{1-M}\Z$ and are at
least $-L_M$, with $L_M$ computable from the valuations of the Witt coordinates
of the $\mathsf D_i$ (Lemma~\ref{crit:lem:H}(3)).

Let $x_*$ be a formal variable independent of $u$, put $Y=[x_*]$, and use
rational powers of $U$. For $r\in\Q_{>0}$, in a term of exponent $e$ make the
expansion
\begin{equation}\label{crit:eq:1.4}
 U^e\longmapsto\sum_{b\in\Z[1/p]_{\ge0}}B(e,b)\,U^{e+rb}Y^b,\qquad
 B(e,b)=\lim_{l\to\infty}\binom{ep^l}{bp^l}.
\end{equation}
Modulo $p^M$, for $e\in p^{-j}\Z$, the limit is attained at $l=M-1+j$ uniformly
in $b$, and only $b\in p^{1-M-j}\Z_{\ge0}$ occur. The resulting series is the
Teichm\"uller lift $[u(1+x_*u^r)]^e$, also for negative $e$
(Lemma~\ref{crit:lem:H}(4)). For an unperturbed term use only $b=0$.

\emph{Vertex rule.} A leaf has value $z$. On an ordered rooted tree mark each
internal vertex of outdegree $i$ by $(i,e,b)$. Multiply the Frobenius
translates of the values of its children and attach the factor
$\mathsf D_{i,e}B(e,b)U^{e+rb}Y^b$. Apply to that product, term by term, the
linear operator
\begin{equation}\label{crit:eq:1.5}
 \mathcal R(U^aA)=\begin{cases}\sum_{l\ge0}U^{ap^l}\sigma^lA&a>0,\\
 -\sum_{l<0}U^{ap^l}\sigma^lA&a<0,\\
 J(A(0))+\wpAS_0(A-A(0))&a=0,\end{cases}
\end{equation}
with $A$ independent of $U$. Here $A$ lies in $W(\mathcal P)$ for the ring
$\mathcal P$ of Appendix~\ref{sec:coefficients}, $A(0)=W(E_0)(A)\in W(k)$ is its
value at the origin, and $\wpAS_0$ is the canonical solution of
Proposition~\ref{crit:prop:W}(3). Frobenius fixes $z$. Choose the basis
$\mathcal B$ of $k$ over $\Fp$ as an increasing union of bases of the fields
$\F_{p^{n!}}$. Then $W(\F_{p^{n!}})$ is free over $\Zp$ on the $[b]$ lying in
it, and every element of $W(k)$ is uniquely a convergent sum $\sum_bc_b[b]$ with
$c_b\in\Zp$. Fix $J([b])\in W(k)$ with $(1-\sigma)J([b])=[b]$, given by a fixed
deterministic rule (the first root of each Artin--Schreier step in a fixed model
of the finite field), and extend $J$ $\Zp$-linearly and continuously. It is a
right inverse of $1-\sigma$ on $W(k)$.

\emph{Readout.} Let $\mathcal T_r$ be the sum over these trees, including the
lone leaf, and $\mathcal T_*$ the unperturbed sum. For a linear functional
$\xi:k\to\Fp$ let $E_\xi$ be the evaluation of Proposition~\ref{crit:prop:W}(4),
applied to the coefficients through $W(E_\xi)$. It kills the ideal
$\mathfrak n$, sends the one-letter sum $\sum_{l\ge0}\sigma^l([b]Y)$ to an element
$\equiv\xi(b)\bmod p$, and sends the sums of the other generators to elements
$\equiv0\bmod p$. Put
\begin{equation}\label{crit:eq:1.6}
\begin{gathered}
 S_{r,\xi}(z)=[U^0]\,\mathcal T_*^{\langle-1\rangle}\big(E_\xi\mathcal T_r(z)\big),\\
 S_\alpha(z)=[U^0]\,\mathcal T_*^{\langle-1\rangle}\Big(\frac{\alpha[\lambda]}{[\lambda]}(\alpha\mathcal T_*)(z)\Big)\quad(\alpha=\tau,\mathcal F),
\end{gathered}
\end{equation}
where the inverse is the compositional inverse. Here $\tau$ multiplies $U^a$ by
the Teichm\"uller lift of a character of $\Z[1/p]$ sending $1$ to a primitive
$d$-th root of unity and fixes $k$, and $\mathcal F$ raises constants to the
power $q'$ and fixes $u$. The two ratios are constant Teichm\"uller units in
$\Zp$.

\begin{theorem}[Upper generators]\label{crit:lem:1.3}
The series $S_{r,\xi}$ lie in $\Zp[[z]]$ and have unit linear terms. In a single
chart, for every $v>0$ in $F$-units,
\begin{equation}\label{crit:eq:1.7}
 I^v=\overline{\langle S_{r,\xi}:\ r\in\Q_{>0},\ r\ge dv,\ \xi\in\mathcal B^\vee\rangle},
\end{equation}
where $\mathcal B^\vee$ consists of the coordinate functionals of $\mathcal B$.
The $S_{r,\xi}$ for all $r>0$ generate the wild inertia, adjoining $S_\tau$
gives $I$, and adjoining $S_{\mathcal F}$ gives the closed decomposition image.
For fixed $r$ the elements $S_{r,\xi}$ map onto a spanning set of the graded
group at $r/d$. This holds for every choice of $\mathcal B$, $J$ and order of the
letters.
\end{theorem}

The coefficients of $S_{r,\xi}-z$ are universal $\Zp$-linear combinations, indexed
by trees, of products of the scalar coordinates $d_{i,e,b}\in\Zp$ of the
$\mathsf D_{i,e}=\sum_bd_{i,e,b}[b]$, and for each $z$-degree and precision only
finitely many products occur (Lemma~\ref{crit:lem:E}(2)). No extension of the
tower and no normal form of a local cocycle enters the formula.

For a label $z$ of valuation $\ell$ put
\begin{gather*}
 T_i(z)=\frac1d\max\Big\{r>0:\ \exists\xi,\ v_p\Big(\sum_{k\ge1}\big([z^k]S_{r,\xi}-[k=1]\big)z^k\Big)\le\ell+1+i\Big\},\\
 E_i=dp^{\#\{0\le a<i:\ T_a>0\}},
\end{gather*}
with $-\infty$ for the empty maximum.

\begin{theorem}\label{crit:thm:determined}
For every $\Phi$ and every critical place, the following invariants are
determined by \eqref{crit:eq:1.7} and are computable from finitely many
Laurent coefficients of the $\mathsf D_i$ for each length $N$. At coordinate
$\ell+1+m$ of a branch with label $z$ the step is trivial if $T_m=-\infty$, and
otherwise cyclic of degree $p$ with upper orbit break $U_m=T_m$ and relative
lower break
\[
 b_m=dT_m+(p-1)\sum_{i<m,\ T_i>0}E_i(T_m-T_i).
\]
The nontrivial steps form a final interval, and their upper numbers strictly
increase. The number of geometric places over $y_0$ of departure $\ell$ and
index $A$ at length $N$ is $\frac1A\sum_{z}[E_{N-1-\ell}(z)=A]$, summed over the
$z\bmod p^N$ with $v_p(z)=\ell$, and the different exponent at such a place is
$E_{N-1-\ell}(z)-1+(p-1)\sum_{i<N-1-\ell,\ T_i>0}E_i(z)T_i(z)$. The orbit of $z$
under $I^v$, $v>0$, is $z+p^{\ell+1+m_z(v)}\Zp$ with
$m_z(v)=\#\{m\ge0:U_m(z)<v\}$. The upper jumps of $I$ on jets modulo
$(z^{s+1},p^M)$ lie in a finite explicit grid.
\end{theorem}

\begin{proof}
By \eqref{crit:eq:1.7}, the last positive number moving the prefix of length
$\ell+2+m$ of the branch is $T_m$: fixing a label modulo a given precision is a
closed subgroup condition, so one generator must witness any movement. By
\eqref{crit:eq:2.1} the coordinate gives a trivial or a cyclic degree-$p$ step.
By Lemma~\ref{crit:lem:5.0}, a nontrivial step has
$b_m+1=E_m(1+T_m)-\delta$ and $\delta'-\delta=(p-1)E_m(1+T_m)$, where before the
first nontrivial step all prefixes after the departure have degree $d$, so that
$E=E_m$ with $E_m=d+(p-1)\sum_{i<m,T_i>0}E_i$. Summing from the tame different
$d-1$ gives the different exponent, and substitution gives $b_m$. The places are
the orbits of $I$, whose sizes are the $E_{N-1-\ell}(z)$. The orbit statement
follows from Lemma~\ref{crit:lem:5.0} and Lemma~\ref{crit:lem:6.1}. Computability
and the grid are Lemma~\ref{crit:lem:E}.
\end{proof}

\begin{remark}\label{crit:rem:determined}
In the stratum $X_0\ne0$, $\mu\le p-2$, Theorem~\ref{crit:thm:determined} reduces
to Theorem~\ref{crit:thm:1.5}, which was proved directly. For $\ell\le m+1\le2\ell-1$
the step breaks are governed by the two-jet quotient of $I$, and for $d\ge2$
they equal $\max(u^\chi_m,\tilde u_{m+1-\ell})$ for the translation thresholds
$\tilde u_a$ of that quotient. The maximum $\max(u^\chi_m,u^w_{m+1-\ell})$ of the
two conductor sequences of Theorem~\ref{crit:thm:1.2} and
Proposition~\ref{crit:prop:2.9} is in general different. The residue degrees,
the general genus contribution and the filtration on the Nottingham part of
$I$ at every depth are likewise determined by \eqref{crit:eq:1.7} and
computable.
\end{remark}

\subsection{Examples outside the stratum}\label{crit:sec:examples}

The simplified expressions of Theorem~\ref{crit:thm:1.5} need their
hypotheses. The following examples show what happens outside the stratum.

\begin{theorem}\label{crit:thm:6}
\leavevmode
\begin{enumerate}
\item ($X_0=0$.) For $p=7$, $\Phi=[3]T^2+[5]T^3$ and $y_0=1$, with $\mu=1$, $d=6$
and $v_p(q_1)=1$, the first wild break on a branch with $\ell=2$ is
$6=du^\chi_0$ with $u^\chi_0=1$. For $p=3$, $\Phi=[2]T^2+[2]T^4$ and $y_0=1$,
with $v_p(q_1)=2$ and $j=2$, coordinate $3$ of a branch with $\ell=2$ is
unramified, and so is coordinate $4$ of a branch with $\ell=3$ for
$\Phi=[2]T^2+T^4+T^7$. For $p=3$, $\Phi=T^2+T^5+[2]T^7$ and $y_0=1$, one has
$\mathcal Q=T$, and coordinate $3$ of a branch with $\ell=2$ is unramified.
\item ($p\mid\mu$.) For $p=3$, $\Phi=T^2+T^5$ and $y_0=2$, with $\mu=3$ and
$X_0\ne0$, the breaks are $7,61$ on a branch with $\ell=1$ and $4,40$ on a
branch with $\ell=2$. Here $\tilde\kappa_{2,0}$ has pole $D-d=9$, divisible by
$p$, and reduced pole $w=7\ne D=11$.
\item ($\mu>p$, $p\nmid\mu$.) For $p=3$, $\Phi=[2]T^7+[2]T^5+T^4+T^2$ and $y_0=1$,
with $\mu=4$, $d=1$ and $v_p(q_4)=1$, the breaks are $7,55$ on a branch with
$\ell=1$ and $4,34$ on a branch with $\ell=2$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) For a simple root at $X_0=0$, $v_p(q_1)=v_p(\Phit'(\Gamma_*(0)))$. For the
first three examples the pairs $(\Gamma_*(0),\Phit'(\Gamma_*(0)))$ are
$(1,21)\bmod49$, $(7,18)\bmod27$ and $(1,9)\bmod27$. These congruences follow by
substituting the first entry into the fixed point equation of
Lemma~\ref{crit:lem:2.4} and into the derivative, using
$[a]\equiv a^{p^{h-1}}\bmod p^h$ for $a$ in the prime field. In the fourth
example $1$ is an exact fixed point with zero derivative, so $\mathcal Q=T$ and
$j=\infty$ by Theorem~\ref{crit:thm:1.3}(c). Theorems~\ref{crit:thm:1.3}(d)
and~\ref{crit:thm:1.4} give the assertions.

(2) and (3) We work in $K$-units. In (2), $\Phit'=2y(1+y)^3$, $\pi=y+1$,
$e=1+2\pi$, and
$\tilde\kappa_{2,0}=\lambda e'/(2e)=\pi^{-9/2}(1+\pi+\pi^2+O(\pi^3))$, of pole
$D-d=9$, divisible by $p$, and of reduced pole $w=7$. Also $\Gamma_*(0)=-1$, and
with $u'=\Gamma_*+1$ the derivative is $3-18u'+30u'^2-20u'^3+5u'^4$. Here
$u'=T+O(T^3)\bmod3$, and in fact $u'-T$ has order at least $9$ modulo $3$, since
the expansion of $\Phi$ at $-1$ has zero first and second derivatives modulo
$3$. Hence $U=1+2T\bmod(3,T^3)$, and
$(q_3+q_2T+q_1T^2)/3=(1+T^2)/(1+2T)=1+T+2T^2\bmod(3,T^3)$. This gives
$u^\chi_0=2$ and $u^\chi_1=8$ in $F$-units. In detail, at precision $9$ in
$\theta$ the type-one correction to $q_2T^{-2}/3$ with $k=1$ in
\eqref{crit:eq:2.4} gives the exponent $3(2+1)-1=8$ uniquely. The $q_3$
correction vanishes at this precision, the $q_1$ correction gives at most $5$,
$\mu\log E/3$ gives at most $2$, and the pure integral powers from the
logarithm of $1+\sum q_iT^{-i}$ give at most $6$, since the cubic at valuation
$1$ reduces to a cube modulo $3$ after removing that valuation. Higher and
mixed terms vanish at this precision. The translation character of
$\mathfrak s$ has upper breaks $7$ and $25$: modulo $p$,
$\mathfrak s\equiv[\lambda_1](\mathsf w_0+\mathsf w_1T+\cdots)$ with
$\mathsf w_0\mathsf w_1\ne0$, the exponent $D-d=9$ is divisible by $p$, and
$u_0(\mathfrak s)=7$ comes from $\mathsf w_1[\lambda_1]t$. Modulo $9$ the negative
powers of $T$ in $\mathfrak s/[\lambda_1]$ have valuation at least $1$ and order
at worst $-3$, since the numerator is divisible by $T^3$ modulo $3$ and only one
denominator correction is possible, and they give at most $9+6=15$. The
constant power gives at most $9$ after reduction, and the positive powers give
at most $21$ from the integral exponents, with the unique maximum $25$ from the
type-one correction to the linear power, of $K$-exponent $7+\frac43$ at depth
$1$. In (3), $\Gamma_*(0)=1$ and $\Phit'(1)=-6$, so
Theorem~\ref{crit:thm:1.3}(b) gives $u^\chi=4,14$, and
Proposition~\ref{crit:prop:2.9} gives the translation breaks $7,23$. So the
linear numbers in $K$-units are $4,16$, resp.\ $4,14$.

The first breaks are proved directly: $4=du^\chi_0$ for $\ell=2$ by
Theorem~\ref{crit:thm:1.4}, and $7$ for $\ell=1$ by Theorem~\ref{crit:thm:1.6},
with $w=7>u=4$ in (2) and $D=7>4$ in (3). For the second breaks we determine
the last upper number moving the prefix. The translation at the second digit
has the same last threshold as the untwisted one. Indeed
$\sigma\theta_0\in K$ by \eqref{crit:eq:2.4} and \eqref{crit:eq:2.5}, and $B_0$
has pole at most $d\mu$ in $K$-units by \eqref{crit:eq:2.6}. Over $K_0$,
$\mathfrak se^{pB}\equiv\mathfrak s+p\mathfrak s[B_0]\bmod p^2$, and the extra term
has break at most $3(9+6)=45$, resp.\ $3(7+4)=33$. These are below
$4+3(25-4)$, resp.\ $4+3(23-4)$. The weight-two character has pole at most
$2ph_0+d\mu=24$, resp.\ $16$, by the integrality of $D^{(3)}\Phit$ and the bounds
on $\tilde\kappa_{2,0}^2$. Hence the last upper movement for departure one at
length four is at $25$, resp.\ $23$. For departure two at length five it is the
second linear number, since only the first translation digit enters, with
break $7$ over $K$. This uses the actual equation for $h_0$ modulo $3$, so it
works also for $d=1$. With the first breaks above, \eqref{crit:eq:5.0} gives
exactly $61$, resp.\ $55$, for $\ell=1$, and $40$, resp.\ $34$, for $\ell=2$.
\end{proof}
\section{Charts and the local Galois group}\label{sec:charts}

This section shows that the Galois group of the tower acts on the solutions
through power series over $\Zp$, and determines the local group at $y=0$. The
solutions form a space isometric to $p\Zp$ (Section~\ref{grp:sec:2}). A Lang
trivialization of the departure equation, chosen inside the group cut out by
the Schwarzian congruence, shows that every Galois element acts through that
group (Section~\ref{grp:sec:3.4}). The continuous homomorphisms of the
Nottingham part of this group to $\Fp$ are computed explicitly, and their
restrictions to the local group are identified with the Artin--Schreier
characters of the classes of Definition~\ref{grp:def:classes}. A Frattini
argument then turns the question whether the local group is the whole group
into the criterion (I). The section ends with sufficient conditions for (I)
and with the cases where (I) fails.

Throughout the section the hypotheses of Theorem~\ref{gen:thm:B} hold at
$y=0$ whenever the local group is discussed. We write $N_\kappa=p^{\kappa'}$
if $\kappa\ge1$ and $N_\kappa=1$ if $\kappa=0$, and we write the power
$p^{\kappa'}$ out wherever it occurs.

\subsection{The groups}\label{grp:sec:groups}

Let $\cA$ be the set of power series $h(z)=\sum_{k\ge0}a_kz^k$ with
$a_0\in p\Zp$, $a_1\in\Zp^\times$ and $a_k\in\Zp$. They are isometric
bijections of $p\Zp$ and form a group under composition. The map
$h\mapsto h'(0)\bmod p\in\Fp^\times$ is a homomorphism. For
$T\subseteq\Fp^\times$ put $\cA_T=\{h:h'(0)\bmod p\in T\}$ and
$\cA^+=\cA_{\{1\}}$. The Nottingham group $\Nott(\Zp)=z+z^2\Zp[[z]]$ is a
subgroup of $\cA$, filtered by $\Nott_{(k)}=z+z^{k+1}\Zp[[z]]$, with
$\gr_k\cong\Zp$ given by the coefficient of $z^{k+1}$. The same notation
$\Nott(A)$ is used over any ring $A$. For $h\in\Nott(A)$ we write $b_k(h)$ for
the coefficient of $z^{k+1}$, and for $h\in\Nott_{(K)}$ we call $b_K(h)$ its
leading coefficient.

For $h\in\cA$ the normalized Schwarzian $\Schw(h)$ lies in $\Zp[[z]]$. Indeed
$h'$ is a unit, the coefficients of $h'''$ are divisible by $6$, and
$h''\in2\Zp[[z]]$, so $\frac32(h''/h')^2\in6\Zp[[z]]$. For $\kappa\ge0$ put
\[
 \cA^\kappa=\{h\in\cA:\ \Schw(h)\equiv0\bmod p^\kappa\},\qquad
 P_\kappa=\Nott(\Zp)\cap\cA^\kappa .
\]
These are groups by the cocycle rule, and $\cA^0=\cA$. Put
\[
 e_k=\max\Big(0,\ \kappa-v_p\tbinom{k+1}3\Big)=\max\big(0,\ \kappa'-v_p((k-1)k(k+1))\big)\quad(k\ge2),\qquad e_1=0 .
\]
For $p=3$ exactly one of $k-1,k,k+1$ is divisible by $3$, which gives the
second form. All $e_k$ vanish if and only if $\kappa=0$. For $\kappa\ge1$ one
has $e_k\ge1$ for $2\le k\le p^{\kappa'}-2$, and
$e_{p^{\kappa'}-1}=e_{p^{\kappa'}}=e_{p^{\kappa'}+1}=0$.

\subsection{The Lang trivialization}\label{grp:sec:1}

Let $E$ be a field over $\Fq(y)$ with algebraic closure $\Omega_E$, and let
$g_0\in\Sol$ have coordinates in $E$. Choose $\lambda\in\Omega_E$ as in
\eqref{grp:eq:lambda} and $A\in W(\Omega_E)^\times$ with
$c_1\sigma([\lambda]A)=[\lambda]A$, where $c_1=\Phi'(\sigma g_0)$. Here
$c_1=[\Phibar'(y^p)]E'$ with $E'\equiv1\bmod p$, the equation $A=E'\sigma A$
is solvable coordinate by coordinate since $\Omega_E$ is algebraically closed,
and $A$ is unique up to $\Zp^\times$. Put $L=[\lambda]A/g_0$. At $E=F$ and
$g_0=g_*$ these are the data of Section~\ref{gen:sec:3.1}.

For $g\in\Sol$ put $u=(g-g_0)/g_0\in pW(\Omega_E)$, so that
$v_p(u)=\dep(g,g_0)$. Let $\phi(z)=\Phit(g_0z)$ and
$\psi(X)=(\phi(1+X)-\phi(1))/\phi'(1)=X+\sum_{k\ge2}\gamma_kX^k$. The
$\gamma_k$ lie in $W$ because $\phi'(1)=g_0\Phit'(g_0)$ has zeroth coordinate
$y\,\Phibar'(y^p)^{1/p}\ne0$. The equation
$g-g_0=\sigma(\Phit(g)-\Phit(g_0))$ reads
\[
 u=c\,\sigma\psi(u),\qquad c=\frac{\sigma(g_0\Phit'(g_0))}{g_0}=\frac L{\sigma L}.
\]
Put $R=L/u$ and $X/\psi(X)=1-\sum_{j\ge1}f_jX^j$. Then $f_1=\gamma_2$ and
$f_2=\gamma_3-\gamma_2^2$ are the $f_1,f_2$ of Section~\ref{gen:sec:4.1}. The
higher $f_j$ of this section are those of the series $X/\psi(X)$, and we use
them only through $f_1$ and $f_2$ and through Lemma~\ref{grp:lem:1.1}. One has
\begin{equation}\label{grp:eq:1.1}
 \sigma^{-1}R=G(R):=R-\sum_{j\ge1}f_jL^jR^{1-j},\qquad G\in\widehat{\mathrm N}(W(\Omega_E)),
\end{equation}
where $\widehat{\mathrm N}(B)$ is the group of formal maps
$R\mapsto R+c_0+c_1R^{-1}+c_2R^{-2}+\cdots$ with $c_i\in B$. In the coordinate
$x=1/R=u/L$, \eqref{grp:eq:1.1} reads $\sigma^{-1}x=\psi_L(x)$ with
$\psi_L(x)=\psi(Lx)/L\in\Nott(W(\Omega_E))$.

\begin{lemma}[Lang]\label{grp:lem:1.1}
There is $\Lambda(R)=R+h_0+h_1R^{-1}+\cdots\in\widehat{\mathrm N}(W(\Omega_E))$
with $\Lambda^{\sigma^{-1}}\circ G=\Lambda$. All such maps are $\eta\circ\Lambda$
with $\eta\in\widehat{\mathrm N}(\Zp)$. The coefficients satisfy
$h_k-\sigma^{-1}h_k=\Sigma_k$ with
\[
 \Sigma_0=-f_1L,\qquad \Sigma_1=-f_2L^2,\qquad
 \Sigma_k=-f_{k+1}L^{k+1}+\sum_{1\le i<k}\sigma^{-1}(h_i)\,P_{k,i},
\]
where $P_{k,i}$ is a polynomial in the $f_jL^j$, homogeneous of $L$-degree
$k-i$. The coefficient $h_0$ never enters $\Sigma_k$ for $k\ge1$.
\end{lemma}

\begin{proof}
Compare the coefficients of $R^{-k}$ in
\[
 \Lambda^{\sigma^{-1}}(G(R))=G(R)+\sigma^{-1}h_0+\sum_{i\ge1}\sigma^{-1}(h_i)G(R)^{-i}.
\]
The coefficient is $\sigma^{-1}h_k$ plus terms in $\sigma^{-1}h_i$, $i<k$, and
in the coefficients of $G$. Each equation $h-\sigma^{-1}h=\Sigma$ is solvable in
$W(\Omega_E)$ by coordinatewise Artin--Schreier equations. Two solutions differ
by a $\sigma$-fixed element of $\widehat{\mathrm N}(W(\Omega_E))$, that is, by an
element of $\widehat{\mathrm N}(\Zp)$.
\end{proof}

\begin{lemma}\label{grp:lem:1.2}
The map $R\mapsto n=\Lambda(R)$ is a bijection from the solutions of
\eqref{grp:eq:1.1} with $v_p(R)\le-1$ onto $\Q_p\setminus\Zp$, and
$v_p(n)=v_p(R)$.
\end{lemma}

\begin{proof}
For $v_p(R)\le-1$ the series converge and $v_p(\Lambda(R)-R)\ge0$. If $R$
solves \eqref{grp:eq:1.1}, then
$\sigma^{-1}(\Lambda(R))=\Lambda^{\sigma^{-1}}(G(R))=\Lambda(R)$, so
$n\in\Q_p$. Conversely, $\Lambda(R)\in\Q_p$ gives
$\Lambda^{\sigma^{-1}}(\sigma^{-1}R)=\Lambda^{\sigma^{-1}}(G(R))$, hence
\eqref{grp:eq:1.1}, because $\Lambda^{\sigma^{-1}}$ is injective on
$\{v_p\le-1\}$: its difference quotient is $1+O(p^2)$.
\end{proof}

\subsection{Charts}\label{grp:sec:2}

Define $z_{g_0}(g)=1/\Lambda(L/u)$ and $z_{g_0}(g_0)=0$. Equivalently
$z=\Theta(u/L)$ with
$\Theta(x)=1/\Lambda(1/x)=x/(1+h_0x+h_1x^2+\cdots)\in\Nott(W(\Omega_E))$, and
the Lang equation reads
\begin{equation}\label{grp:eq:2.1}
 \Theta^{\sigma^{-1}}\circ\psi_L=\Theta .
\end{equation}

\begin{proposition}\label{grp:prop:2}
The map $z_{g_0}:\Sol\to p\Zp$ is a bijection with
$v_p(z_{g_0}(g)-z_{g_0}(g'))=\dep(g,g')$. Hence $\Sol_N\cong p\Zp/p^N$. Two
such charts differ by an element of $\cA$, and every element of
$\Gal(\Omega/\Fq(y))$ acts on $p\Zp$ through $\cA$.
\end{proposition}

\begin{proof}
\emph{Isometry.} Suppose $\dep(g,g_0)=\dep(g',g_0)=\ell<\dep(g,g')=N$. Then
$v_p(u-u')=N$, $v_p(R-R')=N-2\ell$, and $v_p(n-n')=N-2\ell$, because the
difference quotient of $\Lambda$ is a unit. So $v_p(z-z')=N$. The other cases
are immediate. Surjectivity onto $p\Zp$ is Lemma~\ref{grp:lem:1.2}.

\emph{Transitions.} Take two charts, with data $g_0,\lambda,A,\Lambda$ and
$g_1,\lambda',A',\Lambda'$, and put $a=u_0(g_1)\in pW$. Then
$u_0=(1+a)(1+u_1)-1$, hence
\begin{equation}\label{grp:eq:2.2}
 z_0=\Theta_0\Big(\frac a{L_0}+\frac{(1+a)L_1}{L_0}\,\Theta_1^{-1}(z_1)\Big)=\sum_kb_kz_1^k,
 \qquad b_k\in W(\Omega),\ b_0\in pW,\ b_1\in W^\times .
\end{equation}
For $z_1\in p\Zp$ the value lies in $p\Zp$, so $\sum_k(\sigma b_k-b_k)z^k$
vanishes on $p\Zp$. By Strassmann's theorem, applied to
$w\mapsto\sum_k(\sigma b_k-b_k)p^kw^k$ over the complete ring $W(\Omega)$, this
series is $0$, so $b_k\in\Zp$. So transitions lie in $\cA$.

\emph{Galois.} An element $\gamma\in\Gal(\Omega/\Fq(y))$ carries the chart
data at $g_0$ to chart data at $\gamma g_0$, and $z^\gamma(\gamma g)=\gamma(z_{g_0}(g))=z_{g_0}(g)$.
Hence $z_{g_0}(\gamma g)=T(z_{g_0}(g))$, where $T\in\cA$ is the transition
from the $\gamma$-chart to the $g_0$-chart. This needs nothing at the critical
places: the chart is built at a point of $\Omega$ where $\Phibar'(y^p)\ne0$ as
an element of $\Omega$.
\end{proof}

\subsection{Stabilisers, commutators and the groups $H(A)$}\label{grp:sec:3.1}

\emph{Stabilisers.} If $\gamma g_0=g_0$ and $\gamma\lambda=\lambda$, then
$\gamma A=\chi(\gamma)A$ with $\chi(\gamma)\in\Zp^\times$, and $\gamma L=\chi L$.
By \eqref{grp:eq:2.2} the action on labels has derivative $\chi$ at $0$. If
moreover $\chi(\gamma)=1$, then $\gamma\Lambda=\eta_\gamma\circ\Lambda$ with
$\eta_\gamma\in\widehat{\mathrm N}(\Zp)$, and $\gamma$ acts on the labels by
$n\mapsto\eta_\gamma^{-1}(n)$. In $z=1/n$ this is an element of $\Nott(\Zp)$.
Write $\eta_\gamma(n)=n+c_0+c_1/n+\cdots$. Comparing the coefficients of $R^0$
and $R^{-1}$ in $\gamma\Lambda=\eta_\gamma\circ\Lambda$ gives
$c_0=\gamma h_0-h_0$ and $c_1=\gamma h_1-h_1$ for every such $\gamma$. By
Lemma~\ref{grp:lem:1.1} these are the Artin--Schreier--Witt characters of
$-f_1L$ and $-f_2L^2$ (Section~\ref{grp:sec:3.7}). In $z$ the map $\eta_\gamma$
is $z\mapsto z-c_0z^2+(c_0^2-c_1)z^3+\cdots$, and the action on labels is its
inverse. In terms of $\Theta$: $\gamma\Theta=\vartheta_\gamma\circ\Theta$ with
$\vartheta_\gamma\in\Nott(\Zp)$, and $\gamma$ acts on $z$ by
$\vartheta_\gamma^{-1}$.

\emph{Commutators.}\label{grp:sec:3.2} For $g=z+xz^{i+1}+O(z^{i+2})$ and
$h=z+yz^{j+1}+O(z^{j+2})$ one has
$[g,h]=z\pm(i-j)xyz^{i+j+1}+O(z^{i+j+2})$, by comparing $g\circ h$ and
$h\circ g$. Hence for a closed subgroup with $\gr_k=p^{a_k}\Zp$ one has
$a_{i+j}\le a_i+a_j+v_p(i-j)$. A closed subgroup $H\subseteq P\subseteq\Nott$
with $\gr_kH=\gr_kP$ for all $k$ equals $P$, by successive approximation,
since the partial products converge coefficientwise.

\emph{The groups $H(A)$.}\label{grp:sec:3.3} Let $A$ be a $p$-torsion-free ring,
such as $\Zp$ or $W(k)$ with $k$ perfect, and put
$H(A)=\{m\in\Nott(A):\Schw(m)\in p^\kappa A[[z]]\}$, a group, with
$H(\Zp)=P_\kappa$. Equivalently $6\Schw(m)\in p^{\kappa'}A[[z]]$.

\begin{lemma}\label{grp:lem:3.3}
\leavevmode
\begin{enumerate}
\item For $m=z+\beta z^{K+1}+O(z^{K+2})$, $\Schw(m)=\binom{K+1}3\beta z^{K-2}+O(z^{K-1})$.
So $m\in H(A)\cap\Nott_{(K)}$ has $\beta\in p^{e_K}A$.
\item For $c\in p^{e_K}A$ put $\epsilon_1(c)=z/(1-cz)$ and, for $K\ge2$,
$\epsilon_K(c)=z+cz^{K+1}$ if $p\nmid K-1$ and $\epsilon_K(c)=z/(1-cz^K)$ if
$p\mid K-1$. Then $\epsilon_K(c)\in H(A)\cap\Nott_{(K)}$, with leading
coefficient $c$.
\item Every $m\in H(A)$ is a convergent ordered product
$m=\epsilon_1(c_1)\circ\epsilon_2(c_2)\circ\cdots$ with $c_K\in p^{e_K}A$, and
$\gr_K(H(A))=p^{e_K}A$. For $\kappa\ge1$, an element $m\in H(A)$ with
$b_1(m)\in pA$ satisfies $m\equiv z\bmod(p,z^{p^{\kappa'}})$, and an element
with $b_1(m)\equiv1\bmod p$ satisfies $m\equiv z/(1-z)\bmod(p,z^{p^{\kappa'}})$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) is a direct computation. (2) The map $\epsilon_1(c)$ is M\"obius. If
$p\nmid K-1$ and $h=z+cz^{K+1}$, then $h'''=(K+1)K(K-1)cz^{K-2}\in
p^{\kappa'}A[[z]]$ by the definition of $e_K$, and
$\frac32h''^2=\frac32(K+1)^2K^2c^2z^{2K-2}$ has valuation at least
$2(v(c)+v(K(K+1)))+v_p(3)\ge\kappa'$, because
$v(c)+v(K(K+1))\ge e_K+v((K-1)K(K+1))\ge\kappa'$ when $p\nmid K-1$. If $p\mid
K-1$, then $\Schw(\epsilon_K(c))=\Schw(g)$ for $g=1/\epsilon_K(c)=z^{-1}-cz^{K-1}$,
by M\"obius invariance. Now $g'=-z^{-2}(1+\epsilon z^K)$ with
$\epsilon=(K-1)c\in p^{\kappa'}A$, so $g''/g'=-2/z+\delta$ with
$\delta=K\epsilon z^{K-1}/(1+\epsilon z^K)\in p^{\kappa'}z^{K-1}A[[z]]$, and
$6\Schw(g)=(g''/g')'-\frac12(g''/g')^2=\delta'+2\delta/z-\frac12\delta^2\in
p^{\kappa'}A[[z]]$.

(3) The product follows from (1), (2) and successive approximation. For
$\kappa\ge1$ the coefficient $c_1=b_1(m)$, $e_K\ge1$ for $2\le K\le
p^{\kappa'}-2$, and $\epsilon_{p^{\kappa'}-1}(c)=z+cz^{p^{\kappa'}}$. This
gives the two congruences.
\end{proof}

\subsection{Normalized charts}\label{grp:sec:3.4}

In the coordinate $x=u/L$ one has $\Schw(\psi_L)(x)=L^2\Schw(\psi)(Lx)$ and
$\Schw(\psi)(x)=F_2(g_0(1+x))(1+x)^{-2}$, with $F_2$ as in
Definition~\ref{grp:def:kappa}. By Lemma~\ref{grp:lem:F2}, $F_2\equiv0\bmod
p^\kappa$ coefficientwise. Hence, at every base point $g_0$,
\begin{equation}\label{grp:eq:3.1}
 \psi_L\in H(W(\Omega_E)),\qquad
 \frac{\Schw(\psi_L)}{p^\kappa}\equiv L_0^2\,\bar Q\big(y(1+L_0x)\big)(1+L_0x)^{-2}=w(x)\pmod p,
\end{equation}
with $L_0$ the zeroth coordinate of $L$ and $w$ as in
Definition~\ref{grp:def:classes}. At $g_0=g_*$, $\bar Q(y)=Q_0$
(Lemma~\ref{grp:lem:kappa}).

\begin{lemma}[Lang's theorem in $H$]\label{grp:lem:3.4}
Equation \eqref{grp:eq:2.1} has a solution $\Theta\in H(W(\Omega_E))$. Its
solutions in $H(W(\Omega_E))$ are $\vartheta\circ\Theta$ with
$\vartheta\in P_\kappa$. If $b_1(\psi_L)\in pW$, then $\Theta$ can be chosen
with $b_1(\Theta)\in pW$.
\end{lemma}

\begin{proof}
Suppose $\Theta_K\in H(W(\Omega_E))$ and
$\delta_K:=\Theta_K^{\sigma^{-1}}\circ\psi_L\circ\Theta_K^{-1}\in H\cap\Nott_{(K)}$,
starting with $\Theta_1=z$ and $\delta_1=\psi_L$. Its leading coefficient $\beta$
lies in $p^{e_K}W$ by Lemma~\ref{grp:lem:3.3}(1). Choose $c\in
p^{e_K}W(\Omega_E)$ with $c-\sigma^{-1}c=\beta$, which is solvable after
division by $p^{e_K}$. Then $\Theta_{K+1}=\epsilon_K(c)\circ\Theta_K$ has
$\delta_{K+1}=\epsilon_K(\sigma^{-1}c)\circ\delta_K\circ\epsilon_K(c)^{-1}\in\Nott_{(K+1)}$.
The $\Theta_K$ converge coefficientwise to a solution in $H$, since the
condition on $\Schw$ is closed. Two solutions differ by a $\sigma$-fixed element
of $H(W(\Omega_E))$, that is, by an element of $H(\Zp)=P_\kappa$. For $K=1$,
$\beta=b_1(\psi_L)$, and $c\in pW$ can be chosen if $\beta\in pW$.
\end{proof}

A chart built from a solution $\Theta\in H$ is called \emph{normalized}. By
Lemma~\ref{grp:lem:1.1} it is one of the charts of Section~\ref{grp:sec:2}.

\emph{Local consequence.} For $\gamma$ as in Section~\ref{grp:sec:3.1},
$\gamma\Theta$ is again a solution in $H$, so $\vartheta_\gamma\in P_\kappa$. At
$E=F$ and $g_0=g_*$, with $\lambda\in K$ and $A\in W(O)$
(Section~\ref{gen:sec:3.1}), $\Gal(\bar F/K)$ fixes all data but $\Theta$. Let
$\Gamma$ be the image of $\Gal(\bar F/K)$ acting in a normalized chart at
$g_*$. Then $\Gamma\subseteq P_\kappa$ and $\gr_k(\Gamma)\subseteq p^{e_k}\Zp$.
The group $\Gamma$ is the Galois group over $K$ of the compositum of all
branches, at all departures and all lengths.

\emph{Transitions.} The transition \eqref{grp:eq:2.2} between two normalized
charts is $\Theta_0\circ(\text{affine})\circ\Theta_1^{-1}$, so its Schwarzian
vanishes modulo $p^\kappa$ and it lies in $\cA^\kappa$. The group
$\Gal(\Omega/\Fq(y))$ permutes the normalized chart data, so it acts through
$\cA^\kappa$ in every normalized chart.

\subsection[The homomorphism s and invariant forms]{The homomorphism~$s$ and invariant forms}\label{grp:sec:3.5}

For $m\in H(A)$ put
\[
 s(m)=\big(\Schw(m)/p^\kappa\big)\bmod p\in(A/p)[[z]].
\]
By the cocycle rule $s(f\circ g)=(s(f)\circ\bar g)\,\bar g'^2+s(g)$, where
$\bar g=g\bmod p$. Put
\[
 \mathcal Q(A)=(A/p)[[z]]/(z^{N_\kappa}),\qquad H'(A)=\{m\in H(A):b_1(m)\in pA\},\qquad P'=H'(\Zp).
\]

\begin{lemma}\label{grp:lem:3.5}
\leavevmode
\begin{enumerate}
\item $s:H'(A)\to\mathcal Q(A)$ is a homomorphism.
\item For $m\in H(A)\cap\Nott_{(K)}$, $2\le K\le N_\kappa+1$, with leading
coefficient $\beta$:
$s(m)\equiv\upsilon_K(\beta/p^{e_K})z^{K-2}\bmod z^{K-1}$, where
$\upsilon_K=\binom{K+1}3p^{e_K-\kappa}\in\Zp^\times$.
\item For $c\in A/p$ let $\rho_c(f)=f\big(\frac z{1+cz}\big)(1+cz)^{-4}$ on
$\mathcal Q(A)$, so $\rho_c\rho_{c'}=\rho_{c+c'}$, and put $\rho=\rho_1$. For
$f,g\in H(A)$,
\begin{equation}\label{grp:eq:3.2}
 s(f\circ g)\equiv\rho_{-\bar b_1(g)}\big(s(f)\big)+s(g)\pmod{z^{N_\kappa}}.
\end{equation}
For $\delta\in H(A)$ with $b_1(\delta)\equiv1\bmod p$ and $m\in H'(A)$,
$s(\delta m\delta^{-1})\equiv\rho(s(m))$. On monomials
$(\rho-1)z^j=-(j+4)z^{j+1}+O(z^{j+2})$.
\item For a polynomial $h=\sum_kh_kn^k\in\Fp[n]$ of degree at most $N_\kappa+2$
let $\lambda_h(f)=\sum_{j<N_\kappa}f_jh_{j+3}=\operatorname{Res}_{z=0}f(z)h(1/z)z^2dz$.
These forms, for $h$ modulo polynomials of degree at most $2$, are all the
$A/p$-linear forms on $\mathcal Q(A)$ with coefficients in $\Fp$, and
\begin{equation}\label{grp:eq:3.3}
 \lambda_h\big(\rho_c(f)\big)=\lambda_{h(n-c)}(f)\qquad(c\in A/p).
\end{equation}
Put $\mathsf n=n^p-n$. The $\rho$-invariant forms on $\mathcal Q$ have the
basis $\lambda_{n^3}$ (for $p\ge5$) and $\lambda_{\mathsf n^m}$,
$1\le m\le m_{\max}$, with
\[
 \lambda_{n^3}(f)=f_0,\qquad \lambda_{\mathsf n^m}(f)=\sum_{l=0}^m(-1)^{m-l}\tbinom ml f_{(p-1)l+m-3}.
\]
For $p=3$, $n^3\equiv\mathsf n$ modulo degree $\le2$ and $\lambda_{\mathsf n}(f)=f_0$.
We call these polynomials $h$ \emph{basic}.
\item $\chi_1=b_1\bmod p$ is a homomorphism $H(A)\to A/p$. If $A/p$ is reduced
and $b_1(g)\bmod p\in\Fp$ for all $g$ in a subgroup $H^\flat\subseteq H(A)$,
for instance $H^\flat=P_\kappa$, then $\chi_h:=\lambda_h\circ s$ is a
homomorphism $H^\flat\to A/p$ for every basic $h$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For $\kappa\ge1$, $g\in H'$ has $\bar g\equiv z\bmod z^{p^{\kappa'}}$ by
Lemma~\ref{grp:lem:3.3}(3), so $\bar g'\equiv1\bmod z^{p^{\kappa'}}$ and
$s(f\circ g)\equiv s(f)+s(g)$. For $\kappa=0$ only constant terms enter, and
$\bar g(0)=0$, $\bar g'(0)=1$.

(2) follows from Lemma~\ref{grp:lem:3.3}(1), since
$v_p\binom{K+1}3\le\kappa$ for $K\le p^{\kappa'}+1$.

(3) By Lemma~\ref{grp:lem:3.3}(3), $\bar g\equiv z/(1-\bar b_1(g)z)$ and
$\bar g'\equiv(1-\bar b_1(g)z)^{-2}$ modulo $z^{N_\kappa}$, which gives
\eqref{grp:eq:3.2}. Applying it twice to $\delta m\delta^{-1}$, the terms in
$s(\delta)$ add up to $s(\delta\delta^{-1})=0$.

(4) In the residue substitute $z=w/(1-cw)$. Then $z/(1+cz)=w$,
$1/z=1/w-c$ and $dz=dw/(1-cw)^2$, and the factor $(1+cz)^{-4}z^2$ becomes
$w^2(1-cw)^{-2}$, which cancels against $dz$. This gives \eqref{grp:eq:3.3}.
So $\lambda_h\circ\rho=\lambda_h$ if and only if $h(n)-h(n-1)$ has degree at
most $2$. Now $\Fp[n]=\bigoplus_{i<p}\Fp[\mathsf n]n^i$, and
$\Delta:h\mapsto h(n)-h(n-1)$ is $\Fp[\mathsf n]$-linear with kernel
$\Fp[\mathsf n]$, and $\Delta(n^i)$ has degree exactly $i-1$ for $1\le i\le
p-1$. Hence the invariant forms are as stated. For every basic $h$ and
$c\in\Fp$, $h(n-c)\equiv h$ modulo degree $\le2$. For $c$ in $A/p$,
$(n-c)^3\equiv n^3$ and $\mathsf n(n-c)=\mathsf n-(c^p-c)$.

(5) follows from \eqref{grp:eq:3.2} and \eqref{grp:eq:3.3}.
\end{proof}

\subsection{The characters as Artin--Schreier characters}\label{grp:sec:3.6}

Let $g_0\in\Sol$ be arbitrary, let $\mathfrak E\subseteq\Omega$ be a field
containing $\Fq(y)$ and $\lambda$, and let the chart at $g_0$ be normalized,
with $A\equiv1\bmod p$. This is possible because $A_0\in\Fp^\times$ follows
from $A=E'\sigma A$, and $A$ may be multiplied by an element of $\Zp^\times$.
Two cases are used: the \emph{local} case $\mathfrak E=K$, $g_0=g_*$, with
$\Omega$ a completed algebraic closure of $F$, and the \emph{global} case
$\mathfrak E=E_g$ with $g_0$ any solution (Section~\ref{grp:sec:4}). Modulo
$p$ the base point enters only through $y$: $L_0=\lambda/y$,
$b_1(\psi_L)=f_1L\equiv a$ and $s(\psi_L)=w$ are the elements of $\mathfrak E$
and $\mathfrak E[[x]]$ of Definition~\ref{grp:def:classes}, by
\eqref{grp:eq:3.1} and Lemma~\ref{grp:lem:kappa}.

For $\gamma\in\mathrm{Aut}(\Omega/\mathfrak E)$ let $h_\gamma\in\cA$ be its action in
the chart, $z_{g_0}(\gamma g)=h_\gamma(z_{g_0}(g))$. By Section~\ref{grp:sec:2},
$h_\gamma\circ\gamma\Theta=\Theta\circ\mathrm{Aff}_\gamma$ with
$\mathrm{Aff}_\gamma(x)=\alpha_\gamma+\varepsilon_\gamma x$, where
$\alpha_\gamma=(\gamma g_0-g_0)/([\lambda]A)\in pW(\Omega)$ and
$\varepsilon_\gamma=\gamma A/A\in1+pW(\Omega)$. In the local case
$\mathrm{Aff}_\gamma$ is the identity and $h_\gamma=\vartheta_\gamma^{-1}$.
Since $\alpha_\gamma^k/k!\in pW$ for $k\ge1$, composition with
$\mathrm{Aff}_\gamma$ changes neither a power series modulo $p$ nor a
Schwarzian modulo $p^{\kappa+1}$. So $h_\gamma\in\cA^+\cap\cA^\kappa$ and
$\bar h_\gamma=\bar\Theta\circ(\gamma\bar\Theta)^{-1}$. For
$h\in\cA^+\cap\cA^\kappa$ the series $g=(h-h(0))/h'(0)$ lies in $P_\kappa$, has
the same reduction modulo $p$ and the same Schwarzian as $h$, and
$b_1(g)\equiv b_1(h)\bmod p$. So \eqref{grp:eq:3.2} applies to all the maps
below, and $\chi_1,\chi_h$ extend to homomorphisms of $\cA^+\cap\cA^\kappa$.

\emph{The twisted torsor.} Put $G_c(x)=x/(1-cx)$, $\bar b=b_1(\Theta)\bmod
p\in\Omega$ and $\theta=\bar b^{1/p}$. By \eqref{grp:eq:2.1},
$\bar b=\sigma^{-1}\bar b+a$, that is, $\theta^p-\theta=a$. Put
\[
 \psi'=G_{[\theta]}\circ\psi_L\circ G_{-[\theta^p]},\qquad
 \Theta'=\Theta\circ G_{-[\theta^p]}\in H'(W(\Omega)).
\]
Then $\Theta'^{\sigma^{-1}}\circ\psi'=\Theta'$ and
$b_1(\psi')\equiv\theta+a-\theta^p=0$. M\"obius maps have $\Schw=0$, and $s$
commutes with $\sigma$ and with $\gamma$. Applying $s$ with \eqref{grp:eq:3.2},
\begin{gather*}
 s(\Theta')-\sigma^{-1}s(\Theta')=s(\psi')=\rho_{\theta^p}(w)=:r=\sum_jr_jz^j,\\
 r_j=\sum_{i\le j}\tbinom{-i-4}{j-i}\theta^{p(j-i)}w_i\quad\text{in }\mathcal Q(\Omega).
\end{gather*}

\begin{lemma}\label{grp:lem:3.6A}
For basic $h$ put $x_h=\lambda_h(s(\Theta'))\in\Omega$. Then
\[
 x_h-\sigma^{-1}x_h=\lambda_h(r)=\begin{cases}w_0&h=n^3,\\ c_m&h=\mathsf n^m,\end{cases}\qquad
 \chi_1(h_\gamma)=-(\gamma\theta^p-\theta^p),\quad \chi_h(h_\gamma)=-(\gamma x_h-x_h)
\]
for $\gamma\in\mathrm{Aut}(\Omega/\mathfrak E)$. Hence, for
$\chi=\beta\chi_1+\sum_h\beta_h\chi_h$ with $\beta,\beta_h\in\Fp$, the map
$\gamma\mapsto\chi(h_\gamma)$ is the Artin--Schreier character over $\mathfrak E$
of $-A(\chi)$, where
\[
 A(\chi)=\beta a+\beta_{n^3}w_0+\sum_{m=1}^{m_{\max}}\beta_{\mathsf n^m}c_m\in\mathfrak E,
\]
and $\chi(h_\gamma)=0$ for all $\gamma$ if and only if $A(\chi)\in\wpAS\mathfrak E$.
\end{lemma}

\begin{proof}
By \eqref{grp:eq:3.3},
$\lambda_h(\rho_{\theta^p}w)=\lambda_{h(n-\theta^p)}(w)$. Here
$(n-\theta^p)^3\equiv n^3$ and
$\mathsf n(n-\theta^p)=\mathsf n-(\theta^{p^2}-\theta^p)=\mathsf n-a^p$. So
$\lambda_{\mathsf n^m}(r)=\sum_{i\ge1}\binom mi(-a^p)^{m-i}\lambda_{\mathsf n^i}(w)=c_m$,
the term $i=0$ pairing to $0$. Next, $b_1(\bar h_\gamma)=\bar b-\gamma\bar b$.
Let $\gamma\theta=\theta+c$ with $c\in\Fp$. From
$\gamma\Theta=h_\gamma^{-1}\circ\Theta\circ\mathrm{Aff}_\gamma$ we get
$\gamma\Theta'=h_\gamma^{-1}\circ\Theta'\circ M$ with
$M=G_{[\theta^p]}\circ\mathrm{Aff}_\gamma\circ G_{-[(\theta+c)^p]}$, a M\"obius
map with $\bar M=G_{-c}$. By the cocycle rule and \eqref{grp:eq:3.2}, using
$b_1(\Theta')\equiv0$,
$\gamma s(\Theta')=\rho_c\big(s(h_\gamma^{-1})\big)+\rho_c\big(s(\Theta')\big)$.
Apply $\lambda_h$, which is $\rho_c$-invariant:
$\gamma x_h-x_h=\chi_h(h_\gamma^{-1})$. Finally
$x=\beta\theta^p+\sum\beta_hx_h$ is separable over $\mathfrak E$ with
$x^p-x=A(\chi)^p$ and $\chi(h_\gamma)=-(\gamma x-x)$. The fixed field of
$\mathrm{Aut}(\Omega/\mathfrak E)$ meets the separable closure in $\mathfrak E$, and
$A^p\equiv A\bmod\wpAS\mathfrak E$.
\end{proof}

\emph{The local case.} From now on until Section~\ref{grp:sec:3.8},
$\mathfrak E=K$ and $g_0=g_*$, under the hypotheses of Theorem~\ref{gen:thm:B}.
Then $\bar f_1\in\Fpbar[[y]]$ with $\bar f_1(0)=\frac{t-1}2\ne0$, and
$L_0=\alpha u^{-D}(1+O(y))$, so $a$ has pole exactly $D$, prime to $p$. The
field $K_1=K(\theta)$ is totally ramified of degree $p$ with break $D$. For its
normalized valuation $v_1$ one has $v_1(\theta)=-D$, $v_1(u)=p$ and
$v_1(du)=(p-1)(D+1)$. The group $\Gamma'=\Gamma\cap P'$ is the image of
$\Gal(\bar K/K_1)$, and $b_1(\Gamma)=\Zp$, a closed subgroup of $\Zp$ not
contained in $p\Zp$. For every $\Fp$-linear form $\lambda$ on $\mathcal Q(\Fp)$,
$\lambda\circ s$ on $\Gamma'$ is, up to sign, the Artin--Schreier character over
$K_1$ of $\lambda(r)=\sum_{j<N_\kappa}\lambda(z^j)r_j\in K_1$, because $s$ is a
homomorphism on $H'$ and $\gamma\Theta'=\vartheta_\gamma\circ\Theta'$ for
$\gamma\in\Gal(\bar K/K_1)$. Note $r_0=w_0=Q_0L_0^2$.

\begin{lemma}\label{grp:lem:3.6}
\leavevmode
\begin{enumerate}
\item Let $\kappa=0$ and assume (C2). The Artin--Schreier class of $r_0$ over
$K_1$ is nontrivial, with break $b$ if $b<D$ and $D+p(b-D)$ if $b>D$. This
break is not $D(p^2-p+1)$.
\item Let $\kappa\ge1$, so that $k_0=\ord_{T=0}\bar Q$ and $\varpi=q_{k_0}\ne0$.
Put
\[
 \gamma_j=[x^j]\,(1-x)^{-k_0-2}\big((dk_0-2D)-D(k_0-2)x\big)\in\Fp ,
\]
so that $\gamma_j=-2D$ for all $j$ when $k_0=0$. For every $j\ge0$, $r_j$ has
raw pole at most $p(D(j+2)-dk_0)$ in $K_1$, and
\begin{gather*}
 dr_j=\varpi\,\alpha^{j+2}u^{-D(j+2)+dk_0-1}du\cdot(\gamma_j+o(1)),\\
 v_1(dr_j)\ge-(b_j+1),\quad b_j:=D\big(p(j+1)+1\big)-p\,dk_0,
\end{gather*}
with equality if and only if $\gamma_j\ne0$. Hence, if $dk_0<D$: for every
nonzero $\lambda$ with top index $j_0=\max\{j:\lambda(z^j)\ne0\}$ and
$\gamma_{j_0}\ne0$, the class of $\lambda(r)$ over $K_1$ is nontrivial with
break $b_{j_0}$, that is, upper jump $(j_0+2)D-dk_0$ over $K$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The element $r_0\in K$ has reduced pole $b\notin\{0,D\}$. So its character
and that of $a$ span a $(\Z/p)^2$-extension of $K$ with upper jumps $D$ and
$b$. The restriction to $\Gal(\cdot/K_1)$ has lower break
$\psi_{K_1/K}(b)$, which is $D+p(b-D)$ if $b>D$ and $b$ if $b<D$. The equality
$D+p(b-D)=D(p^2-p+1)$ would force $b=pD$, but $p\nmid b$.

(2) Since $\kappa\ge1$ forces $\varepsilon\ge1$, $t\equiv-1\bmod p$ and
$\bar f_1(0)=-1$. So $\theta^p=\theta+a=-\alpha u^{-D}(1+\varepsilon_1)$ with
$v_1(\varepsilon_1)\ge\min(pd,(p-1)D)>0$. Also
$\omega_i=\varpi\binom{k_0-2}iy^{k_0}+O(y^{k_0+1})$ and $y=u^d$, so
\begin{gather*}
 w_i=\alpha^{i+2}u^{-D(i+2)+dk_0}\Big(\varpi\tbinom{k_0-2}i+O(u^d)\Big),\\
 dw_i=\alpha^{i+2}u^{-D(i+2)+dk_0-1}\Big(\varpi\tbinom{k_0-2}i\big(dk_0-D(i+2)\big)+O(u^d)\Big)du .
\end{gather*}
Since $v_1(\theta)=-D$ and $v_1(u)=p$, every term $\theta^{p(j-i)}w_i$ of $r_j$
has pole at most $pD(j-i)+p(D(i+2)-dk_0)$. As $d(\theta^p)=0$,
$dr_j=\sum_i\binom{-i-4}{j-i}\theta^{p(j-i)}dw_i$. All $j+1$ terms have the
leading order $u^{-D(j+2)+dk_0-1}du$, with total coefficient
$\varpi\alpha^{j+2}\gamma_j$, where
\begin{multline*}
 \gamma_j=\sum_{i\le j}(-1)^{j-i}\tbinom{-i-4}{j-i}\tbinom{k_0-2}i\big(dk_0-D(i+2)\big)\\
 =[x^j]\sum_{i\ge0}\tbinom{k_0-2}i\big(dk_0-2D-Di\big)x^i(1-x)^{-i-4}.
\end{multline*}
With $s=x/(1-x)$, $\sum_i\binom mis^i=(1-x)^{-m}$ and
$\sum_ii\binom mis^i=mx(1-x)^{-m}$ for $m=k_0-2$, this is the stated
generating function. Also
$v_1\big(u^{-D(j+2)+dk_0-1}du\big)=p(-D(j+2)+dk_0-1)+(p-1)(D+1)=-(b_j+1)$. The
$b_j$ increase strictly with $j$, and $b_j\equiv D\not\equiv0\bmod p$. So if
$\gamma_{j_0}\ne0$, $d\lambda(r)$ has pole exactly $b_{j_0}+1$, while the raw
pole of $\lambda(r)$ is at most $p(D(j_0+2)-dk_0)<pb_{j_0}$, because
$D(j_0+1)>dk_0$. Lemma~\ref{gen:lem:1.4} gives the break $b_{j_0}$, and
$\varphi_{K_1/K}(b_j)=D+(b_j-D)/p=(j+2)D-dk_0$.
\end{proof}

\subsection{The lower bound and the local group}\label{grp:sec:3.7}

The group $P_\kappa$ and, for $p\ge5$ and $\kappa\ge1$, its subgroup
$\ker\chi_{n^3}$ are treated together. For $\epsilon\in\{0,1\}$, with
$\epsilon=1$ only if $p\ge5$ and $\kappa\ge1$, put
\begin{gather*}
 P^\epsilon=\{h\in P_\kappa:\ \Schw(h)(0)\equiv0\bmod p^{\kappa+\epsilon}\},\qquad
 e^\epsilon_K=e_K+\epsilon\,[K=2],\\
 s^\epsilon(h)=s(h)+\epsilon\Big(\frac{\Schw(h)(0)}{p^{\kappa+1}}\bmod p\Big)z^0 .
\end{gather*}
So $P^0=P_\kappa$, $s^0=s$, and $P^1=\ker\chi_{n^3}$, since $\chi_{n^3}=s_0$
and $h\mapsto\Schw(h)(0)$ is a homomorphism on $\Nott$. The map $s^1$ is $s$
with the constant coefficient, which vanishes on $P^1$, replaced by the next
$p$-adic digit of $\Schw(h)(0)$. The same definitions are used over $A$,
giving $H^\epsilon(A)$. The map $s^\epsilon$ is a homomorphism
$H^\epsilon(A)\cap H'(A)\to\mathcal Q(A)$, by Lemma~\ref{grp:lem:3.5}(1) and
because the constant term of the cocycle rule is exactly additive. For
$m\in H^\epsilon(A)\cap\Nott_{(K)}$, $2\le K\le N_\kappa+1$, with leading
coefficient $\beta$: $\beta\in p^{e^\epsilon_K}A$ and
$s^\epsilon(m)\equiv\upsilon_K(\beta/p^{e^\epsilon_K})z^{K-2}\bmod z^{K-1}$, by
Lemma~\ref{grp:lem:3.5}(2) and $\Schw(m)(0)=\beta$ for $K=2$. The elementary
elements $\epsilon_K(c)$, $c\in p^{e^\epsilon_K}A$, lie in $H^\epsilon(A)$.
Hence $\gr_K(P^\epsilon)=p^{e^\epsilon_K}\Zp$, and
$(s^\epsilon,\ b_1/p\bmod p):P^\epsilon\cap P'\to\mathcal Q(\Fp)\times\Fp$ is
onto, since $\epsilon_1(p)$ has $s^\epsilon=0$ and $b_1/p=1$.

\begin{lemma}[Filling]\label{grp:lem:3.7}
Let $P\subseteq\Nott(\Zp)$ be a closed subgroup with $\gr_K(P)=p^{a_K}\Zp$ for
all $K\ge1$ and $a_1=0$, and put $P'=\{h\in P:b_1(h)\in p\Zp\}$. Let $N'\ge0$
and let $\sigma:P'\to\mathcal V$ be a continuous homomorphism to a finite
$\Fp$-space with a basis $(v_K)_{2\le K\le N'+1}$, such that:
\begin{itemize}
\item[(T)] for $2\le K\le N'+1$ and $m\in P\cap\Nott_{(K)}$ with leading
coefficient $\beta$, $\sigma(m)\in u_K(\beta/p^{a_K})v_K+\langle
v_{K'}:K'>K\rangle$ with $u_K\in\Fp^\times$;
\item[(S)] for every $K\ge N'+2$ there are $i\ne j$ with $i+j=K$ and
$a_i+a_j+v_p(i-j)\le a_K$.
\end{itemize}
If $M\subseteq P$ is a closed subgroup with $b_1(M)=\Zp$ such that
$(\sigma,\ b_1/p\bmod p):M\cap P'\to\mathcal V\times\Fp$ is onto, then $M=P$.
\end{lemma}

The lemma is used for two kinds of $P$. ($\alpha$) $P=P^\epsilon$,
$a_K=e^\epsilon_K$, $N'=N_\kappa$, $\sigma=s^\epsilon$,
$\mathcal V=\mathcal Q(\Fp)$, $v_K=z^{K-2}$, $u_K=\upsilon_K$. Here (T) is the
triangularity stated before the lemma, and (S) is checked at the end of the
proof. ($\beta$) $P=P(C)$ in the situation \eqref{grp:eq:3.4} below, with
$a_K=E_K$, $N'=Q-2$ and $\sigma=(V,b_*)$. There (T) and (S) are checked in
Lemma~\ref{grp:lem:ring}.

\begin{proof}
We show $\gr_K(M)=p^{a_K}\Zp$ for all $K$. Then $M=P$ by
Section~\ref{grp:sec:3.1}. For $K=1$ this is $b_1(M)=\Zp$.

\emph{$2\le K\le N'+1$, by induction on $K$.} There is $m\in M\cap P'$ with
$\sigma(m)=v_K$ and $b_1(m)/p\equiv0$, that is, $b_1(m)\in p^2\Zp$. Let
$\delta_1\in M$ with $b_1(\delta_1)=1$. Then $\delta_1^p\in M\cap P'$, and
$m_2=(\delta_1^{p})^{-b_1(m)/p}\circ m\in M\cap\Nott_{(2)}$ has
$\sigma(m_2)=\sigma(m)-\frac{b_1(m)}p\sigma(\delta_1^p)=\sigma(m)$, since $p$
divides $b_1(m)/p$. Suppose $m_j\in M\cap\Nott_{(j)}$, $2\le j<K$, has
$\sigma(m_j)=v_K$ and leading coefficient $\beta$. By (T) the
$v_j$-coordinate $u_j\beta/p^{a_j}$ of $\sigma(m_j)$ is $0$, since $j<K$, so
$\beta\in p^{a_j+1}\Zp$. By induction, and taking a $\Zp$-power, there is
$\delta_j\in M\cap\Nott_{(j)}\subseteq P'$ with leading coefficient $p^{a_j}$.
Then $m_{j+1}=\delta_j^{-\beta/p^{a_j}}\circ m_j\in M\cap\Nott_{(j+1)}$ and
$\sigma(m_{j+1})=\sigma(m_j)$, since $p$ divides the exponent. Finally
$m_K\in M\cap\Nott_{(K)}$ has $\sigma(m_K)=v_K$, so by (T) its leading
coefficient is $p^{a_K}$ times a unit.

\emph{$K\ge N'+2$, by induction on $K$.} Take $i,j$ as in (S), so
$1\le i,j<K$, and $g\in M\cap\Nott_{(i)}$, $h\in M\cap\Nott_{(j)}$ with
leading coefficients $p^{a_i}$, $p^{a_j}$. The commutator $[g,h]\in
M\cap\Nott_{(K)}$ has leading coefficient of valuation
$a_i+a_j+v_p(i-j)\le a_K$. Since $\gr_K(M)\subseteq\gr_K(P)=p^{a_K}\Zp$, we get
$\gr_K(M)=p^{a_K}\Zp$.

\emph{(S) for ($\alpha$).} For $K\ge N_\kappa+2$ we give $i+j=K$, $i\ne j$,
with $e^\epsilon_i+e^\epsilon_j+v_p(i-j)=e_K$. Note $e^\epsilon_K=e_K$ for
$K\ge3$. If $\kappa=0$, all $e$ vanish and $K\ge3$: take $(1,K-1)$ if $p\nmid
K-2$, and $(2,K-2)$ otherwise, since then $K-4\equiv-2$. If $\kappa\ge1$, then
$K\ge p^{\kappa'}+2$, and no index used below equals $2$. If $p\nmid K-2$ and
$p\nmid K+1$, take $(1,K-1)$: then
$v((K-2)(K-1)K)=v((K-1)K(K+1))$, so $e_{K-1}=e_K$. If $p\mid K+1$, take
$(p^{\kappa'}-1,K-p^{\kappa'}+1)$: here $e_{p^{\kappa'}-1}=0$, $i-j\equiv-1\bmod
p$, and for $j=K+1-p^{\kappa'}$, with $j\pm1$ units,
$e_j=\max(0,\kappa'-v(K+1-p^{\kappa'}))=e_K$. Indeed if $v(K+1)<\kappa'$ the
valuations agree, and otherwise both are $0$. If $p\mid K-2$ and $p\nmid K+1$,
which happens only for $p\ge5$, then $e_K=\kappa$ and
$e_{K-1}=\max(0,\kappa-v(K-2))$. Take $(1,K-1)$ if $v(K-2)\le\kappa$, and
$(p^{\kappa'}-1,K-p^{\kappa'}+1)$ otherwise. In the latter case
$e_{p^{\kappa'}-1}=0$, $j=K-p^{\kappa'}+1\equiv3-p^{\kappa'}\bmod p^{\kappa+1}$,
so $j-1,j,j+1$ are units and $e_j=\kappa$, and $i-j\equiv2p^{\kappa'}-4$ is a
unit.
\end{proof}

\begin{proposition}[Homomorphisms to $\Fp$]\label{grp:prop:3.7A}
\leavevmode
\begin{enumerate}
\item The continuous homomorphisms $P_\kappa\to\Fp$ are the combinations of
$\chi_1$ and the $\chi_h$, $h$ basic, and these are linearly independent. So
the Frattini quotient of $P_\kappa$ has dimension equal to the number of
classes.
\item In the situation \eqref{grp:eq:3.4} the continuous homomorphisms
$P(C)\to\Fp$ are the combinations of $\chi_1$,
$\chi_{\mathsf n^m}=\lambda_{\mathsf n^m}\circ V$ for $0\le m\le\lfloor(Q-4)/p\rfloor$,
and $b_*$ (Lemma~\ref{grp:lem:ring}), and these are linearly independent.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $(P,\sigma,\mathcal V)$ be the instance ($\alpha$) of
Lemma~\ref{grp:lem:3.7} with $\epsilon=0$, respectively the instance ($\beta$).
Let $\rho_P$ be the automorphism $\rho$ of $\mathcal Q$, respectively
$\rho_C(V,b)=(V(n+1),b)$ of $\mathcal W\times\Fp$. We use the following
facts. The listed maps are homomorphisms of $P$, by
Lemma~\ref{grp:lem:3.5}(5), respectively Lemma~\ref{grp:lem:ring}(6). We have
$\sigma(P')=\mathcal V$. For $\delta=z/(1-z)\in P$ and $m\in P'$,
$\sigma(\delta m\delta^{-1})=\rho_P(\sigma(m))$. The element
$\delta^p=z/(1-pz)$ has $\sigma(\delta^p)=0$ and $b_1(\delta^p)/p=1$. The
$\rho_P$-invariant linear forms on $\mathcal V$ are spanned by the
$\lambda_h$, $h$ basic, respectively by the $\lambda_{\mathsf n^m}$ on the
first factor and the second projection.

Independence: on $P'$ the listed homomorphisms other than $\chi_1$ are
independent linear forms composed with the surjection $\sigma$, and $\chi_1$
vanishes on $P'$ but not on $P$. Let $\chi\ne0$ be a homomorphism and
$M=\ker\chi$. Then $b_1(M)$ is a closed subgroup of $\Zp$ of index at most
$p$. If $b_1(M)=p\Zp$, then $M=P'$, since both have index $p$, and
$\chi\in\Fp\chi_1$. Otherwise $b_1(M)=\Zp$ and $M\ne P$. By
Lemma~\ref{grp:lem:3.7} the pair $(\sigma,b_1/p)$ is not onto on $M\cap P'$.
So some nonzero $\mu=\lambda\circ\sigma+c\,b_1/p$, with $\lambda$ a linear form
on $\mathcal V$ and $c\in\Fp$, vanishes on $M\cap P'=\ker(\chi|_{P'})$. Since
$\mu$ is a nonzero homomorphism of $P'$ and $\chi|_{P'}\ne0$, because
$MP'=P$, $\chi|_{P'}$ is a multiple of $\mu$. Write
$\chi|_{P'}=\lambda\circ\sigma+c\,b_1/p$. For $m\in P'$,
$\chi(\delta m\delta^{-1})=\chi(m)$, $b_1(\delta m\delta^{-1})=b_1(m)$ and
$\sigma(\delta m\delta^{-1})=\rho_P(\sigma(m))$. As $\sigma(P')=\mathcal V$,
$\lambda\circ\rho_P=\lambda$, so $\lambda$ is a combination of the invariant
forms. Also $\chi(\delta^p)=p\chi(\delta)=0$ gives $c=0$. So $\chi$ minus the
corresponding combination of the listed homomorphisms other than $\chi_1$
vanishes on $P'$, hence lies in $\Fp\chi_1$.
\end{proof}

\begin{theorem}\label{grp:thm:3.7B}
Assume the hypotheses of Theorem~\ref{gen:thm:B}. For a homomorphism
$\chi=\beta\chi_1+\sum_h\beta_h\chi_h$ of $P_\kappa$ let
$A(\chi)=\beta a+\beta_{n^3}w_0+\sum_m\beta_{\mathsf n^m}c_m\in K$.
\begin{enumerate}
\item $\chi$ is trivial on $\Gamma$ if and only if $A(\chi)\in\wpAS K$.
\item $\Gamma\Frat(P_\kappa)$ is the common kernel of the $\chi$ with
$A(\chi)\in\wpAS K$. Its index in $P_\kappa$ is $p^c$, where $c$ is the
dimension of the space of $\Fp$-linear relations among the classes in
$K/\wpAS K$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) is Lemma~\ref{grp:lem:3.6A} in the local case, since
$h_\gamma=\vartheta_\gamma^{-1}$ and $\gamma\mapsto\vartheta_\gamma$ maps
$\Gal(\bar K/K)$ onto $\Gamma$. (2) $P_\kappa$ is a pro-$p$ group, so
$\Frat(P_\kappa)$ is the common kernel of all homomorphisms to $\Fp$, which are
the $\chi$ above (Proposition~\ref{grp:prop:3.7A}). A closed subgroup
containing $\Frat(P_\kappa)$ is the common kernel of the homomorphisms that
vanish on it. Apply (1).
\end{proof}

We now state the main theorem on charts and on the local group. Its proof
occupies the rest of this section.

\begin{theorem}[Main Theorem]\label{grp:thm:main}
Assume $n\ge2$, $p\nmid n$, and the hypotheses of Theorem~\ref{gen:thm:B} at
$y=0$. No hypothesis is needed at the critical places.
\begin{enumerate}
\item For every $g_0\in\Sol$ there is a bijection $z_{g_0}:\Sol\to p\Zp$ with
$z_{g_0}(g_0)=0$ and $v_p(z_{g_0}(g)-z_{g_0}(g'))=\dep(g,g')$. The charts can be
chosen, normalized charts, so that any two differ by an element of
$\cA^\kappa$, and every element of $\Gal(\Omega/\Fq(y))$ acts on $p\Zp$
through $\cA^\kappa$.
\item The stabiliser of $g_0$ acts by $z\mapsto\chi(\gamma)z+O(z^2)$, where
$\chi(\gamma)=\gamma U/U$ for $U=[\lambda]A$ is the unit-root character of
$c_1\sigma$. Its kernel acts through $\Nott(\Zp)$ as the Galois group of the
Lang torsor of Lemma~\ref{grp:lem:1.1}. The two additive coordinates $-b_1$ and
$b_1^2-b_2$ of the action on labels give the Artin--Schreier--Witt characters
of $f_1L$ and $f_2L^2$.
\item Let $\Gamma$ be the Galois group over $K$ of the compositum of all
branches at $y=0$, in a normalized chart at $g_*$. Then $\Gamma\subseteq
P_\kappa$, and
\[
 \Gamma=P_\kappa=\{h\in\Nott(\Zp):\ \Schw(h)\equiv0\bmod p^\kappa\}
 \quad\Longleftrightarrow\quad\text{\textup{(I)}} .
\]
In that case $\gr_k(\Gamma)=p^{e_k}\Zp$ for $k\ge1$, and $\Gamma$ is the group
of $h\in\Nott(\Zp)$ of the form $h=(\alpha z+\beta)/(\gamma z+\delta)$ with
$\alpha,\beta,\gamma,\delta\in\Zp[[z]]$ whose derivatives lie in
$p^{\kappa'}\Zp[[z]]$. Over $F$ the group is $\Gamma\rtimes\mu_d$, with
$\mu_d$ acting by $z\mapsto sz$, with or without (I).
\end{enumerate}
\end{theorem}

\begin{proof}
Part (1) is Proposition~\ref{grp:prop:2} together with
Section~\ref{grp:sec:3.4}. Part (2) is Section~\ref{grp:sec:3.1}: the
characters of $-f_1L$ and $-f_2L^2$ are $c_0$ and $c_1$, and in $z$ the action
on labels $\eta_\gamma^{-1}$ has $b_1=c_0$ and $b_2=c_0^2+c_1$, so
$-b_1=-c_0$ and $b_1^2-b_2=-c_1$. In part (3), $\Gamma\subseteq P_\kappa$ is
Section~\ref{grp:sec:3.4}. If (I) holds, $\Gamma\Frat(P_\kappa)=P_\kappa$ by
Theorem~\ref{grp:thm:3.7B}(2), so the closed subgroup $\Gamma$ equals
$P_\kappa$. If (I) fails, some $\chi\ne0$ is trivial on $\Gamma$, so
$\Gamma\ne P_\kappa$. The graded pieces are Lemma~\ref{grp:lem:3.3}(3), and
the fractional linear form is Lemma~\ref{grp:lem:5.1}. The statement over $F$
is proved in Section~\ref{grp:sec:3.8}.
\end{proof}

\emph{The Lie algebra.}\label{grp:sec:lie} Write $\gr_j\Gamma=p^{d_j}\Zp$,
where $\gr_j\Gamma$ is the closed subgroup of leading coefficients of
$\Gamma\cap\Nott_{(j)}$. The next result holds with or without (I).

\begin{proposition}\label{grp:prop:lie}
For every $\Phi$ satisfying the hypotheses of Theorem~\ref{gen:thm:B},
\[
 d_1=0,\qquad e_j\le d_j\le\varepsilon+v_p((j-2)!)\qquad(j\ge2).
\]
So every $\gr_j\Gamma$ is nonzero. For every $w$ the image $\Gamma_{\le w}$ of
$\Gamma$ in the group of $w$-jets $\Nott(\Zp)/\Nott_{(w+1)}$ has index
$p^{d_1+\dots+d_w}$ there, hence is open, and its rational Lie algebra is the
full algebra $\bigoplus_{i=1}^w\Q_p\ell_i$, $[\ell_i,\ell_j]=(i-j)\ell_{i+j}$,
with truncation.
\end{proposition}

The statement concerns rational Lie algebras only. Beyond the Lazard range it
does not identify integral group logarithms with an integral Lie lattice.

To prove the upper bound we use the Cohen ring of $K$. Let $u_X$ be a
uniformizer of $K$ with $u_X^d=X$, put $t_X=[u_X]$, and let
$O(K)=W(\Fpbar)((t_X))^\wedge$. It is a subring of $W(K)$: a sum
$\sum_jb_jt_X^j$ with $b_j\to0$ as $j\to-\infty$ converges coordinatewise. It
is stable under $\sigma$, which acts by $\sigma$ on coefficients and by
$t_X\mapsto t_X^p$.

\begin{lemma}\label{grp:lem:cohen}
In $O(K)$ one has $g_*\in t_X^dW(\Fpbar)[[t_X]]^\times$, all $\gamma_k$ and
$f_j$ lie in $W(\Fpbar)[[t_X]]$, and $L=a_0't_X^{-D}(1+O(t_X))$ with
$a_0'\in W(\Fpbar)^\times$.
\end{lemma}

\begin{proof}
Since $g_*=[X]+\Phi(\sigma g_*)$ and $\sigma[X]=[X]^p$, iteration gives
$g_*\in W(\Fq)[[[X]]]$ with $g_*\equiv[X]$ to first order, and
$[X]=t_X^d$. So $g_*\in t_X^dW[[t_X]]^\times$, and the $\gamma_k$ of
\eqref{gen:eq:3.2} and the $f_j$ lie in $W(\Fpbar)[[t_X]]$. The element
$[\lambda]A$ is a unit solution of $Y=c_1\sigma Y$ with $c_1\in W(\Fq)[[[X]]]$,
and $c_1=t[a_t]t_X^{pd(t-1)}\cdot(\text{unit})$. The unit solutions of this
equation form one $\Zp^\times$-orbit. One of them is
$a_0t_X^{-ph_0}\prod_{j\ge0}\sigma^j(v)$ for a unit $v\in W[[t_X]]$ and
$a_0\in W(\Fpbar)^\times$, since $(p-1)ph_0=pd(t-1)$. Hence
$L=[\lambda]A/g_*\in O(K)$ and $L=a_0't_X^{-D}(1+O(t_X))$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{grp:prop:lie}]
The bound $e_j\le d_j$ holds because $\Gamma\subseteq P_\kappa$ and
$\gr_j(P_\kappa)=p^{e_j}\Zp$. Also $d_1=0$ because $b_1(\Gamma)=\Zp$.

\emph{Step 1: $d_2\le\varepsilon$.} The map $g\mapsto(b_1(g),\Schw(g)(0))$ is a
continuous homomorphism $\Nott(\Zp)\to\Zp^2$, because
$\Schw(f\circ g)(0)=\Schw(f)(0)+\Schw(g)(0)$ by the cocycle rule. An element
$g\in\Gamma$ with $b_1(g)=0$ lies in $\Nott_{(2)}$, with leading coefficient
$b_2=\Schw(g)(0)$. So it suffices to show that the image $\Pi\subseteq\Zp^2$
of $\Gamma$ contains $(0,p^\varepsilon)$.

For $\gamma\in\Gal(\bar K/K)$ let $\eta_\gamma(n)=n+c_0+c_1n^{-1}+\cdots$ be as
in Section~\ref{grp:sec:3.1}. Then $c_0=\gamma h_0-h_0$ and
$c_1=\gamma h_1-h_1$, where $h_i-\sigma^{-1}h_i=\alpha_i$ with
$\alpha_0=-f_1L$ and $\alpha_1=-f_2L^2$. In $z$, $\eta_\gamma$ is
$z\mapsto z-c_0z^2+(c_0^2-c_1)z^3+\cdots$, so
$(b_1,\Schw(\cdot)(0))(\eta_\gamma^{-1})=(c_0,c_1)$ and
$\Pi=\{(\gamma h_0-h_0,\ \gamma h_1-h_1)\}$.

\emph{Witt duality.} For $\alpha\in W(K)$ and $h\in W(\Omega)$ with
$h-\sigma^{-1}h=\alpha$, the element $\chi_\alpha(\gamma)=\gamma h-h$ is
$\sigma$-fixed, so it lies in $W(\Fp)=\Zp$, and $\chi_\alpha$ is a
homomorphism. Modulo $p^m$ it is the Artin--Schreier--Witt character of the
class of $\alpha$ in $W_m(K)/(\sigma-1)W_m(K)$. Indeed
$\sigma h-h=\sigma\alpha\equiv\alpha\bmod(\sigma-1)W(K)$, and a solution
$H\in W(K^{\rm sep})$ of $\sigma H-H=\sigma\alpha$ differs from $h$ by an
element of $W(\Fp)$. By Witt's theory,
$W_m(K)/(\sigma-1)W_m(K)\cong\Hom(G_K,\Z/p^m)$, so for $n_0,n_1\in\Z$
\[
 n_0c_0+n_1c_1\equiv0\bmod p^m\ \text{on }\Gamma\iff
 \beta:=n_0\alpha_0+n_1\alpha_1\in(\sigma-1)W(K)+\cV^mW(K).
\]
By Lemma~\ref{grp:lem:cohen}, $\alpha_0$ has poles of order at most $D$ in
$t_X$, and $\alpha_1=-\sum_kF_{2,k}g_*^kL^2$ has poles of order at most $2D$.
The coefficient of $t_X^{-2D}$ in $\alpha_1$ is $-F_{2,0}a_0'^2$, of valuation
$\varepsilon$, and the terms $k\ge1$ have poles of order at most $2D-dk$.

(i) \emph{Reduction.} $W(\Fpbar)[[t_X]]\subseteq(\sigma-1)O(K)$: the equation
$\sigma y-y=b$ is solvable in $W(\Fpbar)$, and for $x\in t_XW[[t_X]]$ the sum
$y=-\sum_{n\ge0}\sigma^n(x)$ converges. Also
$bt_X^{-pj}-\sigma^{-1}(b)t_X^{-j}=(\sigma-1)(\sigma^{-1}(b)t_X^{-j})$. Modulo
$p^mO(K)\subseteq\cV^mW(K)$ an element of $O(K)$ has finitely many polar terms.
So every $\beta\in O(K)$ is congruent modulo $(\sigma-1)O(K)+p^mO(K)$ to a
finite sum $R_\beta=\sum_{j>0,\ p\nmid j}r_jt_X^{-j}$, and a term $t_X^{-J}$
of $R_\beta$ receives contributions only from the terms $t_X^{-Jp^a}$,
$a\ge0$, of $\beta$.

(ii) \emph{Reduced sums.} If a finite sum $R=\sum_{j>0,\ p\nmid j}r_jt_X^{-j}$
lies in $(\sigma-1)W(K)+\cV^mW(K)$, then all $r_j\in p^mW(\Fpbar)$. We argue by
induction on $m$, the case $m=0$ being empty. Let $R=\sigma Y-Y+\cV^mZ$ with
$m\ge1$. Zeroth Witt coordinates are additive, $[u_X]^{-j}$ has zeroth
coordinate $u_X^{-j}$, and $\cV^mZ$ has zeroth coordinate $0$. So
$\sum_j\bar r_ju_X^{-j}=Y_0^p-Y_0$ with $Y_0\in K$. A nonzero left side has a
pole of order prime to $p$, while the right side is integral if $Y_0$ is and
otherwise has a pole of order divisible by $p$. So all $\bar r_j=0$ and
$Y_0\in\Fp$. Write $r_j=pr_j'$, $R=pR'=\cV\sigma R'$ and $Y=[Y_0]+\cV Y'$.
Since $\sigma\cV=p$ and $\sigma[Y_0]=[Y_0]$, $\sigma Y-Y=\cV(\sigma Y'-Y')$, and
$\cV^mZ=\cV(\cV^{m-1}Z)$. As $\cV$ is injective,
$\sigma R'=(\sigma-1)Y'+\cV^{m-1}Z$, and
$R'=\sigma R'-(\sigma-1)R'\in(\sigma-1)W(K)+\cV^{m-1}W(K)$. By induction
$r'_j\in p^{m-1}W$.

Now let $(n_0,n_1)$ annihilate the image $\Pi_m$ of $\Pi$ in $(\Z/p^m)^2$ for
the standard pairing. Then $\beta=n_0\alpha_0+n_1\alpha_1\in O(K)$ has poles of
order at most $2D$, the number $2D$ is prime to $p$, and $\beta$ has no term
$t_X^{-2Dp^a}$ with $a\ge1$. By (i) the coefficient of $t_X^{-2D}$ in
$R_\beta$ is $-n_1F_{2,0}a_0'^2$, and by (ii) it lies in $p^mW$. So
$v_p(n_1)\ge m-\varepsilon$. Hence $(0,p^\varepsilon)$ is orthogonal to the
annihilator of $\Pi_m$, so it lies in $\Pi_m$ by finite abelian duality. As
$\Pi$ is compact, $(0,p^\varepsilon)\in\bigcap_m(\Pi+p^m\Zp^2)=\Pi$.

\emph{Step 2: brackets.} Let $g_1\in\Gamma$ with $b_1(g_1)=1$ and, for
$j\ge2$, $g_j\in\Gamma\cap\Nott_{(j)}$ with leading coefficient $p^{d_j}$. The
commutator $[g_1,g_j]\in\Gamma\cap\Nott_{(j+1)}$ has leading coefficient
$\pm(1-j)p^{d_j}$, so $d_{j+1}\le d_j+v_p(j-1)$. With Step 1,
$d_j\le\varepsilon+\sum_{i=1}^{j-2}v_p(i)=\varepsilon+v_p((j-2)!)$. The
remaining assertions follow, since the successive quotients of the filtration
of $\Gamma_{\le w}$ are the $\gr_j\Gamma\subseteq\Zp$.
\end{proof}

Equality $d_2=\varepsilon$ holds in Proposition~\ref{grp:prop:3.7D}(3), (4) and
when $\kappa=\varepsilon$. In Proposition~\ref{grp:prop:3.7D}(5),
$d_2=E_2=1<\varepsilon=2$.

\emph{A second coefficient ring.}\label{grp:sec:ring} The groups of
Theorem~\ref{grp:thm:main}(3) consist of fractional linear maps with entries
in a ring of series (Lemma~\ref{grp:lem:5.1}). There is a second ring of this
kind, attached to a special shape of $\Phi$. For a ring $C$ of power series
over $\Zp$, write $\cA(C)$ for the elements of $\cA$ of the form
$(\alpha z+\beta)/(\gamma z+\delta)$ with $\alpha,\beta,\gamma,\delta\in C$ and
$\delta(0)\in\Zp^\times$, and put $P(C)=\cA(C)\cap\Nott$. Suppose
\begin{equation}\label{grp:eq:3.4}
 Q=p^h,\quad h\ge2,\qquad
 \overline{\Phit}(y)\ \text{is fractional linear in }y\text{ over }\Fpbar(y^Q).
\end{equation}
Put $C=\Zp[[z^Q]]+p\Zp[[z]]$, so $C\bmod p=\Fp[[z^Q]]$, and let
$E_j=\min(\epsilon_{j-1},\epsilon_j,\epsilon_{j+1})$ with
$\epsilon_j=[Q\nmid j]$. Then $E_j=0$ in the three classes $0,\pm1\bmod Q$ and
$E_j=1$ otherwise.

For a perfect field $k$ put $R_k=k[[x^Q]]=\{f^Q:f\in k[[x]]\}$ and
$F_k=k((x^Q))$. The monomials $1,x,\dots,x^{Q-1}$ form a basis of $k((x))$
over $F_k$ and of $k[[x]]$ over $R_k$, since their exponents lie in distinct
classes modulo $Q$. The ring $R_k$ is stable under substitution
$x\mapsto\bar m(x)$ for $\bar m\in xk[[x]]$, because
$f^Q\circ\bar m=(f\circ\bar m)^Q$. Let $\bar\cA_k$ be the set of
$\bar m\in xk[[x]]$ with $\bar m'(0)\ne0$ that are fractional linear over
$F_k$, that is, $\bar m=M\cdot x$ for some $M\in\mathrm{GL}_2(F_k)$ acting by
M\"obius transformations.

\begin{lemma}\label{grp:lem:ring}
In the situation \eqref{grp:eq:3.4}:
\begin{enumerate}
\item $\bar\cA_k$ is a group under composition.
\item Each $\bar m\in\bar\cA_k$ has a unique normal form $\bar m=b+a\,x/(1+cx)$
with $a,b,c\in R_k$, $b(0)=0$ and $a(0)=\bar m'(0)$. If $\bar m$ has
coefficients in $\Fp$, then $a,b,c\in\Fp[[x^Q]]$.
\item $\bar\cA_k$ is closed for coefficientwise convergence.
\item $\cA(C)=\{h\in\cA:\bar h\in\bar\cA_{\Fp}\}$, and $\cA(C)$ and $P(C)$ are
closed subgroups of $\cA$. The group
$H_C(W(k))=\{m\in\Nott(W(k)):\bar m\in\bar\cA_k\}$ is closed, stable under
coefficientwise Frobenius, and $H_C(W(k))\cap\Nott(\Zp)=P(C)$.
\item $\gr_K(P(C))=p^{E_K}\Zp$, and the same holds over $W(k)$ with the
elementary elements below.
\item Write the action of $h\in H_C(W(k))$ on labels $n=1/z$ as
$n\mapsto n+c(h)+\sum_{i\ge1}\varphi_in^{-i}$, so $c=-b_1$. Then
$\varphi_i\in pW(k)$ for $1\le i\le Q-3$. Put
$\mathcal W=\bigoplus_{i=1}^{Q-3}k\,n^{-i}$,
$V(h)=\sum_{i=1}^{Q-3}(\varphi_i/p\bmod p)n^{-i}$ and
$b_*(h)=\varphi_{Q-2}\bmod p$. Then
\begin{gather*}
 c(f\circ g)=c(f)+c(g),\qquad b_*(f\circ g)=b_*(f)+b_*(g),\\
 V(f\circ g)=V(g)+V(f)(n+\bar c(g)),
\end{gather*}
with $V(f)(n+\bar c)$ expanded in $n^{-1}$ and truncated at $n^{-(Q-3)}$. For
$h\in k[n]$ of degree at most $Q-4$ the forms $\lambda_h(V)=[n^{-1}]V(n)h(n)$
give a perfect pairing with $\mathcal W$, and
$\lambda_h(V(n+c))=\lambda_{h(n-c)}(V)$. The maps
$\chi_{\mathsf n^m}=\lambda_{\mathsf n^m}\circ V$,
$0\le m\le\lfloor(Q-4)/p\rfloor$, $b_*$ and $\chi_1$ are homomorphisms
$P(C)\to\Fp$, and $\sigma=(V,b_*)$ is a homomorphism
$P(C)'\to\mathcal W\times\Fp$ satisfying (T) and (S) of
Lemma~\ref{grp:lem:3.7}, onto, with the conjugation rule
$\sigma(\delta m\delta^{-1})=\rho_C(\sigma(m))$ and the invariant forms listed
in the proof of Proposition~\ref{grp:prop:3.7A}.
\item At every base point $\psi_L\in H_C(W(\Omega))$, and \eqref{grp:eq:2.1}
has a solution $\Theta\in H_C(W(\Omega))$, unique up to left composition with
elements of $P(C)$. In the corresponding \emph{$C$-charts}, $\Gamma\subseteq
P(C)$, and $\Gal(\Omega/\Fq(y))$ acts through $\cA(C)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $(M\cdot x)\circ\bar m=M^{\bar m}\cdot\bar m$, where $M^{\bar m}$ has the
entries of $M$ composed with $\bar m$, and these may be taken in $R_k$. From
$x=\bar m\circ\bar m^{-1}=M^{\bar m^{-1}}\cdot\bar m^{-1}$ we get
$\bar m^{-1}=(M^{\bar m^{-1}})^{-1}\cdot x$.

(2) $M$ is unique up to a scalar. Otherwise $x$ satisfies a nonzero polynomial
of degree at most $2$ over $F_k$, while $[F_k(x):F_k]=Q\ge9$. Take the entries
$\alpha,\beta,\gamma,\delta$ of $M$ in $R_k$, not all in $x^QR_k$. Then
$\delta(0)\ne0$. If $\delta\in x^QR_k$ and $\gamma(0)\ne0$, the denominator has
order $1$, so the numerator $\alpha x+\beta$ has order $2$, but its order is
$\equiv0$ or $1\bmod Q$. If $\gamma,\delta\in x^QR_k$, the numerator has order
at most $1$ and the denominator order at least $Q$. Hence $\bar m=b+ax/(1+cx)$
with $b=\beta/\delta$, $c=\gamma/\delta$ and $a=(\alpha\delta-\beta\gamma)/\delta^2$,
unique, with $b(0)=0$ and $a(0)=\bar m'(0)$. If the coefficients of $\bar m$
lie in $\Fp$, the Frobenius of $k$ carries the normal form to a normal form of
$\bar m$, and uniqueness applies.

(3) Write $\bar m=\sum_{i<Q}\mu_ix^i$ with $\mu_i\in R_k$. Comparing the
components of $\bar m(1+cx)=b(1+cx)+ax$ on the basis $1,\dots,x^{Q-1}$ gives
$\mu_0+c\mu_{Q-1}x^Q=b$, $\mu_1+c\mu_0=bc+a$ and $\mu_i+c\mu_{i-1}=0$ for
$2\le i\le Q-1$. As $\mu_1(0)=\bar m'(0)\ne0$, $\bar m\in\bar\cA_k$ if and only
if $\mu_i\mu_1^{i-2}=\mu_2^{i-1}$ for $3\le i\le Q-1$. Then $c=-\mu_2/\mu_1$, and
$b,a$ are given by the first two equations. These conditions are closed.

(4) If $\bar h=(\bar\alpha z+\bar\beta)/(\bar\gamma z+\bar\delta)$ over
$\Fp[[z^Q]]$, lift the four entries to $\Zp[[z^Q]]\subseteq C$. Then
$\beta'=h(\gamma z+\delta)-\alpha z$ lies in $C$, since
$\beta'-\beta\in p\Zp[[z]]$, and $h=(\alpha z+\beta')/(\gamma z+\delta)$. The
converse is reduction. By (1) and (3), $\cA(C)$ and $P(C)$ are closed
subgroups, and the statement over $W(k)$ follows in the same way with (2).

(5) Let $m\in H_C\cap\Nott_{(K)}$, $K\ge2$, with normal form
$\bar m=b+ax/(1+cx)$. The coefficient of $x^2$ in $\bar m$ is $-c(0)=0$, so
$c\in x^QR_k$, and $\bar m-x=b+(a-1)x-acx^2/(1+cx)$ is a sum of three terms
whose orders, when finite, are $\equiv0,1,2\bmod Q$. So the leading coefficient
of $m$ is divisible by $p$ unless $K+1\equiv0,1,2\bmod Q$, that is, unless
$E_K=0$. Conversely, $\epsilon_1(c)=z/(1-cz)$ is M\"obius, and $z+cz^{K+1}$
with $c\in p\Zp$ reduces to $x$. If $E_K=0$, the elements $z+cz^{K+1}$ for
$K\equiv0$ or $-1\bmod Q$, with reductions $x(1+\bar cx^K)$ and
$x+\bar cx^{K+1}$, and $z/(1-cz^K)$ for $K\equiv1\bmod Q$, with reduction
$x/(1-\bar cx^{K-1}\cdot x)$, lie in $P(C)$ for every $c\in\Zp$. These
elementary elements have leading coefficient $c$, and
Section~\ref{grp:sec:3.1} gives the claim.

(6) With the normal form of (2), write $c=c(0)+c'$ with $c'\in x^QR_k$, and
$\mu_0=x/(1+c(0)x)$. Then
$\bar h=b+a\mu_0/(1+c'\mu_0)=\mu_0+O(x^Q)=\mu_0\circ(x+O(x^Q))$, whose label
action is $n\mapsto n+c(0)+O(n^{2-Q})$. This proves $\varphi_i\in pW(k)$ for
$i\le Q-3$. For $f,g\in H_C$, $f(g(n))=g(n)+c(f)+\sum_i\varphi_i(f)g(n)^{-i}$
and $g(n)^{-i}=(n+c(g))^{-i}(1+\epsilon)^{-i}$ with
$\epsilon\in pn^{-2}W[[n^{-1}]]+n^{1-Q}W[[n^{-1}]]$. For $i\le Q-3$, where
$p\mid\varphi_i(f)$, the correction is $0\bmod p^2$ in degrees $\ge2-Q$, and
$\varphi_i(f)(n+c(g))^{-i}\bmod p^2$ depends only on $\bar c(g)$. For $i\ge Q-2$
the term contributes only in degrees $\le2-Q$, and in degree $2-Q$ only
$\varphi_{Q-2}(f)$. This gives the composition rules. The pairing is perfect,
and the shift rule is the translation invariance of the residue at $\infty$.
Since $\mathsf n(n-c)=\mathsf n$ for $c\in\Fp$, the listed maps are
homomorphisms, and $\bar c=0$ on $P(C)'$.

For (T): an element $m\in P(C)\cap\Nott_{(K)}$ with leading coefficient $\beta$
acts on labels by $n\mapsto n-\beta n^{1-K}+O(n^{-K})$. So for $2\le K\le Q-2$,
$\sigma(m)=-(\beta/p)n^{1-K}$ plus lower powers of $n$ and the
$b_*$-coordinate, and for $K=Q-1$, $\sigma(m)=(0,-\bar\beta)$. This is (T) with
$v_K=n^{1-K}$ for $K\le Q-2$, $v_{Q-1}=(0,1)$ and $u_K=-1$. Surjectivity:
$\sigma(z+pz^{K+1})=(-n^{1-K},0)$ for $2\le K\le Q-2$ and
$\sigma(z+z^Q)=(0,-1)$, and $\epsilon_1(p)=z/(1-pz)$ has $\sigma=0$ and
$b_1/p=1$. Conjugation: for $\delta=z/(1-z)$, with label action $n\mapsto n-1$,
and $m\in P(C)'$, two applications of the composition rule give
$V(\delta m\delta^{-1})=V(m)(n+1)$ and $b_*(\delta m\delta^{-1})=b_*(m)$,
because M\"obius maps have $V=0$ and $b_*=0$. Put $\rho_C(V,b)=(V(n+1),b)$. By
the perfect pairing, $\lambda_h$ is $\rho_C$-invariant if and only if
$h(n-1)=h(n)$, that is, $h\in\Fp[\mathsf n]$. So the $\rho_C$-invariant forms on
$\mathcal W\times\Fp$ are spanned by the $\lambda_{\mathsf n^m}$,
$0\le m\le\lfloor(Q-4)/p\rfloor$, and the second projection.

For (S) with $K\ge Q$: take $(1,K-1)$ when $K\not\equiv2\bmod p$ and
$K\not\equiv-1\bmod Q$. Then $K-2$ is a unit and $E_{K-1}\le E_K$, since
$E_{K-1}>E_K$ only for $K\equiv-1\bmod Q$. Otherwise take $(Q-1,K-Q+1)$. Here
$K\ne2Q-2$, since $2Q-2\equiv-2$ falls in the first case. Then $E_{Q-1}=0$,
the difference $2Q-2-K$ is $\equiv-4$ or $-1\bmod p$, a unit, and if $E_K=0$
then $K\equiv-1\bmod Q$, because $K\equiv0,1\bmod Q$ are not $\equiv2\bmod p$.
So $K-Q+1\equiv0\bmod Q$ and $E_{K-Q+1}=0$.

(7) Write $\overline{\Phit}=(\alpha T+\beta)/(\gamma T+\delta)$ with
$\alpha,\dots,\delta\in\Fpbar[T^Q]$. Then
$\alpha\big((y(1+X))^Q\big)=\alpha(y^Q(1+X^Q))\in R_\Omega$, and similarly for
the other entries. So $\bar\phi(1+X)=\overline{\Phit}(y(1+X))$ is fractional
linear in $X$ over $F_\Omega$, and the denominator is nonzero at $X=0$ since $y$
is transcendental. Subtracting the constant, dividing by $\bar\phi'(1)$ and
substituting $X=L_0x$ preserve this. The proof of Lemma~\ref{grp:lem:3.4} then
works in $H_C(W(\Omega))$ with the exponents $E_K$: the leading coefficient of
$\delta_K$ lies in $p^{E_K}W(\Omega)$ by (5), the equation $c-\sigma^{-1}c=\beta$
is solvable in $p^{E_K}W(\Omega)$, the elementary elements of (5) over
$W(\Omega)$ lie in $H_C$, and $H_C$ is closed by (3). The $\sigma$-fixed
elements of $H_C(W(\Omega))$ lie in $P(C)$ by (4). In the local case
$\gamma\Theta=\vartheta_\gamma\circ\Theta$ with $\vartheta_\gamma\in P(C)$. The
transition \eqref{grp:eq:2.2} between two $C$-charts is
$\Theta_0\circ\mathrm{Aff}\circ\Theta_1^{-1}$ with $\overline{\mathrm{Aff}}$ a
scaling. Its reduction lies in $\bar\cA_\Omega$ and has coefficients in $\Fp$,
so by (2) and (4) it lies in $\cA(C)$. As in Section~\ref{grp:sec:3.4},
$\Gal(\Omega/\Fq(y))$ acts through $\cA(C)$.
\end{proof}

For $2\le s\le Q-2$ put
\begin{equation}\label{grp:eq:3.5}
\begin{gathered}
 U_s=-(f_sL^s/p)\bmod p,\qquad U_*=-f_{Q-1}L^{Q-1}\bmod p,\\
 A_m=\sum_{i=0}^m\binom mi(-a^p)^{m-i}\sum_{j=0}^i(-1)^{i-j}\binom ij U_{2+i+(p-1)j},
\end{gathered}
\end{equation}
for $0\le m\le\lfloor(Q-4)/p\rfloor$. Here $f_sL^s\in pW(\Omega)$ for
$2\le s\le Q-2$, because $\psi_L\in H_C$ by Lemma~\ref{grp:lem:ring}(7). All
these are elements of $K$.

\begin{theorem}\label{grp:thm:3.6}
In the situation \eqref{grp:eq:3.4}, in a $C$-chart,
\begin{equation}\label{grp:eq:3.6}
 \Gamma=P(C)\quad\Longleftrightarrow\quad a,\ U_*,\ (A_m)_m\ \text{are linearly independent in }K/\wpAS K .
\end{equation}
\end{theorem}

This is an all-weight criterion. It applies even when (I) fails.

\begin{proof}
In a $C$-chart at $g_*$, $\Gamma\subseteq P(C)$, a closed subgroup of the
pro-$p$ group $P(C)$. By Proposition~\ref{grp:prop:3.7A}(2) the homomorphisms
$P(C)\to\Fp$ have the basis $\chi_1$, $\chi_{\mathsf n^m}$ and $b_*$. We claim
that for $\chi=\beta\chi_1+\sum_m\beta_m\chi_{\mathsf n^m}+\beta_*b_*$ the
homomorphism $\gamma\mapsto\chi(\vartheta_\gamma)$ of $\Gal(\bar K/K)$ is the
Artin--Schreier character of $A=\beta a+\sum_m\beta_mA_m+\beta_*U_*$, and that
it is trivial if and only if $A\in\wpAS K$. Given the claim, as in
Theorem~\ref{grp:thm:main}(3), $\Gamma=P(C)$ if and only if
$\Gamma\Frat(P(C))=P(C)$, if and only if no nonzero $\chi$ is trivial on
$\Gamma$, which is the stated independence.

Let $\Lambda(R)=1/\Theta(1/R)$ be the label form of the $C$-chart and
$G(R)=1/\psi_L(1/R)=R-\sum_jf_jL^jR^{1-j}$ that of $\psi_L$. Then
$\Lambda^{\sigma^{-1}}\circ G=\Lambda$, and $\gamma\Lambda=\eta_\gamma\circ\Lambda$
with $\eta_\gamma$ the label form of $\vartheta_\gamma$. All maps below are
label forms of elements of $H_C(W(\Omega))$, and $c$, $V$, $b_*$ and the
composition rule of Lemma~\ref{grp:lem:ring}(6) apply to them over
$k=\Omega$. The maps $\gamma$ and $\sigma^{-1}$ act on coefficients and commute
with $c,V,b_*$. From $G$: $c(G)=-f_1L$, $\bar c(G)=-a$,
$V(G)=\sum_{s=2}^{Q-2}U_sn^{1-s}$ and $b_*(G)=U_*$. The constant:
$c(\Lambda)-\sigma^{-1}c(\Lambda)=c(G)$, so $x_1:=-\bar c(\Lambda)$ satisfies
$x_1-x_1^{1/p}=a$, and $\gamma c(\Lambda)=c(\eta_\gamma)+c(\Lambda)$ gives
$\chi_1(\vartheta_\gamma)=-\bar c(\eta_\gamma)=\gamma x_1-x_1$. Choose $\theta$
with $\theta^p=x_1$, so $\theta^p-\theta=a$, and put
$\Lambda'=\Lambda\circ\tau_{[\theta^p]}$ with $\tau_s(n)=n+s$. Then
$\Lambda'^{\sigma^{-1}}\circ G'=\Lambda'$ with
$G'=\tau_{-[\theta]}\circ G\circ\tau_{[\theta^p]}$, $\bar c(G')=-\theta-a+\theta^p=0$
and $\bar c(\Lambda')=0$. By the composition rule, since translations have
$V=0$ and $b_*=0$, $V(G')=V(G)(n+\theta^p)$, $b_*(G')=U_*$, and
\[
 V(\Lambda')-\sigma^{-1}V(\Lambda')=V(G'),\qquad b_*(\Lambda')-\sigma^{-1}b_*(\Lambda')=U_* .
\]
Put $x_m=\lambda_{\mathsf n^m}(V(\Lambda'))$ and $x_*=b_*(\Lambda')\in\Omega$.
By the shift rule and $\mathsf n(n-\theta^p)=\mathsf n-(\theta^p-\theta)^p=\mathsf n-a^p$,
\[
 x_m-x_m^{1/p}=\lambda_{\mathsf n^m}\big(V(G)(n+\theta^p)\big)=\sum_sU_s\,[n^{s-2}]\,(\mathsf n-a^p)^m=A_m,
\]
since $[n^{s-2}]\mathsf n^i=\sum_j\binom ij(-1)^{i-j}[s=2+i+(p-1)j]$. Only the
coefficients of $V(G')$ down to $n^{-(pm+1)}$ enter, and $pm+1\le Q-3$. Also
$x_*-x_*^{1/p}=U_*$. For the Galois action, $\gamma\theta^p=\theta^p+c_\gamma$
with $c_\gamma\in\Fp$, and
$\gamma\Lambda'=\eta_\gamma\circ\Lambda'\circ\tau_{[\gamma\theta^p]-[\theta^p]}$,
so
\[
 \gamma V(\Lambda')=V(\Lambda')(n+c_\gamma)+V(\eta_\gamma)(n+c_\gamma),\qquad
 \gamma b_*(\Lambda')=b_*(\Lambda')+b_*(\eta_\gamma).
\]
Since $\lambda_{\mathsf n^m}$ is invariant under translation by $\Fp$,
$\chi_{\mathsf n^m}(\vartheta_\gamma)=\gamma x_m-x_m$ and
$b_*(\vartheta_\gamma)=\gamma x_*-x_*$. Hence $\chi(\vartheta_\gamma)=\gamma X-X$
with $X=\beta x_1+\sum_m\beta_mx_m+\beta_*x_*$ and $X-X^{1/p}=A$, that is,
$X^p-X=A^p$. So $X$ is separable algebraic over $K$, $\gamma\mapsto\gamma X-X$ is
the Artin--Schreier character of $A^p\equiv A\bmod\wpAS K$, and it is trivial if
and only if $X\in K$, if and only if $A\in\wpAS K$.
\end{proof}

To apply Theorem~\ref{grp:thm:3.6} one needs the classes $U_*$ and $A_m$ in
closed form. The next lemma gives them to first order in $p$ around the
M\"obius map of~\eqref{grp:eq:3.4}.

\begin{lemma}[First-order form of~\eqref{grp:eq:3.5}]\label{grp:lem:3.6B}
In the situation~\eqref{grp:eq:3.4} write
$\overline{\Phit}(T)=(\alpha T+\beta)/(\gamma T+\delta)$ with $\alpha,\beta,\gamma,\delta$
polynomials in $s=T^Q$ over $\Fq$. Lift them to
$\hat\alpha,\hat\beta,\hat\gamma,\hat\delta\in W(\Fq)[s]$, put
$\hat{\mathsf M}_s(T)=(\hat\alpha T+\hat\beta)/(\hat\gamma T+\hat\delta)$, and
freeze $s$ at $s_0=y^Q$:
\begin{gather*}
 \mathsf M(T)=\hat{\mathsf M}_{s_0}(T),\qquad \ell(T)=\hat\gamma(s_0)T+\hat\delta(s_0),\qquad \ell_0=\ell(y),\\
 \delta_M=(\hat\alpha\hat\delta-\hat\beta\hat\gamma)(s_0).
\end{gather*}
Assume that $\ell_0$ and $\delta_M$ have unit leading coefficients in
$\mathcal L=W(\Fq)((y))$. In $\mathcal L[[X]]$ put $Y=y(1+X)$ and
\[
 B(X)=\sum_{s\ge0}B_sX^s=\frac{X\,y\Phit'(y)}{\Phit(Y)-\Phit(y)} .
\]
This is $X/\psi(X)$ of Section~\ref{grp:sec:1} at $g_0=y$, computed at the
indeterminate $y$ (division before reduction, as for~\eqref{grp:eq:3.5}), so
$B_s=-f_s$, $U_s=(B_s/p)L_0^s$ for $2\le s\le Q-2$, $U_*=\bar B_{Q-1}L_0^{Q-1}$
and $a=-\bar B_1L_0$. Since $Y^Q\equiv s_0\bmod(p,X^Q)$, we have
$\Phit(Y)\equiv\mathsf M(Y)\bmod(p,X^Q)$. Define
$E\in\Fq((y))[X]/(X^Q)$ by $\Phit(Y)-\mathsf M(Y)\equiv pE\bmod(p^2,X^Q)$, and
put $\Psi=\ell(Y)^2E$. Then, modulo $p$,
\begin{equation}\label{grp:eq:3.6a}
\begin{gathered}
 \bar B_1=\frac{\bar\gamma(s_0)\,y}{\ell_0},\qquad \frac{B_s}p=-\frac{[X^{s+1}]\Psi}{y\delta_M}\quad(2\le s\le Q-2),\\
 \bar B_{Q-1}=-\frac{s_0\,\mathcal M(y)}{y\delta_M},\qquad \mathcal M(Y)=\ell(Y)^2\,\partial_s\hat{\mathsf M}_s(Y)\big|_{s=s_0},
\end{gathered}
\end{equation}
and for $0\le m\le\lfloor(Q-4)/p\rfloor$
\begin{equation}\label{grp:eq:3.6b}
A_m=-\frac1{y\delta_M}\sum_{i=0}^m\binom mi(-1)^{m-i}L_0^{2+m+(p-1)i}\,\ell_0^{-pi}\,[X^{3+m+(p-1)i}]\bigl(\ell(Y)^{pi}\,\Psi\bigr).
\end{equation}
The part of $\Psi$ of degree at most $2$ in $X$ does not contribute.
\end{lemma}

\begin{proof}
The map $\mathsf M$ has coefficients independent of $X$, so
$\mathsf M(Y)-\mathsf M(y)=\delta_M\,yX/(\ell(Y)\ell_0)$,
$y\mathsf M'(y)=y\delta_M/\ell_0^2$, and
$B^{(0)}:=Xy\mathsf M'(y)/(\mathsf M(Y)-\mathsf M(y))=\ell(Y)/\ell_0=1+\hat\gamma(s_0)yX/\ell_0$.
Lift $E=\sum_kE_kX^k$ arbitrarily, so that $\Phit(Y)=\mathsf M(Y)+pE$ and
$y\Phit'(y)=y\mathsf M'(y)+pE_1$ modulo $(p^2,X^Q)$. Then, modulo
$(p^2,X^{Q-1})$,
\begin{multline*}
 B=B^{(0)}\Bigl(1+\frac{pE_1\ell_0^2}{y\delta_M}\Bigr)\Bigl(1-\frac{p(E-E_0)\,\ell(Y)\ell_0}{y\delta_M\,X}\Bigr)\\
 =B^{(0)}+\frac p{y\delta_M}\Bigl(E_1\ell_0\,\ell(Y)-\ell(Y)^2\,\frac{E-E_0}X\Bigr).
\end{multline*}
The term $E_1\ell_0\ell(Y)$ is linear in $X$, and $\ell(Y)^2E_0/X$ has degree at
most $1$. So $[X^s]B=-(p/y\delta_M)[X^{s+1}]\Psi$ for $2\le s\le Q-2$, and the
reduction of $B^{(0)}$ gives $\bar B_1$. For $\bar B_{Q-1}$ work modulo $p$ in
all degrees. Then $Y^Q=s_0(1+X^Q)$, so
$\overline{\Phit}(Y)=\bar{\mathsf M}(Y)+X^QF+O(X^{2Q})$ with
$F=s_0\partial_s\bar{\mathsf M}_s(Y)|_{s_0}$. The same expansion with $pE$
replaced by $X^QF$, which has no terms of degree $0$ or $1$, gives
$\bar B=B^{(0)}-X^{Q-1}\ell(Y)^2F/(y\delta_M)+O(X^{2Q-2})$.

For~\eqref{grp:eq:3.6b}: by the proof of Theorem~\ref{grp:thm:3.6},
$A_m=\lambda_{\mathsf n^m}\bigl(V(G)(n+\theta^p)\bigr)=[n^{-1}]\,V(G)(n)\,(\mathsf n-a^p)^m$
with $V(G)=\sum_{s=2}^{Q-2}U_sn^{1-s}$. The substitution $n=L_0/X$ is an
isomorphism of Laurent polynomial rings over $K$, and
$[n^{-1}]F'=L_0\,[X^1]\,F'(L_0/X)$. By~\eqref{grp:eq:3.6a},
$V(G)(L_0/X)=-(L_0/y\delta_M)\,X^{-2}\sum_{k=3}^{Q-1}([X^k]\Psi)X^k$. Since
$-a^p=(\bar B_1L_0)^p=(\bar\gamma(s_0)yL_0/\ell_0)^p$ and
$\ell(Y)=\ell_0+\bar\gamma(s_0)yX$,
\begin{align*}
 \mathsf n-a^p&=\frac{L_0^p}{X^p}\Bigl(1+\Bigl(\frac{\bar\gamma(s_0)yX}{\ell_0}\Bigr)^p\Bigr)-\frac{L_0}X\\
 &=\frac{L_0^p\,\ell(Y)^p}{\ell_0^pX^p}-\frac{L_0}X .
\end{align*}
Expanding the $m$-th power binomially and taking $[X^1]$
gives~\eqref{grp:eq:3.6b}, with $\Psi$ truncated to the degrees
$3,\dots,Q-1$. The truncation can be dropped: $3+m+(p-1)i\le3+pm\le Q-1$, and
$\ell(Y)^{pi}X^j$ with $j\le2$ has degree $pi+j<3+m+(p-1)i$.
\end{proof}

\begin{remark}\label{grp:rem:3.7}
Without (I), and without \eqref{grp:eq:3.4}, the image of $\Gamma$ on jets of
every finite weight, and its order on every finite quotient, are determined by
finitely many scalar residues of the data at $y=0$ and are computable by a
finite procedure. The same holds for the upper ramification groups of
Section~\ref{sec:filtration}. We do not use this.
\end{remark}

\subsection{When (I) holds and when it fails}\label{grp:sec:3.7C}

The criterion (I) holds under two simple conditions, which together cover all
monomials and all $\Phi$ with $(t^2-1)/12\in\Zp^\times$:
\begin{itemize}
\item[(H0)] $\kappa=0$ and (C2) of Theorem~\ref{gen:thm:C} holds, that is, the
reduced pole $b$ of $w_0=Q_0L_0^2$ is positive and $b\ne D$. This is
automatic with $b=2D$ if $\varepsilon=0$.
\item[(H$^*$)] $\kappa\ge1$, $k_0\equiv0$ or $1\bmod p^{\kappa'}$, $dk_0<2D$ and
$dk_0\ne D$.
\end{itemize}
Condition (H$^*$) contains every case $\kappa=\varepsilon\ge1$, where $k_0=0$:
every monomial $[a]T^t$ with $p\nmid t$ and $t\not\equiv1\bmod p$, and
Corollary~\ref{gen:cor:C2}. Condition (H0) contains Corollaries
\ref{gen:cor:C1}, \ref{gen:cor:C3} and \ref{gen:cor:C4}. Examples with
$0<\kappa<\varepsilon$ under (H$^*$) are $p=5$, $\Phi=[a]T^{24}+[b]T^{29}$,
with $\varepsilon=2$, $\kappa=1$, $k_0=5$, $d=4$, $D=119$, and $\Phi=T^{24}+T^{34}$,
with $k_0=10$, and, for $p=7$, $\Phi=T^{48}+T^{55}$, with $k_0=7$.

\begin{proposition}[Sufficient conditions]\label{grp:prop:3.7C}
Under the hypotheses of Theorem~\ref{gen:thm:B}, each of (H0) and (H$^*$)
implies (I). Under (H$^*$) the classes $a$, $w_0$ (for $p\ge5$) and $c_m$
($1\le m\le p^{\kappa'-1}$) have the poles $D$, $2D-dk_0$ and $(pm-1)D-dk_0$ in
$K$. These are positive, prime to $p$ and pairwise distinct, and they are the
upper jumps of $\chi_1$, $\chi_{n^3}$ and $\chi_{\mathsf n^m}$ on $\Gamma$.
\end{proposition}

\begin{proof}
An element of $K$ whose pole order is positive and prime to $p$ is not in
$\wpAS K$, and elements with pairwise distinct such pole orders are
independent in $K/\wpAS K$. The pole order is the upper jump of the
Artin--Schreier character.

(H0): $\kappa=0$. The classes are $a$, of pole $D$, and $w_0$ (for $p=3$,
$c_1=w_0$). By (C2), $w_0$ is congruent modulo $\wpAS K$ to an element with
pole $b$, positive, prime to $p$ and different from $D$.

(H$^*$): $\kappa\ge1$, so $t\equiv-1\bmod p$, $\bar f_1(0)=-1$ and
$a=-\alpha u^{-D}(1+o(1))$. Also $D\equiv d\bmod p$, since $D(p-1)=d(pt-1)$, and
$p\nmid d$. Now
$w_j=\alpha^{j+2}\varpi\binom{k_0-2}ju^{dk_0-(j+2)D}(1+o(1))+O(u^{dk_0-(j+2)D+d})$.
So $w_0$ has pole $2D-dk_0>0$ with leading coefficient $\varpi\alpha^2$, and
$2D-dk_0\equiv d(2-k_0)\not\equiv0$ for $k_0\equiv0,1\bmod p$. In $c_m$ the
term $(i,l)$ has pole at most $p(m-i)D+((p-1)l+i-1)D-dk_0$. For $l=i$ this
equals $(pm-1)D-dk_0$ for every $i$, and it is smaller for $l<i$. The
coefficient of $u^{-(pm-1)D+dk_0}$ in $c_m$ is therefore
\[
 \varpi\,\alpha^{pm-1}\,\Gamma_m',\qquad \Gamma_m'=\sum_{i=1}^m\tbinom mi\tbinom{k_0-2}{pi-3}\in\Fp ,
\]
since $(-a^p)^{m-i}$ has leading coefficient $\alpha^{p(m-i)}$ and $p$ is odd.
By Lucas' theorem: if $k_0\equiv0\bmod p^{\kappa'}$, then $k_0-2$ has lowest
digit $p-2$ and the next $\kappa'-1$ digits equal to $p-1$, and
$pi-3=p(i-1)+(p-3)$ with $i-1<p^{\kappa'-1}$, so
$\binom{k_0-2}{pi-3}\equiv\binom{p-2}{p-3}\binom{p^{\kappa'-1}-1}{i-1}\equiv-2(-1)^{i-1}$.
If $k_0\equiv1\bmod p^{\kappa'}$, the lowest $\kappa'$ digits of $k_0-2$ are
$p-1$, and $\binom{k_0-2}{pi-3}\equiv\binom{p-1}{p-3}(-1)^{i-1}\equiv(-1)^{i-1}$.
For $p=3$, $pi-3=3(i-1)$ and both values are $(-1)^{i-1}$. Since
$\sum_{i=1}^m\binom mi(-1)^{i-1}=1$, $\Gamma_m'\equiv-2$, respectively $1$
(for $p=3$: $1$), which is nonzero. The pole
$(pm-1)D-dk_0\equiv-d(1+k_0)$ is prime to $p$. The poles are pairwise
distinct: $2D-dk_0\ne D$ by hypothesis, $(pm-1)D-dk_0>2D-dk_0$ unless $pm=3$
(then $c_1=w_0$ is one class), and $(pm-1)D-dk_0=D$ would give
$dk_0=(pm-2)D\ge2D$ for $p\ge5$, while for $p=3$ and $m=1$ it is the excluded
case $dk_0=D$.
\end{proof}

Condition (I) is not automatic. The next proposition gives the structure of
$\Gamma$ when it fails, and three explicit examples. In its proof let
$\mathfrak K$ be the completion of the perfect closure of $K$, with valuation
$v(u)=1$. The group $\Gal(\bar K/K)$ acts trivially on $\mathfrak K$. For
$R\in\mathfrak K$ with $v(R)>0$, $x=-\sum_{n\ge1}R^{p^n}$ satisfies
$x-x^{1/p}=R$ and $v(x^{1/p})=v(R)$. For $v(R)=0$ there is a solution with
$v(x^{1/p})\ge0$, since the residue field is algebraically closed. In
particular $\Fpbar[[u]]\subset\wpAS K$.

\begin{proposition}[When (I) fails]\label{grp:prop:3.7D}
Assume the hypotheses of Theorem~\ref{gen:thm:B}.
\begin{enumerate}
\item Let $J=\min\big(N_\kappa,\max(0,\lfloor dk_0/D\rfloor-1)\big)$. In a
suitable normalized chart, $s(h)\equiv0\bmod z^J$ for all $h\in\Gamma$. These
$h$ form a subgroup of index $p^J$ of $P_\kappa$.
\item If $p\ge5$ and $w_0\in\wpAS K$, for instance if $dk_0\ge2D$, then in every
normalized chart $\Gamma\subseteq P^1=\ker\chi_{n^3}$: $\Schw(h)(0)\in
p^{\kappa+1}\Zp$ for $h\in\Gamma$. If moreover $\kappa\ge1$, then $M_r/K$ is
cyclic of degree $p^r$ for $r\le2\ell+\kappa+1$, for every departure $\ell$.
\item Let $p\ge5$, $\kappa\ge1$, $\varepsilon=\kappa+1$, $p^{\kappa'}\mid k_0$
and $2D<dk_0<3D$. Then
$\Gamma=P^1=\{h\in P_\kappa:\Schw(h)(0)\equiv0\bmod p^{\kappa+1}\}$. It has
index $p$ in $P_\kappa$, $\gr_2(\Gamma)=p^{\kappa+1}\Zp$, and
$\gr_K(\Gamma)=p^{e_K}\Zp$ for $K\ne2$. This applies to $p=5$,
$\Phi=T^{24}+T^{84}$: there $\varepsilon=2$, $\kappa=1$,
$\bar Q=2T^{60}/(1+T^{60})$, $k_0=60$, $d=4$, $D=119$ and $dk_0=240$.
\item For $p=5$ and $\Phi=[4]T^{49}+T^{110}+T^{174}$: $\varepsilon=2$,
$\kappa=1$, $d=1$, $D=61$, $\bar Q=4T^{61}/(1-T^{125})$, $k_0=61$, $dk_0=D$,
$L_0=\zeta y^{-61}(1-y^{625})^{-1/4}$ with $\zeta\in\F_5^\times$, $a=-L_0$, and
$w_0-\zeta a\in\Fpbar[[y]]\subset\wpAS K$. So $\Gamma\subseteq
M:=\ker(\chi_{n^3}-\zeta\chi_1)$ and $\Gamma\Frat(P_1)=M$. On $M$ the maps
\[
 c'(h)=\frac1p\Big(\frac{\Schw(h)(0)}p-[\zeta]\,b_1(h)\Big)\bmod p,\qquad
 \chi_{\rm new}(h)=s_1(h)-2\zeta\,\chi_1(h)^2
\]
are homomorphisms to $\Fp$, independent of each other and of
$\chi_1,\chi_{\mathsf n}$. There is $c\in\F_5$ with
$\zeta c'+2\chi_{\rm new}+c\chi_1=0$ on $\Gamma$, while $\chi_1,\chi_{\mathsf
n},c'$ are independent on $\Gamma$. In fact
$\Gamma=M_2:=\ker(\zeta c'+2\chi_{\rm new}+c\chi_1)\cap M$, of index $25$ in
$P_1$. The image of $\Gamma$ under $(b_1,\Schw(\cdot)(0))$ is
$\{(b,c_1)\in\Zp^2:\ c_1\equiv p[\zeta]b\bmod p^2\}$, $\gr_1(\Gamma)=\Zp$,
$\gr_2(\Gamma)=\gr_3(\Gamma)=p^2\Zp$, and $\gr_K(\Gamma)=p^{e_K}\Zp$ for
$K\ge4$. So the conditions $dk_0<2D$ and $dk_0\ne D$ of (H$^*$) cannot be
dropped.
\item Let $p=5$ and $H=T^{25}+T^{50}$. Let $\Phi_1$ be the coefficientwise
Teichm\"uller lift of $-T^{25}\big((T-H)^{24}-H^{24}\big)$, and
$\Phi_2=\Phi_1+T^{155}$. Both have $t=49$, $n=1176$, $d=1$, $D=61$,
$\varepsilon=2$, $\kappa=1$, $k_0=73$, $k_2=0$, the same $\varpi$ and the
same reduced derivative. For $\Phi_1$, (I) and (I$_g$) both fail, $\Phi_1$
satisfies \eqref{grp:eq:3.4} with $Q=25$, and $\Gamma=P(C)$ in a $C$-chart. For
$\Phi_2$, (I) holds and $\Gamma=P_1$.
\end{enumerate}
Adding $T^{115}$ to the polynomial of (4) preserves $p,t,n,d,D,\varepsilon,\kappa$,
all $k_i$, $\varpi$, $\alpha$ and the reduced derivative, and gives (I), hence
$\Gamma=P_1$.
\end{proposition}

\begin{proof}
(1) Let $\Theta$ be a normalized chart, $\bar b=b_1(\Theta)\bmod p$ and
$X=s(\Theta)\in\mathcal Q(\Omega)$. By \eqref{grp:eq:2.1} and \eqref{grp:eq:3.2},
$X=\rho_{-a}(\sigma^{-1}X)+w$, that is,
$X_j-X_j^{1/p}=w_j+\sum_{i<j}\binom{j+3}{j-i}a^{j-i}X_i^{1/p}$. This system
has a solution $X^*$ with $X^*_j\in\mathfrak K$ and
$v\big((X^*_j)^{1/p}\big)\ge dk_0-(j+2)D$ for $j<J$. Indeed
$v(w_j)\ge dk_0-(j+2)D$, since $\omega_j\in y^{k_0}\Fpbar[[y]]$, and
$v(a)=-D$, so by induction the right side has valuation at least
$dk_0-(j+2)D\ge0$. The series $Y=\rho_{\bar b}(X-X^*)\bmod z^J$ satisfies
$\sigma^{-1}Y=Y$, because $\rho_{\bar b}\rho_{-a}=\rho_{\sigma^{-1}\bar b}$ as
$\bar b-a=\bar b^{1/p}$. So $Y\in\Fp[z]/z^J$. Take $\vartheta\in P'$ with
$s(\vartheta)\equiv-Y\bmod z^J$, by Lemma~\ref{grp:lem:3.5}(2), and replace
$\Theta$ by $\vartheta\circ\Theta$. Then $s(\Theta)\equiv X^*\bmod z^J$ by
\eqref{grp:eq:3.2}. For $\gamma\in\Gal(\bar K/K)$,
$\gamma s(\Theta)=s(\vartheta_\gamma\circ\Theta)=\rho_{-\bar b}(s(\vartheta_\gamma))+s(\Theta)$
and $\gamma X^*_j=X^*_j$, so $s(\vartheta_\gamma)\equiv0\bmod z^J$. By
\eqref{grp:eq:3.2} these elements form a subgroup, and $s\bmod z^J$ is onto on
$P'$.

(2) $\chi_{n^3}$ is trivial on $\Gamma$ by Theorem~\ref{grp:thm:3.7B}(1), and
$w_0\in\Fpbar[[u]]$ if $dk_0\ge2D$. Let $\kappa\ge1$ and $r=2\ell+\kappa+1$.
Write $h\in P_\kappa$ as $h=\epsilon_1(c_1)\circ\epsilon_2(c_2)\circ\cdots$
with $c_K\in p^{e_K}\Zp$, so that $\Schw(h)(0)=c_2$. In the label coordinate
$n=1/z$, $\epsilon_1(c)$ is $n\mapsto n-c$ and $\epsilon_K(c)$ is
$n\mapsto n-cn^{1-K}+c^2n^{1-2K}-\cdots$, respectively $n-cn^{1-K}$ if
$p\mid K-1$. On the ball $n=n_0+x$ with $v(n_0)=-\ell$ and $x\in\Zp$,
$n^{1-K}=z_0^{K-1}(1+z_0x)^{1-K}$. The coefficient of $x$ in $cn^{1-K}$ has
valuation $e_K+v_p(K-1)+K\ell$. For $K=2$ this is $2\ell+v_p(c)$. For $K\ge3$
it is at least $r$: if $e_K>0$, then
$e_K+v_p(K-1)\ge\kappa'-v_p(K(K+1))$, and $(K-2)\ell+v_p(6)\ge1+v_p(K(K+1))$
for all $K\ge3$, since $\kappa'=\kappa+v_p(6)$; if $e_K=0$, then
$K\ge p^{\kappa'}-1$ and $K-2\ge\kappa+1$. The coefficients of
$x^2,x^3,\dots$ and all terms with $c^2,c^3,\dots$ have valuation at least
$e_K+(K+1)\ell\ge r$ for $K\ge2$, by the same inequality. So modulo $p^r$
every $\epsilon_K(c_K)$ with $K\ne2$ translates $x$, and $h$ acts by
$x\mapsto(1+c_2z_0^2)x+\text{const}$. For $h\in P^1$, $c_2\in p^{\kappa+1}\Zp$.
So $\Gamma$ acts on the ball modulo $p^r$ by translations, transitively, and
the image is cyclic of order $p^r$.

(3) By (2), $\Gamma\subseteq P^1$. \emph{The chart.} Here
$v(w_0)=dk_0-2D>0$. Let $x=-\sum_{n\ge1}w_0^{p^n}\in K$, so $x-x^{1/p}=w_0$,
put $c=p^\kappa[x]$, $E=\epsilon_2(c)=z+cz^3\in H(W(\mathfrak K))$, and
\[
 \Theta^\flat=\Theta\circ E^{-1},\qquad \delta=E^{\sigma^{-1}}\circ\psi_L\circ E^{-1},\qquad
 (\Theta^\flat)^{\sigma^{-1}}\circ\delta=\Theta^\flat,\qquad \gamma\Theta^\flat=\vartheta_\gamma\circ\Theta^\flat .
\]
Since $\Schw(E)\equiv c\bmod p^{\kappa+1}$, $s(E)=x$ is a constant series,
$s(\Theta^\flat)=s(\Theta)-x$ and $s(\delta)=\rho_{-a}(x^{1/p})+w-x$ by
\eqref{grp:eq:3.2}. So $s(\delta)_0=0$ and
$s(\delta)_i=w_i+\binom{i+3}3a^ix^{1/p}$ for $i\ge1$. The element
$s(\Theta^\flat)_0$ is $\sigma$-fixed, hence in $\Fp$. Replacing $\Theta$ by
$\epsilon_2(p^\kappa n)\circ\Theta$ for a suitable $n\in\Z$, we get
$s(\Theta^\flat)_0=0$, so $\Theta^\flat\in H^1(W(\Omega))$ and
$\delta\in H^1(W(\mathfrak K))$. Twist as in Section~\ref{grp:sec:3.6}:
$\Theta''=\Theta^\flat\circ G_{-[\theta^p]}$ and
$\delta''=G_{[\theta]}\circ\delta\circ G_{-[\theta^p]}$ lie in $H^1\cap H'$,
because M\"obius maps do not change $\Schw(\cdot)(0)$, and
$\Theta''^{\sigma^{-1}}\circ\delta''=\Theta''$. Applying the homomorphism
$s^1$, $s^1(\Theta'')-\sigma^{-1}s^1(\Theta'')=s^1(\delta'')=:r^\flat$, and
$s^1(\vartheta_\gamma)=\gamma s^1(\Theta'')-s^1(\Theta'')$ for
$\gamma\in\Gal(\bar K/K_1)$. So for every linear form $\lambda$, $\lambda\circ
s^1$ on $\Gamma'$ is the Artin--Schreier character over $K_1$ of
$\lambda(r^\flat)$, where
\[
 r^\flat_0=\frac{\Schw(\delta)(0)}{p^{\kappa+1}}\bmod p,\qquad
 r^\flat_j=\sum_{1\le i\le j}\tbinom{-i-4}{j-i}\theta^{p(j-i)}s(\delta)_i\quad(1\le j<p^{\kappa'}).
\]

\emph{The breaks over $K_1$.} (0) The class $r^\flat_0$ is that of the
homomorphism $h\mapsto\Schw(h)(0)/p^{\kappa+1}\bmod p$ of $\Gamma$. In
$O(K)$, by Lemma~\ref{grp:lem:cohen}, $f_2L^2=\sum_kF_{2,k}g_*^kL^2$. The terms
with $v_p(F_{2,k})=\kappa$ have $k\ge k_0$ and exponents at least
$dk_0-2D>0$. The others are divisible by $p^{\kappa+1}$ with exponents at
least $-2D$, and $-2D$ occurs only for $k=0$, with coefficient
$F_{2,0}a_0'^2\in p^{\kappa+1}W^\times$ since $\varepsilon=\kappa+1$. So
$f_2L^2=p^\kappa(I+pP)$ with $I\in W[[t_X]]$ and $P$ of pole exactly $2D$ with
unit leading coefficient. Since
$\Schw(\Theta)(0)-\sigma^{-1}\Schw(\Theta)(0)=f_2L^2$, solving $i-\sigma^{-1}i=I$
in $W(\mathfrak K)$ shows that the homomorphism is the Artin--Schreier
character over $K$ of $P\bmod p$, of pole $2D$, prime to $p$. Its upper jump
over $K$ is $2D$, and its break over $K_1$ is $D+p(2D-D)=D(p+1)$.

(1) $r^\flat_1=s(\delta)_1=w_1+4ax^{1/p}\in K$. Here
$x^{1/p}=-w_0(1+o(1))=-\varpi\alpha^2u^{dk_0-2D}(1+o(1))$,
$a=-\alpha u^{-D}(1+o(1))$ and $w_1=\varpi\alpha^3(k_0-2)u^{dk_0-3D}(1+o(1))$,
so $r^\flat_1=\varpi\alpha^3(k_0+2)u^{-(3D-dk_0)}(1+o(1))$. The number
$3D-dk_0>0$ is $\equiv3d\not\equiv0\bmod p$, and $k_0+2\equiv2$. So the class
has upper jump $3D-dk_0<D$ over $K$, and the same break over $K_1$.

($j\ge2$) As in Lemma~\ref{grp:lem:3.6}(2), $d(\theta^p)=0$ and
$d(x^{1/p})=-dw_0$ up to $p$-th powers. So
$d\big(s(\delta)_i\big)=\varpi\alpha^{i+2}\big(dk_0-(i+2)D\big)\big(\binom{k_0-2}i-\binom{-4}i\big)u^{dk_0-(i+2)D-1}du\,(1+o(1))$,
since the contributions of $d(a^ix^{1/p})$ and of $dw_i$ have the same order.
Hence $dr^\flat_j=\varpi\alpha^{j+2}u^{-D(j+2)+dk_0-1}du\,(\gamma^\flat_j+o(1))$
with
\begin{gather*}
 \gamma^\flat_j=\gamma_j-[x^j]\big((dk_0-2D)+4Dx\big)=\gamma_j\quad(j\ge2),\\
 \gamma_j\equiv-2d\tbinom{k_0+j}j\equiv-2d\ne0\quad(j<p^{\kappa'},\ p^{\kappa'}\mid k_0).
\end{gather*}
The second sum is the first with $k_0-2$ replaced by $-4$ in the binomial
coefficient, and its term $i=0$ cancels. The last congruence is Lucas'
theorem. Each term of $r^\flat_j$ has pole at most $p((j+2)D-dk_0)$ in $K_1$,
which is less than $pb_j$, with $b_j=D(p(j+1)+1)-p\,dk_0$, because
$dk_0<3D\le(j+1)D$. By Lemma~\ref{gen:lem:1.4} the class of $r^\flat_j$ has
break $b_j$.

($b_1/p$) The homomorphism $b_1/p\bmod p$ of $\Gamma'$ cuts out the second
layer of the $\Zp$-extension of $K$ defined by $f_1L\in W(K)$. The Witt vector
$f_1L$ has zeroth coordinate of pole $D$, prime to $p$, and first coordinate of
pole at most $pD$. In a reduced representative the first coordinate has pole
prime to $p$ or no pole, so by the conductor formula
\cite[Theorem~2.3]{ElderKeating2025} the second upper break is $pD$. The
break over $K_1$ is $D+p(pD-D)=D(p^2-p+1)$.

The $p^{\kappa'}+1$ breaks $D(p+1)$, $3D-dk_0$, $b_j$ for
$2\le j<p^{\kappa'}$, and $D(p^2-p+1)$ are pairwise distinct. Indeed the $b_j$
increase with $j$, $b_j=D(p+1)$ if and only if $dk_0=jD$, and
$b_j=D(p^2-p+1)$ if and only if $dk_0=(j+2-p)D$, both excluded by
$2D<dk_0<3D$, and $3D-dk_0<D$. Characters with pairwise distinct breaks are
independent. So $(s^1,b_1/p):\Gamma'\to\mathcal Q(\Fp)\times\Fp$ is onto,
$b_1(\Gamma)=\Zp$, and Lemma~\ref{grp:lem:3.7} with $\epsilon=1$ gives
$\Gamma=P^1$.

For the example, $\varrho=(24^2+84^2v)/(24+84v)$ with $v=T^{60}$, and
$12F_2=1+2\vartheta\varrho-\varrho^2$ gives
$12F_2=(-331200+6390720v-49780080v^2)/(24+84v)^2$. The three coefficients of
the numerator have $5$-adic valuations $2,1,1$, and the numerator divided by
$5$ is $\equiv-v(1+v)\bmod5$, while $12(24+84v)^2\equiv2(1+v)^2$. So $\kappa=1$
and $\bar Q=2T^{60}/(1+T^{60})$. Also $(24^2-1)/12=575/12$, so $\varepsilon=2$. The
breaks over $K_1$ are $714$; $117$; $704,1299,1894$; and $2499$.

(4) \emph{The data.} Here $\Phibar'=T^{48}(1-T^{125})$, so
$L_0^4=y^{-244}(1-y^{625})^{-1}$, and $T\Phibar''/\Phibar'\equiv3\bmod5$
exactly, so $\bar f_1=-1$ and $a=-L_0$. Modulo $(125,T^{200})$,
$F_2\equiv50+45T^{61}+25T^{122}+45T^{186}$, and modulo $(25,T^{186})$,
$f_1\equiv-1+5T^{61}$ as a series in $g_*$. To see this, note $[4]=-1$, since
$4\equiv-1\bmod5$. Put $u=T^{61}$, $w=T^{125}$ and
$P=-49+110u+174w$, so that $T\Phit'=T^{49}P$. Then
$\varrho=\vartheta(T^{49}P)/(T^{49}P)=49+\delta$ with
$\delta=(6710u+21750w)/P$. As $21750=125\cdot174$ and $6710\equiv85\bmod125$,
$\delta\equiv85u/P$ and $\vartheta\delta\equiv85\cdot61\,u/P-85^2u^2/P^2$ modulo
$125$, using $\vartheta P\equiv85u$. With $1-49^2\equiv100$,
$98\cdot85\equiv80$, $85\cdot61\equiv60$ and $85^2\equiv100$ modulo $125$,
\[
 12F_2=1-(49+\delta)^2+2\vartheta\delta\equiv100+40\,\frac uP+75\,\frac{u^2}{P^2}\pmod{125}.
\]
Modulo $T^{200}$ only the monomials $1,u,u^2,u^3,w,uw$ survive. Modulo $25$,
$P\equiv1+10u-w$, so $u/P\equiv u-10u^2+uw$. Modulo $5$, $P\equiv1-w$, so
$u^2/P^2\equiv u^2$. Hence $12F_2\equiv100+40u+50u^2+40uw$, and multiplying by
$12^{-1}\equiv73\bmod125$ gives the stated $F_2$. Modulo $25$,
$\varrho\equiv-1+10u/P\equiv-1+10u$ modulo $T^{186}$, which gives $f_1$, and
modulo $5$, $\varrho\equiv4$, which gives $T\Phibar''/\Phibar'=3$. In $O(K)$, $g_*=t_X+O(t_X^{245})$ and
$L=[\zeta]t_X^{-61}(1+O(t_X^{244}))$ modulo $25$, with $A\equiv1\bmod25$.
Another choice of $A$ multiplies $L$ by $1+5n$, which changes $c'$ below by a
multiple of $\chi_1$. Then $w_0=\bar Q(y)L_0^2=-\zeta L_0(1+O(y^{125}))=\zeta
a+O(y^{64})$. So $\chi_{n^3}-\zeta\chi_1$ is trivial on $\Gamma$, by
Theorem~\ref{grp:thm:3.7B}. The other class is $c_1=w_2$, of pole
$4D-dk_0=183$ with leading coefficient $\varpi\binom{59}2\alpha^4\ne0$. With $a$,
of pole $61$, it is independent. So the relations among the classes are
spanned by $w_0-\zeta a$, and $\Gamma\Frat(P_1)=M$.

\emph{The homomorphisms.} The map $(b_1,\Schw(\cdot)(0))$ is a homomorphism
$\Nott\to\Zp^2$, and $M$ is the preimage of $\{c_1\equiv p[\zeta]b\bmod p^2\}$
in $P_1$. So $c'$ is a homomorphism of $M$. The coefficient of $z$ in the
cocycle rule is $\Schw_1(f\circ g)=\Schw_1(f)+4b_1(g)\Schw(f)(0)+\Schw_1(g)$.
On $M$, $\Schw(f)(0)/p\equiv\zeta b_1(f)$, so
$s_1(f\circ g)=s_1(f)+s_1(g)+4\zeta\chi_1(f)\chi_1(g)$, and $\chi_{\rm new}$ is
additive. For $m=z+b_1z^2+b_2z^3+b_3z^4+\cdots$ one has
$\Schw(m)(0)=b_2-b_1^2$ and $\Schw_1(m)=4(b_3-2b_1b_2+b_1^3)$, and
$\chi_{\mathsf n}=s_2$ on $P'$. The elements $\epsilon_1(1)\epsilon_2(p\zeta)$,
$\epsilon_2(p^2)$, $\epsilon_3(p)$ and $\epsilon_4(1)$ show that
$\chi_1,c',\chi_{\rm new},\chi_{\mathsf n}$ are independent on $M$.

\emph{The classes.} Let $\Theta$ be a normalized chart, $\bar b=\theta^p$,
$X=s(\Theta)$, $\gamma\in\Gal(\bar K/K)$, $\gamma\theta^p=\theta^p+c_\gamma$
with $c_\gamma=\chi_1(\vartheta_\gamma)$. As in step~(0) of the paragraph on
the breaks over $K_1$ in the proof of (3),
$c'(\vartheta_\gamma)=(\gamma-1)x'$, where $x'-\sigma^{-1}x'=\Xi'$ and
$QL^2-[\zeta]f_1L=I+p\,\Xi'$ with $I\in W[[t_X]]$. By the data, the polar part
of $QL^2-[\zeta]f_1L$ modulo $25$ is
\[
 [\zeta]^2(10t_X^{-122}+9t_X^{-61})+[\zeta]^2t_X^{-61},
\]
so
\[
 \Xi'\equiv\zeta^2\big(2t_X^{-122}+2t_X^{-61}\big)\pmod{p,\ W[[t_X]]}.
\]
For $\chi_{\rm new}$: the coefficient of $z$ in
$\gamma X=\rho_{-\bar b}(s(\vartheta_\gamma))+X$ gives
$\gamma X_1-X_1=s_1(\vartheta_\gamma)+4\zeta\theta^pc_\gamma$, and
$(\gamma-1)\theta^{2p}=2c_\gamma\theta^p+c_\gamma^2$. Hence
$\chi_{\rm new}(\vartheta_\gamma)=(\gamma-1)(X_1-2\zeta\theta^{2p})$. From
$X=\rho_{-a}(\sigma^{-1}X)+w$: $X_0=\zeta\theta^p+x_\epsilon+n_0$ with
$x_\epsilon-x_\epsilon^{1/p}=w_0-\zeta a$, $v(x_\epsilon^{1/p})\ge64$ and
$n_0\in\Fp$, and $X_1-X_1^{1/p}=w_1+4aX_0^{1/p}$. With
$\theta^{2p}-\theta^2=2a\theta+a^2$,
\[
 (X_1-2\zeta\theta^{2p})-(X_1-2\zeta\theta^{2p})^{1/p}=A_{\rm new}:=w_1-2\zeta a^2+4a\,x_\epsilon^{1/p}+4n_0a\in K .
\]
Now $\omega_1=\sum_kq_k(k-2)y^k=y^{61}(1+O(y^{125}))$, so
$w_1=\zeta^3y^{-122}+O(y^3)$, $a^2=\zeta^2y^{-122}(1+O(y^{625}))$ and
$v(ax_\epsilon^{1/p})\ge3$. Hence $A_{\rm new}\equiv-\zeta^3y^{-122}+4n_0a\bmod
\Fpbar[[y]]$. Both classes have pole $122=2D$, prime to $5$. So $c'$ and
$\chi_{\rm new}$ are nontrivial on $\Gamma$, and $c'$ is independent of $\chi_1$
(pole $61$) and of $\chi_{\mathsf n}$ (pole $183$). With the identification
$y=t_X+O(t_X^{245})$ of $O(K)/p$ with $K$,
$\zeta\Xi'+2A_{\rm new}\equiv2\zeta^3t_X^{-61}+8n_0a$ modulo
$\Fpbar[[t_X]]$, and $a\equiv-\zeta t_X^{-61}$. So
$\zeta\Xi'+2A_{\rm new}\in\F_5a+\Fpbar[[t_X]]$, and
$\zeta c'+2\chi_{\rm new}+c\chi_1$ is trivial on $\Gamma$ for a suitable
$c\in\F_5$. The image of $\Gamma$ in
$\{(b,c_1):c_1\equiv p[\zeta]b\bmod p^2\}\cong\Zp^2$ is everything, because the
two homomorphisms $\chi_1$ and $c'$ of this lattice modulo $p$ are independent
on $\Gamma$. This gives $\gr_1$ and $\gr_2$. For $h\in M_2\cap\Nott_{(3)}$,
$c'(h)=0=\chi_1(h)$, so $\chi_{\rm new}(h)=4b_3/p\equiv0$ and
$\gr_3(M_2)\subseteq p^2\Zp$.

\emph{Filling the group.} Choose $A_1,B_1\in\Gamma$ mapping to $(1,p[\zeta])$
and $(0,p^2)$ under $(b_1,\Schw(\cdot)(0))$. By Section~\ref{grp:sec:3.1} the
commutator $C_1=[A_1,B_1]$ starts in weight $3$ with coefficient $\pm p^2$.
This proves equality in weight $3$. The map $(b_1,\Schw(\cdot)(0),\chi_{\mathsf
n})$ is onto the product of the displayed lattice with $\F_5$, since its
reduction modulo $5$ in that lattice is onto by the independence of
$\chi_1,c',\chi_{\mathsf n}$. Take an element with pair zero and last component
$1$, and multiply it by a $\Z_5$-power of $C_1$ to kill its weight $3$ exactly.
This preserves the last component. Now $s_2=\binom53b_4/5=2b_4\bmod5$, so weight
$4$ is full. Bracketing twice with $A_1$ gives weights $5$ and $6$ with unit
leading coefficients. For $K\ge7$ the pairs of Lemma~\ref{grp:lem:3.7} work
unchanged: the pair with first entry $4$ uses second entry $K-4\ge4$ when
needed, and at $K=7$ one uses $(1,6)$. Thus all graded pieces equal those of
$M_2$, and $\Gamma=M_2$ by Section~\ref{grp:sec:3.1}.

\emph{The term $T^{115}$.} Since $115\equiv0\bmod5$, the reduced derivative is
unchanged, and the new term in $\varrho$ begins with $115\cdot66\,T^{66}$ modulo
$25$. In $F_2/5\bmod5$ the change begins with $T^{66}$, multiplying that
coefficient by $2(66-49)/60$. With $\zeta=1$ the class $w_0-a$ now has pole
$56$, prime to $5$. Together with $a$ and $w_2$, of poles $61$ and $183$, this
gives (I), hence $\Gamma=P_1$.

(5) Binomial coefficients modulo $5$ are evaluated by Lucas' theorem
throughout. Work at the indeterminate $y$ as in Lemma~\ref{grp:lem:3.6B}, with
$s_0=y^{25}$, $h=H(y)=s_0+s_0^2$, $\mathsf g=1+s_0+s_0^2$, $\ell_0=y-h=y\mathsf e$,
$\mathsf e=1-y^{24}-y^{49}$, and $\mathsf t=Y-h=\ell_0+yX$.

\emph{Step 1: the M\"obius form and the data.} In characteristic $5$,
$(T-H)^{24}=(T^{25}-H^{25})/(T-H)$, so $\Phi_1$ reduces to
\[
 \overline{\Phi}_1(T)=-T^{25}\Bigl(\frac{T^{25}-H^{25}}{T-H}-H^{24}\Bigr)=\frac{sH^{24}\,T-s^2}{T-H},
\]
with $s=T^{25}$ and $H=s+s^2$.
This is~\eqref{grp:eq:3.4} with $Q=25$, $\alpha=sH^{24}$, $\beta=-s^2$,
$\gamma=1$ and $\delta=-H$. The determinant is $s(s-H^{25})=s(T-H)^{25}$, so
$\overline{\Phi}_1'=T^{25}(T-H)^{23}$, and at $s_0$, $\ell(T)=T-h$ and
$\delta_M\equiv s_0\ell_0^{25}=y^{50}\mathsf e^{25}\bmod5$. The reduced
derivative, and with it $L_0$ and $a$, are the same for $\Phi_2$, since
$5\mid155$. As $H(y^5)=h^5$,
$L_0^4=1/(y^4\overline{\Phi}_1'(y^5))=y^{-129}\ell_0^{-115}=y^{-244}\mathsf e^{-115}$.
Take $L_0=y^{-61}\mathsf e^{-115/4}$, the binomial series. Another root
$\zeta L_0$, $\zeta^4=1$, multiplies $a$ and $A_m$ by $\zeta$ and $\zeta^{2+m}$
and fixes $U_*$. By~\eqref{grp:eq:3.6a},
$a=-yL_0/\ell_0=-y^{-61}(1+O(y^{24}))$. The lowest and highest terms of $\Phi_1$
are $-T^{49}$ and $-T^{1176}$, so $t=49$, $n=1176$,
$F_{2,0}=(49^2-1)/12=200$ and $\varepsilon=2$.

\emph{Step 2: the perturbation $E$.} Write $i=i_0+5i_1$ and $j=j_0+5j_1$. The
terms of $\Phi_1$ have the distinct exponents $49+24i+25j$ with coefficients
$[-\binom ij]$, $0\le j\le i\le23$. By Lucas' theorem and the multiplicativity of
the Teichm\"uller lift, $[-\binom ij]=-[\binom{i_0}{j_0}][\binom{i_1}{j_1}]$, both
sides vanishing when $j_0>i_0$ or $j_1>i_1$, and
$49+24i+25j=49+(24i_0+25j_0)+5(24i_1+25j_1)$. With $u=T^{24}$, $v=T^{25}$,
$\mathsf b_i(v)=\sum_j[\binom ij]v^j$ and $\mathsf S(u,v)=\sum_{i\le4}u^i\mathsf b_i(v)$
this gives the exact identity
\[
 \Phi_1=-T^{49}\bigl(\mathsf S(u,v)\,\mathsf S(u^5,v^5)-u^{24}\mathsf b_4(v)\,\mathsf b_4(v^5)\bigr),
\]
the subtracted term being $i_0=i_1=4$. From $[2]\equiv7$, $[3]\equiv-7$ and
$[4]=-1\bmod25$, $\mathsf b_i=(1+v)^i+5\mathsf r_i$ with $\mathsf r_0=\mathsf r_1=0$,
$\mathsf r_2=v$, $\mathsf r_3=-2v(1+v)$ and $\mathsf r_4=-v(1+v+v^2)$. Put
$z=u(1+v)=H/T$ and $\mathsf r=\sum_iu^i\mathsf r_i$. Since
$(1+v)^5\equiv1+v^5+5v(1+v)(1+v+v^2)\bmod25$, we have
$u^5(1+v^5)=z^5-5\mathsf w$ with $\mathsf w=u^5H(1+v+v^2)$. Modulo $25$, using
$\sum_{i\le4}z^i\equiv(1-z)^4$ and $\sum_{i\le4}iZ^{i-1}\equiv(1-Z)^3\bmod5$,
\begin{multline*}
 \Phi_1\equiv M_{\Z}+5T^{49}\Bigl(\mathsf w\bigl((1-z)^{19}+z^{19}\bigr)-\mathsf r(1-z)^{20}-\mathsf r^5(1-z)^4\\
 +u^{24}\bigl(\mathsf r_4(1+v)^{20}+\mathsf r_4^5(1+v)^4\bigr)\Bigr),\qquad
 M_{\Z}=-T^{49}\frac{1-z^{24}}{1-z}=\frac{T^{25}H^{24}\,T-T^{50}}{T-H},
\end{multline*}
and $M_{\Z}$ is $\hat{\mathsf M}_{T^{25}}(T)$ for the lifts
$\hat\alpha=sh(s)^{24}$, $\hat\beta=-s^2$, $\hat\gamma=1$, $\hat\delta=-h(s)$ over
$\Z$, where $h(s)=s+s^2$. Evaluate at $T=Y$. Modulo $(5,X^{25})$,
$v=Y^{25}\equiv s_0$, $u\equiv s_0/Y$, $z\equiv h/Y$ and $Y^{-25}\equiv s_0^{-1}$.
The bracket becomes a polynomial in $\mathsf t$ and $Y=\mathsf t+h$ plus a
constant:
\begin{multline*}
 s_0^6h\mathsf g\,\mathsf t^{19}-s_0\mathsf t^{20}\bigl(s_0^3Y^2+3s_0^4(1+s_0)Y-s_0^5\mathsf g\bigr)\\
 -s_0\mathsf t^4\bigl(s_0^{15}Y^{10}+3s_0^{20}(1+s_0)^5Y^5-s_0^{25}\mathsf g^5\bigr)+\text{const}.
\end{multline*}
Further $(1+X)^{25}\equiv(1+X^5)^5\bmod25$, so
$Y^{25}\equiv s_0\bigl(1+5\varsigma(X)\bigr)\bmod(25,X^{25})$ with
$\varsigma=X^5+2X^{10}+2X^{15}+X^{20}$, and
$M_{\Z}(Y)-\mathsf M(Y)\equiv5s_0\varsigma\,\partial_s\hat{\mathsf M}_s(Y)|_{s_0}$.
Multiply by $\mathsf t^2=\ell(Y)^2$ and expand $Y=\mathsf t+h$, using
$h=s_0(1+s_0)$. The coefficients of $\mathsf t^{23}$, namely
$-2s_0^4h-3s_0^5(1+s_0)$, and of $\mathsf t^{11}$, namely
$-2s_0^{16}h^5-3s_0^{21}(1+s_0)^5$, vanish modulo $5$. So, modulo $5$, $X^{25}$
and polynomials of degree at most $2$ in $X$,
\[
 \Psi\equiv\sum_{d\in\{24,22,21,16,6\}}\pi_d\mathsf t^d+s_0\varsigma(X)\mathcal M(Y),
\]
\begin{gather*}
 \pi_{24}=-s_0^4,\qquad \pi_{22}=s_0^6(2+3s_0+2s_0^2),\qquad \pi_{21}=s_0^7(1+s_0)\mathsf g,\\
 \pi_{16}=-s_0^{16},\qquad \pi_6=s_0^{26}\bigl((1+s_0)^{10}+\mathsf g^5\bigr),
\end{gather*}
\[
 \mathcal M=-s_0^2h^{23}\mathsf t^2+s_0\bigl(h^{24}(1+s_0)-2\bigr)\mathsf t-(1+2s_0)\delta_M=\mathcal M_0+\mathcal M_1X+\mathcal M_2X^2,
\]
with $\mathcal M_0=\mathcal M(y)=-2s_0\ell_0(1+O(y^{24}))$,
$\mathcal M_1=-2s_0y(1+O(y^{24}))$ and $\mathcal M_2=-s_0^2h^{23}y^2$. Call
$\mathrm{wt}_d=\ord_y\pi_d+d$ the weight of $\pi_d\mathsf t^d$:
$\mathrm{wt}_{24}=124$, $\mathrm{wt}_{22}=172$, $\mathrm{wt}_{21}=196$,
$\mathrm{wt}_{16}=416$ and $\mathrm{wt}_6=656$.

\emph{Step 3: extraction.} We have $[X^k]\mathsf t^N=\binom Nk\ell_0^{N-k}y^k$, of
$y$-order exactly $N$ when $\binom Nk\not\equiv0$, that is, when every base-$5$
digit of $k$ is at most the corresponding digit of $N$. Also
$\ell_0^{-5i}\mathsf t^{5i}=(1+\mathsf fX^5)^i$ with
$\mathsf f=\mathsf e^{-5}=1+O(y^{120})$. In~\eqref{grp:eq:3.6b} with $p=5$ let
$r=m-i$, so $k=3+m+4i\equiv3+r\bmod5$. The prefactor has $y$-order
$-51-61(2+5m-4r)$, since $y\delta_M=y^{51}\mathsf e^{25}$. Hence:
\begin{enumerate}
\item[(a)] a term $\pi_d\mathsf t^d$ contributes
$\ell_0^{-5i}\pi_d\binom{5i+d}k\ell_0^{5i+d-k}y^k=\pi_d\binom{5i+d}k\ell_0^{d-k}y^k$,
of total order, if nonzero, $-51-61(2+5m-4r)+\mathrm{wt}_d$;
\item[(b)] $s_0\varsigma\mathcal M$ contributes only through $\mathcal M_j$ with
$j\equiv3+r\bmod5$, since $(1+\mathsf fX^5)^i\varsigma$ has exponents divisible by
$5$. This means $j=0,1,2$ for $r=2,3,4$, and nothing for $r=0,1$. The total order
is at least $-51-61(2+5m-4r)+25+\ord\mathcal M_j$.
\end{enumerate}
The units digit of $5i+d$ is that of $d$, namely $4,2,1,1,1$. For $r\in\{0,1\}$
the units digit of $k$ is $3$ or $4$, so only $d=24$ can contribute in (a),
with $5i+24=4+5(i+4)$. For $r=0$, $k=3+5m$ has fives digit $m$, while $5m+24$ has
fives digit $m-1$ if $m\ge1$. For $r=1$, $k=4+5(m-1)$ has fives digit $m-1$,
while $5(m-1)+24$ has fives digit $m-2$ if $m\ge2$. So for $r\le1$ only
$(m,i)=(0,0)$ and $(1,0)$ contribute, with $\binom{24}3\equiv4$ and
$\binom{24}4\equiv1$.

\emph{Step 4: the classes.} For $m=0$,
\[
 A_0=U_2=-\frac{L_0^2}{y\delta_M}\cdot4\pi_{24}\ell_0^{21}y^3=-\frac{y^{77}L_0^2}{\ell_0^4}=-y^{-49}(1+O(y^{24})),
\]
of pole $49$. For $m=1$ only $(1,0)$ contributes, and exactly
\[
 A_1=\frac{L_0^3}{y\delta_M}\pi_{24}\ell_0^{20}y^4=-\frac{y^{78}L_0^3}{\ell_0^5}=-y^{-110}(\mathsf e^5)^{-73/4}.
\]
As $\mathsf e^5=1-y^{120}-y^{245}$, $A_1\equiv-y^{-110}\bmod\Fpbar[[y]]$, and
$-y^{-110}\equiv-y^{-22}\bmod\wpAS K$, since $\Fpbar[[y]]\subset\wpAS K$. So the
reduced pole is $22$.

For $m=2,3,4$, the terms with $r\le1$ vanish by Step 3. Since
$61(2+5m-4r)=61(5m-6)+488-244r$, the terms with $r\ge2$ in (a) have order at
least $-61(5m-6)-539+488+124=-61(5m-6)+73$, and those with $r\ge3$ in (b) have
order at least $-61(5m-6)-514+732+26=-61(5m-6)+244$. The term $r=2$ of (b) is
\begin{gather*}
 -\binom m2\frac{L_0^{5m-6}}{y\delta_M}\,s_0\mathcal M_0\,[W^{m-1}]\bigl((1+\mathsf fW)^{m-2}(W+2W^2+2W^3+W^4)\bigr),\\
 -\frac{s_0\mathcal M_0}{y\delta_M}=2+O(y^{24}),
\end{gather*}
and the bracket is $1,3,2$ at $\mathsf f=1$ for $m=2,3,4$. So
$A_m=\varkappa_my^{-61(5m-6)}+O(y^{-61(5m-6)+1})$ with $\varkappa_2=2$,
$\varkappa_3=2\cdot3\cdot3\equiv3$ and $\varkappa_4=2\cdot6\cdot2\equiv4$, of poles
$244$, $549$, $854$, prime to $5$. Finally, by~\eqref{grp:eq:3.6a},
$\bar B_{24}=-s_0\mathcal M_0/(y\delta_M)=2+O(y^{24})$, so $U_*=\bar B_{24}L_0^{24}$
has pole $1464$.

The reduced poles $49,22,244,549,854$ of $A_0,\dots,A_4$, the pole $1464$ of
$U_*$ and the pole $61$ of $a$ are pairwise distinct and prime to $5$. A nonzero
combination of $a,U_*,A_0,\dots,A_4$, with $A_1$ replaced by $-y^{-22}$ plus an
element of $\wpAS K$, has a polar part whose leading exponent is the largest
reduced pole with nonzero coefficient, positive and prime to $5$. Such an
element is not in $\wpAS K$, since $x^5-x$ has a pole of order divisible by $5$
or none. So $a,U_*,(A_m)_m$ are independent in $K/\wpAS K$, and
Theorem~\ref{grp:thm:3.6} gives $\Gamma=P(C)$ with $Q=25$.

\emph{Step 5: failure of (I) and (I$_g$) for $\Phi_1$.} We have
$F_2(y)=y^2\Schw(\Phit)(y)=\Schw(\psi)(0)=-B_2$, because
$\psi=X/B=X-B_1X^2+(B_1^2-B_2)X^3+\cdots$ and $\Schw(\psi)(0)=b_2-b_1^2$ as in
item (4). So $F_2\equiv0\bmod5$, and by Step 4
$\bar Q=-B_2/5=y^{77}/\ell_0^4$:
\[
 \bar Q(T)=\frac{T^{77}}{(T-H)^4}=T^{73}(1-T^{24}-T^{49})^{-4}.
\]
So $\kappa=1$, $k_0=73$, $\varpi=1$ and $12F_2\equiv10y^{73}+15y^{97}+\cdots\bmod25$.
Hasse derivatives of order less than $25$ are $\F_5[T^{25}]$-linear, so for
$R=\bar Q/T^2=T^{75}(T-H)^{-4}$ we get
$R^{[2]}=T^{75}\binom{-4}2(T-H)^{-6}=0$, as $\binom{-4}2=10$. Hence
$\omega_2=y^4R^{[2]}(y)=0$, and the class $c_1=w_2=L_0^4\omega_2$, with
$m_{\max}=1$, is $0$ in $K$ and in $E_g$. So (I) and (I$_g$) fail.

\emph{Step 6: $\Phi_2$.} The polynomial $\Phi_2=\Phi_1+T^{155}$ has the same $t$,
$n$, $\varepsilon$ and reduced derivative, since $155$ is not an exponent of
$\Phi_1$ ($24i+25j=106$ has no solution with $i\le23$). With
$\vartheta=T\,d/dT$, $\vartheta\Phi_2=\vartheta\Phi_1\,(1+5\cdot31T^{154}/\Phi_1')$, so
$\varrho_2=\varrho_1+5\vartheta\nu\bmod25$ with
$\nu=T^{154}/\overline{\Phi}_1'=T^{129}(T-H)^{-23}$. Then
$12F_2=1+2\vartheta\varrho-\varrho^2$ gives
$12(F_2^{(2)}-F_2^{(1)})\equiv10(\vartheta^2\nu-\bar\varrho\,\vartheta\nu)\bmod25$, so
$\bar Q_2-\bar Q_1=\frac16(\vartheta^2\nu-\bar\varrho\,\vartheta\nu)=\vartheta^2\nu-\bar\varrho\,\vartheta\nu$,
since $6\equiv1$. Here $\bar\varrho=1+23\,T/(T-H)=-(T+H)/(T-H)$, and $\vartheta$
is $\F_5(T^{25})$-linear with $\vartheta T^j=jT^j$. Writing
$\nu=\mathsf cT^4(T-H)^2$ with $\mathsf c=T^{125}(T-H)^{-25}\in\F_5(T^{25})$, we
get $\vartheta\nu=\mathsf c(T^6-H^2T^4)$ and $\vartheta^2\nu=\mathsf c(T^6+H^2T^4)$, so
\begin{align*}
 \bar Q_2-\bar Q_1&=\mathsf cT^4\bigl(T^2+H^2+(T+H)^2\bigr)\\
 &=\frac{2T^{129}(T^2+TH+H^2)}{(T-H)^{25}}=2T^{106}(1+O(T^{24})).
\end{align*}
So $\kappa=1$, $k_0=73$ and $\varpi=1$ are unchanged. Since $\omega_j$ is linear
in $\bar Q$ and $\omega_2=0$ for $\bar Q_1$,
\[
 \omega_2^{(2)}=y^4\bigl((\bar Q_2-\bar Q_1)/T^2\bigr)^{[2]}(y)=\frac{2y^{129}}{\ell_0^{25}}(y^2+3yh+h^2),
\]
using $\binom42\equiv1$, $\binom32=3$ and $\binom22=1$, and
\[
 c_1^{(2)}=w_2^{(2)}=L_0^4\omega_2^{(2)}=2\,(y^2+3yh+h^2)\,\ell_0^{-140}=2y^{-138}(1+O(y^{24})).
\]
The class
\[
 w_0^{(2)}=\bar Q_2L_0^2=y^{77}L_0^2\ell_0^{-4}+2y^{129}(y^2+yh+h^2)L_0^2\ell_0^{-25}
\]
has pole $49$, the second term having pole $16$, and $a$, determined by the
reduced derivative, has pole $61$. The poles $61,49,138$ are distinct and prime
to $5$, so (I) holds, and $\Gamma=P_1$ by Theorem~\ref{grp:thm:main}(3). Both
polynomials have $t=49$, $n=1176$, $\varepsilon=2$, $\kappa=1$, $k_0=73$,
$\varpi=1$ and the reduced derivative $T^{25}(T-H)^{23}$. The values $d=1$ and
$D=61$ depend only on $t$ and $p$, and $k_2=0$ on $\varepsilon=2$.
\end{proof}

When $dk_0=D$ and $w_0-\zeta'a\in\wpAS K$ with $\zeta'\in\Fp$, as in (4), the
leading coefficients of the classes of the two new homomorphisms of
$\ker(\chi_{n^3}-\zeta'\chi_1)$ are $\Fp$-proportional. They are
$\bar u_0\alpha^2$ for $c'$, with $\bar u_0=F_{2,0}/p^{\kappa+1}\bmod p$, and
$\varpi\alpha^3k_0$ for $\chi_{\rm new}$, both of pole $2D$, and
$\varpi\alpha=-\zeta'\in\Fp$. A second relation therefore depends only on
lower-order terms. In (4) all poles are multiples of $61$ and it holds.

\subsection{Rotations}\label{grp:sec:3.8}

The substitution $u\mapsto\xi u$, $\xi\in\mu_d$, scales $L$ by $[s]$ with
$s=\xi^{-D}$ and fixes the $f_j$. By \eqref{grp:eq:2.2} and the Lang equation a
lift acts in the chart as an element of $P(C)$, here $P_\kappa$ or $P(C)$ of
\eqref{grp:eq:3.4}, composed with the scaling $z\mapsto sz$. The image over $F$
has the normal pro-$p$ kernel $\Gamma$ with cyclic quotient of order $d$. A
lift of a generator has a prime-to-$p$ part of order $d$ mapping to that
generator: take the prime-to-$p$ factor of its procyclic closure. In
$P(C)\rtimes\mu_d$ this complement is conjugate by an element of $P(C)$ to the
scalings. Indeed we remove each successive weight of the discrepancy of the
generator. In the additive quotient of that weight the discrepancy has norm
zero for the cyclic action, hence is a coboundary by averaging, since $d$ is
invertible. The corrections converge weight by weight. Thus in a suitable
chart the group over $F$ is $\Gamma\rtimes\mu_d$. This completes the proof of
Theorem~\ref{grp:thm:main}. \qed
\section{The global closure, branch orders and group sizes}\label{sec:global}

Section~\ref{grp:sec:3.7} determined the local group $\Gamma$ at $y=0$.
This section passes from $\Gamma$ to three further objects.
The first is the Galois group of the compositum of the Galois closures of all the $k_N$, over $\overline{\F}_q(y)$ and over $\Fq(y)$.
We show that it is the full group of the Schwarzian congruence inside $\cA$ exactly when an Artin--Schreier independence condition (I$_g$) holds, and that the geometric and arithmetic closures differ only by a tame constant extension.
The second object is the Galois group of the normal closure of each branch at $y=0$, at every length.
Its order is an index of lattices of $\Zp$-valued functions on a $p$-adic ball, and a weighted form of Bhargava's $p$-orderings computes it in closed form.
The third is the order of the global groups at each finite length, which grows like $p^{(p-1)N^2/(2p)}$.

All three computations rest on one structural fact.
The groups involved are groups of fractional linear maps whose four entries are power series in a fixed coefficient ring.
Section~\ref{grp:sec:5.1} recalls these rings and proves this description.
The orders then follow from a linearization lemma (Section~\ref{grp:sec:5.2}), which reduces the order of a group of such maps on a finite quotient to the index of a module of functions.

Throughout the section $p$ is odd, $n\ge2$ and $p\nmid n$, and the hypotheses of Theorem~\ref{gen:thm:B} hold at $y=0$.
No hypothesis is imposed at the critical places.
The letter $q$ denotes the cardinality of the field of definition $\Fq$, and the power $p^{\kappa'}$ is always written out.
The letter $N$ denotes a length in the tower.

\subsection{Coefficient rings and the M\"obius form}\label{grp:sec:5.1}

Let $C$ be a ring of power series of the form $C=\{\sum_{j\ge0}c_jz^j:\ c_j\in p^{\epsilon_j}\Zp\}$ for integers $\epsilon_j\ge0$ with $\epsilon_0=0$.
As in Section~\ref{grp:sec:3.7}, $\cA(C)$ is the set of elements of $\cA$ that can be written as $(\alpha z+\beta)/(\gamma z+\delta)$ with $\alpha,\beta,\gamma,\delta\in C$ and $\delta(0)\in\Zp^\times$, and $P(C)=\cA(C)\cap\Nott(\Zp)$.
We write $C_0$ and $C_{00}$ for the ideals of series in $C$ that vanish through degree $0$ and through degree $1$, respectively, and
\[
 E_j=\min(\epsilon_{j-1},\epsilon_j,\epsilon_{j+1})\qquad(j\ge1).
\]
Three rings occur.
\begin{enumerate}
\item The \emph{usual ring}, with $\epsilon_j=\max(0,\kappa'-v_p(j))$ for $j\ge1$. It consists of the series $F$ with $F'\in p^{\kappa'}\Zp[[z]]$. Here $E_j=e_j$ for all $j\ge1$.
\item In the situation \eqref{grp:eq:3.4}, the ring with $\epsilon_j=[Q\nmid j]$ for all $j\ge0$, that is, $C=\Zp[[z^Q]]+p\Zp[[z]]$. Here $E_j=0$ for $j\equiv0,\pm1\bmod Q$ and $E_j=1$ otherwise.
\item For $p\ge5$ and $\kappa\ge1$, the ring $C^1$ of series in the usual ring whose coefficients of $z$, $z^2$ and $z^3$ lie in $p^{\kappa+1}\Zp$. Here $\epsilon_1=\epsilon_2=\epsilon_3=\kappa+1$, and $E_j=e_j$ for $j\ne2$ while $E_2=\kappa+1$, because $\epsilon_4=\kappa$ for $p\ge5$.
\end{enumerate}
Each of these is a ring that is stable under inversion of units.
The first two are stable under substitution of elements of $\cA$, and $C^1$ is stable under substitution of elements of $\cA$ that fix $0$.
For the usual ring this holds because $(F\circ h)'=(F'\circ h)\,h'$ and $(1/F)'=-F'/F^2$.
For $C^1$ the coefficients of degree at most $3$ of $F\circ h$ and of $1/F$ are polynomials over $\Zp$ in $F_1,F_2,F_3$ without constant term when $h(0)=0$.
For the second ring the reduction modulo $p$ lies in $\Fp[[z^Q]]$, which is stable under both operations.

\emph{In the rest of this section $e_j$ denotes the exponent $E_j$ of the ring in use.}
For the usual ring this is the $e_j$ of Section~\ref{grp:sec:0}.
With this convention the statements below hold uniformly for the three rings.

Write $\epsilon_K(c)$ for the elementary elements of Section~\ref{grp:sec:3.3} and $P^1=\ker\chi_{n^3}=\{h\in P_\kappa:\ \Schw(h)(0)\equiv0\bmod p^{\kappa+1}\}$ as in Proposition~\ref{grp:prop:3.7D}.
In each ring, if $\delta$ is a unit of $C$, then
\begin{equation}\label{grp:eq:5.1}
 \frac{\alpha z+\beta}{\gamma z+\delta}=b+a\,\frac{z}{1+cz},\qquad b=\frac\beta\delta,\quad c=\frac\gamma\delta,\quad a=\frac{\alpha\delta-\beta\gamma}{\delta^2}\in C .
\end{equation}
\Needspace{6\baselineskip}
Consider the sets
\begin{gather*}
 B^+=\{b+az\},\qquad U^-=\Big\{\frac z{1+cz}\Big\},\\
 U^+_0=\{z+\beta:\ \beta\in C_{00}\},\qquad B^-_1=\Big\{\frac z{a+\gamma z}:\ a(0)=1\Big\},
\end{gather*}
with $a,b,c,\gamma\in C$, and $B^+_{\rm adm}=\{b+az\in B^+:\ b(0),b'(0)\in p\Zp,\ a(0)\in1+p\Zp\}$.
The coefficients $a,b,c,\beta,\gamma$ are themselves series in $z$.
Under composition they are composed with the inner map, and they stay in $C$ by the stability just noted.
So $B^+$, $U^-$ and $B^+_{\rm adm}$ are groups for the first two rings, and $U^+_0$ and $B^-_1$ are groups for all three.

\begin{lemma}\label{grp:lem:5.1}
\leavevmode
\begin{enumerate}
\item[(a)] For the usual ring, $\cA^\kappa=\cA(C)$. In particular $P(C)=P_\kappa$.
\item[(b)] For $p\ge5$ and $\kappa\ge1$, $P(C^1)=P^1$.
\item[(c)] For the first two rings, $\cA^+\cap\cA(C)=B^+_{\rm adm}\cdot U^-$.
\item[(d)] For each of the three rings, $P(C)=B^-_1\cdot U^+_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $h=(\alpha z+\beta)/(\gamma z+\delta)$ with entries in the usual ring and $\delta(0)$ a unit.
The derivatives of the four entries lie in $p^{\kappa'}\Zp[[z]]$, and so do all their higher derivatives.
So, modulo $p^{\kappa'}$, the entries behave as constants under $d/dz$.
Put $\Delta=\alpha\delta-\beta\gamma$.
Then, modulo $p^{\kappa'}$,
\[
 h'\equiv\frac{\Delta}{(\gamma z+\delta)^2},\qquad \frac{h''}{h'}\equiv\frac{-2\gamma}{\gamma z+\delta},\qquad \Big(\frac{h''}{h'}\Big)'\equiv\frac{2\gamma^2}{(\gamma z+\delta)^2}.
\]
Since $h'$ is a unit of $\Zp[[z]]$, these congruences can be combined, and $6\Schw(h)=(h''/h')'-\tfrac12(h''/h')^2\equiv0\bmod p^{\kappa'}$.
As $\kappa'=\kappa+v_p(6)$, this says $\Schw(h)\equiv0\bmod p^\kappa$, so $h\in\cA^\kappa$.

Conversely, let $h\in\cA$ with $6\Schw(h)\equiv0\bmod p^{\kappa'}$.
Put $y_1=(h'/h'(0))^{-1/2}$, a unit of $\Zp[[z]]$ because $p$ is odd, and $y_2=hy_1$.
By the classical linearization of the Schwarzian, $y_1''=-3\Schw(h)\,y_1$ and $y_2''=-3\Schw(h)\,y_2$.
Hence $y_1''\equiv y_2''\equiv0\bmod p^{\kappa'}$.
A series $y$ with $y''\in p^{\kappa'}\Zp[[z]]$ can be written $y=\gamma z+\delta$ with $\gamma=y'$ and $\delta=y-y'z$.
Both lie in the usual ring, because $\gamma'=y''$ and $\delta'=-y''z$.
Writing $y_2=\alpha z+\beta$ and $y_1=\gamma z+\delta$ in this way gives $h=y_2/y_1=(\alpha z+\beta)/(\gamma z+\delta)$ with $\delta(0)=y_1(0)=1$.

(b) First, $P(C^1)\subseteq P^1$.
The usual ring contains $C^1$, so $P(C^1)\subseteq P_\kappa$ by~(a).
Let $h=(\alpha z+\beta)/(\gamma z+\delta)\in P(C^1)$.
Modulo $p^{\kappa+1}$ the four entries are constant through degree $3$.
So $h$ agrees modulo $(p^{\kappa+1},z^4)$ with the M\"obius map whose entries are the constant terms of $\alpha,\beta,\gamma,\delta$.
For $h\in\Nott(\Zp)$, the value $\Schw(h)(0)$ is a polynomial over $\Zp$ in the coefficients of $z^2$ and $z^3$, because $6$ is a unit for $p\ge5$.
A M\"obius map has vanishing Schwarzian.
Hence $\Schw(h)(0)\equiv0\bmod p^{\kappa+1}$ and $h\in P^1$.

Conversely, let $h\in P^1$.
We remove the leading terms of $h$ one weight at a time by fractional linear factors that lie in $P(C^1)$.
At weight $1$ we use the M\"obius factor $\epsilon_1(b_1(h))$.
Let $j\ge2$ and let $\beta$ be the leading coefficient at weight $j$ of the current element of $P^1\cap\Nott_{(j)}$.
For $j=2$, $\beta=\Schw(\cdot)(0)\in p^{\kappa+1}\Zp=p^{E_2}\Zp$.
For $j\ge3$, $\beta\in p^{e_j}\Zp=p^{E_j}\Zp$ by Section~\ref{grp:sec:3.3}(a), since $E_j=e_j$ for $j\ne2$.
Choose a slot of degree $j-1$, $j$ or $j+1$ at which $\epsilon$ attains the minimum $E_j$.
For the slot $j+1$ use $z+\beta z^{j+1}$, with $\beta$ in the numerator constant.
For the slot $j$ use $(1+\beta z^j)z$, with $\beta$ in the numerator coefficient of $z$.
For the slot $j-1$ use the reciprocal factor $z/(1-\beta z^{j-1}\cdot z)$, with $\beta$ in the denominator coefficient of $z$.
In each case the factor lies in $P(C^1)$ and has leading coefficient $\beta$ at weight $j$.
By the first inclusion it lies in $P^1$, so the elimination continues inside $P^1$.
The ordered product of the factors converges to $h$ coefficientwise.
The corresponding products of matrices also converge coefficientwise, since the factor at weight $j$ differs from the identity matrix by a term of order at least $j-1$.
Their entries stay in $C^1$, and the limit has $\delta(0)=1$.
Hence $h\in P(C^1)$.

(c) Let $h\in\cA^+\cap\cA(C)$ and write $h=b+a\,z/(1+cz)$ as in \eqref{grp:eq:5.1}.
The map $u=z/(1+cz)$ lies in $U^-$.
Let $\varphi$ be its inverse, again in $U^-$.
Then $h=F\circ u$ with $F=b\circ\varphi+(a\circ\varphi)\,z\in B^+$.
For the usual ring with $\kappa'\ge1$ and for the second ring, $b'(0)\in p\Zp$ holds automatically and $a(0)\equiv h'(0)\bmod p$, so $F\in B^+_{\rm adm}$.
For $\kappa'=0$ the usual ring is $\Zp[[z]]$, and we take $c=0$ and $b=h(0)$, so that $a(0)=h'(0)\in1+p\Zp$.

(d) Let $h\in P(C)$ and write $h=(\alpha z+\beta)/(\gamma z+\delta)$.
Since $h(0)=0$, $\beta(0)=0$.
We may assume $\beta'(0)=0$ by moving $\beta'(0)z$ into $\alpha z$.
This keeps $\alpha$ in $C$, because $\beta'(0)\in p^{\epsilon_1}\Zp$ and $\epsilon_0=0$.
Then $\alpha(0)=\delta(0)$ is a unit, because $h'(0)=1$.
Put $\tau=z+\beta/\alpha\in U^+_0$.
Since $U^+_0$ is a group, $\tau^{-1}(z)-z\in C_{00}$.
Then
\[
 h\circ\tau^{-1}=\frac{z}{\big((\gamma/\alpha)\circ\tau^{-1}\big)\cdot\tau^{-1}(z)+(\delta/\alpha)\circ\tau^{-1}},
\]
and the denominator has the form $a+\gamma_1z$ with $a,\gamma_1\in C$ and $a(0)=1$.
So $h\circ\tau^{-1}\in B^-_1$.
\end{proof}

\subsection{The global closure}\label{grp:sec:4}

Let $\lambda$, $E_g=\overline{\F}_q(y,\lambda)$, the classes and the criteria (I) and (I$_g$) be as in Section~\ref{grp:sec:0}.
Let $T_g\subseteq T_a\subseteq\Fp^\times$ be the Galois groups of
\[
 \overline{\F}_q(y)\big(\Phibar'(y^p)^{1/(p-1)}\big)/\overline{\F}_q(y)\qquad\text{and}\qquad \Fq(y)\big(\Phibar'(y^p)^{1/(p-1)}\big)/\Fq(y),
\]
identified with subgroups of $\Fp^\times$ by Kummer theory, and put $e=[T_a:T_g]$.
For monomials $|T_g|=d$, and $e$ is the order of $(ta)^d$ in $\Fq^\times/(\Fq^\times)^{p-1}$.
For $T\subseteq\Fp^\times$ let $\cA_T=\{h\in\cA:\ h'(0)\bmod p\in T\}$.

Fix $g_0\in\Sol$ and a normalized chart at $g_0$ with $A\equiv1\bmod p$ (Section~\ref{grp:sec:3.6}).
Let $G=G^\geo$ and $G^\arith$ be the images of $\Gal(\Omega/\overline{\F}_q(y))$ and of $\Gal(\Omega/\Fq(y))$ acting on $\Sol\cong p\Zp$ through this chart.
Both lie in $\cA^\kappa$ (Section~\ref{grp:sec:3.4}).
For $\gamma$ in either Galois group, its action $h_\gamma$ satisfies $h_\gamma'(0)\equiv\gamma\lambda/\lambda\bmod p$, by Section~\ref{grp:sec:3.1} and \eqref{grp:eq:2.2}.
Put
\[
 \cG=\cA^+\cap\cA^\kappa,\qquad H_0=G\cap\cA^+ .
\]
Thus $H_0$ is the image of $\Aut(\Omega/E_g)$.
Let $P_1\in\Fq[y]$ be the polynomial of Lemma~\ref{gen:lem:1.1}, the Witt coordinate of index $1$ of $[X]+\Phi([y^p])$, and put
\[
 \pi=P_1/\lambda^p\in E_g .
\]
We call $\pi$ the \emph{level-two class}.
Recall that (I$_g$) asks that $\pi$ and the classes be linearly independent over $\Fp$ in $E_g/\wpAS E_g$.
Let $\tau_b(z)=z+b$ and $\mu_c(z)=cz$, and define
\[
 \tau(h)=\frac{h(0)}p\bmod p\in\Fp\qquad(h\in\cA,\ h(0)\in p\Zp).
\]

The same argument controls the homomorphisms of $\cA^+\cap\cA(C)$ for both global coefficient rings.
We prove it once.

\begin{lemma}\label{grp:lem:4.0}
Let $C$ be the usual ring or the ring of \eqref{grp:eq:3.4}, and put $\cG_C=\cA^+\cap\cA(C)$.
\begin{enumerate}
\item[(i)] $\cG_C$ is a closed pro-$p$ subgroup of $\cA$. Its image on $p\Zp/p^N$ lies in the iterated wreath product of $N-1$ copies of $C_p$.
\item[(ii)] $\tau$ is a continuous homomorphism $\cG_C\to\Fp$, and it vanishes on $P(C)$.
\item[(iii)] Every $h\in\cG_C$ equals $\tau_{h(0)}\circ\mu_{h'(0)}\circ g$ with $g\in P(C)$.
\item[(iv)] Every continuous homomorphism $\cG_C\to\Fp$ that vanishes on $P(C)$ is a multiple of $\tau$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For the usual ring $\cA(C)=\cA^\kappa$ by Lemma~\ref{grp:lem:5.1}(a), and $\cA^\kappa$ is a closed group because the condition on $\Schw$ is closed and $\Schw$ satisfies the cocycle rule.
For the second ring $\cA(C)$ is a closed subgroup by Lemma~\ref{grp:lem:ring}(4).
Let $h\in\cA^+$.
For $z\in p\Zp$ we have $h'(z)\equiv h'(0)\equiv1\bmod p$.
So on every ball $x+p^j\Zp$ the map $h$ acts on the next $p$-adic digit by a translation.
Hence the images of $\cA^+$ on $p\Zp/p^N$ lie in the iterated wreath product of copies of $C_p$, a $p$-group, and $\cG_C$ is pro-$p$.

(ii) For $f,g\in\cG_C$, $(f\circ g)(0)=f(g(0))\equiv f(0)+g(0)\bmod p^2$, because $g(0)\in p\Zp$ and $f'(0)\equiv1\bmod p$.
Elements of $P(C)$ fix $0$.

(iii) Translations and scalings are M\"obius maps with constant entries, so they lie in $\cA(C)$.
Put $g=\mu_{h'(0)}^{-1}\circ\tau_{-h(0)}\circ h$.
Then $g\in\cA(C)$, $g(0)=0$ and $g'(0)=1$, so $g\in P(C)$.

(iv) Let $\chi$ be such a homomorphism and put $\chi'=\chi-\chi(\tau_p)\tau$.
Then $\chi'$ vanishes on $P(C)$, by~(ii), and on $\tau_p$.
By continuity it vanishes on every $\tau_b$, $b\in p\Zp$, and hence on the conjugates of elements of $P(C)$ by the $\tau_b$.
In particular it vanishes on the M\"obius parabolics
\[
 \mu_{x,c}=\tau_x\circ\epsilon_1(c)\circ\tau_x^{-1},\qquad \mu_{x,c}(z)=x+\frac{z-x}{1-c(z-x)}\qquad(x\in p\Zp,\ c\in\Zp),
\]
since $\epsilon_1(c)=z/(1-cz)$ is a M\"obius map in $P(C)$.
Put $f_1=\mu_{p,1}$ and $f_2=\mu_{-p,c'}$ with $c'=-1/(1+2p)$.
Then $f_1(0)=y_0:=p^2/(1+p)$ and $f_2(y_0)=0$.
Since $\mu_{x,c}'(z)=(1-c(z-x))^{-2}$, we get $f_1'(0)=(1+p)^{-2}$ and $f_2'(y_0)=\big((1+p)/(1+2p)\big)^2$.
So $f_2\circ f_1$ fixes $0$ with derivative $c_0=(1+2p)^{-2}$.
As $p$ is odd, $c_0\equiv1-4p\bmod p^2$ is a topological generator of $1+p\Zp$.
Now $f_2\circ f_1=\mu_{c_0}\circ g$, where $g=\mu_{c_0}^{-1}\circ f_2\circ f_1$ is a M\"obius map in $\Nott(\Zp)$, hence in $P(C)$.
So $\chi'(\mu_{c_0})=0$, and $\chi'$ vanishes on all scalings $\mu_c$, $c\in1+p\Zp$.
By~(iii), $\chi'=0$.
\end{proof}

We also use three facts about the action on the solutions.

\begin{enumerate}
\item[(F1)] $G$ is transitive on each $\Sol_N$, because $k_N\otimes\overline{\F}_q$ is a field of degree $p^{N-1}$ over $\overline{\F}_q(y)$ (Theorem~\ref{gen:thm:A}). The subgroup $H_0$ is normal of index dividing $p-1$. Its orbits on $\Sol_N$ are blocks for $G$, all of the same size, and their number divides both $p-1$ and $p^{N-1}$. So $H_0$ is transitive on every $\Sol_N$, and, being closed, on $p\Zp$. In particular $\tau(H_0)=\Fp$, since $H_0$ is transitive on $\Sol_2\cong p\Zp/p^2$.
\item[(F2)] The image of $G$ under $h\mapsto h'(0)\bmod p$ is $T_g$, and the image of $G^\arith$ is $T_a$. This follows from $h_\gamma'(0)\equiv\gamma\lambda/\lambda\bmod p$ and $\lambda^{p-1}=1/\Phibar'(y^p)$.
\item[(F3)] For $N\ge2$ the multiplier $h'(0)\bmod p$ of $h\in\cA$ is determined by the action of $h$ on $p\Zp/p^N$, because $h(p)-h(0)\equiv ph'(0)\bmod p^2$. So, if $G^\geo$ contains $G^\arith\cap\cA^+$, then the multiplier induces an isomorphism $G^\arith_N/G^\geo_N\cong T_a/T_g$ of the images at every length $N\ge2$.
\end{enumerate}

\begin{theorem}\label{grp:thm:4.1}
\leavevmode
\begin{enumerate}
\item[(a)] The continuous homomorphisms $\cG\to\Fp$ are the linear combinations of $\tau$, $\chi_1$ and the $\chi_h$, $h$ basic. These are linearly independent, and $\cG$ is a pro-$p$ group.
\item[(b)] For $\chi=\beta_\tau\tau+\beta\chi_1+\sum_h\beta_h\chi_h$, the homomorphism $\gamma\mapsto\chi(h_\gamma)$ of $\Aut(\Omega/E_g)$ is the Artin--Schreier character over $E_g$ of $-A_g(\chi)$, where
\[
 A_g(\chi)=\beta_\tau\pi+\beta a+\beta_{n^3}w_0+\sum_m\beta_{\sn^m}c_m\in E_g .
\]
So $\chi$ is trivial on $H_0$ if and only if $A_g(\chi)\in\wpAS E_g$, and $H_0\Frat(\cG)$ is the common kernel of these $\chi$.
\item[(c)] $G^\geo=\cA_{T_g}\cap\cA^\kappa$ if and only if \textup{(I$_g$)} holds. In that case $G^\arith=\cA_{T_a}\cap\cA^\kappa$, and for $N\ge2$ the constant field of the Galois closure of $k_N/\Fq(y)$ is $\F_{q^e}$, the constant field of $\Fq(y)\big(\Phibar'(y^p)^{1/(p-1)}\big)$.
\item[(d)] \textup{(I)} implies \textup{(I$_g$)}. Condition \textup{(I$_g$)} holds for $p=5$ and $\Phi=T^{24}+T^{84}$, and for $p=5$ and $\Phi=[4]T^{49}+T^{110}+T^{174}$, where \textup{(I)} fails.
\item[(e)] Let $C$ be the usual ring or, in the situation \eqref{grp:eq:3.4}, the ring of that situation. Suppose that $\Gamma=P(C)$ in a normalized chart, respectively in a $C$-chart, at $g_*$. Then, in that chart,
\[
 G^\geo=\cA_{T_g}\cap\cA(C),\qquad G^\arith=\cA_{T_a}\cap\cA(C),
\]
and for $N\ge2$ the constant field of the Galois closure of $k_N/\Fq(y)$ is $\F_{q^e}$.
\end{enumerate}
\end{theorem}

For the usual ring the hypothesis of~(e) is (I), by Theorem~\ref{grp:thm:3.7B}.
For the ring of \eqref{grp:eq:3.4} it is the independence in \eqref{grp:eq:3.6}.
By Proposition~\ref{grp:prop:3.7C}, (I) and hence (I$_g$) hold under (H0) and under (H$^*$).
In the two examples of~(d) the global closure is as large as for a generic $\Phi$, although the local group at $y=0$ is not.

\begin{proof}
(a) By Sections~\ref{grp:sec:3.5} and~\ref{grp:sec:3.6}, $\chi_1$ and the $\chi_h$ are homomorphisms of $\cG$.
Lemma~\ref{grp:lem:4.0} with the usual ring shows that $\tau$ is one and that $\cG$ is pro-$p$.
Let $\chi$ be a continuous homomorphism $\cG\to\Fp$.
By Proposition~\ref{grp:prop:3.7A}, after subtracting a combination of $\chi_1$ and the $\chi_h$, $\chi$ vanishes on $P_\kappa$.
Then $\chi$ is a multiple of $\tau$ by Lemma~\ref{grp:lem:4.0}(iv).
For independence, $\tau(\tau_p)=1$ while $\chi_1$ and the $\chi_h$ vanish on $\tau_p$, and on $P_\kappa$ we use Proposition~\ref{grp:prop:3.7A}.

(b) For $\chi_1$ and the $\chi_h$ this is Lemma~\ref{grp:lem:3.6A} with $\mathfrak E=E_g$.
Now take $\chi=\tau$ and $\gamma\in\Aut(\Omega/E_g)$.
Then $h_\gamma(0)=z_{g_0}(\gamma g_0)=\Theta(u/L)$ with $u=(\gamma g_0-g_0)/g_0\in pW(\Omega)$.
Since $\Theta(x)\equiv x\bmod x^2$, we get $h_\gamma(0)\equiv(\gamma g_0-g_0)/([\lambda]A)\bmod p^2$.
In this paragraph let $\xi$ denote the Witt coordinate of index $1$ of $g_0$.
The coordinates of index $0$ of $\gamma g_0$ and $g_0$ are both $y$, so $\gamma g_0-g_0\equiv p\,[(\gamma\xi-\xi)^{1/p}]\bmod p^2$.
As $\gamma\lambda=\lambda$ and $A\equiv1\bmod p$, this gives $\tau(h_\gamma)=\gamma\eta_1-\eta_1$ with $\eta_1=\xi^{1/p}/\lambda$.
By Lemma~\ref{gen:lem:1.1}, $\xi=\Phibar'(y^p)^p\xi^p+P_1$.
Substitute $\xi=\lambda^p\eta_1^p$ and use $\Phibar'(y^p)^p\lambda^{p^2}=\lambda^p$.
This gives $\eta_1^p=\eta_1^{p^2}+P_1/\lambda^p$, that is, $\wpAS(\eta_1^p)=-\pi$.
So $\gamma\eta_1^p-\eta_1^p\in\Fp$.
Hence $\gamma\eta_1-\eta_1$ lies in $\Fp$ and equals its $p$-th power $\gamma\eta_1^p-\eta_1^p$.
So $\tau(h_\gamma)$ is the Artin--Schreier character of $-\pi$.
The remaining assertions follow from~(a) as in Theorem~\ref{grp:thm:3.7B}(b): $\cG$ is pro-$p$, so a closed subgroup containing $\Frat(\cG)$ is the common kernel of the homomorphisms to $\Fp$ that vanish on it.

(c) By (F2), $G\subseteq\cA_{T_g}\cap\cA^\kappa$ and $G$ maps onto $T_g$.
The kernel of the multiplier on $\cA_{T_g}\cap\cA^\kappa$ is $\cG$.
So equality holds if and only if $H_0=\cG$.
Now $H_0$ is a closed subgroup of the pro-$p$ group $\cG$.
Hence $H_0=\cG$ if and only if $H_0\Frat(\cG)=\cG$, if and only if no nonzero $\chi$ is trivial on $H_0$.
By~(b) this is (I$_g$).
Suppose $H_0=\cG$.
Then $G^\arith$ lies in $\cA^\kappa$, contains $G\supseteq\cG$ and maps onto $T_a$ by (F2), so $G^\arith=\cA_{T_a}\cap\cA^\kappa$.
Moreover $G^\arith\cap\cA^+\subseteq\cG=H_0\subseteq G$, so (F3) gives $G^\arith_N/G^\geo_N\cong T_a/T_g$ for $N\ge2$.
The constant field of the Galois closure of $k_N$ is therefore the extension of $\Fq$ of degree $e$.

(d) Let $\chi$ satisfy $A_g(\chi)\in\wpAS E_g$.
Embed $E_g$ into $K$ at a place over $y=0$.
There $\pi=P_1(y)\Phibar'(y^p)/\lambda$, since $\lambda^p=\lambda/\Phibar'(y^p)$.
Both $1/\lambda$ and $\Phibar'(y^p)$ vanish at $y=0$, so $\pi$ is integral and lies in $\wpAS K$.
Hence $\beta a+\beta_{n^3}w_0+\sum_m\beta_{\sn^m}c_m\in\wpAS K$.
Under (I) this gives $\beta=\beta_h=0$.
Then $\beta_\tau\pi\in\wpAS E_g$, so $\beta_\tau\tau$ is trivial on $H_0$.
As $\tau(H_0)=\Fp$ by (F1), $\beta_\tau=0$.
So (I$_g$) holds.

For the two examples the relations among the classes at $y=0$ are spanned by $w_0$, respectively by $w_0-\zeta a$ (Proposition~\ref{grp:prop:3.7D}).
So $A_g(\chi)=\beta_\tau\pi+\beta_0w_0$, respectively $\beta_\tau\pi+\beta_0(w_0-\zeta a)$, for some $\beta_0\in\Fp$.
Now localize at a place over a zero $y_1\ne0$ of $\Phibar'(y^p)$.
There $\lambda$ has a pole, so $\pi$ vanishes and lies locally in~$\wpAS$.
Hence $\beta_0w_0$, respectively $\beta_0(w_0-\zeta a)$, must lie locally in~$\wpAS$.

For $T^{24}+T^{84}$ we have $\Phibar'(y^p)=4y^{115}(1+y^{60})^5$.
Take $y_1$ with $y_1^{60}=-1$, a simple zero of $1+y^{12}$, of multiplicity $5$ in $1+y^{60}$.
The tame ramification index there is $4$.
Set $y=y_1(1+\varpi_1^4)$.
Then $\ord\lambda=-25$ and $\ord\bar Q=-20$, since $\bar Q=2T^{60}/(1+T^{60})$.
Up to a nonzero scalar,
\[
 w_0=y^{60-2-115/2}(1+y^{60})^{-7/2}\ \sim\ \varpi_1^{-70}(1+\varpi_1^4)^{1/2}\big(1+O(\varpi_1^{20})\big),
\]
where fractional powers of units are taken with residue $1$.
The coefficient at $\varpi_1^{-66}$ relative to the leading coefficient is $1/2\ne0$.
The pole of order $70$ reduces modulo $\wpAS$ to a pole of order at most $14$.
So the reduced pole of $w_0$ is $66$, which is positive and prime to $5$, and $\beta_0=0$.

For $[4]T^{49}+T^{110}+T^{174}$ we have $\Phibar'(y^p)=y^{240}(1-y)^{625}$.
Take $y_1=1$ and $\varpi_1^4=1-y$.
Then $\lambda=\zeta'y^{-60}\varpi_1^{-625}$ with $\zeta'\in\Fp^\times$, $\bar Q(y)=4y^{61}\varpi_1^{-500}$, and $w_0=4\zeta'^2y^{-61}\varpi_1^{-1750}$.
Expand $y^{-61}=\sum_{n\ge0}\binom{60+n}n\varpi_1^{4n}$.
The term $n=1$ gives a pole of order $1746$, prime to $5$, with coefficient $4\zeta'^2\cdot61\ne0$.
Among the terms of larger pole order only $n=0$ has an exponent divisible by $5$, and its pole of order $1750$ reduces to order $350$.
The class $a=-\lambda/y$ has pole order $625$.
So $w_0-\zeta a$ does not lie locally in~$\wpAS$, and $\beta_0=0$.

In both cases $\beta_\tau\pi\in\wpAS E_g$ remains, and $\beta_\tau=0$ as before.

(e) Work in a normalized chart, respectively a $C$-chart, at $g_0=g_*$.
Here $g_*$ is regarded as an element of $\Sol$ through an embedding of $\Omega$ into an algebraic closure of $K$.
The coordinates of $g_*$ and $\lambda$ are algebraic over $\Fq(y)$, and $A$ and $\Theta$ lie in $W(\Omega)$.
By Section~\ref{grp:sec:3.4} and Lemma~\ref{grp:lem:5.1}(a) for the usual ring, and by Lemma~\ref{grp:lem:ring}(7) for the second ring, $G^\geo\subseteq\cA_{T_g}\cap\cA(C)$ and $G^\arith\subseteq\cA_{T_a}\cap\cA(C)$.
Restriction to $\Omega$ maps $\Gal(\bar K/K)$ into $\Aut(\Omega/E_g)$, as $E_g\subseteq K$.
So $H_0=G^\geo\cap\cA^+$ is a closed subgroup of $\cG_C$ that contains $\Gamma=P(C)$.
Let $\chi:\cG_C\to\Fp$ be a continuous homomorphism that vanishes on $H_0$.
It vanishes on $P(C)$, so $\chi=\chi(\tau_p)\tau$ by Lemma~\ref{grp:lem:4.0}(iv).
By (F1), $\tau(H_0)=\Fp$, so $\chi(\tau_p)=0$.
Hence $H_0\Frat(\cG_C)=\cG_C$, and $H_0=\cG_C$ because $\cG_C$ is pro-$p$.
Now $\cG_C$ is the kernel of the multiplier on $\cA_{T}\cap\cA(C)$ for every $T$, and $G^\arith\cap\cA^+\subseteq\cG_C=H_0$.
As in the proof of~(c), (F2) and (F3) give $G^\geo=\cA_{T_g}\cap\cA(C)$, $G^\arith=\cA_{T_a}\cap\cA(C)$ and the constant field $\F_{q^e}$.
\end{proof}

\begin{corollary}\label{grp:cor:4.1}
Let $p=5$ and $H=y^{25}+y^{50}$, and let $\Phi_1$ and $\Phi_2$ be the two polynomials of Proposition~\ref{grp:prop:3.7D}\textup{(5)}.
For both, $T_g=T_a=\F_5^\times$.
For $\Phi_1$, \textup{(I$_g$)} fails and, with $C$ the ring of \eqref{grp:eq:3.4} for $Q=25$,
\[
 G^\geo=G^\arith=\cA_{\F_5^\times}\cap\cA(C)
\]
in a $C$-chart.
For $\Phi_2$, \textup{(I)} holds and $G^\geo=G^\arith=\cA_{\F_5^\times}\cap\cA^1$.
\end{corollary}

\begin{proof}
Both polynomials have the same reduced derivative.
For $\Phi_1$ it is $\Phibar_1'(T)=T^{25}(T-H(T))^{23}$ up to a unit scalar, because $H'\equiv0$ and $-24\equiv1\bmod5$.
Since $H(y^5)=H(y)^5$, $\Phibar_1'(y^5)=y^{125}(y-H(y))^{115}$.
The polynomial $y-H(y)$ has derivative $1$, so its roots are simple, and it has nonzero roots.
At a nonzero root the order $115$ of $\Phibar_1'(y^5)$ is odd.
So $\lambda^4=1/\Phibar_1'(y^5)$ defines an extension that is totally ramified of degree $4$ there, and $T_g=\F_5^\times$, hence $T_a=\F_5^\times$.
By Proposition~\ref{grp:prop:3.7D}(5), for $\Phi_1$ condition (I$_g$) fails and $\Gamma=P(C)$ in a $C$-chart, and for $\Phi_2$ condition (I) holds.
Theorem~\ref{grp:thm:4.1}(e) gives the groups.
\end{proof}

So global independence is not automatic, while the global closure of $\Phi_1$ is still the full group of its coefficient ring.

\begin{remark}\label{grp:rem:4.2}
The global groups at every finite length, with or without (I$_g$), are determined by finitely many scalar data and computable by a finite procedure.
One writes the tower on the curve $\lambda^{p-1}\Phibar'(y^p)=1$ through the Witt substitution
\begin{equation}\label{grp:eq:4.1}
 B(z)=\frac{[X]-[y]+\Phi\big([y]^p+[\lambda]^pz\big)}{[\lambda]},
\end{equation}
so that $g=[y]+[\lambda]Z(z)$ solves $g=[X]+\Phi(\sigma g)$ whenever $Z=B\circ\sigma Z$.
Generators of $G^\geo$ and $G^\arith$ are then explicit substitutions obtained from $B$ at one point of the curve, and the order at length $N$ is found by sifting them.
For $p=3$ and $\Phi=[2]T^2$, Theorem~\ref{grp:thm:5.3} gives $|G^\geo_3|=162$, and this agrees with a direct computation.
\end{remark}

\subsection{A linearization lemma}\label{grp:sec:5.2}

The orders of the finite images are indices of modules of functions. The
reduction rests on the following lemma, applied once to the whole space
$p\Zp$ and once to the ball of a branch.

\begin{lemma}\label{grp:lem:5.2}
Let $\mathcal E$ be a set, $\Int$ the ring of functions $\mathcal E\to\Zp$,
$\nu:\mathcal E\to\Q_p$ a function, $\cC\subseteq\Int$ a subring, and
$X,X',X''$ ideals of $\cC$ with
\[
 X''X\subseteq X',\qquad X'\subseteq p\Int,\qquad \nu X''\subseteq p\Int,\qquad \nu^2X''\subseteq\Int .
\]
For $N\ge0$ let $\mathsf A$ be the set of classes modulo $p^N\Int$ of the
functions $\nu+x+\nu x'$ with $x\in X$, $x'\in X'$, and $\mathsf U$ the set of
classes of the functions $\nu/(1+\nu\Gamma)$ with $\Gamma\in X''$. Then
\[
 \frac{|\mathsf A|\cdot|\mathsf U|}{|\mathsf A\cap\mathsf U|}=\big[X+\nu X'+\nu^2X''+p^N\Int:p^N\Int\big].
\]
\end{lemma}

\begin{proof}
Put $V=X+\nu X'+p^N\Int$, a $\cC$-module. Then $|\mathsf A|=[V:p^N\Int]$.
Since $\nu/(1+\nu\Gamma)-\nu/(1+\nu\Gamma')=\nu^2(\Gamma'-\Gamma)$ times a unit,
$|\mathsf U|=|X''/\mathfrak b|$ with $\mathfrak b=\{\Gamma:\nu^2\Gamma\in p^N\Int\}$, and
$|\mathsf A\cap\mathsf U|=|\mathfrak s/\mathfrak b|$ with
$\mathfrak s=\{\Gamma\in X'':\mathsf e(\Gamma)\in V\}$ and
$\mathsf e(\Gamma)=\nu/(1+\nu\Gamma)-\nu=-\nu^2\Gamma/(1+\nu\Gamma)$. Let
$\mathfrak a_m=\{\Gamma\in X'':\nu^2\Gamma\in X+\nu X'+p^m\Int\}$, an ideal of
$\cC$ with $\mathfrak a_0=X''$, and $\mathfrak a=\mathfrak a_N$. We claim
$\mathfrak s=\mathfrak a$. Then
$|\mathsf A||\mathsf U|/|\mathsf A\cap\mathsf U|=[V:p^N\Int]\cdot|X''/\mathfrak a|$,
and $X''/\mathfrak a\cong(\nu^2X''+V)/V$, which is the assertion.

($\mathfrak a\subseteq\mathfrak s$.) Let $\Gamma\in\mathfrak a$ and
$M_k=(\nu\Gamma)^k\nu^2\Gamma$. Then $M_0\in V$. If
$M_{k-1}\equiv x+\nu x'\bmod p^N\Int$, then
$M_k\equiv\nu(\Gamma x)+\nu^2(\Gamma x')$. Here $\Gamma x\in X'$ and
$\Gamma x'\in\mathfrak a$, since $\mathfrak a$ is an ideal, so $M_k\in V$, using
that $\nu\Gamma\in\Int$ preserves $p^N\Int$. Now
$\mathsf e(\Gamma)=\sum_k(-1)^{k+1}M_k$ with $M_k\in p^k\Int$.

($\mathfrak s\subseteq\mathfrak a$.) Let $\Gamma\in\mathfrak s$ with
$\mathsf e(\Gamma)\equiv x+\nu x'\bmod p^N$. Then
$-\nu^2\Gamma=\mathsf e(\Gamma)(1+\nu\Gamma)\equiv\mathsf e(\Gamma)+\nu(\Gamma x)+(\nu^2\Gamma)x'$.
If $\Gamma\in\mathfrak a_m$ with $m<N$, write
$\nu^2\Gamma=x_1+\nu x_1'+p^m\iota$. Then
$(\nu^2\Gamma)x'=x_1x'+\nu x_1'x'+p^m\iota x'\in X+\nu X'+p^{m+1}\Int$,
because $x'\in p\Int$. So $\Gamma\in\mathfrak a_{m+1}$, and induction from
$\mathfrak a_0$ gives the claim.
\end{proof}

\begin{corollary}\label{grp:cor:5.2}
Let a group $\cG$ of bijections of a set $\mathcal E$ with coordinate $\nu$ be a
product $\cG=\mathcal B\cdot\mathcal U$ of two subgroups acting by
$\nu\mapsto\nu+x+\nu x'$ and $\nu\mapsto\nu/(1+\nu\Gamma)$, with all
$(x,x')\in X\times X'$ and all $\Gamma\in X''$ occurring. Then the image of
$\cG$ on $\mathcal E$ modulo $p^N$ has order
$[X+\nu X'+\nu^2X''+p^N\Int:p^N\Int]$.
\end{corollary}

\begin{proof}
For subgroups $\mathsf A,\mathsf U$ of a finite group,
$|\mathsf A\mathsf U|=|\mathsf A||\mathsf U|/|\mathsf A\cap\mathsf U|$. Apply
Lemma~\ref{grp:lem:5.2}.
\end{proof}

\subsection{The order of the global group}\label{grp:sec:5.3}

Apply Corollary~\ref{grp:cor:5.2} to the usual ring and to the ring of
\eqref{grp:eq:3.4}, with $\mathcal E=\Zp\ni w$, $\nu=pw$,
$\cC=\{F(pw):F\in C\}$, $X=\{b(pw):b\in C,\ b(0),b'(0)\in p\Zp\}$,
$X'=\{a(pw):a\in C,\ a(0)\in p\Zp\}$ and $X''=\cC$. By
Lemma~\ref{grp:lem:5.1}(c), $\cA^+\cap\cA(C)=B^+_{\rm adm}U^-$, and $B^+_{\rm
adm}$ acts by $\nu\mapsto\nu+b+(a-1)\nu$ while $U^-$ acts by
$\nu\mapsto\nu/(1+c\nu)$. The hypotheses of Lemma~\ref{grp:lem:5.2} hold,
since $X\subseteq X'\subseteq p\Int$. So the image of $\cA^+\cap\cA(C)$ on
$p\Zp/p^N$ has the order of $\mathfrak T$ modulo $p^N$, where
$\mathfrak T=X+pwX'+p^2w^2\cC$ is the closed span of
\[
 p,\qquad p^2w,\qquad p^{\,j+e_{j-1}}w^j\quad(j\ge2),
\]
because $\min(\epsilon_j,\epsilon_{j-1},\epsilon_{j-2})=e_{j-1}$ for $j\ge2$,
with $\epsilon_0=0$.

\begin{lemma}\label{grp:lem:5.3}
$\mathfrak T=\widehat\bigoplus_{j\ge0}p^{T(j)}\Zp\binom wj$ with $T(0)=1$,
$T(1)=2$ and $T(j)=j+v_p(j!)+e_{j-1}$ for $j\ge2$.
\end{lemma}

\begin{proof}
We have $w^j=\sum_{i\le j}S(j,i)\,i!\binom wi$, with $S$ the Stirling numbers of
the second kind. The claim is unitriangularity: for $2\le i<j$,
$j-i+v_p(S(j,i))\ge e_{i-1}-e_{j-1}$. The components at $i=1$ have valuation at
least $j\ge2$, $S(j,0)=0$, and the entries tend to $0$ away from the diagonal.
For the ring of \eqref{grp:eq:3.4} this is immediate, since all exponents are
$0$ or $1$. For the usual ring let $a=v_p(j(j-1)(j-2))=v_p(j_0)$ with
$j_0\in\{j,j-1,j-2\}$, and $m=j-i$. The right side is at most
$\min(\kappa',a)$. If $m\ge\min(\kappa',a)$ we are done. If $m\le2$ and
$j_0\in\{i,i-1,i-2\}$, then $e_{i-1}\le e_{j-1}$. The remaining cases with
$m\le2$ are $m=1$, $j_0=j$, where $S(j,j-1)=\binom j2$ has valuation $a$, and
$m=2$, $j_0\in\{j,j-1\}$, where $S(j,j-2)=\binom j3+3\binom j4$ has valuation at
least $a-1$. For $3\le m<a$ write $S(j,j-m)=\sum_{r=1}^mS_2(m+r,r)\binom j{m+r}$,
with $S_2$ the associated Stirling numbers, and
$\binom js=\sum_{i'\le2}\binom{j-j_0}{i'}\binom{j_0}{s-i'}$ with $s-i'\ge2$. Then
$v_p\binom{j_0}{s'}\ge a-v_p(s')\ge a-\lfloor\log_p(2m)\rfloor\ge a-m$.
\end{proof}

\begin{theorem}\label{grp:thm:5.3}
Let $C$ be the usual ring, or the ring of \eqref{grp:eq:3.4}, and suppose that
$G^\geo=\cA_{T_g}\cap\cA(C)$, as under \textup{(I$_g$)}
(Theorem~\ref{grp:thm:4.1}(c)) or in the situation of
Theorem~\ref{grp:thm:4.1}(e). For $N\ge2$, with $e_j$ the exponents of $C$,
\begin{multline*}
 \log_p|G^\geo_N|-\log_p|T_g|=(N-1)+(N-2)+\sum_{j\ge2}\max\big(0,\,N-j-v_p(j!)-e_{j-1}\big)\\
 =\frac{p-1}{2p}N^2+O(N\log N),
\end{multline*}
and $|G^\arith_N|=e\,|G^\geo_N|$. For the usual ring the value for $\kappa$
differs from the value for $\kappa=0$ by at most $\kappa N$.
\end{theorem}

\begin{proof}
By (F3) the multiplier is determined on $p\Zp/p^N$ for $N\ge2$, so
$|G^\geo_N|=|T_g|\cdot|\mathrm{Im}_N(\cA^+\cap\cA(C))|$. By
Lemma~\ref{grp:lem:5.3} the second factor is $p^{\sum_j\max(0,N-T(j))}$, which
is the displayed sum. Since $j+v_p(j!)=jp/(p-1)+O(\log j)$, the terms are
nonzero only for $j\le N(p-1)/p+O(\log N)$, the exponents $e_j$ are bounded,
and the sum is $(p-1)N^2/(2p)+O(N\log N)$. The arithmetic group is (F3) with
(F2). Since $0\le e_j\le\kappa$ and $x\mapsto\max(0,x)$ is $1$-Lipschitz, at
most $N$ terms change, each by at most $\kappa$.
\end{proof}

For the iterated wreath product of $N-1$ copies of $C_p$, the Sylow
$p$-subgroup of $\Sym(p^{N-1})$, the exponent is $(p^{N-1}-1)/(p-1)$. For the
pair of Proposition~\ref{grp:prop:3.7D}(5) at $p=5$ and $N=7$ the wild
exponents are $21$ for $\Phi_1$, with $e_1,\dots,e_5=0,1,1,1,1$ for the ring of
\eqref{grp:eq:3.4} with $Q=25$, and $22$ for $\Phi_2$, with
$e_1,\dots,e_5=0,1,1,0,0$ for the usual ring with $\kappa=1$. The terms are
$6,5,5,3,2,0$ and $6,5,5,3,2,1$.

\begin{proposition}\label{grp:prop:5.5}
In the situation of Theorem~\ref{grp:thm:5.3}, length one is trivial and
length two has group $\Fp\rtimes T_g$. The wild part of $G^\geo_N$ is a Sylow
$p$-subgroup of the symmetric group on $\Sol_N$ exactly for $N\le2$, and for
$N=3$ when $p=3$. For every $\Phi$ satisfying the hypotheses of
Theorem~\ref{gen:thm:B}, the derived lengths of the finite images of $\Gamma$
are unbounded.
\end{proposition}

\begin{proof}
Write $W_N$ for the wild exponent of Theorem~\ref{grp:thm:5.3}. Then $W_1=0$,
$W_2=1$, and $W_3=2+1+1=4$ since $e_1=0$. This equals $(p^2-1)/(p-1)=p+1$ if
and only if $p=3$. In general
$W_N\le(N-1)+(N-2)+\sum_{j=2}^{N-1}(N-j)$, so $W_{N+1}-W_N\le N+1$, while the
Sylow exponent grows by $p^{N-1}\ge N+1$. Since $W_3=4<p+1$ for $p\ge5$ and
$W_4\le8<13$ for $p=3$, the wild order is strictly smaller than the Sylow
order from $N=3$ for $p\ge5$ and from $N=4$ for $p=3$, even for the ambient
group $\cA^+\cap\cA(C)$.

If a closed subgroup of $\Nott(\Zp)$ has nonzero graded pieces at all weights
$\ge a$, its derived group has nonzero graded pieces at all weights
$j\ge2a+1$, by bracketing the weights $a$ and $j-a$: the leading coefficient
$\pm(j-2a)xy$ of Section~\ref{grp:sec:3.2} is nonzero in $\Zp$. By
Proposition~\ref{grp:prop:lie} every $\gr_j\Gamma$ is nonzero, so every
derived subgroup of $\Gamma$ is nontrivial. As $\Gamma$ acts faithfully on the
inverse limit of the finite balls, the derived lengths of its finite images
are unbounded.
\end{proof}

By Proposition~\ref{grp:prop:3.7A} the Frattini quotient of $P_\kappa$ has a
basis dual to $\chi_1$, $\chi_{n^3}$ (for $p\ge5$) and the $\chi_{\mathsf n^m}$.
By the triangularity of Lemma~\ref{grp:lem:3.5}(2), the form $\chi_{\mathsf
n^m}$ first sees the weight $pm-1$. So minimal topological generators of
$P_\kappa$ can be chosen in the weights $1$, $2$ and $pm-1$,
$1\le m\le p^{\kappa'-1}$ (for $p=3$: $1$ and $3m-1$).

\subsection{The groups of the branches}\label{grp:sec:5.4}

Fix a departure $\ell$ and a branch $z_0$ with $v_p(z_0)=\ell$ in a normalized
chart at $g_*$. By Theorem~\ref{gen:thm:B} and Proposition~\ref{grp:prop:2},
the $\Gamma$-orbit of $z_0$ is the ball $z_0+p^{2\ell}\Zp$, with labels
$n_0+\Zp$. It is the set of embeddings of the branch. So the Galois group of
the normal closure of $M_r/K$ is the image of $\Gamma$ on this ball modulo
$p^{2\ell+r}$, and over $F$ it is the image of $\Gamma\rtimes\mu_d$ on the $d$
balls $sz_0+p^{2\ell}\Zp$, of order $d$ times the order of the image of
$\Gamma$ on their union.

Let $C$ be the usual ring, the ring $C^1$ in the situation of
Proposition~\ref{grp:prop:3.7D}(3), or the ring of \eqref{grp:eq:3.4}. Apply
Corollary~\ref{grp:cor:5.2} with $\mathcal E$ the ball, or the $d$ balls, in the
label coordinate $\nu=n=1/z$, with $N=r$, $\cC=X=\{F(1/n):F\in C\}$,
$X'=\{F(1/n):F\in C_0\}$, $X''=\{F(1/n):F\in C_{00}\}$, and
$\cG=P(C)=B^-_1U^+_0$ (Lemma~\ref{grp:lem:5.1}(d)). Here $B^-_1$ acts by
$n\mapsto\gamma+an=n+\gamma+n(a-1)$ and $U^+_0$ by $n\mapsto n/(1+n\beta)$. The
hypotheses of Lemma~\ref{grp:lem:5.2} hold: since $z\in p^\ell\Zp$,
$C_0\subseteq p\Int$ on the ball, $n\beta=\beta(z)/z\in p\Int$,
$n^2\beta=\beta(z)/z^2\in\Int$, and $C_{00}C\subseteq C_0$. So the image of
$P(C)$ has the order of
$X+nX'+n^2X''=\{\gamma(z)+a(z)/z+\beta(z)/z^2\}$ modulo $p^r$. In this module
the coefficient of $z^k$ ranges over
$p^{\min(\epsilon_k,\epsilon_{k+1},\epsilon_{k+2})}\Zp=p^{e_{k+1}}\Zp$. In the
label coordinate, it is the set
\[
 \mathfrak L=\Big\{\,n\mapsto\sum_{k\ge0}t_kn^{-k}\ :\ t_k\in p^{e_{k+1}}\Zp\Big\},
\]
the set of first-order displacements of $P(C)$. So, if $\Gamma=P(C)$,
\begin{equation}\label{grp:eq:5.3}
\begin{gathered}
 |G_K(M_r)|=\big[\mathfrak L+p^r\Int:p^r\Int\big]\ \text{on the ball},\\
 |G_F(M_r)|=d\cdot\big[\mathfrak L+p^r\Int:p^r\Int\big]\ \text{on the $d$ balls},
\end{gathered}
\end{equation}
where $G_K(M_r)$ and $G_F(M_r)$ are the Galois groups of the normal closures of
$M_r$ over $K$ and over $F$. Without this hypothesis these are upper bounds.

\emph{Elementary divisors.} On the ball write $z=z_0Y$ with
$Y=(1+z_0x)^{-1}$, where $n=n_0+x$. Then $Y$ ranges over
$1+p^\ell\Zp=\gamma^{\Zp}$ with $\gamma=1+p^\ell$. Write $Y=\gamma^\xi$, which
identifies the ball with $\Zp$. So $\mathfrak L$ on the ball is the closed span
of the functions $p^{E_k}\gamma^{k\xi}$ times units, with $E_k=k\ell+e_{k+1}$,
$k\ge0$. Over $F$, the functions on the $d$ balls decompose into the
eigenspaces of $\mu_d$, for the characters $s\mapsto s^c$, $c\in\Z/d$, since
$p\nmid d$. The eigenspace $c$ of $\mathfrak L$ is spanned by the
$p^{e_{k+1}}z^k$ with $k=c+dj$. On the ball $s=1$ factor out the unit $Y^c$ and
write $Y^d=\gamma^\xi$. This gives the span of $p^{E^{(c)}_j}\gamma^{j\xi}$
with $E^{(c)}_j=(c+dj)\ell+e_{c+dj+1}$, $j\ge0$.

\begin{lemma}[Weighted orderings]\label{grp:lem:5.4}
Let $\ell\ge1$, $\gamma=1+p^\ell$, and $E:\Z_{\ge0}\to\Z_{\ge0}$ with
$E_k\to\infty$. Choose $k'_0,k'_1,\dots$ successively so that
$k'_i\notin\{k'_t:t<i\}$ minimizes $E_k+\sum_{t<i}v_p(k-k'_t)$, and let
$\mathsf w_i$ be this minimum. Then $\mathsf w_0\le\mathsf w_1\le\cdots$, and the
closed $\Zp$-span $\mathfrak L_E$ of the functions $p^{E_k}\gamma^{k\xi}$,
$k\ge0$, in $\Int=C(\Zp,\Zp)$ is $\widehat\bigoplus_ip^{i\ell+\mathsf w_i}\Zp\,b_i$
for a suitable orthonormal basis $(b_i)$ of $\Int$. So the numbers
$\mathsf w_i$ do not depend on the choices, and
$\log_p[\mathfrak L_E+p^r\Int:p^r\Int]=\sum_i\max(0,r-i\ell-\mathsf w_i)$.
\end{lemma}

\begin{proof}
$\mathsf w_{i+1}\ge\mathsf w_i$, as the minimum of a larger function over a
smaller set. Put $\gamma^k-1=p^\ell t_k$. Then $t_k\in\Zp$ and
$v_p(t_k-t_{k'})=v_p(k-k')$, since $\gamma^k-\gamma^{k'}=\gamma^{k'}(\gamma^{k-k'}-1)$.
In the Mahler basis,
$p^{E_k}\gamma^{k\xi}=\sum_ip^{E_k+i\ell}t_k^i\binom\xi i$, so the matrix of
$\mathfrak L_E$ is $\mathsf A_{k,i}=p^{E_k}t_k^ip^{i\ell}$. Let
$Q_i(T)=\prod_{t<i}(T-t_{k'_t})=\sum_{j\le i}u_{ji}T^j$, with $u_{ji}\in\Zp$
and $u_{ii}=1$. The matrix $\mathsf U=\big(u_{ji}p^{(i-j)\ell}\big)_{j\le i}$ is
integral and upper unitriangular, and so is $\mathsf U^{-1}$, with
$(\mathsf U^{-1})_{ij}\in p^{(j-i)\ell}\Zp$. So
$b_i'=\sum_{j\ge i}(\mathsf U^{-1})_{ij}\binom\xi j$ converges, and $(b_i')$ is
again an orthonormal basis of $\Int$. In it the matrix is
$\mathsf A'=\mathsf A\mathsf U$ with $\mathsf A'_{k,i}=p^{E_k+i\ell}Q_i(t_k)$. By
the choice of the $k'_i$,
$v_p(\mathsf A'_{k,i})=i\ell+E_k+\sum_{t<i}v_p(k-k'_t)\ge i\ell+\mathsf w_i$ for
$k\notin\{k'_t:t<i\}$, with equality for $k=k'_i$, and $\mathsf A'_{k'_t,i}=0$
for $t<i$. So $\mathsf A'=\mathsf B\cdot\mathrm{diag}(p^{i\ell+\mathsf w_i})$ with
$\mathsf B$ integral, and the rows $k'_0,k'_1,\dots$ of $\mathsf B$ form a lower
triangular matrix with unit diagonal. Hence the span of the rows of $\mathsf B$
is dense in $\Int$, since modulo $p^r$ only the columns with $i\ell<r$ matter,
and $\mathfrak L_E=\widehat\bigoplus p^{i\ell+\mathsf w_i}\Zp b_i'$. The
exponents $i\ell+\mathsf w_i$ increase strictly, so they are determined by
$\mathfrak L_E$.
\end{proof}

For $E=0$ and $\ell=0$ this is the description of integer-valued polynomials
by $p$-orderings due to Bhargava \cite{Bhargava1997,Bhargava2009}. The
independence of the greedy values from the choices in the weighted case is
also proved by Grinberg and Petrov \cite[Corollary~5.1]{GrinbergPetrov2021}.

\begin{theorem}[Branch orders]\label{grp:thm:5.4}
Suppose $\Gamma=P(C)$ for one of the rings above, which includes the case
\textup{(I)}, the case of Proposition~\ref{grp:prop:3.7D}(3) with the ring
$C^1$, and the case of \eqref{grp:eq:3.4} with \eqref{grp:eq:3.6}. Let
$\mathsf w_i$ and $\mathsf w^{(c)}_i$ be the numbers of Lemma~\ref{grp:lem:5.4}
for the weights $E_k=k\ell+e_{k+1}$ and $E^{(c)}_j=(c+dj)\ell+e_{c+dj+1}$. Then
\begin{equation}\label{grp:eq:5.4}
\begin{gathered}
 \log_p|G_K(M_r)|=\sum_{i\ge0}\max(0,r-i\ell-\mathsf w_i),\\
 \log_p\frac{|G_F(M_r)|}d=\sum_{c=0}^{d-1}\sum_{i\ge0}\max(0,r-i\ell-\mathsf w^{(c)}_i).
\end{gathered}
\end{equation}
If $\sup_je_j\le\ell$, in particular if $\kappa\le\ell$, then $k'_i=i$,
$\mathsf w_i=i\ell+e_{i+1}+v_p(i!)$ and
$\mathsf w^{(c)}_i=(c+di)\ell+e_{c+di+1}+v_p(i!)$, so
\begin{gather*}
 \log_p|G_K(M_r)|=\sum_{a\ge0}\max\big(0,\,r-2\ell a-v_p(a!)-e_{a+1}\big),\\
 \log_p\frac{|G_F(M_r)|}d=\sum_{c=0}^{d-1}\sum_{a\ge0}\max\big(0,\,r-\ell(c+(d+1)a)-v_p(a!)-e_{c+da+1}\big).
\end{gather*}
\end{theorem}

\begin{proof}
By Section~\ref{grp:sec:3.8} the group over $F$ is $\Gamma\rtimes\mu_d$, so the
index formula \eqref{grp:eq:5.3} applies, and Lemma~\ref{grp:lem:5.4} computes
the indices on each eigenspace. If $\sup_je_j\le\ell$, then for $k>i$
\[
 E_k+\sum_{t<i}v_p(k-t)=k\ell+e_{k+1}+v_p\Big(\binom kii!\Big)\ge i\ell+\ell+v_p(i!)\ge i\ell+e_{i+1}+v_p(i!),
\]
the value at $k=i$. So $k'_i=i$ is a valid choice. The same argument applies
with $(c+dk)\ell\ge(c+di)\ell+\ell$. For the usual ring $e_j\le\kappa$, so
$\kappa\le\ell$ suffices.
\end{proof}

For $\kappa>\ell$ the diagonal formulas can fail. For $p=5$, $\kappa=2$ and
$\ell=1$, the diagonal exponents at $a=22,23$ are $50,50$, with $e_{23}=2$ and
$e_{24}=0$. In Lemma~\ref{grp:lem:5.4} the index $k=23$, with $e_{24}=0$, is
chosen at step $22$ before $k=22$, and the elementary divisors there are
$49,51$. So the order at $r=50$ exceeds the diagonal count by a factor $p$.
For the pair of Proposition~\ref{grp:prop:3.7D}(5) at $\ell=1$ and $r=7$ the
exponents of \eqref{grp:eq:5.4} are $13$ for $\Phi_1$ and $14$ for $\Phi_2$.

\begin{remark}\label{grp:rem:5.4}
Without the hypothesis $\Gamma=P(C)$ the orders $|G_K(M_r)|$ and $|G_F(M_r)|$
are still determined by finitely many scalar residues and computable by a
finite procedure, by the difference quotients of the label action on the
ball. We do not use this.
\end{remark}

\emph{Consistency with Theorem~\ref{gen:thm:C}.} Assume (I). On the ball write
$Y=1+p^\ell x''$ with $x''\in\Zp$. The rows $k\ge1$ are congruent to
$p^{e_{k+1}+k\ell}$ times constants plus $kp^{e_{k+1}+(k+1)\ell}x''$ modulo
$p^{e_{k+1}+(k+2)\ell}$, and $e_{k+1}+(k+1)\ell+v_p(k)\ge2\ell+\kappa$ with
equality for $k=1$, since $e_2=\kappa$. The quadratic terms have exponent at
least $4\ell+\kappa$. So the image is cyclic of order $p^r$ exactly for
$r\le2\ell+\kappa$, and it has order $p^{r+1}$ at $r=2\ell+\kappa+1$, as in
Theorem~\ref{gen:thm:C}(1) with $h=2\ell+\kappa$. Over $F$ the eigenspace $c=1$
starts at exponent $\ell+e_2=\ell+\kappa$, as in Theorem~\ref{gen:thm:C}(2)
with $m=\ell+\kappa$.

\emph{The dependent tie of Proposition~\ref{grp:prop:3.7D}(4).} Here
$\Gamma=M_2$ is a proper subgroup of $P_1$, and the ball matters even at fixed
departure.

\begin{proposition}\label{grp:prop:5.5tie}
Let $p=5$ and $\Phi=[4]T^{49}+T^{110}+T^{174}$, with $\zeta=1$ in
Proposition~\ref{grp:prop:3.7D}(4). Let $u_0=z_0/5^\ell\bmod5$ and let $P(r)$
be the first sum of \eqref{grp:eq:5.4} with $p=5$ and $\kappa=1$. Here $d=1$.
The exponent of $|G_K(M_r)|=|G_F(M_r)|$ is
\begin{equation}\label{grp:eq:5.5}
 P(r)-[r>2\ell+1]-
 \begin{cases}
 [r>4\ell+1]&\ell\ge2,\\
 [r>6]+[r=6][u_0=3]&\ell=1.
 \end{cases}
\end{equation}
\end{proposition}

\begin{proof}
Let $J$ be the pointwise stabilizer of the ball modulo $5^{2\ell+r}$ in $P_1$.
For the inclusions $M_2\subset M\subset P_1$, each of index $5$, each index
survives on the ball if and only if the corresponding character vanishes on
the intersection of the larger group with $J$. Write
$f(z)=1/h(z)-1/z=\sum C_iz^i$, so that $C_0=-b_1$, $C_1=-\Schw(0)$ and
$C_2=-\Schw_1/4$, with $5\mid C_1,C_2$. Membership in $J$ means
$f(z_0+5^{2\ell}x)\equiv0\bmod5^r$ for all $x$. Modulo the precisions used below
the Taylor terms of degree at least $4$ vanish: we need at most $4\ell+2$ for
$\ell\ge2$, and $7$ for $\ell=1$. The remaining Taylor coefficients must vanish
separately, by interpolation. By Lemma~\ref{grp:lem:3.3} we may prescribe
$C_0,C_1,C_2,C_3$ freely subject to the stated divisibilities, and adjust
$C_0$ last by a translation of the label.

On $J$, $5\mid C_0$. So the first character detects $C_1/5$. It is free
through $r=2\ell+1$ and forced to vanish modulo $5$ afterwards by the linear
Taylor term. On $J\cap M$, when $r\ge2$, $25\mid C_0$, and the second character
detects $C_1/25+8C_2/5\bmod5$. This is free through $r=2\ell+2$, by varying
$C_1$ in $25\Z_5$, which also gives nonvanishing at smaller $r$ by nesting. For
$\ell\ge2$ and larger $r$ the linear term forces $125\mid C_1$. Until
$r=4\ell+1$ we may set $C_2=5$ and choose $C_1$ to cancel the linear term.
Indeed, for fixed higher elementary factors, the derivative as a function of
$C_1$ is $C_1$ plus an integral convergent series whose nonconstant
coefficients are divisible by $5$, so the cancellation lifts one digit at a
time. At $r=4\ell+2$ the quadratic term forces $25\mid C_2$.

For $\ell=1$, at $r=5$ the linear term gives
$C_1/25\equiv-2u_0C_2/5-3u_0^2C_3\bmod5$, which still leaves the second
character free. At $r=6$ also $C_2/5\equiv-3u_0C_3\bmod5$, and the character
becomes $3u_0(u_0-8)C_3$. Every $C_3\bmod5$ occurs here, by choosing $C_2$
accordingly, lifting the linear cancellation in $C_1$ and then adjusting
$C_0$. At $r=7$ the cubic term forces $5\mid C_3$. This proves
\eqref{grp:eq:5.5}.
\end{proof}
\section{The upper ramification filtration at zero}\label{sec:filtration}

This section determines the upper ramification filtration of the Galois
group of the branches at $y=0$. The group acts on the labels of the branches
through the Nottingham group $\Nott(\Zp)$
(Section~\ref{grp:sec:1} and Theorem~\ref{grp:thm:main}). Its filtration
is therefore described weight by weight, on the quotients of $\Nott(\Zp)$
by the subgroups $\Nott_{(k)}$, and digit by digit inside each weight.

The results fall into three ranges. For every weight the filtration is
determined by finitely many slopes, it lies between two explicit congruence
subgroups, and beyond an explicit cutoff it obeys an exact depth-scaling law
(Theorem~\ref{fil:thm:A}(a)--(d)). Through weight $p$ the upper groups are
given by a column formula on finitely many Witt residues of the datum
(Theorem~\ref{fil:thm:A}(e)). Below weight $p$ there are closed forms: in
terms of Newton data of the Schwarzian series under a nondegeneracy
condition (Theorem~\ref{fil:thm:A.4}), for monomials at every depth
(Theorem~\ref{fil:thm:C.1}), and at the first exceptional weight
(Theorem~\ref{fil:thm:C.2}). Problem~\ref{open:prob:filtration} lists the cases
without a closed form. At $y=0$ each of them is determined by a finite
computation, through weight $p$ by the column formula. The first layer is treated up to weight $p+1$
by a differential argument, at $y=0$ and at critical places together
(Theorem~\ref{fil:thm:B}). Theorem~\ref{fil:thm:E} applies the column
formula to composites of branches and to normal closures.

Two tools are used. Through weight $p$ the relevant quotients of
$\Nott(\Zp)$ have nilpotent class at most $p-1$, which is less than $p$, and
Abrashkin's nilpotent Artin--Schreier theory
\cite{Abrashkin2014,Abrashkin2015} describes the filtration once the datum is
put in special form. Below weight $p$ this needs no further input. At weight
$p$ the time-one flow has the denominator $p!$, and the new input is that the
exponential and the Campbell--Hausdorff law are still integral on the
weight-$p$ lattice (Lemma~\ref{fil:lem:wp}). The column formula is the
specialization of that theory to the datum of the Lang trivialization. For all weights
the argument is a direct comparison: the residue field of the base is
enlarged by an indeterminate $T$, the uniformizer is perturbed to
$u(1+Tu^r)$, and the Galois action on the perturbed chart is read off from
Herbrand's function (Lemma~\ref{fil:lem:2.5A}).

Throughout the section $p$ is odd and the hypotheses of
Theorems~\ref{gen:thm:A} and~\ref{gen:thm:B} hold. Two letters change
meaning locally, because both meanings would otherwise meet in the same
proofs. The letter $t$ denotes the Teichm\"uller parameter of a Cohen ring,
defined below, and the least exponent of $\Phi$ enters only through the
number $\tau$. The numbers of~\eqref{fil:eq:0.2} are written $\xi_K(\psi)$,
since $e_W$ denotes the exponents of the local group
(Section~\ref{grp:sec:3.3}).

\subsection{Setting and invariants}\label{fil:sec:0}

\subsubsection*{The Lang trivialization}
We use the notation of Section~\ref{grp:sec:1}: the parameter $L$, the
series $\psi$, the variable $R=L/u$, and the cocycle
\[
 G(R)=R-\sum_{j\ge1}f_jL^jR^{1-j}=\frac{L}{\psi(L/R)},\qquad
 \frac{X}{\psi(X)}=1-\sum_{j\ge1}f_jX^j .
\]
These $f_j$ agree with those of Theorem~\ref{gen:thm:C} for $j=1,2$. Let
$\Lambda=R+h_0+h_1R^{-1}+\cdots$ be a Lang trivialization,
$\Lambda^{\sigma^{-1}}\circ G=\Lambda$ (Lemma~\ref{grp:lem:1.1}). Put
$H_k=\sigma^{-1}h_k$ and $\Lambda'=\Lambda^{\sigma^{-1}}=R+\sum_kH_kR^{-k}$.
Then $\sigma\Lambda'=\Lambda'\circ G$, that is,
\begin{equation}\label{fil:eq:0.1}
\begin{gathered}
 \sigma H_k-H_k=\Sigma_k,\\
 \Sigma_k=-f_{k+1}L^{k+1}+\sum_{1\le i<k}q_{k,i}\,H_i\,L^{k-i},\\
 q_{k,i}=[w^{k-i}]\Bigl(1-\sum_jf_jw^j\Bigr)^{-i}.
\end{gathered}
\end{equation}
The coordinate $H_{K-1}$ has \emph{weight} $K$. It is, up to sign and lower
terms, the coefficient of $z^{K+1}$ of the element of $\Nott$ in the chart
$z=1/n$. Its Witt digit of index $a$ has \emph{depth} $a$.

\subsubsection*{The numbers $\xi_K$}
For a power series $\psi(w)=w+\gamma_2w^2+\cdots$ define
$\xi_K=\xi_K(\psi)$ by
\begin{equation}\label{fil:eq:0.2}
 \sum_{K\ge1}\xi_K\,X^{K+1}=w\psi'(w)-\psi(w),\qquad X=\psi(w).
\end{equation}
Equivalently $\sum_K\xi_KX^{K+1}\partial_X=\psi_*(w\partial_w)-X\partial_X$.
This is the logarithmic derivative, in the scaling parameter $L$, of the
cocycle $G=\delta_L^{-1}\psi\delta_L$, where $\delta_L$ is multiplication by
$L$. One has $\xi_1=f_1$, $\xi_2=2f_2$ and $\xi_3=3f_3-2f_1f_2$. For
$\tau\in\Zp^\times$ put $\psi_\tau(w)=((1+w)^\tau-1)/\tau$ and
$\theta=1-1/\tau\in\Zp$. Then
\begin{equation}\label{fil:eq:0.3}
 \sum_K\xi_K(\psi_\tau)X^{K+1}=1+(\tau-1)X-(1+\tau X)^{\theta},\qquad
 \xi_K(\psi_\tau)=-\binom{\theta}{K+1}\tau^{K+1}.
\end{equation}
Write $\theta=\sum_i\theta_ip^i$ with digits $\theta_i\in\{0,\dots,p-1\}$.
By Lucas' theorem $\bar\xi_K\ne0$ in $\Fp$ if and only if
$\binom{\theta_i}{j_i}\ne0$ for all base-$p$ digits $j_i$ of $K+1$. So for
$1\le K\le p-2$ one has $\bar\xi_K\ne0$ if and only if $K<\theta_0$, and
$\bar\xi_{p-1}\ne0$ if and only if $\theta_1\ne0$. If
$\binom{\theta}{j}\not\equiv0$ for all $j$, then every digit of $\theta$ is
$p-1$, so $\theta=-1$ and $\tau=\tfrac12$. Hence for every integer
$\tau\ge2$ infinitely many $\bar\xi_K(\psi_\tau)$ vanish.

\subsubsection*{The Lie algebra below weight $p$}
Let $\mathcal J=\Nott(\Zp)/\Nott_{(p)}$ be the group of jets
$z\mapsto z+\sum_{W=1}^{p-1}b_Wz^{W+1}$ modulo $z^{p+1}$ under composition.
Let $\cL=\bigoplus_{W=1}^{p-1}\Zp\ell_W$, $\ell_W=z^{W+1}\partial_z$, with
the bracket of the group $\mathcal J$:
$[\ell_i,\ell_j]=(i-j)\ell_{i+j}$, read as $0$ if $i+j\ge p$. The algebra
$\cL$ is graded by the weight, so brackets of $p$ or more elements vanish.
Its nilpotent class is $p-2$. The time-one flow
$\exp(v)(z)=\sum_{n\le p-1}v^n(z)/n!$ is a polynomial bijection
$\cL\to\mathcal J$, since the denominators are prime to $p$. It identifies
$\mathcal J$ with the Campbell--Hausdorff group $G(\cL)$, and $\AdW(g)$ is
the pushforward $g_*$ of vector fields. The $p^M$-th powers in $\mathcal J$
form $\exp(p^M\cL)$. So $\mathcal J(\Z/p^M):=\mathcal J/\exp(p^M\cL)
=G(\cL/p^M)$ has exponent $p^M$. It is the quotient of $\Nott(\Zp)$ by the
weight-$p$ part and the $p^M$-th powers, that is, the largest quotient of
class less than $p$ and exponent $p^M$ seen on the weights below $p$. Put
$\cL_{\ge W}=\bigoplus_{W'\ge W}\Zp\ell_{W'}$.

Let $\kappa\ge0$, $\kappa'=\kappa+v_p(6)$, and let $e_W$ be the exponents of
the local group: $e_1=0$ and
$e_W=\max\bigl(0,\kappa'-v_p((W-1)W(W+1))\bigr)$ for $W\ge2$. For
$W\le p-1$ one has $e_W=\kappa$ for $2\le W\le p-2$, $e_{p-1}=\max(0,\kappa-1)$
if $p\ge5$, and $e_2=\kappa$ if $p=3$. Put
\[
 \mathfrak p_\kappa=\bigoplus_{W=1}^{p-1}p^{e_W}\Zp\,\ell_W\subseteq\cL,\qquad
 g_W=p^{e_W}\ell_W,\qquad
 \mathfrak p_{\kappa,\ge W}=\bigoplus_{W'\ge W}\Zp g_{W'} .
\]
So $\mathfrak p_0=\cL$. The module $\mathfrak p_\kappa$ is the set of vector
fields $v\partial_z$ modulo $z^{p+1}$ with $\frac16v'''\equiv0\bmod p^\kappa$.
It is a Lie subalgebra because
$([v,w])'''=vw''''-v''''w+2(v'w'''-v'''w')$. Being graded by the weight, it
has class at most $p-2$ for every $\kappa$. For a $p$-torsion-free ring $A$
let $H(A)$ be the group of Section~\ref{grp:sec:3.3}.

\begin{lemma}\label{fil:lem:0.1}
The image of $H(A)$ in the jets modulo $z^{p+1}$ is
$\exp(\mathfrak p_\kappa\otimes A)$. In particular the image of
$P_\kappa=\Nott(\Zp)\cap\cA^\kappa$ in $\mathcal J$ is $\exp\mathfrak p_\kappa$,
with graded pieces $p^{e_W}\Zp$.
\end{lemma}

\begin{proof}
For $W\le p-1$ the element $\exp(c\ell_W)$ is the jet of
$f=z(1-Wcz^W)^{-1/W}$. Here $f^W=m\circ z^W$ with $m$ a M\"obius map. By
the cocycle rule
\begin{gather*}
 6\Schw(f)=\frac{1-W^2}{2}\Bigl(z^{-2}-(f'/f)^2\Bigr)
 =(W^2-1)\Bigl(\frac{\delta}{z}+\frac12\delta^2\Bigr),\\
 \delta=\frac{Wcz^{W-1}}{1-Wcz^W}.
\end{gather*}
For $c\in p^{e_W}A$ this is $\equiv0\bmod p^{\kappa'}$. So $\exp(cg_W)$ lies
in the image of $H(A)$. The image of $H(A)$ is a group with graded pieces
$p^{e_W}A$ (Section~\ref{grp:sec:3.3}). Hence it is the set of ordered
products $\prod_W\exp(c_Wg_W)$. This set is contained in the group
$\exp(\mathfrak p_\kappa\otimes A)$ by the Campbell--Hausdorff formula in
class less than $p$. The latter group has the same graded pieces, so the two
are equal.
\end{proof}

So $\mathcal J_\kappa(\Z/p^M):=\exp(\mathfrak p_\kappa)/\exp(p^M\mathfrak p_\kappa)
=G(\mathfrak p_\kappa/p^M\mathfrak p_\kappa)$ is a quotient of $P_\kappa$ of
class less than $p$ and exponent $p^M$. This is the quotient that carries the
filtration below weight $p$. For $\kappa=0$ it is $\mathcal J(\Z/p^M)$.

\begin{lemma}[label coordinates]\label{fil:lem:0.2}
For a jet $h\in\mathcal J$ write $1/h(z)-1/z=\sum_{k=0}^{p-2}c_k(h)z^k$. So
$h$ acts on $n=1/z$ by $n\mapsto n+\sum_kc_kn^{-k}$, and
$c_k=-b_{k+1}+(\text{a polynomial in the }b_j,\ j\le k)$. Let
$n_1,\dots,n_{p-1}\ge0$ be integers with $n_W$ nonincreasing for $W\ge2$,
such that $\Lambda=\bigoplus_Wp^{n_W}\Zp\ell_W$ is a Lie subring of $\cL$.
Then
\[
 \exp\Lambda=\{h:\ c_k(h)\in p^{n_{k+1}}\Zp,\ 0\le k\le p-2\}.
\]
\end{lemma}

\begin{proof}
Call the right side $B$. It is closed under composition. Indeed
$n\mapsto n+c(n)$ followed by $n\mapsto n+c'(n)$ has displacement
$c(n)+c'_0+\sum_{k\ge1}c'_kn^{-k}(1+c(n)/n)^{-k}$. The terms with $k\ge1$
contribute to the coefficients of $n^{-k-j}$, $j\ge0$, elements of
$p^{n_{k+1}}\Zp\subseteq p^{n_{k+j+1}}\Zp$. So $B$ is a closed subgroup with
graded pieces $p^{n_W}\Zp$. In the coordinate $n$ one has
$\ell_W=-n^{1-W}\partial_n$. The flow $\exp(s\ell_1)$ is the translation
$n\mapsto n-s$. For $W\ge2$ the flow $\exp(s\ell_W)$ is
$n\mapsto n(1-Wsn^{-W})^{1/W}=n-sn^{1-W}+\cdots$. Its coefficient of
$n^{1-jW}$ lies in $s^j\Z_{(p)}$, hence in
$p^{n_W}\Zp\subseteq p^{n_{jW}}\Zp$ for $s\in p^{n_W}\Zp$. So $B$ contains
every $\exp(p^{n_W}\Zp\ell_W)$. The closed group generated by these has the
graded pieces of $B$ and of the group $\exp\Lambda$, and it is contained in
both. Hence the three groups are equal.
\end{proof}

\subsubsection*{Level operators}
For $\tau\in\Zp^\times$, $K\ge1$ and $k\ge0$ define
$a(K,k)=a_\tau(K,k)\in\Zp$ by
\begin{equation}\label{fil:eq:0.5}
\begin{gathered}
 (\psi_\tau)_*\bigl(X^{K+1}\partial_X\bigr)
 =\sum_{k\ge0}a(K,k)\,Y^{K+k+1}\partial_Y,\\
 a(K,k)=[Y^{K+k+1}]\,(1+\tau Y)^{\theta}\bigl((1+\tau Y)^{1/\tau}-1\bigr)^{K+1}.
\end{gathered}
\end{equation}
So $a(K,0)=1$ and $a(K,1)=\frac12(1-K)(\tau-1)$. For a finite sequence
$\varkappa=(\varkappa_0,\varkappa_1,\dots,\varkappa_n)$ of integers with
$\varkappa_0\ge1$ and $\varkappa_j\ge0$ put $|\varkappa|=\sum_j\varkappa_j$,
$\valW(\varkappa)=\sum_j\varkappa_jp^{-j}$ and
\[
 c_\varkappa=\xi_{\varkappa_0}(\psi_\tau)\,a(\varkappa_0,\varkappa_1)\,
 a(\varkappa_0+\varkappa_1,\varkappa_2)\cdots
 a(\varkappa_0+\dots+\varkappa_{n-1},\varkappa_n)\in\Zp .
\]

\subsubsection*{The series $\Theta_N$}
Let $O_M=W_M(\Fpbar)((t))$ with $\sigma t=t^p$. In the situation (Z) below,
$t=[u_X]$ is the Teichm\"uller lift of a uniformizer $u_X$ of $K$ with
$u_X^d=X$. In the situation (C) below, $M=1$ and $O_1=K$. Put
$\partial=-t\,d/dt$. For $g\in G(\cL\otimes O_M)$ let
$\delta(g)=g^{-1}\partial g\in\cL\otimes O_M$ be the logarithmic
derivative. For a jet $g$ this is the vector field $(\partial g/g')\partial_z$.
For the datum $e'=G^{-1}$ and $N\ge1$ put
\begin{equation}\label{fil:eq:0.6}
\begin{gathered}
 \Theta_N=\AdW(f_N^{-1})\sum_{m=0}^{M-1}
 \AdW\bigl((\sigma^{m-1}e'\circ\cdots\circ e')^{-1}\bigr)\,p^m\sigma^m(\delta e'),\\
 f_N=\sigma^{-1}e'\circ\cdots\circ\sigma^{-N}e' .
\end{gathered}
\end{equation}
Equivalently
$\Theta_N=(\sigma^{-N}G)_*\cdots(\sigma^{-1}G)_*\sum_mG_*\cdots
(\sigma^{m-1}G)_*\,p^m\sigma^m\bigl(-(\partial G)\circ G^{-1}\bigr)$. This is
a series in $t^{-1/p^N}$ with coefficients
$\Theta_{N,\gamma}\in\cL\otimes W_M(\Fpbar)$. One has
$-(\partial G)\circ G^{-1}=-\sum_W\omega_W\ell_W$, with leading terms
$-\xi_W(\psi)L^W\,\partial L/L$ by~\eqref{fil:eq:0.2}.

\subsubsection*{The two local situations}
\begin{itemize}
\item[(Z)] The place $y=0$. Here $K=\Fpbar((u))$ with $u^d=y$,
$O=\Fpbar[[y]]$, $\tau=t$ is the least exponent of $\Phi$, $D=D(t)$, and
$x=L_0=CU_0$ has pole exactly $D$ in $K$ (Section~\ref{gen:sec:3.1}). The
$f_j$ lie in $W(O)$, and $\psi(0)=\psi_\tau$ by~\eqref{gen:eq:3.2}, since
$\gamma_k(0)=\binom{\tau}{k}/\tau$. Since $\tau\not\equiv0,1\bmod p$, one has
$\theta_0\in\{2,\dots,p-1\}$, so $\bar\xi_1\ne0$. Further
$\bar\xi_2=2f_2(0)=\frac{1-\tau^2}6$, so $\bar\xi_2(\psi_\tau)=0$ if and only
if $\varepsilon\ge1$. The integer $\kappa$, the series
$F_2=T^2\Schw(\tilde\Phi)=\sum_kF_{2,k}T^k$, the reduction
$\bar Q=F_2/p^\kappa\bmod p$, the numbers $k_0=\ord\bar Q$, $\varpi$ and
$k_i=\min\{k:\ v_p(F_{2,k})\le i\}$ for $\kappa\le i\le\varepsilon$
(so $k_\kappa=k_0\ge\dots\ge k_\varepsilon=0$), and the elements $a,w_j\in K$
are those of Section~\ref{gen:sec:0}. Thus $f_2\in p^\kappa W(O)$ exactly,
$\kappa\le\varepsilon$, and $w(x)=\sum_jw_jx^j$ is $\Schw(\psi_L)/p^\kappa
\bmod p$ (equation~\eqref{grp:eq:3.1}). The hypothesis on the image is:
\begin{itemize}
\item[(I$'$)] the elements $a$, $w_0$ and, if $\kappa\ge1$ and $p\ge5$,
$w_{p-3}$ are $\Fp$-linearly independent in $K/\wp K$.
\end{itemize}
\item[(C)] A critical place $y_0$ of multiplicity $\mu\le p-2$, for $\Phi$ such
that at every critical place $X(y_0)\ne0$ and $\mu\le p-2$
(Section~\ref{crit:sec:0}). Here $K=F(\lambda)$, $O=\Fpbar[[\pi]]$,
$\pi=y-y_0$, $\tau=\mu+1$, $D=d\rho=d+ph_0$ with the constants of
Section~\ref{crit:sec:0}, and $x=y_0L_0/\pi=y_0\lambda/(y\pi)$ has pole
exactly $D$ in $K$.
\end{itemize}
In both cases $p\nmid D$. Valuations and jumps are measured in $K$-units. For
$F$-units divide the positive jumps by $d$ and add the tame jump $0$. Write
$\Gamma_K=\Gal(\bar K/K)$.

\begin{lemma}\label{fil:lem:Iprime}
In case \textup{(Z)}, \textup{(I$'$)} holds if and only if the image of
$\Gamma_K$ in $\mathcal J$ is $\exp\mathfrak p_\kappa$. Criterion
\textup{(I)} implies \textup{(I$'$)}, and so do \textup{(H0)},
\textup{(H$^*$)} and every case $\kappa=\varepsilon\ge1$. If
$\kappa=\varepsilon\ge1$, then $v_p(\xi_W(\psi_\tau))=e_W$ for
$1\le W\le p-1$.
\end{lemma}

\begin{proof}
The image is a closed subgroup of the pro-$p$ group $\exp\mathfrak p_\kappa$
(Section~\ref{fil:sec:datum}), which is a quotient of $P_\kappa$
(Lemma~\ref{fil:lem:0.1}). So it is everything if and only if no nonzero
homomorphism $\exp\mathfrak p_\kappa\to\Fp$ vanishes on it. By
Proposition~\ref{grp:prop:3.7A} the homomorphisms of $P_\kappa$ to $\Fp$ are
the combinations of $\chi_1$, $\chi_{n^3}$ (for $p\ge5$) and the
$\chi_{\mathsf n^m}=\lambda_{\mathsf n^m}\circ s$. On
$P_\kappa\cap\Nott_{(p)}$ the map $s$ takes all values in
$z^{p-2}\mathcal Q_N$ (Section~\ref{grp:sec:3.5}). There $\lambda_{n^3}(f)=f_0$
and $\lambda_{\mathsf n}(f)=f_{p-3}$ vanish. A combination
$\sum_m\beta_m\lambda_{\mathsf n^m}$, whose top index $pm-3$ carries the
coefficient $\beta_m$, vanishes there only if $\beta_m=0$ for $m\ge2$. So the
homomorphisms of $\exp\mathfrak p_\kappa$ are spanned by $\chi_1$,
$\chi_{n^3}$, $\chi_{\mathsf n}$. Their classes are $a$, $w_0$ and
$c_1=w_{p-3}$ (Lemma~\ref{grp:lem:3.6A} and
Theorem~\ref{grp:thm:3.7B}(a)). For $p=3$ they are $\chi_1,\chi_{\mathsf n}$
with $a$ and $c_1=w_0$. For $\kappa=0$ they are $\chi_1$ and $\chi_{n^3}$,
respectively $\chi_{\mathsf n}$, with $a$ and $w_0$. This proves the
equivalence. Criterion (I) contains (I$'$). By
Proposition~\ref{grp:prop:3.7C}, (H0) and (H$^*$) imply (I), and (H$^*$)
contains every case $\kappa=\varepsilon\ge1$.

Let $\kappa=\varepsilon\ge1$. Then $\tau\equiv-1$, $v_p(\tau+1)=\kappa'$ and
$\theta-2=-(\tau+1)/\tau$. In
$\binom{\theta}{W+1}=\theta(\theta-1)\cdots(\theta-W)/(W+1)!$ the only
nonunit factor of the numerator is $\theta-2$, since
$\theta-i\equiv2-i$. The factorial $(W+1)!$ is a unit for $W\le p-2$ and has
valuation $1$ for $W=p-1$. For $p=3$ and $W=2$ this gives
$v_3\binom{\theta}{3}=\kappa'-1=\kappa$. In all cases
$v_p(\xi_W(\psi_\tau))=e_W$ by~\eqref{fil:eq:0.3}.
\end{proof}

\subsubsection*{Newton data and the numbers $u_{W,a}$ (case (Z))}
Put
\[
 b_i=\begin{cases}0&\kappa=0,\\ d\,k_{\kappa+i}&\kappa\ge1,\ 0\le i\le\varepsilon-\kappa,\\
 0&\kappa\ge1,\ i\ge\varepsilon-\kappa,\end{cases}
\]
so $b_0\ge b_1\ge\cdots\ge0$ and $b_0=dk_0$ when $\kappa\ge1$. Put
\[
 u_{1,a}=Dp^a,\qquad u_{W,a}=\max_{0\le i\le a}p^{a-i}(WD-b_i)\quad(2\le W\le p-1),
\]
\[
 a_W(v)=\#\{a\ge0:\ u_{W,a}<v\}\quad(v>0),\qquad
 n_W=\#\{i:\ b_i>WD\}\ (W\ge2),\qquad n_1=0 .
\]
The $b_i$ are not capped. So $u_{W,a}\le0$ is possible, exactly for
$a<\#\{i:\ b_i\ge WD\}$, and such $a$ are counted in $a_W(v)$ for every
$v>0$. The points $(i,b_i)$ are the Newton data of $F_2/p^\kappa$ in the
variable $t$. One has $u_{W,a+1}\ge pu_{W,a}$ when $u_{W,a}\ge0$. The number
$u_{W,a}$ is nondecreasing in $a$ and in $W\ge2$. For $a\ge\varepsilon-\kappa$
one has $u_{W,a}=p^{a-i}(WD-b_i)$ for a fixed $i=i(W)\le\varepsilon-\kappa$.
For a pair $(W,a)$ with $u_{W,a}>0$, an index $i$ at which the maximum
defining $u_{W,a}$ is attained is a \emph{vertex} of $(W,a)$. Then $i=0$ or
$b_{i-1}>b_i$, and $WD>b_i$. For an index $i$ put
$W_*(i)=\max(2,\lfloor b_i/D\rfloor+1)$. If $b_i\notin D\Z$ this is the least
$W\ge2$ with $WD>b_i$.

For $1\le W\le p-1$ and $\gamma>0$ let $c_{W,\gamma}\in\WFp$ be the
coefficient of $t^{-\gamma}g_W$ in $\delta(e_0)$, where $e_0$ is the special
form of the datum (Section~\ref{fil:sec:datum}). Put
\begin{gather*}
 V_{1,a}=p^a\sigma^a(c_{1,D}),\\
 V_{W,a}=\sum_{i\ \text{vertex of}\ (W,a)}p^{a-i}\sigma^{a-i}\bigl(c_{W,WD-b_i}\bigr)
 \quad(W\ge2).
\end{gather*}
Consider the condition
\begin{itemize}
\item[(E)] no $b_i$ is one of $2D,3D,\dots,(p-1)D$.
\end{itemize}
It holds automatically if $dk_0<2D$. Since $\gcd(d,D)=1$, an equality
$dk=WD$ forces $d\mid W$. By Section~\ref{fil:sec:A4} the element $V_{W,a}$
lies in $p^a\WFp$ and $c_{1,D}$ is a unit. Let $\kappa\ge1$ and assume (E).
Let $i$ be an index with $i=0$ or $b_{i-1}>b_i$, for instance a vertex, and
put $k=k_{\kappa+i}$ and $W_*=W_*(i)$. Then for $W\ge W_*$
\begin{equation}\label{fil:eq:0.10}
 c_{W,WD-b_i}\equiv\pm\,p^i\,\upsilon_W^{-1}\,\varpi_i\,c_*^{\,k}\,l^{\,W}d\cdot
 \begin{cases}(k-2)\binom{k+W-2}{W-2}&W>W_*,\\[2pt]
 (k-W)\binom{k+W-1}{W-2}&W=W_*,\end{cases}\pmod{p^{i+1}}.
\end{equation}
Here $\varpi_i=F_{2,k}/p^{\kappa+i}$ is a unit, $g_*=c_*t^d(1+O(t))$,
$L=l\,t^{-D}(1+O(t))$, and $\upsilon_W=\binom{W+1}{3}p^{e_W-\kappa}\in\Zp^\times$.
For $W_*=2$, that is $b_i<2D$, the two lines agree at $W=2$, and
$d(k-2)\binom{k+j}{j}$ is the number $\gamma_j(k)$ of
Lemma~\ref{grp:lem:3.6}(ii). For $b_i>2D$ the weights $2\le W<W_*$ have no
pole at this index, and the weight $W_*$ has a different coefficient. For
$\kappa=0$ one has $c_{W,WD}\equiv-D\,l^W\xi_W(\psi_\tau)\bmod p$.

A pair $(W,a)$ with $u_{W,a}>0$ is \emph{nondegenerate} if
$v_p(V_{W,a})=a$. So $(1,a)$ is always nondegenerate. For $\kappa=0$ the pair
$(W,a)$ is nondegenerate if and only if $\bar\xi_W(\psi_\tau)\ne0$. For
$\kappa\ge1$, under (E), a pair with a single vertex $i$ is nondegenerate if
and only if, with $c=k_{\kappa+i}\bmod p\in\{0,\dots,p-1\}$,
\begin{align*}
 W>W_*(i):&\quad c\in\{0,1\}\ \text{or}\ 3\le c\le p+1-W;\\
 W=W_*(i):&\quad c\ne W\ \text{and}\ (c\le p-W\ \text{or}\ c=p-1).
\end{align*}
This follows from~\eqref{fil:eq:0.10} and Lucas' theorem. For $W=W_*=2$
both lines read $c\ne2$. A vertex with $k=0$, that is $i=\varepsilon-\kappa$,
is nondegenerate. A weight $W\le p-1$ is \emph{exceptional} if some pair
$(W,a)$ with $u_{W,a}>0$ is degenerate. Let $M_0$ be the first exceptional
weight, with $M_0=\infty$ if no weight below $p$ is exceptional, and put
$M'=\min(M_0,p)$. For $\kappa=0$ the exceptional weights are the $W\le p-1$
with $\bar\xi_W(\psi_\tau)=0$. In case (C) a weight $W$ is called exceptional
if $\bar\xi_W(\psi_\tau)=0$, and $M_0$ is defined in the same way. The
conditions used in Theorem~\ref{fil:thm:A.4} are the following.
\begin{itemize}
\item[(N)] (E) holds if $\kappa\ge1$, and for every $\gamma>0$ the
reductions modulo $p$ of the numbers $p^{-a}V_{W,a}$, over the pairs $(W,a)$
with $W<M'$ and $u_{W,a}=\gamma$, are $\Fp$-linearly independent in $\Fpbar$.
\item[(N$_1$)] $\kappa\ge1$, $k_0\equiv0$ or $1\bmod p$,
$dk_0<2D(1-\frac1p)$ and $dk_0\ne D$.
\end{itemize}
If the positive $u_{W,a}$ with $W<M'$ are pairwise distinct, the second
condition of (N) is empty.

\begin{lemma}\label{fil:lem:N1}
Condition \textup{(N$_1$)} implies \textup{(N)} with $M'=p$ and
$u_{W,a}=p^a(WD-dk_0)$ for $W\ge2$. Every case $\kappa=\varepsilon\ge1$
satisfies \textup{(N$_1$)}, with $k_0=0$ and $u_{W,a}=WDp^a$. If $dk_0=D$,
then $d=1$, the pairs $(1,a)$ and $(2,a)$ are tied and there is no other tie,
and \textup{(N)} holds with $M'=p$ if and only if $\varpi\alpha\notin\Fp$,
where $\alpha$ is the leading coefficient of $L_0$.
\end{lemma}

\begin{proof}
Assume (N$_1$). Since $b_0<WD(1-\frac1p)$, for $i\ge1$ one has
$p^{a-i}(WD-b_i)\le p^{a-1}WD<p^a(WD-b_0)$. So $0$ is the only vertex. It is
nondegenerate by the criterion, since $c\in\{0,1\}$. From
$D(p-1)=d(p\tau-1)$ one gets $D\equiv d\bmod p$. So $WD-dk_0\equiv d(W-k_0)$
is prime to $p$ for $2\le W\le p-1$. Hence $p^au_{W,0}=p^{a'}u_{W',0}$
forces $a=a'$ and $W=W'$, or $\{W,W'\}=\{1,2\}$ and $dk_0=D$. Outside the
tie the positive $u_{W,a}$ are pairwise distinct, so (N) holds. If
$\kappa=\varepsilon$ then $k_0=0$ and all conditions hold.

If $dk_0=D$ then $d\mid D$ forces $d=1$, and $k_0=D\equiv1\bmod p$. The
other two conditions of (N$_1$) hold. The pairs $(1,a)$ and $(2,a)$ are tied
and there is no other tie. Modulo $p$, $c_{1,D}$ and $c_{2,D}$ are $\pm D$
times the coefficients of $u^{-D}$ in $a$ and in $w_0$
(Section~\ref{fil:sec:A4}). These coefficients are $-\alpha$ and
$\varpi\alpha^2$. Their ratio is $-\varpi\alpha$, so they are
$\Fp$-independent if and only if $\varpi\alpha\notin\Fp$.
\end{proof}

\subsubsection*{Chains}
Fix $k\ge1$. At depth $0$ put $K_j=K(H_{0,0},\dots,H_{j-1,0})$ for $j\le k$,
where $H_{i,0}$ is the zeroth Witt coordinate of $H_i$. In case (Z), at all
depths, order the pairs $(K',a)$ with $1\le K'\le k$ and $a\ge0$
lexicographically by $(a,K')$. Let $\tilde E_{(K',a)}$ be the field
generated over $K$ by the digits $H_{i-1,a'}$ with $(a',i)<(a,K')$. Each step
is Galois over $K$ and central of degree $1$ or $p$
(Section~\ref{fil:sec:chains}). The \emph{jump} $j_{K',a}$ of a nontrivial
step $\tilde E(H_{K'-1,a})/\tilde E$ is the largest $v$ such that
$\Gal(\tilde E(H_{K'-1,a})/K)^v$ contains
$\Gal(\tilde E(H_{K'-1,a})/\tilde E)$. Put $j_K=j_{K,0}$.

\Needspace{8\baselineskip}
\subsection{Statements}\label{fil:sec:statements}

\subsubsection*{All weights at zero}
Work in case (Z). Fix integers $w\ge1$ and $m\ge1$ and put $H=wD$. A
\emph{jet} is a tangent substitution $z+\sum_{j=1}^wc_jz^{j+1}$ modulo
$z^{w+2}$. The coefficient $c_j$ has \emph{weight} $j$, and products of jets
are compositions. Let $G_{w,m}$ be the group of jets with coefficients in
$\Z/p^m$, and for $j\ge0$ let $K_w(j)$ be the group of jets $h$ over $\Zp$
with $h-z\in p^j\Zp[z]/(z^{w+2})$.

By Section~\ref{fil:sec:datum}, $L$ and the coefficients $\gamma_k$ of
$\psi$ lie in the Cohen ring $\WFp((t))$, $t=[u_X]$. Put
$P=\psi_L=z+\sum_{j=2}^nL^{j-1}\gamma_jz^j$, where $n=\max S$. The Hasse
derivatives $D^{(j)}\tilde\Phi$ vanish for $j>n$, so $P$ is a polynomial of
degree $n$ in $z$, and its coefficient $L^{j-1}\gamma_j$ has pole at most
$(j-1)D$ in $t$. A \emph{chart} is a jet $Z$ over $W(K^{\rm sep})/p^m$ with
$Z=P\circ\sigma Z$. For $g\in\Gamma_K$ one has $g(Z)=Z\circ\rho(g)$ with
$\rho(g)\in G_{w,m}$. This defines a homomorphism $\rho$, and its image is the
image of $\Gamma_K$ in the jets of $\Nott(\Zp)$ through weight $w$ modulo
$p^m$ (Section~\ref{fil:sec:datum}). Another chart is $Z\circ h$ with $h$
constant, and it conjugates the image by $h$. Put
$\Gamma_{\le w,m}=\rho(\Gamma_K)$ and
$\Gamma^v_{\le w,m}=\rho(\Gamma_K^v)$, and let
$G_w(v)=\varprojlim_m\Gamma^v_{\le w,m}$, a group of jets over $\Zp$.

For a perfect field $\Omega'\supseteq\Fpbar$ let $\mathcal H(\Omega')$ be the
ring of formal sums $\sum_{q\in\Q}c_qt^q$ with $c_q\in W(\Omega')$ such that
for every $n$ the set $\{q:\ c_q\notin p^nW(\Omega')\}$ is well ordered, with
$\sigma(\sum c_qt^q)=\sum\sigma(c_q)t^{pq}$. Let $T$ be an indeterminate, let
$\Omega$ be an algebraic closure of $\Fpbar(T)$, and put
$\Omega_0=\Fpbar(T)^{\rm perf}$. For a rational slope $r>0$ let $P_r$ be the
result of the substitution $u\mapsto u(1+Tu^r)$ inside Teichm\"uller
brackets, that is, $t\mapsto t\,[1+Tu^r]$, in the coefficients of $P$. Its
coefficients lie in $\mathcal H(\Omega_0)$. Consider the twisted
factorization
\begin{equation}\label{fil:eq:A.i}
\begin{gathered}
 P_r=A_r\circ B_r^{\le0}\circ(\sigma A_r)^{-1},\\
 A_r-z\ \text{strictly positive in }t,\qquad
 B_r^{\le0}-z\ \text{nonpositive in }t,
\end{gathered}
\end{equation}
of jets through weight $w$ over $\mathcal H(\Omega_0)$. Here $\sigma$ acts on
$t$, on $T$ and on the coefficients. Let $B_r$ be the constant term of
$B_r^{\le0}$ in $t$, a jet over $W(\Omega_0)$.

Fix a place of $\Omega$ over $T=0$. At $T=0$ the factorization does not
depend on $r$ (Theorem~\ref{fil:thm:A}(a)). Let $C_0=B_0\circ\sigma C_0$ be
one solution over $\WFp$, where $B_0=B_r|_{T=0}$. For a slope $r$ choose
$C_r=B_r\circ\sigma C_r$ over $W(\Omega)$ with digits regular at the place
and specializing to $C_0$. The \emph{residual image} at $r$ is
\[
 J_r=\{C_r^{-1}\circ\varsigma(C_r):\ \varsigma\in\Gal(\Omega/\Omega_0)\}\subseteq G_{w,m}.
\]
It is trivial if $B_r$ does not involve $T$. A change of $C_r$ conjugates
$J_r$, so $J_r$ is well defined up to conjugation.

The cutoff constants are
\begin{gather*}
 A_w=\lceil\log_pw\rceil,\\
 C_w=wA_w+\sum_{i=2}^w\bigl(\varepsilon+v_p((i-2)!)\bigr),\\
 b_w=1+\max(1,C_w),\qquad V_w=Hp^{b_w}.
\end{gather*}
Here $\varepsilon=v_p\bigl(\frac{\tau^2-1}{12}\bigr)=v_p(\xi_2(\psi_\tau))$,
since $\xi_2(\psi_\tau)=\frac{1-\tau^2}6$ by~\eqref{fil:eq:0.3}. It is finite
because $\tau\ge2$ forces $\tau^2\ne1$.

The column formula through weight $p$ uses the following data. Let
$2\le w\le p$, with $g_W=p^{e_W}\ell_W$ for $W\le w$ and $e_p$ given by the
same formula as the other $e_W$. The lattice
$\mathfrak p^{(w)}=\bigoplus_{W=1}^w\Zp g_W$ of vector fields modulo
$z^{w+2}$ is a Lie ring of class at most $w-1<p$. Its exponential is
integral, and it is a bijection onto a group of jets
(Lemma~\ref{fil:lem:wp}). Let $I_w(v)\subseteq\mathfrak p^{(w)}$ be the
logarithm of $G_w(v)$ for $v>0$, and $I_w(0^+)$ the logarithm of the image
of the inertia group $\Gamma_K$. Let $e_0$ be the special form of the datum
with constant term zero, at full Witt precision
(Section~\ref{fil:sec:datum}), and write
\[
 \log e_0=\sum_{1\le a\le H,\ p\nmid a}D_{a0}\,t^{-a},\qquad
 D_{an}=\sigma^nD_{a0}\in\mathfrak p^{(w)}\otimes\WFp .
\]
For $\gamma\in\Z[1/p]$, $\gamma>0$, put
\begin{equation}\label{fil:eq:Fgamma}
 F_\gamma=\sum p^{n_1}a_1\,\eta(n_1,\dots,n_k)\,
 \bigl[\cdots\bigl[D_{a_1n_1},D_{a_2n_2}\bigr],\dots,D_{a_kn_k}\bigr],
\end{equation}
the sum over $1\le k\le w$, integers $a_i\in[1,H]$ prime to $p$, and integers
$n_1\ge0$, $n_1\ge n_2\ge\cdots\ge n_k$ with $\sum_ia_ip^{n_i}=\gamma$. Here
$\eta(n_1,\dots,n_k)=1/\prod(\text{sizes of the maximal blocks of equal }n_i)!$.
The sum is finite (Lemma~\ref{fil:lem:levels}). Let
$\beta_w=\min\{i:\ p^i>wH\}$, $c_w=(w+1)\beta_w$ and
$L_*=w(c_w+\beta_w+w^2+1)$. For $v>0$ put
$m_\gamma(v)=\min\{j\ge0:\ p^j\gamma\ge v\}$ and
\[
 \Gamma_w(v)=\{\gamma\in[1,H]\cap p^{-L_*}\Z:\ \gamma\ge v\ \text{or}\ \gamma>H/p\}.
\]
Put $\Gamma_w(0^+)=[1,H]\cap p^{-L_*}\Z$ and $m_\gamma(0^+)=0$. Write
$R=\WFp$.

\begin{theorem}[the filtration at zero]\label{fil:thm:A}
Assume case \textup{(Z)}.
\begin{enumerate}
\item[(a)] For every rational $r>0$ the factorization~\eqref{fil:eq:A.i}
exists and is unique. It commutes with every homomorphism of coefficient
rings that commutes with $\sigma$, for instance $T\mapsto0$, $T\mapsto T^p$
and Galois automorphisms acting on coefficients. The jet $B_0=B_r|_{T=0}$
does not depend on $r$. Through weight $w$ one has $B_r\equiv B_0\bmod p^m$
whenever $r>Hp^{m-1}$.
\item[(b)] For every rational $r>0$ and every $m\ge1$, $J_r\subseteq
\Gamma^r_{\le w,m}$ and $\Gamma^r_{\le w,m}=J_r\,\Gamma^{r+}_{\le w,m}$. Every
upper jump of $\Gamma_{\le w,m}$ lies in the finite set
$p^{1-wm}\Z\cap[1,Hp^{m-1}]$. For $v>0$ the group $\Gamma^v_{\le w,m}$ is
generated by the $J_r$ with $r\ge v$. Further $G_w(v)\subseteq K_w(j)$ for
$v>Hp^{j-1}$.
\item[(c)] For $j\ge1$ and $Hp^{j-1}<v\le Hp^j$,
\begin{equation}\label{fil:eq:2.3}
 K_w(j+C_w)\subseteq G_w(v)\subseteq K_w(j).
\end{equation}
\item[(d)] For $v\ge V_w/p$ one has $G_w(pv)-z=p\,(G_w(v)-z)$ as sets of
displacements $(c_1,\dots,c_w)$. Hence $G_w(p^ix)-z=p^i(G_w(x)-z)$ for
$V_w/p<x\le V_w$ and $i\ge0$, and the whole filtration on the jets through
weight $w$ is determined by the groups $G_w(v)$, $v\le V_w$.
\item[(e)] Let $2\le w\le p$. No hypothesis on the image, the vertices or
the ties is needed. For $v>0$ and for $v=0^+$,
\begin{equation}\label{fil:eq:0.11}
 I_w(v)\otimes R=\sum_{\gamma\in\Gamma_w(v)}\ \sum_{i=0}^{w-1}
 R\,p^{m_\gamma(v)}\sigma^iF_\gamma .
\end{equation}
So an index $\gamma\ge v$ enters with its own residue, and scaled residues
$p^m\sigma^iF_\gamma$ with $m\ge1$ occur only for $H/p<\gamma<v$. In
particular $I_w(pv)=pI_w(v)$ for $v>H/p$.
\end{enumerate}
\end{theorem}

The right side of~\eqref{fil:eq:0.11} is a sum of columns, with no Lie
closure. At a tied exponent the sum defining the single residue $F_\gamma$ is
taken before forming columns, so cancellations inside a residue and
dependences between columns are both retained. The restriction
$\gamma>H/p$ on the scaled columns cannot be dropped. The identity
$F_{p\gamma}=p\sigma F_\gamma$ holds for $p\gamma>H$
(Section~\ref{fil:sec:column}) but not in general for $p\gamma\le H$. Example~\ref{fil:ex:4.4A} shows that
scaling every column can change the lattice.

The orders and the jumps follow from~\eqref{fil:eq:0.11} by linear algebra.
Put the columns of~\eqref{fil:eq:0.11} in a matrix in the $g_W$ coordinates.
For the scaled period $p^M$ append $p^M$ times the identity matrix. For the
ordinary period $p^M$ first multiply row $W$ by $p^{e_W}$, then append the
same identity block. Let $\Delta(v)$ be the minimum valuation of a
$w$-rowed minor of the augmented matrix, and define $\Delta(v^+)$ in the same
way after replacing $\gamma\ge v$ in $\Gamma_w(v)$ and $p^j\gamma\ge v$ in
$m_\gamma(v)$ by the strict inequalities. Write $\Gamma^v_{\le w,M}$ for the
image of $\Gamma_K^v$ modulo $p^M$ in the chosen coordinates.

\begin{corollary}\label{fil:cor:0.12}
In the situation of Theorem~\ref{fil:thm:A}\textup{(e)},
\begin{equation}\label{fil:eq:0.12}
 \log_p\bigl|\Gamma^v_{\le w,M}\bigr|=wM-\Delta(v),\qquad
 \log_p\bigl[\Gamma^v_{\le w,M}:\Gamma^{v+}_{\le w,M}\bigr]=\Delta(v^+)-\Delta(v).
\end{equation}
The graded exponents of the image of $\Gamma_K$ in ordinary coordinates
through weight $w$ are the successive differences of the minimum valuations
of the minors on the first $j$ rows at $0^+$, computed without the identity
block. A Hermite basis of the column lattice in the $g_W$ coordinates descends
to $\Zp$, and its exponentials generate $G_w(v)$.
\end{corollary}

The Newton data of $F_2/p^\kappa$ alone do not determine these groups. This
holds even with $\varpi$, $\alpha$ and the whole reduced derivative fixed,
by Proposition~\ref{grp:prop:3.7D}(4) and its variant with the term $T^{115}$ added, in the last paragraph of the proof of that item.

\subsubsection*{Simplifications below weight $p$}
Let either (Z) hold, with $\kappa\ge0$ and $M\ge1$ arbitrary, or (C) hold
with $M=1$ and the image of $\Gamma_K$ in $\mathcal J(\Fp)$ equal to
everything. In case (C) this holds for $\mu\le p-3$, and for $\mu=p-2$ when
the weight-$2$ step is nontrivial (Section~\ref{fil:sec:A4}). Put
$\mathfrak p=\mathfrak p_\kappa$ in case (Z) and $\mathfrak p=\cL$ in case
(C), $\mathfrak p_M=\mathfrak p/p^M\mathfrak p$, and
$\mathfrak p_{\ge W}=\mathfrak p_{\kappa,\ge W}$. For real $x$ let
$\mathfrak p_{\ge x}=\bigoplus_{W\ge x}\Zp g_W$, which is $0$ for $x>p-1$. Let
$e'\in G(\mathfrak p\otimes O_M)$ be the datum of
Section~\ref{fil:sec:datum}, that is, the cocycle $G^{-1}$
of~\eqref{fil:eq:0.1} in the chart $1/R$, expanded in the Cohen ring. Let
$\Theta_N=\sum_\gamma t^{-\gamma}\Theta_{N,\gamma}$ be the series
\eqref{fil:eq:0.6}. For $v>0$ let $J_N(v)$ be the smallest $\sigma$-stable
ideal of $\mathfrak p_M\otimes\WFp$ containing $\Theta_{N,\gamma}$ for all
$\gamma\ge v$.

The image of $\Gamma_K$ in $G(\mathfrak p_M)$ is $\exp\mathfrak g$ for a Lie
subalgebra $\mathfrak g\subseteq\mathfrak p_M$. In case (Z),
$\mathfrak g=\mathfrak p_M$, that is, the image is
$\mathcal J_\kappa(\Z/p^M)$, if and only if (I$'$) holds. For every $v>0$ the
image of $\Gamma_K^v$ is $\exp I(v)$ for an ideal $I(v)$ of $\mathfrak g$
(Section~\ref{fil:sec:datum}).

\begin{theorem}\label{fil:thm:A.1}
Assume that the image is everything, that is, \textup{(I$'$)} in case
\textup{(Z)}. For every $v>0$, every sufficiently small $\varepsilon'>0$ and
every $N\ge N(v,\varepsilon')$,
\[
 I(v)\otimes\WFp+\mathfrak p_{\ge pv/D}\otimes\WFp
 =J_N(v-\varepsilon')+\mathfrak p_{\ge pv/D}\otimes\WFp .
\]
In particular $I(v)\otimes\WFp=J_N(v-\varepsilon')$ for $v>(1-\frac1p)D$.
\end{theorem}

So the ramification ideals are generated, modulo the weights at least
$pv/D$, by the coefficients of the logarithmic differential of the datum,
transported through the levels $\sigma^{-1}G,\dots,\sigma^{-N}G$. No normal
form is needed.

\begin{theorem}\label{fil:thm:A.2}
Assume that the image is everything, and let $0<v\le D$.
\begin{enumerate}
\item If $v_p(\xi_2(\psi_\tau))=e_2$, then $I(v)=\mathfrak p_M$. In case
\textup{(Z)} this is the case $\kappa=\varepsilon$, and in case \textup{(C)}
it is the case $\bar\xi_2\ne0$.
\item If $0<\kappa<\varepsilon$ and $p\ge5$, then
$I(v)\supseteq I(D)\supseteq\bigoplus_{3\le W\le p-2}\Zp g_W+p\,\Zp g_{p-1}$.
So for $v\le D$, $I(v)$ is the preimage of the filtration of the abelian
quotient with basis $g_1,g_2,g_{p-1}$, on which the characters are
$\chi_1$, $\chi_{n^3}$, $\chi_{\mathsf n}$ at depth $0$. A closed form under
\textup{(N)} is given in Theorem~\ref{fil:thm:A.4}.
\item If $\kappa=0$ and $\bar\xi_2=0$, then $I(v)\supseteq I(D)\supseteq
\mathfrak p_{\ge3}$. Let $b<2D$ be the break of the weight-$2$ step
(Corollary~\ref{gen:cor:C3} in case \textup{(Z)}, the reduced pole of
$\tilde f_2x^2$ in case \textup{(C)}). Then $I(v)=\mathfrak p_M$ for
$v\le\min(b,D)$. For $b<v\le D$, $I(v)$ is the preimage of the classical
filtration of the abelian $2$-jet quotient $\mathfrak p/\mathfrak p_{\ge3}$,
with jumps $Dp^a$ on $\ell_1$ and $bp^a$ on $\ell_2$.
\end{enumerate}
\end{theorem}

\begin{theorem}[chain form]\label{fil:thm:A.3}
In case \textup{(Z)}, for $1\le W\le p-1$ and $a\ge0$, consider the step of
the chain at the pair $(W,a)$.
\begin{enumerate}
\item If the step is nontrivial, then $j_{W,a}\le WDp^a$.
\item If $\bar\xi_W(\psi_\tau)\ne0$, the step is nontrivial and
$j_{W,a}=WDp^a$.
\item If $\bar\xi_W(\psi_\tau)=0$, the step is trivial or $j_{W,a}<WDp^a$.
\end{enumerate}
This holds for every $\kappa$ under the hypotheses of
Theorem~\ref{gen:thm:B} alone.
\end{theorem}

For the Newton bound let $\Lambda(v)=\bigoplus_{W=1}^{p-1}p^{a_W(v)}\Zp g_W
=\bigoplus_Wp^{e_W+a_W(v)}\Zp\ell_W$ modulo $p^M$, and
$\Lambda^0=\bigoplus_Wp^{n_W}\Zp g_W$. Then $\Lambda^0$ is a Lie subring of
$\mathfrak p_M$ containing $\mathfrak g$, $\Lambda(v)$ is an ideal of
$\Lambda^0$, and $\Lambda^0=\mathfrak p_M$ if and only if $dk_0\le2D$
(Section~\ref{fil:sec:A4}).

\begin{theorem}[Newton bound and exact values]\label{fil:thm:A.4}
Assume case \textup{(Z)}. Hypothesis \textup{(I$'$)} is not assumed.
\begin{enumerate}
\item[(a)] For every $\Phi$ and every $v>0$, $I(v)\subseteq\Lambda(v)$. That
is, on $\Gamma_K^v$ the coordinate of $\ell_W$ is divisible by
$p^{e_W+a_W(v)}$. On the whole image of $\Gamma_K$, for $\kappa\ge1$ and
$2\le W\le p-1$, the coordinate of $\ell_W$ is divisible by
$p^{e_W+\#\{i:\ dk_{\kappa+i}\ge WD\}}$. This is the bound of
Proposition~\ref{grp:prop:3.7D}(1) modulo weight $p$, at every depth.
\item[(b)] Assume \textup{(N)}. For every $v>0$,
$I(v)+\mathfrak p_{\ge M'}=\Lambda(v)+\mathfrak p_{\ge M'}$, and
$\mathfrak g+\mathfrak p_{\ge M'}=\Lambda^0+\mathfrak p_{\ge M'}$. So the
image of $\Gamma_K$ in $\Nott(\Zp)/\Nott_{(M')}$ is
$\exp\bigl(\bigoplus_{W<M'}p^{e_W+n_W}\Zp\ell_W\bigr)$. It is everything if
and only if $dk_0<2D$ or $\kappa=0$, and otherwise it has index
$p^{\sum_{W<M'}n_W}$ in the image of $\exp\mathfrak p_\kappa$. The image of
$\Gamma_K^v$ there is
\begin{equation}\label{fil:eq:0.4}
\begin{multlined}
 \exp\Bigl(\bigoplus_{W=1}^{M'-1}p^{e_W+a_W(v)}\Zp\ell_W\Bigr)\\
 =\Bigl\{h:\ c_k(h)\in p^{e_{k+1}+a_{k+1}(v)}\Zp,\ 0\le k\le M'-2\Bigr\}
 \bmod\Nott_{(M')},
\end{multlined}
\end{equation}
with the label coordinates $c_k$ of Lemma~\ref{fil:lem:0.2}. For $W<M'$ the
generator $g_W$ has exactly the upper jumps $u_{W,a}$, $a\ge n_W$, which are
the positive ones, and $p^ag_W$ is not in the image for $a<n_W$. For
$\kappa=0$ one has $u_{W,a}=WDp^a$, and~\eqref{fil:eq:0.4} is
$\{b_W\in p^{a_W(v)}\Zp,\ W<M'\}$. This case needs only the hypotheses of
Theorem~\ref{gen:thm:B}.
\item[(c)] Assume \textup{(N$_1$)}, for instance $\kappa=\varepsilon\ge1$.
Then no weight below $p$ is exceptional, the image of $\Gamma_K$ is
$\exp\mathfrak p_M$, and for all $v>0$ and $M\ge1$
\begin{gather*}
 I(v)=\bigoplus_{W=1}^{p-1}p^{e_W+a_W(v)}\ell_W\bmod p^M,\\
 u_{1,a}=Dp^a,\quad u_{W,a}=p^a(WD-dk_0)\ \ (2\le W\le p-1).
\end{gather*}
For $\kappa=\varepsilon$ one has $k_0=0$, and the jumps are $WDp^a$. The same
holds, with these $u_{W,a}$, if $dk_0=D$ and $\varpi\alpha\notin\Fp$. When
\textup{(N)} holds with $M'=p$ but \textup{(N$_1$)} does not, for instance
when $2D(1-\frac1p)<dk_0<2D$ or $dk_0>2D$ with nondegenerate untied vertices,
$I(v)=\Lambda(v)$ with the $u_{W,a}$ of Section~\ref{fil:sec:0}, which involve
the later vertices $b_i$, $i\ge1$.
\item[(d)] \emph{Depth $0$.} Let $\kappa\ge1$ and $p\ge5$. No hypothesis (I$'$),
(E) or (N) is needed. Reduce modulo $p$: the elements $y=g_*\bmod p$,
$X=u_X^d$ and $\bar L=L\bmod p$ lie in $\Fpbar((u_X))$. Put
$\bar q_m=F_{2,m}/p^\kappa\bmod p$, so that $\bar Q=\sum_m\bar q_my^m$ and
$\ord\bar Q=k_0$. Let $\overline{\Phit}$ be the reduction of $\Phit$, and put
$\bar f_1(y)=y\overline{\Phit}''(y)/2\overline{\Phit}'(y)\in\Fq[[y]]$. Then
$\bar f_1(0)=\frac{\tau-1}2=-1$. For $2\le W\le p-2$ put
\begin{equation}\label{fil:eq:0.14}
\begin{gathered}
 S_W(y)=\sum_m\bar q_m\,y^m\,Q_{W,m}\bigl(\bar f_1(y)\bigr),\\
 Q_{W,m}(f)=-(m-2)\,[z^{W-2}]\,(1-fz)^{W+1}(1+z)^{m-3},\qquad P_W=WD-d\ord_yS_W ,
\end{gathered}
\end{equation}
with $P_W=-\infty$ if $S_W=0$, and $\hat\tau_W=WD-b_0$. Then $P_W$ is the largest
exponent $\gamma$ for which the coefficient of $t^{-\gamma}g_W$ in $\delta(e')$ is
a unit. Moreover $P_W\le\hat\tau_W$, with equality if and only if
$\bar q_{k_0}(k_0-2)\binom{k_0+W-2}{W-2}\ne0$ in $\Fp$. By Lucas' theorem this
holds if and only if $c+W-2\le p-1$ and $c\ne2$, where $c=k_0\bmod p$. Let
$u^\circ_W$ be the largest $v$ with $g_W\in I(v)+\mathfrak p_{\ge W+1}+p\mathfrak p$.
It is the jump of $g_W$ at depth $0$.

\emph{The data.} Put $\mathsf b=\bar f_1(y)\bar L\in K$, an element of pole exactly
$D$. Put $A_1=0$, and for $2\le W\le p-1$
\begin{equation}\label{fil:eq:0.18}
\begin{gathered}
 A_W(y)=\sum_m\bar q_m\,y^m\,[z^{W-2}]\,(1+z)^{m-2}\bigl(1-\bar f_1(y)z\bigr)^{W+1},\\
 \pi_W=WD-d\ord_yA_W,\qquad \varsigma^{\mathsf b}_W=\bar L^{W}A_W(y).
\end{gathered}
\end{equation}
So $A_2=\bar Q$ and $A_{p-1}=\sum_m\bar q_m\binom{m-2}{p-3}y^m$. The series
of~\eqref{fil:eq:0.14} is
$S_W=(W-y\frac d{dy})A_W+(W+1)(\bar f_1-y\bar f_1')A_{W-1}$ for
$2\le W\le p-2$. Put also $S_{p-1}=(p-1-y\frac d{dy})A_{p-1}$ and
$P_{p-1}=(p-1)D-d\ord_yS_{p-1}$, and let $\Omega_W=-d\frac Xy\bar L^WS_W$, whose top
exponent is $P_W$. For $N\ge1$ put $\mathsf b_n=\sum_{j=n}^N\mathsf b^{1/p^j}$, with
$\mathsf b_{N+1}=0$, and for $2\le W\le p-1$
\begin{equation}\label{fil:eq:0.19}
 \Xi_W=\sum_{k=0}^{W-2}(-1)^k\tbinom{W+1}k\,\mathsf b_1^{\,k}\,\Omega_{W-k}
 -\partial\mathsf b\sum_{n=1}^N\sum_{k=0}^{W-3}(-1)^k(k+1)\tbinom{W+1}{k+1}\,\mathsf b_{n+1}^{\,k}\,\bigl(\varsigma^{\mathsf b}_{W-1-k}\bigr)^{1/p^n}.
\end{equation}
This is a series in $u_X^{-1/p^N}$. For $W=p-1$ all the binomial coefficients
vanish and $\Xi_{p-1}=\Omega_{p-1}$. Let $\Xi_{W,\gamma}$ be the coefficient of
$u_X^{-\gamma}$ in $\Xi_W$, let $\mathsf t^N_W$ be the largest $\gamma$ with
$\Xi_{W,\gamma}\ne0$, and for $2\le W\le p-2$ put
\begin{equation}\label{fil:eq:0.20}
 \mathsf T_W=\max\Bigl(\max_{0\le k\le W-2}\bigl(P_{W-k}+\tfrac{kD}p\bigr),\ D+\tfrac1p\max_{0\le k\le W-3}\bigl(\pi_{W-1-k}+\tfrac{kD}p\bigr)\Bigr).
\end{equation}

\emph{Reduced poles.} For $A\in K$ let $\operatorname{rp}(A)$ be the least pole
order of an element of $A+\wpAS K$, with $\operatorname{rp}(A)=-\infty$ if
$A\in\wpAS K$. It is the break of the Artin--Schreier character of $A$. For
$F\in\Fpbar[[y]]$ and $1\le W\le p-1$ write $F=F_{\ne}+y^WR(y^p)$, where
$F_{\ne}$ collects the terms $y^m$ with $m\not\equiv W\bmod p$, and put
$\mathsf C_WF=F_{\ne}+y^W\overline{\Phit}'(y)^WR^{1/p}(y)$, where $R^{1/p}$ has the
$p$-th roots of the coefficients of $R$. Then
$\bar L^WF\equiv\bar L^W\mathsf C_WF\bmod\wpAS K$, and for $n\ge\log_p(WD)$
\begin{equation}\label{fil:eq:0.21}
 \operatorname{rp}\bigl(\bar L^WF\bigr)=WD-d\ord_y\Bigl[\bigl(W-y\tfrac d{dy}\bigr)\mathsf C_W^{\,n}F\Bigr],
\end{equation}
read as $-\infty$ if the right side is at most $0$. Let
$\mathfrak g\subseteq\mathfrak p/p\mathfrak p$ be the image algebra at period $p$, and
let $W_0$ be the least $W\in[2,p-2]$ with
$g_W\in\mathfrak g+\mathfrak p_{\ge W+1}+p\mathfrak p$, or $W_0=\infty$ if there is
none.

(i) \emph{Above $D$.} Identify $\mathfrak p_{\ge2}/p\mathfrak p$ with
$V=\bigoplus_{W=2}^{p-1}\Fp R^{-W-2}$ as in Step 7 of the proof of (d). Under
this identification $g_W$ goes to a unit of $\Fp$ times $R^{-W-2}$ and
$\mathrm{ad}(g_1)$ goes to $\pm D_R$, where $D_R=d/dR$ is truncated after
$R^{-p-1}$, so that $D_RR^{-p}=D_RR^{-p-1}=0$. Let $v>D$, let $\varepsilon'>0$ be
sufficiently small, and let $N\ge N(v,\varepsilon')$. Then
$I(v)\otimes\Fpbar$ is spanned by the vectors $\sigma^iD_R^{\,j}\,\Xi_\gamma$ with
$\Xi_\gamma=\sum_{W=2}^{p-1}\Xi_{W,\gamma}R^{-W-2}$, $\gamma\ge v-\varepsilon'$ and
$i,j\ge0$, where $\sigma$ acts on the coefficients. For $2\le W\le p-2$,
$g_W\in I(v)+\mathfrak p_{\ge W+1}+p\mathfrak p$ if and only if $\Xi_{W',\gamma}\ne0$
for some $2\le W'\le W$ and some $\gamma\ge v-\varepsilon'$. Put
$\mathsf t^N_{\le W}=\max_{2\le W'\le W}\mathsf t^N_{W'}$. Hence, if $u^\circ_W>D$ or
$\liminf_N\mathsf t^N_{\le W}>D$, then $u^\circ_W=\lim_N\mathsf t^N_{\le W}$. Always
$\mathsf t^N_W\le\max(\mathsf T_W,D)$. If $\mathsf T_W>D$ and only one term attains the
maximum~\eqref{fil:eq:0.20}, then $\mathsf t^N_W=\mathsf T_W$ for all $N\ge2$. Two terms
can attain it only if they are $P_{W-k}+\frac{kD}p$ and $D+\frac{\pi_{W-1}}p$ for
one $k$. Write $\mathsf b=\beta u_X^{-D}+\cdots$,
$\Omega_{W-k}=\omega u_X^{-P_{W-k}}+\cdots$ and
$\varsigma^{\mathsf b}_{W-1}=\alpha u_X^{-\pi_{W-1}}+\cdots$. Then
$\mathsf t^N_W=\mathsf T_W$ unless the leading coefficients cancel, that is, unless
$(-1)^k\binom{W+1}k\beta^{k/p}\omega=(W+1)D\beta\,\alpha^{1/p}$. So, if no
cancelling tie occurs at a weight $W'\le W$ attaining the maximum, then for
$2\le W\le p-2$
\begin{equation}\label{fil:eq:0.22}
 u^\circ_W=\max_{2\le W'\le W}\mathsf T_{W'}\qquad\text{if this is larger than }D.
\end{equation}

(ii) \emph{At and below $D$, above $W_0$.} For $W_0<W\le p-2$ one has
$u^\circ_W\ge D$. So $u^\circ_W=D$ unless (i) gives $u^\circ_W>D$, and in the
absence of a cancelling tie
$u^\circ_W=\max\bigl(D,\max_{W'\le W}\mathsf T_{W'}\bigr)$. For $W<W_0$ the
generator $g_W$ is not in $\mathfrak g+\mathfrak p_{\ge W+1}+p\mathfrak p$, so it has
no jump at depth $0$.

(iii) \emph{Weight $2$, every $b_0$.} One has $W_0=2$ if and only if
$\bar L^2\bar Q\notin\Fp\mathsf b+\wpAS K$, and then
\begin{gather*}
 u^\circ_2=\min_{\lambda\in\Fp}\operatorname{rp}\bigl(\bar L^2\bar Q(y)+\lambda\,\bar f_1(y)\bar L\bigr),\\
 u^\circ_2=\operatorname{rp}(\bar L^2\bar Q)=2D-d\ord_y\bigl[(2-y\tfrac d{dy})\mathsf C_2^{\,n}\bar Q\bigr]\quad\text{if this is not }D .
\end{gather*}
In particular $u^\circ_2=P_2$ whenever $P_2>0$, $P_2>\hat\tau_2/p$ and $P_2\ne D$.
This is the first special case below, and $P_2>0$ holds automatically when
$b_0<2D$ and $P_2>\hat\tau_2/p$. If $P_2\le\hat\tau_2/p$, the value is the second
formula, and the terms $m\equiv2\bmod p$ of $\bar Q$ enter through $\mathsf C_2$.
If $\operatorname{rp}(\bar L^2\bar Q)=D$, then $d=1$. In that case the value is $D$
unless the coefficients of $u_X^{-D}$ in the reduced forms of $\bar L^2\bar Q$ and
$\mathsf b$ have ratio in $\Fp$. If they do, the value is
$\operatorname{rp}(\bar L^2\bar Q+\lambda\mathsf b)<D$ for the unique $\lambda$
cancelling them. If moreover $\bar L^2\bar Q+\lambda\mathsf b\in\wpAS K$, then
$W_0>2$ and $g_2$ has no jump at depth $0$. If $b_0\ge2D$, then
$\bar L^2\bar Q\in\Fpbar[[u_X]]\subseteq\wpAS K$, and $g_2$ has no jump at depth $0$.

(iv) \emph{The first weight with a pole, $b_0\ge D$.} Let
$W=\min(\lfloor b_0/D\rfloor+1,\ p-1)$. So $2\le W\le p-1$, $(W-1)D\le b_0$, and
$b_0<WD$ if $W\le p-2$. The case $W=2$ is (iii), and $W=p-1$ means
$b_0\ge(p-2)D$. Define $r_h\in K$ for $2\le h\le\min(W,p-2)$ and
$s_h\in\Fpbar[[u_X]]$ for $2\le h<W$ recursively by
\begin{equation}\label{fil:eq:0.23}
 r_h=\varsigma^{\mathsf b}_h-\sum_{k=1}^{h-2}(-1)^k\tbinom{h+1}k\,\mathsf b^{k}\,s_{h-k}^{\,p},\qquad
 s_h=-\sum_{i\ge0}r_h^{\,p^i}\quad(h<W),
\end{equation}
except that on the edge $b_0=(W-1)D$ one takes
$s_{W-1}=c-\sum_{i\ge0}(r_{W-1}-r_{W-1}(0))^{p^i}$ with $c\in\Fpbar$ and
$c^p-c=r_{W-1}(0)$. Then $r_h\in u_X^{\,b_0-hD}\Fpbar[[u_X]]$ for $h<W$, so the
series converge and $s_h^p-s_h=r_h$. The weights $2,\dots,W-1$ have no jump, so
$W_0\ge W$. If $W=p-1$, then no weight at most $p-2$ has a jump at depth $0$,
$W_0=\infty$, and $\mathfrak r=0$ in (v). If $W\le p-2$, then $W_0=W$ if and only
if $r_W\notin\Fp\mathsf b+\wpAS K$, and then
\begin{gather*}
 u^\circ_W=\min_{\lambda\in\Fp}\operatorname{rp}(r_W+\lambda\mathsf b),\quad\text{which is }\operatorname{rp}(r_W)\text{ if }b_0>(W-1)D,\\
 u^\circ_W=\operatorname{rp}\bigl(\bar L^WA_W\bigr)\quad\text{if }b_0>(W-1)D\text{ and this exceeds }D+p\,\hat\tau_{W-1},
\end{gather*}
with $\operatorname{rp}(\bar L^WA_W)$ given by~\eqref{fil:eq:0.21}. In particular
$u^\circ_W=WD-d\ord_y[(W-y\frac d{dy})A_W]$ if this number exceeds $\pi_W/p$ and
$D+p\hat\tau_{W-1}$. It equals $\hat\tau_W$ exactly when the coefficient
of~\eqref{fil:eq:0.10} at $W=W_*$ is a unit. The weights $W'>W$ are then given by
(i) and (ii) with $W_0=W$.

(v) \emph{Weight $p-1$.} Let $\mathfrak c=\varsigma^{\mathsf b}_{p-1}=\bar L^{p-1}A_{p-1}(y)$.
Let $\mathfrak r\in K$ be the class of the character of weight $W_0$: it is
$-\bar L^2\bar Q$ if $W_0=2$, it is $-r_{W_0}$ in (iv), in general it is the class
of Lemma~\ref{fil:lem:4.5A}, and $\mathfrak r=0$ if $W_0=\infty$. Put
\[
 m_0=\min_{\lambda_1,\lambda_2\in\Fp}\operatorname{rp}(\mathfrak c+\lambda_1\mathsf b+\lambda_2\mathfrak r).
\]
For $0<v\le D$, $g_{p-1}\in I(v)+p\mathfrak p$ if and only if $v\le m_0$. For
$v>D$, let $w=w(v)\le p-2$ be the least weight with $\Xi_{w,\gamma}\ne0$ for
some $\gamma\ge v-\varepsilon'$. Then $g_{p-1}\notin I(v)+p\mathfrak p$ if and only
if there is $\mu\in\Fp$ with $\Xi_{p-1,\gamma}=\mu\,\Xi_{w,\gamma}$ for all
$\gamma\ge v-\varepsilon'$. If there is no such weight $w$, the condition is that
$\Xi_{p-1,\gamma}=0$ for all these $\gamma$. Consequently, if $m_0<D$, or $m_0=D$
and $P_{p-1}\le D$, then $u^\circ_{p-1}=m_0$, with no jump if $m_0=-\infty$.
Otherwise $m_0\ge D$ and $P_{p-1}>D$, since $m_0>D$ forces $P_{p-1}>D$, and the
criterion for $v>D$ decides $u^\circ_{p-1}$. Let $w=w(P_{p-1})$ be the least
weight at most $p-2$ with $\Xi_{w,\gamma}\ne0$ for some $\gamma\ge P_{p-1}$, if
there is one. Then
\[
 u^\circ_{p-1}=P_{p-1}=(p-1)D-d\min\Bigl\{m:\ \bar q_m\tbinom{m-2}{p-3}\ne0,\ m\not\equiv-1\bmod p\Bigr\},
\]
unless $w$ exists, $\Xi_{w,\gamma}=0$ for all $\gamma>P_{p-1}$, and
$\Xi_{p-1,P_{p-1}}/\Xi_{w,P_{p-1}}\in\Fp$. Only the weight $w$ enters this
condition: coefficients of weights $W'>w$ above $P_{p-1}$ do not matter. In the
exceptional case $u^\circ_{p-1}<P_{p-1}$ is the supremum of the $v>D$ not excluded
by the criterion, or $D$ if there is none.

So at depth $0$ the jumps of all the generators $g_W$, $1\le W\le p-1$, are
functions of $p$, $d$, $\overline{\Phit}'$ and $\bar Q$ alone. Indeed the datum
$(\mathsf b,-\varsigma^{\mathsf b})$ of Step 8 over $K=\Fpbar((y^{1/d}))$ involves
only $\bar f_1=y\overline{\Phit}''/2\overline{\Phit}'$, $\bar Q$ and $\bar L=\bar U/y$,
where $\bar U=(\overline{\Phit}'(y)\bar U)^p$.

\emph{Examples.} Let $p=5$ and $\Phi=-T^{49}(1-T^k+T^{2k}-T^{3k}+T^{4k})$, so
$D=61$, $d=1$ and $\kappa=1$. For $k=64$, $D<b_0<2D$, $u^\circ_2=58$, and
$u^\circ_3=\mathsf T_3=D+\pi_2/p=\frac{363}5$, with $P_3=55$ and
$P_2+D/p=\frac{351}5$. This is a non-integral jump at depth $0$. For $k=119$,
$u^\circ_2=3$ and $u^\circ_3=D+\frac35=\frac{308}5$. For $k=129$, $2D<b_0<3D$,
$u^\circ_3=\operatorname{rp}(\bar L^3A_3)=54$ by (iv), and
$u^\circ_4=\operatorname{rp}(\bar L^4A_4)=23$ by (v), since the pole $115$ of
$\mathfrak c$ is divisible by $p$.

\emph{Special cases with one dominant term.} These are proved directly in
Steps 3--6 of the proof of (d).
\begin{itemize}
\item $W=2$ and $b_0<2D$. If $P_2>\hat\tau_2/p$ and $P_2\ne D$, then
$u^\circ_2=P_2$. Here $S_2=(2-y\,d/dy)\bar Q$, so $P_2=2D-dk'$, where $k'$ is the
least $m$ with $\bar q_m\ne0$ and $m\not\equiv2\bmod p$.
\item $3\le W\le p-2$ and $b_0<(W-2)D$. Put $\mathsf B_W=\hat\tau_{W-1}+D/p$, which
is not an integer. If $P_W>\mathsf B_W$, then $u^\circ_W=P_W$. If $P_W<\mathsf B_W$
and $(W-1,0)$ is nondegenerate, then $u^\circ_W=\mathsf B_W$. In both cases
$u^\circ_W$ is also the largest $v$ with
$I(v)\not\subseteq\mathfrak p_{\ge W+1}+p\mathfrak p$.
\end{itemize}
For $b_0<(W-2)D$ the pair $(W,0)$ has the single vertex $0$, and it is
degenerate if and only if $P_W<\hat\tau_W$. So (d) gives the jump at every
degenerate vertex of depth $0$ in this range with $P_W>\mathsf B_W$, and at every
nondegenerate one, where $P_W=\hat\tau_W>\mathsf B_W$. See
Example~\ref{fil:ex:A4d}.

\item[(e)] \emph{Every weight at every depth.} No hypothesis (I$'$), (E) or (N) is
needed. For $1\le W\le p-1$ and $a\ge0$ let $u_{W,a}$ be the jump of $g_W$ at
depth $a$, that is, the largest $v$ with
$p^ag_W\in I(v)+\mathfrak p_{\ge W+1}+p^{a+1}\mathfrak p$, at any period $p^M$ with
$M>a$. If there is no such $v$, then $g_W$ has no jump at depth $a$. So
$u_{W,0}=u^\circ_W$, and in the range of (b) these are the Newton numbers of
Section~\ref{fil:sec:0}.

\emph{Depth scaling.} This holds for every $\kappa\ge0$ and every $p\ge3$. Write
$I_M(v)\subseteq\mathfrak p/p^M\mathfrak p$ for the ideal at period $p^M$, and
identify $\mathfrak p/p^{M-1}\mathfrak p$ with $p\,\mathfrak p/p^M\mathfrak p$ by
multiplication by $p$. For $M\ge2$ and $v>(p-1)D$,
\begin{equation}\label{fil:eq:0.26}
 I_M(v)=p\cdot I_{M-1}(v/p).
\end{equation}
Consequently, for $1\le W\le p-1$ and $a\ge1$,
\begin{equation}\label{fil:eq:0.27}
 u_{W,a}=p\,u_{W,a-1}\quad\text{if }u_{W,a-1}>(1-\tfrac1p)D,\qquad u_{W,a}\le(p-1)D\quad\text{otherwise},
\end{equation}
where in the second case $g_W$ may have no jump at depth $a$. So once a jump of
$g_W$ exceeds $(1-\frac1p)D$, at a depth $a_0$, all later jumps are
$u_{W,a}=p^{a-a_0}u_{W,a_0}$. In particular
\begin{equation}\label{fil:eq:0.28}
 u_{W,a}=p^a\,u^\circ_W\quad\text{for all }a\ge0\qquad\text{whenever }u^\circ_W>(1-\tfrac1p)D.
\end{equation}

\emph{Closed forms at every depth.} Let $\kappa\ge1$ and $p\ge5$. By (d)(ii),
$u^\circ_W\ge D$ for $W_0<W\le p-2$. Hence $u_{W,a}=p^a\,u^\circ_W$ for
$W_0<W\le p-2$ and every $a\ge0$. Here
$u^\circ_W=\max\bigl(D,\max_{W'\le W}\mathsf T_{W'}\bigr)$
by~\eqref{fil:eq:0.20}--\eqref{fil:eq:0.22} in the absence of a cancelling tie, and
$u^\circ_W=\max(D,\liminf_N\mathsf t^N_{\le W})$ in general. Degenerate pairs are
included, and no condition on the later vertices $b_i$, $i\ge1$, enters. Under
(I$'$), $W_0=2$, so this covers every weight $3\le W\le p-2$. The same
formula~\eqref{fil:eq:0.28} holds for the weight $W_0$, for the weight $2$ and for
the weight $p-1$ whenever the value $u^\circ_W$ of (d)(iii), (iv) or (v) exceeds
$(1-\frac1p)D$. For the examples in (d) this gives $u_{3,a}=363\cdot5^{a-1}$ for $k=64$, $u_{3,a}=308\cdot5^{a-1}$ for $k=119$ and $u_{3,a}=54\cdot5^a$ for $k=129$.

For a weight with $u^\circ_W\le(1-\frac1p)D$, or without a jump at depth $0$,
\eqref{fil:eq:0.27} leaves the jumps $u_{W,a}\le(1-\frac1p)D$ and the first jump in
$\bigl((1-\frac1p)D,(p-1)D\bigr]$. The function $a\mapsto u_{W,a}$ is
nondecreasing, and all later jumps follow by~\eqref{fil:eq:0.27}. The next
statement gives these jumps. For the weight $2$ it
is~\eqref{fil:eq:0.24}--\eqref{fil:eq:0.25} below.

\emph{The jumps not given by scaling.} Let $\kappa\ge1$ and $p\ge5$. No
hypothesis (I$'$), (E) or (N) is needed. Fix $a\ge0$, put $M=a+1$, and let
$\mathfrak g\subseteq\mathfrak p_M$ be the image algebra. The weight $j$
\emph{appears at depth $a'$} if
$p^{a'}g_j\in\mathfrak g+\mathfrak p_{\ge j+1}+p^{a'+1}\mathfrak p$, that is, if
$g_j$ has a jump at depth $a'$. If $2\le j\le p-3$ appears at depth $a'$, so does
$j+1$. The pair $(W,a)$ is \emph{normal} if either $2\le W\le p-2$ and no weight
$2\le j<W$ appears at a depth less than $a$, or $W=p-1$ and no weight
$2\le j\le p-2$ appears at a depth less than $a-1$.

\emph{Reduction to normal pairs.} Let $2\le W\le p-2$ with $(W,a)$ not normal,
and let $a'<a$ be the least depth at which a weight $2\le j<W$ appears. Then
$(W,a')$ is normal, $u_{W,a'}\ge D$, and $u_{W,a}=p^{\,a-a'}u_{W,a'}$. The weight
$p-1$ is treated in (iv).

\emph{The lattice of a normal pair.} Let $(W,a)$ be normal, put $\xi=p^ag_W$, and
let $\mathfrak q=\mathfrak p/(\mathfrak p_{\ge W+1}+p^{a+1}\mathfrak p)$. For
$W=p-1$ let $w\in\{2,\dots,p-2\}\cup\{\infty\}$ be the least weight at most $p-2$
appearing at depth $a-1$, with $w=\infty$ if there is none or $a=0$. For $a=1$,
$w=W_0$. For $2\le W\le p-2$ put
\[
 \mathfrak v=\sum_{2\le j<W}\Z\,p^ag_j+\Z\,g_W,\qquad \mathfrak n_0=0,\qquad v_1=\infty ,
\]
and for $W=p-1$ put
\begin{gather*}
 \mathfrak v=\sum_{2\le j\le p-2}\Z\,p^{a}g_j+\sum_{w\le j\le p-2}\Z\,p^{a-1}g_j+\Z\,g_{p-1},\\
 \mathfrak n_0=\sum_{w<j\le p-2}\Z\,p^ag_j,\qquad v_1=pD,
\end{gather*}
with $v_1=\infty$ if $w=\infty$. Then $\mathfrak g$ contains an element
$\tilde g=g_1+\sum_{j\ge2}\lambda_jg_j$, and for every such $\tilde g$ the image of
$\mathfrak g$ in $\mathfrak q$ lies in the Lie subalgebra
$\mathfrak l=\Z\tilde g\oplus\mathfrak v$ of $\mathfrak q$. Put
$\mathfrak l'=p\,\Z\tilde g\oplus\mathfrak v$ and $\mathsf M=\mathfrak l'/\mathfrak n_0$.
Then $\mathfrak n_0$ and $\mathfrak l'$ are ideals of $\mathfrak l$ and
$[\mathfrak l',\mathfrak l']\subseteq\mathfrak n_0$. So $\mathsf M$ is a finite
abelian group on which $\mathfrak l$ acts through the single operator
$\tilde A=\mathrm{ad}(\tilde g)$, which does not depend on the choice of
$\tilde g$, and $\xi\in\mathsf M$ has order $p$. Explicitly, $\tilde A$ is the
chain
\begin{align*}
 &p^ag_2\to\cdots\to p^ag_{W-1}\to\xi\to0 &&(W\le p-2),\\
 &p^ag_2\to\cdots\to p^ag_w\to0 &&(W=p-1,\ w<\infty),\\
 &p^{a-1}g_w\to\cdots\to p^{a-1}g_{p-2}\to\xi\to0 &&(W=p-1,\ w<\infty),
\end{align*}
each arrow up to a unit of $\Fp$. In $\mathsf M$,
$p\cdot p^{a-1}g_w=p^ag_w$ and $p\cdot p^{a-1}g_j=0$ for $j>w$. The operator
$\tilde A$ kills $p\tilde g$ and $g_W$. For $W=p-1$ and $w=\infty$ the chain is
$p^ag_2\to\cdots\to p^ag_{p-2}\to0$, and $\xi$ is not in its image.

\emph{The reduced datum.} Let $e_0$ be the special form of
Lemma~\ref{fil:lem:4.4}, reduced modulo $\mathfrak p_{\ge W+1}+p^{a+1}\mathfrak p$. A
\emph{reduced datum} is an element $e''\in G(\mathfrak l\otimes O_M(K))\cap\mathcal N_D$
with $e''=\sigma(x'')\circ e_0\circ x''^{-1}$ for some
$x''\in G(\mathfrak l\otimes O_M(K))\cap\mathcal N_{D/p}$. The element $e_0$ itself is
one. If $W=p-1$, $a=1$ and $w=2$, then $\mathfrak l=\mathfrak p/p^2\mathfrak p$, and
$e'$ is one. Put $\Theta''_N=\mathfrak F_N(e'')=\sum_\gamma t^{-\gamma}\Theta''_{N,\gamma}$.
For $\gamma>D$, $\Theta''_{N,\gamma}\in\mathfrak l'\otimes W(\Fpbar)$. Let
$\mathsf S^N(v)\subseteq\mathsf M\otimes W(\Fpbar)$ be the $W(\Fpbar)[\tilde A]$-submodule
spanned by the $\sigma^i\bigl(\Theta''_{N,\gamma}\bmod\mathfrak n_0\bigr)$ with
$\gamma\ge v$ and $i\in\Z$. All the formulas below are formulas in a reduced
datum.

(i) \emph{The window above $D$.} Let $D<v\le v_1$, let $\varepsilon>0$ be
sufficiently small, and let $N\ge N(v,\varepsilon)$. Then
\begin{equation}\label{fil:eq:0.29}
\begin{gathered}
 I(v)\supseteq\mathfrak n_0,\qquad \bigl(I(v)/\mathfrak n_0\bigr)\otimes W(\Fpbar)=\mathsf S^N(v-\varepsilon),\\
 \text{so that}\quad p^ag_W\in I(v)+\mathfrak p_{\ge W+1}+p^{a+1}\mathfrak p\iff\xi\in\mathsf S^N(v-\varepsilon).
\end{gathered}
\end{equation}
For $a=0$ and $W\le p-1$ this is (d)(i) and (v). So $u_{W,a}>D$ if and only if
$\xi\in\mathsf S^N(v-\varepsilon)$ for some $v>D$, and then $u_{W,a}$ is the
largest such $v\le v_1$. If $v_1=pD$ and $\xi\in\mathsf S^N(v_1-\varepsilon)$, then
$u_{p-1,a}\ge pD$ is given by~\eqref{fil:eq:0.27}.

(ii) \emph{Parameters.} Write
$\Theta''_{N,\gamma}=\vartheta_1(\gamma)\,\tilde g+\sum_j\vartheta_j(\gamma)\,b_j+\vartheta_W(\gamma)\,g_W$.
For $2\le j<W\le p-2$ here $b_j=p^ag_j$ and $\vartheta_j\in\Fpbar$. For $W=p-1$ and
$w=2$, $b_j=p^{a-1}g_j$ for $2\le j\le p-2$ and $\vartheta_j\in W_2(\Fpbar)$. In both
cases $\vartheta_1,\vartheta_W\in W_{a+1}(\Fpbar)$, and $\vartheta_1(\gamma)\in pW_{a+1}$
for $\gamma>D$. For $2\le W\le p-2$ and $\mu\in\Z/p^a$ let $\mathsf T^N_\mu$ be the
largest $\gamma>D$ such that $\vartheta_j(\gamma)\ne0$ for some $2\le j<W$ or
$\vartheta_W(\gamma)\ne\mu\,\vartheta_1(\gamma)$, and $-\infty$ if there is none. For
$W=p-1$, $w=2$, $\mu\in\Z/p^a$ and $\beta\in\Fp$ let $\mathsf T^N_{\mu,\beta}$ be the
largest $\gamma>D$ such that $\vartheta_j(\gamma)\not\equiv0\bmod p$ for some
$2\le j\le p-2$ or
$\vartheta_{p-1}(\gamma)\ne\mu\,\vartheta_1(\gamma)+\beta\,p^{a-1}\vartheta_2(\gamma)$, and
$-\infty$ if there is none. Then $\xi\notin\mathsf S^N(v)$ in~\eqref{fil:eq:0.29} if
and only if $\mathsf T^N_\mu<v$ for some $\mu$, resp.\ $\mathsf T^N_{\mu,\beta}<v$ for
some $(\mu,\beta)$. Hence, for $2\le W\le p-2$,
\begin{equation}\label{fil:eq:0.30}
 u_{W,a}>D\iff\liminf_N\min_{\mu}\mathsf T^N_\mu>D,\qquad\text{and then}\qquad u_{W,a}=\lim_N\min_{\mu\in\Z/p^a}\mathsf T^N_\mu .
\end{equation}
The same holds for $W=p-1$ and $w=2$ with
$\min_{\mu\in\Z/p^a,\ \beta\in\Fp}\mathsf T^N_{\mu,\beta}$, as long as
$u_{p-1,a}\le pD$. For $W=p-1$ and $3\le w\le\infty$ the module $\mathsf M$ has a
larger socle, and~\eqref{fil:eq:0.29} is used as it stands, as a finite
computation in the group $\mathsf M$ of order at most $p^{\,p+2a-1}$.

(iii) \emph{At and below $D$.} Modulo $\mathfrak p_{\ge W+1}+p^{a+1}\mathfrak p$,
$[\mathfrak g,\mathfrak g]\subseteq I(D)$. So for $0<v\le D$,
$p^ag_W\in I(v)+\mathfrak p_{\ge W+1}+p^{a+1}\mathfrak p$ if and only if
$v\le m^{\rm ab}$. Here $m^{\rm ab}$ is the least break of a character $\chi$ of the
image group $\exp\mathfrak g\subseteq G(\mathfrak q)$ with $\chi(\exp\xi)\ne1$. It is
$+\infty$ if there is no such character, that is, if
$\xi\in[\mathfrak g,\mathfrak g]$, and $-\infty$ if $\xi\notin\mathfrak g$.
Consequently
\begin{equation}\label{fil:eq:0.31}
 u_{W,a}=m^{\rm ab}\quad\text{if }m^{\rm ab}<D,\qquad\text{and}\qquad u_{W,a}\ge D\text{ is given by (i) if }m^{\rm ab}\ge D.
\end{equation}
The value of $m^{\rm ab}$ is as follows.
\begin{itemize}
\item If $2\le W\le p-2$ and a weight $2\le j<W$ appears at depth $a$, then
$m^{\rm ab}=+\infty$. So $u_{W,a}\ge D$, and
$u_{W,a}=\max(D,\lim_N\min_\mu\mathsf T^N_\mu)$.
\item If $2\le W\le p-2$ and no weight $2\le j<W$ appears at depth $a$, then the
image of $\mathfrak g$ lies in the abelian algebra $\Z\tilde g\oplus\Z g_W$, and
$e''$ may be taken as $\exp(X_1\tilde g+X_Wg_W)$ with $X_1,X_W\in O_{a+1}(K)$. For
all $v>0$ this gives
\begin{equation}\label{fil:eq:0.32}
 u_{W,a}=\min_{\lambda\in\Z/p^{a+1}}\operatorname{cond}_{a+1}(X_W+\lambda X_1),
\end{equation}
with $\operatorname{cond}_{a+1}$ as in~\eqref{fil:eq:0.24} below. That formula is
the case $W=2$, $X_1=-\mathcal B$ and $X_2=-\mathcal A/6$.
\item If $W=p-1$ and $2\le w\le\frac{p-1}2$, then $m^{\rm ab}=+\infty$, so
$u_{p-1,a}\ge D$.
\item Let $W=p-1$ and $w=\infty$, and let $j_0\le p-2$ be the least weight
appearing at depth $a$, with $j_0=\infty$ if there is none. Then
$\mathfrak g\subseteq\mathfrak l^\flat=\Z\tilde g\oplus\sum_{j_0\le j\le p-2}\Z p^ag_j\oplus\Z g_{p-1}$,
and $e''$ may be taken in $G(\mathfrak l^\flat\otimes O_M(K))$. Let
$(X_1,X',X_{p-1})\in O_{a+1}(K)\times K\times O_{a+1}(K)$ be the coordinates of its
image in
$\mathfrak l^\flat/[\mathfrak l^\flat,\mathfrak l^\flat]=\Z\tilde g\oplus\Fp\,p^ag_{j_0}\oplus\Z g_{p-1}$,
with no middle term if $j_0=\infty$, and let $\tilde X'\in O(K)$ be any lift of
$X'$. Then
\[
 m^{\rm ab}=\min_{\lambda\in\Z/p^{a+1},\ \beta\in\Fp}\operatorname{cond}_{a+1}\bigl(X_{p-1}+\lambda X_1+\beta\,p^a\tilde X'\bigr).
\]
\item If $W=p-1$ and $\frac{p+1}2\le w\le p-2$, then $m^{\rm ab}$ is defined as
above by the characters of $\exp\mathfrak g$. It is determined by the column
formula~\eqref{fil:eq:0.11} and Corollary~\ref{fil:cor:0.12} as a finite
computation. No closed form in a datum is known
(Problem~\ref{open:prob:filtration}).
\end{itemize}

(iv) \emph{Weight $p-1$, all depths.} Let $a_1$ be the least depth $a\ge1$ such
that a weight at most $p-2$ appears at depth $a-1$. So $a_1=1$ if and only if
$W_0\le p-2$. For $a\le a_1$ the pair $(p-1,a)$ is normal, with $w=\infty$ for
$a<a_1$. If no weight at most $p-2$ ever appears, every pair $(p-1,a)$ is normal
with $w=\infty$, and (i)--(iii) give every jump. If $w(a_1)\le\frac{p-1}2$, then
$u_{p-1,a_1}\ge D$, so $u_{p-1,a}=p^{\,a-a_1}u_{p-1,a_1}$ for $a\ge a_1$
by~\eqref{fil:eq:0.27}, and (i)--(iii) give $u_{p-1,a}$ for all $a\le a_1$. Then
every jump of $g_{p-1}$ is determined.

\emph{The case $W_0=2$.} This holds in particular under (I$'$). The weights
$3\le W\le p-2$ are given by~\eqref{fil:eq:0.28}, and the weight $2$
by~\eqref{fil:eq:0.24}. For the weight $p-1$, if $u^\circ_{p-1}>(1-\frac1p)D$, then
$u_{p-1,a}=p^au^\circ_{p-1}$. Otherwise, that is, if
$u^\circ_{p-1}\le(1-\frac1p)D$ or $g_{p-1}$ has no jump at depth $0$, let
$\Theta_{N,\gamma}=\sum_{W}\vartheta_W(\gamma)g_W$, with $\vartheta_W(\gamma)\in W_2(\Fpbar)$,
be the coefficients of the series~\eqref{fil:eq:0.6} modulo $p^2$. Let
$\mathsf T^N_{\alpha,\beta}$ be the largest $\gamma>D$ such that $\vartheta_j(\gamma)$ is
a unit for some $2\le j\le p-2$ or
$\vartheta_{p-1}(\gamma)\ne\alpha\,\vartheta_1(\gamma)+\beta\,\vartheta_2(\gamma)$ in
$W_2(\Fpbar)$. Then
\begin{equation}\label{fil:eq:0.33}
\begin{gathered}
 u_{p-1,1}=\max\Bigl(D,\ \lim_N\min_{\alpha,\beta\in\Fp}\mathsf T^N_{\alpha,\beta}\Bigr)\in[D,(p-1)D],\\
 u_{p-1,a}=p^{\,a-1}u_{p-1,1}\quad(a\ge1).
\end{gathered}
\end{equation}
The maximum with $D$ is $D$ when $\liminf_N\min\mathsf T^N_{\alpha,\beta}\le D$. Here
$\vartheta_1(\gamma)\in pW_2$ for $\gamma>D$. The elements $\vartheta_1(\gamma)$ and
$\vartheta_2(\gamma)$ are $\Zp^\times$-multiples of the coefficients of $t^{-\gamma}$ in
$\partial\mathcal B+p\,\sigma\partial\mathcal B$ and
$\partial\mathcal A+p\,\sigma\partial\mathcal A$, with $\mathcal A,\mathcal B$ as
in~\eqref{fil:eq:0.24}. The residues $\vartheta_j(\gamma)\bmod p$ are the
coefficients of~\eqref{fil:eq:0.19} up to a triangular change of basis, so
$\mathsf T^N_{\alpha,\beta}\ge\max_{2\le j\le p-2}\mathsf t^N_j$ when this is larger
than $D$. Further $\Theta_N=\Phi_N+p\,\sigma\bigl(\Theta^{(1)}_{N+1}\bigr)$, where
$\Phi_N=\AdW(f_N(e')^{-1})\delta(e')$, computed modulo $p^2$, has only exponents at
most $WD$ in the coefficient of $g_W$, and $\Theta^{(1)}_{N+1}$ is the series of (d)
at period $p$. In particular $u_{p-1,1}\ge\max(D,u^\circ_{p-2})$. The value
$u_{p-1,1}$ depends on the second Witt digits of the coefficients of $g_{p-1}$
and $g_2$ in $\Theta_N$, and not only on $\overline{\Phit}'$, $\bar Q$ and the
Newton data.

\emph{Weight $2$, all jumps.} Let $\kappa\ge1$ and $p\ge5$. This is the case
$W=2$ of~\eqref{fil:eq:0.32}, every pair $(2,a)$ being normal. Put
\begin{gather*}
 \mathcal A=\frac{L^2F_2(g_*)}{p^\kappa}=\sum_{m\ge0}\frac{F_{2,m}}{p^\kappa}\,L^2g_*^{\,m}\in O(K)=W(\Fpbar)((t)),\qquad
 \mathcal B=f_1L\in O(K).
\end{gather*}
For $C=\sum_\gamma c_\gamma t^{-\gamma}\in O(K)$ and $\gamma'>0$ prime to $p$ put
$C^{\rm red}_{\gamma'}=\sum_{n\ge0}\sigma^{-n}(c_{\gamma'p^n})$, and for $a\ge0$
let $\operatorname{cond}_{a+1}(C)$ be $-\infty$ if no $\gamma'$ has
$v_p(C^{\rm red}_{\gamma'})\le a$, and otherwise
\[
 \operatorname{cond}_{a+1}(C)=\max\bigl\{\gamma'p^{\,a-v_p(C^{\rm red}_{\gamma'})}:\ v_p(C^{\rm red}_{\gamma'})\le a\bigr\}.
\]
Then
\begin{equation}\label{fil:eq:0.24}
\begin{gathered}
 u_{2,a}=\min_{\lambda\in\Z/p^{a+1}}\operatorname{cond}_{a+1}(\mathcal A+\lambda\mathcal B),\\
 u_{2,a}=\operatorname{cond}_{a+1}(\mathcal A)\quad\text{if this is not one of }D,Dp,\dots,Dp^a .
\end{gathered}
\end{equation}
\emph{Layers.} For $i\ge0$ put
$\bar Q^{(i)}(y)=\sum_{m<k_{\kappa+i-1}}\bigl(F_{2,m}/p^{\kappa+i}\bmod p\bigr)y^m$, with
$k_{\kappa-1}=\infty$, $b_{-1}=\infty$ and $k_j=0$ for $j\ge\varepsilon$. So
$\bar Q^{(0)}=\bar Q$, and $\ord\bar Q^{(i)}=k_{\kappa+i}$ when $b_i<b_{i-1}$. Put
$\rho^*_i=\operatorname{rp}\bigl(\bar L^2\bar Q^{(i)}\bigr)$ if this is larger than
$2D-b_{i-1}$, and $\rho_i^*=-\infty$ otherwise, with $\operatorname{rp}$ given
by~\eqref{fil:eq:0.21}. Then $\rho_i^*\le2D-b_i$, with equality if and only if
$b_i<\min(b_{i-1},2D)$ and $k_{\kappa+i}\not\equiv2\bmod p$. For every $a\ge0$,
\begin{equation}\label{fil:eq:0.25}
 \operatorname{cond}_{a+1}(\mathcal A)=\max_{0\le i\le a}p^{\,a-i}\rho_i^*
\end{equation}
whenever this is at least $p^{\,a-j}(2D-b_{j-1})$ for every $1\le j\le a$ with
$b_{j-1}<2D$. The condition holds for instance if $\rho^*_i\ge(2D-b_i)/p$ for
every $i<a$ with $b_i<\min(b_{i-1},2D)$, in particular if the weight-two vertices
of index less than $a$ are nondegenerate. So at a degenerate vertex $i$ of
$(2,a)$, where $k_{\kappa+i}\equiv2\bmod p$, the term $p^{a-i}(2D-b_i)$ of
$u_{2,a}$ is replaced by $p^{a-i}\rho_i^*$. This number is computed from the
residues $F_{2,m}/p^{\kappa+i}\bmod p$, $m<k_{\kappa+i-1}$, and from
$\overline{\Phit}'$. When~\eqref{fil:eq:0.25} does not apply,
$\operatorname{cond}_{a+1}(\mathcal A)$ involves the digits of $L$ and $g_*$
beyond the first.
\end{enumerate}
Over $F$, divide the positive jumps by $d$ and insert the tame jump $0$.
\end{theorem}

At degenerate vertices of positive depth, at $\Fp$-dependent ties and at an
edge $b_i=W'D$ excluded by (E), the groups are given by
Theorem~\ref{fil:thm:A}(e) and Corollary~\ref{fil:cor:0.12}, and there the
bound of (a) need not be attained. At depth $0$, part (d) gives the jump.

\begin{example}\label{fil:ex:A4d}
Let $p=5$ and $\Phi=-T^{49}(1-T^4+T^8-T^{12}+T^{16})$, with Teichm\"uller
coefficients. Then $\tau=49$, $D=61$, $d=1$, $\kappa=1$, $\varepsilon=2$ and
$k_0=b_0=4$, and $S_3=y^8+O(y^{12})$. So $u^\circ_3=P_3=175$, below the value
$3D-dk_0=179=\hat\tau_3$ of $u_{3,0}$, while $\mathsf B_3=118+\frac{61}5$. The
Artin--Schreier break of this step over the weight-one field is
$61+5(175-61)=631$. For $\Phi=-T^{49}(1-T^9+T^{18}-T^{27}+T^{36})$ the same
computation gives $k_0=9$ and $P_3=165$. The proofs are at the end of
Section~\ref{fil:sec:A4}.
\end{example}

\begin{example}\label{fil:ex:A4}
Let $p=5$ and $\Phi=T^{24}+T^{84}$. Then $\kappa=1$, $\varepsilon=2$,
$D=119$, $d=4$, $k_1=60$ and $k_2=0$
(Proposition~\ref{grp:prop:3.7D}(3)). So $b_0=240\in(2D,3D)$ and $b_1=0$,
and (I$'$) fails. Here $W_*(0)=3$, $n_2=1$ and $n_3=n_4=0$. The numbers
$u_{2,a}=238\cdot5^{a-1}$ ($a\ge1$), $u_{3,a}=117\cdot5^a$,
$u_{4,a}=236\cdot5^a$ and $u_{1,a}=119\cdot5^a$ are pairwise distinct. All
vertices are nondegenerate: the vertex with $k=60$ has $c=0$, and the other
has $k=0$. So (N) holds with $M'=p$. By Theorem~\ref{fil:thm:A.4}(b) the
image of $\Gamma_K$ in $\mathcal J$ is
$\exp(\Zp\ell_1\oplus p^2\Zp\ell_2\oplus p\Zp\ell_3\oplus\Zp\ell_4)$, of
index $p$, in agreement with Proposition~\ref{grp:prop:3.7D}(3), and
$I(v)=\Lambda(v)$ for all $v>0$.
\end{example}

\subsubsection*{The first layer, beyond the class-$(p-1)$ range}

\begin{theorem}\label{fil:thm:B}
In case \textup{(Z)} or \textup{(C)}, let $1\le K\le p-1$.
\begin{enumerate}
\item If the step $K_K/K_{K-1}$ is nontrivial, then $j_K\le KD$.
\item If $\bar\xi_K(\psi_\tau)\ne0$, that is
$\binom{1-1/\tau}{K+1}\not\equiv0\bmod p$, the step is nontrivial and
$j_K=KD$.
\item If $\bar\xi_K(\psi_\tau)=0$, the step is trivial or $j_K<KD$.
\end{enumerate}
If moreover $\bar\xi_j\ne0$ for all $j<K$, the same holds for $K\le p+1$.
Hence, if $\bar\xi_j\ne0$ for all $j\le k$ with $k\le p+1$, then
$\Gal(K_k/K)\cong\Nott(\Fp)/\Nott_{(k+1)}(\Fp)$, and its upper ramification
groups are the images of the $\Nott_{(\lceil v/D\rceil)}$.
\end{theorem}

For $K\le p-1$ this is contained in Theorems~\ref{fil:thm:A.3}
and~\ref{fil:thm:A.4}. The weights $p$ and $p+1$ are reached by the
differential argument of Section~\ref{fil:sec:B}. The weight $p+1$ lies
beyond the class-$(p-1)$ range of Abrashkin's theory.

\subsubsection*{Exceptional weights}
The next two theorems treat the exceptional weights, first for monomials and
then at the first exceptional weight in general.

\begin{theorem}[monomials]\label{fil:thm:C.1}
Let $\Phi=[a_\tau]T^\tau$ in case \textup{(Z)}, so $\kappa=\varepsilon\ge0$,
and let $c_\varkappa$, $\valW(\varkappa)$ be as in
Section~\ref{fil:sec:0}. For every $M\ge1$ and $v>0$, $I(v)$ is the ideal of
$\mathfrak p_M$ generated by
\begin{equation}\label{fil:eq:0.7}
 p^mc_\varkappa\,\ell_{|\varkappa|},\qquad m\ge0,\
 \varkappa=(\varkappa_0\ge1,\varkappa_1,\varkappa_2,\dots)\ \text{finite},\
 |\varkappa|\le p-1,\ Dp^m\valW(\varkappa)\ge v .
\end{equation}
Explicitly, $I(v)=\bigoplus_{W=1}^{p-1}p^{e_W+a_W(v)}\ell_W$ with
$a_W(v)=\#\{a\ge0:\ p^au_W<v\}$. That is, $g_W$ has the jumps
$u_{W,a}=p^au_W$, where $u_1=D$ and, for $W\ge2$,
\begin{equation}\label{fil:eq:0.8}
 u_W=D\cdot\max\bigl(\mu_W,\ u_{W-1}/D\bigr),\qquad
 \mu_W=\max\{\valW(\varkappa):\ |\varkappa|=W,\ v_p(c_\varkappa)=e_W\},
\end{equation}
with $\max\emptyset=-\infty$. If $W$ is not exceptional, that is
$v_p(\xi_W(\psi_\tau))=e_W$, then $u_W=WD$. So $u_W=WD$ for all $W\le p-1$
if $\kappa\ge1$, and $u_2=2D$ if $\kappa=0$. The exponents $e_W+a_W(v)$ are
nonincreasing in $W\ge2$, so $\exp I(v)=\{c_k\in
p^{e_{k+1}+a_{k+1}(v)}\Zp,\ k\le p-2\}$ in label coordinates
(Lemma~\ref{fil:lem:0.2}). For $\kappa=0$ this is
$\{b_W\in p^{a_W(v)}\Zp\}$. For $\kappa=0$, at the first exceptional weight
$M_0$, where $3\le M_0\le p-1$, one has $u_{M_0}=(M_0-1+\frac1p)D\notin\Z$.
\end{theorem}

\begin{theorem}[the first exceptional weight]\label{fil:thm:C.2}
Assume the situation of Theorem~\ref{fil:thm:A.1} with $\mathfrak p=\cL$, and
let $3\le M_0\le p-1$ be the first exceptional weight of $\psi_\tau$. Let
$u_{M_0}$ be the largest $v$ with
$I(v)\not\subseteq\cL_{\ge M_0+1}+p\cL$. Let $\gamma_0$ be the largest
$\gamma$ such that the coefficient of $t^{-\gamma}\ell_{M_0}$ in
$\delta(e')\bmod p$ is nonzero, with $\gamma_0=-\infty$ if there is none. Then
$\gamma_0<M_0D$ is an integer, and
\[
 u_{M_0}=\max\Bigl(\bigl(M_0-1+\tfrac1p\bigr)D,\ \gamma_0\Bigr).
\]
For monomials $\gamma_0=-\infty$.
\end{theorem}

For $\kappa=\varepsilon\ge1$ no weight below $p$ is exceptional, by
Theorem~\ref{fil:thm:A.4}(c). So in case (Z) Theorem~\ref{fil:thm:C.2}
concerns $\kappa=0$. The number $\gamma_0$ has a closed form.

\begin{theorem}[The top coefficient of $\delta(e')$]\label{fil:thm:C.4}
Assume case \textup{(Z)}, with any $\kappa$. Let $\overline{\Phit}$ be the
reduction of $\Phit$,
$\bar\psi_y(w)=\bigl(\overline{\Phit}(y(1+w))-\overline{\Phit}(y)\bigr)/\bigl(y\overline{\Phit}'(y)\bigr)\in\Fq[[y]][w]$,
and
\begin{equation}\label{fil:eq:0.15}
 \bar{\mathsf v}_K(y)=[X^{K+1}]\,\bigl(\bar\psi_y'\circ\bar\psi_y^{-1}\bigr)(X)\in\Fq[[y]]\qquad(1\le K\le p-1).
\end{equation}
With $y$, $X$ and $\bar L$ as in Theorem~\ref{fil:thm:A.4}(d), the coefficient
of $\ell_K$ in $\delta(e')$ reduces modulo $p$ to
$d\,\frac Xy\,\bar L^K\,\bar{\mathsf v}_K(y)$. Hence its top exponent is
$KD-d\ord_y\bar{\mathsf v}_K$, with $\bar{\mathsf v}_K(0)=-\bar\xi_K(\psi_\tau)$, and in
Theorem~\ref{fil:thm:C.2}
\[
 \gamma_0=M_0D-d\ord_y\bar{\mathsf v}_{M_0}.
\]
Write $\Phit=\tilde a\,T^\tau\bigl(1+\sum_{j\ge1}\mathsf a_jT^j\bigr)$, with any
lift, only the residues $\bar{\mathsf a}_j$ mattering. Let $j_1=\min\{j:\bar{\mathsf a}_j\ne0\}$,
$\theta=1-\frac1\tau$, and $\mathsf b_K(e)=\binom{\theta+e}{K+1}\in\Zp$ for
$e\in\Z[\frac1\tau]$. Then modulo $p$
\begin{equation}\label{fil:eq:0.16}
\begin{multlined}
 [y^j]\,\bar{\mathsf v}_K=\tau^{K-1}\Bigl((j+1)\tau\,\mathsf b_K(\tfrac j\tau)-(\tau+j)\,\mathsf b_K(0)\\
 -j(\tau-1)\,\mathsf b_K(-1)\Bigr)\mathsf a_j\qquad(1\le j<2j_1),
\end{multlined}
\end{equation}
and $[y^{2j_1}]\bar{\mathsf v}_K$ is~\eqref{fil:eq:0.16} with $j=2j_1$ plus
$\tau^{K+1}\mathsf a_{j_1}^2\sum_e\mathsf A_e\,\mathsf b_K(e)$, where, with $j=j_1$ and
$\mathsf c=\frac{\tau+j}\tau$,
\begin{equation}\label{fil:eq:0.17}
\begin{gathered}
 \mathsf A_{2j/\tau}=\tfrac{\theta(\theta-1)}2-\tfrac{\mathsf cj}\tau,\qquad
 \mathsf A_{j/\tau}=\mathsf c\bigl(2\theta-\theta^2+\mathsf c(\tfrac j\tau-1)\bigr),\qquad
 \mathsf A_{j/\tau-1}=\tfrac{\theta(\theta-1)j}\tau-\tfrac{\mathsf cj^2}{\tau^2},\\
 \mathsf A_{-2}=\tfrac{\theta(\theta-1)j^2}{2\tau^2},\qquad
 \mathsf A_{-1}=\tfrac{\mathsf c\theta j(2-\theta)}\tau,\qquad
 \mathsf A_0=\tfrac{\mathsf c^2(\theta-1)(\theta-2)}2 .
\end{gathered}
\end{equation}
If $\kappa=0$ and $M_0=m=\theta_0\le p-2$, then at $K=M_0$ one has
$\mathsf b_K(0)\equiv\mathsf b_K(-1)\equiv\mathsf b_K(-2)\equiv0$, and
$\mathsf b_K(e)\equiv\binom{r(e)}{m+1}$ with $r(e)\in\{0,\dots,p-1\}$ the residue
of $\theta+e$. So $[y^j]\bar{\mathsf v}_{M_0}=(j+1)\tau^m\binom{r_j}{m+1}\bar{\mathsf a}_j$
for $j<2j_1$, where $r_j\equiv m+j(1-m)$. It is nonzero if and only if
$\bar{\mathsf a}_j\ne0$, $j\not\equiv-1\bmod p$ and $r_j\ge m+1$. In particular
$r_1=1$, so a gap $j_1=1$ never gives $\gamma_0=M_0D-d$.
\end{theorem}

For $\kappa\ge1$ and $2\le K\le p-2$ the coefficient of $\ell_K$ lies in
$p^\kappa$, so $\bar{\mathsf v}_K=0$ there, and Theorem~\ref{fil:thm:C.4} is
informative only for $\kappa=0$ or $K\in\{1,p-1\}$.

\begin{example}\label{fil:ex:C4}
Let $p=5$ and $\tau=7$, so $m=3$, $1-m\equiv3$, $D=17$, $d=2$ and
$\frac{11}5D=37.4$.
\begin{enumerate}
\item For $\Phi=3T^7+T^8$, $\bar{\mathsf a}_1=2$ and $j_1=1$, and
$[y]\bar{\mathsf v}_3=0$. At $y^2$ only $\mathsf b_3(2/\tau)\equiv\binom44=1$ survives,
since $\mathsf b_3(1/\tau)\equiv\binom14=0$ and $\mathsf b_3(1/\tau-1)\equiv\binom04=0$,
and $\mathsf A_{2/\tau}=-\frac{3\tau+1}{2\tau^2}$. So
$[y^2]\bar{\mathsf v}_3=-\frac{\tau^2(3\tau+1)}2\bar{\mathsf a}_1^2\equiv4\ne0$, and
$\gamma_0=51-4=47>\frac{11}5D$. So $u_3=47$.
\item For $\Phi=3T^7+T^9$, $j_1=2$ and $r_2=4$, so
$[y^2]\bar{\mathsf v}_3=3\tau^3\bar{\mathsf a}_2\equiv3\ne0$ and $\gamma_0=47$.
\item For $\Phi=3T^7+2T^{10}$, $\bar{\mathsf v}_3\in\F_5[[y^3]]$ and $r_3=2$. At
$y^6$ the residues $r(6/\tau)=1$, $r(3/\tau)=2$ and $r(3/\tau-1)=1$ are less
than $4$. So $\ord\bar{\mathsf v}_3\ge9$, $\gamma_0\le51-18<37.4$, and
$u_3=\frac{11}5D=\frac{187}5$.
\end{enumerate}
\end{example}

\begin{remark}\label{fil:rem:C.3}
In~\eqref{fil:eq:0.8} the admissible sequences $\varkappa$ may place several
generators on one level. The level operator $a(K,k)$ is the coefficient of
$L_j^k$ in the pushforward by $\psi_{L_j}$. It contains
$\frac1{k!}\adW(\ell_1)^k$ and all other products of total weight $k$, not
only single brackets. Restricting to one bracket $[\cdots[V_{K_0},\ell_{K_1}],
\dots]$ per level gives wrong values. For $\Phi=T^{12}$ and $p=5$ it gives
$2+\frac15+\frac1{25}=\frac{56}{25}$ at weight $4$, while
$u_4/D=2+\frac25=\frac{12}5$ from $\varkappa=(2,2)$, since
$a(2,2)\not\equiv0\bmod5$. For $\Phi=T^3$ and $p=7$ it gives
$\frac{106}{49}$ at weight $4$, while $u_4/D=\frac{16}7$. It can also be too
large: for $\Phi=T^{12}$ and $p=7$ at weight $6$ it gives $4+\frac27=\frac{30}7$,
while $a(4,2)\equiv0\bmod7$, the best admissible sequence is $(4,1,1)$, and
$u_6/D=\frac{204}{49}$. Together with the propagation $u_W\ge u_{W-1}$,
\eqref{fil:eq:0.8} is the correct rule. For $\kappa=0$ and a first exceptional
weight $M_0\le p-1$, the candidate $\{b_K\in p^{a_K(v)}\Zp\ \text{for all}\
K\}$ with $a_K(v)=\#\{a:\ KDp^a<v\}$ is false
(Theorem~\ref{fil:thm:A.3}(3) with $W=M_0$), and the upper jumps of the closure
are not integers in general.
\end{remark}

\subsubsection*{Composites of branches and normal closures}
Work in case (Z), with $\kappa\ge0$. Fix a departure $\ell\ge1$ and $r\ge1$.
The branches of departure $\ell$ and length $2\ell+r$ are labelled by
$z\in p^\ell\Zp^\times\bmod p^{2\ell+r}$ (Theorem~\ref{grp:thm:main}). Put
$\omega=p^{-\ell}z\in\Zp^\times\bmod p^{\ell+r}$. Let $X$ be a nonempty set
of such branches and $K(X)$ the composite of the corresponding fields over
$K$. For $X$ a ball $\omega_0+p^\ell\Zp$ this is the normal closure of $M_r$.
Let $x_0,x_1,\dots$ be a $p$-ordering of $X$ in the coordinate $\omega$, and
$\nu_n(X)=v_p\prod_{i<n}(x_n-x_i)$, with $\nu_n=\infty$ for $n\ge|X|$. Put
$X^*=\bigcup_{\omega\in X}(\omega+p^\ell\Zp)$ at the same precision. For
$v>0$ let $J_X(v)$ be the size of the orbit of the tuple of the branches in
$X$ under $\Gamma_K^v$, and put $J_X(0^+)=[K(X):K]$.

\begin{theorem}\label{fil:thm:E}
\leavevmode
\begin{enumerate}
\item The normal closure of $K(X)$ over $K$ is $K(X^*)$. Its upper group at
$v>0$ has order $J_{X^*}(v)$, and its largest upper jump is $Dp^{r-1}$. Over
$F$ use the union of the tame rotations of $X^*$, divide the positive jumps
by $d$, and include the tame part of order $d$.
\item In the valuation of $K$,
\[
 v_K(\mathfrak D_{K(X)/K})=1-J_X(0^+)^{-1}+\int_0^\infty\bigl(1-J_X(v)^{-1}\bigr)\,dv .
\]
\item Let $r\le p\ell$. Let $C(v)$ be the matrix of the columns
of~\eqref{fil:eq:0.11} for $w=p$, in the $g_W$ basis and without a period
block, and put
\[
 A_X(v)=\bigl(p^{(W-1)\ell+e_W}x^{W-1}\bigr)_{x\in X,\,1\le W\le p}\ C(v).
\]
With $\delta_i$ the minimum valuation of an $i$-rowed square minor, where
$\delta_0=0$ and $\delta_i=\infty$ if there is no nonzero such minor,
\begin{equation}\label{fil:eq:0.13}
 \log_pJ_X(v)=\max_{0\le i\le p}\bigl(ir-\delta_i(A_X(v))\bigr),
\end{equation}
including $v=0^+$. For a ball it suffices to take for $X$ the first $p$
consecutive values of its integral parameter. The jumps of $K(X^*)$ are the
drops of~\eqref{fil:eq:0.13} on $X^*$, with multiplicity.
\item Let $1\le r\le(p-1)\ell$. Assume one of the following: \textup{(N$_1$)},
for instance $\kappa=\varepsilon\ge1$; or $dk_0=D$ with $\varpi\alpha\notin\Fp$;
or $\Phi$ is a monomial; or $\kappa=0$ and $r\le(M'-1)\ell$. Put
$a_W(v)=\#\{a\ge0:\ u_{W,a}<v\}$, with $u_{W,a}=p^au_W$ of
Theorem~\ref{fil:thm:C.1} for monomials, and otherwise $u_{1,a}=Dp^a$ and
$u_{W,a}=p^a(WD-dk_0)$ for $W\ge2$, where $k_0=0$ if $\kappa=\varepsilon$ or
$\kappa=0$. Put $n_W(v)=e_W+a_W(v)$. Then for every $v>0$ the orbit
displacements on $X$ are the restrictions modulo $p^r$ of the functions in
the lattice $\Lambda_v=\bigoplus_{k=0}^{p-2}p^{k\ell+n_{k+1}(v)}\Zp\,\omega^k$,
and
\begin{equation}\label{fil:eq:0.9}
 \log_pJ_X(v)=\sum_{n=0}^{p-2}\max\bigl(0,\ r-n\ell-\nu_n(X)-e_{n+1}-a_{n+1}(v)\bigr),
\end{equation}
with one exception. If $\kappa=1$, $p\ge5$, $\ell=1$, $r=p-1$ and
$u_{p-2,0}<v\le u_{p-1,0}$, the summand $n=p-2$ of~\eqref{fil:eq:0.9} is
replaced by $1$ if $X$ meets at least $m^*$ residue classes modulo $p$, and by
$0$ otherwise. Here $m^*=p-2$, except that $m^*=2$ if $p=5$ and
$v>5u_{2,0}$, a subcase that occurs only for $\frac32D<dk_0<\frac85D$.
Formula~\eqref{fil:eq:0.9} itself gives $1$ there if and only if $X$ meets
all $p-1$ classes.
\end{enumerate}
\end{theorem}

In part (4), for the normal closure of $M_r$ one has $\nu_n=n\ell$, the
exception does not occur, and the exponent is
$\sum_n\max(0,r-2n\ell-e_{n+1}-a_{n+1}(v))$. At $v\to0^+$ this is the order
of Theorem~\ref{grp:thm:main}. For the composite of all branches of departure
$\ell$ one has $\nu_n=0$ for $n\le p-2$. Outside the exception and for
$X=X^*$, the upper jumps of $K(X)/K$ are the $u_{n+1,a}$ with
$0\le a<r-n\ell-\nu_n(X)-e_{n+1}$, counted once per pair. Nonintegral jumps
occur as soon as an exceptional weight $n+1$ has $r>n\ell+\nu_n$. The largest
jump is $Dp^{r-1}$ for every $X$. Under (N) with $M'=p$ alone, with several
vertices, the orbit displacements are still the restrictions of $\Lambda_v$
to $X$ modulo $p^r$, with the $u_{W,a}$ of Section~\ref{fil:sec:0},
and~\eqref{fil:eq:0.9} holds for every $v$ for which the numbers
$\min(k\ell+n_{k+1}(v),r)$, $0\le k\le p-2$, are nondecreasing in $k$.

\subsection{Differentials of a Lang trivialization}\label{fil:sec:1}

The first layer and the chain statements are proved by computing the
differential of each Artin--Schreier source. This subsection gives the
differential of the Lang trivialization and three facts on central steps.

Let $E$ be a separable algebraic extension of $K$, so that
$\Omega_E=E\,du$. For $a\ge0$ let $\partial_a:W(E)\to\Omega_E$,
$\partial_aT=\sum_{i\le a}T_i^{p^{a-i}-1}dT_i$, be the ghost differential of
Lemma~\ref{crit:lem:1.1} and Section~\ref{gen:sec:3.4}. It is additive and
satisfies $\partial_a(ST)=S_0^{p^a}\partial_aT+T_0^{p^a}\partial_aS$,
$\partial_a\circ\sigma=0$ and $\partial_a(pT)=0$. So $\partial_a$ is a
derivation of $W(E)$ into $\Omega_E$, regarded as a $W(E)$-module through
$T\mapsto T_0^{p^a}$, and it kills $\sigma W(E)$. Extend it coefficientwise
to formal series in $R^{-1}$.

\begin{lemma}\label{fil:lem:1.1}
Let $G\in\NhatW(W(E))$ and $\Lambda'=R+\sum_{k\ge0}H_kR^{-k}$ with
$H_k\in W(E)$ and $\sigma\Lambda'=\Lambda'\circ G$. Write
$\partial_aG\circ G^{-1}=-\sum_{j\ge1}\omega_jS^{1-j}$. Then
\begin{equation}\label{fil:eq:1.1}
\begin{gathered}
 \partial_a\Lambda'=-\Lambda'_S\cdot\bigl(\partial_aG\circ G^{-1}\bigr),\\
 \partial_aH_k=\omega_{k+1}-\sum_{i+j=k,\ i,j\ge1}i\,H_{i,0}^{\,p^a}\,\omega_j .
\end{gathered}
\end{equation}
For $G=R-\sum_jf_jL^jR^{1-j}$,
\begin{equation}\label{fil:eq:1.2}
 \omega_j=\bigl(\xi_j(\psi)_0\,L_0^{\,j-1}\bigr)^{p^a}\,\partial_aL
 +\sum_{i\le j}\bigl(c_{j,i}L^j\bigr)_0^{p^a}\,\partial_af_i,
\end{equation}
with $\xi_j$ as in~\eqref{fil:eq:0.2} and $c_{j,i}$ polynomials in the $f$'s.
\end{lemma}

\begin{proof}
Apply $\partial_a$ to $\sigma\Lambda'=\Lambda'\circ G$. The left side is
killed, and the chain rule for a derivation gives
$0=(\partial_a\Lambda')\circ G+(\Lambda'_R\circ G)\,\partial_aG$. Composing
with $G^{-1}$ gives the first identity. Here
$\Lambda'_S=1-\sum_{i\ge1}iH_iS^{-i-1}$, and the coefficient of $S^{-k}$ in
$(1-\sum_iiH_iS^{-i-1})(\sum_j\omega_jS^{1-j})$ is the right side
of~\eqref{fil:eq:1.1}, the product rule turning $H_i$ into $H_{i,0}^{p^a}$.
For~\eqref{fil:eq:1.2},
\[
 \partial_aG=-\sum_j\Bigl(\bigl(jf_jL^{j-1}\bigr)_0^{p^a}\partial_aL
 +\bigl(L^j\bigr)_0^{p^a}\partial_af_j\Bigr)R^{1-j}.
\]
With $w=L/R$ and $S=G(R)=L/\psi(w)$ one has
$\sum_jjf_jL^{j-1}R^{1-j}=-\partial_LG=(w\psi'(w)-\psi(w))/\psi(w)^2
=\sum_K\xi_K(L/S)^{K-1}$ by~\eqref{fil:eq:0.2}.
\end{proof}

\begin{lemma}[reduced pole]\label{fil:lem:1.2}
Let $E'=k((\pi))$ with $k$ perfect, and let $A\in E'$ have raw pole at most
$P$. Let $n_0$ be the largest pole order of a term of $A$ with exponent prime
to $p$, with $n_0=0$ if there is none. So $dA/d\pi$ has pole $n_0+1$ if
$n_0>0$ and is regular otherwise. Then the reduced pole $b(A)$ satisfies
$b(A)\le\max(n_0,P/p)$. If $n_0>P/p$, then $b(A)=n_0$.
\end{lemma}

\begin{proof}
Replacing each term $c\pi^{-pn}$ with $pn>n_0$ by $c^{1/p}\pi^{-n}$ changes
$A$ by an element of $\wp(E')$. It leaves an element of pole at most
$\max(n_0,P/p)$. The last assertion is Lemma~\ref{gen:lem:1.4}.
\end{proof}

\begin{lemma}[central steps]\label{fil:lem:1.3}
Let $E/K$ be a finite Galois totally ramified $p$-extension, $E'=E(z)$ with
$z^p-z=A\in E$, such that $E'/K$ is Galois and $Z=\Gal(E'/E)$ has order
$p$. Let $b$ be the break of $E'/E$, the reduced pole of $A$ in $E$. Then
the largest $v$ with $Z\subseteq\Gal(E'/K)^v$ is $\varphi_{E/K}(b)$. If
$w\ge u_{\max}(E/K)$, the largest upper jump of $E/K$, then
$\psi_{E/K}(w)=e_Ew-(\mathfrak d_{E/K}-e_E+1)$, where $\mathfrak d$ is the
different exponent. For all $w\ge0$,
$\psi_{E/K}(w)\ge e_Ew-(\mathfrak d_{E/K}-e_E+1)$. If a differential of $E$
has the form $\beta\,du$ with $v_K(\beta)=-(w+1)$, the valuation of $K$
extended to $E$, then its pole with respect to $d\pi_E$ is
$e_Ew-(\mathfrak d_{E/K}-e_E+1)+1$.
\end{lemma}

\begin{proof}
For the lower numbering of $G=\Gal(E'/K)$ one has $Z\cap G_i=Z_i$. So
$Z\subseteq G_i$ if and only if $i\le b$, and $Z\subseteq G^v$ if and only if
$\psi_{E'/K}(v)\le b$, that is,
$v\le\varphi_{E/K}(\varphi_{E'/E}(b))=\varphi_{E/K}(b)$. Next
$\psi_{E/K}(w)=\int_0^w(G^0:G^s)\,ds$, and
$\mathfrak d_{E/K}=e_E-1+\int_0^\infty(e_E-(G^0:G^s))\,ds$, the different
written as the integral of $|G_x|-1$ in upper numbering. This gives the
formula for $w\ge u_{\max}$. The function $\psi$ is convex with slopes at
most $e_E$, so it lies above its last affine piece. Finally
$v_E(du/d\pi_E)=\mathfrak d_{E/K}$.
\end{proof}

\begin{lemma}[chains of central steps]\label{fil:lem:1.4}
Let $Q$ be a finite $p$-group with an upper filtration compatible with
quotients. Let $1=Q_0\subset Q_1\subset\dots\subset Q_n=Q$ be normal
subgroups with $Q_i/Q_{i-1}$ central of order $p$ in $Q/Q_{i-1}$, and let
$j_i$ be the largest $v$ with $Q_i/Q_{i-1}\subseteq(Q/Q_{i-1})^v$.
\begin{enumerate}
\item[(a)] If $v>j_i$ then $Q^v\cap Q_i\subseteq Q_{i-1}$, and if $v\le j_i$
then $Q_i=(Q^v\cap Q_i)Q_{i-1}$. Hence $|Q^v|=p^{\#\{i:\ j_i\ge v\}}$, and
the upper jumps of $Q$ are the $j_i$.
\item[(b)] If $j_1>j_2>\dots>j_n$, then $Q^v=Q_i$ for $j_{i+1}<v\le j_i$,
with $j_{n+1}=-\infty$ and $j_0=\infty$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $v>j_i$, then $(Q^v\cap Q_i)Q_{i-1}/Q_{i-1}\subseteq
(Q/Q_{i-1})^v\cap Q_i/Q_{i-1}=1$. If $v\le j_i$, then
$Q_i\subseteq Q^vQ_{i-1}$. An equality $g=hq$ with $h\in Q^v$,
$q\in Q_{i-1}$ and $g\in Q_i$ forces $h\in Q_i$. So
$|Q^v\cap Q_i|/|Q^v\cap Q_{i-1}|$ is $1$ or $p$ accordingly. (b) For $i'>i$
one has $j_{i'}<v$. So $Q^v=Q^v\cap Q_n\subseteq Q_{n-1}$, and inductively
$Q^v\subseteq Q_i$. Since $|Q^v|=p^i=|Q_i|$, equality holds.
\end{proof}

\Needspace{8\baselineskip}
\subsection{The chains}\label{fil:sec:chains}

\subsubsection*{Depth zero}
Reduce $\gamma\Lambda=\eta_\gamma\circ\Lambda$ modulo $p$. Then
$\Lambda\bmod p$ solves the Lang equation of $G\bmod p\in\NhatW(K)$. In case
(C) this uses that $L\equiv[\lambda]/g_*\bmod p$ is fixed by $\Gamma_K$
(Section~\ref{crit:sec:inertia}). So $\gamma\mapsto\bar\eta_\gamma\in\NhatW(\Fp)$ is
a homomorphism of $\Gamma_K$, and $\gamma h_{k,0}=h_{k,0}+c_k(\bar\eta_\gamma)
+(\text{terms in the }c_j,\ j<k)$. The field $K_j$ is the fixed field of the
preimage of $\{\eta\equiv R\bmod R^{-j}\}$. So $K_j/K$ is Galois and
$K_j/K_{j-1}$ is central of degree $1$ or $p$. In zeroth coordinates
\eqref{fil:eq:0.1} reads
\begin{equation}\label{fil:eq:2.1}
 H_{k,0}^p-H_{k,0}=\Sigma_{k,0}=-\tilde f_{k+1}x^{k+1}
 +\sum_{1\le i<k}\tilde q_{k,i}H_{i,0}x^{k-i},\qquad \tilde f_j,\tilde q_{k,i}\in O .
\end{equation}
In case (Z), $\tilde f_j=f_{j,0}$. In case (C), $f_{j,0}L_0^j=\tilde f_jx^j$
with $\tilde f_j=(\pi/y_0)^jf_{j,0}$. Indeed $f_{j,0}$ is isobaric of weight
$j$ in the $\bar\gamma_i=y^{i-1}D^{(i)}\tilde\Phi/\tilde\Phi'$, which have
weight $i-1$. Further $(\pi/y_0)^{i-1}\bar\gamma_i\in O$ with value
$\binom{\mu+1}{i}/(\mu+1)$ at $\pi=0$, since $D^{(i)}\tilde\Phi$ has order
exactly $\mu+1-i$ with leading coefficient proportional to $\binom{\mu+1}{i}$
for $i\le\mu+1$, and order at least $0$ otherwise
(Section~\ref{crit:sec:departure}). So \eqref{fil:eq:2.1} is the system of the
series $\tilde\psi(w)=\sum_i(\pi/y_0)^{i-1}\bar\gamma_iw^i\in O[[w]]$ with
scaling parameter $x$, and $\tilde\psi(0)=\psi_{\mu+1}$. In case (Z),
$\psi(0)=\psi_\tau$. In both cases $x\in K$ has pole exactly $D$ and
$p\nmid D$. So $dx=\beta\,du$ with $v_K(\beta)=-(D+1)$, and $dc$ is regular
for $c\in O$.

\subsubsection*{All depths, case (Z)}
Here $G\in\NhatW(W(K))$, $\Gamma_K\to\NhatW(\Zp)$, and
$\gamma h_k=h_k+c_k(\eta_\gamma)+\sum_{j<k}c_j(\eta_\gamma)(\cdots)$. The
subgroups
\[
\begin{aligned}
 \tilde S_{(K',a)}&=\{\eta:\ c_{i-1}\in p^{a+1}\Zp\ (i<K'),\
 c_{i-1}\in p^a\Zp\ (K'\le i\le k)\}\\
 &\supset\tilde S'_{(K',a)}=\tilde S_{(K'+1,a)},
\end{aligned}
\]
with $\tilde S_{(k+1,a)}=\tilde S_{(1,a+1)}$, are normal in $\NhatW(\Zp)$.
Indeed the coefficient $c_{K-1}$ of a product or of a conjugate is the sum of
the $c_{K-1}$ of the factors and of terms each containing a factor $c_{i-1}$,
$i<K$, of one of them, and the required depth is nonincreasing in the
weight. Their fixed fields are the $\tilde E_{(K',a)}$. The quotient
$\tilde S/\tilde S'$ is central in the quotient by $\tilde S'$ and has order
at most $p$. The same remark shows that the sets~\eqref{fil:eq:0.4} are normal
subgroups and do not depend on the choice of weighted-homogeneous
coordinates, $c_{K-1}$ or $b_K$.

\subsubsection*{Pole bounds}
Normalize by $v_K$. Say that a Witt vector has \emph{pole bound} $c$ if its
coordinate of index $a$ has pole at most $cp^a$ for every $a$. In case (Z),
$L$ has pole bound $D$ and $f_j,q_{k,i}\in W(O)$ have pole bound $0$. By
induction on $k$, $\Sigma_k$ has pole bound $(k+1)D$ and $H_k$ has pole bound
$(k+1)D/p$. Indeed, suppose $H_k$ has pole bound $c/p$ through the coordinate
$a-1$, where $c=(k+1)D$. The coordinate $a$ of
$(\sigma H_k-H_k)-(\sigma H_{k,<a}-H_{k,<a})$ is $H_{k,a}^p-H_{k,a}$, and
\begin{equation}\label{fil:eq:2.2}
 H_{k,a}^p-H_{k,a}=B_{k,a}:=\text{coordinate }a\text{ of }
 \Sigma_k-(\sigma H_{k,<a}-H_{k,<a})
\end{equation}
has pole at most $cp^a$. So $H_{k,a}$ has pole at most $cp^{a-1}$. One has
$B_{k,a}\in\tilde E_{(k+1,a)}$. The depth-zero statement, that $H_{k,0}$ has
pole at most $(k+1)D/p$ and $\Sigma_{k,0}$ has pole at most $(k+1)D$, holds in
case (C) as well, by~\eqref{fil:eq:2.1}.

\subsubsection*{The differential of the source}
The next lemma computes the differential of an Artin--Schreier source and
identifies its leading term.

\begin{lemma}\label{fil:lem:2.4}
In the situation of~\eqref{fil:eq:2.2} in case \textup{(Z)}, or at depth
$a=0$ in case \textup{(C)}, put $K'=k+1$. Then
\[
 dB_{k,a}=-\bar\xi_{K'}(\psi_\tau)^{p^a}\bigl(x^{K'-1}\bigr)^{p^a}\partial_aL
 +(\text{terms }\beta\,du\text{ with }v_K(\beta)>-(K'Dp^a+1)),
\]
and $\partial_aL=\beta_a\,du$ with $v_K(\beta_a)=-(Dp^a+1)$ exactly. At depth
$0$ in case \textup{(C)} read $\partial_0L=dx$. Hence $dB_{k,a}=\beta\,du$
with $v_K(\beta)=-(K'Dp^a+1)$ if $\bar\xi_{K'}\ne0$, and
$v_K(\beta)>-(K'Dp^a+1)$ if $\bar\xi_{K'}=0$.
\end{lemma}

\begin{proof}
By~\eqref{fil:eq:2.2}, $dB_{k,a}=d(H_{k,a}^p-H_{k,a})=-dH_{k,a}$, and
$dH_{k,a}=\partial_aH_k-\sum_{i<a}H_{k,i}^{p^{a-i}-1}dH_{k,i}$. By induction
on $a$, $dH_{k,i}$ has pole at most $K'Dp^i+1$. So the subtracted term of
index $i$ has pole at most
\[
 \frac{K'D}{p}(p^a-p^i)+K'Dp^i+1\le K'Dp^{a-1}\Bigl(2-\frac1p\Bigr)+1<K'Dp^a+1 .
\]
By Lemma~\ref{fil:lem:1.1},
$\partial_aH_k=\omega_{K'}-\sum_{i+j=k}iH_{i,0}^{p^a}\omega_j$.
In~\eqref{fil:eq:1.2},
$\partial_aL=U_0^{p^a}C^{p^a-1}dC+C^{p^a}\partial_aU$ has pole exactly
$Dp^a+1$ (Section~\ref{gen:sec:3.4}, using $p\nmid D$). The differentials
$\partial_af_i$ are regular, and $L_0^j$ has pole $jD$. So $\omega_j$ has pole
at most $jDp^a+1$, and
$\omega_{K'}\equiv(\xi_{K'}(\psi)_0)^{p^a}x^{(K'-1)p^a}\partial_aL$ modulo
terms of pole at most $K'Dp^a$. The function $\xi_{K'}(\psi)_0\in O$ has value
$\bar\xi_{K'}(\psi_\tau)$ at the closed point, and its nonconstant part lowers
the pole by at least $dp^a$. Finally $H_{i,0}^{p^a}\omega_j$, with $i+j=k$ and
$i\ge1$, has pole at most
$\bigl(\frac{i+1}p+K'-1-i\bigr)Dp^a+1<K'Dp^a+1$, because $j=K'-1-i$ and
$\frac{i+1}p<i+1$. In case (C) at depth $0$ the same computation applies
to~\eqref{fil:eq:2.1} with $\tilde\psi$ and $x$ in place of $\psi$ and $L$,
using Lemma~\ref{fil:lem:1.1} over $E$ itself with $\partial_0=d$ and $\sigma$
the $p$-th power map.
\end{proof}

\subsection{Proof of Theorems~\ref{fil:thm:A.3} and~\ref{fil:thm:B}}\label{fil:sec:B}

Let $(K',a)$ be a pair in case (Z), $\tilde E=\tilde E_{(K',a)}$,
$e=[\tilde E:K]$ and $B=B_{K'-1,a}\in\tilde E$. We argue by induction along
the chain. The induction hypothesis is Theorem~\ref{fil:thm:A.3}(1) for all
earlier steps. By Lemma~\ref{fil:lem:1.4}(a) the upper jumps of $\tilde E/K$
are the jumps of the earlier nontrivial steps. So
\[
 u_{\max}(\tilde E/K)\le\max\bigl((K'-1)Dp^a,\ (p-1)Dp^{a-1}\bigr)\le K'Dp^a ,
\]
and $u_{\max}\le(K'-1)Dp^a$ if $K'\ge2$. Put $w_0=K'Dp^a$.

\emph{Raw pole against $\psi$.} The raw pole of $B$ in $\tilde E$ is at most
$e\,w_0$ (Section~\ref{fil:sec:chains}). If $K'\ge2$, then
$\psi_{\tilde E/K}(w_0)\ge e(w_0-u_{\max})\ge eDp^a>e\,w_0/p$, because $K'<p$.
If $K'=1$, then
$\psi(w_0)\ge\psi(u_{\max})+e\bigl(Dp^a-(p-1)Dp^{a-1}\bigr)>eDp^{a-1}=e\,w_0/p$.
For $\tilde E=K$ one has $\psi(w_0)=w_0$. So in all cases
\begin{equation}\label{fil:eq:3.1}
 \psi_{\tilde E/K}(w_0)>\tfrac1p\,(\text{raw pole of }B\text{ in }\tilde E).
\end{equation}

\emph{Differential.} By Lemma~\ref{fil:lem:2.4}, $dB=\beta\,du$ with
$v_K(\beta)=-(w_d+1)$, where $w_d\le w_0$, and $w_d=w_0$ if and only if
$\bar\xi_{K'}\ne0$. By Lemma~\ref{fil:lem:1.3} the pole of $dB/d\pi_{\tilde E}$
is $n_0+1$ with $n_0=e\,w_d-(\mathfrak d-e+1)\le\psi_{\tilde E/K}(w_d)$, with
equality when $w_d=w_0$, since $w_0\ge u_{\max}$.

\emph{Conclusion.} By Lemma~\ref{fil:lem:1.2} and~\eqref{fil:eq:3.1} the
reduced pole $b$ of $B$ satisfies $b\le\max(n_0,\text{raw}/p)\le\psi(w_0)$. By
Lemma~\ref{fil:lem:1.3}, $j_{K',a}=\varphi_{\tilde E/K}(b)\le w_0$. This is
Theorem~\ref{fil:thm:A.3}(1). If $\bar\xi_{K'}\ne0$, then
$n_0=\psi(w_0)>\text{raw}/p$, so $b=\psi(w_0)$ by Lemma~\ref{gen:lem:1.4}. The
step is ramified of degree $p$, and $j_{K',a}=w_0$. This is part (2). If
$\bar\xi_{K'}=0$, then $n_0\le\psi(w_d)<\psi(w_0)$ and
$\text{raw}/p<\psi(w_0)$. So $b<\psi(w_0)$ and $j_{K',a}<w_0$. This is part
(3).

\emph{The group statement for $\kappa=0$.} Let $\kappa=0$ and
$k=M'-1\le p-1$. Then $\bar\xi_K\ne0$ for $K\le k$, and every step of the
chain has degree $p$ with jump $j_{K',a}=K'Dp^a$. So the image of $\Gamma_K$
in $\NhatW(\Zp)/(R^{-k})\cong\Nott(\Zp)/\Nott_{(M')}$ is everything: it is a
closed subgroup all of whose finite quotients
$\NhatW/\tilde S_{(1,A)}$ are full. Along the chain
$\tilde S_{(1,0)}\supset\tilde S_{(2,0)}\supset\dots\supset\tilde S_{(k,0)}
\supset\tilde S_{(1,1)}\supset\cdots$ the jumps increase strictly, since
$K'Dp^a<(K'+1)Dp^a$ and $kDp^a<Dp^{a+1}$. Fix $A$ and put
$Q=\NhatW(\Zp)/(R^{-k},\tilde S_{(1,A)})$. By Lemma~\ref{fil:lem:1.4}(b),
$Q^v$ is the image of $\tilde S_{(K'_0,a_0)}$, where $(K'_0,a_0)$ is the first
pair with $K'_0Dp^{a_0}\ge v$. This subgroup is
$\{c_{i-1}\in p^{a_0+1}\ (i<K'_0),\ c_{i-1}\in p^{a_0}\ (i\ge K'_0)\}$. And
$a_i(v)=\#\{a:\ iDp^a<v\}$ equals $a_0+1$ for $i<K'_0$ and $a_0$ for
$K'_0\le i\le k$. Passing to the limit over $A$, the groups being closed, and
to the coordinates $b_K$ (Section~\ref{fil:sec:chains}) gives
\eqref{fil:eq:0.4} for $\kappa=0$, under the hypotheses of
Theorem~\ref{gen:thm:B} alone. This proves Theorem~\ref{fil:thm:A.3} and the
case $\kappa=0$ of Theorem~\ref{fil:thm:A.4}(b). Section~\ref{fil:sec:A4}
gives a second proof, valid for every $\kappa$.

\emph{Theorem~\ref{fil:thm:B}.} For $K\le p-1$ this is the argument above at
$a=0$ with the chain $K_j$. It is valid in case (C) by
Section~\ref{fil:sec:chains} and Lemma~\ref{fil:lem:2.4}, with
$e=[K_{K-1}:K]$, $u_{\max}\le(K-1)D$ and $\psi(KD)\ge eD>eKD/p$. If
$\bar\xi_j\ne0$ for $j<K$, then $j_j=jD$, $e=p^{K-1}$ and
$\psi_{K_{K-1}/K}(KD)=D(1+p+\dots+p^{K-1})$. Then~\eqref{fil:eq:3.1} reads
$1+p+\dots+p^{K-1}>Kp^{K-2}$, which holds for $K\le p+1$. The rest of the
argument is unchanged. The group statement follows from
Lemma~\ref{fil:lem:1.4}(b), since the jumps $jD$, $j\le k$, are strictly
increasing and the image has order $p^k$.
\qed

\begin{remark}\label{fil:rem:3}
(1) Theorem~\ref{fil:thm:A.4} is consistent with Theorem~\ref{gen:thm:C}(3)
and explains why that statement holds for every $\Phi$, although weight $3$
may be exceptional. Let $\kappa=0$ and $M_0\ge3$. Then~\eqref{fil:eq:0.4} with
$K\le2$ is the filtration of the $2$-jet quotient, with jumps $Dp^a$ and
$2Dp^a$. The normal closure of $M_{2\ell+1}/K$ in
Theorem~\ref{gen:thm:C}(1) is the field of the action on labels
$n\in n_0+\Zp$ modulo $p^{2\ell+1}$, $n\mapsto n+c_0+c_1/n+c_2/n^2+\cdots$
with $1/n\in p^\ell\Zp$. The weights $1$ and $2$ give the generators $S$ and
$U$, with jumps $Dp^a$ and $b$. The term $c_2/n^2\equiv c_2/n_0^2$ is a
translation by an element of $p^{2\ell}\Zp$, so it lies in the central
subgroup $\langle S^{p^{2\ell}}\rangle\subseteq\langle S^p\rangle$. The weights
at least $4$ act trivially. Since $j_{3,0}\le3D\le pD$ by
Theorem~\ref{fil:thm:A.3}(1), and $G^v\supseteq\langle S^p\rangle$ for $v\le Dp$
in Theorem~\ref{gen:thm:C}(3), the weight-$3$ jump is not visible in the
normal closure, whatever its value.
(2) The mechanism of Theorem~\ref{fil:thm:A.3}(2) is that of the proof of
Theorem~\ref{gen:thm:B}. Every cross term $H_iL^{k-i}$ of~\eqref{fil:eq:0.1}
has digit bound $\frac{i+1}pD+(k-i)D$, below the linear budget. The leading
differential is $\xi_K$ rather than $Kf_K$, because the cross terms
$q_{k,i}L^{k-i}\partial H_i$ are of leading order. Their sum is the
logarithmic derivative~\eqref{fil:eq:0.2}.
\end{remark}

\subsection{Nilpotent Artin--Schreier theory and the datum}\label{fil:sec:datum}

Below weight $p$ the image of $\Gamma_K$ in $\mathcal J(\Z/p^M)$ is the
Galois group of a nilpotent Artin--Schreier torsor of class less than $p$.
Abrashkin's theorem describes the upper filtration of such a group once the
torsor is put in special form. This subsection recalls the theorem, writes
its ideal generators as the coefficients of one generating series, and puts
the datum of the tower in special form while keeping its pole bounds.

\subsubsection*{The theorem used}
Let $K_0=k_0((t_0))$ with $k_0$ finite, $O_M(K_0)=W_M(k_0)((t))$, $t=[t_0]$,
$\sigma t=t^p$. Let $\mathfrak l$ be a finite Lie $\Z/p^M$-algebra of
nilpotent class less than $p$, and $G(\mathfrak l)$ its Campbell--Hausdorff
group. For $e\in G(\mathfrak l\otimes O_M(K_0))$ there is
$f\in G(\mathfrak l\otimes O_M(K_0^{\rm sep}))$ with $\sigma f=e\circ f$, and
$\pi_f(e):\gamma\mapsto f^{-1}\circ\gamma(f)$ is a homomorphism
$\Gamma_{K_0}\to G(\mathfrak l)$. Call $e$ \emph{special} if
$e=\exp\bigl(\sum_{a\in\Z^0(p)}t^{-a}D_{a0}\bigr)$, where
$\Z^0(p)=\{a>0:\ p\nmid a\}\cup\{0\}$, $D_{a0}\in\mathfrak l\otimes W_M(k_0)$,
and $D_{00}\in\alpha_0\mathfrak l$ for a fixed $\alpha_0\in W_M(k_0)$ of trace
$1$. Put $D_{an}=\sigma^nD_{a0}$. Let $\mathfrak g\subseteq\mathfrak l$ be the
smallest subalgebra with $D_{a0}\in\mathfrak g\otimes W_M(k_0)$ for all $a$,
and choose $f$ in the group of $\mathfrak g$.

\begin{theorem}[Abrashkin]\label{fil:thm:4.1}
The image of $\pi_f(e)$ is $G(\mathfrak g)$. For $v>0$ the image of
$\Gamma_{K_0}^v$ is $G(\mathfrak g^{(v)})$, where $\mathfrak g^{(v)}$ is the
smallest ideal of $\mathfrak g$ such that $\mathfrak g^{(v)}\otimes W_M(k_0)$
contains all
\begin{equation}\label{fil:eq:4.1}
 \mathcal F^0_{\gamma,-N}=\sum p^{n_1}a_1\,\eta(n_1,\dots,n_s)\,
 [\cdots[D_{a_1n_1},D_{a_2n_2}],\dots,D_{a_sn_s}],\qquad\gamma\ge v,
\end{equation}
the sum over $s\ge1$, $a_i\in\Z^0(p)$ and $n_1\ge0$,
$n_1\ge n_2\ge\dots\ge n_s\ge-N$ with $\sum_ia_ip^{n_i}=\gamma$, where
$\eta=1/\prod(\text{sizes of the maximal blocks of equal }n_i)!$, and
$N\ge N^*(v)$ for a number $N^*(v)$.
\end{theorem}

This is \cite[Theorem~1.2]{Abrashkin2014} for $M=1$ and
\cite[Section~1.7]{Abrashkin2015} for general $M$; see also
\cite[Theorem~4.6]{Abrashkin2024} and \cite[Theorem~3.21]{GundlachSeguin2025}.
There it is stated for the universal algebra, free of class less than $p$ on
the $D_{an}$. The form above is its image under the classifying map, since
the image of the ideal generated by a set is the ideal generated by the
image. We apply it with $\mathfrak l=\cL/p^M$, of class $p-2$, or with a Lie
subalgebra of it. By descent, $\mathfrak g^{(v)}\otimes W_M(\Fpbar)$ is the
smallest $\sigma$-stable ideal of $\mathfrak g\otimes W_M(\Fpbar)$ containing
the elements~\eqref{fil:eq:4.1}.

\subsubsection*{A generating series}
For $e\in G(\mathfrak l\otimes O_M)$, with coefficients in $W_M(\Fpbar)$ and
exponents in $\Z[1/p]$, put
\begin{gather*}
 \mathfrak F_N(e)=\AdW\bigl(f_N(e)^{-1}\bigr)\,\delta\bigl(E_{M-1}(e)\bigr),\\
 f_N(e)=\sigma^{-1}e\circ\cdots\circ\sigma^{-N}e,\qquad
 E_m(e)=\sigma^me\circ\sigma^{m-1}e\circ\cdots\circ e .
\end{gather*}
Since $\delta(g\circ h)=\AdW(h^{-1})\delta(g)+\delta(h)$ and
$\delta(\sigma^me)=p^m\sigma^m(\delta e)$, because $\partial\sigma=p\,\sigma\partial$,
\[
 \mathfrak F_N(e)=\sum_{m\ge0}\AdW\bigl((\sigma^{m-1}e\circ\cdots\circ\sigma^{-N}e)^{-1}\bigr)\,p^m\sigma^m(\delta e),
\]
where the terms with $m\ge M$ vanish. For $e=e'$ this is~\eqref{fil:eq:0.6}.

\begin{lemma}\label{fil:lem:4.2}
If $e$ is special, then $\mathfrak F_N(e)=\sum_\gamma t^{-\gamma}\mathcal F^0_{\gamma,-N}$.
\end{lemma}

\begin{proof}
Write $e=\exp(E)$ with $E=\sum_at^{-a}D_{a0}$, so that
$\sigma^nE=\sum_at^{-ap^n}D_{an}$. Then
$\delta(e)=\sum_{j\ge0}\frac1{(j+1)!}[\cdots[\partial E,E],\dots,E]$ with $j$
brackets, and $\partial E=\sum_aa\,t^{-a}D_{a0}$. This is the part
of~\eqref{fil:eq:4.1} with all $n_i=n_1$, the factor $a_1$ on the first entry
and $\eta=1/s!$. The operator $p^m\sigma^m$ gives the factor $p^{n_1}$ with
$n_1=m$. Further
$\AdW(\exp(-\sigma^nE))X=\sum_j\frac1{j!}[\cdots[X,\sigma^nE],\dots,\sigma^nE]$
appends a block of $j$ entries of level $n$ with the factor $1/j!$, and the
levels $n=m-1,m-2,\dots,-N$ are applied in this order.
\end{proof}

\begin{lemma}[gauge]\label{fil:lem:4.3}
Let $e'=\sigma(x)\circ e\circ x^{-1}$ with $x\in G(\mathfrak l\otimes O_M)$.
Then
\begin{equation}\label{fil:eq:4.2}
 \mathfrak F_N(e)=\AdW\bigl(\sigma^{-N}x^{-1}\bigr)\,\mathfrak F_N(e')+\AdW\bigl(f_N(e)^{-1}\bigr)\,\delta(x).
\end{equation}
\end{lemma}

\begin{proof}
We have $E_m(e')=\sigma^{m+1}x\circ E_m(e)\circ x^{-1}$ and
$f_N(e')=x\circ f_N(e)\circ\sigma^{-N}x^{-1}$. For $m=M-1$,
$\delta(\sigma^Mx)=p^M\sigma^M\delta(x)=0$, so
$\delta(E_m(e'))=\AdW(x)\delta(E_m(e))+\delta(x^{-1})=\AdW(x)\bigl(\delta(E_m(e))-\delta(x)\bigr)$.
Apply $\AdW(f_N(e')^{-1})=\AdW(\sigma^{-N}x)\AdW(f_N(e)^{-1})\AdW(x^{-1})$.
\end{proof}

If $f'$ solves $\sigma f'=e'\circ f'$, then $f=x^{-1}\circ f'$ solves
$\sigma f=e\circ f$, and $\pi_f(e)=\pi_{f'}(e')$ on the Galois group of any
field over which $x$ is defined. This applies on $\Gamma_K$ to every $x$ with
coefficients in the perfect closure of $K$.

\subsubsection*{The datum}
\emph{Case (Z).} The tower solution $g_*=[X]+\Phi(\sigma g_*)$ lies in
$W(\Fq)[[[X]]]$, by iteration, since $\sigma[X]=[X]^p$. So do the
coefficients $\gamma_k=g_*^{k-1}D^{(k)}\Phit(g_*)/\Phit'(g_*)$ of $\psi$
(equation~\eqref{gen:eq:3.2}). The unit $[\lambda]A$ solves
$[\lambda]A=c_1\sigma([\lambda]A)$ with $c_1\in W(\Fq)[[[X]]]$
(Section~\ref{gen:sec:3.1}), and the unit solutions of this equation in
$W(\bar K)$ form one $\Zp^\times$-orbit. One solution is
$a_0t^{-ph_0}\prod_{j\ge0}\sigma^j(\text{unit})$ in the Cohen ring
$O(K)=\WFp((t))$, where $t=[u_X]$, $u_X^d=X$ and $a_0\in\WFp^\times$. Hence
$L=[\lambda]A/g_*\in O(K)$, $L=l\,t^{-D}(1+O(t))$, and all $f_j$ and
$\gamma_k$ lie in $\WFp[[t]]$. Let $e'\in G(\cL\otimes O(K))$ be the jet of
$G^{-1}$ in the chart $x=1/R$, where $G$ is $\psi_L:x\mapsto\psi(Lx)/L$. Then
$f=\Lambda'^{-1}$ satisfies $\sigma f=e'\circ f$, because
$\sigma\Lambda'=\Lambda'\circ G$. Also $\delta(e')=-(\partial G)\circ G^{-1}=-\sum_W\omega_W\ell_W$
with $\omega_W=\xi_W(\psi)L^{W-1}\partial L+\cdots$ by Lemma~\ref{fil:lem:1.1}.
For every $\kappa$ we have $\Schw(\psi_L)\equiv0\bmod p^\kappa$
(equation~\eqref{grp:eq:3.1}), that is, $\psi_L\in H(O(K))$. So
$e'\in G(\mathfrak p_\kappa\otimes O(K))$ by Lemma~\ref{fil:lem:0.1}, since
$O(K)$ is $p$-torsion free. The solution $f$ may be taken in
$G(\mathfrak p_\kappa\otimes\cdot)$, by Theorem~\ref{fil:thm:4.1} for
$\mathfrak l=\mathfrak p_\kappa/p^M$. Its image is the image of the local
group in a normalized chart (Theorem~\ref{grp:thm:main}), up to conjugation by
a constant jet of $\exp\mathfrak p_\kappa$, and it is $\exp\mathfrak p_\kappa$
if and only if (I$'$) holds (Lemma~\ref{fil:lem:Iprime}).

\emph{Case (C), $M=1$.} Here $e'$ is the jet of the inverse of
$x'\mapsto\tilde\psi(xx')/x$ over $K$ (equation~\eqref{fil:eq:2.1}).

In both cases put $P_c=\{\sum c_\gamma t^{-\gamma}:\ \gamma\le c\}$ and
\[
 \mathcal N_s=\Bigl\{\sum_Wc_W\ell_W:\ c_W\in P_{sW}\Bigr\}\qquad(s\ge0).
\]
Then $e'\in\mathcal N_D$, because the coefficient of $\ell_W$ is $L^W$ (resp.\
$x^W$) times a polynomial in the $f_j\in P_0$. The set $\mathcal N_s$ is a Lie
subring, stable under $\partial$, Campbell--Hausdorff products,
$\AdW(G(\mathcal N_s))$ and $\delta$. Also $\sigma^{\pm1}\mathcal N_s=\mathcal N_{p^{\pm1}s}$,
and $\mathcal N_s\subseteq\mathcal N_{s'}$ for $s\le s'$.

\begin{lemma}[special form]\label{fil:lem:4.4}
The reduction of $e'$ modulo $p^M$ is defined over $K_0=k_0((u_X))$ for a
finite field $k_0$. There are a special
$e_0\in G(\mathfrak p\otimes O_M(K_0))\cap\mathcal N_D$ and
$x\in G(\mathfrak p\otimes O_M(K_0))\cap\mathcal N_{D/p}$ with
$e'=\sigma(x)\circ e_0\circ x^{-1}$. The homomorphism
$\Gamma_{K_0}\to\mathcal J(\Z/p^M)$ of $e_0$ is that of the tower. The image of
$\Gamma_K$ is $G(\mathfrak g)$ with $\mathfrak g\subseteq\mathfrak p_M$, the
image of $\Gamma_K^v$ is $\exp I(v)$, and $I(v)\otimes W_M(\Fpbar)$ is the
smallest $\sigma$-stable ideal of $\mathfrak g\otimes W_M(\Fpbar)$ containing
the coefficients $\mathfrak F_N(e_0)_\gamma$, $\gamma\ge v$, for
$N\ge N^*(v)$.
\end{lemma}

\begin{proof}
Induction on the weight $W$. Suppose the coefficient $c\in P_{DW}$ of
$\ell_W$, resp.\ of the generator of $\mathfrak p$ in weight $W$, is not
special. Write $c=c^{\rm sp}+\sigma(b)-b$ with $b\in P_{DW/p}$. A term
$\beta t^{-ap^i}$ with $i\ge1$ and $p\nmid a$ equals
$\sigma^{-i}(\beta)t^{-a}+\sigma(b)-b$ with
$b=\sum_{1\le j\le i}\sigma^{-j}(\beta t^{-ap^i})$. A term of positive
exponent is $\sigma(b)-b$ with $b=-\sum_{j\ge0}\sigma^j(\cdot)$. A constant is
reduced to the form $\alpha_0k_0$ by a constant $b$. Replace $e'$ by
$\sigma(\exp(b\ell_W))^{-1}\circ e'\circ\exp(b\ell_W)$. It lies in
$\mathcal N_D$, and only the weights at least $W$ change. By
Lemma~\ref{fil:lem:4.3} the homomorphism of $e_0$ is that of the tower. For
$v>0$, $\Gamma^v_{K_0}$ lies in the inertia group $\Gamma_K$, and the upper
numbering is unchanged by the unramified extension $K_0\Fpbar/K_0$ and by
completion. Theorem~\ref{fil:thm:4.1} and Lemma~\ref{fil:lem:4.2} give the
rest.
\end{proof}

\subsubsection*{Profiles}
In case (Z) let $b_i$ be the numbers of Section~\ref{fil:sec:0}, not capped,
and $\beta_i=b_i/D\ge0$. Put $\nu_1(\xi)=0$ for $\xi\le1$ and $\infty$ for
$\xi>1$, and for $2\le W\le p-1$
\[
 \nu_W(\xi)=\#\{i\ge0:\ W-\beta_i<\xi\}\quad(\xi\le W),\qquad\nu_W(\xi)=\infty\quad(\xi>W),
\]
and $\nu^+_W(\xi)=\nu_W(\max(\xi,0))$. These functions are nondecreasing,
$\nu_W(0)=n_W$, $\nu_W(\xi)=0$ for $\xi\le0$ if $b_0\le2D$, and $\nu_W=0$ on
$\xi\le W$ if $\kappa=0$. For $s>0$ let $\mathcal N^\nu_s$ be the set of
$\sum_Wc_Wg_W$, $c_W=\sum_\gamma c_{W,\gamma}t^{-\gamma}$ with exponents in
$\Z[1/p]$ and coefficients in $W_M(\Fpbar)$, such that
$v_p(c_{W,\gamma})\ge\nu_W(\gamma/s)$ for all $W,\gamma$. Let
$\mathcal N^{\nu+}_s\subseteq\mathcal N^\nu_s$ be defined in the same way with
$\nu^+$. So $\mathcal N^\nu_s\subseteq\mathcal N_s\cap(\mathfrak p\otimes\cdot)$,
with equality for $\kappa=0$. In words, modulo $p^{i+1}$ the coefficient of
$g_W$, $W\ge2$, has only exponents at most $s(W-\beta_i)$. An element of
$\mathcal N^\nu_s$ all of whose exponents are nonnegative lies in
$\mathcal N^{\nu+}_s$, and its coefficient of $g_W$ is divisible by
$p^{n_W}$.

\begin{lemma}\label{fil:lem:P}
\leavevmode
\begin{enumerate}
\item[(P1)] $\mathcal N^\nu_s$ and $\mathcal N^{\nu+}_s$ are Lie subrings,
stable under $\partial$, with $\sigma^{\pm1}\mathcal N_s=\mathcal N_{p^{\pm1}s}$
for both, and $\mathcal N^{\nu+}_s$ increases with $s$. Hence both are stable
under Campbell--Hausdorff products, $\exp$ of each is a group,
$\delta(\exp\mathcal N)\subseteq\mathcal N$ for both, and
$\AdW(\exp\mathcal N^{\nu+}_{s'})$ preserves $\mathcal N^{\nu+}_s$ for
$s'\le s$.
\item[(P2)] $\log e'\in\mathcal N^\nu_D$.
\item[(P3)] In Lemma~\ref{fil:lem:4.4} one can take
$x\in\exp(\mathcal N^\nu_D\cap\mathcal N^\nu_{D/p})$ with integral exponents,
and then $\log e_0\in\mathcal N^{\nu+}_D$. So modulo $p^{i+1}$, $e_0$ has no
component of weight $W\ge2$ when $b_i>WD$.
\end{enumerate}
\end{lemma}

\begin{proof}
(P1) The structure constants of $\mathfrak p$ in the basis $g_W$ are
integers, and $[g_1,g_1]=0$. Consider a product
$c_{W_1,\gamma_1}c'_{W_2,\gamma_2}$ contributing to the weight $W=W_1+W_2$ and
the exponent $\gamma_1+\gamma_2$, with $W_1\ge2$. Put
$\delta_j=W_j-\gamma_j/s\ge0$. Then
$\nu_W\bigl((\gamma_1+\gamma_2)/s\bigr)=\#\{i:\beta_i>\delta_1+\delta_2\}\le\#\{i:\beta_i>\delta_1\}=\nu_{W_1}(\gamma_1/s)$.
For $\nu^+$ use $\gamma_j^+=\max(\gamma_j,0)$ in place of $\gamma_j$, since
$(\gamma_1+\gamma_2)^+\le\gamma_1^++\gamma_2^+$ and $\nu_W$ is nondecreasing.
For the monotonicity in $s$: $\nu^+_W(\gamma/s)$ is nonincreasing in $s$ for
$\gamma>0$ and constant for $\gamma\le0$.

(P2) For $\kappa=0$ this is $e'\in\mathcal N_D$. Let $\kappa\ge1$. First,
$\Schw(G)/p^\kappa=\sum_k\varsigma_kx^k$ with
$\varsigma_k=L^{k+2}\sum_m(F_{2,m}/p^\kappa)\binom{m-2}kg_*^m$
(equation~\eqref{grp:eq:3.1}). Here $v_p(F_{2,m}/p^\kappa)\ge i+1$ for
$m<k_{\kappa+i}$, $g_*\in t^d\WFp[[t]]$ and $L^{k+2}\in P_{(k+2)D}$. So
$\varsigma_k$ satisfies the bound of weight $k+2$:
$v_p(\varsigma_{k,\gamma})\ge\nu_{k+2}(\gamma/D)$. Second, the jet $h=G^{-1}$
has its coefficient of $x^{j+1}$ in $P_{jD}$, and
$\Schw(h)=-(\Schw(G)\circ h)\,h'^2$. So the coefficient of $x^k$ in
$\Schw(h)/p^\kappa$ satisfies the same bound, by the argument of (P1). Third,
let $E=\log h=\sum_WE_Wg_W$ with $E_W\in P_{WD}$, and $h_\tau=\exp(\tau E)$.
From $h_{\tau+\epsilon}=(\mathrm{id}+\epsilon E)\circ h_\tau+O(\epsilon^2)$ and
the cocycle rule, $\frac d{d\tau}\Schw(h_\tau)=\bigl(\tfrac16E'''\circ h_\tau\bigr)h_\tau'^2$.
So
\begin{gather*}
 \frac{\Schw(h)}{p^\kappa}=\int_0^1\Bigl(\frac{E'''}{6p^\kappa}\circ h_\tau\Bigr)h_\tau'^2\,d\tau,\\
 \frac{E'''}{6p^\kappa}=\sum_{W\ge2}\upsilon_WE_W\,x^{W-2},\\
 \upsilon_W=\tbinom{W+1}3p^{e_W-\kappa}\in\Zp^\times .
\end{gather*}
The coefficient of $x^{j+1}$ of $h_\tau$ is a polynomial in $\tau$ of degree
at most $j$, isobaric of weight $j$ in the $p^{e_W}E_W$. So the coefficient of
$x^{W-2}$ of the integrand has degree at most $W-2\le p-3$ in $\tau$, the
integration introduces only denominators prime to $p$, and
\[
 [x^{W-2}]\frac{\Schw(h)}{p^\kappa}=\upsilon_WE_W+\sum_{2\le W'<W}E_{W'}\cdot\bigl(\text{an element of }P_{(W-W')D}\bigr).
\]
By induction on $W$ and the argument of (P1), $E_W$ satisfies the bound of
weight $W$.

(P3) In the step of weight $W$ of Lemma~\ref{fil:lem:4.4} take for $c$ the
coefficient of $g_W$ in the logarithm of the current element. It lies in
$\mathcal N^\nu_D$ by induction. A term $\beta t^{-\gamma}$ of $c$ with
$\gamma=ap^i>0$ contributes to $b$ the terms $\sigma^{-j}(\beta)t^{-\gamma/p^j}$,
$1\le j\le i$, and
$v_p(\beta)\ge\nu_W(\gamma/D)\ge\nu_W\bigl(\gamma/(p^{j-1}D)\bigr)\ge\nu_W\bigl(\gamma/(p^jD)\bigr)$.
These terms satisfy the bounds of $\mathcal N^\nu_{D/p}$ and of
$\mathcal N^\nu_D$. A term $\beta t^{-\gamma}$ with $\gamma<0$ contributes
$-\sigma^j(\beta)t^{-p^j\gamma}$, $j\ge0$, and
$p^{j+1}\gamma<p^j\gamma\le\gamma$, so both bounds hold again. A constant
$\beta$ is reduced by a constant $b$ with $v_p(b)\ge v_p(\beta)$. So
$b\,g_W\in\mathcal N^\nu_D\cap\mathcal N^\nu_{D/p}$,
$\sigma(b)g_W\in\mathcal N^\nu_{pD}\cap\mathcal N^\nu_D$, and the new element is
again in $\exp\mathcal N^\nu_D$ by (P1). At the end $\log e_0\in\mathcal N^\nu_D$
has only nonnegative exponents, since $e_0$ is special. So it lies in
$\mathcal N^{\nu+}_D$.
\end{proof}

\subsection{The column formula}\label{fil:sec:column}

This subsection proves Theorem~\ref{fil:thm:A}(e) and
Corollary~\ref{fil:cor:0.12}. The ideal generators of
Theorem~\ref{fil:thm:4.1} are infinitely many. We show that only finitely many
residues matter, that the ideal they generate is already spanned by their
Frobenius translates, and that beyond the index $H$ the residues scale.

The column formula is stated through weight $p$. Below weight $p$ the lattice
$\mathfrak p_\kappa$ has class $p-2$, and its exponential has only unit
denominators. At weight $p$ the class rises to $p-1$, which is still below $p$,
but the time-one flow has the denominator $p!$. The next lemma shows that this
denominator does no harm, so that Abrashkin's theory applies through weight $p$.

\begin{lemma}[the weight-$p$ lattice]\label{fil:lem:wp}
Let $2\le w\le p$, and let $\mathfrak p^{(w)}=\bigoplus_{W=1}^w\Zp g_W$ be the
lattice of vector fields modulo $z^{w+2}$ of
Section~\ref{fil:sec:statements}.
\begin{enumerate}
\item[(a)] $\mathfrak p^{(w)}$ is a Lie ring of nilpotency class at most $w-1$.
\item[(b)] For $v\in\mathfrak p^{(w)}$ the time-one flow
$\exp(v)(z)=\sum_{n\ge0}v^n(z)/n!$ modulo $z^{w+2}$ has coefficients in $\Zp$.
The map $v\mapsto\exp(v)(z)$ is injective on $\mathfrak p^{(w)}$, and its
inverse on the image is given by polynomials with coefficients in $\Zp$.
\item[(c)] For $u,v\in\mathfrak p^{(w)}$ the Campbell--Hausdorff series
$\mathrm{CH}(u,v)$ lies in $\mathfrak p^{(w)}$, and modulo $z^{w+2}$
\[
 \exp(\mathrm{CH}(u,v))(z)=\exp(v)(z)\circ\exp(u)(z).
\]
So
$\exp\mathfrak p^{(w)}$ is a group of jets, anti-isomorphic to the
Campbell--Hausdorff group $G(\mathfrak p^{(w)})$.
\item[(d)] For $M\ge1$, $\exp(p^M\mathfrak p^{(w)})$ is a normal subgroup, and
the quotient is $G(\mathfrak p^{(w)}/p^M\mathfrak p^{(w)})$ up to the same
anti-isomorphism.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The coefficient of $z^{W+1}$ in $v=\sum_Wc_Wz^{W+1}\partial_z$ contributes
$(W+1)W(W-1)c_Wz^{W-2}$ to $v'''$. Since
$e_W=\max\bigl(0,\kappa'-v_p((W-1)W(W+1))\bigr)$ with $\kappa'=\kappa+v_p(6)$,
the lattice $\mathfrak p^{(w)}$ is the set of $v$ with
$\frac16v'''\equiv0\bmod p^\kappa$, modulo $z^{w+2}$. For two such fields $u,v$ the identity
$([u,v])'''=uv''''-u''''v+2(u'v'''-u'''v')$ shows that this set is closed under the bracket. The
vector fields of weight greater than $w$ form an ideal, so the quotient is a
Lie ring. A commutator of length $k$ in which every entry has weight $1$ is
zero for $k\ge2$, since $[\ell_1,\ell_1]=0$. So a nonzero commutator of length
$k\ge2$ has weight at least $(k-1)+2=k+1$. For $k\ge w$ this exceeds $w$. Hence
the class is at most $w-1$.

(b) Write $v=\sum_{W\le w}c_W\ell_W$ with $c_W\in\Zp$. The derivation $v$
preserves $\Zp[z]$ and raises the degree of every monomial by at least $1$. So
$v^n(z)$ has coefficients in $\Zp$, and modulo $z^{w+2}$ it vanishes for
$n\ge w+1$. For $n\le w-1$, or $n=w<p$, the factor $1/n!$ is a unit. Let
$n=w=p$. A term of $v^p(z)$ in degree $p+1$ arises only if each of the $p$
applications raises the degree by exactly $1$, that is, only from
$(c_1z^2\partial_z)^p$. By induction $(z^2\partial_z)^kz=k!\,z^{k+1}$. So
$v^p(z)/p!\equiv c_1^pz^{p+1}\bmod z^{p+2}$, which is integral. This proves the
integrality. The coefficient of $z^{W+1}$ in $v^n(z)$ for $n\ge2$ is a
polynomial with $\Zp$ coefficients in the $c_j$ with $j<W$, since the weights
of the factors add up to $W$. So the coefficient of $z^{W+1}$ in $\exp(v)(z)$
is $c_W$ plus such a polynomial. This system is triangular with unit diagonal,
and it can be solved for the $c_W$ by polynomials with $\Zp$ coefficients.

(c) The derivations $v$ act as nilpotent derivations of
$A=\Q_p[z]/(z^{w+2})$, since they raise degrees. For a nilpotent derivation
$v$ the operator $\exp(v)=\sum_nv^n/n!$ is an algebra automorphism of $A$, and
it sends $f$ to $f\circ\exp(v)(z)$. For nilpotent derivations $u,v$ of this
kind, $\exp(u)\exp(v)=\exp(\mathrm{CH}(u,v))$ as operators. Applied to $z$, the
left side gives $\exp(u)\bigl(\exp(v)(z)\bigr)=\exp(v)(z)\circ\exp(u)(z)$. This
gives the identity of jets over $\Q_p$. By (a) the series $\mathrm{CH}(u,v)$
is a finite sum of homogeneous components of degree at most $w-1\le p-1$. By
Lazard \cite{Lazard1954}, the homogeneous components of degree less than $p$ of
the Campbell--Hausdorff series have coefficients in $\Z_{(p)}$. Since
$\mathfrak p^{(w)}$ is a Lie ring, $\mathrm{CH}(u,v)\in\mathfrak p^{(w)}$. With
$\exp(-v)$ as inverse of $\exp(v)$, the set $\exp\mathfrak p^{(w)}$ is a group,
and by (b) the map $\exp$ is a bijection from $\mathfrak p^{(w)}$ onto it. The
identity of jets says that it reverses the order of products.

(d) Let $y\in p^M\mathfrak p^{(w)}$ and $v\in\mathfrak p^{(w)}$. The series
$\mathrm{CH}(v,y)-v-y$ and $\mathrm{CH}(\mathrm{CH}(-v,y),v)-y$ are
$\Z_{(p)}$-combinations of commutators, each containing $y$ at least once. So
they lie in $p^M\mathfrak p^{(w)}$. Hence $\exp(p^M\mathfrak p^{(w)})$ is a normal
subgroup, and the product on the quotient is $\mathrm{CH}$ modulo $p^M$.
\end{proof}

For the weight $p$ itself, $\exp(cg_p)(z)\equiv z+cp^{e_p}z^{p+1}\bmod z^{p+2}$,
since $(cg_p)^2(z)$ has degree at least $2p+1$. So the pure flow at weight $p$
is the elementary term to this precision. Hence the argument of
Lemma~\ref{fil:lem:0.1} and the pole bound $\mathcal N_D$ apply through weight
$p$, to the lattice $\mathfrak p^{(w)}$ and its finite quotients.

\emph{Zero constants and one chart.} Perform the reductions of
Lemma~\ref{fil:lem:4.4} over $R=\WFp$, solving the constant equation by
successive Witt digits so that the remaining constant is zero. The pole
bounds persist. Each finite precision descends to finite constants after
enlargement, since the number of weight reductions is bounded, positive series
use no new constants, and each digit has finitely many constant equations. So
Theorem~\ref{fil:thm:4.1} applies at each period with $D_{00}=0$, to the Lie
algebra generated after scalar extension by the Frobenius translates of the
$D_{a0}$ at that period, descended to $\Zp$. The special torsor can be solved
inside its group, and its image fills that group by the additive
Artin--Schreier test on the quotient by brackets and $p$, since a nonzero
functional there sees a prime-to-$p$ pole. This gives surjectivity on inertia.
Compatible solutions exist for all periods by compactness of the finite
solution sets. They give a chart for the original datum by the gauge
identity. Changes among these solutions are inner in the image and preserve
its ideals, so the same residues serve at every period. Descent of a
Frobenius-stable submodule of $R^w$ follows by triangular elimination over
the discrete valuation ring $R$: normalize a first pivot to a power of $p$,
reduce the entries below it against later pivots using Teichm\"uller digits,
and repeat. Uniqueness forces all entries into $R^{\sigma}=\Zp$. For finite
precision apply this to the inverse image containing $p^MR^w$.

\emph{Residues and transport operators.} For every $\gamma>0$ let $F_\gamma$
be the sum~\eqref{fil:eq:Fgamma}, now with all integer levels $n_i$ allowed
below $n_1\ge0$, that is, \eqref{fil:eq:4.1} with no lower cutoff. For
$\beta>0$ define the operator $T_\beta$ by the same sum with all levels
allowed, without the multiplier $a_1p^{n_1}$, and with the bracket replaced by
$X\mapsto[\cdots[X,D_{a_1n_1}],\dots,D_{a_jn_j}]$. The equal-level factorials
remain. At most $w$ entries occur, since longer brackets vanish.

\begin{lemma}\label{fil:lem:levels}
Recall $p^{\beta_w}>wH$ and $c_w=(w+1)\beta_w$. Let $k\in\Z$, let $\delta>0$ be
a multiple of $p^k$, and let $0\le\beta<p^{k-c_w}$. Every descending
presentation $\sum a_ip^{n_i}$ of $\delta+\beta$, with $1\le a_i\le H$ prime to
$p$, splits uniquely into a presentation of $\delta$ followed by one of
$\beta$, and the levels of the part presenting $\delta$ are at least
$k-c_w$. Every presentation of $\beta>0$ has levels below $k-c_w$. Hence each
sum $F_\gamma$ and each $T_\beta$ is finite, and for $k\le0$
\[
 F_{\delta+\beta}=T_\beta F_\delta\quad(0<\beta<p^{k-c_w}),\qquad T_{p\beta}=\sigma T_\beta .
\]
The same factorization holds with a lower cutoff below $k-c_w$, truncating
only $T_\beta$.
\end{lemma}

\begin{proof}
A presentation has at most $w$ entries. Among the $w+1$ consecutive blocks of
$\beta_w$ levels immediately below $k$, some block $[l-\beta_w,l)$ contains no
level. The terms below it sum to less than $wHp^{l-\beta_w}<p^l$, while all
others are multiples of $p^l$. Since $\delta$ is a multiple of $p^k$ and
$\beta<p^{k-c_w}\le p^l$, the lower sum equals $\beta$. For $\beta=0$ this
shows that all levels of a presentation of $\delta$ are at least
$k-c_w$. Conversely every presentation of $\beta>0$ has all levels below
$k-c_w$, since one term $a_ip^{n_i}\ge p^{n_i}$. So concatenation works, and no
block of equal levels crosses the split. Hence the factorials factor, and the
multiplier $a_1p^{n_1}$ belongs to the head. For $T_{p\beta}=\sigma T_\beta$
shift all levels by one. Finiteness of $F_\gamma$ follows by writing
$\gamma=\delta+\beta$ with $\delta$ the multiple of $p^k$ below $\gamma$ for
$k$ very negative, since presentations of $\delta$ have bounded levels.
\end{proof}

\emph{Orbits.} Let $x$ be an element of a free $R$-module of rank $d_0$ with
coordinatewise Frobenius. Then any $d_0$ consecutive translates
$\sigma^ix,\dots,\sigma^{i+d_0-1}x$ span the whole two-sided orbit span. Indeed
the orbit span is free of rank at most $d_0$, and Frobenius is bijective on
it. Modulo $p$ in this span, a dependence of the next translate on the
preceding consecutive ones makes their span stable, by semilinearity and
bijectivity. Now apply Nakayama's lemma. The same holds for operators, with
$d_0=w^2$.

\begin{proof}[Proof of Theorem~\ref{fil:thm:A}\textup{(e)} and Corollary~\ref{fil:cor:0.12}]
Fix $v>0$. Let $J$ be the $R$-span of all Frobenius translates of the
$F_\delta$, $\delta\ge v$.

\emph{$J$ is an ideal of the image algebra.} For $a$ prime to $p$, the split
of Lemma~\ref{fil:lem:levels} with $\beta=ap^{-r}$ puts
$(\sigma^{-r}T_a)F_\delta$ in $J$ for every sufficiently large $r$. By the
orbit observation, $J$ is stable under every translate of $T_a$, applied to
every translate of $F_\delta$. Write $A_{an}X=[X,D_{an}]$. Then $\sigma^nT_a$
is $A_{an}$ plus sums of products of two or more such operators, since the
only one-letter presentation of $a$ has level zero. Replace each remaining
$A$ by its $T$ minus its longer words, first modulo products of length two,
then three, up to length $w$, where products vanish. This expresses $A_{an}$
in the algebra generated by the translates of $T_a$. So $J$ is stable under
all $\mathrm{ad}(D_{an})$.

\emph{$J$ is the upper ideal.} Modulo any period each fixed $F_\gamma$ is
eventually the coefficient~\eqref{fil:eq:4.1}, so $J$ maps into the upper
ideal of Lemma~\ref{fil:lem:4.4}. Conversely, consider a truncated
coefficient $\mathcal F^0_{\gamma,-N}$, $\gamma\ge v$, and one of its
presentations. The possible head sums strictly below $v$ stay a positive
distance from $v$. Otherwise a sequence of them approaching $v$ from below
has, after extraction, fixed letters and each level either constant or
tending to $-\infty$, since positive terms bound the levels from above, and
then the constant terms would already sum to $v$, which is impossible.
Choose a negative upper endpoint so far down that all tails below it are
smaller than this distance. Among $w+1$ blocks of length $c_w+\beta_w$ below
that endpoint one is empty. At its upper end $k$ the head $\delta$ is a
multiple of $p^k$ and the tail is less than $p^{k-c_w}$, so $\delta\ge v$.
Choose $N$ so large that $-N\le k-c_w$ even at the last block. Then the whole
coefficient is $F_\delta$ acted on by a truncated transport, or equals
$F_\delta$. For a fixed split level all presentations of $\gamma$ split at the
same place, since $\gamma$ modulo $p^k$ is less than $p^{k-c_w}$. So the
coefficient belongs to $J$ by ideal stability. Theorem~\ref{fil:thm:4.1}
gives equality at each period.

\emph{Scaling above $H$.} If $\gamma>H$, the differentiated level of every
presentation of $\gamma$ is positive, since a highest level zero contributes
at most $D$ times the sum of the weights, that is, at most $H$. Shifting all
levels of a presentation of $\gamma$ with $n_1\ge1$ down by one gives a
presentation of $\gamma/p$ with the same block sizes and the factor
$p^{n_1}=p\cdot p^{n_1-1}$. So $F_\gamma=p\sigma F_{\gamma/p}$ for $\gamma>H$.
Write each $\delta>H$ uniquely as $\delta=p^j\gamma$ with $\gamma\in(H/p,H]$
and $j\ge1$. Then $F_\delta=p^j\sigma^jF_\gamma$, and $\delta\ge v$ if and only
if $j\ge m_\gamma(v)$. So $J$ is the $R$-span of all translates of the
$F_\gamma$, $v\le\gamma\le H$, and of the $p^m\sigma^iF_\gamma$,
$H/p<\gamma<v$, $m=m_\gamma(v)\ge1$. Conversely
$p^m\sigma^mF_\gamma=F_{p^m\gamma}$ with $p^m\gamma\ge v$.

\emph{Shortening the list on $[1,H]$.} Consider a nonzero residue $F_\gamma$
with $\gamma\le H$ and one of its presentations. If its lowest level is below
$-L_*$, then the nonpositive levels, together with $0$, have a successive gap
larger than $c_w+\beta_w+w^2$. Let $k\le0$ be its upper end and $\beta$ the
lower sum. Then $0<p^{w^2}\beta<p^{k-c_w}$, so by Lemma~\ref{fil:lem:levels},
for $1\le j\le w^2$,
\[
 F_{\delta+p^j\beta}=(\sigma^jT_\beta)F_\delta .
\]
These indices are larger than $\gamma$ and at most $H$, since $H$ and
$\delta$ lie on the $p^k$ grid. Their columns span $F_{\delta+\beta}$ by the
orbit observation for operators. Each new index has strictly smaller
denominator, since $\delta$ lies on the grid and the tail stays strictly
between $0$ and $p^k$. An index with denominator larger than $p^{L_*}$ has
such a low level in every presentation. The replacement respects the index
set. If $\gamma\ge v$, the new indices exceed $\gamma$. If $H/p<\gamma<v$,
they lie in $(\gamma,H]$, and $m_{\gamma'}(v)\le m_\gamma(v)$ for
$\gamma'>\gamma$, so $p^{m_\gamma(v)}F_\gamma$ lies in the span of the
$p^{m_{\gamma'}(v)}\sigma^iF_{\gamma'}$. Induction on the denominator, the
scaling identity and the orbit observation, by which $w$ consecutive
translates of $p^mF_\gamma$ span its orbit, give~\eqref{fil:eq:0.11}. This
holds also at $0^+$, since all positive indices are at least $1$.

The orders in~\eqref{fil:eq:0.12} follow by the elementary divisor theorem,
and the successive differences give the indices of the kernels of the leading
coordinates. The additive basis exponentiates to group generators by the
correspondence for class less than $p$. This proves
Corollary~\ref{fil:cor:0.12}.
\end{proof}

The restriction $\gamma>H/p$ on the scaled columns in~\eqref{fil:eq:0.11}
cannot be dropped, as the following example shows.

\begin{example}\label{fil:ex:4.4A}
Let $p=3$, $\Phi=[2]T^2$ and $w=3$, so $\tau=2$, $\kappa=0$, $d=2$, $D=5$,
$H=15$, $g_W=\ell_W$ for $W\le3$, and $[\ell_2,\ell_1]=\ell_3$. For $j\ge0$ and
$v\in3^j(35/3,15]$, $3^{j+1}F_5\notin I_3(v)\otimes R$. Since $m_5(v)=j+1$, the
list obtained from~\eqref{fil:eq:0.11} by scaling every $\gamma\in[1,H]$ with
the multiplier $p^{m_\gamma(v)}$ contains $3^{j+1}F_5$, so its span is strictly
larger than $I_3(v)\otimes R$.
\end{example}

\begin{proof}
\emph{Reduction to $j=0$.} For $v>H/p$, $I_3(3v)=3I_3(v)$
by~\eqref{fil:eq:0.11}. For every $\gamma\in[1,15]$,
$m_\gamma(3v)=m_\gamma(v)+1$, since $\gamma\ge v$ implies $\gamma\le15<3v\le3\gamma$.
So the fully scaled list at $3v$ is $3$ times the one at $v$. Let
$v\in(35/3,15]$.

(i) \emph{The residues.} As in the proof of Theorem~\ref{fil:thm:C.1},
$e'\in G(\mathfrak m)$, where now $\mathfrak m$ is the Lie ring of the
$\sum\nolimits_{W\le3}c_W\ell_W$ with $c_W\in t^{-5W}\WFp[[t^{10}]]$. The exponents of
weight $W$ are $\equiv-5W\bmod10$, a condition stable under brackets and
under $\sigma$, since $-15W\equiv-5W\bmod10$. The reductions of
Lemma~\ref{fil:lem:4.4} respect it: a term $\beta't^{-a3^i}$ is replaced by
$\sigma^{-i}(\beta')t^{-a}$, with the same residue of $a\bmod10$ up to the factor
$3^{-i}\equiv1\bmod2$, all exponents here being multiples of $5$, and
nonnegative exponents are removed by gauges of the same weight. So $D_{a0}$
has a component of weight $W$ only if $a\le5W$, $3\nmid a$ and
$a\equiv-5W\bmod10$: $a=5$ for $W=1,3$ and $a=10$ for $W=2$. Write
$D_{5,0}=\alpha'\ell_1+\delta'\ell_3$ and $D_{10,0}=\beta'\ell_2$, all other $D_{a0}$
being $0$. In weights at most $2$ the logarithmic derivative of $e_0=\exp E$ is
$\partial E$, since $[\ell_1,\ell_1]=0$, so $c_{1,5}=5\alpha'$ and
$c_{2,10}=10\beta'$. Lemma~\ref{fil:lem:claim2}, applied in weights at most
$p-1=2$, where the reductions in weight $3$ do not interfere, gives
$\alpha'\equiv-l\,f_1(0)=-l/2$ and
$\beta'\equiv-\tfrac12l^2\xi_2(\psi_2)=l^2/4\bmod3$, with $l\in\WFp^\times$ the
leading coefficient of $L$ and $\xi_2(\psi_2)=\frac{1-\tau^2}6=-\frac12$. So
$\alpha'\equiv u_1l$ and $\beta'\equiv u_2l^2\bmod3$ with $u_1,u_2\in\Z_3^\times$.

(ii) \emph{The columns.} Every presentation in~\eqref{fil:eq:4.1} uses letters
$5\cdot3^n$, of weights $1$ and $3$, and $10\cdot3^n$, of weight $2$. A nonzero
bracket of total weight at most $3$ has one entry, or two entries of weights
$1$ and $2$, as entries of weight $1$ commute. Hence $F_\gamma$ has a weight-one
component only for $\gamma\in\{5\cdot3^n\}$. For $\gamma\in(35/3,15]$, one entry
$5\cdot3^n$ in this interval forces $n=1$. Two entries
$5\cdot3^{n'}+10\cdot3^{n''}$ in this interval force $n'=n''=0$. Indeed, if
$n'\ge1$ or $n''\ge1$ the sum exceeds $15$, if $n''<0$ and $n'\le0$ it is at
most $5+\frac{10}3$, and if $n'<0$ and $n''\le0$ it is at most
$10+\frac53=\frac{35}3$. So $F_\gamma=0$ for $\gamma\in(35/3,15)$, and
\begin{align*}
 F_{15}&=3\cdot5\,\sigma(D_{5,0})+\tfrac{10}2[D_{10,0},D_{5,0}]+\tfrac52[D_{5,0},D_{10,0}]\\
 &=15\,\sigma(\alpha')\ell_1+\bigl(15\,\sigma(\delta')+\tfrac52\alpha'\beta'\bigr)\ell_3 ,
\end{align*}
the bracket being truncated at weight $3$, with $\eta=\frac12$ for the two equal
levels. Also $F_5=5D_{5,0}$, since a first entry has value at least $5$, so the
weight-one coordinate of $F_5$ is $5\alpha'$. By~\eqref{fil:eq:0.11},
$I_3(v)\otimes R$ is spanned by the $\sigma^iF_{15}$ and the $3\sigma^iF_\gamma$,
$5<\gamma<v$. The latter have zero weight-one coordinate and all coordinates
in $3R$.

(iii) \emph{An invariant.} On $M=\{x=\sum_Wx^{(W)}\ell_W:\ x^{(1)}\in3R\}$
define the $R$-linear map
$\lambda(x)=x^{(3)}-\tfrac{u_2}2\,x^{(1)}/3\bmod3\in\Fpbar$. Since
$\sigma(x)\equiv x^3\bmod3$, $F_{15}^{(1)}/3=5\sigma(\alpha')\equiv5u_1l^3$ and
$F_{15}^{(3)}\equiv\frac52u_1u_2l^3\bmod3$. So $\lambda(F_{15})=0$, and
$\lambda(\sigma^iF_{15})=\sigma^i\lambda(F_{15})=0$, as $u_2\in\Z_3$. Also
$\lambda(3\sigma^iF_\gamma)=0$. Hence $\lambda$ vanishes on
$I_3(v)\otimes R\subseteq M$. But $3F_5\in M$ and
$\lambda(3F_5)\equiv-\frac{u_2}2\cdot5\alpha'\equiv-\frac52u_1u_2\,l\not\equiv0\bmod3$.
\end{proof}

In this example the weight-three level-zero bracket $\alpha'\beta'$ at
$t^{-15}$ has degree $3=p$ in $l$, like $\sigma(\alpha')$, and this is what the
restriction $\gamma>H/p$ records.

\subsection{All weights}\label{fil:sec:all}

This subsection proves Theorem~\ref{fil:thm:A}(a)--(d). The method is a
perturbation of the uniformizer. Over the residue field enlarged by an
indeterminate $T$, the uniformizer $u$ is replaced by $u(1+Tu^r)$. The
residual Galois action on the perturbed chart is read off from Herbrand's
function, and it lands exactly in the upper group at $r$.

\emph{Rings.} The ring $\mathcal H(\Omega')$ of Section~\ref{fil:sec:statements}
is $p$-adically complete and $p$-torsion free, and $\mathcal H(\Omega')/p$ is
the Hahn field $\Omega'((u^{\Q}))$, which is perfect. Hence
$\mathcal H(\Omega')=W(\Omega'((u^{\Q})))$, $\sigma$ is the Witt Frobenius and
$t^q=[u^q]$. The Hahn field carries the valuation $v$ with $v(u)=1$. For
$\Omega'$ algebraically closed it is algebraically closed, since its value
group is divisible and it is maximally complete
\cite{Kaplansky1942}. So it contains a separable closure of
$\Omega'((u))$, and we fix $K^{\rm sep}\subset\Fpbar((u^{\Q}))$.

\emph{Existence and uniqueness of~\eqref{fil:eq:A.i}.} In the top weight $j$,
the weight-$j$ coefficient of $A\circ B^{\le0}\circ(\sigma A)^{-1}$ is
$a_j+\beta_j-\sigma a_j$ plus a polynomial in the coefficients of lower
weight. So, given the lower weights, the weight-$j$ equation reads
$a_j-\sigma a_j+\beta_j=E_j$ with $E_j$ known. Its solutions with $a_j$
strictly positive and $\beta_j$ nonpositive are $\beta_j=\pi_{\le0}E_j$ and
$a_j=\sum_{i\ge0}\sigma^i\pi_+E_j$, where $\pi_{\le0}$ and $\pi_+$ are the
projections onto the nonpositive and the strictly positive exponents. The sum
converges, because $\sigma^i$ multiplies positive exponents by $p^i$ and at
each precision the support of $\pi_+E_j$ is well ordered with positive
minimum. It is the only solution, because a nonzero strictly positive $a$
with $a=\sigma a$ would have a lowest exponent $q=pq$. This works over $W$ of
every perfect ring containing $\Fpbar[T^{1/p^\infty}]$. By uniqueness the
factorization commutes with every coefficient ring homomorphism commuting
with $\sigma$.

\emph{Pole budget.} (i) At weight $j$ every coefficient of $P$, $P_r$,
$A_r^{\pm1}$, $(\sigma A_r)^{\pm1}$ and $B_r^{\le0}$ has exponents at least
$-jD$. For $P$ this is the pole bound $jD$ of its coefficient of weight $j$.
The perturbation only adds nonnegative exponents, $A_r$ is positive, and
weights and exponents add under composition and inversion. (ii) So a term of
weight $j$ and exponent larger than $(w-j)D$ never contributes to a
coefficient of exponent at most $0$ and weight at most $w$ of a product, and
forward Frobenius only raises positive exponents. Thus the constants $B_r$
through weight $w$ depend only on the terms of weight $j$ and exponent at
most $(w-j)D$ of $P_r$. (iii) Modulo $p^m$,
$[1+Tu^r]=(1+[T^{1/p^{m-1}}]t^{r/p^{m-1}})^{p^{m-1}}$, since two lifts of
$(1+Tu^r)^{1/p^{m-1}}$ congruent modulo $p$ have $p^{m-1}$-st powers congruent
modulo $p^m$. Hence for every $a\in\Z$
\begin{equation}\label{fil:eq:2.3a}
\begin{gathered}
 [1+Tu^r]^a-1\equiv\sum_{\varkappa\ge1}\binom{p^{m-1}a}{\varkappa}[T]^{\varkappa/p^{m-1}}t^{\varkappa r/p^{m-1}}\pmod{p^m},\\
 v_p\binom{p^{m-1}a}{\varkappa}\ge m-1-v_p(\varkappa).
\end{gathered}
\end{equation}
So $P_r-P$ has exponents at least $-jD+r/p^{m-1}$ at weight $j$. By induction
through the construction of~\eqref{fil:eq:A.i}, since every term of a
difference contains a factor from a difference, so do $A_r-A_0$ and
$B^{\le0}_r-B^{\le0}_0$. In particular $B_r\equiv B_0\bmod p^m$ through weight
$w$ if $r>Hp^{m-1}$. Every digit of $B_r$ is a polynomial in $T^{1/p^N}$ for
some $N$. The jet $B_0=B_r|_{T=0}$ does not depend on $r$, since
$P_r|_{T=0}=P$. This proves Theorem~\ref{fil:thm:A}(a).

\begin{lemma}[comparison]\label{fil:lem:2.5A}
For every $m\ge1$ and rational $r>0$, $J_r\subseteq\Gamma^r_{\le w,m}$ and
$\Gamma^r_{\le w,m}=J_r\,\Gamma^{r+}_{\le w,m}$.
\end{lemma}

\begin{proof}
Fix $r$ and $m$. Let $\mathfrak q$ be the chosen place of $\Omega$ over $T=0$,
with valuation ring $\mathcal O_{\mathfrak q}$ and residue field $\Fpbar$. An
element is \emph{regular} if its coefficients lie in
$W(\mathcal O_{\mathfrak q})$. Specialization, the coefficientwise reduction at
$\mathfrak q$, is a ring homomorphism on regular elements of $\mathcal H(\Omega)$
commuting with $\sigma$, and it does not decrease $v$.

\emph{Step 1: a perturbed chart.} The equation $C=B_r\circ\sigma C$ for
constant jets is, weight by weight and digit by digit, a triangular system of
equations $x^p-x=c$ with $c$ a polynomial in $T^{1/p^N}$ and earlier digits.
The roots of $x^p-x=c$, $c\in\mathcal O_{\mathfrak q}$, lie in
$\mathcal O_{\mathfrak q}$ and reduce bijectively onto those of the reduced
equation. So $C=C_r$ exists, regular and specializing to $C_0$. Put
$R=C^{-1}\circ B_r^{\le0}\circ\sigma C$. Its constant term is
$C^{-1}\circ B_r\circ\sigma C=z$, so $R-z$ has only strictly negative
exponents. Write $r=r'/N'$. At precision $p^m$ all exponents lie in the
discrete group $\frac1{N'p^{m-1}}\Z$ by~\eqref{fil:eq:2.3a}, so positive
exponents exceed $H$ after boundedly many Frobenius shifts, and the
factorization modulo $p^m$ through weight $w$ is a finite computation. The
exponents of $R-z$ lie in the finite set
$\mathcal E=[-H,0)\cap\frac1{N'p^{m-1}}\Z$. Put
$W_N=\sigma^{-1}(R^{-1})\circ\cdots\circ\sigma^{-N}(R^{-1})$. The set
$S=\bigcup_{i\ge1}p^{-i}\mathcal E$ is well ordered, since only finitely many
of its elements lie below any $-\epsilon<0$, and each element of $S$ is
$e/p^i$ for finitely many pairs $(e,i)$. By Neumann's lemma
\cite{Neumann1949} the sums of at most $w$ elements of $S$ form a well
ordered set in which every element has finitely many representations. A
coefficient of weight at most $w$ and exponent $q$ of $W_{N+1}-W_N$ is a sum
of products of at most $w$ coefficients, one of them from
$\sigma^{-N-1}(R^{-1})-z$. So it vanishes for $N$ large. Hence
$W=\lim W_N$ exists coefficientwise, is regular, and $W=R\circ\sigma W$. The
jet $Z'=A_r\circ C\circ W$ satisfies
\[
 P_r\circ\sigma Z'=A_r\circ B^{\le0}_r\circ\sigma C\circ\sigma W=A_r\circ C\circ R\circ\sigma W=Z'.
\]
Specialization gives $Z:=A_0\circ C_0\circ W_0$ with $Z=P\circ\sigma Z$, the
same for all $r$. We use this $Z$ as the chart. Any other chart is
$Z\circ h$ with $h$ constant, which conjugates all images by $h$.

\emph{Step 2: the isomorphism.} Put $u'=u(1+Tu^r)$,
$K'=\Omega_0((u'))\subset\Omega((u^{\Q}))$ and $K_{\Omega_0}=\Omega_0((u))$. The
substitution $u\mapsto u'$ is an isomorphism of valued fields
$\iota_0:K_{\Omega_0}\to K'$ with $\iota_0([u])=[u']=t[1+Tu^r]$. It carries the
chart equation $Z=P\circ\sigma Z$ over $W(K)$ to $Z=P_r\circ\sigma Z$ over
$W(K')$. The chart equations are triangular Artin--Schreier equations in the
digits, so the digits of $Z$, resp.\ $Z'$, are separable algebraic over $K$,
resp.\ $K'$. Let $L=K(\text{digits of }Z)$, $G=\Gal(L/K)$, and
$\rho:G\to G_{w,m}$ with $g(Z)=Z\circ\rho(g)$, so $\rho(G)=\Gamma_{\le w,m}$. Let
$L'=K'(\text{digits of }Z')$ and $G'=\Gal(L'/K')$. Let $\mathcal A$ be the
finite \'etale $K$-algebra presented by the chart equations in variables $X$
(the digits), and $\epsilon$ the primitive idempotent with $\epsilon(Z)=1$, so
that $X\mapsto Z$ gives $\epsilon\mathcal A\cong L$. The element
$\iota_0(\epsilon)(Z')\in\{0,1\}$ is regular and specializes to
$\epsilon(Z)=1$, so it equals $1$. Since $L\otimes_KK_{\Omega_0}$ is a field,
an Eisenstein polynomial over $K$ staying Eisenstein over $K_{\Omega_0}$, the
assignment $X\mapsto Z'$ defines an isomorphism
$\iota:L_{\Omega_0}:=L\otimes_KK_{\Omega_0}\to L'$ extending $\iota_0$, with
$\iota(Z)=Z'$. It preserves $v$, by uniqueness of the extension of
valuations, and $g\mapsto g'=\iota g\iota^{-1}$ is an isomorphism $G\to G'$
with $g'(Z')=Z'\circ\rho(g)$.

\emph{Step 3: the closest root.} Let $s_0$ be a uniformizer of $L=\Fpbar((s_0))$,
$e=[L:K]$, $u=f(s_0)$ with $f\in\Fpbar[[S]]$, and $s'=\iota(s_0)$, so
$f(s')=u'$. Writing $s_0$ as a polynomial in the digits of $Z$ with
coefficients in $K$ and applying $\iota$ shows that $s'$ is regular and
specializes to $s_0$. By Weierstrass preparation $f(S)-u=F(S)\varepsilon(S)$
with $F=\prod_{g\in G}(S-gs_0)$ and $\varepsilon\in O_K[[S]]^\times$,
$\varepsilon\equiv\varepsilon_0\in\Fpbar^\times$ modulo $(u,S)$. Evaluating at
$s'$,
\begin{equation}\label{fil:eq:2.3b}
 \varepsilon(s')\prod_{g\in G}(s'-gs_0)=u'-u=Tu^{1+r}.
\end{equation}
Let $b=v(s'-s_0)$, finite since $T\ne0$. If $v(s'-gs_0)>b$ for some $g$, then
$v(s_0-gs_0)=b$. But $s_0-gs_0$ is the specialization of $s'-gs_0$, since
$gs_0$ has coefficients in $\Fpbar$, so $v(s_0-gs_0)\ge v(s'-gs_0)>b$, a
contradiction. So $b=\max_gv(s'-gs_0)$, and $v(s'-gs_0)=\min(b,v(s_0-gs_0))$
for every $g$. Taking valuations in~\eqref{fil:eq:2.3b} gives
$\sum_g\min(b,v(gs_0-s_0))=1+r$. With $i_G(g)=e\,v(gs_0-s_0)$ this reads
$\frac1e\sum_g\min(i_G(g),eb)-1=r$. The left side is $\varphi_{L/K}(eb-1)$
\cite[Ch.~IV, \S3]{Serre1979}. So $eb=1+\psi_{L/K}(r)>1$, and
\[
 G^r=G_{\psi(r)}=\{g:\ v(gs_0-s_0)\ge b\},\qquad G^{r+}=\{g:\ v(gs_0-s_0)>b\}.
\]

\emph{Step 4: the residual equation.} For $x\in L_{\Omega_0}=\Omega_0((s_0))$,
$v(\iota(x)-x)\ge v(x)+b-\frac1e>v(x)$. Indeed expand $x=\sum c_is_0^i$ and use
$s'/s_0=1+O(u^{b-1/e})$. Likewise $v(g(x)-x)>v(x)$ for $g\in G^r$. So the
coefficient of $u^b$ is preserved by $\iota$ and by $G^r$ on elements of
valuation at least $b$. Let $\theta(g)=[u^b](gs_0-s_0)$ for $g\in G^r$. From
$(gh)s_0-s_0=g(hs_0-s_0)+(gs_0-s_0)$, $\theta:G^r\to\Fpbar$ is a homomorphism
with kernel $G^{r+}$. Let $V=\theta(G^r)$, an $\Fp$-subspace with
$|V|=[G^r:G^{r+}]$. Put $Y=[u^b](s'-s_0)\in\Omega$. Compare the coefficients of
$u^{1+r}$ in~\eqref{fil:eq:2.3b}. For $g\in G^r$ the factor $s'-gs_0$ has
leading term $(Y-\theta(g))u^b$. For $g\notin G^r$ its leading term is that of
$s_0-gs_0$, with coefficient $\lambda_g\in\Fpbar^\times$. Hence
\[
 T=c_0\prod_{a\in V}(Y-a)^{|G^{r+}|},\qquad c_0=\varepsilon_0\prod_{g\notin G^r}\lambda_g\in\Fpbar^\times .
\]
The polynomial $\mathsf P(Y)=\prod_{a\in V}(Y-a)$ is additive and separable,
and $\mathsf P(Y)=\tau_1:=(T/c_0)^{1/|G^{r+}|}\in\Omega_0$. The polynomial
$\mathsf P(Y)-\tau_1$ is irreducible over $\Fpbar(\tau_1)$, being of degree one
in $\tau_1$, and separable. So it is irreducible over the purely inseparable
extension $\Omega_0=\Fpbar(\tau_1)^{\rm perf}$, and $\Gal(\Omega/\Omega_0)$
permutes its roots $Y+V$ transitively.

\emph{Step 5: residual automorphisms.} Let $\varsigma\in\Gal(\Omega/\Omega_0)$
act on the coefficients of $\mathcal H(\Omega)$. It commutes with $\sigma$,
preserves $v$, fixes $\mathcal H(\Fpbar)$, hence $L$ and $s_0$, and fixes $K'$.
So it maps the Galois extension $L'$ of $K'$ onto itself, and
$\varsigma|_{L'}=g'_\varsigma\in G'$. From $C=B_r\circ\sigma C$ and
$\varsigma(B_r)=B_r$, the jet $h_\varsigma:=C^{-1}\circ\varsigma(C)$ is constant
with $\sigma h_\varsigma=h_\varsigma$, that is, $h_\varsigma\in G_{w,m}$, and
$\varsigma\mapsto h_\varsigma$ is a homomorphism with image $J_r$. Then
$\varsigma(R)=h_\varsigma^{-1}\circ R\circ h_\varsigma$,
$\varsigma(W)=h_\varsigma^{-1}\circ W\circ h_\varsigma$ and
$\varsigma(Z')=Z'\circ h_\varsigma$. Also
$\varsigma(Z')=g'_\varsigma(Z')=Z'\circ\rho(g_\varsigma)$. So
$h_\varsigma=\rho(g_\varsigma)$ and $J_r=\rho(\{g_\varsigma\})$. Now
$v(g'_\varsigma s'-s_0)=v(\varsigma(s'-s_0))=b$, so
$v(g_\varsigma s_0-s_0)=v(g'_\varsigma s'-s')\ge b$, that is, $g_\varsigma\in G^r$.
By Step 4, $\varsigma(Y)=[u^b](g'_\varsigma s'-s')+Y=\theta(g_\varsigma)+Y$. As
$\varsigma(Y)$ runs through $Y+V$, $\theta(g_\varsigma)$ runs through $V$. Hence
$J_r\subseteq\rho(G^r)=\Gamma^r_{\le w,m}$ and
$J_r\Gamma^{r+}_{\le w,m}=\Gamma^r_{\le w,m}$.
\end{proof}

\begin{corollary}\label{fil:cor:2.5B}
Theorem~\ref{fil:thm:A}\textup{(b)} holds.
\end{corollary}

\begin{proof}
If $B_r$ does not involve $T$, then $C_r=C_0$ and $J_r=1$, so $r$ is not a
jump. By~(iii) of the pole budget this holds for $r>Hp^{m-1}$. Upper jumps of a
Galois $p$-extension of degree dividing $p^{wm}$ are values
$\varphi(x)=\sum_{i=1}^x|G_i|/|G|$ at integers $x$ with $G_x\ne1$. So they lie
in $p^{1-wm}\Z$, and they are at least $1$ since $G_0=G_1$. There are
finitely many jumps. At the largest jump $r_n$, $\Gamma^{r_n+}_{\le w,m}=1$, so
$\Gamma^{r_n}_{\le w,m}=J_{r_n}$, and descending induction over the jumps with
Lemma~\ref{fil:lem:2.5A} shows that $\Gamma^v_{\le w,m}$ is generated by the
$J_r$ with $r\ge v$. Finally, for $r>Hp^{j-1}$, $B_r\equiv B_0\bmod p^j$, so
$\Gamma^r_{\le w,j}=\Gamma^{r+}_{\le w,j}$ for all such $r$, and
$\Gamma^v_{\le w,j}=1$ for $v>Hp^{j-1}$. That is, $G_w(v)\subseteq K_w(j)$.
\end{proof}

\begin{lemma}[uniform depth bound]\label{fil:lem:2.5C}
Theorem~\ref{fil:thm:A}\textup{(c)} holds: for $j\ge1$ and
$Hp^{j-1}<v\le Hp^j$, $K_w(j+C_w)\subseteq G_w(v)\subseteq K_w(j)$.
\end{lemma}

\begin{proof}
The right inclusion is Corollary~\ref{fil:cor:2.5B}. For the left one we use
three facts.

(1) \emph{Powers.} If $h\in K_w(j)$, $j\ge1$, and $\lambda\in\Zp$, then
$h^\lambda\in K_w(j+v_p(\lambda))$. Indeed the substitution operator
$F\mapsto F\circ h$ on $\Zp[z]/(z^{w+2})$ is $1+N$ with
$N(F)=\sum_{k\ge1}(h-z)^kD^{(k)}F\equiv0\bmod p^j$. So $h^\lambda$ acts by
$\sum_k\binom\lambda kN^k$, and
$v_p\binom\lambda k+jk\ge v_p(\lambda)-v_p(k)+jk\ge v_p(\lambda)+j$ for $k\ge1$.

(2) \emph{Commutators.} If $g=z+cz^{s+1}+O(z^{s+2})$ and $h=z+uz^2+O(z^3)$,
then $[g,h]=z\pm(s-1)cu\,z^{s+2}+O(z^{s+3})$. Indeed the operators of $g$ and
$h$ are $1+X$ and $1+Y$ with $X\equiv cz^{s+1}\partial_z$ and
$Y\equiv uz^2\partial_z$ modulo operators raising the degree by at least $s+1$,
resp.\ $2$. Every term of the group commutator of $1+X$ and $1+Y$ contains $X$
and $Y$, the term of degree one in each is $\pm[X,Y]$, and
$[z^{s+1}\partial_z,z^2\partial_z]=(1-s)z^{s+2}\partial_z$.

(3) \emph{The abelian quotient.} On the $2$-jet quotient, which is abelian,
use the logarithmic coordinates $x_1,x_2$ on $\ell_1,\ell_2$, so that
$b_1=x_1$ and $b_2=x_2+x_1^2$. The special datum of
Lemma~\ref{fil:lem:4.4} projects to
$\sum_at^{-a}(D^{(1)}_a\ell_1+D^{(2)}_a\ell_2)$ with
$D^{(2)}_{2D}=-\frac12\xi_2(\psi_\tau)l^2$, of valuation $\varepsilon$,
$D^{(1)}_D=-\frac{\tau-1}2l$, a unit, and $D^{(1)}_{2D}=0$. Indeed the
$\ell_2$-coordinate of $\log\psi_L$ is $(\gamma_3-\gamma_2^2)L^2$, whose
coefficient of $t^{-2D}$ is $(\gamma_3(0)-\gamma_2(0)^2)l^2=\frac12\xi_2(\psi_\tau)l^2$.
The $\ell_1$-coordinate is $\gamma_2L$, with pole $D$. The reductions of
Lemma~\ref{fil:lem:4.4} do not change the coefficients at the prime-to-$p$
exponents $D$ and $2D$ in weights $1$ and $2$: on $2$-jets the group is
abelian, so the weight-one gauge does not touch weight $2$, and a gauge $b$
has integral exponents, so $\sigma(b)$ has no exponent $D$ or $2D$ coming from
$b$, which would need the exponent $D/p$ or $2D/p$. By
Theorem~\ref{fil:thm:4.1} for the abelian algebra $(\Z/p^M)^2$, a character
$\lambda_1x_1+\lambda_2x_2$ modulo $p^M$ kills the image of $G_w(v)$ if and
only if $\lambda\bigl(p^n\sigma^i(aD_a)\bigr)\equiv0$ for all $i$ and all
$ap^n\ge v$ with $p\nmid a$. Since $v\le wDp^j\le Dp^{j+A_w}$, the exponents
$Dp^{j+A_w}$ and $2Dp^{j+A_w}$ are at least $v$. So such a character has
$v_p(\lambda_2)\ge M-j-A_w-\varepsilon$, and if $\lambda_2=0$ also
$v_p(\lambda_1)\ge M-j-A_w$. By duality of finite abelian groups the image of
$G_w(v)$ modulo $p^M$ contains $(0,p^{j+A_w+\varepsilon})$, and its
$x_1$-projection contains $p^{j+A_w}$. By compactness, letting $M\to\infty$,
there are $g_1,g_2\in G_w(v)$ with $b_1(g_1)=p^{j+A_w}$, $b_1(g_2)=0$ and
$b_2(g_2)=p^{j+A_w+\varepsilon}$.

The full image contains an element $h$ with $b_1(h)$ a unit, since the
weight-one character has a unit coefficient at the exponent $D$, prime to $p$.
The group $G_w(v)$ is normal in the full image. Put $g_{s+1}=[g_s,h]$ for
$2\le s<w$. By (2), $g_s\in G_w(v)$ has $b_i(g_s)=0$ for $i<s$ and
$v_p(b_s(g_s))=\alpha_s:=j+A_w+A^*_s$, where $A^*_1=0$ and
$A^*_s=\varepsilon+v_p((s-2)!)$ for $s\ge2$. Let $x\in K_w(j+C_w)$ and
$c_s=C_w-\sum_{s'\le s}(A_w+A^*_{s'})$, so $c_0=C_w$, $c_w=0$ and
$c_{s-1}-c_s=A_w+A^*_s$. Inductively let $x_{s-1}\in K_w(j+c_{s-1})$ have
$b_i=0$ for $i<s$, starting with $x_0=x$. Then
$\lambda=b_s(x_{s-1})/b_s(g_s)\in p^{j+c_{s-1}-\alpha_s}\Zp$. The element
$g_s^\lambda\in G_w(v)$ has $b_i=0$ for $i<s$ and $b_s=b_s(x_{s-1})$, since on
jets starting in weight $s$ the coordinate $b_s$ is additive. Also
$g_s^\lambda\in K_w(j+v_p(\lambda))\subseteq K_w(j+c_s)$ by (1), as
$j+c_{s-1}-\alpha_s=c_s$. So $x_s=x_{s-1}\circ(g_s^\lambda)^{-1}\in K_w(j+c_s)$
has $b_i=0$ for $i\le s$. Finally $x_w=z$, so $x\in G_w(v)$.
\end{proof}

\begin{lemma}[depth scaling]\label{fil:lem:2.5D}
If $j\ge b_w-1$ and $Hp^{j-1}<v\le Hp^j$, then $G_w(pv)-z=p\,(G_w(v)-z)$ as sets
of displacements $(b_1,\dots,b_w)$. Hence Theorem~\ref{fil:thm:A}\textup{(d)}
holds.
\end{lemma}

\begin{proof}
Here $j\ge\max(1,C_w)$. Work at a precision $m\ge2j+2$. On $K_w(j)$
composition adds displacements modulo $p^{2j}$, since
$(z+X)\circ(z+Y)=z+X+Y+(X(z+Y)-X(z))$ and the last term is $\equiv0\bmod p^{2j}$.
Also $j+C_w\le2j$. By Lemma~\ref{fil:lem:2.5C}, $G_w(v)$ is the full preimage
in $K_w(j)$ of an additive subgroup $\Delta(v)\subseteq(p^j\Z/p^{j+C_w})^w$.
Indeed if $g\in G_w(v)$ and $g'$ has the same displacement modulo
$p^{j+C_w}$, then $g^{-1}\circ g'\in K_w(j+C_w)\subseteq G_w(v)$. Likewise
$G_w(pv)$ is the preimage of
$\Delta(pv)\subseteq(p^{j+1}\Z/p^{j+1+C_w})^w$. By
Corollary~\ref{fil:cor:2.5B}, $\Delta(v)$ is the sum of the images of the
$J_r$, $r\ge v$ rational, since $J_r\subseteq\Gamma^{r+}$ when $r$ is not a
jump. Similarly $\Delta(pv)$ is the sum of the images of the $J_{r'}$,
$r'\ge pv$, and $r\mapsto pr$ is a bijection of the index sets. So it
suffices to show that for $r\ge v$ the image of $J_{pr}$ modulo $p^{2j+1}$ is
$p$ times the image of $J_r$ modulo $p^{2j}$.

Fix $r\ge v$, so $r>Hp^{j-1}$. By~\eqref{fil:eq:2.3a} and the pole budget, the
terms of $[1+Tu^r]^a-1$ that matter have $\varkappa r/p^{m-1}\le H$, hence
$v_p(\varkappa)\le m-1-j$, so $Y_a:=[1+Tu^r]^a-1\equiv0\bmod p^j$ there. At
slope $pr$, with $T$ replaced by $T^p$, $[1+T^pu^{pr}]=[1+Tu^r]^p$, and for
every $a\in\Z$
\[
 (1+Y_1)^{pa}-1\equiv p\bigl((1+Y_1)^a-1\bigr)\pmod{p^{2j+1}} .
\]
Indeed the linear terms agree, $\binom{pa}2\equiv0\bmod p$ since $p$ is odd,
and $Y_1^k\equiv0\bmod p^{3j}$ for $k\ge3$. So, with $\epsilon=P_r-P\equiv0\bmod p^j$
in the relevant range, $P_{pr}(T^p)-P\equiv p\epsilon\bmod p^{2j+1}$. The map
$P\mapsto C_0^{-1}\circ B^{(P)}\circ\sigma C_0$ given by~\eqref{fil:eq:A.i} is
built from ring operations, additive projections, convergent $\sigma$-sums and
$\sigma$. So each output coefficient is $\mathcal L(\epsilon)+\mathcal Q(\epsilon)$
with $\mathcal L$ additive and $\mathcal Q$ a convergent sum, with integral
coefficients, of products of at least two $\sigma$-translates of coefficients
of $\epsilon$. Hence, with $D_r=C_0^{-1}\circ B_r\circ\sigma C_0$, and since the
factorization commutes with $T\mapsto T^p$,
\[
 D_r-z\equiv0\pmod{p^j},\qquad D_{pr}(T^p)-z\equiv p\,(D_r(T)-z)\pmod{p^{2j+1}} .
\]
Write $C_r=C_0\circ X_r$. Then $X_r=D_r\circ\sigma X_r$, $X_r$ specializes to
$z$, and $J_r=\{X_r^{-1}\circ\varsigma(X_r)\}$. Modulo $p^j$, $X_r$ is a
$\sigma$-fixed constant jet specializing to $z$, so $X_r\equiv z\bmod p^j$, and
modulo $p^{2j}$ the equation is additive. With $X_r=z+\xi_r$ and
$D_r=z+\delta_r$, $\xi_r-\sigma\xi_r\equiv\delta_r\bmod p^{2j}$ componentwise,
and the image of $J_r$ modulo $p^{2j}$ is $\{\varsigma(\xi_r)-\xi_r\}$. At $pr$,
at level $j+1$, the same holds modulo $p^{2j+2}$. Let $\xi'=\xi_{pr}(T^p)$,
obtained by applying an automorphism of $\Omega$ extending $T\mapsto T^p$ on
$\Omega_0$. This does not change the set of values $\{\varsigma(x)-x\}$ in
$\Z/p^n$. Then $(1-\sigma)(\xi'-p\xi_r)\equiv0\bmod p^{2j+1}$, so $\xi'-p\xi_r$ is
constant over $\Z/p^{2j+1}$, and
$\varsigma(\xi')-\xi'\equiv p(\varsigma(\xi_r)-\xi_r)\bmod p^{2j+1}$ for every
$\varsigma$.

For Theorem~\ref{fil:thm:A}(d): if $v\ge V_w/p=Hp^{b_w-1}$, then
$Hp^{j-1}<v\le Hp^j$ with $j\ge b_w-1$, and the first assertion applies. For
$V_w/p<x\le V_w$ apply it at $x,px,\dots,p^{i-1}x$.
\end{proof}

\begin{remark}\label{fil:rem:2.5}
The groups $G_w(v)$ for $v\le V_w$ are determined by finitely many residues
of the coefficients of $P$, namely those of weight $j$ and exponent at most
$(w-j)D$ at precision $b_w+C_w$, by the pole budget and
Lemma~\ref{fil:lem:2.5C}. They are computable by a finite procedure from the
factorization~\eqref{fil:eq:A.i} at the finitely many candidate jumps of
Theorem~\ref{fil:thm:A}(b).
\end{remark}

\subsection{\texorpdfstring{Proofs of Theorems~\ref{fil:thm:A.1}, \ref{fil:thm:A.2} and~\ref{fil:thm:A.4}}{Proofs of Theorems}}\label{fil:sec:A4}

\emph{The image.} In case (Z) under (I$'$), $\mathfrak g=\mathfrak p_M$ by
Lemma~\ref{fil:lem:Iprime} and Lemma~\ref{fil:lem:4.4}. In case (C) this is
the hypothesis. It holds in case (C) whenever $\bar\xi_1,\bar\xi_2\ne0$, for
instance for $\mu\le p-3$, and whenever the weight-$2$ step is nontrivial.
Indeed by Theorem~\ref{fil:thm:B} and~\eqref{fil:eq:2.1} the image then
contains elements with leading terms $\ell_1$ and $\ell_2$, and $\ell_1,\ell_2$
generate $\cL/p$ because $[\ell_1,\ell_j]=(1-j)\ell_{j+1}\ne0$ for
$2\le j\le p-2$.

\begin{proof}[Proof of Theorem~\ref{fil:thm:A.1}]
By~\eqref{fil:eq:4.2} with $e=e_0$, $\mathfrak F_N(e_0)=T+C$ with
$T=\AdW(y_N)\Theta_N$, $y_N=\sigma^{-N}x^{-1}\in G(\mathfrak p\otimes\cdot)\cap\mathcal N_{D/p^{N+1}}$,
and $C=\AdW(f_N(e_0)^{-1})\delta(x)\in\mathcal N_{D/p}$, since
$f_N(e_0)\in\mathcal N_{D/p}$ and $\delta(x)\in\mathcal N_{D/p}$. So the
coefficient of $\ell_W$ in $C$ has only exponents $\gamma\le DW/p$, that is,
$C_\gamma$ has components only in the weights $W\ge p\gamma/D$:
\begin{equation}\label{fil:eq:4.3}
 \mathfrak F_N(e_0)_\gamma\equiv T_\gamma\pmod{\mathfrak p_{\ge p\gamma/D}\otimes\WFp}\ \ (\gamma>0),\qquad
 \mathfrak F_N(e_0)_\gamma=T_\gamma\ \ \bigl(\gamma>(1-\tfrac1p)D\bigr).
\end{equation}
Write $\AdW(y_N)=\sum_\beta t^{\beta}A_\beta$. The $A_\beta$ are sums of
products of at most $p-2$ operators $\mathrm{ad}(z)$,
$z\in\mathfrak p\otimes\WFp$, of total weight at most $p-1$. So
$\beta\ge-(p-1)D/p^{N+1}>-\varepsilon_N$ with $\varepsilon_N:=D/p^N$, and
$T_\gamma=\sum_\beta A_\beta\Theta_{N,\gamma+\beta}$ lies in the ideal generated
by the $\Theta_{N,\gamma'}$, $\gamma'>\gamma-\varepsilon_N$. The same holds with
$T$ and $\Theta_N$ exchanged, since $\Theta_N=\AdW(y_N^{-1})T$. Let $J^0_N(v)$ be
the $\sigma$-stable ideal generated by the $T_\gamma$, $\gamma\ge v$. Then for
all $w'>0$
\begin{gather*}
 J^0_N(w')\subseteq J_N(w'-\varepsilon_N),\qquad J_N(w')\subseteq J^0_N(w'-\varepsilon_N),\\
 J^0_N(w')+\mathfrak a_{w'}=I(w')\otimes\WFp+\mathfrak a_{w'}\ \ (N\ge N^*(w')),
\end{gather*}
where $\mathfrak a_{w'}=\mathfrak p_{\ge pw'/D}\otimes\WFp$. The last relation
holds by~\eqref{fil:eq:4.3} and Lemma~\ref{fil:lem:4.4}, since
$\mathfrak a_{w'}$ is an ideal and $\mathfrak p_{\ge p\gamma/D}\subseteq\mathfrak p_{\ge pw'/D}$
for $\gamma\ge w'$. Now let $v>0$. The function $I$ is left continuous with
finitely many jumps, so there is $\eta>0$ with $I(w')=I(v)$ and
$\mathfrak a_{w'}=\mathfrak a_v$ for $w'\in[v-\eta,v]$, choosing $\eta$ so that
no integer lies in $[p(v-\eta)/D,pv/D)$. Let $0<\varepsilon'<\eta/2$,
$w_1=v-\varepsilon'/2$, $w_2=v-2\varepsilon'$, and
$N\ge\max(N^*(w_1),N^*(w_2))$ with $\varepsilon_N<\varepsilon'/2$. Then modulo
$\mathfrak a_v$
\begin{multline*}
 I(v)\otimes\WFp\equiv J^0_N(w_1)\subseteq J_N(w_1-\varepsilon_N)\subseteq J_N(v-\varepsilon')\\
 \subseteq J^0_N(v-\varepsilon'-\varepsilon_N)\subseteq J^0_N(w_2)\equiv I(v)\otimes\WFp .
\end{multline*}
For $v>(1-\frac1p)D$, $\mathfrak a_v=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{fil:thm:A.2}]
The weight-one component of $\Theta_N$ is that of
$\sum_mp^m\sigma^m(\delta e')$, since $\AdW$ is unipotent for the weight
filtration, namely $-\sum_mp^m\sigma^m\partial(\xi_1L)$, resp.\ with $x$ for $L$.
The element $\xi_1L$ has pole exactly $D$, prime to $p$, with unit leading
coefficient, since $\bar\xi_1=f_1(0)=\frac{\tau-1}2\ne0$, and the terms
$m\ge1$ have exponents divisible by $p$. So
$\Theta_{N,D}\in\Zp^\times\WFp^\times\ell_1+\mathfrak p_{\ge2}\otimes\WFp$, and by
Theorem~\ref{fil:thm:A.1} an element $\ell_1+h$ with
$h\in\mathfrak p_{\ge2}\otimes\WFp$ lies in $I(D)\otimes\WFp$.

If $\mathfrak p=\cL$, the brackets
$[\ell_1+h,\ell_j]=(1-j)\ell_{j+1}+(\text{weights}\ge j+2)$ for
$j=p-2,p-3,\dots,2$ give successively $\ell_{p-1},\dots,\ell_3\in I(D)\otimes\WFp$.
So $I(D)\supseteq\cL_{\ge3}$. If $\bar\xi_2\ne0$, the same computation in
weight $2$, with leading term $-\xi_2L\,\partial L$ of exponent $2D$, prime to
$p$, and with no component of weight $1$ at this exponent, gives
$\Theta_{N,2D}\in u\ell_2+\cL_{\ge3}$ with $u$ a unit. So $I(D)=\cL_M$. This is
(1) in case (C), and in case (Z) with $\kappa=0=\varepsilon$. If
$\bar\xi_2=0$ and $\kappa=0$, then $I(v)\supseteq\cL_{\ge3}$ for $v\le D$, and
$I(v)/\cL_{\ge3}$ is the image of $\Gamma_K^v$ in the abelian $2$-jet quotient.
Its filtration is that of the two Artin--Schreier--Witt characters of
$f_1L$ and $f_2L^2$ (Section~\ref{grp:sec:1}), with jumps $Dp^a$ on $\ell_1$
and $bp^a$ on $\ell_2$, where $b$ is the break of the weight-$2$ step. This is
(3).

If $\kappa\ge1$ and $p\ge5$ in case (Z), with $\mathfrak g=\mathfrak p_M$, the
element is $g_1+h$ with $h\in\mathfrak p_{\ge2}\otimes\WFp$. In the basis $g_W$,
$[g_1,g_j]=(1-j)g_{j+1}$ for $2\le j\le p-3$, $[g_1,g_{p-2}]=(3-p)\,p\,g_{p-1}$,
and
$[g_W,g_j]\in p^\kappa\bigl(\sum_{W'\le p-2}\Zp g_{W'}+p\,\Zp g_{p-1}\bigr)$ for
$W,j\ge2$. So the brackets $[g_1+h,g_j]$ for $j=p-2,p-3,\dots,2$ give
successively $p\,g_{p-1},g_{p-2},\dots,g_3\in I(D)\otimes\WFp$. This is (2). If
$\kappa=\varepsilon\ge1$, then $I(D)=\mathfrak p_M$ is the case $v\le D$ of
Theorem~\ref{fil:thm:A.4}(c), proved below. This completes (1).
\end{proof}

\emph{Theorem~\ref{fil:thm:A.4}.} The proof uses
Lemmas~\ref{fil:lem:4.4} and~\ref{fil:lem:P}, not Theorem~\ref{fil:thm:A.1},
and no hypothesis on the image. Work in case (Z) with $g_W=p^{e_W}\ell_W$ and
the numbers $b_i$, $u_{W,a}$, $a_W(v)$ and $M'$ of
Section~\ref{fil:sec:0}. The number $a_W(\gamma)$ is the least $a$ with
$u_{W,a}\ge\gamma$, that is,
\begin{equation}\label{fil:eq:4.4}
\begin{gathered}
 a_W(\gamma)=\min\{m+i:\ m,i\ge0,\ p^m(WD-b_i)\ge\gamma\}\quad(W\ge2),\\
 a_1(\gamma)=\min\{m:\ p^mD\ge\gamma\}.
\end{gathered}
\end{equation}
The module $\Lambda^0$ is a Lie subring of $\mathfrak p_M$, and $\Lambda(v)$ is
an ideal of $\Lambda^0$, decreasing in $v$ and left continuous. Indeed the
brackets of the $g_W$ are integral multiples of $g_{W+W'}$,
$n_{W+W'}\le n_W$, and $a_W(v)\ge\#\{i:b_i\ge WD\}\ge n_W$. Also
$u_{W+W',a}\ge u_{W',a}$ for $W'\ge2$ and $W\ge1$, so
$a_{W+W'}(v)\le a_{W'}(v)$. For $W\ge2$,
$u_{W+1,a+n_W}\ge p^a\bigl((W+1)D-b_{n_W}\bigr)\ge p^aD=u_{1,a}$, as
$b_{n_W}\le WD$, so $a_{W+1}(v)\le n_W+a_1(v)$ and
$[p^{n_W}g_W,p^{a_1(v)}g_1]\in\Lambda(v)$. If $b_0\le2D$ then
$\Lambda^0=\mathfrak p_M$.

\begin{proof}[Proof of Theorem~\ref{fil:thm:A.4}\textup{(a)}]
By Lemma~\ref{fil:lem:P}, $\log e_0\in\mathcal N^{\nu+}_D$. In particular the
coefficients $D_{a0}$ of $e_0$ lie in $\Lambda^0\otimes\WFp$, so
$\mathfrak g\subseteq\Lambda^0$ by Theorem~\ref{fil:thm:4.1}. Further
$\delta(e_0)\in\mathcal N^{\nu+}_D$, and the $m$-th term of
\[
 \mathfrak F_N(e_0)=\sum_{m\ge0}\AdW\bigl((\sigma^{m-1}e_0\circ\cdots\circ\sigma^{-N}e_0)^{-1}\bigr)\,p^m\sigma^m(\delta e_0)
\]
lies in $p^m\mathcal N^{\nu+}_{p^mD}$, because the factors $\sigma^ne_0$, $n<m$,
lie in $\exp\mathcal N^{\nu+}_{p^nD}$ with $p^nD<p^mD$, and
$\mathcal N^{\nu+}_s$ increases with $s$. So for $\gamma>0$ the coefficient of
$g_W$ in $\mathfrak F_N(e_0)_\gamma$ has valuation at least
$\min_m\bigl(m+\nu_W(\gamma/p^mD)\bigr)$. For $W\ge2$,
$\nu_W(\gamma/p^mD)=\#\{i:p^m(WD-b_i)<\gamma\}$ is the least $i$ with
$p^m(WD-b_i)\ge\gamma$, since the $b_i$ are nonincreasing, and $\infty$ if
there is none. So by~\eqref{fil:eq:4.4} the minimum is $a_W(\gamma)$, and
likewise for $W=1$. Hence $\mathfrak F_N(e_0)_\gamma\in\Lambda(\gamma)\otimes\WFp\subseteq\Lambda(v)\otimes\WFp$
for $\gamma\ge v$. As $\Lambda(v)$ is an ideal of $\Lambda^0\supseteq\mathfrak g$,
$\Lambda(v)\otimes\WFp\cap\mathfrak g\otimes\WFp$ is a $\sigma$-stable ideal of
$\mathfrak g\otimes\WFp$, and $I(v)\subseteq\Lambda(v)$ by
Lemma~\ref{fil:lem:4.4}. On the whole image, $a_W(0^+)=\#\{a:u_{W,a}\le0\}=\#\{i:b_i\ge WD\}$.
\end{proof}

\emph{Leading coefficients.} From now on (E) holds if $\kappa\ge1$, so
$WD-b_i\ne0$ for $W\ge2$ and all $i$. Let $c_{W,\gamma}$ be the coefficient of
$t^{-\gamma}g_W$ in $\delta(e_0)$, and $c'_{W,\gamma}$ that in $\delta(e')$.

\begin{lemma}\label{fil:lem:claim1}
For a pair $(W,a)$ with $\gamma^*=u_{W,a}>0$, the coefficient of $g_W$ in
$\mathfrak F_N(e_0)_{\gamma^*}$ is $\equiv V_{W,a}\bmod p^{a+1}$. In particular
$V_{W,a}\in p^a\WFp$.
\end{lemma}

\begin{proof}
Expand the $m'$-th term of $\mathfrak F_N(e_0)$. It is a sum of $p$-integral
multiples of products of one coefficient of $p^{m'}\sigma^{m'}(\delta e_0)$,
of weight $W_0$, exponent $\gamma_0$ and level $n_0=m'$, and $k\ge0$
coefficients of the logarithms of the $\sigma^ne_0$, $n<m'$, of weights
$W_j$, exponents $\gamma_j$ and levels $n_j\le m'-1$, with $\sum W_j=W$ and
$\sum\gamma_j=\gamma^*$. All $\gamma_j\ge0$, since $e_0$ is special. For each
factor put $i_j=\nu_{W_j}(\gamma_j/p^{n_j}D)$. Then $i_j$ is at most the
valuation of the factor, and for $j=0$ the valuation is at least $m'+i_0$.
Also $0\le\gamma_j\le p^{n_j}(W_jD-b'_j)$, where $b'_j=b_{i_j}$ if $W_j\ge2$
and $b'_j=0$ if $W_j=1$. By (E), $W_jD-b'_j>0$. Suppose the product is not
$\equiv0\bmod p^{a+1}$. Then $m'+i_\Sigma\le a$ with $i_\Sigma=\sum_ji_j$. If
$W=1$, then $k=0$, and $p^aD=\gamma^*\le p^{m'}D$ gives $m'=a$. Let $W\ge2$.
Some factor has $W_j\ge2$, since brackets of elements of weight $1$ vanish,
and for it $b'_j=b_{i_j}\ge b_{i_\Sigma}$. If $k\ge1$,
\begin{align*}
 \gamma^*=\sum_j\gamma_j&\le p^{m'}(W_0D-b'_0)+p^{m'-1}\sum_{j\ge1}(W_jD-b'_j)
 <p^{m'}\Bigl(WD-\sum_jb'_j\Bigr)\\
 &\le p^{m'}(WD-b_{i_\Sigma})\le p^{a-i_\Sigma}(WD-b_{i_\Sigma})\le u_{W,a},
\end{align*}
a contradiction. The inequality is strict because $W_jD-b'_j>0$. So $k=0$, the
product is $p^{m'}\sigma^{m'}(c_{W,\gamma^*/p^{m'}})$, and
$\gamma^*\le p^{m'}(WD-b_{i_0})\le p^{a-i_0}(WD-b_{i_0})\le\gamma^*$. So $i_0$
is a vertex of $(W,a)$, $m'=a-i_0$, and the exponent is $WD-b_{i_0}$. These
are the terms of $V_{W,a}$.
\end{proof}

\begin{lemma}\label{fil:lem:claim2}
For every $\kappa$, $c_{1,D}\equiv c'_{1,D}=-D\,l\,f_1(0)\bmod p$, a unit. For
$\kappa=0$, $c_{W,WD}\equiv c'_{W,WD}=-D\,l^W\xi_W(\psi_\tau)\bmod p$.
\end{lemma}

\begin{proof}
From $e_0=\sigma(x)^{-1}\circ e'\circ x$, the rules
$\delta(g\circ h)=\AdW(h^{-1})\delta(g)+\delta(h)$ and
$\delta(g^{-1})=-\AdW(g)\delta(g)$, and $\delta(\sigma x)=p\,\sigma(\delta x)$,
\[
 \delta(e_0)=\AdW(x^{-1})\,\delta(e')+\delta(x)-p\,\AdW(e_0^{-1})\,\sigma(\delta x).
\]
For $\kappa=0$, at weight $W$ and exponent $WD$, the difference
$\bigl(\AdW(x^{-1})-1\bigr)\delta(e')$ is a sum of products of one coefficient
of $\delta(e')\in\mathcal N_D$ and $k\ge1$ coefficients of
$\log x\in\mathcal N_{D/p}$, of exponents less than $WD$. The term
$\delta(x)\in\mathcal N_{D/p}$ has exponents at most $WD/p$, and the last term
is divisible by $p$. For $W=1$ and every $\kappa$ the same three remarks
apply. For the values of $c'$: $\delta(e')=-\sum_W\omega_W\ell_W$ with
$\omega_W=\xi_W(\psi)L^{W-1}\partial L+\sum_ic_{W,i}L^W\partial f_i$ by
Lemma~\ref{fil:lem:1.1}, $L=l\,t^{-D}(1+O(t))$, $\partial t^{-D}=Dt^{-D}$,
$\partial f_i\in t\WFp[[t]]$, and $\xi_W(\psi)\in\WFp[[t]]$ has constant term
$\xi_W(\psi_\tau)$.
\end{proof}

\begin{lemma}\label{fil:lem:claim3}
Let $\kappa\ge1$ and assume \textup{(E)}. Then~\eqref{fil:eq:0.10} holds.
\end{lemma}

\begin{proof}
For a jet $G\in\exp(\mathfrak p\otimes O)$ put
$v=(\partial G)\circ G^{-1}=\sum_W\omega_Wx^{W+1}\partial_x$, so that
$\delta(G^{-1})=-v$ and the coefficient of $g_W$ in $\delta(G^{-1})$ is
$-\omega_W/p^{e_W}$. From $G+\epsilon\,\partial G=(\mathrm{id}+\epsilon v)\circ G$
and the cocycle rule, $\partial\Schw(G)=(\tfrac16v'''\circ G)\,G'^2$. So with
$\Schw(G)/p^\kappa=\sum_j\varsigma_jx^j$ and the $\upsilon_W$ of
Lemma~\ref{fil:lem:P},
\begin{equation}\label{fil:eq:4.5}
 \sum_{W\ge2}\upsilon_W\frac{\omega_W}{p^{e_W}}\,x^{W-2}=\frac{v'''}{6p^\kappa}
 =\sum_{j\ge0}\partial\varsigma_j\cdot\bigl(G^{-1}\bigr)^j\bigl((G^{-1})'\bigr)^2 .
\end{equation}
We apply~\eqref{fil:eq:4.5} to $G_0=e_0^{-1}=X^{-1}\circ G\circ\sigma X$, where $G$
is the jet of the datum, $e'=G^{-1}$, and $X$ is the jet $x$ of
Lemma~\ref{fil:lem:4.4}. Let $\varsigma_j$ and $\varsigma^0_j$ be the
coefficients of $\Schw(G)/p^\kappa$ and $\Schw(G_0)/p^\kappa$. Fix $i$ with
$i=0$ or $b_{i-1}>b_i$, and put $k=k_{\kappa+i}$, $b=b_i=dk$ and $W_*=W_*(i)$.
So $\#\{i':b_{i'}>b\}=i$, and $W'D-b<0$ for $2\le W'<W_*$, $W'D-b>0$ for
$W'\ge W_*$. Call the \emph{top} of a coefficient of weight $W'$ its
coefficient of $t^{-(W'D-b)}$ modulo $p^{i+1}$. A coefficient of $x^j$ of a
Schwarzian has weight $j+2$.

(1) \emph{Tops of the $\varsigma_j$.} In
$\varsigma_j=L^{j+2}\sum_m(F_{2,m}/p^\kappa)\binom{m-2}jg_*^m$ the terms $m<k$
vanish modulo $p^{i+1}$. Further $F_{2,k}/p^\kappa=p^i\varpi_i$ with
$\varpi_i$ a unit, since $v_p(F_{2,k})\le\kappa+i$, and $v_p(F_{2,k})>\kappa+i-1$
because $k<k_{\kappa+i-1}$. The terms $m>k$ have exponents less than
$(j+2)D-b$. So the top of $\varsigma_j$ is $c_0\binom{k-2}jl^{\,j}$ with
$c_0=p^i\varpi_ic_*^kl^2$.

(2) \emph{Tops of the jets.} Modulo $p$, the coefficient of $x^{n+1}$ in $G$,
in $G\circ\sigma X$ and in $G_0$ lies in $P_{nD}$, and all three have the same
coefficient of $t^{-nD}$, that of $G_m=x/(1+l\,t^{-D}x)$. Indeed
$\psi\in H(\WFp[[t]])$ is $\equiv w/(1-f_1w)$ modulo $p$ and high powers of $w$
(Lemma~\ref{grp:lem:3.5}), so $G^{-1}\equiv x/(1+f_1Lx)$, and
$f_1L\equiv-l\,t^{-D}(1+O(t))$ modulo $p$, since $\kappa\ge1$ forces
$\tau\equiv-1$ and $f_1(0)=\frac{\tau-1}2\equiv-1$. The coefficient of $g_n$ in
$\log X$ lies in $P_{nD/p}$, and in $\log\sigma X$ it lies in $P_{nD}$ without
the exponent $nD$, since $X$ has integral exponents and $p\nmid nD$.

(3) \emph{The cocycle rule.}
$\Schw(G_0)=\bigl[\Schw(X^{-1})\circ(G\circ\sigma X)\bigr]\bigl((G\circ\sigma X)'\bigr)^2+\bigl[\Schw(G)\circ\sigma X\bigr](\sigma X')^2+\sigma\Schw(X)$.
By Lemma~\ref{fil:lem:P} and the argument of its part (P2), read backwards,
the coefficient of $x^{W'-2}$ in $\Schw(X^{\pm1})/p^\kappa$ satisfies the bounds
of weight $W'$ of $\mathcal N^\nu_D$ and of $\mathcal N^\nu_{D/p}$, and that of
$\Schw(G_0)/p^\kappa$ satisfies the bound of $\mathcal N^{\nu+}_D$, its exponents
being nonnegative. Consider the coefficient of $x^{W-2}$, $W\ge2$, at the
exponent $\theta=WD-b$, modulo $p^{i+1}$.

\emph{Third term.} Its coefficient at $t^{-\theta}$ is $\sigma$ of the
coefficient of $t^{-\theta/p}$ of $\Schw(X)/p^\kappa$. This is $0$ if
$p\nmid\theta$, and otherwise has valuation at least $\nu_W(\theta/D)=i$. If
$\theta<0$ it has valuation at least $\nu_W(\theta/pD)\ge i+1$, since
$\theta/p>\theta$. If $\theta>0$ its product with $\theta$ vanishes modulo
$p^{i+1}$.

\emph{Second term.} A product of a coefficient of $\varsigma_{W'-2}$, of exponent
$\gamma_1$ and valuation at least $\nu_{W'}(\gamma_1/D)$, and, if $W'<W$, of
coefficients of $\sigma X$ of total weight $W-W'$ and exponent
$\gamma_2<(W-W')D$ by (2). Then $\gamma_1=\theta-\gamma_2>W'D-b$, so
$\nu_{W'}(\gamma_1/D)\ge i+1$. Only $W'=W$ remains: the top of
$\varsigma_{W-2}$.

\emph{First term.} A product of a coefficient of $\Schw(X^{-1})/p^\kappa$ of
weight $W''\le W$ and exponent $\gamma_1$, and a coefficient of $x^{W-W''}$ of
$(G\circ\sigma X)^{W''-2}((G\circ\sigma X)')^2$, of exponent
$\gamma_2\le(W-W'')D$. So $\gamma_1\ge W''D-b$. If $\gamma_1>0$, the valuation
is at least $\nu_{W''}(p\gamma_1/D)\ge i+1$, because
$p\gamma_1>\gamma_1\ge W''D-b$. If $\gamma_1\le0$, the valuation is at least
$\nu_{W''}(\gamma_1/D)\ge i$, and at least $i+1$ unless $\gamma_1=W''D-b$. The
case $\gamma_1=0$ is excluded by (E). What remains is
$\sum_{W''<W_*,\,W''\le W}A_{W''}\binom{-W''-2}{W-W''}l^{\,W-W''}$, where
$A_{W''}$ is the top of the coefficient of weight $W''$ of
$\Schw(X^{-1})/p^\kappa$, and $\binom{-j-4}n(l\,t^{-D})^n$ is the top of the
coefficient of $x^n$ in $G_m^{\,j}G_m'^2/x^j=(1+l\,t^{-D}x)^{-j-4}$ by (2).

Hence, for the generating series in $z=lx$ of the tops, divided by $l^{W-2}$ in
weight $W$: for the weights with $WD-b<0$ the top of $\varsigma^0_{W-2}$ is the
coefficient of $z^{W-2}$ in $\mathsf s+\mathsf A^G$, and for $WD-b>0$ the top of
$\theta\,\varsigma^0_{W-2}$ is $\theta$ times that coefficient, where
\begin{gather*}
 \mathsf s(z)=c_0(1+z)^{k-2},\qquad \mathsf A^G(z)=(1+z)^{-4}\,\mathsf A\Bigl(\frac z{1+z}\Bigr),\\
 \mathsf A(z)=\sum_{2\le W''<W_*}A_{W''}l^{2-W''}z^{W''-2},
\end{gather*}
a polynomial of degree less than $j_0:=W_*-2$. Since $e_0$ is special,
$\varsigma^0_{W-2}\equiv0\bmod p^{i+1}$ for $W<W_*$, by (P3), as
$\nu_W(0)\ge i+1$. So $\mathsf s+\mathsf A^G\equiv0\bmod z^{j_0}$. The
substitution $\mathsf B\mapsto\mathsf B^G$ is the pullback of quadratic
differentials by $z\mapsto z/(1+z)$. Its inverse is
$\mathsf B\mapsto(1-z)^{-4}\mathsf B(z/(1-z))$, which sends $\mathsf s$ to
$c_0(1-z)^{-k-2}$ and preserves the order at $0$. Hence
$\mathsf A=-c_0\bigl[(1-z)^{-k-2}\bigr]_{<j_0}$ and
\[
 \mathsf s+\mathsf A^G=c_0\,\mathsf R^G,\qquad \mathsf R(z)=\sum_{j\ge j_0}r_jz^j,\qquad r_j=\binom{k+1+j}j .
\]

(4) \emph{Conclusion.} In~\eqref{fil:eq:4.5} for $G_0$, at weight $W\ge W_*$ and
exponent $WD-b$, modulo $p^{i+1}$, a product of a coefficient of
$\partial\varsigma^0_j$, of exponent $\gamma_1\ge0$ and valuation at least
$\nu_{j+2}(\gamma_1/D)$, and a coefficient of $x^{W-2-j}$ of
$(G_0^{-1})^j((G_0^{-1})')^2$, of exponent at most $(W-2-j)D$, vanishes unless
$\gamma_1=(j+2)D-b$, as in (3). So only the tops enter, with $j\ge j_0$, and
$\partial$ multiplies the top of $\varsigma^0_j$ by
$(j+2)D-dk\equiv d(j+2-k)\bmod p$, since $D\equiv d\bmod p$. With
$\mathsf D=d\,(z\partial_z+2-k)$ and the inverse pullback, the top of
$G_0^{-1}$ being $G_m^{-1}$ by (2), the generating series of the tops of the
right side of~\eqref{fil:eq:4.5} is $c_0$ times
\begin{align*}
 (1-z)^{-4}\bigl(\mathsf D\,\mathsf R^G\bigr)\Bigl(\frac z{1-z}\Bigr)&=d\,\Bigl(z(1-z)\mathsf R'-(4z+k-2)\mathsf R\Bigr)\\
 &=d\sum_{n\ge j_0}\Bigl((n-k+2)\,r_n-(n+3)\,r_{n-1}[n>j_0]\Bigr)z^n .
\end{align*}
For the first equality write $y=z/(1+z)$, so that
$z\partial_z\bigl(\mathsf R(y)(1+z)^{-4}\bigr)=(1+z)^{-4}\bigl(y(1-y)\mathsf R'(y)-4y\mathsf R(y)\bigr)$.
For $n>j_0$ the coefficient is that of the untruncated series
$\mathsf R=(1-z)^{-k-2}$, for which the bracket is $-(k-2)(1-z)^{-k-1}$, so it
equals $-d(k-2)\binom{k+n}n$. For $n=j_0$ it is
$d(j_0+2-k)\binom{k+1+j_0}{j_0}$. With $n=W-2$ and the left side
of~\eqref{fil:eq:4.5}, whose coefficient is $-\upsilon_Wc_{W,\bullet}$, this
is~\eqref{fil:eq:0.10}. If $b<2D$, then $j_0=0$, $\mathsf A=0$, the tops of
$\varsigma^0$ and $\varsigma$ agree, and $c_{W,WD-b}\equiv c'_{W,WD-b}$. By
Lucas' theorem, with $c$ the lowest digit of $k$,
$\binom{k+W-2}{W-2}\not\equiv0$ if and only if $c+W-2\le p-1$, and
$\binom{k+W-1}{W-2}\not\equiv0$ if and only if $c\le p-W$ or $c=p-1$. This gives
the nondegeneracy criterion of Section~\ref{fil:sec:0}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{fil:thm:A.4}\textup{(b)}, \textup{(c)}]
\emph{The inclusion $\Lambda(v)\subseteq I(v)+\mathfrak p_{\ge M'}$ under (N).}
It suffices to show $p^ag_W\in I(u_{W,a})+\mathfrak p_{\ge M'}$ for all pairs
$(W,a)$ with $W<M'$ and $u_{W,a}>0$. Then
$p^{a_W(v)}g_W\in I(u_{W,a_W(v)})+\mathfrak p_{\ge M'}\subseteq I(v)+\mathfrak p_{\ge M'}$,
as $u_{W,a_W(v)}\ge v>0$. For $a\ge M$ there is nothing to prove. Use
induction on the finitely many values $\gamma^*$ of the $u_{W,a}$, $W<M'$,
$a<M$, in decreasing order. Let $\mathcal T$ be the set of pairs with
$u_{W,a}=\gamma^*$, let $N\ge N^*(\gamma^*)$, and
$F=\mathfrak F_N(e_0)_{\gamma^*}\in I(\gamma^*)\otimes\WFp$ (Lemma~\ref{fil:lem:4.4}).
By part (a) the coefficient of $g_{W'}$ in $F$ is divisible by $p^{a'}$,
$a'=a_{W'}(\gamma^*)$, the least $a'$ with $u_{W',a'}\ge\gamma^*$. Let $W'<M'$.
If $u_{W',a'}>\gamma^*$, then
$p^{a'}g_{W'}\in I(u_{W',a'})+\mathfrak p_{\ge M'}\subseteq I(\gamma^*)+\mathfrak p_{\ge M'}$
by induction. If $u_{W',a'}=\gamma^*$, then $(W',a')\in\mathcal T$, the
coefficient is $\equiv V_{W',a'}\bmod p^{a'+1}$ by Lemma~\ref{fil:lem:claim1},
and $p^{a'+1}g_{W'}\in I(u_{W',a'+1})+\mathfrak p_{\ge M'}\subseteq I(\gamma^*)+\mathfrak p_{\ge M'}$
by induction. Hence
\[
 \sum_{(W,a)\in\mathcal T}V_{W,a}\,g_W\in\bigl(I(\gamma^*)+\mathfrak p_{\ge M'}\bigr)\otimes\WFp ,
\]
and the right side is stable under $1\otimes\sigma$. So it contains
$\sum_{\mathcal T}p^a\sigma^j(\lambda_{W,a})g_W$ for all $j\ge0$, where
$V_{W,a}=p^a\lambda_{W,a}$. By (N) the reductions $\bar\lambda_{W,a}$,
$(W,a)\in\mathcal T$, are $\Fp$-linearly independent. So the Moore matrix
$(\bar\lambda_{W,a}^{\,p^j})_{0\le j<|\mathcal T|}$ is invertible, and so is
$(\sigma^j\lambda_{W,a})$ over $\WFp$. Hence
$p^ag_W\in(I(\gamma^*)+\mathfrak p_{\ge M'})\otimes\WFp$ for every
$(W,a)\in\mathcal T$, and so $p^ag_W\in I(\gamma^*)+\mathfrak p_{\ge M'}$, since
$\WFp$ is faithfully flat over $\Zp$.

\emph{Conclusion.} With part (a),
$I(v)+\mathfrak p_{\ge M'}=\Lambda(v)+\mathfrak p_{\ge M'}$ for every $v>0$. As
$v\to0^+$, $a_W(0^+)=\#\{i:b_i\ge WD\}=n_W$ by (E), and
$\mathfrak g=\bigcup_{v>0}I(v)$, since $\Gamma_K$ is the inertia group. So
$\mathfrak g+\mathfrak p_{\ge M'}=\Lambda^0+\mathfrak p_{\ge M'}$: the image of
$\Gamma_K$ modulo $\Nott_{(M')}$ is $\exp\bigoplus_{W<M'}p^{e_W+n_W}\Zp\ell_W$,
which is everything if and only if $n_2=0$, that is, $b_0<2D$, or $\kappa=0$.
The image of $\Gamma_K^v$ in $\exp(\mathfrak p_M)/\exp(\mathfrak p_{\ge M'})$ is
therefore $\exp$ of $\bigoplus_{W<M'}p^{e_W+a_W(v)}\ell_W$ for every $M$. The
limit over $M$ is~\eqref{fil:eq:0.4}, and the description in label coordinates
is Lemma~\ref{fil:lem:0.2}, applied modulo the weights at least $M'$, since
$e_W+a_W(v)$ is nonincreasing for $W\ge2$. For $\kappa=0$ the exponents are
nonincreasing for $W\ge1$, $u_{W,a}=WDp^a$ by Lemma~\ref{fil:lem:claim2}, and
the coordinates $b_W$ may be used by~\eqref{fil:eq:2.2}. This is (b). Under
(N$_1$), or $dk_0=D$ with $\varpi\alpha\notin\Fp$, (N) holds with $M'=p$ and
$u_{W,a}=p^a(WD-dk_0)$ by Lemma~\ref{fil:lem:N1}. For the tie,
$c_{1,D}=-D\,l\,f_1(0)$ and, by~\eqref{fil:eq:4.5} at $x^0$,
$c_{2,D}\equiv-\partial\varsigma_0$ at $t^{-D}$, and $f_1L$ and $\varsigma_0$
reduce to $a$ and $w_0$. This is (c).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{fil:thm:A.4}\textup{(d)}]
Work modulo $p$ in $\Fpbar((u_X))$. Then $\partial$ reduces to the derivation
$-u_X\,d/du_X$, and $\sigma$ to $x\mapsto x^p$.

\emph{Step 1: calculus in characteristic $p$.} We have $y=X+\Phibar(y^p)$, so
$\partial y=-dX$, since $\partial$ kills $p$-th powers and $\partial X=-dX$. The
element $[\lambda]A$ of Section~\ref{fil:sec:datum} reduces to $\bar U$ with
$\bar U=\bar c_1\bar U^p$, where $\bar c_1=\Phibar'(y^p)=\overline{\Phit}'(y)^p$. So
$\bar U^{p-1}=\overline{\Phit}'(y)^{-p}$ is a $p$-th power,
$(p-1)\bar U^{p-2}\partial\bar U=0$, and $\partial\bar U=0$. As $\bar L=\bar U/y$,
$\partial\bar L=(dX/y)\bar L$, and
\begin{equation}\label{fil:eq:4.6}
 \partial(\bar L^ay^m)=d\,(a-m)\,\tfrac Xy\,\bar L^ay^m .
\end{equation}
Here $X/y\in1+u_X\Fpbar[[u_X]]$ and $\bar L=\bar l\,u_X^{-D}(1+u_X\Fpbar[[u_X]])$.

\emph{Step 2: the weight-$W$ coefficient of $\delta(e')$.} Let
$\psi(w)=\sum_k\gamma_kw^k=\bigl(\Phit(g_*(1+w))-\Phit(g_*)\bigr)/\bigl(g_*\Phit'(g_*)\bigr)$
and $G(x)=\psi(Lx)/L$. The Schwarzian is invariant under affine
post-composition, and $\Schw(f\circ\lambda)=\lambda'^2\,\Schw(f)\circ\lambda$. So
$\Schw(G)(x)=L^2g_*^2\,\Schw(\Phit)(g_*(1+Lx))$, and with $F_2=T^2\Schw(\Phit)$,
$\Schw(G)/p^\kappa=\sum_j\varsigma_jx^j$ with
$\varsigma_j=L^{j+2}\sum_m(F_{2,m}/p^\kappa)\binom{m-2}jg_*^m$. Next,
$h=G^{-1}=x+h_2x^2+\cdots$ has $\Schw(h)=-(\Schw(G)\circ h)h'^2\equiv0\bmod p$, as
$\kappa\ge1$. The coefficient of $x^{n-3}$ in $\Schw(h)$ is $n(n-1)(n-2)h_n$ plus
a polynomial in $h_2,\dots,h_{n-1}$, and $n(n-1)(n-2)$ is a unit for
$3\le n\le p-1$. The M\"obius map $x/(1-h_2x)$ has Schwarzian $0$ and the same
$h_2=-f_1L$. By induction on $n\le p-1$, $G^{-1}\equiv x/(1+f_1Lx)\bmod(p,x^p)$.
Insert this into~\eqref{fil:eq:4.5}. As $W\le p-2$, only the coefficients of
$x^{\le p-3}$ of $G^{-1}$ enter, and $(G^{-1})^j((G^{-1})')^2\equiv x^j(1+f_1Lx)^{-j-4}$,
whose coefficient of $x^{W-2}$ is $\binom{-j-4}{W-2-j}(f_1L)^{W-2-j}$. With
\eqref{fil:eq:4.6} for $\partial\bar\varsigma_j$,
\begin{multline*}
 \upsilon_W\,\frac{\omega_W}{p^\kappa}\equiv d\,\tfrac Xy\,\bar L^W\sum_m\bar q_my^m\sum_{j=0}^{W-2}\binom{-j-4}{W-2-j}\binom{m-2}j(j+2-m)\,\bar f_1(y)^{W-2-j}\\
 =d\,\tfrac Xy\,\bar L^W\,S_W(y)\pmod p .
\end{multline*}
Indeed $(j+2-m)\binom{m-2}j=-(m-2)\binom{m-3}j$ and
$\binom{-j-4}n=(-1)^n\binom{W+1}n$ for $n=W-2-j$, so the inner sum is
$-(m-2)\sum_j\binom{W+1}{W-2-j}(-\bar f_1)^{W-2-j}\binom{m-3}j=Q_{W,m}(\bar f_1)$.
The coefficient of $g_W$ in $\delta(e')$ is $-\omega_W/p^\kappa$, as $e_W=\kappa$,
and $\upsilon_W=\binom{W+1}3$ is a unit. So by Step 1 its reduction has
$u_X$-order $-WD+d\ord_yS_W$, and its top exponent is $P_W$. At $\bar f_1=-1$,
$Q_{W,m}(-1)=-(m-2)\binom{m+W-2}{W-2}$ by Vandermonde's identity, and $\bar q_m=0$
for $m<k_0$. This gives $P_W\le\hat\tau_W$ and the criterion for equality.

\emph{Step 3: exponent bounds modulo $p$.} In $\mathfrak p/p\mathfrak p$,
$[g_i,g_j]\equiv0$ for $i,j\ge2$, since the factor is
$p^{e_i+e_j-e_{i+j}}$, divisible by $p^\kappa$, also for $i+j=p-1$, where
$e_{p-1}\ge\kappa-1$. Further $[g_1,g_1]=0$ and $[g_1,g_j]=(1-j)g_{j+1}$ for
$2\le j\le p-3$. So an iterated bracket that is nonzero modulo $p$ has at most
one entry of weight at least $2$, and if its first entry has weight $1$ the
second has weight at least $2$. By Lemma~\ref{fil:lem:P}, modulo $p$: the
coefficient of $g_h$, $h\ge2$, in $\delta(e')$, $\log e_0$ and $\delta(e_0)$ has
exponents at most $\hat\tau_h$, and $\log e_0$ and $\delta(e_0)$ have none if
$\hat\tau_h<0$, their exponents being nonnegative. In $\log x$ and $\delta(x)$ it
has exponents at most $\hat\tau_h/p$ if $\hat\tau_h\ge0$ and at most $\hat\tau_h$ if
$\hat\tau_h<0$. Weight-one coefficients have exponents at most $D$ in
$\delta(e')$, $\log e_0$ and $\delta(e_0)$, and at most $\lfloor D/p\rfloor<D/p$ in
$\log x$, whose exponents are integers. Also $\sigma^{-n}\log e_0$ has exponents
at most $\hat\tau_h/p^n$, resp.\ $D/p^n$. Note
$\hat\tau_h=\hat\tau_{W-1}-(W-1-h)D$, and for $W\ge3$ the hypothesis
$b_0<(W-2)D$ gives $\hat\tau_{W-1}>D$ and $\hat\tau_{W-2}>0$.

\emph{Step 4: for $W\ge3$, only $P_W$ and one bracket lie above $\mathsf B_W$.}
(i) $c_{W,\gamma}\equiv c'_{W,\gamma}\bmod p$ for $\gamma\ge\mathsf B_W$. By the
proof of Lemma~\ref{fil:lem:claim2},
$\delta(e_0)\equiv\AdW(x^{-1})\delta(e')+\delta(x)\bmod p$. The weight-$W$ terms
of $\AdW(x^{-1})\delta(e')-\delta(e')$ are brackets of one entry from $\delta(e')$
and $k\ge1$ entries from $\log x$. If the entry from $\delta(e')$ has weight
$h=W-k\ge2$, the others have weight $1$, and the exponent is at most
$\hat\tau_{W-1}-(k-1)D+k\lfloor D/p\rfloor<\mathsf B_W$. If it has weight $1$, the
next entry has weight $h=W-k\ge2$ and the remaining $k-1$ have weight $1$. The
exponent is then at most $D+\hat\tau_h/p+(k-1)D/p=D+\hat\tau_{W-1}/p<\mathsf B_W$ if
$\hat\tau_h\ge0$, and at most
$D+\hat\tau_h+(k-1)D/p=\mathsf B_W-(k-2)D(1-\frac1p)<\mathsf B_W$ if $\hat\tau_h<0$, in
which case $h\le W-3$ and $k\ge3$. The weight-$W$ terms of $\delta(x)$ have all
entries from $\log x$, with exponent at most $\hat\tau_W/p<\mathsf B_W$ if the entry
of weight at least $2$ has $\hat\tau_h\ge0$, and at most
$\hat\tau_W-(W-h)D(1-\frac1p)<\mathsf B_W$ otherwise, where $W-h\ge3$. (ii) At
period $p$,
$\mathfrak F_N(e_0)=\AdW\bigl((\sigma^{-1}e_0\circ\cdots\circ\sigma^{-N}e_0)^{-1}\bigr)\delta(e_0)$.
Its weight-$W$ terms other than $c_{W,\gamma}$ are brackets of one entry from
$\delta(e_0)$ and $k\ge1$ entries from the $\sigma^{-n}\log e_0$, $n\ge1$. With the
entry from $\delta(e_0)$ of weight $W-k\ge2$, the exponent is at most
$\hat\tau_{W-k}+kD/p$. This is less than $\mathsf B_W$ for $k\ge2$, and for $k=1$ it
equals $\mathsf B_W$ exactly when the entries are $c_{W-1,\hat\tau_{W-1}}$ and the
weight-one coefficient of $\sigma^{-1}\log e_0$ at $t^{-D/p}$, namely
$\sigma^{-1}(c_{1,D}/D)$. With the entry from $\delta(e_0)$ of weight $1$, the
exponent is at most $D+\hat\tau_{W-1}/p<\mathsf B_W$. Since
$\AdW(\exp(-Y'))Z=Z+[Z,Y']+\cdots$ and $[g_{W-1},g_1]=(W-2)g_W$ for
$W-1\le p-3$, the coefficient of $g_W$ in $\mathfrak F_N(e_0)_\gamma$ is, modulo
$p$,
\begin{gather*}
 c'_{W,\gamma}\quad(\gamma>\mathsf B_W),\\
 (W-2)\,c_{W-1,\hat\tau_{W-1}}\,\sigma^{-1}\bigl(c_{1,D}/D\bigr)\quad(\gamma=\mathsf B_W),
\end{gather*}
using $c'_{W,\mathsf B_W}=0$, as the exponents of $\delta(e')$ are integers. By
Lemma~\ref{fil:lem:claim2}, $c_{1,D}/D$ is a unit. The pair $(W-1,0)$ is
nondegenerate if and only if $c_{W-1,\hat\tau_{W-1}}$ is a unit, and
$1\le W-2\le p-4$.

\emph{Step 5: the jump for $W\ge3$.} Let $\mathfrak b=\mathfrak p_{\ge W+1}+p\mathfrak p$,
an ideal, and $v>\hat\tau_{W-1}$, so $v>D$. By part (a), $I(v)\subseteq\Lambda(v)$,
and $a_{W'}(v)\ge1$ for $W'<W$, since $u_{W',0}=\hat\tau_{W'}\le\hat\tau_{W-1}$ and
$u_{1,0}=D$. So $I(v)\subseteq\Zp g_W+\mathfrak b$. Brackets of $\mathfrak p$ with
$\Zp g_W+\mathfrak b$ lie in $\mathfrak b$, by Step 3 and
$[g_1,g_W]\in\mathfrak p_{\ge W+1}$. Hence by Lemma~\ref{fil:lem:4.4} at period
$p$, $\bigl((I(v)+\mathfrak b)/\mathfrak b\bigr)\otimes\Fpbar$ is the $\sigma$-stable
span of the reductions of the $\mathfrak F_N(e_0)_\gamma$, $\gamma\ge v$, which are
their $g_W$-coefficients times $g_W$. It is $\Fpbar g_W$ or $0$ according as
some $\gamma\ge v$ has a nonzero coefficient. By Step 4 the largest such $\gamma$
is $P_W$ if $P_W>\mathsf B_W$, since $c'_{W,P_W}\ne0$ and $c'_{W,\gamma}=0$ for
$\gamma>P_W$, and it is $\mathsf B_W$ if $P_W<\mathsf B_W$ and $(W-1,0)$ is
nondegenerate. Both values exceed $\hat\tau_{W-1}$, so $u^\circ_W$ is this
$\gamma$, and $I(v)\not\subseteq\mathfrak b$ if and only if $v\le u^\circ_W$.

\emph{Step 6: $W=2$.} No bracket of nonzero weight-one entries lands in weight
$2$ modulo $p$. So the coefficient of $g_2$ in $\mathfrak F_N(e_0)_\gamma$ is
$c_{2,\gamma}$, and $c_{2,\gamma}-c'_{2,\gamma}$ is congruent to the weight-two
coefficient of $\partial\log x$, with exponents at most $\hat\tau_2/p$. Let
$\mathfrak b_2=\mathfrak p_{\ge3}+p\mathfrak p$. The quotient $\mathfrak p/\mathfrak b_2$ is
abelian with basis $g_1,g_2$, so $((I(v)+\mathfrak b_2)/\mathfrak b_2)\otimes\Fpbar$ is
the $\sigma$-stable span of the vectors $(c_{1,\gamma},c_{2,\gamma})\bmod p$,
$\gamma\ge v$. If $P_2>D$, then for $v>D$ the $g_1$-coordinates vanish by part
(a), and as in Step 5, $u^\circ_2=P_2$. If $\hat\tau_2/p<P_2<D$, then for
$P_2<v\le D$ all $c_{2,\gamma}$, $\gamma\ge v$, vanish, so $g_2\notin I(v)+\mathfrak b_2$.
At $v=P_2$ the span contains $(c_{1,D},0)$ with $c_{1,D}$ a unit, hence
$\Fpbar g_1$, and $(c_{1,P_2},c_{2,P_2})$ with $c_{2,P_2}\ne0$, hence $g_2$. So
$u^\circ_2=P_2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{fil:thm:A.4}\textup{(d)}, general statement]
We first give an explicit model of the group modulo $p$, in which $e'$,
$\Theta_N$ and the ideals $I(v)$ can be read off weight by weight.

\emph{Step 7: the group modulo $p$.} For an $\Fp$-algebra $A$ let
\[
 V_A=\bigoplus_{n=4}^{p+1}AR^{-n}=R^{-4}A[[R^{-1}]]/R^{-p-2}A[[R^{-1}]],
\]
let $\mathrm{tr}_c$ be the translation $f(R)\mapsto f(R+c)$ on $V_A$, and let
$\mathfrak G(A)=A\times V_A$ with product
$(c_1,s_1)(c_2,s_2)=(c_1+c_2,\ \mathrm{tr}_{c_2}s_1+s_2)$. The weight of $R^{-n}$ is
$n-2$, $V_{\ge W}$ is spanned by the $R^{-n}$ with $n\ge W+2$, and
$V'=\bigoplus_{n=4}^{p}AR^{-n}$. Since $\binom{-n}{p+1-n}\equiv0$ for $2\le n\le p$
and $(R+c)^{-p}\equiv R^{-p}$, the lines of $R^{-p}$ and $R^{-p-1}$ are fixed by
translations, and $\mathfrak G=(\mathbb G_a\ltimes V')\times\mathbb G_a$. On $V'$ the
operator $D_R=d/dR$ is a single nilpotent Jordan block, since
$D_RR^{-n}=-nR^{-n-1}$ with $p\nmid n$ for $4\le n\le p-1$, so the $D_R$-stable
subspaces of $V'\otimes\Fpbar$ are the $V'_{\ge w}$. Moreover
$\mathrm{tr}_c-1=cD_R\cdot(\text{unit})$.

Let $A$ be a perfect closure of $K$ or $\Fpbar$ and $\tilde A$ its Witt ring. By
Lemma~\ref{fil:lem:0.1}, $G(\mathfrak p_\kappa\otimes\tilde A)$ is the group of jets
$h=x+h_2x^2+\cdots$ modulo $x^{p+1}$ with $\Schw(h)\equiv0\bmod p^\kappa$. By the
induction of Step 2, $h\equiv x/(1+c(h)x)\bmod(p,x^p)$ with $c(h)=-h_2\bmod p$.
Write $\Schw(h)/p^\kappa\equiv\sum_js_jx^j\bmod(p,x^{p-2})$ and
$s(h)=\sum_{j=0}^{p-3}s_jR^{-j-4}$. The cocycle rule for $\Schw$, divided by
$p^\kappa$ and reduced, reads $s(g\circ h)=h^*s(g)+s(h)$, where $h^*$ is the
pull-back of quadratic differentials $x^jdx^2=R^{-j-4}dR^2$ by the M\"obius map
$R\mapsto R+c(h)$. So
\begin{equation}\label{fil:eq:4.7a}
 h\longmapsto(c(h),s(h)),\qquad G(\mathfrak p_\kappa\otimes\tilde A)\to\mathfrak G(A),
\end{equation}
is a homomorphism. It kills $\exp(p\,\mathfrak p_\kappa\otimes\tilde A)$, where
$h_n\in p^{\kappa+1}$ for $n\le p-1$ and $h_p\in p^\kappa$. On
$\exp(\sum_Wa_Wg_W)$ it gives $s_{W-2}=(W+1)W(W-1)p^{e_W-\kappa}a_W$ plus a
polynomial in $a_2,\dots,a_{W-1}$. The leading factor is a unit for
$2\le W\le p-1$, since $e_W=\kappa$ for $W\le p-2$, and $e_{p-1}=\kappa-1$ where $p$
divides $(W+1)W(W-1)$ exactly once. So~\eqref{fil:eq:4.7a} induces an isomorphism
$G(\mathfrak p/p\mathfrak p\otimes A)\cong\mathfrak G(A)$, compatible with $\sigma$,
$\partial$ and the Galois action, sending $\mathfrak p_{\ge W}/p$ to $V_{\ge W}$, $g_W$
to a unit multiple of $R^{-W-2}$ modulo $V_{\ge W+1}$, and $\mathrm{ad}(g_1)$ to
$\pm D_R$. Writing Lie algebra elements as pairs $(w,q)$, a direct computation
with the product, using $g^{-1}=(-c,-\mathrm{tr}_{-c}s)$, gives
\begin{gather*}
 \delta(c,s)=(\partial c,\ \partial s-\partial c\cdot D_Rs),\\
 \AdW(g)(w,q)=\bigl(w,\ \mathrm{tr}_{-c(g)}(w\,D_Rs(g)+q)\bigr),\\
 [(w_1,q_1),(w_2,q_2)]=(0,\ w_2D_Rq_1-w_1D_Rq_2). \label{fil:eq:4.7b}
\end{gather*}
An element has \emph{slope at most $\mu$} if its first coordinate has exponents
at most $\mu$ and its coefficient of $R^{-W-2}$ has exponents at most $W\mu$.
By~\eqref{fil:eq:4.7b} these elements form a subgroup stable under $\exp$,
$\log$, $\delta$ and $\AdW$, and $\sigma^{\pm1}$ multiplies the slope by $p^{\pm1}$.

\emph{Step 8: the datum and $\Theta_N$.} By Step 2, $c(e')=\mathsf b$ and
$s(G)=\varsigma=\sum_j\bar\varsigma_jR^{-j-4}$ with
$\bar\varsigma_j=\bar L^{j+2}\sum_m\bar q_m\binom{m-2}jy^m$. From $G\circ G^{-1}=1$,
$s(e')=-\varsigma(R+\mathsf b)$, and since $\binom{-j-4}n=(-1)^n\binom{W+1}n$ for
$n=W-2-j$, the coefficient of $R^{-W-2}$ in $\varsigma(R+\mathsf b)$ is
$\bar L^WA_W=\varsigma^{\mathsf b}_W$. For $W=p-1$ only $n=0$ survives, as
$\binom{p}{n}\equiv0$, so that coefficient is $\mathfrak c=\bar L^{p-1}A_{p-1}$. So
\[
 e'=(\mathsf b,\,-\varsigma^{\mathsf b}),\qquad
 \delta(e')=(\partial\mathsf b,\ \Omega),\qquad
 \Omega=-\partial\varsigma^{\mathsf b}+\partial\mathsf b\,D_R\varsigma^{\mathsf b}=-(\partial\varsigma)(R+\mathsf b).
\]
By~\eqref{fil:eq:4.6} the coefficient of $R^{-W-2}$ in $\Omega$ is
$\Omega_W=-d\frac Xy\bar L^WS_W$ with
$S_W=(W-y\frac d{dy})A_W+(W+1)(\bar f_1-y\bar f_1')A_{W-1}$. Step 2 evaluated the
same coefficient through~\eqref{fil:eq:0.14}, so the two expressions for $S_W$
agree. The element $e'$ has slope at most $D$. With
$f_N=\sigma^{-1}e'\circ\cdots\circ\sigma^{-N}e'$ one has $c(f_N)=\mathsf b_1$ and
$s(f_N)=-\sum_{n=1}^N\mathrm{tr}_{\mathsf b_{n+1}}\sigma^{-n}\varsigma^{\mathsf b}$,
and~\eqref{fil:eq:4.7b} with $g=f^{-1}$ gives
$\AdW(f^{-1})(w,q)=(w,\ -wD_Rs(f)+\mathrm{tr}_{c(f)}q)$. Hence
\[
 \Theta_N=(\partial\mathsf b,\ \Xi),\qquad
 \Xi=\Omega(R+\mathsf b_1)+\partial\mathsf b\sum_{n=1}^N\bigl(D_R\,\sigma^{-n}\varsigma^{\mathsf b}\bigr)(R+\mathsf b_{n+1}).
\]
Expanding the translations with $\binom{-(W-k+2)}k=(-1)^k\binom{W+1}k$ and
$(W+1-k)\binom{W+1}k=(k+1)\binom{W+1}{k+1}$ gives $\Xi_W$ of~\eqref{fil:eq:0.19}
as the coefficient of $R^{-W-2}$.

\emph{Step 9: above $D$ the ideals are spanned by the coefficients of $\Xi$.}
Since $\mathsf b$ has pole $D$ prime to $p$, the image of $\Gamma_K$ in
$\mathfrak G(\Fp)/V=\Fp$ is everything, $I(v)$ maps onto it for $v\le D$, and
$I(v)\subseteq V$ for $v>D$. So $\mathfrak g$ contains some $(1,q_0)$, and
by~\eqref{fil:eq:4.7b} the ideal generated by a subset of $V$ is its
$D_R$-stable span. Let $x$ be the gauge of the proof of
Lemma~\ref{fil:lem:claim2}, $e'=\sigma(x)\circ e_0\circ x^{-1}$. By (P3), $x$ has
slope at most $D/p$ and $e_0$ slope at most $D$. By~\eqref{fil:eq:4.2},
$\mathfrak F_N(e_0)=\AdW(z_N)\Theta_N+C_N$ with $z_N=\sigma^{-N}x^{-1}$ of slope at most
$D/p^{N+1}$ and $C_N=\AdW(f_N(e_0)^{-1})\delta(x)$ of slope at most $D/p$, so $C_N$
has exponents below $D$. Put $\varepsilon_N=D/p^N$. By~\eqref{fil:eq:4.7b},
$\AdW(z_N)\Theta_N=(\partial\mathsf b,\ \mathrm{tr}_{-c(z_N)}(\partial\mathsf b\,D_Rs(z_N)+\Xi))$.
The term $\partial\mathsf b\,D_Rs(z_N)$ has exponents at most
$D+(p-1)D/p^{N+1}<D+\varepsilon_N$, and $C_N$ has exponents at most $(p-1)D/p<D$, so
neither meets $\gamma>D+\varepsilon_N$. Since
$\mathrm{tr}_{-c}=\sum_k\frac{(-c)^k}{k!}D_R^k$ and $c(z_N)^k$ has exponents below
$\varepsilon_N$, for $\gamma>D+\varepsilon_N$ the coefficient
$\mathfrak F_N(e_0)_\gamma\in V\otimes\Fpbar$ is a combination of the
$D_R^k\Xi_{\gamma'}$ with $\gamma'\ge\gamma-\varepsilon_N$. Conversely
$\Theta_N=\AdW(z_N^{-1})(\mathfrak F_N(e_0)-C_N)$ expresses each $\Xi_\gamma$,
$\gamma>D+\varepsilon_N$, through the $D_R^k\mathfrak F_N(e_0)_{\gamma'}$ with
$\gamma'\ge\gamma-\varepsilon_N$. Let $J_N(v)$ be the $\sigma$- and
$D_R$-stable span of the $\Xi_\gamma$, $\gamma\ge v$. By Theorem~\ref{fil:thm:4.1},
$I(v)\otimes\Fpbar\subseteq J_N(v-\varepsilon_N)$ and
$J_N(v)\subseteq I(v-\varepsilon_N)\otimes\Fpbar$ when $v-2\varepsilon_N>D$. Choosing
$\varepsilon'$ with $v-3\varepsilon'>D$ and $I(v-2\varepsilon')=I(v)$, and $N$ with
$\varepsilon_N\le\varepsilon'$ and $N\ge N^*(v-2\varepsilon')$, so that
Theorem~\ref{fil:thm:4.1} applies at the levels $v$ and
$v-\varepsilon'-\varepsilon_N$, gives $I(v)\otimes\Fpbar=J_N(v-\varepsilon')$. This is the
first assertion of (i).

\emph{Step 10: the jumps above $D$ for $W\le p-2$.} Let $v>D$ and
$\mathcal U=I(v)\otimes\Fpbar$. Its projection $\mathcal U'$ to $V'$ is $D_R$-stable,
so $\mathcal U'=V'_{\ge w}$ with $w=w(v)$ the least weight at most $p-2$ occurring
in some $\Xi_\gamma$, $\gamma\ge v-\varepsilon'$. For $W\ge w$, applying
$D_R^{W-w}$ to an element of $\mathcal U$ whose $V'$-component has lowest weight
$w$ gives $R^{-W-2}\in\mathcal U+V_{\ge W+1}$, and for $W<w$ this fails. Since
$I(v)$ is defined over $\Fp$, this is the criterion of (i). Thus for $v>D$,
$v\le u^\circ_W$ if and only if $\mathsf t^N_{\le W}\ge v-\varepsilon'$ for all small
$\varepsilon'$ and $N\ge N(v,\varepsilon')$. So $\lim_N\mathsf t^N_{\le W}=u^\circ_W$ if
$u^\circ_W>D$, and $u^\circ_W>D$ if $\liminf_N\mathsf t^N_{\le W}>D$.

The top exponent of $\Xi_W$. Write $\mathsf b=\beta u_X^{-D}+\cdots$ with
$\beta\ne0$ ($\bar f_1(0)=-1$). Then $\mathsf b_n$ has top term
$\beta^{1/p^n}u_X^{-D/p^n}$, $\Omega_{W'}$ has top exponent $P_{W'}$, and
$(\varsigma^{\mathsf b}_{W'})^{1/p^n}$ has top exponent $\pi_{W'}/p^n$. For $W\le p-2$ the
binomial coefficients in~\eqref{fil:eq:0.19} are units, so its terms have top
exponents $\mathrm I_k=P_{W-k}+\frac{kD}p$ ($0\le k\le W-2$) and
$\mathrm{II}_{n,k}=D+p^{-n}\bigl(\pi_{W-1-k}+\frac{kD}p\bigr)$ ($n\ge1$,
$0\le k\le W-3$), with nonzero coefficients independent of $N$. For $\mathrm{II}_{n,k}$ this needs
$n<N$ or $k=0$, because $\mathsf b_{N+1}=0$, so we take $N\ge2$; for $N=1$ the
terms $\mathrm{II}_{1,k}$ with $k\ge1$ vanish. Since
$\mathrm{II}_{n,k}<\mathrm{II}_{1,k}$ for $n\ge2$ whenever $\mathrm{II}_{n,k}>D$, we get
$\mathsf t^N_W\le\max(\mathsf T_W,D)$. The $\mathrm I_k$ lie in $\frac1p\Z$ with
distinct fractional parts $kD/p$, the $\mathrm{II}_{1,k}$ with $k\ge1$ have exact
denominator $p^2$ and are distinct modulo $\frac1p\Z$, and
$\mathrm{II}_{1,0}\in\frac1p\Z$. So only $\mathrm I_k$ and $\mathrm{II}_{1,0}$ can tie,
with combined coefficient
$(-1)^k\binom{W+1}k\beta^{k/p}\omega-(W+1)D\beta\alpha^{1/p}$. This proves (i)
and~\eqref{fil:eq:0.22}.

\emph{Step 11: at and below $D$.} Let $H'\subseteq(\mathbb G_a\ltimes V')(\Fp)$ be the
image of $\Gamma_K$. Conjugation by $(1,q_0)$ acts on $H'\cap V'$ as
$\mathrm{tr}_{\pm1}$, so $H'\cap V'$ is $D_R$-stable and equals
$V'_{\ge w_0}(\Fp)$. By Theorem~\ref{fil:thm:4.1} the image of $\Gamma_K$ is
$G(\mathfrak g)$, so for $W\le p-2$, $g_W\in\mathfrak g+\mathfrak p_{\ge W+1}+p\mathfrak p$ if
and only if $H'\cap V'$ has an element of lowest weight $W$, that is, if and only
if $W\ge w_0$. So $w_0=W_0$. For (ii): $I(D)$ contains some $(1,q)$, and for
$u\in\mathfrak g\cap V'$ of lowest weight $W_0$ the brackets
$[(1,q),u]=-D_Ru,\dots$ give $I(D)\supseteq V'_{\ge W_0+1}$. So $u^\circ_W\ge D$ for $W_0<W\le p-2$, and (i)
gives the rest.

To find $W_0$ we gauge the datum. Let $e''=(\mathsf b,s'')$ with
$s''\in V_{\ge W}$, $2\le W\le p-2$, be obtained from $e'$ by a gauge
$\sigma(x)e'x^{-1}$, possibly composed with an automorphism of $\mathfrak G$ that is
the identity on $V$ and on $\mathfrak G/V$. By~\eqref{fil:eq:4.3} this changes
neither $I(v)\cap V$ nor $W_0$. A solution $(c_f,s_f)$ of $\sigma f''=e''f''$ can be
taken with $s_f\in V_{\ge W}$, and then $\sigma c_f-c_f=\mathsf b$ and
$\sigma(s_{f,W})-s_{f,W}=s''_W$. So the image modulo $V_{\ge W+1}$ is the
subgroup of $\Fp^2$ with Artin--Schreier classes $(\mathsf b,s''_W)$. Thus
$W_0\ge W$, with equality if and only if $s''_W\notin\Fp\mathsf b+\wpAS K$. In that
case the upper groups of $\Fp^2$ are the annihilators of the characters of break
less than $v$, and the character of class $a$ has break $\operatorname{rp}(a)$. So
$(0,1)$ lies in the image of $\Gamma_K^v$ if and only if every $\chi_W+\lambda\chi_1$
has break at least $v$, that is,
\begin{equation}\label{fil:eq:4.7c}
 u^\circ_{W}=\min_{\lambda\in\Fp}\operatorname{rp}(s''_W+\lambda\mathsf b).
\end{equation}

\begin{lemma}[The first weight $W_0$ and its class $\mathfrak r$]\label{fil:lem:4.5A}
Put $e^{(2)}=e'$. Let $2\le h\le p-2$, and suppose that $e^{(h)}=(\mathsf b,s^{(h)})$
is obtained from $e'$ by gauges and automorphisms as above, with the
$V'$-component of $s^{(h)}$ in $V'_{\ge h}$. Let $\rho_h\in K$ be the coefficient of
$R^{-h-2}$ in $s^{(h)}$.
\begin{enumerate}
\item[(a)] If $\rho_h\notin\Fp\mathsf b+\wpAS K$, then $W_0=h$, $\mathfrak r=\rho_h$, and
$u^\circ_h=\min_\lambda\operatorname{rp}(\rho_h+\lambda\mathsf b)$.
\item[(b)] If $\rho_h=\lambda\mathsf b+c^p-c$ with $\lambda\in\Fp$ and $c\in K$, then
$W_0>h$. In this case $e^{(h+1)}$ is obtained from $e^{(h)}$ by the gauge
$(0,-cR^{-h-2})$, followed, if $\lambda\ne0$, by a correction. For $h\ge3$ the
correction is the constant gauge $(0,\frac{\lambda}{h+1}R^{-h-1})$. For $h=2$ it is
the automorphism $(c,s)\mapsto(c,s-\lambda\beta(c))$ with
$\beta(c)=-\frac13\bigl((R+c)^{-3}-R^{-3}\bigr)\in V'$.
\item[(c)] If the recursion passes $h=p-2$, then $W_0=\infty$ and $\mathfrak r=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part (a) is~\eqref{fil:eq:4.7c}. For (b), with $s=-cR^{-h-2}$ one has
$\mathrm{tr}_{\mathsf b}\sigma s-s=-(c^p-c)R^{-h-2}+V'_{\ge h+1}$, so the gauge replaces
$\rho_h$ by $\lambda\mathsf b$ and changes only higher weights. For $h\ge3$,
$\mathrm{tr}_{\mathsf b}R^{-h-1}-R^{-h-1}=-(h+1)\mathsf bR^{-h-2}+\cdots$, so the constant
gauge removes $\lambda\mathsf b$. For $h=2$, $\beta$ is a cocycle,
$\beta(c_1+c_2)=\mathrm{tr}_{c_2}\beta(c_1)+\beta(c_2)$, with leading term $cR^{-4}$,
so the automorphism removes $\lambda\mathsf b$ from weight $2$. Part (c) follows.
The class $\mathfrak r$ is well defined modulo $\Fp\mathsf b+\wpAS K$: it is the class
of the character of $H'/V'_{\ge W_0+1}$ given by the coefficient of
$R^{-W_0-2}$, determined up to multiples of $\chi_1$, and $u^\circ_{W_0}$ and $m_0$
depend only on this coset. In (iii) the recursion stops at $h=2$ with
$\mathfrak r=-\bar L^2\bar Q$, and in (iv) the gauges are those
of~\eqref{fil:eq:0.23} and $\mathfrak r=-r_W$.
\end{proof}

\emph{Proof of (iii).} Take $e''=e'$, so $s''_2=-\bar L^2\bar Q$, and the first
formula is~\eqref{fil:eq:4.7c}. The second holds because
$\operatorname{rp}(\mathsf b)=D$ and $\operatorname{rp}$ is ultrametric. If
$P_2>\hat\tau_2/p$, the terms of $\bar L^2\bar Q$ with exponent divisible by $p$
have exponents at most $\hat\tau_2$, so their reduction has pole below $P_2$.

\emph{The operator $\mathsf C_W$ and~\eqref{fil:eq:0.21}.} By Step 1,
$\bar L^Wy^W=\bar U^W$ and $\bar U=(\overline{\Phit}'(y)\bar U)^p$, so
$\bar L^Wy^WR(y^p)=\bigl(\overline{\Phit}'(y)^W\bar U^WR^{1/p}(y)\bigr)^p$, and
$\bar L^WF\equiv\bar L^W\mathsf C_WF\bmod\wpAS K$. Since the pole of $\bar U$ is
$D-d\equiv0\bmod p$, the part $\bar L^Wy^W(\mathsf C_W^nF-(\mathsf C_W^nF)_{\ne})$ has
pole at most $WD/p^n$, hence lies in $\Fpbar[[u_X]]\subseteq\wpAS K$ for
$p^n\ge WD$. The remaining part has top exponent $E=WD-dm_1$ with
$m_1=\ord_y[(W-y\frac d{dy})\mathsf C_W^nF]$. This exponent is prime to $p$, and all
other exponents reduce below it. So $\operatorname{rp}=E$ if $E>0$.

\emph{Proof of (iv).} Here $\hat\tau_h\le0$ for $h<W$ and $\hat\tau_h<0$ for
$h<W-1$. The gauge $x=(0,\sum_{h<W}s_hR^{-h-2})$ gives
$\sigma(x)e'x^{-1}=(\mathsf b,\ \mathrm{tr}_{\mathsf b}\sigma s-s-\varsigma^{\mathsf b})$, and
the coefficient of $R^{-h-2}$ in $\mathrm{tr}_{\mathsf b}\sigma s$ is
$s_h^p+\sum_{k\ge1}(-1)^k\binom{h+1}k\mathsf b^ks_{h-k}^p$. So
with~\eqref{fil:eq:0.23} the weights $h<W$ vanish, and the weight $W$ is $-r_W$
for $W\le p-2$. For $W=p-1$ the coefficient of $R^{-p-1}$ is unchanged, because $s$ lies in
$V'$ and $V'$ is translation stable (Step 7), so the image lies in $\mathbb G_a\times\mathbb G_a$, and $W_0=\infty$. By induction $r_h$ has order
at least $-\hat\tau_h$ for $h<W$, since $\varsigma^{\mathsf b}_h$ has pole at most
$\pi_h\le\hat\tau_h$ and $\mathsf b^ks_{h-k}^p$ has order at least
$-kD-p\hat\tau_{h-k}\ge-\hat\tau_h$. So the series~\eqref{fil:eq:0.23} converge. By
Step 11, $W_0=W$ if and only if $r_W\notin\Fp\mathsf b+\wpAS K$, and then
$u^\circ_W=\min_\lambda\operatorname{rp}(r_W+\lambda\mathsf b)$. Another choice of the
constants changes $r_W$ by a multiple of $\mathsf b$. Off the edge the pole of
$r_W$ is at most $\hat\tau_W<D$, so $\lambda=0$. The corrections
$\mathsf b^ks_{W-k}^p$ have poles at most $D+p\hat\tau_{W-1}$, which gives the
formula through $\operatorname{rp}(\bar L^WA_W)$, and the last formula follows as in
(iii).

\emph{Step 12: the weight $p-1$.} The last factor of
$\mathfrak G=(\mathbb G_a\ltimes V')\times\mathbb G_a$ has character $\chi_{p-1}$ of class
$-\mathfrak c$. Let $H'$ be the image of $\Gamma_K$ in $\mathbb G_a\ltimes V'$ and
$N(v)\subseteq H'\times\Fp$ the image of $\Gamma_K^v$. Then $(0,1)\notin N(v)$ if and
only if $N(v)$ is the graph of a homomorphism $\varphi:H'^v\to\Fp$, which is trivial
on $[H',H'^v]$ since $N(v)$ is normal. For $v\le D$, $H'^v$ contains some $(1,q)$,
so $[H',H'^v]\supseteq V'_{\ge W_0+1}$, and $\varphi$ factors through an elementary
abelian group of order at most $p^2$ (as $(1,q)^p=(0,(\mathrm{tr}_1-1)^{p-1}q)=0$) with
characters $\chi_1,\chi_{W_0}$ of classes $\mathsf b,\mathfrak r$. So $(0,1)\notin N(v)$
if and only if $m_0<v$. For $v>D$, $N(v)=I(v)$ and $\mathcal U'=V'_{\ge w}$, and
$R^{-p-1}\notin\mathcal U$ if and only if $\mathcal U$ is the graph of a linear form on
$\mathcal U'$. This form vanishes on $D_R\mathcal U'=V'_{\ge w+1}$, because
$D_R\mathcal U\subseteq\mathcal U\cap V'$ and $D_RR^{-p-1}=0$, and it is defined
over $\Fp$, so it is $\mu$ times the coefficient of $R^{-w-2}$. With Step 9 this is
the criterion of (v). Let $P_{p-1}>D$. For $v>P_{p-1}$ the criterion holds with $\mu=0$, since
$\Xi_{p-1,\gamma}=0$ there, so $u^\circ_{p-1}\le P_{p-1}$. At $v=P_{p-1}$ the
coefficient $\Xi_{p-1,P_{p-1}}$ is the top coefficient of $\Omega_{p-1}$, nonzero and
independent of $N$. So the criterion needs $\mu\ne0$, $\Xi_{w,\gamma}=0$ for
$\gamma>P_{p-1}$ and $\Xi_{w,P_{p-1}}=\mu^{-1}\Xi_{p-1,P_{p-1}}$. This is the stated
exception. Finally
$\operatorname{rp}(\mathfrak c)\le\max(P_{p-1},(p-1)D/p)$ by~\eqref{fil:eq:0.21}, since
the terms added by $\mathsf C_{p-1}$ have poles at most $(p-1)(D-d)/p$. So
$m_0>D$ forces $P_{p-1}>D$.

\emph{The examples} ($p=5$, $D=61$, $d=1$, $\kappa=1$, $k_0=k$). For $k=64$,
$64\not\equiv2$ gives $u^\circ_2=P_2=\pi_2=58$ and $W_0=2$. At weight $3$, $P_3=55$
and $\mathsf T_3=\max(55,58+\frac{61}5,61+\frac{58}5)=\frac{363}5$ is attained once.
For $k=119$, $P_2=\pi_2=3$ and $P_3<0$, so $\mathsf T_3=61+\frac35$. For $k=129$,
$W=3$ in (iv), $D+p\hat\tau_2=26$, and $\operatorname{rp}(\bar L^3A_3)=183-129=54$
since $\bar q_{129}\binom{131}1\ne0$. At weight $4$, $\mathfrak c$ has a single pole
term, at $244-129=115=5\cdot23$, so $\operatorname{rp}(\mathfrak c)=23$. The breaks
$23,61,54$ of $\mathfrak c,\mathsf b,r_3$ are distinct, so $m_0=u^\circ_4=23$.
\end{proof}

\begin{proof}[Proof of Example~\ref{fil:ex:A4d}]
Let $\varphi_k(z)=1-z+z^2-z^3+z^4$ with $z=T^k$, and $\Phi=-T^{49}\varphi_k$.
Then $D(p-1)=d(p\tau-1)$ with $\tau=49$ gives $D=61$ and $d=1$. For $f=T^ah$ with
$a$ an integer write $f'=T^{a-1}h_1$ and $\rho=Th_1'/h_1$. Then $T^2\Schw(f)=\frac{1-a^2}2+T\rho'-a\rho-\frac12\rho^2$.
Here $a=49$, $h_1=49-(49+k)T^k+(49+2k)T^{2k}-\cdots$ and
$\rho=r_1T^k+r_2T^{2k}+O(T^{3k})$. For $k=4$, $r_1=-\frac{212}{49}$ and
$r_2=\frac{11108}{2401}$, so
\[
 F_2=-1200+\tfrac{9540}{49}T^4-\tfrac{477900}{2401}T^8+O(T^{12}),
\]
with $5$-adic valuations $2,1,2$. Thus $\kappa=1$, $\varepsilon=2$, $k_0=4$,
$b_0=4$, $\bar q_4=\frac{1908}{49}\equiv2$ and $\bar q_8=0$, and $F_2$ is a series
in $T^4$. Also $y\overline{\Phit}''/\overline{\Phit}'=48+\rho$, so
$\bar f_1=24+\frac{r_1}2y^4+\cdots\equiv-1+y^4+O(y^8)\bmod5$. With
$Q_{3,m}(f)=(m-2)(4f+3-m)$,
\begin{align*}
 S_3&=2\bar q_4\,y^4(4\bar f_1-1)+O(y^{12})\\
 &=2\cdot2\,(-5+4y^4)\,y^4+O(y^{12})\equiv y^8+O(y^{12})\pmod5 .
\end{align*}
The two terms of $S_3$ at $y^4$, the two terms of pole $179$ of the weight-three
coefficient, cancel because $\bar q_4(k_0-2)(k_0+1)=2\cdot2\cdot5\equiv0$. The
surviving term $y^8$ comes from the term $y^4$ of $\bar f_1$. So
$P_3=3\cdot61-8=175$. Since $b_0=4<D$ and $P_3>\mathsf B_3=118+\frac{61}5$, part
(d) gives $u^\circ_3=175$. Also $(2,0)$ is nondegenerate, as $c=4\ne2$, so
$u^\circ_2=\hat\tau_2=118$, and $u^\circ_1=61$. The image of $\Gamma_K$ in
$\exp(\mathfrak p/\mathfrak b)$, $\mathfrak b=\mathfrak p_{\ge4}+p\mathfrak p$, has upper
groups $\exp$ of $(I(v)+\mathfrak b)/\mathfrak b$: everything for $v\le61$,
$\Fp g_2\oplus\Fp g_3$ for $61<v\le118$, $\Fp g_3$ for $118<v\le175$, and $0$
beyond. Let $K_1$ be the fixed field of the second group, the weight-one
field, so that $\psi_{K_1/K}(v)=61+5(v-61)$ for $v\ge61$, and let $H$ be the
abelian group $\Fp g_2\oplus\Fp g_3$ over $K_1$. Then
$H^{\psi_{K_1/K}(v)}=G^v\cap H$, so $H$ has the upper jumps $346$ and $631$, and
every degree-$p$ subextension over $K_1$ on which $g_3$ acts nontrivially has
Artin--Schreier break $631$.

For $k=9$ the same formulas give
$F_2=-1200+\frac{20880}{49}T^9-\frac{1029600}{2401}T^{18}+O(T^{27})$, with
$5$-adic valuations $2,1,2$. So $\kappa=1$, $k_0=9$, $\bar q_9=\frac{4176}{49}\equiv4$
and $\bar q_{18}=0$. Further $r_1=-\frac{522}{49}$, so
$\bar f_1\equiv-1+y^9+O(y^{18})$, and $Q_{3,9}(f)=7(4f-6)\equiv3f-2$. Hence
$S_3=4y^9\bigl(3(-1+y^9)-2\bigr)+O(y^{27})\equiv2y^{18}+O(y^{27})$, and
$P_3=183-18=165$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{fil:thm:A.4}\textup{(e)}]
\emph{Depth scaling.} Let $M\ge2$ and $v>(p-1)D$, and let $e_0$ be the special
form of Lemma~\ref{fil:lem:4.4} at period $p^M$. Its reduction $e_0^-$ modulo
$p^{M-1}$ is a special form at period $p^{M-1}$, with algebra the image
$\mathfrak g_{M-1}$ of $\mathfrak g_M$. In the sum of Lemma~\ref{fil:lem:4.2},
\[
 \mathfrak F_N(e_0)=\sum_{m\ge0}\AdW\bigl((\sigma^{m-1}e_0\circ\cdots\circ\sigma^{-N}e_0)^{-1}\bigr)\,p^m\sigma^m(\delta e_0),
\]
the term $m$ lies in $p^m(\mathfrak p\otimes O_M\cap\mathcal N_{p^mD})$, since
$\sigma^ne_0\in\exp\mathcal N_{p^nD}$ and $\AdW$ of such elements preserves
$\mathfrak p\otimes O_M\cap\mathcal N_{p^mD}$ for $n\le m$
(Lemma~\ref{fil:lem:4.4}). So the term $m=0$ has exponents at most
$WD\le(p-1)D$ in weight $W$. The terms $m\ge1$ are $p\sigma$ of the terms $m-1$
of the same sum with $N+1$ for $N$, and only $e_0^-$ enters them. Hence
$\mathfrak F_N(e_0)_\gamma=p\,\sigma\bigl(\mathfrak F_{N+1}(e_0^-)_{\gamma/p}\bigr)$ in
$p\,\mathfrak p/p^M\mathfrak p\otimes W(\Fpbar)$ for $\gamma>(p-1)D$. By
Lemma~\ref{fil:lem:4.4}, for $N$ large, both sides of~\eqref{fil:eq:0.26},
tensored with $W$, are the smallest $\sigma$-stable ideals containing these
generators (with $N+1$ for $e_0^-$). The action of
$\mathfrak g_M$ on $p\,\mathfrak p/p^M\mathfrak p\cong\mathfrak p/p^{M-1}\mathfrak p$
factors through the surjection $\mathfrak g_M\to\mathfrak g_{M-1}$, and a
$\sigma$-stable ideal of the form $J_0\otimes W$ is generated by the $\sigma x_i$
if and only if it is generated by the $x_i$. This proves~\eqref{fil:eq:0.26}. For
$v>(1-\frac1p)D$ and $s=p-1$ it is the scaling of~\eqref{fil:eq:0.11}.

For~\eqref{fil:eq:0.27} take $M=a+1$ and $v>(p-1)D$. Since $\mathfrak p/p^{a+1}$ is
free over $\Z/p^{a+1}$ on the $g_{W'}$, one has
$p\,\mathfrak p\cap\mathfrak p_{\ge W+1}=p\,\mathfrak p_{\ge W+1}$. With~\eqref{fil:eq:0.26}
this gives $p^ag_W\in I_{a+1}(v)+\mathfrak p_{\ge W+1}+p^{a+1}\mathfrak p$ if and only if
$p^{a-1}g_W\in I_a(v/p)+\mathfrak p_{\ge W+1}+p^a\mathfrak p$. So for $v>(p-1)D$,
$v\le u_{W,a}$ if and only if $v/p\le u_{W,a-1}$, which
gives~\eqref{fil:eq:0.27}. Formula~\eqref{fil:eq:0.28} is its iteration, and the
closed forms follow from $u^\circ_W\ge D$ for $W_0<W\le p-2$ (part (d)(ii)).

\emph{The bounds $D\le u_{p-1,1}\le(p-1)D$ under \textup{(I$'$)}.} Assume
moreover that $u^\circ_{p-1}\le(1-\frac1p)D$ or that $g_{p-1}$ has no jump at
depth $0$, so that~\eqref{fil:eq:0.27} at $a=1$ gives $u_{p-1,1}\le(p-1)D$. Here
$\mathfrak g=\mathfrak p_M$ and $[g_1,g_{p-2}]=(3-p)\,p\,g_{p-1}$ for $\kappa\ge1$.
Since $u_{1,a-1}=Dp^{a-1}$ by~\eqref{fil:eq:0.27} and $u^\circ_1=D$, the ideal $I(Dp^{a-1})$ contains
$\xi_a=p^{a-1}(\varepsilon g_1+h)$ modulo $p^a\mathfrak p$, with $\varepsilon$ a unit
and $h\in\mathfrak p_{\ge2}$. Since $[h,g_{p-2}]$ has weight at least $p$,
$[\xi_a,g_{p-2}]\equiv(3-p)\varepsilon\,p^ag_{p-1}$ modulo $p^{a+1}\mathfrak p$. So
$u_{p-1,a}\ge Dp^{a-1}$. For $a=1$ this exceeds $(1-\frac1p)D$,
and~\eqref{fil:eq:0.27} gives $u_{p-1,a}=p^{a-1}u_{p-1,1}$ for $a\ge2$. Without (I$'$) the element of
$\mathfrak g$ with leading term $g_{p-2}$ carries second digits, and the lower
bound becomes part of (iii).

\emph{The jumps not given by scaling.} We work modulo the ideal
$\mathfrak p_{\ge W+1}+p^{a+1}\mathfrak p$, with $I(v)$ the image of the ideal of
Lemma~\ref{fil:lem:4.4} at period $p^{a+1}$. Since $u_{1,0}=D$, there is
$\eta\in I(D)$ with unit coefficient of $g_1$, and $I(v)\subseteq
p\mathfrak p+\mathfrak p_{\ge2}$ for $v>D$. Since $\mathfrak g$ maps onto
$\mathfrak p/\mathfrak p_{\ge2}$, there is $\tilde g=g_1+\sum_{j\ge2}\lambda_jg_j\in\mathfrak g$.

\emph{Step a.} If $x=p^{a'}g_j+y\in\mathfrak g$ with $2\le j\le p-3$ and
$y\in\mathfrak p_{\ge j+1}+p^{a'+1}\mathfrak p$, then $[\tilde g,x]\equiv(1-j)p^{a'}g_{j+1}$
modulo $\mathfrak p_{\ge j+2}+p^{a'+1}\mathfrak p$. So $j+1$ appears at depth $a'$.

\emph{Step b: $\mathfrak g\subseteq\mathfrak l$.} Let $x=\sum_{j\ge2}c_jg_j\in\mathfrak g$, and
let $J$ be a downward closed set of weights at most $\min(W,p-2)$. If
$n=\min_{j\in J}v_p(c_j)\le a$ is attained first at $j$, then
$p^ng_j\in\mathfrak g+\mathfrak p_{\ge j+1}+p^{n+1}\mathfrak p$, so $j$ appears at depth
$n$. Normality, applied with $J=\{2,\dots,W-1\}$ for $W\le p-2$, and with
$J=\{2,\dots,p-2\}$ and $J=\{2,\dots,w-1\}$ for $W=p-1$, gives $x\in\mathfrak v$. So
$\mathfrak g=\Z\tilde g+(\mathfrak g\cap\mathfrak v)\subseteq\mathfrak l$.

\emph{Step c: the module $\mathsf M$.} In $\mathfrak p$ one has
$[g_1,g_j]=(1-j)g_{j+1}$ for $j\le p-3$, $[g_1,g_{p-2}]=(3-p)pg_{p-1}$, and
$[g_i,g_j]\in p^\kappa\mathfrak p$ for $i,j\ge2$, with value in
$p^{\kappa+1}\Z g_{p-1}$ if $i+j=p-1$ and $0$ if $i+j\ge p$. For $W\le p-2$ this
gives $[p^ag_i,p^ag_j]=0$, $[p^ag_i,g_W]=0$, $[\tilde g,p^ag_j]=(1-j)p^ag_{j+1}$,
$[\tilde g,g_W]=0$ and $[p\tilde g,\mathfrak v]=0$. For $W=p-1$ (with $a\ge1$ if
$w<\infty$) it gives $[\tilde g,p^{a-1}g_j]\in(1-j)p^{a-1}g_{j+1}+\mathfrak n_0$ for
$w\le j\le p-3$, $[\tilde g,p^{a-1}g_{p-2}]=(3-p)\xi$,
$[\tilde g,p^ag_j]=(1-j)p^ag_{j+1}$, $[\tilde g,p^ag_{p-2}]=[\tilde g,g_{p-1}]=0$, and
$[p\tilde g,p^{a-1}g_j]\in\mathfrak n_0$ for $j\ge w$. Finally
$[p^{a-1}g_i,p^{a-1}g_j]\in p^{2a-2+\kappa}\mathfrak p$ lies in $\mathfrak n_0$ if
$i+j>w$, and it is $p^{2a-1+\kappa}g_{p-1}=0$ if $i+j=p-1$. These brackets give all
the assertions on $\mathfrak l$, $\mathfrak l'$, $\mathfrak n_0$, $\mathsf M$ and the
chains. Two choices of $\tilde g$ differ by an element of $\mathfrak v\subseteq\mathfrak l'$,
which acts trivially on $\mathsf M$.

\emph{Step d: $\mathfrak n_0\subseteq I(pD)$ when $W=p-1$ and $w<\infty$.}
By~\eqref{fil:eq:0.26} at period $p^2$, $I(pD)$ contains
$z=p(\varepsilon g_1+h)+p^2z'$ with $\varepsilon$ a unit and $h\in\mathfrak p_{\ge2}$. For
$w\le j\le p-3$ the weight $j$ appears at depth $a-1$ (Step a), so by Step b
there is $x_j=p^{a-1}g_j+p^{a-1}y+cg_{p-1}+p^ay'\in\mathfrak g$ with
$y\in\sum_{j<i\le p-2}\Z g_i$. Then $[z,x_j]$ is $\varepsilon(1-j)p^ag_{j+1}$ plus
$p^a$ times weights in $(j+1,p-2]$. Descending induction on $j$ gives
$p^ag_{j+1}\in I(pD)$.

\emph{Step e: the window.} Let $D<v\le v_1$. Then
$\mathfrak n_0\subseteq I(v)\subseteq\mathfrak g\cap\mathfrak l'$. Since
$\mathfrak g=\Z\tilde g+\mathfrak g\cap\mathfrak l'$ and
$[\mathfrak l',\mathfrak l']\subseteq\mathfrak n_0$, a subgroup of $\mathfrak g\cap\mathfrak l'$
containing $\mathfrak n_0$ is an ideal of $\mathfrak g$ if and only if its image in
$\mathsf M$ is $\tilde A$-stable. So by Lemma~\ref{fil:lem:4.4},
$(I(v)/\mathfrak n_0)\otimes W$ is the smallest $\sigma$-stable
$W[\tilde A]$-submodule of $\mathsf M\otimes W$ containing the
$\mathfrak F_N(e_0)_\gamma$ with $\gamma\ge v$. By~\eqref{fil:eq:4.2},
$\mathfrak F_N(e_0)=\AdW(y_N)\Theta''_N+C$ with
$y_N=\sigma^{-N}x''^{-1}\in\mathcal N_{D/p^{N+1}}$ and
$C=\AdW(f_N(e_0)^{-1})\delta(x'')\in\mathcal N_{D/p}$, so $C_\gamma=0$ for
$\gamma>(1-\frac1p)D$ as in~\eqref{fil:eq:4.3}. Modulo $p$ the coefficient of
$\tilde g$ in $\Theta''_N$ is $\partial$ of the coefficient of $g_1$ in $e''$, so
$\Theta''_{N,\gamma}\in\mathfrak l'\otimes W$ for $\gamma>D$. On $\mathsf M\otimes O$,
$\AdW(y_N^{\pm1})=\exp(\pm c_N\tilde A)=\sum_\beta t^\beta A^{\pm}_\beta$ with
$A^\pm_\beta\in W[\tilde A]$ and $\beta>-\varepsilon_N$, $\varepsilon_N=D/p^N$, since
$c_N$ has poles at most $D/p^{N+1}$. The part of $\AdW(y_N)\Theta''_N$ coming from
the $\tilde g$-component of $\Theta''_N$ has exponents at most $D+\varepsilon_N$, so
it does not meet $\gamma>D+\varepsilon_N$. Hence
$\mathfrak F_N(e_0)_\gamma$ and $\Theta''_{N,\gamma}$ are $W[\tilde A]$-combinations of
each other's coefficients at exponents at least $\gamma-\varepsilon_N$, modulo
$\mathfrak n_0$, for $\gamma>D+\varepsilon_N$. So
$(I(v'+\varepsilon_N)/\mathfrak n_0)\otimes W\subseteq\mathsf S^N(v')\subseteq
(I(v'-\varepsilon_N)/\mathfrak n_0)\otimes W$ for $D+2\varepsilon_N<v'\le v_1$ and
$N\ge N^*(v'-\varepsilon_N)$. Left continuity of the filtration gives~\eqref{fil:eq:0.29},
with $N(v,\varepsilon)\ge N^*(v-2\varepsilon)$ and $\varepsilon_N<\varepsilon$. A $\sigma$-stable
$W[\tilde A]$-submodule of $\mathsf M\otimes W$ is $S_0\otimes W$ for a
$\Z[\tilde A]$-submodule $S_0$ of $\mathsf M$.

\emph{Step f: submodules avoiding $\xi$.} Let $W\le p-2$, so
$\mathsf M=\Z/p^a\cdot p\tilde g\oplus\mathfrak v$. Every nonzero submodule of
$\mathfrak v$ contains $\xi$: apply $\tilde A^{W-j}$, with $j$ the least index of a
nonzero coefficient at $p^ag_j$, or a power of $p$ if $x\in\Z g_W$. So a
submodule $S\not\ni\xi$ meets $\mathfrak v$ trivially and is cyclic, generated by
$p^{m+1}\tilde g+s$ with $s\in\mathfrak v$. From $\tilde As\in S\cap\mathfrak v=0$ and the injectivity of the chain on the
$p^ag_j$ we get $s=cg_W$. Since $p^{a-m}(p^{m+1}\tilde g+s)=p^{a-m}cg_W$ lies in
$S\cap\mathfrak v=0$, we get $c=p^{m+1}\mu$. So $S\subseteq
N_\mu=\Z\,p(\tilde g+\mu g_W)$ with $\mu\in\Z/p^a$, and $\xi\notin N_\mu$. An element
$\vartheta_1\tilde g+\sum_j\vartheta_jp^ag_j+\vartheta_Wg_W$ with $\vartheta_1\in pW_{a+1}$
lies in $N_\mu\otimes W$ if and only if all $\vartheta_j=0$ and
$\vartheta_W=\mu\vartheta_1$.

Let $W=p-1$ and $w=2$. Then $\mathsf M=\Z/p^a\,e_1\oplus\mathsf M_c$ with
$e_1=p\tilde g$, and $\mathsf M_c$ is spanned by $e_3=p^{a-1}g_2$ of order $p^2$,
by the $p^{a-1}g_j$, $3\le j\le p-2$, of order $p$, and by $g_{p-1}$. Let
$S\not\ni\xi$. As before every $x\in S\cap\mathsf M_c$ has the form
$c_2pe_3+cg_{p-1}$ with $c\in p^a$. For $s=ke_1+m\in S$ one has
$\tilde As=\tilde Am\in S\cap\tilde A\mathsf M_c$, and $\tilde A\mathsf M_c$ is
spanned by $\xi$ and the $p^{a-1}g_j$, $j\ge3$. A nonzero element of
$S\cap\tilde A\mathsf M_c$ would be a nonzero multiple of $\xi$ by the form just
found, which would put $\xi$ in $S$. So $\tilde Am=0$, and $S$ is a
subgroup of $Z=\Z/p^a\,e_1\oplus\Fp\,pe_3\oplus\Z/p^{a+1}g_{p-1}$ avoiding $\xi$.
Hence $S\subseteq\ker\psi$ for a character $\psi$ of $Z$ with $\psi(\xi)\ne0$.
Normalizing $\psi(g_{p-1})=p^{-a-1}$ gives
$\ker\psi=S_{\mu,\beta}=\langle p(\tilde g+\mu g_{p-1}),\ p^ag_2+\beta\xi\rangle$ with
$\mu\in\Z/p^a$ and $\beta\in\Fp$. An element
$\vartheta_1\tilde g+\sum_j\vartheta_jp^{a-1}g_j+\vartheta_{p-1}g_{p-1}$ with
$\vartheta_1\in pW_{a+1}$ lies in $S_{\mu,\beta}\otimes W$ modulo $\mathfrak n_0$ if and only
if all $\vartheta_j\in pW_2$ and $\vartheta_{p-1}=\mu\vartheta_1+\beta p^{a-1}\vartheta_2$.

With Step e this gives (ii): for $v>D$ and $v'$ slightly below $v$,
$\xi\notin I(v)$ if and only if $\mathsf T^N_\mu<v'$ for some $\mu$, resp.\
$\mathsf T^N_{\mu,\beta}<v'$ for some $(\mu,\beta)$. Every generator $\gamma\ge v'$
enters, including $\gamma>pD$, which is why the parameters range over all
$\gamma>D$. Hence, for $D<v\le v_1$, $\lim_N\min_\mu\mathsf T^N_\mu=u_{W,a}$ if $u_{W,a}>D$, and
$\limsup_N\min_\mu\mathsf T^N_\mu\le D$ otherwise. This is~\eqref{fil:eq:0.30}, with
the proviso $u_{p-1,a}\le pD=v_1$ when $W=p-1$.

\emph{Step g: at and below $D$.} Write $\eta=\varepsilon\tilde g+\eta'$ with
$\eta'\in\mathfrak g\cap\mathfrak l'$. Then $[\eta,y]\equiv\varepsilon\tilde Ay$ modulo
$\mathfrak n_0\subseteq I(D)$ for $y\in\mathfrak g\cap\mathfrak l'$, so
$[\mathfrak g,\mathfrak g]=[\tilde g,\mathfrak g\cap\mathfrak l']+[\mathfrak g\cap\mathfrak l',\mathfrak g\cap\mathfrak l']\subseteq I(D)$.
For $v\le D$, $I(v)\supseteq I(D)\supseteq[\mathfrak g,\mathfrak g]$, so $\xi\in I(v)$ if
and only if the class of $\xi$ lies in the image of $\Gamma^v_K$ in
$\mathfrak g/[\mathfrak g,\mathfrak g]$. By duality of finite abelian groups this holds if
and only if every character $\chi$ of $\mathfrak g/[\mathfrak g,\mathfrak g]$ with
$\chi(\xi)\ne0$ has break at least $v$. This is (iii) and~\eqref{fil:eq:0.31}.

The values of $m^{\rm ab}$. Let $W\le p-2$. If some $j<W$ appears at depth $a$, an
element $x\in\mathfrak g\cap\mathfrak v$ with least such $j$ gives
$\tilde A^{W-j}x\in[\mathfrak g,\mathfrak g]$, a unit times $\xi$. Otherwise
$\mathfrak g\subseteq\Z\tilde g\oplus\Z g_W$, which is abelian, and~\eqref{fil:eq:0.32}
is proved as~\eqref{fil:eq:0.24} below: the homomorphism $\Gamma_K\to(\Z/p^{a+1})^2$
is given by the classes of $X_1,X_W$ in $O_{a+1}(K)/(\sigma-1)$, which are
invariant under gauges. Let $W=p-1$ and $w\le\frac{p-1}2$. Steps a and b give
$x_w=p^{a-1}g_w+p^{a-1}y+cg_{p-1}+p^az\in\mathfrak g\cap\mathfrak l'$ with
$y\in\sum_{w<i\le p-2}\Z g_i$. Modulo $\mathfrak n_0$, $\tilde A^{p-1-w}$ maps
$p^{a-1}g_w$ to a unit times $\xi$ and kills $p^{a-1}y$ and $g_{p-1}$. It maps
$p^ag_i$, $i\ge1$, into $\sum_{i'>w}\Z p^ag_{i'}\subseteq\mathfrak n_0$, since
$i+p-1-w>w$. So $\xi\in I(D)$. For $w\ge\frac{p+1}2$ the digits $z$ survive, and
$\tilde A^{p-1-w}x_w$ is $\xi$ plus a combination of the $p^ag_i$, $i\le w$. Let
$W=p-1$ and $w=\infty$. As in Step b, $\mathfrak g\cap\mathfrak v$ lies in
$\sum_{j\ge j_0}\Z p^ag_j\oplus\Z g_{p-1}$ and contains elements with leading term
$p^ag_j$ for every $j_0\le j\le p-2$. Applying $\tilde A$ gives
$[\mathfrak g,\mathfrak g]=\sum_{j>j_0}\Z p^ag_j=[\mathfrak l^\flat,\mathfrak l^\flat]$, so every character of
$\mathfrak g/[\mathfrak g,\mathfrak g]$ extends to $\mathfrak l^\flat$, and up to units the
characters nontrivial on $\xi$ are $(\lambda,\beta,1)$. Their breaks are the
conductors of $X_{p-1}+\lambda X_1+\beta p^a\tilde X'$, as in the proof
of~\eqref{fil:eq:0.24}.

\emph{Step h: reductions, \textup{(iv)} and~\eqref{fil:eq:0.33}.} If $(W,a)$ is not
normal and $a'$ is as stated, then $(W,a')$ is normal, the weight $W-1$ appears
at depth $a'$ (Step a), so $u_{W,a'}\ge D$ by Step g, and~\eqref{fil:eq:0.27} gives
$u_{W,a}=p^{a-a'}u_{W,a'}$. Part (iv) follows in the same way from Step g
and~\eqref{fil:eq:0.27}. Let $W_0=2$. Then $a_1=1$, $w=2$,
$\mathfrak l=\mathfrak p/p^2\mathfrak p$, and $e''=e'$ is a reduced datum with $x''=x$
of Lemma~\ref{fil:lem:4.4}. Part (ii) with $a=1$, $\mu=\alpha$ and $\tilde g=g_1$,
with Step g, gives~\eqref{fil:eq:0.33} as long as the value is at most $pD$. If
$u_{p-1,1}>pD$, then $\min\mathsf T^N\ge pD-\varepsilon$ for small $\varepsilon$, and
the proviso is the only condition. When $u^\circ_{p-1}\le(1-\frac1p)D$,
\eqref{fil:eq:0.27} gives $u_{p-1,1}\le(p-1)D$. The image of $\Theta_N$ in the
abelian algebra $\mathfrak p/\mathfrak p_{\ge3}$ is $\partial X+p\,\sigma\partial X$ for the
coordinates $X=(-\mathcal B,-\mathcal A/6)$ of $e'$, and
$\Theta_N=\Phi_N+p\,\sigma(\Theta^{(1)}_{N+1})$ is the decomposition of the proof
of~\eqref{fil:eq:0.26} applied to $e'$. For $\gamma>D$ the coefficient of $g_1$
vanishes modulo $p$, and by Step 7 of the proof of (d) the residues of the
coefficients of $g_2,\dots,g_{p-2}$ and the $\Xi_{j,\gamma}$ differ by a
unitriangular change of basis. So $\mathsf T^N_{\alpha,\beta}\ge\max_j\mathsf t^N_j$ when
this exceeds $D$, and $u_{p-1,1}\ge u^\circ_{p-2}$ if $u^\circ_{p-2}>D$ by (d)(i).

\emph{Weight $2$.} The quotient $\mathfrak p_\kappa/\mathfrak p_{\kappa,\ge3}$ is abelian
with basis $g_1,g_2$. On jets $h=x+h_2x^2+h_3x^3+\cdots$ the maps
$\chi_1(h)=h_2$ and $\chi_2(h)=(h_3-h_2^2)/p^\kappa=\Schw(h)(0)/6p^\kappa$ are additive,
since the coefficient of $x^3$ in $g\circ h$ is $g_3+h_3+2g_2h_2$. They identify
$\exp(\mathfrak p_\kappa/\mathfrak p_{\kappa,\ge3})$ with $\Zp^2$. By Step 2,
$\Schw(G)(x)=L^2g_*^2\Schw(\Phit)(g_*(1+Lx))$, so $\chi_1(e')=-\mathcal B$ and
$\chi_2(e')=-\mathcal A/6$. Let $M=a+1$. In $O_M$ one has
$ct^{-\gamma'p^n}\equiv\sigma^{-n}(c)t^{-\gamma'}$ and
$ct^m=(1-\sigma)\sum_j\sigma^j(ct^m)$ for $m>0$, and constants lie in
$(\sigma-1)W_M(\Fpbar)$. So a gauge over $O(K)$, which by~\eqref{fil:eq:4.3} does not change the
filtration, takes $(-\mathcal B,-\mathcal A/6)$ to the special form
$\sum_{\gamma'}t^{-\gamma'}D_{\gamma'0}$ with
$D_{\gamma'0}=-(\mathcal B^{\rm red}_{\gamma'},\mathcal A^{\rm red}_{\gamma'}/6)$. For
abelian $\mathfrak l$, \eqref{fil:eq:4.1} reads
$\mathcal F^0_{\gamma'p^n,-N}=p^n\gamma'\sigma^nD_{\gamma'0}$. By
Theorem~\ref{fil:thm:4.1} and duality of finite $\Z/p^M$-modules,
$p^a(0,1)\notin N_v$ if and only if some form $(\lambda,1)$ kills
$p^n\sigma^nD_{\gamma'0}$ for all $\gamma'p^n\ge v$, that is,
$\operatorname{cond}_{a+1}(\mathcal A+6\lambda\mathcal B)<v$. This is the first formula
of~\eqref{fil:eq:0.24}. The sets $\{\operatorname{cond}_{a+1}<v\}$ are groups, and
$\operatorname{cond}_{a+1}(\lambda\mathcal B)=Dp^{a-v_p(\lambda)}$ since
$\mathcal B$ has exponents at most $D$ and $\mathcal B^{\rm red}_D$ is a unit. This gives the second formula.

\emph{Layers.} The element $L^2g_*^m$ has exponents at most $2D-dm$. For
$\gamma>2D-b_{i-1}$ only the $m<k_{\kappa+i-1}$ contribute to the coefficient
$c_\gamma$ of $\mathcal A$, and for them $v_p(F_{2,m})\ge\kappa+i$. So
$c_\gamma\equiv p^i[u_X^{-\gamma}](\bar L^2\bar Q^{(i)})\bmod p^{i+1}$, and for
$\gamma'>2D-b_{i-1}$ prime to $p$, $\mathcal A^{\rm red}_{\gamma'}$ is $p^i$ times the
coefficient of $u_X^{-\gamma'}$ in the reduced form of $\bar L^2\bar Q^{(i)}$
modulo $p^{i+1}$. The largest such $\gamma'$ with $v_p=i$ is $\rho^*_i$, so
$\operatorname{cond}_{a+1}(\mathcal A)\ge p^{a-i}\rho^*_i$. Conversely, if
$v_p(\mathcal A^{\rm red}_{\gamma'})=j\le a$, then $\gamma'\le\rho^*_j$, or $j\ge1$,
$b_{j-1}<2D$ and $\gamma'\le2D-b_{j-1}$. This proves~\eqref{fil:eq:0.25}. Under the
stated sufficient condition, take $i\le j-1$ with $b_i=b_{j-1}<b_{i-1}$. Then
$p^{a-i}\rho^*_i\ge p^{a-i-1}(2D-b_i)\ge p^{a-j}(2D-b_{j-1})$. The bound
$\rho^*_i\le2D-b_i$ and its equality case follow from~\eqref{fil:eq:0.21}, since
$\bar Q^{(i)}$ has order $k_{\kappa+i}$ when $b_i<b_{i-1}$, the term $y^k$ lies in
$F_{\ne}$ if and only if $k\not\equiv2\bmod p$, and the reduced terms have poles
at most $(2D-b_i)/p$.
\end{proof}

\subsection{\texorpdfstring{Proofs of Theorems~\ref{fil:thm:C.1} and~\ref{fil:thm:C.2}}{Proofs of Theorems}}\label{fil:sec:C}

\begin{proof}[Proof of Theorem~\ref{fil:thm:C.1}]
For $\Phi=[a_\tau]T^\tau$, $\psi=\psi_\tau$ has constant coefficients in $\Zp$,
and $L=a_0t^{-D}\bigl(1+\sum_{j\ge1}l_jt^{jD(p-1)}\bigr)$, because
$c_1=[a_\tau]\tau(\sigma g_*)^{\tau-1}$ and $g_*/[X]$ are series in
$[X]^{p\tau-1}=t^{d(p\tau-1)}=t^{D(p-1)}$. Let $\mathfrak m$ be the set of
$\sum_Wc_W\ell_W$ with $c_W\in t^{-DW}\WFp[[t^{D(p-1)}]]$, and
$\mathfrak n\subset\mathfrak m$ the set of those with
$c_W\in t^{-DW+D(p-1)}\WFp[[t^{D(p-1)}]]$. Then $\mathfrak m$ is a Lie ring and
$\mathfrak n$ an ideal of $\mathfrak m$ stable under $\sigma$, since
$\sigma t^{-DW+jD(p-1)}=t^{-DW+(pj-W)D(p-1)}$ with $pj-W\ge1$. All exponents in
$\mathfrak n$ are nonnegative, and the exponent $0$ occurs only in weight
$p-1$. We have $e'\in G(\mathfrak m)$ and $e'\equiv e^{\rm pol}\bmod\mathfrak n$,
where $e^{\rm pol}$ is the jet of $\psi_{L^{\rm pol}}^{-1}$ with
$L^{\rm pol}=a_0t^{-D}$. The element
$e^{\rm pol}=\exp\bigl(\sum_Wv_Wa_0^Wt^{-DW}\ell_W\bigr)$, where
$\psi_\tau^{-1}=\exp\sum_Wv_W\ell_W$, is special. The reduction of
Lemma~\ref{fil:lem:4.4} can be done inside $G(\mathfrak n)$:
$e'=\sigma(x)\circ e_0\circ x^{-1}$ with $x\in G(\mathfrak n)$ and
$e_0=e^{\rm pol}\circ\exp(c\,\ell_{p-1})$ for a constant $c$. The constant is
central and $\partial c=0$, so it does not enter~\eqref{fil:eq:4.1}, and
$\mathfrak F_N(e_0)=\mathfrak F_N(e^{\rm pol})$.

Compute the latter by Lemma~\ref{fil:lem:4.2} with vector fields. We have
\[
 \partial=-t\,d/dt=D\,L^{\rm pol}\partial_{L^{\rm pol}},
\]
so~\eqref{fil:eq:0.2} gives
\[
 \delta(e^{\rm pol})=-(\partial G)\circ G^{-1}=-D\sum_K\xi_K(\psi_\tau)(L^{\rm pol})^K\ell_K .
\]
Also $\AdW((\sigma^{-j}e^{\rm pol})^{-1})=(\psi_{L_j})_*$ with
$L_j=\sigma^{-j}L^{\rm pol}=\sigma^{-j}(a_0)t^{-D/p^j}$, and
$(\psi_{L_j})_*\ell_K=\sum_ka(K,k)L_j^k\ell_{K+k}$ by~\eqref{fil:eq:0.5},
conjugated by the scaling by $L_j$. Hence the $m$-th term of $\mathfrak F_N$ is
$p^m\sigma^m$ of
\[
 -D\sum_{\varkappa=(\varkappa_0,\dots,\varkappa_{N+m})}c_\varkappa\prod_j\sigma^{-j}(a_0)^{\varkappa_j}\,t^{-D\valW(\varkappa)}\,\ell_{|\varkappa|} .
\]
Since $\varkappa_0\ge1$ and all $\varkappa_j\le p-1$, the exponent
$Dp^m\valW(\varkappa)$ determines $(m,\varkappa)$ by base-$p$ digits. So
$\mathcal F^0_{\gamma,-N}=-Dp^m\cdot(\text{unit})\cdot c_\varkappa\ell_{|\varkappa|}$
if $\gamma=Dp^m\valW(\varkappa)$, and $0$ otherwise. With
Lemma~\ref{fil:lem:4.4} and $\mathfrak g=\mathfrak p_M$ this
gives~\eqref{fil:eq:0.7}. The ideals grow with $N$ and are stationary for
$N\ge N^*(v)$, so all finite $\varkappa$ may be used.

\emph{$\kappa=0$.} The ideal of $\cL$ generated by $\ell_W$ is $\cL_{\ge W}$ for
$W\ge2$, since $[\ell_W,\ell_1]=(W-1)\ell_{W+1}$, and $\Zp\ell_1+\cL_{\ge3}$ for
$W=1$. So $p^a\ell_W\in I(v)$ if and only if there are $W'\le W$, with
$W'\ne1$ if $W=2$, $m$ and $\varkappa$ with $|\varkappa|=W'$,
$m+v_p(c_\varkappa)\le a$ and $Dp^m\valW(\varkappa)\ge v$. A non-unit
$c_\varkappa$ has $m\le a-1$ and
$Dp^m\valW(\varkappa)\le Dp^{a-1}W'<Dp^a$, below the value
$Dp^a\valW\ge Dp^a$ of a unit generator of weight $1$, or $2Dp^a$ of
$\varkappa=(2)$ for $W=2$, where $\bar\xi_2\ne0$ as $\kappa=0$. Hence
$p^a\ell_W\in I(v)$ if and only if $v\le p^au_W$ with $u_W$ as
in~\eqref{fil:eq:0.8}. The function $u_W$ is nondecreasing in $W$, so
$a_W(v)$ is nonincreasing and $\exp I(v)$ is the coordinate subgroup
of~\eqref{fil:eq:2.2}. If $\bar\xi_W\ne0$, then $\varkappa=(W)$ gives $\mu_W=W$,
the largest possible value. At the first exceptional weight $M_0\ge3$, every
$\varkappa\ne(M_0)$ of weight $M_0$ has $\valW(\varkappa)\le M_0-1+\frac1p$,
with equality for $\varkappa=(M_0-1,1)$, and
$c_{(M_0-1,1)}=\xi_{M_0-1}\cdot(2-M_0)(\tau-1)/2$ is a unit.

\emph{$\kappa\ge1$.} Here $v_p(\xi_W(\psi_\tau))=e_W$ for all $W\le p-1$
(Lemma~\ref{fil:lem:Iprime}), so $\varkappa=(W)$ gives $\mu_W=W$, the largest
possible value of $\valW$ in weight $W$, and $u_W=WD$. The explicit form of
$I(v)$ is then Theorem~\ref{fil:thm:A.4}(c), since no weight is exceptional.
All generators~\eqref{fil:eq:0.7} lie in $\mathfrak p_\kappa$, that is,
$v_p(c_\varkappa)\ge e_{|\varkappa|}$, because $e'\in G(\mathfrak p_\kappa\otimes O)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{fil:thm:C.2}]
By Theorem~\ref{fil:thm:A.1}, $u_{M_0}$ is the supremum of the $v$ such that
$J_N(v-\varepsilon')$ modulo $p$ is not contained in $\cL_{\ge M_0+1}+p\cL$ for
small $\varepsilon'$ and large $N$. All weights below $M_0$ are not
exceptional, with jumps at most $(M_0-1)D$, and
$u_{M_0}\ge(M_0-1)D>(1-\frac1p)D$ by propagation. Work modulo $p$:
$\Theta_N=\AdW(f_N^{-1})\delta(e')$, $\delta(e')=-\sum_W\omega_W\ell_W\in\mathcal N_D$
and $f_N\in\mathcal N_{D/p}$. The coefficient of $\ell_W$, $W<M_0$, in $\Theta_N$
has exponents at most $WD\le(M_0-1)D$. The coefficient of $\ell_{M_0}$ is
$-\omega_{M_0}$ plus terms $\omega_K$ times products of coefficients of
$\sigma^{-j}e'$, $j\ge1$, of total weight $M_0-K$, $K<M_0$, of exponent at most
$DK+D(M_0-K)/p\le(M_0-1+\frac1p)D=:\gamma^*$. Equality requires $K=M_0-1$, the
leading term $-\xi_{M_0-1}(\psi_\tau)\,D\,l^{M_0-1}t^{-(M_0-1)D}$ of
$\omega_{M_0-1}$, and the leading term of the weight-one coefficient of
$\sigma^{-1}e'$, of exponent $D/p$. The level $\sigma^{-1}$ contributes
$a(M_0-1,1)=(2-M_0)(\tau-1)/2\ne0$ times it, the linear term of
$(\psi_{L_1})_*\ell_{M_0-1}$. So $\Theta_{N,\gamma^*}\in(\text{unit})\ell_{M_0}+\cL_{\ge M_0+1}$.
For $\gamma>\gamma^*$ the component of $\Theta_{N,\gamma}$ in weight $M_0$ is that
of $\delta(e')$, nonzero for $\gamma=\gamma_0$ and zero for $\gamma>\gamma_0$,
and the components in weights below $M_0$ vanish. Hence
$J_N(v)\subseteq\cL_{\ge M_0+1}$ for $v>\max(\gamma^*,\gamma_0)$, and
$J_N(v)\not\subseteq\cL_{\ge M_0+1}$ for $v\le\max(\gamma^*,\gamma_0)$. The number
$\gamma_0$ is an integer below $M_0D$, since $\delta(e')\in\mathcal N_D$ has
integral exponents and the coefficient of $t^{-M_0D}\ell_{M_0}$ is
$-D\,l^{M_0}\xi_{M_0}(\psi_\tau)\equiv0$. For monomials $\delta(e')$ has no
term of weight $M_0$ below the exponent $M_0D$ by the proof of
Theorem~\ref{fil:thm:C.1}, so $\gamma_0=-\infty$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{fil:thm:C.4}]
Write $s=g_*$ and $\psi=\psi_s$ with
$\psi_s(w)=\bigl(\Phit(s(1+w))-\Phit(s)\bigr)/\bigl(s\Phit'(s)\bigr)$. Its
coefficients are $p$-integral power series in $s$, as $\Phit'(s)/s^{\tau-1}$ is
a unit and $p\nmid\tau$. The jet $G(x)=\psi_s(Lx)/L$ depends on $t$ through $L$
and $s$, so
\begin{gather*}
 (\partial G)\circ G^{-1}=\sum_K\bigl(\xi_K(\psi_s)L^{K-1}\partial L+h_K(s)L^K\partial s\bigr)x^{K+1}\partial_x,\\
 \sum_Kh_K(s)X^{K+1}=(\partial_s\psi_s)\circ\psi_s^{-1}(X).
\end{gather*}
Indeed the $L$-derivative of $\psi(Lx)/L$ is $(w\psi'(w)-\psi(w))/L^2$ at
$w=Lx$, which is $\sum_K\xi_KL^{K-1}(G(x))^{K+1}$ by~\eqref{fil:eq:0.2}, and the
$s$-derivative is $L^{-1}(\partial_s\psi)(Lx)$. Modulo $p$, Step 1 of the proof
of Theorem~\ref{fil:thm:A.4}(d) gives $\partial\bar L/\bar L=dX/y$ and
$\partial y=-dX$, so
$\bar\omega_K=d\,\frac Xy\,\bar L^K\bigl(\bar\xi_K-y\bar h_K\bigr)$. Now
$\sum_K(\xi_K-sh_K)X^{K+1}=\bigl((w\partial_w-s\partial_s)\psi-\psi\bigr)\circ\psi^{-1}$.
With $Q'(s,w)=\Phit(s(1+w))$ we have
$(w\partial_w-s\partial_s)Q'=-s\Phit'(s(1+w))$,
$(w\partial_w-s\partial_s)\Phit(s)=-s\Phit'(s)$ and
$-s\partial_s\bigl(1/(s\Phit'(s))\bigr)=\bigl(1+s\Phit''/\Phit'\bigr)/(s\Phit')$.
Hence
\[
 (w\partial_w-s\partial_s)\psi-\psi=1-\psi'(w)+\frac{s\Phit''(s)}{\Phit'(s)}\,\psi(w),
\]
and for $K\ge1$ the coefficient of $X^{K+1}$ of its composite with $\psi^{-1}$ is
$-\mathsf v_K(s)$, $\mathsf v_K(s)=[X^{K+1}]\psi_s'(\psi_s^{-1}(X))$. As
$\delta(e')=-\sum_K\omega_K\ell_K$, the coefficient of $\ell_K$ reduces to
$d\frac Xy\bar L^K\bar{\mathsf v}_K(y)$. By Step 1,
$\frac Xy\bar L^K=\bar l^Ku_X^{-KD}$ times a unit and $y=u_X^d$ times a unit, so
the top exponent is $KD-d\ord_y\bar{\mathsf v}_K$. For $\Phi=aT^\tau$,
$\psi'(\psi^{-1}(X))=(1+\tau X)^\theta$, so
$\mathsf v_K(0)=\tau^{K+1}\mathsf b_K(0)=-\xi_K(\psi_\tau)$ by~\eqref{fil:eq:0.3}. For
$\kappa=0$ the formula for $\gamma_0$ is the definition of $\gamma_0$ in
Theorem~\ref{fil:thm:C.2}.

\emph{The coefficients.} We have $\psi_s'(w)=\Phit'(T)/\Phit'(s)$ at $T=s(1+w)$,
and $X=\psi_s(w)$ means $\Phit(T)=\Phit(s)+s\Phit'(s)X$. Since $\psi_s$ depends on
$s$ only through the products $\mathsf a_is^i$, $[s^n]\mathsf v_K$ is a polynomial
in the $\mathsf a_i$, isobaric of weight $n$. For $n<2j_1$ it is linear in
$\mathsf a_n$, and for $n=2j_1$ it is linear in $\mathsf a_{2j_1}$ plus a multiple
of $\mathsf a_{j_1}^2$. Both are computed from $\Phit=T^\tau(1+\mathsf aT^j)$, since $\psi_s$ does not
change when $\Phit$ is multiplied by a constant, to second
order in $\epsilon=\mathsf as^j$. Put $A'=1+w$, $u'=A'^\tau$, $Y=1+\tau X$ and
$\mathsf c=\frac{\tau+j}\tau$. Dividing by $s^\tau$,
$u'+\epsilon u'^{1+j/\tau}=Y+\epsilon(\mathsf cY-\frac j\tau)$ and
$\psi_s'(w)=u'^\theta(1+\mathsf c\epsilon u'^{j/\tau})/(1+\mathsf c\epsilon)$. So
$u'=Y(1+\epsilon U_1+\epsilon^2U_2+\cdots)$ with
$U_1=\mathsf c-\frac j\tau Y^{-1}-Y^{j/\tau}$ and $U_2=-\mathsf cY^{j/\tau}U_1$, and
$\psi'_s/Y^\theta=1+\epsilon R_1+\epsilon^2R_2+\cdots$ with
\begin{gather*}
 R_1=\theta U_1+\mathsf cY^{j/\tau}-\mathsf c,\\
 R_2=\tfrac{\theta(\theta-1)}2U_1^2+\tfrac{\mathsf cj}\tau Y^{j/\tau}U_1-\mathsf c\theta U_1-\mathsf c^2Y^{j/\tau}+\mathsf c^2 .
\end{gather*}
Expanding,
$Y^\theta R_1=-\frac{\tau+j}{\tau^2}Y^\theta-\frac{j(\tau-1)}{\tau^2}Y^{\theta-1}+\frac{j+1}\tau Y^{\theta+j/\tau}$,
and $Y^\theta R_2=\sum_e\mathsf A_eY^{\theta+e}$ with the $\mathsf A_e$
of~\eqref{fil:eq:0.17}. Since $[X^{K+1}]Y^{\theta+e}=\tau^{K+1}\mathsf b_K(e)$, this
gives~\eqref{fil:eq:0.16} and~\eqref{fil:eq:0.17}. For $K=M_0=m\le p-2$,
$K+1\le p-1$, so $\mathsf b_K(e)$ reduces to $\binom{r(e)}{m+1}$ by Lucas' theorem
in $\Zp$, with $\theta\equiv m$ and $\frac1\tau\equiv1-m$, and
$r(e-1)\equiv r(e)-1$. Each product $(\theta+e)\cdots(\theta+e-m)$ with
$e\in\{0,-1,-2\}$ contains the factor $\theta-m$, so
$\mathsf b_K(0)\equiv\mathsf b_K(-1)\equiv\mathsf b_K(-2)\equiv0$.

\emph{The examples.} They are the stated substitutions. For $3T^7+2T^{10}$,
$\psi_s$ depends on $s^3$ only, $[y^3]\bar{\mathsf v}_3$ vanishes because
$r_3=2<4$, and $[y^6]\bar{\mathsf v}_3$, with no $\mathsf a_6$, is a combination of
$\mathsf b_3(6/7),\mathsf b_3(3/7),\mathsf b_3(3/7-1)$ and
$\mathsf b_3(0),\mathsf b_3(-1),\mathsf b_3(-2)$, all $\equiv0$. Theorem~\ref{fil:thm:C.2}
then gives $u_3$ in each case.
\end{proof}

\subsection{\texorpdfstring{Proof of Theorem~\ref{fil:thm:E}}{Proof of Theorem}}\label{fil:sec:E}

\begin{proof}[Proof of Theorem~\ref{fil:thm:E}]
(1) By Theorem~\ref{gen:thm:B} each orbit of the Galois group on the branches
of departure $\ell$ is the stated ball. The core of the pointwise stabilizer
of the tuple $X$ is the pointwise stabilizer of the union of the orbits of its
points, which is $X^*$. This gives the normal closure. A field is fixed by
$G^v$ if and only if all its conjugates are, so the largest upper jump of the
normal closure of $M_r$ is the largest upper orbit break of $M_r$, which is
$Dp^{r-1}$ by Theorem~\ref{gen:thm:B}. The same holds for $K(X^*)$, a
composite of conjugates of $M_r$. Over $F$ the tame rotations permute the
branches, and Herbrand's theorem for the tame extension $K/F$ of degree $d$
gives the last sentence.

(2) Take a finite Galois extension $\tilde E/K$ containing $K(X)$, with group
$G$, and let $S$ be the pointwise stabilizer of $X$. By transitivity, the
different exponent of $K(X)/K$ is the difference of the Galois different sums
of $\tilde E/K$ and of $\tilde E/K(X)$, divided by $e(\tilde E/K)$. In lower
numbering the subgroup $S$ has $S_x=S\cap G_x$. In the valuation of $K$ the
contribution at zero is $1-|S|/|G|=1-J_X(0^+)^{-1}$. Changing variables to
upper numbering in the remaining integral turns $1-|S\cap G_x|/|G_x|$ into
$1-|G^v\cap S|/|G^v|=1-J_X(v)^{-1}$.

(3) For $r\le p\ell$ the action factors through weight $p$, since a term of
weight $W>p$ has label valuation at least $p\ell$. In the reciprocal variable
$n=1/z$ a vector field is $V(n)\partial_n$ with
$V(n)=-\sum_Wx_Wp^{e_W}n^{1-W}$. Its exponential displacement at a label
vanishes modulo $p^r$ exactly when $V(n)$ does. Indeed the terms with at least
two copies of the field in the flow have a factor $V$ and at least one
derivative of $V$, and each derivative contributes a multiple of $p^\ell$
there. Through weight $p$ the term with $p$ copies is zero, since its only
possible input is a constant translation, and all smaller factorials are
units. Each such product may be evaluated untruncated, as the weights above
$p$ disappear. So the displacement is $V(n)$ times a unit modulo $p^r$. Apply
this at every point of $X$ simultaneously. By the bijectivity of the
exponential at finite period (Lemma~\ref{fil:lem:wp}), the index of the stabilizer equals the order of
the additive image of this evaluation matrix, which is $A_X(v)$ applied to
the column lattice of~\eqref{fil:eq:0.11}. Scalar extension preserves
elementary divisors. Summing the positive parts of $r$ minus the elementary
divisor valuations gives~\eqref{fil:eq:0.13}. On a ball the rows are
polynomials of degree at most $p-1$ in its integral parameter, so $p$
consecutive values suffice by finite differences. The jumps of $K(X^*)$ are
the drops of $J_{X^*}$.

(4) An element $h(z)=z+\sum_Wb_Wz^{W+1}$ of $\Nott(\Zp)$ acts on the labels
through $n=1/z$: $1/h(z)-1/z=\sum_{k\ge0}c_kz^k$, with
$c_k=-b_{k+1}+(\text{a polynomial in the }b_j,\ j\le k)$, isobaric. On
$z=p^\ell\omega$, modulo $p^{2\ell+r}$, that is, for $n$ modulo $p^r$, this is
$n\mapsto n+\Delta_h(\omega)$ with
$\Delta_h(\omega)=\sum_{k\le p-2}c_kp^{k\ell}\omega^k\bmod p^r$. The terms
$k\ge p-1$ vanish because $r\le(p-1)\ell$. So the action factors through
$\mathcal J$, and the tuple displacements under the upper group at $v$ are the
restrictions of the displacements of $\exp I(v)$, taking a period $p^M$ with
$M\ge r$, since $\exp(p^M\mathfrak p)$ acts trivially modulo $p^r$. Under the
hypotheses, $\exp I(v)=\{c_k\in p^{n_{k+1}(v)}\Zp,\ k\le p-2\}$ with
$n_W(v)=e_W+a_W(v)$: by Theorem~\ref{fil:thm:A.4}(c) in the first two cases,
Theorem~\ref{fil:thm:C.1} for monomials, both with Lemma~\ref{fil:lem:0.2}, and
in the last case by Theorem~\ref{fil:thm:A.4}(b), since only $k\le M'-2$
matter, as $p^{k\ell}\equiv0\bmod p^r$ for $k\ge M'-1$. Two elements have the
same restriction if and only if their functions $\Delta_h$ agree on $X$. The
set of functions is the lattice $\Lambda_v=\bigoplus_kp^{E_k}\Zp\omega^k$ with
$E_k=k\ell+n_{k+1}(v)$.

Now $E_{k+1}-E_k=\ell+(e_{k+2}-e_{k+1})+(a_{k+2}(v)-a_{k+1}(v))$. We have
$a_{k+2}(v)\ge a_{k+1}(v)-1$ because $u_{k+2,a}\le u_{k+1,a+1}$. For monomials
and for $\kappa=0$, $u_{k+2,a}\le(k+2)Dp^a\le Dp^{a+1}\le u_{k+1,a+1}$. In the
first case, with $b=dk_0<2D(1-\frac1p)$: for $k=0$,
$u_{2,a}\le2Dp^a\le Dp^{a+1}=u_{1,a+1}$, and for $k\ge1$,
$(k+2)D-b\le p((k+1)D-b)$, because
$(p-1)b<2D(p-1)^2/p\le(2p-3)D\le(p(k+1)-k-2)D$. Further $e_{k+2}-e_{k+1}$ is
$\kappa$ for $k=0$, $-1$ for $k=p-3$ when $\kappa\ge1$ and $p\ge5$, and $0$
otherwise. So the $E_k$ are nondecreasing in $k$, except possibly
$E_{p-2}=E_{p-3}-1$ when $\kappa\ge1$, $p\ge5$, $\ell=1$ and
$a_{p-1}(v)=a_{p-2}(v)-1$. Only the $E_k<r$ matter. If $\ell=1$, so that
$r\le p-1$, then $E_{p-2}<r$ forces $\kappa=1$, $a_{p-1}(v)=0$ and $r=p-1$,
and then $E_{p-3}=p-2+a_{p-2}(v)$. So monotonicity fails among the relevant
exponents exactly when $a_{p-2}(v)=1$ and $a_{p-1}(v)=0$, that is,
$u_{p-2,0}<v\le u_{p-1,0}$, using $u_{p-1,0}\le u_{p-2,1}$. This is the
exception of the statement, treated below.

Outside it, after replacing the $E_k\ge r$ by $r$, the exponents are
nondecreasing. In the basis $P_n(\omega)=\prod_{i<n}(\omega-x_i)$, which is
unitriangular over $\Zp$ to the $\omega^n$,
$\Lambda_v+p^r\Zp[\omega]_{\le p-2}=\bigoplus_np^{\min(E_n,r)}\Zp P_n$. By the
defining property of a $p$-ordering,
$\min_{x\in X}v_p(P_n(x))=v_p(P_n(x_n))=\nu_n$, and $\sum_nd_nP_n$ vanishes
modulo $p^r$ on $X$ if and only if $v_p(d_n)+\nu_n\ge r$ for all $n$, by
evaluating at $x_0,x_1,\dots$ successively, as $P_n(x_i)=0$ for $i<n$. The
valuations $v_p(x-x_i)<\ell+r$ are well defined on labels. Hence the number of
distinct restrictions is $p$ to the power~\eqref{fil:eq:0.9}.

\emph{The exception}: $\kappa=1$, $p\ge5$, $\ell=1$, $r=p-1$ and
$u_{p-2,0}<v\le u_{p-1,0}$. Here $a_{p-1}(v)=0$, $a_{p-2}(v)=1$ and
$a_1(v)=1$, since $D<u_{p-2,0}$ and $u_{p-1,0}<pD$. Also $a_W(v)=1$ for
$3\le W\le p-3$, since $u_{p-1,0}\le(p-1)D-b\le p(3D-b)$, and
$a_2(v)\in\{1,2\}$, with $a_2(v)=2$ if and only if $v>p\,u_{2,0}$, which is
possible only under (N$_1$) with $b=dk_0>\frac{p+1}{p-1}D$. So $E_0=1$,
$E_1=2+a_2(v)\in\{3,4\}$, $E_k=k+2$ for $2\le k\le p-3$, and $E_{p-2}=p-2$.
Modulo $p^{p-1}$ the term $k=p-3$ vanishes.

Sub-case $p=5$ and $a_2(v)=2$, that is, $5u_{2,0}<v\le u_{4,0}$. Then
$(E_0,\dots,E_3)=(1,4,4,3)$ and $r=4$, so modulo $p^4$ the lattice is spanned
by $p$ and $p^3\omega^3$. A combination $d_0p+d\,p^3\omega^3$ vanishes on $X$
modulo $p^4$ if and only if $d_0=p^2d_0'$ and $d_0'+d\,\omega^3\equiv0\bmod p$ on
$X$. Since $\omega\mapsto\omega^3$ is a bijection of $\F_5^\times$, there is a
solution $(d_0',d)\not\equiv0$ if and only if $X$ lies in one residue class. So
the exponent of the count is $3$ if $X$ lies in one class and $4$ otherwise.
This is~\eqref{fil:eq:0.9}, whose summands $n=0,1,2$ are $3,0,0$, with the
summand $n=3$ replaced by $1$ if and only if $X$ meets at least $2$ classes.
This sub-case requires $v>5u_{2,0}$, hence $\frac32D<dk_0<\frac85D$.

In all other cases, $p\ge7$, or $p=5$ and $a_2(v)=1$, the exponents
$E_0,\dots,E_{p-4}$ are nondecreasing and at most $p-2$. So modulo $p^r$ the
lattice is spanned by the $p^{E_k}P_k$, $k\le p-4$, and $p^{p-2}Q$, where
$Q=P_{p-2}+(x_0+\dots+x_{p-3})P_{p-3}=(\omega+x_0+\dots+x_{p-4})\prod_{i\le p-4}(\omega-x_i)$,
since $\omega^{p-2}\equiv Q$ modulo the span of the $P_k$, $k\le p-4$. A
combination $\sum_{k\le p-4}d_kp^{E_k}P_k+d\,p^{p-2}Q$ vanishes on $X$ modulo
$p^{p-1}$ if and only if $v_p(d_k)+E_k+\nu_k\ge r$ for all $k\le p-4$, by
evaluating at $x_0,\dots,x_{p-4}$, where $Q$ vanishes, and $d\,Q\equiv0\bmod p$
on $X$. So the count is~\eqref{fil:eq:0.9} with the summand $n=p-3$, which is
$0$, and with the summand $n=p-2$ replaced by $1$ if $Q\not\equiv0\bmod p$ on
$X$, and by $0$ otherwise. Let $m$ be the number of residue classes modulo $p$
met by $X$. A $p$-ordering starts with representatives of distinct classes. If
$m\le p-3$, every point of $X$ is congruent to some $x_i$ with $i\le p-4$, and
$Q\equiv0$. If $m\ge p-2$, then $x_0,\dots,x_{p-4}$ represent $p-3$ classes.
Let $s$ be another class met by $X$ and $s'$ the remaining unit class. The sum
of all unit classes is $0$, so $x_0+\dots+x_{p-4}\equiv-(s+s')$ and
$Q(s)\equiv-s'\prod_i(s-x_i)\not\equiv0$. So $m^*=p-2$ here. The summand
$n=p-2$ of~\eqref{fil:eq:0.9} itself is $1$ if and only if $\nu_{p-2}(X)=0$,
that is, $m=p-1$.
\end{proof}
\section{Genus, \texorpdfstring{$p$}{p}-rank and \texorpdfstring{$a$}{a}-number of the curves \texorpdfstring{$C_N$}{C\_N}}\label{sec:curves}

Let $C_N$ be the smooth projective curve over $\Fq$ with function field $k_N$.
By Theorem~\ref{gen:thm:A}(1) the place $y=\infty$ has a unique place of
$k_N$ above it, and this place has degree one. Hence $\Fq$ is algebraically
closed in $k_N$, and $C_N$ is geometrically integral. Its genus $g_N$, its
$p$-rank $f_N$ and its $a$-number $a_N$ are geometric invariants. We compute
them over $k=\Fpbar$ and keep the notation $C_N$ for the base change to $k$.

This section turns the ramification data of Theorems~\ref{gen:thm:A}
and~\ref{gen:thm:B} and of Section~\ref{sec:critical} into these invariants.
The genus comes from the Riemann--Hurwitz formula. The $p$-rank comes from an
Euler characteristic computation in \'etale cohomology with coefficients in
$k$, in the manner of Crew's proof of the Deuring--Shafarevich formula
\cite{Crew1984}. It needs only the number of places over each branch point
and a fixed point count for one tame element of the Galois closure. Both
results hold for every $\Phi$, and both become closed formulas when every
critical place has $X(y_i)\ne0$ and $\mu_i\le p-2$. For the $p$-rank this formula contains the $p$-rank of an
explicit tame Kummer cover of $\mathbb P^1$. For the $a$-number we prove
a lower bound by pulling back differentials along $C_N\to C_{N-1}$. When the
steps of the tower are Galois we combine it with the bounds of Booher and Cais
for Artin--Schreier covers \cite{BooherCais2020}.

\subsection*{Hypotheses and notation}
Throughout this section $\Phi$ satisfies the hypotheses of
Theorems~\ref{gen:thm:A} and~\ref{gen:thm:B}: $0,1\notin S$, $p\nmid t$,
$t\not\equiv1\pmod p$ and $p\nmid n$. Nothing else is assumed. Three kinds of
places carry ramification, and each kind has its own constants. We write
$c_0=c(t)$, $d_0=d(t)$, $D_0=D(t)$ for the constants of $t$ at $y=0$, and
$c_\infty=c(n)$, $d_\infty=d(n)$, $D_\infty=D(n)$ for the constants of $n$ at
$y=\infty$. Let $y_1,\dots,y_s$ be the critical places and $\mu_i$ the
multiplicity of $y_i$. At $y_i$ we write
\[
 c_i=\gcd(p-1,\mu_i),\qquad d_i=\frac{p-1}{c_i},\qquad
 \rho_i=1+\frac{p\mu_i}{p-1},\qquad D_i=d_i\rho_i ,
\]
and $j(y_i)$, $u^\chi_m(y_i)$ for the invariants of
Theorem~\ref{crit:thm:1.2}. In Section~\ref{sec:critical} these constants
carry no subscript, and the letter $t$ there also denotes a Teichm\"uller
element. In this section the subscript names the place, and $t=\min S$. As in
Section~\ref{sec:setting}, $B_j(D)=D(p^{2j+1}+1)/(p+1)$. Finally
$M=\lfloor(N-1)/2\rfloor$.

\subsection{The ramification of \texorpdfstring{$C_N\to\mathbb P^1$}{C\_N -> P1}}

The cover $C_N\to\mathbb P^1_y$ is separable by Lemma~\ref{gen:lem:1.1}. We
first locate its branch points and then compute the different exponents over
$\infty$ and over $0$.

\begin{lemma}\label{inv:lem:0}
The morphism $C_N\to\mathbb P^1_y$ is unramified outside the points $0$,
$\infty$ and $y_1,\dots,y_s$. Moreover $s=0$ if and only if $\Phi=[a]T^t$ is a
monomial.
\end{lemma}

\begin{proof}
Let $y_0\ne0$ be a finite point. Since $\Phibar'(y^p)=\tPhi'(y)^p$, the
condition $\Phibar'(y_0^p)\ne0$ of Lemma~\ref{gen:lem:1.3} fails exactly when
$\tPhi'(y_0)=0$, that is, when $y_0$ is a critical place. This proves the first
statement. Next,
\[
 \tPhi'(y)=y^{t-1}\big(t\,a_t^{1/p}+\dots+n\,a_n^{1/p}\,y^{n-t}\big),
\]
where $t\,a_t^{1/p}\ne0$ because $p\nmid t$ and $n\,a_n^{1/p}\ne0$ because
$p\nmid n$. The second factor has degree $n-t$. It has a root if and only if
$n>t$, and every root is nonzero because its constant term is nonzero. Finally
$n=t$ means that $\Phi$ is a monomial.
\end{proof}

At $\infty$ and at $0$ the ramification is given by Theorems~\ref{gen:thm:A}
and~\ref{gen:thm:B} for every $\Phi$. The next proposition sums the different
exponents of all places over these two points.

\begin{proposition}\label{inv:prop:1}
Let $N\ge1$.
\begin{enumerate}
\item There is one geometric place of $C_N$ over $\infty$. Its ramification
index is $p^{N-1}$ and its different exponent is
\begin{equation}\label{crit:eq:deltainf}
 \delta_\infty(N)=\frac1{d_\infty}\Big[\frac{D_\infty(p^{2N}-1)}{p+1}-(p-1)p^{N-1}D_\infty+(p^{N-1}-1)d_\infty\Big].
\end{equation}
\item Over $0$ there is the formal place, which is unramified. For each
$1\le\ell\le N-1$ there are $n_\ell=c_0\,p^{\min(\ell,N-\ell)-1}$ places with
departure $\ell$. Each has ramification index $d_0p^{r_\ell}$, with
$r_\ell=\max(0,N-2\ell)$, and different exponent
\[
 \delta_\ell(N)=(d_0-1)p^{r_\ell}+E(r_\ell),\qquad
 E(r)=\frac{D_0(p^{2r}-1)}{p+1}+p^r-1 .
\]
These are all the places over $0$. The sum of their different exponents is
\begin{equation}\label{crit:eq:ZN}
\begin{aligned}
 Z_N&=\frac{(d_0-1)(p^{N-1}-1)}{d_0}
 +c_0\Big[\frac{D_0}{p+1}\Big(\frac{p^{2N-1}-p^{2N-1-3M}}{p^3-1}-\frac{p^M-1}{p-1}\Big)\\
 &\qquad+\frac{(p^M-1)(p^{N-1-M}-1)}{p-1}\Big].
\end{aligned}
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
(1) By Theorem~\ref{gen:thm:A}(1) each step $k_{i+1}/k_i$ has degree $p$, and
$\infty$ is totally ramified in $k_N/k_1$ with a unique place above it. Hence
there is one geometric place, of index $p^{N-1}$. By
Theorem~\ref{gen:thm:A}(3) the different exponent of $k_{i+1}/k_i$ at this
place is $\delta_i=c_\infty\big(B_i(D_\infty)+d_\infty\big)$. Every step is
totally ramified at $\infty$, so transitivity of the different gives
\[
 \delta_\infty(N)=\sum_{i=1}^{N-1}p^{N-1-i}\,\delta_i .
\]
For every $D$,
\[
\begin{aligned}
 \sum_{i=1}^{N-1}p^{N-1-i}B_i(D)&=\frac{D}{p+1}\sum_{i=1}^{N-1}\big(p^{N+i}+p^{N-1-i}\big)\\
 &=\frac{D\,(p^{N-1}-1)(p^{N+1}+1)}{p^2-1},
\end{aligned}
\]
and $\sum_{i=1}^{N-1}p^{N-1-i}=(p^{N-1}-1)/(p-1)$. Since
$c_\infty/(p-1)=1/d_\infty$, we obtain
\[
 \delta_\infty(N)=\frac{p^{N-1}-1}{d_\infty}\Big[\frac{D_\infty(p^{N+1}+1)}{p+1}+d_\infty\Big].
\]
The identity $(p^{N-1}-1)(p^{N+1}+1)=(p^{2N}-1)-(p^2-1)p^{N-1}$ turns this into
\eqref{crit:eq:deltainf}.

(2) Theorem~\ref{gen:thm:B}(3) gives the formal place, the numbers $n_\ell$
and the indices. In both ranges of $\ell$ we have
$n_\ell p^{r_\ell}=c_0p^{N-\ell-1}$. Since $c_0d_0=p-1$, the degrees add up to
\[
 1+\sum_{\ell=1}^{N-1}n_\ell\,d_0p^{r_\ell}=1+\sum_{\ell=1}^{N-1}(p-1)p^{N-\ell-1}=p^{N-1}.
\]
So these places form the whole fibre. Fix a place with departure $\ell$ and
put $r=r_\ell$. By Theorem~\ref{gen:thm:B}(1)--(2) its completion is
$M_r\supset K\supset F$. Here $K/F$ is tame and totally ramified of degree
$d_0$, and $M_r/K$ is a tower of $r$ cyclic steps of degree $p$ with breaks
$B_0(D_0),\dots,B_{r-1}(D_0)$. A cyclic step of degree $p$ with break $b$ has
different exponent $(p-1)(b+1)$. Transitivity of the different gives
\[
 \delta_\ell(N)=p^r(d_0-1)+(p-1)\sum_{j=0}^{r-1}p^{r-1-j}\big(B_j(D_0)+1\big).
\]
As above,
\[
 \sum_{j<r}p^{r-1-j}B_j(D)=\frac{D}{p+1}\sum_{j<r}(p^{r+j}+p^{r-1-j})=\frac{D(p^{2r}-1)}{p^2-1},
\]
and $(p-1)\sum_{j<r}p^{r-1-j}=p^r-1$. This is the stated value $E(r)$.

It remains to add up. The tame parts give
\[
 \sum_{\ell=1}^{N-1}n_\ell(d_0-1)p^{r_\ell}=(d_0-1)\,c_0\sum_{\ell=1}^{N-1}p^{N-\ell-1}=\frac{(d_0-1)(p^{N-1}-1)}{d_0}.
\]
The term $E(r_\ell)$ vanishes unless $r_\ell>0$, that is, unless $\ell\le M$.
For $\ell\le M$ we have $n_\ell=c_0p^{\ell-1}$ and $r_\ell=N-2\ell$, so the
wild parts give
\[
 c_0\sum_{\ell=1}^{M}p^{\ell-1}\Big[\frac{D_0(p^{2N-4\ell}-1)}{p+1}+p^{N-2\ell}-1\Big].
\]
We use
\begin{gather*}
 \sum_{\ell=1}^{M}p^{2N-1-3\ell}=\frac{p^{2N-1}-p^{2N-1-3M}}{p^3-1},\\
 \sum_{\ell=1}^{M}p^{\ell-1}=\frac{p^M-1}{p-1},\\
 \sum_{\ell=1}^{M}p^{N-1-\ell}=\frac{p^{N-1}-p^{N-1-M}}{p-1}.
\end{gather*}
The last two combine to
$\big(p^{N-1}-p^{N-1-M}-p^M+1\big)/(p-1)=(p^M-1)(p^{N-1-M}-1)/(p-1)$. This
gives \eqref{crit:eq:ZN}.
\end{proof}

\subsection{The genus}

At a critical place $y_i$ we write $\Cr_N(y_i)$ for the sum of the different
exponents of $k_N/\Fq(y)$ at all geometric places of $C_N$ over $y_i$. The
Riemann--Hurwitz formula then has four kinds of terms. For general $\Phi$ the
critical terms are determined by the results of Section~\ref{sec:critical}
(Remark~\ref{crit:rem:4}). The next theorem gives them in closed form at
lengths two and three for every critical place, and at every length under the
condition $X(y_i)\ne0$, $\mu_i\le p-2$.

\begin{theorem}\label{crit:thm:4}
For every $\Phi$ and every $N\ge1$,
\begin{equation}\label{crit:eq:RH}
 2g_N-2=-2p^{N-1}+\delta_\infty(N)+Z_N+\sum_{i=1}^{s}\Cr_N(y_i),
\end{equation}
with $\delta_\infty(N)$ and $Z_N$ given by \eqref{crit:eq:deltainf} and
\eqref{crit:eq:ZN}. Moreover the following hold.
\begin{enumerate}
\item $\Cr_1(y_i)=0$ and $\Cr_2(y_i)=p-1-c_i$ for every critical place.
\item For every critical place,
\[
 \Cr_3(y_i)=c_i(d_i-1)+\sum_{\etabar\in\Fp^\times/\mu_{d_i}}\delta(\etabar),\qquad
 \delta(\etabar)=\begin{cases}(d_i-1)p+(p-1)\big(b(\etabar)+1\big),& b(\etabar)>0,\\ p\,(d_i-1),& b(\etabar)=0,\end{cases}
\]
where $b(\etabar)$ is the break of Theorem~\ref{crit:thm:1.6} at $y_i$. If
$p\nmid\mu_i$, and $d_i\ge2$ or $j(y_i)\ge2$ or $u^\chi_0(y_i)\ne\rho_i$, then
\[
 \Cr_3(y_i)=p^2-1-2c_i+(p-1)\,c_i\max\big(d_i\,u^\chi_0(y_i),\,D_i\big),
\]
with the convention $u^\chi_0(y_i)=0$ if $j(y_i)\ge2$.
\item If $X(y_i)\ne0$ and $\mu_i\le p-2$, then for $N\ge2$
\begin{equation}\label{crit:eq:CrN}
\begin{multlined}
 \Cr_N(y_i)=\frac{p\,(p^{2N-2}-1)}{(p+1)^2}+(N-1)\Big(\frac{p-1}{p+1}-c_i\Big)\\
 +\big[\mu_i=p-2\big]\,\frac{(p-2)(p^{2N-4}-1)}{p+1}.
\end{multlined}
\end{equation}
\item If every critical place satisfies $X(y_i)\ne0$ and $\mu_i\le p-2$, and
$s'$ is the number of $i$ with $\mu_i=p-2$, then
\begin{gather*}
g_N=C_g\,p^{2N}+O(p^{N}),\\
C_g=\frac{D_\infty}{2d_\infty(p+1)}+\frac{c_0D_0}{2p(p+1)(p^3-1)}+\frac{s}{2p(p+1)^2}+\frac{s'(p-2)}{2p^4(p+1)}.
\end{gather*}
\end{enumerate}
\end{theorem}

In \eqref{crit:eq:CrN} the bracket $[\mu_i=p-2]$ is $1$ if $\mu_i=p-2$ and $0$
otherwise. When every critical place satisfies the condition of part~(3),
\eqref{crit:eq:RH} gives $g_N$ in closed form at every length. By part~(2),
$g_3$ is in closed form for every $\Phi$ whose critical places all satisfy the
condition of the second display there. For $p=5$ and $\Phi=[2]T^2+[2]T^3$ there
is one critical place, $y_1=1$, with $\mu_1=1$ and $X(1)=2$, and the theorem
gives $g_2=148$ and $g_3=4442$.

\begin{proof}
The Riemann--Hurwitz formula for the separable morphism
$C_N\to\mathbb P^1_y$ of degree $p^{N-1}$ reads
$2g_N-2=-2p^{N-1}+\sum_P\delta_P$, the sum over all places $P$ of $C_N$. By
Lemma~\ref{inv:lem:0} only the places over $\infty$, $0$ and the $y_i$
contribute. Proposition~\ref{inv:prop:1} gives the first two contributions,
and the third is $\sum_i\Cr_N(y_i)$ by definition. This proves
\eqref{crit:eq:RH}. Fix a critical place and drop the index $i$.

(1) The field $k_1=\Fq(y)$ has no ramification, so $\Cr_1=0$. At length two
the places over $y_0$ are the formal place, which is unramified, and the
places of the solutions with departure $1$ (Theorem~\ref{crit:thm:1.1}). By
Theorem~\ref{crit:thm:1.1} coordinate $1$ of such a solution generates $K/F$,
which is tame and totally ramified of degree $d$. So the $p-1$ solutions with
departure $1$ form $(p-1)/d=c$ places of index $d$, each with different
exponent $d-1$. Hence $\Cr_2=c(d-1)=p-1-c$.

(2) By Theorem~\ref{crit:thm:2.5}, over $y_0$ the field $k_3$ has the formal
place, $c$ places with departure $2$, and the places with departure $1$
described as follows. The places with departure $2$ have completion $K$, so
each has different exponent $d-1$. A place with departure $1$ belongs to a
class of $\etabar\in\Fp^\times$ modulo $\mu_d$. If $b(\etabar)>0$, the class
gives one place of index $dp$. Its completion is a tame step of degree $d$
followed by one cyclic step of degree $p$ with break $b(\etabar)$, so its
different exponent is $p(d-1)+(p-1)\big(b(\etabar)+1\big)$. If $b(\etabar)=0$,
the class gives $p$ places of index $d$, each with different exponent $d-1$.
This is the first formula for $\Cr_3$.

Now assume $p\nmid\mu$, and $d\ge2$ or $j\ge2$ or $u^\chi_0\ne\rho$. In
Theorem~\ref{crit:thm:1.6} we then have $w=D$, and $u=d\,u^\chi_0$ if $j=1$,
$u=0$ if $j\ge2$. If $d=1$ then $D=\rho$, and $u\ne w$ holds because either
$j\ge2$ and $u=0<D$, or $j=1$ and $u^\chi_0\ne\rho$. So
Theorem~\ref{crit:thm:1.6} gives $b(\etabar)=b:=\max(d\,u^\chi_0,D)>0$ for every
$\etabar$. With $cd=p-1$,
\begin{align*}
 \Cr_3&=c(d-1)+c\,p(d-1)+c(p-1)(b+1)\\
 &=(p+1)(p-1-c)+c(p-1)+(p-1)c\,b=p^2-1-2c+(p-1)c\,b .
\end{align*}

(3) Assume $X(y_0)\ne0$ and $\mu\le p-2$. Then $p\nmid\mu$ and $d\ge2$,
because $\gcd(p-1,\mu)<p-1$. So condition~$(\gamma)$ holds at $y_0$
(Theorem~\ref{crit:thm:2.1}), and $j=1$ by
Theorem~\ref{crit:thm:1.3}(a). By Theorem~\ref{crit:thm:2.1} the places of
$k_N$ over $y_0$ are the formal place and, for each $1\le\ell\le N-1$, exactly
$c$ places with departure $\ell$, each of index $dp^{r}$ with $r=N-1-\ell$. The
completion of such a place is the tame extension $K/F$ followed by the steps
that adjoin the coordinates $\ell+1,\dots,N-1$. By
Theorem~\ref{crit:thm:1.5} these are $r$ cyclic steps of degree $p$ with breaks
$b_0,\dots,b_{r-1}$, where $b_m=d(p^{2m+2}-1)/(p+1)$, except when $\ell=1$ and
$\mu=p-2$. As in the proof of Proposition~\ref{inv:prop:1}, the different
exponent is
\[
 (d-1)p^r+(p-1)\sum_{m<r}p^{r-1-m}(b_m+1)
 =d\,p^r-1+d\,\frac{(p^r-1)(p^{r+1}-1)}{p+1}.
\]
When $\ell=1$ and $\mu=p-2$ we have $c=1$, $d=p-1$, $D=p^2-p-1$ and
$d(\rho+1)=p^2-2$. Then Theorem~\ref{crit:thm:1.5} gives
$b_m=D+(p^2-2)\,p\,(p^{2m}-1)/(p+1)$, and a direct computation shows that this
exceeds $d(p^{2m+2}-1)/(p+1)$ by $(p-2)(p^{2m+1}+1)/(p+1)$. The different
exponent of this single place therefore increases by
\[
 (p-1)\frac{p-2}{p+1}\sum_{m<r}\big(p^{r+m}+p^{r-1-m}\big)=\frac{(p-2)(p^{2r}-1)}{p+1},
\]
with $r=N-2$. Summing over the places with $r$ running over $0,\dots,N-2$,
\[
\begin{aligned}
 \Cr_N&=c\sum_{r=0}^{N-2}\Big(dp^r-1+d\,\frac{(p^r-1)(p^{r+1}-1)}{p+1}\Big)\\
 &\quad+\big[\mu=p-2\big]\frac{(p-2)(p^{2N-4}-1)}{p+1}.
\end{aligned}
\]
We have $c\sum_{r=0}^{N-2}dp^r=p^{N-1}-1$ and
\[
 \sum_{r=0}^{N-2}(p^r-1)(p^{r+1}-1)
 =\frac{p\,(p^{2N-2}-1)}{p^2-1}-\frac{(p+1)(p^{N-1}-1)}{p-1}+(N-1).
\]
Multiplying the last identity by $cd/(p+1)=(p-1)/(p+1)$ gives
$p(p^{2N-2}-1)/(p+1)^2-(p^{N-1}-1)+(N-1)(p-1)/(p+1)$. Adding
$p^{N-1}-1-c(N-1)$ gives \eqref{crit:eq:CrN}.

(4) By \eqref{crit:eq:deltainf},
$\delta_\infty(N)=D_\infty p^{2N}/(d_\infty(p+1))+O(p^N)$. In
\eqref{crit:eq:ZN} the exponent $2N-1-3M$ is at most $N/2+2$, so
$Z_N=c_0D_0\,p^{2N-1}/((p+1)(p^3-1))+O(p^N)$. By \eqref{crit:eq:CrN},
\[
 \Cr_N(y_i)=\frac{p^{2N-1}}{(p+1)^2}+[\mu_i=p-2]\,\frac{(p-2)p^{2N-4}}{p+1}+O(N).
\]
Insert these into \eqref{crit:eq:RH} and divide by $2$.
\end{proof}

\begin{remark}\label{crit:rem:4}
For a general critical place the indices and different exponents of all
places over $y_i$ are determined by the universal-coefficient formula
(Theorem~\ref{crit:lem:1.3}), which gives the breaks of every step on every
branch at $y_i$. So $\Cr_N(y_i)$, and with it $g_N$, is determined by that
formula and is computable for given $\Phi$, $y_i$ and $N$.
\end{remark}

\subsection{The \texorpdfstring{$p$}{p}-rank}

The $p$-rank of a curve covered by a $p$-group is governed by the
Deuring--Shafarevich formula. Our cover $C_N\to\mathbb P^1$ is not Galois, and
in general its Galois closure is not a $p$-group cover of $\mathbb P^1$. It becomes one
after the tame Kummer extension $k(y)(\lambda)$, where $\lambda^{p-1}=\Phibar'(y^p)^{-1}$.
This extension has its own $p$-rank, which therefore enters the answer.

\begin{theorem}\label{crit:thm:5}
Let $g_0=\gcd(p-1,t-1,\mu_1,\dots,\mu_s)$ and $\tau=(p-1)/g_0$. Let $Y_K$ be the
smooth projective curve over $k$ with function field
$k(y)\big(\tPhi'(y)^{1/(p-1)}\big)$, let $f_K$ be its $p$-rank, and put
$s_K=(c_0+c_\infty+\sum_ic_i)/g_0$. Then for every $\Phi$ and every $N\ge1$
\[
 f_N=s+2-n_S(N)+\frac{p^{N-1}-1}{\tau}\,\big(f_K+s_K-1\big),
\]
where $n_S(N)$ is the number of geometric places of $C_N$ over
$\{0,\infty,y_1,\dots,y_s\}$,
\[
 n_S(N)=2+s+c_0\sum_{\ell=1}^{N-1}p^{\min(\ell,N-\ell)-1}+\sum_{i=1}^{s}\nu_i(N),
\]
and $\nu_i(N)$ is the number of geometric places of $C_N$ over $y_i$ other than
the formal one. Moreover the following hold.
\begin{enumerate}
\item $\nu_i(2)=c_i$, and
$\nu_i(3)=c_i+\big(\#\{\etabar:b(\etabar)>0\}+p\,\#\{\etabar:b(\etabar)=0\}\big)/d_i$,
with $\etabar\in\Fp^\times$ and $b(\etabar)$ as in Theorem~\ref{crit:thm:1.6}.
If $p\nmid\mu_i$ and $d_i\ge2$, then $\nu_i(3)=2c_i$.
\item The departures $\ell$ with $\ell>j(y_i)$ or $N\le2\ell$ contribute
$c_i\,p^{\min(j(y_i),\ell,N-\ell)-1}$ places to $\nu_i(N)$. If condition~$(\gamma)$
holds at $y_i$, then
$\nu_i(N)=c_i\sum_{\ell=1}^{N-1}p^{\min(j(y_i),\ell,N-\ell)-1}$.
\item If $X(y_i)\ne0$ and $\mu_i\le p-2$, then $\nu_i(N)=(N-1)c_i$.
\end{enumerate}
\end{theorem}

\begin{proof}
Work over $k$. Let $S_0=\{0,\infty,y_1,\dots,y_s\}$,
$U=\mathbb P^1\smallsetminus S_0$, $\pi_N\colon C_N\to\mathbb P^1$ and
$V=\pi_N^{-1}(U)$. By Lemma~\ref{inv:lem:0}, $\pi_N$ is finite \'etale over
$U$. All cohomology is \'etale cohomology with coefficients in $k$, and
$\chi_c=\sum_i(-1)^i\dim H^i_c$.

\emph{Step 1 (Euler characteristic).} Let $Y$ be a smooth projective connected
curve over $k$ with $p$-rank $f_Y$, and let $V'\subset Y$ be the complement of
$n'\ge1$ points. Then $H^0_c(V',k)=H^2_c(V',k)=0$ and
$\chi_c(V',k)=-(f_Y-1+n')$. Indeed $H^2(Y,k)=0$, because the Artin--Schreier
sequence identifies it with the cokernel of $F-1$ on $H^1(Y,\OO_Y)$, and
$F-1$ is surjective there. The open curve $V'$ is affine, so $H^0_c(V',k)=0$.
The excision sequence
\[
 0\to H^0(Y,k)\to k^{n'}\to H^1_c(V',k)\to H^1(Y,k)\to0,
\]
with $\dim H^1(Y,k)=f_Y$, gives $\dim H^1_c(V',k)=f_Y-1+n'$, and it gives
$H^2_c(V',k)\cong H^2(Y,k)=0$. For $Y=C_N$ we obtain
$\chi_c(V,k)=-(f_N-1+n_S(N))$. Over $\infty$ there is one place
(Theorem~\ref{gen:thm:A}(1)). Over $0$ there are
$1+c_0\sum_\ell p^{\min(\ell,N-\ell)-1}$ places (Theorem~\ref{gen:thm:B}(3)).
Over $y_i$ there are $1+\nu_i(N)$ places, the formal place being unique by
Theorem~\ref{crit:thm:1.1}. This is the stated value of $n_S(N)$.

\emph{Step 2 (the Galois closure).} Let $\lambda^{p-1}=\Phibar'(y^p)^{-1}$.
Since $\Phibar'(y^p)=\tPhi'(y)^p$ and $\gcd(p,p-1)=1$, we have
$k(y)(\lambda)=k(y)\big(\tPhi'(y)^{1/(p-1)}\big)=k(Y_K)$. Write
$\tPhi'(y)=e\,y^{t-1}\prod_i(y-y_i)^{\mu_i}$ with $e\in k^\times$. Its orders
at $0$, $y_i$ and $\infty$ are $t-1$, $\mu_i$ and $-(n-1)$, and
$n-1=t-1+\sum_i\mu_i$. By Kummer theory $k(Y_K)/k(y)$ is cyclic with group $T$
of order $\tau=(p-1)/g_0$. At a point $Q$ of $\mathbb P^1$ where $\tPhi'$ has
order $m_Q$, its ramification index is $(p-1)/\gcd(p-1,m_Q)$. So it is
unramified over $U$, and there are $\gcd(p-1,m_Q)/g_0$ points over $Q$. In
total there are $s_K$ points over $S_0$. By Lemma~\ref{gen:lem:1.1},
$z_i=w_i/\lambda^{p^i}$ satisfies
\[
 z_i-z_i^p=P_i/\lambda^{p^i},
\]
because $\Phibar'(y^p)^{p^i}\lambda^{p^{i+1}-p^i}=1$. Hence $k_N(\lambda)/k(\lambda)$
is a tower of Artin--Schreier extensions. The index of $\infty$ in $k_N$ is
$p^{N-1}$ and $\tau$ is prime to $p$, so $k_N$ and $k(\lambda)$ are linearly
disjoint over $k(y)$. Let $\tilde Z$ be the Galois closure of $k_N(\lambda)$
over $k(y)$ and $\tilde G=\Gal(\tilde Z/k(y))$. Each conjugate of
$k_N(\lambda)$ over $k(y)$ contains $k(\lambda)$, which is Galois over $k(y)$,
and is again a tower of Artin--Schreier extensions of $k(\lambda)$. If $L'$ is
such a tower and $L''$ is the Galois closure over $k(\lambda)$ of its first
$r$ steps, then the Galois closure of the next step is obtained from $L''$ by
adjoining the roots of the conjugate Artin--Schreier equations, which is a
$p$-extension of $L''$. By induction $\tilde Z/k(\lambda)$ is a $p$-extension.
So $P=\Gal(\tilde Z/k(\lambda))$ is a normal Sylow $p$-subgroup of $\tilde G$
with $\tilde G/P\cong T$.

\emph{Step 3 (composition factors).} The sheaf $\pi_{N*}k|_U$ is the lisse
sheaf of the permutation module $\mathsf M=k[\Omega]$, where
$\Omega=\Sol_N$ is the set of solutions modulo $p^N$ in $\tilde Z$, which is
also the set of $k(y)$-embeddings of $k_N$ into $\tilde Z$, and
$|\Omega|=p^{N-1}$. Since $P$ is a normal $p$-group, $\mathsf M$ has a
$\tilde G$-stable filtration by iterated $P$-invariants, and $P$ acts trivially
on its graded pieces. The graded pieces are therefore modules over
$k[T]$, which is semisimple because $\tau$ divides $p-1$. So the composition
factors of $\mathsf M$ are characters $\chi$ of $T$. Let
$\pi_K\colon Y_K\to\mathbb P^1$ and $V_K=\pi_K^{-1}(U)$. The character $\chi$
corresponds to the summand $\mathcal L_\chi$ of
$\pi_{K*}k|_U=\bigoplus_\chi\mathcal L_\chi$. Each $\mathcal L_\chi$ has
$H^0_c=H^2_c=0$, because its cohomology is a direct summand of that of $V_K$
(Step 1). Put $h_\chi=\dim H^1_c(U,\mathcal L_\chi)$. Then Step 1 gives
\[
 \sum_\chi h_\chi=\dim H^1_c(V_K,k)=f_K-1+s_K,\qquad
 h_1=\dim H^1_c(U,k)=s+1 .
\]
Since $\pi_N$ is finite, $\chi_c(V,k)=\chi_c(U,\pi_{N*}k)$. By additivity of
$\chi_c$ in short exact sequences of lisse sheaves,
\[
 f_N-1+n_S(N)=\sum_\chi m_\chi h_\chi,
\]
where $m_\chi$ is the multiplicity of $\chi$ as a composition factor of
$\mathsf M$.

\emph{Step 4 (multiplicities).} By the Schur--Zassenhaus theorem there is
$\varsigma\in\tilde G$ of order $\tau$ that maps to a generator of $T$. On a
composition factor with character $\chi$, the element $\varsigma$ acts through
its image in $\tilde G/P$, that is, by the scalar $\chi(\bar\varsigma)$. Since
$\bar\varsigma$ generates $T$, distinct characters of $T$ give distinct
characters of $\langle\varsigma\rangle$. The algebra
$k[\langle\varsigma\rangle]$ is semisimple, so $\mathsf M|_{\langle\varsigma\rangle}$ is
the direct sum of its composition factors. Hence $m_\chi$ is the multiplicity
of the character $\varsigma\mapsto\chi(\bar\varsigma)$ in
$\mathsf M|_{\langle\varsigma\rangle}$.

We claim that for $0<i<\tau$ the element $\varsigma^i$ has exactly one fixed
point on $\Sol_r$ for every $r\ge1$. We argue by induction on $r$. The set
$\Sol_1=\{y\}$ is a point. Let $g'\in\Sol_r$ be fixed by $\varsigma^i$. The
fibre of $\Sol_{r+1}\to\Sol_r$ over $g'$ is the set of roots $w$ of
$w=\Phibar'(y^p)^{p^r}w^p+P_r(g')$. Two roots differ by a root of
$x=\Phibar'(y^p)^{p^r}x^p$, and these are the elements $a\lambda^{p^r}$ with
$a\in\Fp$. So the fibre is a torsor under $\Fp\lambda^{p^r}$. The element
$\varsigma^i$ fixes $y$, the constants and $g'$, so it maps the fibre to
itself. Write $\varsigma(\lambda)=\zeta_0\lambda$ with $\zeta_0\in\Fp^\times$
of order $\tau$. Then
$\varsigma^i(w+a\lambda^{p^r})=\varsigma^i(w)+a\,\zeta_0^{\,i}\lambda^{p^r}$,
since $\zeta_0^{p^r}=\zeta_0$. So $\varsigma^i$ acts on the fibre as an affine
map of $\Fp$ with linear part $\zeta_0^{\,i}\ne1$, and such a map has exactly
one fixed point. The fibre over a point that is not fixed is mapped to another
fibre and contains no fixed point. This proves the claim.

The fixed point of $\varsigma$ is fixed by every $\varsigma^i$, so it is the
unique fixed point of each. Every other point of $\Omega$ has trivial
stabilizer in $\langle\varsigma\rangle$. So $\Omega$ consists of one fixed
point and $(p^{N-1}-1)/\tau$ free orbits, and
\[
 m_\chi=\frac{p^{N-1}-1}{\tau}\quad(\chi\ne1),\qquad m_1=1+\frac{p^{N-1}-1}{\tau}.
\]

\emph{Step 5.} Steps 3 and 4 give
\[
 f_N-1+n_S(N)=h_1+\frac{p^{N-1}-1}{\tau}\sum_\chi h_\chi=s+1+\frac{p^{N-1}-1}{\tau}\big(f_K+s_K-1\big).
\]
This is the formula for $f_N$.

It remains to prove (1)--(3). At length two the places over $y_i$ other than
the formal one are the $c_i$ places found in the proof of
Theorem~\ref{crit:thm:4}(1). At length three they are the $c_i$ places with
departure $2$ and the places with departure $1$ of Theorem~\ref{crit:thm:2.5}.
A class of $\etabar$ modulo $\mu_{d_i}$ has $d_i$ elements and gives one place
if $b(\etabar)>0$ and $p$ places if $b(\etabar)=0$. If $p\nmid\mu_i$ and
$d_i\ge2$, then $b(\etabar)>0$ for every $\etabar$ by
Theorem~\ref{crit:thm:2.5}, so $\nu_i(3)=2c_i$. Part~(2) is
Theorem~\ref{crit:thm:2.4} together with Theorem~\ref{crit:thm:2.1}. For
part~(3), condition~$(\gamma)$ holds and $j(y_i)=1$, as in the proof of
Theorem~\ref{crit:thm:4}(3), so part~(2) gives $c_i$ places for each departure.
\end{proof}

\begin{remark}\label{crit:rem:5}
The multiplicity of the slope $0$ in the Newton polygon of $C_N$ is $f_N$. By
symmetry the slope $1$ has the same multiplicity, and all other slopes lie in
$(0,1)$. The middle slopes are not determined here (Section~\ref{sec:open}).

For a monomial $\Phi=[a]T^t$ we have $s=0$, $g_0=c_0$, $\tau=d_0$ and
$c_\infty=c_0$. With $u^{d_0}=y$ we have $y^{t-1}=u^{(p-1)(t-1)/c_0}$, so the function
field of $Y_K$ lies in $k(u)$. Both have degree $d_0$ over $k(y)$, so $Y_K$ is
a projective line, $f_K=0$ and $s_K=2$. Since
$(p^{N-1}-1)/d_0=c_0\sum_{\ell=1}^{N-1}p^{N-1-\ell}$, the formula becomes
\[
 f_N=c_0\sum_{1\le\ell<N/2}\big(p^{N-1-\ell}-p^{\ell-1}\big)=\frac{c_0\,(p^{M}-1)(p^{N-1-M}-1)}{p-1}.
\]
So $f_1=f_2=0$, $f_3=c_0(p-1)$ and $f_4=c_0(p^2-1)$.

The $p$-rank is not a function of $(p,t,n,\mu_1,\dots,\mu_s)$. It contains
$f_K$, and it contains the invariants $j(y_i)$. For $N\ge4$, under
condition~$(\gamma)$, a critical place with $j(y_i)\ge2$ has more than $(N-1)c_i$
places other than the formal one, since departure $2$ alone contributes
$c_ip^{\min(j(y_i),2,N-2)-1}\ge c_ip$ places. With the other terms fixed this
lowers $f_N$.
\end{remark}

\begin{remark}\label{crit:rem:5a}
For $N=2$ and $g_0=1$ we have $\tau=p-1$, $n_S(2)=2+s+c_0+\sum_ic_i$ and
$s_K=c_0+c_\infty+\sum_ic_i$, so $f_2=f_K+c_\infty-1$. The dependence on $f_K$
is real. Let $p=5$ and take $\Phi=T^2+T^4$ or $\Phi=T^2+T^3+T^4$. Both satisfy
the standing hypotheses with $t=2$, $n=4$, two simple critical places, $g_0=1$
and $c_\infty=1$, so $f_2=f_K$. The curve $Y_K$ is $z^4=h(y)$ with
$h=2y+4y^3$, respectively $h=2y+3y^2+4y^3$. Each $h$ has three simple roots, so
$Y_K$ has genus $3$, and the differentials $y^az^{-b}\,dy$ with
$(a,b)\in\{(0,2),(0,3),(1,3)\}$ form a basis of $H^0(Y_K,\Omega^1)$. Since
$y^az^{-b}\,dy=z^{-5b}\,h^b\,y^a\,dy$, the Cartier operator maps
$y^az^{-b}\,dy$ to $\sum_{a'}c_{a'}\,y^{a'}z^{-b}\,dy$, where $c_{a'}$ is the
coefficient of $y^{5a'+4-a}$ in $h^b$. So it preserves the span for each $b$.
For $h=2y+4y^3$ we have $h^2=4y^2+y^4+y^6$ and $h^3=3y^3+3y^5+y^7+4y^9$. The
matrices for $b=2$ and $b=3$ are
\[
 (1)\qquad\text{and}\qquad\begin{pmatrix}0&3\\4&0\end{pmatrix},
\]
both invertible, so $f_K=3$. For $h=2y+3y^2+4y^3$ we have
$h^2=4y^2+2y^3+4y^5+y^6$ and $h^3=3y^3+y^4+2y^5+y^6+4y^7+4y^8+4y^9$. The
matrices are
\[
 (0)\qquad\text{and}\qquad\begin{pmatrix}1&3\\4&4\end{pmatrix},
\]
the second of determinant $2$. Since
the entries lie in $\Fp$, the $p$-rank is the rank of a high power of the
matrix, so $f_K=2$. Hence $f_2=3$ and $f_2=2$ for two polynomials with the same
$(t,n;\mu_1,\mu_2)=(2,4;1,1)$.
\end{remark}

\subsection{The \texorpdfstring{$a$}{a}-number}

Let $\Cart$ be the Cartier operator on $H^0(C_N,\Omega^1)$. It is
$p^{-1}$-linear. The $a$-number is $a_N=\dim_k\ker\Cart$, and the $p$-rank
$f_N$ is the dimension of the part of $H^0(C_N,\Omega^1)$ on which $\Cart$ is
bijective. The lower bound below comes from differentials on $C_{N-1}$ whose
poles are cancelled by the different of $C_N\to C_{N-1}$.

\begin{lemma}\label{inv:lem:4.1}
Let $\pi\colon Y\to X$ be a finite separable morphism of smooth projective
curves over $k$. For a point $Q\in X$ put
$e_Q=\min_{P\mid Q}\lfloor\delta_P/e_P\rfloor$, where $e_P$ is the
ramification index and $\delta_P$ the different exponent at $P$, and put
$E=\sum_Qe_QQ$. Then
\[
 a_Y\ \ge\ \dim\ker\big(\Cart\,|\,H^0(X,\Omega^1_X(E))\big)\ \ge\ \sum_Q\big(e_Q-\lceil e_Q/p\rceil\big).
\]
\end{lemma}

\begin{proof}
For a differential $\omega$ on $X$ and $P\mid Q$ we have
$\operatorname{ord}_P\pi^*\omega=e_P\operatorname{ord}_Q\omega+\delta_P$. This is
nonnegative when $\operatorname{ord}_Q\omega\ge-e_Q$. So $\pi^*$ embeds
$H^0(X,\Omega^1_X(E))$ into $H^0(Y,\Omega^1_Y)$. A separating variable of
$k(X)$ is also separating for $k(Y)$, because $\pi$ is separable. Expanding in
it shows that $\Cart$ commutes with $\pi^*$. This gives the first inequality.

If $\operatorname{ord}_Q\omega\ge-e$, then
$\operatorname{ord}_Q\Cart\omega\ge-\lceil e/p\rceil$. So $\Cart$ is a
$p^{-1}$-linear endomorphism of $H^0(X,\Omega^1_X(E))$ and of
$H^0(X,\Omega^1_X)$. Assume $E\ne0$, since otherwise there is nothing to prove.
Let $\mathcal Q$ be the space of polar parts
$\sum_Q\sum_{-e_Q\le m<0}c_{Q,m}x_Q^m\,dx_Q$, for local uniformizers
$x_Q$, whose residues sum to $0$. By the Riemann--Roch theorem and the
residue theorem, $\mathcal Q$ is the quotient
$H^0(X,\Omega^1_X(E))/H^0(X,\Omega^1_X)$, and $\Cart$ acts on it compatibly.
A $p^{-1}$-linear endomorphism of a finite-dimensional space has kernel and
cokernel of the same dimension. The snake lemma therefore gives
$\dim\ker(\Cart|H^0(X,\Omega^1_X(E)))\ge\dim\ker(\Cart|\mathcal Q)$. The polar
parts with $c_{Q,m}=0$ for all $m\equiv-1\pmod p$ have residue $0$, and they
are killed by $\Cart$, since $\Cart(x^m\,dx)=0$ for $m\not\equiv-1\pmod p$.
They form a space of dimension $\sum_Q(e_Q-\lceil e_Q/p\rceil)$.
\end{proof}

We apply the lemma to the step $C_N\to C_{N-1}$. At $\infty$ and at $0$ the
different of this step is known for every $\Phi$. At the critical places the
terms of the lemma are nonnegative, and we drop them.

\begin{theorem}\label{inv:thm:3}
For every $\Phi$ and every $N\ge2$,
\begin{gather*}
 \max(a_{N-1},L_N)\ \le\ a_N\ \le\ g_N-f_N,\\
 L_N=\big(e_\infty-\lceil e_\infty/p\rceil\big)+\sum_{1\le\ell\le\frac{N-1}2}c_0\,p^{\ell-1}\big(e_\ell-\lceil e_\ell/p\rceil\big),
\end{gather*}
where
\[
 e_\infty=\Big\lfloor\frac{c_\infty\big(B_{N-1}(D_\infty)+d_\infty\big)}{p}\Big\rfloor,\qquad
 e_\ell=\Big\lfloor\frac{(p-1)\big(B_{N-1-2\ell}(D_0)+1\big)}{p}\Big\rfloor .
\]
Let $\Phi=[a]T^t$ be a monomial with $d_0=1$, and put $c=c_0$, $D=D_0$. For
$n\ge2$ let
$\mathcal B_n=\{(B_{n-1}(D),1)\}\cup\{(B_{n-1-2\ell}(D),\,c\,p^{\ell-1}):1\le\ell\le(n-1)/2\}$,
a list of breaks with multiplicities. For $b\ge1$ and $1\le j\le p-1$ put
\begin{gather*}
 \lambda_{p,j}(b)=\sum_{i=j}^{p-1}\Big(\Big\lfloor\frac{ib}{p}\Big\rfloor-\Big\lfloor\frac{ib}{p}-\Big(1-\frac1p\Big)\frac{jb}{p}\Big\rfloor\Big),\\
 \upsilon_p(b)=\sum_{i=1}^{p-1}\Big(\Big\lfloor\frac{ib}{p}\Big\rfloor-(p-i)\Big\lfloor\frac{ib}{p^2}\Big\rfloor\Big).
\end{gather*}
Then for every $1\le j\le p-1$
\[
 \sum_{(b,m)\in\mathcal B_N}m\,\lambda_{p,j}(b)\ \le\ a_N\ \le\ \sum_{n=2}^{N}p^{N-n}\sum_{(b,m)\in\mathcal B_n}m\,\upsilon_p(b).
\]
\end{theorem}

\begin{proof}
Apply Lemma~\ref{inv:lem:4.1} to $C_N\to C_{N-1}$. Every term of the lemma is
nonnegative, so we may keep only the points of $C_{N-1}$ over $\infty$ and
over $0$. Over $\infty$ there is one point, totally ramified in the step,
with $e_P=p$ and $\delta_P=c_\infty(B_{N-1}(D_\infty)+d_\infty)$ by
Theorem~\ref{gen:thm:A}(3). This gives $e_\infty$. Let $Q$ be a place of
$C_{N-1}$ over $0$ with departure $\ell$ and $2\ell\le N-1$. Its completion is
$M_r$ with $r=N-1-2\ell$. By Theorem~\ref{gen:thm:B}(2) the step adjoins
coordinate $N-1=2\ell+r$ and completes to the cyclic step $M_{r+1}/M_r$ with
break $B_r(D_0)$. So $Q$ is totally ramified, with $e_P=p$ and
$\delta_P=(p-1)(B_{N-1-2\ell}(D_0)+1)$. There are $c_0p^{\ell-1}$ such places
by Theorem~\ref{gen:thm:B}(3). This gives the terms $e_\ell$. The remaining
places over $0$ are the formal place and the places with $2\ell\ge N$. The
formal place has the formal place of $C_N$ above it, which is unramified. For
$2\ell\ge N$ the number of places with departure $\ell$ grows by the factor
$p$ from $C_{N-1}$ to $C_N$, and the index stays $d_0$, so each such place
splits into $p$ unramified places. In both cases $e_Q=0$. This proves
$a_N\ge L_N$. The case $E=0$ of the lemma gives $a_N\ge a_{N-1}$.

The operator $\Cart$ decomposes $H^0(C_N,\Omega^1)$ into a part of dimension
$f_N$ on which it is bijective and a part on which it is nilpotent. The kernel
lies in the nilpotent part, so $a_N\le g_N-f_N$.

Now let $\Phi=[a]T^t$ with $d_0=1$. Then $n=t$, so the constants at $\infty$
are those at $0$, and there are no critical places by
Lemma~\ref{inv:lem:0}. Since $d_0=1$, $p-1$ divides $t-1$ and
$\Phibar'(y^p)=ta\,y^{p(t-1)}$ is a $(p-1)$-st power in $k(y)$. So
$\lambda\in k(y)$, and by Step~2 of the proof of Theorem~\ref{crit:thm:5} each
step $C_n\to C_{n-1}$ is an Artin--Schreier cover, Galois with group
$\Z/p\Z$. Since $d_0=d_\infty=1$, the fields $K$ and $F$ coincide at $0$ and at
$\infty$, and the argument of the first paragraph shows that the branch points
of $C_n\to C_{n-1}$ and their lower breaks are listed by $\mathcal B_n$. Every
other point is unramified. For a step of degree $p$ the upper and lower breaks
agree. Booher and Cais proved that for a $\Z/p\Z$-cover $Y\to X$ with lower
breaks $d_Q$ at its branch points, and for every $1\le j\le p-1$,
\[
 \sum_Q\lambda_{p,j}(d_Q)\le a_Y\le p\,a_X+\sum_Q\upsilon_p(d_Q)
\]
\cite[Theorem~1.1]{BooherCais2020}. For $n=N$ the left inequality is the
stated lower bound. Since $C_1=\mathbb P^1$ has $a_1=0$, iterating the right
inequality from $n=2$ to $n=N$ gives the stated upper bound.
\end{proof}

For $d_0>1$ the steps $C_N\to C_{N-1}$ are not Galois, and the only upper
bound proved here is $g_N-f_N$. We now pass to the asymptotics. The genus grows
like $p^{2N}$ for every $\Phi$, while the $p$-rank grows like $p^N$. For
monomials the bounds of Theorem~\ref{inv:thm:3} have explicit limits.

\begin{theorem}\label{inv:thm:4}
\leavevmode
\begin{enumerate}
\item For every $\Phi$, $g_N\ge D_\infty p^{2N}/(2d_\infty(p+1))+O(p^N)$
and $f_N=O(p^N)$. So $f_N/g_N=O(p^{-N})$.
\item Let $\Phi=[a]T^t$ be a monomial with constants $c=c_0$, $d=d_0$,
$D=D_0$. Then
\[
 g_N=\frac{D(p^2+1)}{2d(p^2+p+1)}\,p^{2N-1}+O(p^N),\qquad
 f_N=\frac{p^{N-1}}{d}\big(1+O(p^{-N/2})\big),
\]
and $L_N/g_N\to2(p-1)^2/p^3$. Hence
$\liminf_Na_N/g_N\ge2(p-1)^2/p^3$.
\item If moreover $d=1$, then
\[
 \frac{(p-1)^2(p+1)}{2p^3}\ \le\ \liminf_N\frac{a_N}{g_N}\ \le\ \limsup_N\frac{a_N}{g_N}\ \le\ \frac{2p-1}{3p}.
\]
\end{enumerate}
\end{theorem}

\begin{proof}
(1) In \eqref{crit:eq:RH} the terms $Z_N$ and $\Cr_N(y_i)$ are sums of
different exponents, hence nonnegative. So
$2g_N-2\ge-2p^{N-1}+\delta_\infty(N)$, and \eqref{crit:eq:deltainf} gives the
lower bound for $g_N$. In Theorem~\ref{crit:thm:5}, $n_S(N)\ge s+2$, so
$f_N\le(p^{N-1}-1)(f_K+s_K-1)/\tau=O(p^N)$.

(2) For a monomial $s=0$, $D_\infty=D$, $d_\infty=d$ and $c_0=c$. The
leading coefficient in Theorem~\ref{crit:thm:4}(4) is
\[
\begin{aligned}
 \frac{D}{2d(p+1)}+\frac{cD}{2p(p+1)(p^3-1)}&=\frac{D}{2d(p+1)}\Big(1+\frac{1}{p(p^2+p+1)}\Big)\\
 &=\frac{D(p^2+1)}{2dp(p^2+p+1)},
\end{aligned}
\]
using $cd=p-1$. This gives $g_N$. The formula for $f_N$ in
Remark~\ref{crit:rem:5} gives
\[
 f_N=\frac{c}{p-1}\,p^{M+(N-1-M)}\bigl(1+O(p^{-M})\bigr),
\]
and
$M\ge N/2-1$. Next,
\[
 e_\infty=\frac{cD}{p+1}\,p^{2N-2}+O(1),\qquad
 e_\ell=\frac{(p-1)D}{p+1}\,p^{2N-4\ell-2}+O(1),
\]
and
$e-\lceil e/p\rceil=(1-1/p)e+O(1)$. The number of terms is $O(p^{N/2})$,
and $\sum_{\ell>M}p^{-3\ell}=O(p^{-3N/2})$. Hence
\[
\begin{aligned}
 L_N&=\Big(1-\frac1p\Big)\frac{cD}{p+1}\,p^{2N-2}\Big(1+\frac{p-1}{p(p^3-1)}\Big)+O(p^N)\\
 &=\frac{(p-1)\,c\,D\,(p^2+1)}{p^2+p+1}\,p^{2N-4}+O(p^N),
\end{aligned}
\]
since
\[
 1+\frac{p-1}{p(p^3-1)}=\frac{(p+1)(p^2+1)}{p(p^2+p+1)}.
\] Dividing by
$g_N$ and using $cd=p-1$ gives $L_N/g_N\to2(p-1)^2/p^3$. Theorem~\ref{inv:thm:3}
gives the bound for $a_N$.

(3) Let $d=1$. By Step~2 of the proof of Theorem~\ref{crit:thm:5}, each step
$C_n\to C_{n-1}$ is Galois of degree $p$ with branch data $\mathcal B_n$. The
Riemann--Hurwitz formula for it reads
\[
 2g_n-2=p\,(2g_{n-1}-2)+(p-1)\sum_{(b,m)\in\mathcal B_n}m\,(b+1).
\]
Here $\sum_{(b,m)\in\mathcal B_n}m=1+c\sum_{\ell\le(n-1)/2}p^{\ell-1}=O(p^{n/2})$.
By part~(2), $g_{N-1}/g_N\to p^{-2}$. So the formula at $n=N$ gives
\[
 \sum_{(b,m)\in\mathcal B_N}m\,b=\frac{2g_N}{p-1}\big(1-p^{-1}+o(1)\big)=\frac2p\,g_N\,(1+o(1)).
\]
For the lower bound take $j=(p+1)/2$. Each summand of $\lambda_{p,j}(b)$ is at
least $(1-1/p)\,jb/p-1$, so
\[
 \lambda_{p,j}(b)\ge\frac{(p-1)(p^2-1)}{4p^2}\,b-\frac{p-1}2.
\] Hence
\[
\begin{aligned}
 a_N&\ge\frac{(p-1)(p^2-1)}{4p^2}\cdot\frac2p\,g_N\,(1+o(1))-O(p^{N/2})\\
 &=\frac{(p-1)^2(p+1)}{2p^3}\,g_N\,(1+o(1)).
\end{aligned}
\]
For the upper bound,
\[
 \upsilon_p(b)\le\frac{(p-1)(2p-1)}{6p}\,b+\frac{p(p-1)}2,
\]
because $\sum_{i=1}^{p-1}\big(i/p-(p-i)i/p^2\big)=p^{-2}\sum_{i=1}^{p-1}i^2$.
Multiplying the Riemann--Hurwitz formula for step $n$ by $p^{N-n}$ and summing
over $2\le n\le N$ telescopes to
\[
\begin{aligned}
 (p-1)\sum_{n=2}^{N}p^{N-n}\sum_{(b,m)\in\mathcal B_n}m\,(b+1)
 &=2g_N-2-p^{N-1}(2g_1-2)\\
 &=2g_N-2+2p^{N-1}.
\end{aligned}
\]
Since $\sum_np^{N-n}\sum_{\mathcal B_n}m=O(p^N)$, this gives
$\sum_np^{N-n}\sum_{\mathcal B_n}m\,b=2g_N/(p-1)+O(p^N)$. Hence
\[
 a_N\le\frac{(p-1)(2p-1)}{6p}\cdot\frac{2g_N}{p-1}+O(p^N)=\frac{2p-1}{3p}\,g_N+O(p^N).
\]
Since $g_N$ grows like $p^{2N}$, the two bounds give the stated limits.
\end{proof}

\begin{remark}\label{inv:rem:5.1}
For a monomial the lower breaks $B_{n-1}(D)$ at $\infty$ are the lower breaks
of a basic $\Z_p$-tower with ramification invariant $D$ in the sense of Booher
and Cais \cite[Definition~2.12, Lemma~2.13]{BooherCais2023}. The curves
$C_N$ differ from such a tower in three ways. A basic tower has $p$-rank $0$,
while here $f_N$ grows like $p^{N-1}/d$, because the number of wildly ramified
places over $0$ grows. The genus $g_N$ contains terms of order $p^{N/2}$, coming
from $p^{2N-1-3M}$, $p^M$ and $p^{N-1-M}$, so it is not of the form
$\alpha p^{2N}+\beta p^N+\gamma$ that Kosters and Wan call genus stable
\cite{KostersWan2018}. Booher and Cais conjectured that $a_n/g_n\to(p-1)/(2p)$
for monodromy stable $\Z_p$-towers \cite[Conjecture~3.4]{BooherCais2023},
and Booher, Cais, Kramer-Miller and Upton proved this limit for towers over
$k(x)$ totally ramified over one point with minimal break ratios
\cite{BCKU2024}. For $d=1$ the value $(p-1)/(2p)$ lies in
the interval of Theorem~\ref{inv:thm:4}(3). For $p=3$ this interval is
$[8/27,5/9]$ and the value is $1/3$. The curves $C_N$ are not covered by these
results, and Theorem~\ref{inv:thm:4} does not decide whether $a_N/g_N$
converges.
\end{remark}
\section{Open questions}\label{sec:open}

We list questions that the results of this paper leave open. None of them is used in a proof.

\begin{problem}[The $a$-number]\label{open:prob:anumber}
Let $\Phi=[a]T^t$ be a monomial. Determine the $a$-number $a_N$ of $C_N$ for $N\ge3$. Does $a_N/g_N$ have a limit as $N\to\infty$? For $d=1$ the limit inferior and the limit superior lie in the interval $\big[(p-1)^2(p+1)/(2p^3),\ (2p-1)/(3p)\big]$ (Section~\ref{sec:curves}). This interval contains the value $(p-1)/(2p)$ that Booher and Cais conjectured for $\Zp$-towers \cite{BooherCais2023}. For $d>1$ the step $C_N\to C_{N-1}$ is not Galois. Its Galois closure has group $\Z/p\rtimes\mu_d$, and $a_N$ is the dimension of the kernel of the Cartier operator on the invariant differentials of the closure. Is there an upper bound for $a_N$ better than $g_N-f_N$, for instance from an equivariant form of the bounds of \cite{BooherCais2020}?
\end{problem}

\begin{problem}[Newton slopes]\label{open:prob:newton}
The Newton polygon of $C_N$ has the slopes $0$ and $1$, each with multiplicity $f_N$, and all its other slopes lie strictly between $0$ and $1$. Determine these middle slopes, at least for monomials, and compare them with the slopes of Artin--Schreier--Witt towers \cite{DavisWanXiao2016}.
\end{problem}

\begin{problem}[Closed forms for the upper filtration]\label{open:prob:filtration}
At $y=0$ every upper ramification group is determined by a finite computation:
through weight $p$ by the column formula~\eqref{fil:eq:0.11} and
Corollary~\ref{fil:cor:0.12}, and at every weight by the factorization of
Theorem~\ref{fil:thm:A} at its finitely many candidate jumps
(Remark~\ref{fil:rem:2.5}). Closed forms in terms of a datum are proved in
Theorems~\ref{fil:thm:A.2}, \ref{fil:thm:A.4}, \ref{fil:thm:C.1}
and~\ref{fil:thm:C.2}, and on the first layer in Theorem~\ref{fil:thm:B}. Find
closed forms in the remaining cases, which are the following.
\begin{enumerate}
\item The weight $p-1$ for $\kappa\ge1$ and $p\ge5$, when the least weight
$w\le p-2$ appearing at depth $a_1-1$ satisfies $(p+1)/2\le w\le p-2$. Here
$a_1$ is the least depth $a\ge1$ such that a weight at most $p-2$ appears at
depth $a-1$. This requires $W_0\ge(p+1)/2$ or $W_0=\infty$, and for $p=5$ it
means $w=3$. The jumps in question are $u_{p-1,a_1}$ when~\eqref{fil:eq:0.29}
shows that it is at most $D$, that is, the value $m^{\rm ab}$
of~\eqref{fil:eq:0.31}, and the jumps $u_{p-1,a}$, $a>a_1$, when
$u_{p-1,a_1}\le(1-1/p)D$. The method of Theorem~\ref{fil:thm:A.4}(e) stops
here because the second Witt digits of the element $x_w$ survive in the
abelian reduction exactly when $w\ge(p+1)/2$.
\item The weights $M_0\le W\le p-1$ for $\kappa=0$ and $\Phi$ not a monomial,
where $M_0$ is the first exceptional weight, except the weight $M_0$ when the
image of $\Gamma_K$ is everything. Theorem~\ref{fil:thm:A.4}(b) stops below
$M_0$. When the image is everything, Theorem~\ref{fil:thm:C.2} gives the weight
$M_0$ at depth $0$, and depth scaling~\eqref{fil:eq:0.28} gives it at every
depth, since $(M_0-1+1/p)D>(1-1/p)D$.
\item The weight $2$ for $p=3$ and $\kappa\ge1$ when \textup{(N)} fails, since
Theorem~\ref{fil:thm:A.4}(b) needs \textup{(N)} and
Theorem~\ref{fil:thm:A.4}(d), (e) need $p\ge5$.
\item The weights $W\ge p$, beyond the first layer of Theorem~\ref{fil:thm:B}.
\end{enumerate}
In each of these cases the jumps are determined by the finite computation
above, through weight $p$ by~\eqref{fil:eq:0.11} and
Corollary~\ref{fil:cor:0.12}. At a critical place the upper groups beyond
Theorems~\ref{fil:thm:A.2}, \ref{fil:thm:B} and~\ref{fil:thm:C.2} are determined
by the generators of Theorem~\ref{crit:lem:1.3}, and closed forms there are part
of Problem~\ref{open:prob:critical}.
\end{problem}

\begin{problem}[Critical places with a trivial unit-root character]\label{open:prob:critical}
At a critical place $y_0$ with $X(y_0)=0$ and Weierstrass polynomial $T^\mu$ the invariant $j(y_0)$ is infinite (Theorem~\ref{crit:thm:1.3}). Is there a polynomial $\Phi$, satisfying the hypotheses at $0$ and $\infty$, with a critical place $y_0$ such that $X(y_0)\neq0$ and $j(y_0)=\infty$? Theorem~\ref{crit:thm:1.2} gives an exact criterion for $j(y_0)=\infty$. More generally, find closed forms for the breaks at critical places outside the range $X(y_0)\neq0$, $\mu\le p-2$, in terms of a short list of invariants of the place.
\end{problem}

\begin{problem}[The excluded cases]\label{open:prob:excluded}
Theorem~\ref{gen:thm:D} shows that each hypothesis of Theorems~\ref{gen:thm:A} and~\ref{gen:thm:B} is necessary, and it determines the first breaks in each excluded case: the breaks $B_i(E)-d(n-m)$ at infinity for $i\le p-1$ when $p\mid n$, and the first two wild breaks above $y=0$ when $0\in S$ or $p\mid t$. Determine all breaks in these cases, in particular the breaks $b_i$, $i\ge p$, at infinity when $p\mid n$ (Remark~\ref{gen:rem:5.0}), and describe the Galois groups. The same question can be asked for $p=2$.
\end{problem}
\appendix
\section{Proof of the universal formula}\label{sec:coefficients}

This appendix proves Theorem~\ref{crit:lem:1.3}. The difficulty is that the
readout \eqref{crit:eq:1.6} evaluates iterated additive primitives, and these
cannot be specialized one at a time. Section~\ref{app:sec:ring} builds a ring
of such primitives on which the evaluations $E_\xi$ are simultaneous ring
maps. Section~\ref{app:sec:hahn} embeds the Witt vectors of the relevant fields
in Witt vectors of Hahn series and shows that the tree sums are well defined.
Section~\ref{app:sec:comparison} identifies the perturbed and the unperturbed
fields with one normal field and compares valuations, which shows that the
exponents $r$ are upper numbers. Throughout, $k=\Fpbar$ and the notation is
that of Section~\ref{crit:sec:universal}.

\subsection{The coefficient ring and its evaluations}\label{app:sec:ring}

Write $x=x_*$. Let $R=k[[x^{\Z[1/p]_{\ge0}}]]$ be the ring of series
$\sum_qc_qx^q$, $q\in\Z[1/p]_{\ge0}$, with well-ordered support. It is a perfect
domain in which summable families have sums, and the constant term
$E_0:R\to k$ is a ring map. Put $A_0=k[x^{\Z[1/p]_{\ge0}}]$ and
$\mathfrak n=\ker(E_0|_{A_0})$. For $y\in R$ with $E_0y=0$ put
$\wpAS_0(y)=\sum_{n\ge0}y^{p^n}$, which is summable because the support of $y$
has a positive least element. It is a root of $X-X^p=y$ with $E_0X=0$, and the
only one, since the roots in the domain $R$ differ by elements of $\Fp$.

A \emph{general letter} is $\beta x^q$ with $\beta\in k^\times$ and
$q\in\Z[1/p]_{>0}$. An \emph{ordinary letter} is $bx^a$ with $b\in\mathcal B$ and
$a\ge1$ an integer prime to $p$. Fix a total order on the ordinary letters. For
a word $w=A_1\cdots A_h$ in general letters put
\[
 \bar P(w)=\sum_{0\le n_1<\dots<n_h}A_1^{p^{n_1}}\cdots A_h^{p^{n_h}}\in R,\qquad \bar P(\varnothing)=1 .
\]
The family is summable, since a bound on the exponent bounds $n_h$ and hence
every $n_i$. The element $\bar P(w)$ is the reduction modulo $p$ of the
Witt-level sum
$P(w)=\sum_{n_1<\dots<n_h}\sigma^{n_1}([\beta_1]Y^{q_1})\cdots\sigma^{n_h}([\beta_h]Y^{q_h})\in W(R)$,
with $Y=[x]$. Let $\mathcal P=\sum_wA_0\bar P(w)$, with $w$ running over the
ordinary words, including $\varnothing$.

\begin{proposition}\label{crit:prop:W}
\leavevmode
\begin{enumerate}
\item $\mathcal P$ is a perfect subring of $R$, and it contains $\bar P(w)$ for
every word $w$ in general letters.
\item The ordinary words are linearly independent over
$\operatorname{Frac}(A_0)=k(x)^{\rm perf}$. Hence $\mathcal P$ is free over $A_0$
on the ordinary words, and $\mathcal Q=\mathcal P/\mathfrak n\mathcal P$ has the
classes of the ordinary words as a $k$-basis.
\item If $f\in\mathcal P$ and $E_0f=0$, then $\wpAS_0(f)\in\mathcal P$. Hence for
$A\in W(\mathcal P)$ with $W(E_0)A=0$ there is exactly one $X\in W(\mathcal P)$
with $W(E_0)X=0$ and $X-\sigma X=A$. We write $X=\wpAS_0(A)$.
\item Let $\mathfrak L$ be the set of concatenation powers $l^{p^j}$ with $l$ an
ordinary Lyndon word and $j\ge0$. For every map $\varepsilon:\mathfrak L\to\Fp$
there is exactly one $k$-algebra map $E_\varepsilon:\mathcal P\to k$ killing
$\mathfrak n$ with $E_\varepsilon\bar P(g)=\varepsilon(g)$ for all $g\in\mathfrak L$.
Every $k$-algebra map $\mathcal P\to k$ killing $\mathfrak n$ is of this form,
and $E_0|_{\mathcal P}=E_\varepsilon$ for $\varepsilon=0$.
\end{enumerate}
\end{proposition}

For a linear functional $\xi:k\to\Fp$, $E_\xi$ is $E_\varepsilon$ with
$\varepsilon(bx)=\xi(b)$ on the one-letter words $bx$, $b\in\mathcal B$, and
$\varepsilon=0$ on the rest of $\mathfrak L$. By (W3) below,
$E_\xi\bar P(\beta x)=\xi(\beta)$ for every $\beta\in k$, and
$E_\xi\bar P(\beta x^a)=0$ for $a\ge2$ prime to $p$. Since $\mathcal P$ and $k$
are perfect, $W(E_\xi):W(\mathcal P)\to W(k)$ is a ring map commuting with
$\sigma$. This is the evaluation in \eqref{crit:eq:1.6}. By (3),
$P([b]Y)=\wpAS_0([b]Y)\in W(\mathcal P)$, and its value is $\equiv\xi(b)\bmod p$.

\begin{proof}
For general letters $A,B$, words $v=Bv''$ and $w$, and $\varepsilon=\pm1$, the
following hold directly from the definition.
\begin{itemize}
\item[(W1)] $\bar P(Av)=\wpAS_0\big(A\bar P(v)^p\big)$, because
$\sum_{n_1<n_2<\cdots}B^{p^{n_2}}\cdots=\bar P(v)^{p^{n_1+1}}$.
\item[(W2)] $\bar P(v)\bar P(w)=\sum_u\bar P(u)$, summed with multiplicity over the
quasi-shuffles $u$ of $v$ and $w$. These are the interleavings in which some
letters of $v$ are merged with letters of $w$ into their product, obtained by
splitting the pairs of index tuples according to their coincidences. The terms
without merges are the shuffles $v\shuffle_\varsigma w$, with $\varsigma$
running over the $(|v|,|w|)$-shuffles.
\item[(W3)] $\bar P$ is additive in each letter among letters of equal exponent,
since $(A+A')^{p^n}=A^{p^n}+A'^{p^n}$.
\item[(W4)] $\bar P(A^pv)=\bar P(Av)+\bar P((AB)v'')-A\bar P(v)^p-AB\,\bar P(v'')^p$,
where the terms containing $B$ are omitted if $v=\varnothing$. To prove it put
$m_1=n_1+1$ and split the sum into $m_1<n_2$ and $m_1=n_2$. Replacing $A$ by
$A^{1/p}$ expresses $\bar P(A^{1/p}v)$ in the same way.
\item[(W5)] $\bar P(v)^{p^\varepsilon}=\bar P(v^{(p^\varepsilon)})$, where every letter
is raised to the power $p^\varepsilon$.
\end{itemize}
For a word $v$ in general letters let $v_{\rm ord}$ be the $\Fp$-combination of
ordinary words obtained by replacing each letter $\beta x^{ap^s}$, $p\nmid a$,
$s\in\Z$, by $\beta^{p^{-s}}x^a$ and expanding $\beta^{p^{-s}}$ along $\mathcal B$
by (W3). Let $\mathcal P'_{<h}=\sum_{|u|<h}(\Fp+\mathfrak n)\bar P(u)$ with $u$
ordinary.

\emph{Claim $C(h)$: for every word $v$ of length $h$ in general letters,
$\bar P(v)-\bar P(v_{\rm ord})\in\mathcal P'_{<h}$.} $C(0)$ is trivial. Let
$v=Av'$ with $|v'|=h-1$. By $C(h-1)$,
$\bar P(v')=\bar P(v'_{\rm ord})+\sum_jc_j\bar P(u_j)$ with $c_j\in\Fp+\mathfrak n$
and $|u_j|<h-1$. By (W1), (W5) and the additivity of $\wpAS_0$,
$\bar P(v)=\bar P(Av'_{\rm ord})+\sum_j\sum_\mu\bar P(\mu u_j)$, where $\mu$ runs
over the monomials of $Ac_j^p$. Each $\mu$ is a general letter, since $A$ has
positive exponent. The words $\mu u_j$ have length less than $h$, so by $C(h-1)$
the double sum lies in $\mathcal P'_{<h}$. For $\bar P(Au)$ with $u$ ordinary of
length $h-1$ and $A=\beta x^{ap^s}$, apply (W4) $|s|$ times. This replaces $A$ by
$\beta^{p^{-s}}x^a$ at the cost of terms $\bar P(A'B\cdots)$, general words of
length $h-1$, and terms $\mathfrak n\cdot\bar P(\text{general word of length}\le h-1)$.
Both lie in $\mathcal P'_{<h}$ by $C(h-1)$. Finally expand $\beta^{p^{-s}}$ by
(W3).

(1) By (W2) and the claim, $\mathcal P$ is closed under products. By (W5) and
the claim, it is closed under $y\mapsto y^{p^{\pm1}}$.

(2) For ordinary $w=Bu$, (W1) gives $\bar P(w)^p=\bar P(w)-B\bar P(u)^p$. By
induction, $\bar P(w)^p$ is $\bar P(w)$ minus $B\bar P(u)$ plus an
$A_0$-combination of ordinary words of length less than $|u|$. Suppose
$\sum_wc_w\bar P(w)=0$ is a nontrivial relation over $L'=k(x)^{\rm perf}$. Take
it with least maximal length $h$, then with fewest words of length $h$, and
normalize $c_{w_0}=1$ with $|w_0|=h\ge1$. Raise to the $p$-th power, subtract,
and expand in ordinary words. The resulting formal combination is a relation
with no $w_0$-term and no other new words of length $h$. By minimality it is
the zero combination. Its coefficients of length $h$ are $c_w^p-c_w$, so
$c_w\in\Fp$ for $|w|=h$. Its coefficient at an ordinary $u$ of length $h-1$ is
$c_u^p-c_u-\sum_Bc_{Bu}^pB$, with $B$ over the ordinary letters, and
$c_{Bu}^p=c_{Bu}$. Hence
$\sum_Bc_{Bu}B=\sum_a\big(\sum_bc_{(bx^a)u}b\big)x^a\in\wpAS(L')$, where
$\wpAS(c)=c^p-c$.

A polynomial $f=\sum_{p\nmid a}\beta_ax^a$, $a\ge1$, lies in $\wpAS(L')$ only if
$f=0$. Indeed let $c^p-c=f$ with $c\in k(t')$, $t'=x^{1/p^n}$. A pole of $c$ at a
finite point would give a pole of $c^p-c$, so $c\in k[t']$. If $c$ is not
constant, let $i_0$ be its degree and $\nu$ the least $p$-adic valuation of a
positive degree occurring in $c$. The term of degree $pi_0$ of $c^p$ survives,
so $pi_0=ap^n$ with $p\nmid a$, and $v_p(i_0)=n-1$. A term of $-c$ whose degree
$i_1$ has $v_p(i_1)=\nu$ cannot cancel against $c^p$, so $i_1=a'p^n$ and
$\nu=n>v_p(i_0)$, which contradicts the minimality of $\nu$. So $c$ is constant,
and $f=c^p-c$ is constant, hence $0$.

Thus $\sum_bc_{(bx^a)u}b=0$ for every $a$. As $\mathcal B$ is a basis and
$c\in\Fp$, all $c_{Bu}=0$. For $u$ the suffix of length $h-1$ of $w_0$ this
contradicts $c_{w_0}=1$. Freeness over $A_0$ and the basis of $\mathcal Q$
follow.

(3) Write $f=\sum\mu\bar P(w)$ with monomials $\mu=\beta x^q\in A_0$ and $w$
ordinary. The condition $E_0f=0$ excludes the term $\beta\bar P(\varnothing)$
with $q=0$. If $q>0$, then by (W1)
$\wpAS_0(\mu\bar P(w))=\bar P(\mu w^{(1/p)})\in\mathcal P$ by (1). If $q=0$ and
$w=Av$, choose $j\in k$ with $j-j^p=\beta$. Then
$X=j\bar P(w)-\bar P((j^pA)v)$ satisfies $X-X^p=\beta\bar P(w)$ by (W1), and
$E_0X=0$, so $X=\wpAS_0(\beta\bar P(w))\in\mathcal P$. Now $\wpAS_0$ is
additive. At the Witt level, the $n$-th coordinate of $X-\sigma X$ is
$X_n-X_n^p+\delta_n(X_{<n})$, with $\delta_n$ an integral polynomial without
constant term coming from Witt subtraction. So $X-\sigma X=A$ is solved
coordinatewise, uniquely, by
$X_n=\wpAS_0(A_n-\delta_n(X_{<n}))\in\ker E_0\cap\mathcal P$.

(4) By the claim and (W2), modulo $\mathfrak n\mathcal P$ the product of
ordinary words $v$ and $w$ is $\sum_\varsigma\bar P(v\shuffle_\varsigma w)$
plus an $\Fp$-combination of ordinary words of length less than $|v|+|w|$. So
the $\Fp$-span $\mathcal Q_{\Fp}$ of the words in $\mathcal Q$ is a subring,
$\mathcal Q=k\otimes\mathcal Q_{\Fp}$ by (2), and the associated graded ring of
the length filtration is the shuffle algebra $\Sh_{\Fp}$ on the ordinary
letters. By (W1), $\bar P(w)^p\equiv\bar P(w)\bmod\mathfrak n\mathcal P$, so
$y^p=y$ for every $y\in\mathcal Q_{\Fp}$.

\begin{lemma}\label{crit:lem:Sh}
The shuffle monomials $\prod_{g\in\mathfrak L}g^{\shuffle m_g}$ with $0\le m_g<p$,
finitely many $m_g\ne0$, form an $\Fp$-basis of $\Sh_{\Fp}$.
\end{lemma}

\begin{proof}
Work in a fixed multidegree, which is finite dimensional with the words as a
basis, and use the lexicographic order, which is the dictionary order on words
of equal length. By
\cite[Theorem~6.2.2(a),(b)]{GrinbergReiner}, the largest word in the
multiset of shuffles of two words is the decreasing concatenation of all their
Chen--Fox--Lyndon factors, and its multiplicity is
$\prod_l\binom{m_l(u)+m_l(v)}{m_l(u)}$, where $m_l(\cdot)$ counts the factors
equal to $l$. For a fixed shuffle $\varsigma$, $u'<u$ of equal length implies
$u'\shuffle_\varsigma v<u\shuffle_\varsigma v$, since the first difference sits at
the image of the first index where $u'$ and $u$ differ. By induction on the
number of factors, the largest word of a shuffle of $g_1,\dots,g_N$ is the
decreasing concatenation of all their Chen--Fox--Lyndon factors, with
multiplicity $\prod_l\big(\sum_im_l(g_i)\big)!/\prod_im_l(g_i)!$. The
factorization of $l^{p^j}$ is $p^j$ copies of $l$. So the monomial with
exponents $m$ has top word $w_m=\prod_ll^{n_l}$, written in decreasing order,
with $n_l=\sum_jm_{l^{p^j}}p^j$, and coefficient
$\prod_ln_l!/\prod_j(p^j!)^{m_{l^{p^j}}}$. This coefficient is prime to $p$ by
Legendre's formula, since the $m_{l^{p^j}}$ are the base-$p$ digits of $n_l$. By
uniqueness of Chen--Fox--Lyndon factorizations and of base-$p$ digits,
$m\mapsto w_m$ is a bijection onto the words of each multidegree. So the
monomials are unitriangular, up to units, against the words.
\end{proof}

Lift to $\mathcal Q_{\Fp}$. The symbol of $\prod_g\bar P(g)^{m_g}$ in the
associated graded ring is the shuffle monomial of Lemma~\ref{crit:lem:Sh},
which is nonzero. Hence these restricted monomials are linearly independent,
by looking at the top filtration degree in a relation. They also span, by
induction on the filtration degree, subtracting a combination with the same
symbol. Since $\bar P(g)^p=\bar P(g)$ in $\mathcal Q_{\Fp}$, the map
$\Fp[E_g:g\in\mathfrak L]/(E_g^p-E_g)\to\mathcal Q_{\Fp}$ sends a basis onto a
basis, so it is an isomorphism. This gives existence and uniqueness of
$E_\varepsilon$. A $k$-algebra map $\mathcal P\to k$ killing $\mathfrak n$
factors through $\mathcal Q=k\otimes\mathcal Q_{\Fp}$, and its values on the
$\bar P(g)$ are roots of $e^p=e$, so they lie in $\Fp$. Finally $E_0$ kills
$\mathfrak n$ and every $\bar P(w)$ with $w\ne\varnothing$.
\end{proof}

\subsection{Hahn--Witt rings and the tree sums}\label{app:sec:hahn}

\begin{lemma}\label{crit:lem:H}
For a perfect domain $A'\supseteq k$ let $\Hahn_{A'}$ be the ring of series
$\sum_{\gamma\in\Q}c_\gamma u^\gamma$, $c_\gamma\in A'$, with well-ordered support.
Let $H_M(A')$ be the set of $\sum_\gamma a_\gamma U^\gamma$, $a_\gamma\in W_M(A')$,
with well-ordered support, and $\hat H(A')=\varprojlim_MH_M(A')$. Put
$\sigma(\sum a_\gamma U^\gamma)=\sum\sigma(a_\gamma)U^{p\gamma}$.
\begin{enumerate}
\item $H_M(A')$ is a ring and $\sigma$ is a ring endomorphism. A ring map
$E:A'\to B'$ of perfect domains induces a coefficientwise ring map
$H_M(A')\to H_M(B')$ commuting with $\sigma$. $\Hahn_{A'}$ is a domain with the
valuation $v$ given by the least exponent, and $v(E(f))\ge v(f)$.
\item $\hat H(A')\cong W(\Hahn_{A'})$ and $H_M(A')\cong W_M(\Hahn_{A'})$,
uniquely, compatibly with $\sigma$ and with the maps in (1). So the Witt
coordinates of elements of $H_M(A')$ lie in $\Hahn_{A'}$, and $E$ acts on them
coefficientwise.
\item Let $K=k((u))$. Then $W_M(K)\subset H_M(k)$ consists of series with
exponents in $p^{1-M}\Z$, bounded below by $\min_iv(a_i)/p^i$ for the Witt
coordinates $(a_i)$.
\item Let $r\in\Q_{>0}$ and $\varphi:K^{\rm perf}\to\Hahn_{A_0}$,
$u\mapsto u'=u(1+x_*u^r)$. Then $W_M(\varphi)$ is
$\sum_ea_eU^e\mapsto\sum_ea_e[u']^e$, with $[u']^e$ given by \eqref{crit:eq:1.4}.
Moreover $E\circ\varphi=\mathrm{id}$ on $K^{\rm perf}$ and
$W(E)\circ W(\varphi)=\mathrm{id}$ for every $k$-algebra map $E:\mathcal P\to k$
killing $\mathfrak n$, applied coefficientwise.
\item The operator $\mathcal R$ of \eqref{crit:eq:1.5} is well defined on
$H_M(\mathcal P)$ and on $H_M(k)$. It is $\Zp$-linear,
$(1-\sigma)\mathcal R=\mathrm{id}$, and $W(E_0)\circ\mathcal R=\mathcal R\circ W(E_0)$.
\item Let $\mathfrak D\in H_M(\mathcal P)[z]$ be $\mathsf D$ or
$\mathsf D_r=W(\varphi)(\mathsf D)$. Modulo $z^{s+1}$, the equation
$H=z+\mathcal R(\mathfrak D(\sigma H))$ has exactly one solution
$H\in zH_M(\mathcal P)[z]$. It is the sum of the values of the finitely many
trees with at most $s-1$ vertices of arity at least $2$ and at most $M-1$ unary
vertices. These solutions are $\mathcal T_*$, resp.\ $\mathcal T_r$, and they are
compatible in $s$ and $M$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Neumann's lemma \cite{Neumann1949}, a sum of two well-ordered
subsets of $\Q$ is well ordered, and each element has finitely many
representations. Multiplication by $p$ preserves well-ordering. Leading
coefficients multiply because $A'$ is a domain.

(2) $W_M(A')$ is flat over $\Z/p^M$, since $W(A')$ is $p$-torsion free for $A'$
perfect. Hence $\hat H(A')$ is $p$-torsion free and $p$-adically complete,
$\hat H(A')/p=\Hahn_{A'}$ is perfect, and $\hat H(A')/p^M=H_M(A')$. A strict
$p$-ring with perfect residue ring $\mathcal A'$ is $W(\mathcal A')$, and maps of
residue rings lift uniquely \cite[Ch.~II, \S5]{Serre1979}. The
coefficientwise maps of (1) and $\sigma$ lift $E$ and Frobenius, so they agree
with $W(E)$ and the Witt Frobenius.

(3) In $W(K^{\rm perf})$, $a=\sum_{i<M}p^i[a_i^{1/p^i}]$. Modulo $p^{M-i}$,
$[c]=\hat c^{\,p^{M-i-1}}$ for any lift $\hat c$ of $c^{1/p^{M-i-1}}$, because
$y\equiv y'\bmod p$ implies $y^{p^n}\equiv y'^{p^n}\bmod p^{n+1}$. For
$c=a_i^{1/p^i}=\sum_m\gamma_mu^{m/p^i}$ take
$\hat c=\sum_m[\gamma_m^{1/p^{M-i-1}}]U^{m/p^{M-1}}$. The exponents and the
lower bound follow.

(4) Let $\psi$ be the displayed map on $\mathfrak L_M=\bigcup_jW_M(k)((U^{1/p^j}))$,
which contains $W_M(K^{\rm perf})$ by (3). For $e\in p^{-j}\Z$,
$[u']^e=U^e[1+x_*u^r]^e$, and $[1+x_*u^r]^e=(1+Y^{1/p^l}U^{r/p^l})^{ep^l}$ for
$l=M-1+j$, by the lift formula of (3). This is \eqref{crit:eq:1.4}, with
$b\in p^{-l}\Z_{\ge0}$. The exponents $e+rb$ of $\psi(f)$ lie in a discrete set
bounded below, so $\psi$ is defined, and it is a ring map: it is
multiplicative on monomials, additive, and compatible with products of
summable families. On a Teichm\"uller element $[c]$, $c\in K^{\rm perf}$, take
$\hat c$ as in (3) with $l=M-1$. Then $\psi(\hat c)$ lifts
$\varphi(c)^{1/p^{M-1}}$, so $\psi([c])=\psi(\hat c)^{p^{M-1}}=[\varphi(c)]$. As
$\psi$ and $W_M(\varphi)$ are additive and every element of $W_M(K^{\rm perf})$
is $\sum_{i<M}p^i[c_i]$, they agree. Finally $E$ kills $x_*^b$ and $Y^b$ for
$b>0$, so $E\varphi(c)=c$, coefficientwise on the summable expansion of
$c(u')$, and $W(E)\psi(f)=f$.

(5) Let $F'=\sum_\gamma F'_\gamma U^\gamma$ with support $S'$. The positive part
of $\mathcal RF'$ has support in $\bigcup_{l\ge0}p^l(S'\cap(0,\infty))$. Below
any bound only the $l$ with $p^l\min(S'\cap(0,\infty))$ at most that bound
occur, so this is a finite union of well-ordered sets, with finitely many
contributions per exponent. The negative part has support in
$\bigcup_{l\ge1}p^{-l}(S'\cap(-\infty,0))\subseteq[-B',0)$. A strictly decreasing
sequence there would have infinitely many terms in distinct pieces $p^{-l}S'$
with $l\to\infty$, hence tending to $0$, which is impossible. An exponent
$\gamma<0$ receives contributions only from the $l$ with $\gamma p^l\ge-B'$. At
exponent $0$, Proposition~\ref{crit:prop:W}(3) gives $\wpAS_0$. Telescoping
gives $(1-\sigma)\mathcal R=\mathrm{id}$ at $a\ne0$, and at $a=0$ it holds by the
definitions of $J$ and $\wpAS_0$. Also $W(E_0)$ commutes with the shifts and
with $\sigma$, fixes $J(A(0))$, and kills $\wpAS_0(\cdot)$.

(6) Give $p^az^i$ the weight $a+i$. Since $\mathfrak D_1=p\cdot W(\varphi)(x)\in
pH_M$, and since for $i\ge2$ the difference $(\sigma H)^i-(\sigma H')^i$ is
$\sigma(H-H')$ times products of $i-1$ elements of $zH_M[z]$, the map
$H\mapsto z+\mathcal R(\mathfrak D(\sigma H))$ raises the weight of differences by
one. Weight at least $s+1+M$ vanishes modulo $(z^{s+1},p^M)$. So iteration from
$H=z$ stabilizes at the unique fixed point, and unrolling the iteration gives
the tree sum. Each tree is a finite composite of products, $\sigma$ and
$\mathcal R$, so its value lies in $H_M(\mathcal P)$ by (1) and (5).
\end{proof}

\emph{The chart.} By Lemma~\ref{crit:lem:H}(6) and the readout,
$\mathcal T_r=z+\mathcal R\big(\mathsf D_r(\sigma\mathcal T_r)\big)$, hence
$\mathcal T_r=\sigma\mathcal T_r+\mathsf D_r(\sigma\mathcal T_r)$, and the same holds
without $r$. The linear coefficients are $\equiv1\bmod p$. By
Lemma~\ref{crit:lem:H}(5), $W(E_0)\mathcal T_r$ solves the unperturbed fixed point
equation, so $W(E_0)\mathcal T_r=\mathcal T_*$. Since $\sigma[\lambda]=[\lambda]^p$,
$C_*=[\lambda]\mathcal T_*$ satisfies
\begin{equation}\label{app:eq:1.8}
 C_*=(\sigma P_*)\circ\sigma C_* ,
\end{equation}
and $C'=[\varphi(\lambda)]\mathcal T_r$ satisfies $C'=(\sigma P_*)^\varphi\circ\sigma C'$,
the equation with $W(\varphi)$ applied to the coefficients
(Lemma~\ref{crit:lem:H}(4)). Let $E$ be $E_0$ or $E_\xi$. Since $W(E)$ is a ring
map commuting with $\sigma$, and $W(E)\mathsf D_r=\mathsf D$ by
Lemma~\ref{crit:lem:H}(4), $W(E)\mathcal T_r$ is a solution of
$H=\sigma H+\mathsf D(\sigma H)$ with unit linear coefficient.

\emph{Transitions.} Let $\Omega_1$ be a domain and
$H_1,H_2\in zW_M(\Omega_1)[z]/(z^{s+1})$ solutions of the same equation
$H=\sigma H+\mathfrak D(\sigma H)$, or of \eqref{app:eq:1.8}, with $H_1$ having a
unit linear coefficient. Put $h=H_1^{\langle-1\rangle}\circ H_2$. Then
$H_1\circ h=H_1\circ\sigma h$, hence $h=\sigma h$, so the coefficients of $h$ lie
in $W_M(\Omega_1)^{\sigma=1}=W_M(\Fp)=\Z/p^M$, because the fixed points of the
coordinatewise Frobenius in a domain are in $\Fp$. In particular
$W(E_\xi)\mathcal T_r=\mathcal T_*\circ S_{r,\xi}$ with $S_{r,\xi}\in\Zp[[z]]$,
$S_{r,\xi}(0)=0$ and $S'_{r,\xi}(0)\in\Zp^\times$. The series inside the
extraction \eqref{crit:eq:1.6} is constant in $U$, and \eqref{crit:eq:1.6} is
this $S_{r,\xi}$.

\emph{Fields and Galois action.} By a theorem of Kaplansky
\cite{Kaplansky1942}, $\Hahn_k$ is algebraically closed, since $k$ is
algebraically closed and $\Q$ is divisible. Fix $\bar K\subset\Hahn_k$. Write
$C_i$ for the coefficient of $z^i$ in $C_*$. The coefficient of $z^i$ in
\eqref{app:eq:1.8} reads $C_i=c_1\sigma C_i+(\text{terms in }\sigma C_{j'},\ j'<i)$
with $c_1=[\tau_0^p](1+px)$. In coordinate $a$ the only term in the unknown
$C_{i,a}$ on the right is $\tau_0^{p^{a+1}}C_{i,a}^p$, and
$\tau_0^{p^{a+1}}=(\lambda^{-p^a})^{p-1}$. So $c'=C_{i,a}/\lambda^{p^a}$ satisfies an
Artin--Schreier equation $c'-c'^p=(\text{earlier digits})$. Let
$L_{s,M}=K(C_{i,a}:1\le i\le s,\ a<M)\subset K^{\rm sep}$. Any
$\gamma\in\Gal(K^{\rm sep}/K)$ maps $C_*\bmod(z^{s+1},V^M)$ to a solution of the
same truncated system, hence, by the transitions, to $C_*\circ h_\gamma$ with
$h_\gamma\in(\Z/p^M)[z]$. So $L_{s,M}/K$ is a finite Galois $p$-extension,
$h_{\gamma\delta}=h_\gamma\circ h_\delta$, and $\gamma\mapsto h_\gamma$ is injective
on $G=G_{s,M}=\Gal(L_{s,M}/K)$: if $C_*\circ h\equiv C_*$, then $h\equiv z$ degree
by degree, because $C_1$ is a unit in $W(\Hahn_k)$. For $z\in p\Zp$,
$g_*+C_*(z)$ solves the Witt equation, since \eqref{app:eq:1.8} is evaluated at a
$\sigma$-fixed $z$. Modulo $V^N=p^N$ the values at $z\not\equiv z'\bmod p^N$ differ,
since $C_*(z)-C_*(z')=(z-z')\cdot\text{unit}$. Counting the $p^{N-1}$ solutions of
length $N$ shows that these are exactly the branches. So $C_*$ is a chart in the
sense of Proposition~\ref{grp:prop:2}, up to a constant transition, and $I$ is
the closure of $\{h_\gamma\}$, together with the tame and residue lifts below,
acting on it.

\subsection{Comparison and the proof}\label{app:sec:comparison}

\begin{lemma}[Comparison]\label{crit:lem:C}
Fix $s,M$, $r>0$ and $\xi$. Let $g_{r,\xi}\in G$ be the element with
$h_{g_{r,\xi}}\equiv S_{r,\xi}\bmod(z^{s+1},p^M)$. Then $g_{r,\xi}$ exists and lies
in $G^r$, upper numbering in $K$-units. For fixed $r$, the images of the
$g_{r,\xi}$, $\xi\in\mathcal B^\vee$, span $G^r/G^{r+}$ over $\Fp$.
\end{lemma}

\begin{proof}
\emph{One normal field.} Let $\Omega'$ be an algebraic closure of
$\operatorname{Frac}(\Hahn_{\mathcal P})$. Extend $\varphi|_K$ to an embedding
$\bar\varphi:K^{\rm sep}\to\Omega'$. Then $W(\bar\varphi)(C_*)$ and $C'$ are
solutions in $W_M(\Omega')$ of the truncated equation
$C=(\sigma P_*)^\varphi\circ\sigma C$, both with unit linear coefficient. By the
transitions, $C'=W(\bar\varphi)(C_*)\circ h$ with $h\in(\Z/p^M)[z]$. The Witt
coordinates of $C\circ h$ are integral polynomials in those of $C$ and the
digits of the coefficients of $h$, and $h$ is invertible. So the field
$\varphi(K)(\text{digits of }C')$ equals $\bar\varphi(L_{s,M})$. The digits of
$C'$ lie in $\Hahn_{\mathcal P}$ by Lemma~\ref{crit:lem:H}(2), and so does
$\varphi(K)$. A ring generated over a field by algebraic elements inside a
domain is a field, so $\bar\varphi(L_{s,M})\subset\Hahn_{\mathcal P}$. Put
$\theta_L=\bar\varphi|_{L_{s,M}}$. For $E\in\{E_0,E_\xi\}$, the map
$E\circ\theta_L:L_{s,M}\to\Hahn_k$ is a ring map from a field, so it is
injective, and $E\theta_L|_K=E\varphi|_K=\mathrm{id}$ by
Lemma~\ref{crit:lem:H}(4). Since $L_{s,M}/K$ is normal, every $K$-embedding of
$L_{s,M}$ into the field $\Hahn_k$ has image $L_{s,M}$. Thus
$E\circ\theta_L=\iota_L\circ a_E$ with $a_E\in G$, where $\iota_L$ is the
inclusion. Replacing $\theta_L$ by $\theta_L\circ a_{E_0}^{-1}$, we get
$E_0\theta_L=\iota_L$.

\emph{Digits match.} $\theta_L(C_*)$ and $C'$ both solve the perturbed system in
$W_M(\Hahn_{\mathcal P})$, so $\theta_L(C_*)=C'\circ h$ with
$h\in(\Z/p^M)[z]$. Applying $W(E_0)$ gives $C_*=C_*\circ h$, so $h=z$ and
$\theta_L(C_*)=C'$. Applying $W(E_\xi)$ gives
$a_{E_\xi}(C_*)=C_*\circ h_{a_{E_\xi}}$ on the left and
$[\lambda]W(E_\xi)\mathcal T_r=C_*\circ S_{r,\xi}$ on the right. So
$g_{r,\xi}:=a_{E_\xi}$ has $h_{g_{r,\xi}}=S_{r,\xi}$.

\emph{Valuations.} Let $e=|G|$, let $s_0$ be a uniformizer of $L_{s,M}$, and
let $m(S)=\sum_{i\le e}\alpha_iS^i=\prod_{g\in G}(S-gs_0)\in K[S]$ be its
Eisenstein polynomial. Put $s'=\theta_L(s_0)$. The valuation $v$ of
$\Hahn_{\mathcal P}$ restricts on the field $\theta_L(L_{s,M})$ to a rank-one
valuation that agrees with $v_K$ on $\varphi(K)$, since $v(\varphi(a))=v(a)$. As
$K$ is complete, $v\circ\theta_L=v_L$, so $v(s')=1/e$. Now $m^\varphi(s')=0$, and
$v(\alpha-\varphi(\alpha))\ge v(\alpha)+r$ for $\alpha\in K$. Writing
$\alpha_0=uc_0(u)$ with $c_0(0)=c\in k^\times$, we have
$\alpha_0-\varphi(\alpha_0)=-cx_*u^{1+r}+(\text{higher})$, so
\[
 \prod_{g\in G}(s'-gs_0)=m(s')=\sum_{i<e}(\alpha_i-\varphi(\alpha_i))s'^i=-c\,x_*u^{1+r}+(\text{terms of valuation}>1+r).
\]
Let $b=\max_gv(s'-gs_0)$. We have $v(E_0(s'-gs_0))\ge v(s'-gs_0)$ and
$E_0(s'-gs_0)=s_0-gs_0$. So a maximizing $g$ gives $v(s_0-gs_0)\ge b$, hence
$v(s'-s_0)=b$. For every $h\in G$ this gives
$v(s'-hs_0)=\min(b,i_G(h)/e)$, where $i_G(h)=v_L(hs_0-s_0)$ and $i_G(1)=\infty$.
In the case $i_G(h)/e=b$ use the maximality of $b$. By additivity of $v$ in the
domain $\Hahn_{\mathcal P}$,
\begin{equation}\label{app:eq:1.9}
 1+r=\sum_{h\in G}\min(b,i_G(h)/e)=1+\varphi_{L/K}(eb-1),\qquad eb=1+\psi_{L/K}(r),
\end{equation}
using $\varphi_{L/K}(t'')=e^{-1}\sum_h\min(i_G(h),t''+1)-1$
\cite[Ch.~IV, \S3]{Serre1979}. Applying $E_\xi$ to $s'-s_0$ gives
$g_{r,\xi}s_0-s_0$. So $i_G(g_{r,\xi})\ge eb=\psi(r)+1$, that is,
$g_{r,\xi}\in G_{\psi(r)}=G^r$.

\emph{Graded spanning.} Let $Z\in\mathcal P$ be the coefficient of $u^b$ in
$s'-s_0$, and $w_g\in k$ the coefficient of $u^b$ in $gs_0-s_0$ for $g\in G^r$.
Since $r>0$, $G^r\subseteq G_1$, and $g\in G_1$ preserves the leading coefficients
of elements of $L_{s,M}$. So $g\mapsto w_g$ is a homomorphism $G^r\to k$ with
kernel $\{i_G>eb\}=G^{r+}$. Its image $V'$ is an $\Fp$-space of dimension
$\dim G^r/G^{r+}$. The factors of $\prod_g(s'-gs_0)$ with $g\notin G^r$ have
leading terms in $k^\times$ at exponents $i_G(g)/e<b$. The factors with
$g\in G^r$ have support at least $b$ and coefficient $Z-w_g$ at $u^b$. Comparing
coefficients at the exponent $1+r=\sum_g\min(b,i_G(g)/e)$ gives
\[
 x_*=c''\prod_{g\in G^r}(Z-w_g)=c''\prod_{w\in V'}(Z-w)^{h'},\qquad c''\in k^\times,\ h'=|G^{r+}|.
\]
Let $\ell'\ne0$ be a linear functional on $V'$ with kernel $V''$, and
$w_1\in V'$ with $\ell'(w_1)=1$. Put $P_{V''}(T)=\prod_{w\in V''}(T-w)$, an
additive polynomial. Then
$\prod_{w\in V'}(T-w)=P_{V''}(T)^p-P_{V''}(w_1)^{p-1}P_{V''}(T)$. So
$W'=P_{V''}(Z)/P_{V''}(w_1)\in\mathcal P$ satisfies
$W'-W'^p=-c_{\ell'}x_*^{1/h'}$ with $c_{\ell'}\in k^\times$, using the unique
$h'$-th root in the perfect domain $\mathcal P$. Since $E_0W'=0$,
$W'=\wpAS_0(-c_{\ell'}x_*^{1/h'})=-\bar P(c_{\ell'}^{h'}x_*)-\sum_{n=-m'}^{-1}(c_{\ell'}^{h'}x_*)^{p^n}$,
where $h'=p^{m'}$. Hence $E_\xi W'=-\xi(c_{\ell'}^{h'})$ by
Proposition~\ref{crit:prop:W}(4). On the other hand
$E_\xi W'=P_{V''}(E_\xi Z)/P_{V''}(w_1)=\ell'(w_{g_{r,\xi}})$, because
$E_\xi Z=w_{g_{r,\xi}}$. A coordinate functional $\xi$ with
$\xi(c_{\ell'}^{h'})\ne0$ exists. So no nonzero $\ell'$ kills all the
$w_{g_{r,\xi}}$, and they span $V'$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{crit:lem:1.3}]
The series $S_{r,\xi}$ lie in $\Zp[[z]]$ with unit linear term, by the
transitions. For $v>0$, $I^v$ is the image of
$\Gal(\bar F/F)^v=\Gal(K^{\rm sep}/K)^{dv}$, by Herbrand's theorem for the tame
extension $K/F$ of degree $d$ (Section~\ref{gen:sec:orbit}). Its image in
$G=G_{s,M}$ is $G^{dv}$. By Lemma~\ref{crit:lem:C},
$S_{r,\xi}\bmod(z^{s+1},p^M)\in G^r\subseteq G^{dv}$ for $r\ge dv$. The image of
$\Gal(K^{\rm sep}/K)^r$ is compact, hence closed, so $S_{r,\xi}$ lies in it.
Conversely, let $r_1<\dots<r_n$ be the jumps of $G$ that are at least $dv$. Then
$G^{r_n}$ is spanned by the $g_{r_n,\xi}$, and
$G^{r_i}=\langle G^{r_{i+1}},g_{r_i,\xi}\rangle$ by Lemma~\ref{crit:lem:C}, while
$G^{dv}=G^{r_1}$ or $G^{dv}=1$. So the closed subgroup on the right of
\eqref{crit:eq:1.7} and $I^v$ have the same image at every level $(s,M)$. Both
are closed subgroups of the profinite group $\varprojlim_{s,M}J_{s,M}$, where
$J_{s,M}$ is the group of jets $h\bmod(z^{s+1},p^M)$ with $h(0)=0$ and
$h'(0)\equiv1\bmod p$, since a power series is determined by its jets. So they
are equal.

\emph{Tame and residue lifts.} Let $\chi_d:\Q\to k^\times$ be a homomorphism with
$\chi_d(1)$ a primitive $d$-th root of unity, which exists since $k^\times$ is
divisible. The maps
$\tilde\tau(\sum c_\gamma u^\gamma)=\sum c_\gamma\chi_d(\gamma)u^\gamma$ and
$\tilde{\mathcal F}(\sum c_\gamma u^\gamma)=\sum c_\gamma^{q'}u^\gamma$ are
automorphisms of $\Hahn_k$. The map $\tilde\tau$ fixes $F=k((u^d))$ and
generates $\Gal(K/F)$, and $\tilde{\mathcal F}$ fixes $\F_{q'}((\pi))$, over which
$\Phi$, $y_0$ and $g_*$ are defined. Both preserve $\bar K$ and fix $\sigma P_*$.
So $\tilde\alpha(C_*)=C_*\circ h_\alpha$, and in normalized form
$h_\alpha=\mathcal T_*^{\langle-1\rangle}\big([\tilde\alpha\lambda/\lambda]\,\tilde\alpha\mathcal T_*\big)=S_\alpha$.
Here $\tilde\alpha\lambda/\lambda\in\mu_{p-1}$, because
$\lambda^{p-1}\in\F_{q'}((\pi))$. The $S_{r,\xi}$ for all $r>0$ generate the image of
$\Gal(K^{\rm sep}/K)$, which is the wild part since $L_{s,M}/K$ is a
$p$-extension, and $I$ modulo it is generated by $\tilde\tau$. The
decomposition image modulo $I$ is topologically generated by
$\tilde{\mathcal F}$.
\end{proof}

\subsection{Effectiveness}\label{app:sec:effective}

Fix $s$ and $M$. The group $J_{s,M}$ has order $p^{sM-1}$, so $|G_{s,M}|$ divides
$p^{sM-1}$. By Herbrand's formula $\varphi(t'')=\sum_{i=1}^{t''}|G_i|/|G_0|$ for
integral $t''$, so the upper jumps of $G_{s,M}$ lie in $p^{1-sM}\Z$. Let
$L=L_M\ge1$ be as in Lemma~\ref{crit:lem:H}(3), let $\epsilon=p^{2-2M}$, the
least positive $b$ in \eqref{crit:eq:1.4} modulo $p^M$ by
Lemma~\ref{crit:lem:H}(4) with $j=M-1$, let $V_0=s+M$, and put
$R_0=3(L+1)V_0^2p^{V_0+1}/\epsilon$.

\begin{lemma}\label{crit:lem:E}
\leavevmode
\begin{enumerate}
\item For $r>R_0$ and every $\xi$, $S_{r,\xi}\equiv z\bmod(z^{s+1},p^M)$. Hence the
jumps of $G_{s,M}$ lie in $p^{1-sM}\Z\cap(0,R_0]$.
\item For given rational $r$ and $\xi$, $S_{r,\xi}\bmod(z^{s+1},p^M)$ is computable
from finitely many Laurent coefficients of the $\mathsf D_i$, and it depends on
$\xi$ only through its values on a finite subset of $\mathcal B$.
\item Let $\mathcal H\subseteq J_{s,M}$ be a subgroup with decidable membership,
for instance the stabilizer of a label modulo $p^c$. Then
$\max\{r>0:\exists\xi,\ S_{r,\xi}\notin\mathcal H\}$ is attained, equals the
largest jump $r$ of $G_{s,M}$ with $G^r\not\subseteq\mathcal H$, and $-\infty$ if
there is none, and it is computed by checking the finitely many grid points of
(1) against the finitely many $\xi$ of (2).
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Every tree has at most $V_0$ internal vertices and depth at most $V_0$. Input
exponents are at least $-L$, $\mathcal R$ never makes a negative exponent more
negative, and $\sigma$ multiplies exponents by $p$. So every monomial of every
subtree value has exponent at least $-LV_0p^{V_0}$. Expand
$\mathsf D_r=\mathsf D+\Delta_r$ multilinearly, where the monomials of $\Delta_r$ have
exponent at least $-L+r\epsilon$ and carry a factor $Y^b$ with $b>0$. Follow a
$\Delta_r$-input along its path to the root. At each vertex the exponent
decreases by at most $L$ plus $p$ times the negativity of the sibling subtrees.
These sibling subtrees are disjoint, so in total it decreases by at most
$V_0L+pLV_0p^{V_0}\le2LV_0^2p^{V_0+1}$. So for $r>R_0$ every term containing a
$\Delta_r$-input is positive at every vertex of its path, only positive shifts
of $\mathcal R$ act on it, and its coefficient lies in the ideal $W_M(\mathfrak n)$
of $W_M(A_0)$. Thus $\mathcal T_r=\mathcal T_*+\Delta$ with $W(E_\xi)\Delta=0$, and
$W(E_\xi)\mathcal T_r=\mathcal T_*$. By Lemma~\ref{crit:lem:C}, $G^r=1$ for $r>R_0$.

(2) The coefficient of $z^n$ in $W(E_\xi)\mathcal T_r=\mathcal T_*\circ S$ gives
\[
 \mathcal T_{*,1}S_n=(W(E_\xi)\mathcal T_r)_n-\sum_{m\ge2}\mathcal T_{*,m}[z^n]S^m .
\]
Taking $U^0$-coefficients, and noting $[U^0]\mathcal T_{*,1}\in1+pW(k)$ since
$\mathcal T_{*,1}\equiv1\bmod p$, determines $S_n$ from the $U^0$-coefficients of
finitely many tree values, the $S_j$ being constants. A \emph{derivation} of
such a coefficient chooses an input monomial at each vertex and, at each
$\mathcal R$-vertex, a branch: a shift $l\ge0$, a shift $l<0$, or the zero
branch. It is consistent if the argument exponent is $>0$, $<0$ or $=0$
respectively. The coefficient is the sum over the consistent derivations with
root exponent $\gamma$ of explicitly computable elements of $W_M(\mathcal P)$,
since the zero branch $J(A(0))+\wpAS_0(A-A(0))$ is additive. These derivations
form a finite set. Indeed, for a fixed root exponent the exponent is a finite
sum of elements of well-ordered supports, so by Neumann's finiteness of
representations (Lemma~\ref{crit:lem:H}(1)) only finitely many exponent tuples
occur, and at each vertex the shift $l$ is determined by the pair of argument
exponent and output exponent.

They can be enumerated as follows. By the estimate of (1), an input exponent
larger than $|\gamma|+2LV_0^2p^{V_0+1}$ forces root exponent $>\gamma$. The input
exponents lie in a discrete set, so there are finitely many choices of input
monomials. For fixed inputs and a fixed set of zero branches, every argument
exponent and the root exponent are sums $\sum_ic_ip^{n_i}$ with fixed $c_i\in\Q$
and integral affine forms $n_i$ in the shifts. The constraints are sign
conditions on such sums together with the condition that the root exponent is
$\gamma$. Clear denominators. Let $g'=\lceil\log_p(1+\sum|c_i|)\rceil$. Order the
$n_i$ and cut into blocks at gaps larger than $g'$. Then the sign of the sum is
that of the first block, from the top, whose block sum is nonzero, and the sum
vanishes if and only if every block sum does: a nonzero block sum has absolute
value at least $p^{n_{\rm last}}$ and dominates all later terms. Inside a block
the gaps take finitely many values. So the consistent derivations form a finite
union of sets $P'\cap\Z^{k'}$ with $P'$ a rational polyhedron given by linear
constraints on the shifts. Each such set is finite, and a rational polyhedron
with an integral point and a nonzero recession cone has infinitely many
integral points, so each $P'\cap\Z^{k'}$ is empty or $P'$ is bounded. Emptiness
of $P'\cap\Z^{k'}$ is decidable by Presburger arithmetic, and a bounded $P'$ has
computable bounds. The coefficients in $W_M(\mathcal P)$ are computed by the
reductions in the proof of Proposition~\ref{crit:prop:W}, and $W(E_\xi)$ of
them by expanding in the restricted basis of Proposition~\ref{crit:prop:W}(4),
which is triangular. Only finitely many letters, hence finitely many
$b\in\mathcal B$, occur.

(3) If $S_{r,\xi}\notin\mathcal H$, then $G^r\not\subseteq\mathcal H$. If $r^*$ is the
largest jump with $G^{r^*}\not\subseteq\mathcal H$, then $G^{r^*+}\subseteq\mathcal H$,
and by Lemma~\ref{crit:lem:C}, $G^{r^*}=\langle G^{r^*+},g_{r^*,\xi}\rangle$, so
some $S_{r^*,\xi}\notin\mathcal H$. For $r>r^*$, $S_{r,\xi}\in G^r\subseteq\mathcal H$.
\end{proof}

\section*{Use of AI}
The author posed the problem, directed the work and is responsible for the
results. The project used Claude Opus 5.5, Claude Sonnet 5.5 and Claude Fable 5.2
from Anthropic in Claude Code. It also used GPT-6.3 Astra from OpenAI in Codex.

\makeatletter
\let\@biblabel\@defaultbiblabelstyle
\makeatother
{\raggedright
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

}
\end{document}